\documentclass[11pt]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}

\DeclareFontShape{T1}{cmr}{m}{scit}{<->ssub*cmr/m/sc}{}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amsthm,amssymb,amsfonts}
\usepackage{mathrsfs}
\usepackage{mathtools}
\usepackage{esint}
\usepackage{xfrac}
\usepackage{nicefrac}
\usepackage{dsfont}
\usepackage{upgreek}
\usepackage{accents}

\let\olddiamond\diamond
\let\oldsquare\square
\usepackage{mathabx}
\renewcommand{\square}{\oldsquare}
\renewcommand{\diamond}{\olddiamond}

\usepackage{booktabs}
\usepackage{array}
\usepackage{paralist}
\usepackage{enumitem}
\usepackage{verbatim}
\usepackage[normalem]{ulem}
\usepackage{cancel}
\usepackage[dvipsnames]{xcolor}
\usepackage{graphicx}
\usepackage{subcaption}
\usepackage{tikz}
\usetikzlibrary{calc}

\usepackage[
	colorlinks=true,
	pdfstartview=FitV,
	linkcolor=blue,
	citecolor=blue,
	urlcolor=blue
]{hyperref}

\usepackage{titlesec}

\newcommand{\addperiod}[1]{#1.}
\titleformat{\section}{\centering\normalfont\Large}{\thesection.}{0.5em}{}
\titleformat*{\subsection}{\bfseries}
\titleformat{\subsubsection}[runin]
	{\normalfont\bfseries}{\thesubsubsection.}{0.5em}{\addperiod}
\titleformat*{\paragraph}{\bfseries}
\titleformat*{\subparagraph}{\large\bfseries}

\usepackage[nottoc,notlot,notlof]{tocbibind}
\usepackage{fancyhdr}
\usepackage{extramarks}

\numberwithin{equation}{section}
\numberwithin{figure}{section}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{theoremA}{Theorem}
\renewcommand{\thetheoremA}{\Alph{theoremA}}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\DeclareMathOperator{\Real}{Re}
\renewcommand{\Re}{\Real}
\DeclareMathOperator{\dist}{dist}

\DeclareMathOperator*{\osc}{osc}

\DeclareMathOperator{\ran}{ran}

\newcommand*{\supp}{\ensuremath{\mathrm{supp\,}}}

\renewcommand*{\div}{\ensuremath{\mathrm{div\,}}}

\let\originalleft\left
\let\originalright\right
\renewcommand{\left}{\mathopen{}\mathclose\bgroup\originalleft}
\renewcommand{\right}{\aftergroup\egroup\originalright}

\newcommand\thickbar[1]{\accentset{\rule{.45em}{.6pt}}{#1}}
\renewcommand{\bar}{\thickbar}
\renewcommand{\hat}{\widehat}
\renewcommand*{\tilde}{\widetilde}

\newcommand*{\N}{\ensuremath{\mathbb{N}}}
\newcommand*{\Z}{\ensuremath{\mathbb{Z}}}
\newcommand*{\R}{\ensuremath{\mathbb{R}}}
\newcommand*{\C}{\ensuremath{\mathbb{C}}}

\newcommand{\E}{\mathbb{E}}
\renewcommand{\P}{\ensuremath{\mathbb{P}}}

\newcommand{\A}{\mathcal{A}}

\newcommand{\T}{\mathcal{T}}

\newcommand{\eps}{\varepsilon}

\newcommand{\nf}{\nicefrac}

\newcommand{\qqand}{\qquad \mbox{and} \qquad}
\renewcommand{\subset}{\subseteq}

\renewcommand{\Im}{\operatorname{Im}}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\diag}{diag}
\newcommand{\ii}{\mathrm i}
\newcommand{\Id}{\mathrm I}
\newcommand{\one}{\mathbf 1}
\newcommand{\Hil}{\mathscr H}
\newcommand{\msc}{m_{\rm sc}}
\newcommand{\DM}{\mathcal D_M}
\newcommand{\DMJ}{\mathcal D_{M,J}}
\newcommand{\Nlaw}{\mathcal N}
\newcommand{\dBL}{d_{\rm BL}}
\newcommand{\ahom}{a_{\rm hom}}
\newcommand{\Csupp}{C_{\rm supp}}
\newcommand{\ball}{\mathsf C}

\newcommand{\Rdep}{R_{\mathrm{dep}}}
\usepackage{xurl}

\begin{document}

\thispagestyle{plain}
\begin{center}
{\LARGE Quantum diffusion in Wegner's orbital model\par}
\end{center}

\begin{abstract}
We prove that a quantum particle in Wegner's orbital model on~$\Z^3$, with a large but fixed number~$M$ of orbitals at each site, diffuses. The couplings are independent Gaussian random variables, sampled once and then kept fixed. For every compact interval~$I$ inside~$(-2,2)$ and every~$M$ large enough, the following holds almost surely. The spectrum in~$I$ is purely absolutely continuous with infinite multiplicity. For every state with energies in~$I$, the position at time~$t$, divided by~$\sqrt{\lvert t\rvert}$, converges in law to a mixture of centered Gaussians, in which each energy has its own deterministic diffusion constant. Nothing is averaged over the disorder or over time. The proof is an induction over lengths for the product of two resolvents, in which an error relative to the Dirichlet energy of a random walk passes from each length to the next with coefficient one.
\end{abstract}

\setcounter{tocdepth}{1}
\begingroup
\small
\makeatletter
\renewcommand*\l@section{\@dottedtocline{1}{1.2em}{2.2em}}
\renewcommand*\l@part[2]{\par\addvspace{.55em}\noindent\textbf{#1}\hfill\textbf{#2}\par\nobreak}
\makeatother
\hypersetup{linkcolor=black}
\tableofcontents
\endgroup
\clearpage

\part{Results and ideas}
\label{part.I}

\renewcommand{\thetheoremA}{\arabic{theoremA}}
\section{Introduction}
\label{s.intro}

A quantum particle moves through a random medium which is sampled once and then kept fixed. We study Wegner's orbital model in three dimensions: each site of~$\Z^3$ carries~$M$ orbitals, and the couplings between orbitals at the same site and at neighboring sites are independent Gaussian random variables, so that all hopping is random. The number~$M$ is large but fixed. A classical random walker that returns to a site makes a fresh random choice there. The quantum particle meets the same couplings as on its first visit, and the amplitudes of different paths interfere. The question is whether the particle still diffuses. We prove that it does, in the bulk of the spectrum and once~$M$ is large enough.

Anderson argued that in a model of a particle hopping between sites with random energies no diffusion at all takes place at low enough densities~\cite{Anderson1958}. Fr\"ohlich and Spencer proved that the Green function decays exponentially with probability one at large disorder or low energy~\cite{FrohlichSpencer1983}. Fr\"ohlich, Martinelli, Scoppola and Spencer obtained pure point spectrum at large disorder by the multiscale method~\cite{FrohlichMartinelliScoppolaSpencer1985}, and Aizenman and Molchanov gave an elementary proof by fractional moments~\cite{AizenmanMolchanov1993}; see the book of Aizenman and Warzel~\cite{AizenmanWarzel2015}. In three dimensions and at weak disorder the particle is expected to diffuse. In the one-parameter scaling theory a three-dimensional disordered conductor has a metallic phase separated from the insulating phase by an unstable fixed point, while in two dimensions there is no true metal~\cite{AALR1979}. For the Anderson model in dimensions at least three, Problem~1 of Simon's list asks for purely absolutely continuous spectrum in some energy range at suitable disorder, and Problem~3 asks, at the values of the disorder for which there is absolutely continuous spectrum, for linear growth in time of the mean square displacement of a particle started at one site~\cite{Simon2000}. For the Anderson model itself, purely absolutely continuous spectrum at small disorder is stated in three preprints of 2026, described in Section~\ref{s.earlier}; we know of no limit law for the position at a fixed disorder. The physical reason why dimension three differs from dimension two is that a diffusing particle rarely returns to its starting point, so that at weak disorder the interference caused by such returns is a small correction~\cite{EfetovLarkinKhmelnitskii1980}. This is also where our proof uses the dimension.

Wegner introduced the disordered system with~$n$ orbitals per site; as~$n$ tends to infinity the one- and two-particle Green functions can be computed exactly, the states are extended and the conductivity is finite inside the band~\cite{Wegner1979}. Oppermann and Wegner expanded the averaged Green functions in powers of~$1/n$; the coefficients of the d.c.\ conductivity are finite in~$d>2$ and diverge as~$d$ tends to~$2$~\cite{OppermannWegner1979}. In this expansion~$1/n$ is the small parameter, as the strength of the disorder is for the Anderson model; but here all hopping is random and of range one, and the mean free path does not grow with~$n$. We write~$M$ for Wegner's~$n$. Schulz-Baldes and Bellissard proved, in an operator-algebraic framework, that the diffusion exponent of the model in the limit~$n\to\infty$ equals~$\nf12$~\cite{SchulzBaldesBellissard1998}. Here~$M$ is fixed, and space and time tend to infinity in one sample of the Hamiltonian.

\smallskip

Let~$0<\kappa\leq\nf1{12}$. The state space is~$\Hil\coloneqq\ell^2(\Z^3;\C^M)$, with standard basis~$e_{x,o}$, where~$x\in\Z^3$ and~$o\in\{1,\ldots,M\}$, and~$P_x$ denotes the orthogonal projection onto the~$M$ orbitals at~$x$. The Hamiltonian~$H$ is the random Hermitian matrix whose entries on and above the diagonal are independent centered Gaussian random variables, real on the diagonal and with independent real and imaginary parts of equal variance above it, with
\begin{equation}
	\E\bigl[\lvert\langle e_{x,o},He_{y,o'}\rangle\rvert^2\bigr]=
	\begin{cases}
		\frac{1-6\kappa}M&\mbox{if }x=y\,,\\
		\frac\kappa M&\mbox{if }\lvert x-y\rvert=1\,,\\
		0&\mbox{otherwise}\,.
	\end{cases}
	\label{e.wegner}
\end{equation}
Here~$\lvert\cdot\rvert$ is the Euclidean norm. Summed over the orbitals of a site, the variances from one orbital are the transition probabilities of the lazy walk~$S$ on~$\Z^3$, which jumps to each neighbor with probability~$\kappa$ and stays with probability~$1-6\kappa\geq\nf12$, so that the matrix~$S$ is positive semidefinite. If~$k$ independent copies of~$H$ were applied in turn to an orbital at~$y$, the expected squared norm of the result at~$x$ would be~$(S^k)_{xy}$. In the quantum evolution the same matrix acts again and again.

The law of~$H$ is invariant under independent unitary rotations of the orbitals at each site, which is why averages over the orbitals of a site are the natural observables. The model belongs to the unitary symmetry class. We do not treat real symmetric or non-Gaussian entries.

The matrix~$H$ acts at first on the finitely supported vectors. Once it is known to be essentially self-adjoint there,~$H$ also denotes its closure and the evolution~$e^{-\ii tH}$ is defined. For a particle that starts from a unit vector~$\psi$, the probability of finding it at~$x$ at time~$t\in\R$ is~$\lVert P_xe^{-\ii tH}\psi\rVert^2$.

\subsection{The main result}
\label{s.main}

The spectral measure of~$\psi\in\Hil$ is~$\mu_\psi(B)\coloneqq\lVert\one_B(H)\psi\rVert^2$ for Borel sets~$B\subset\R$. We write~$\Nlaw(a,\Sigma)$ for the Gaussian law with mean~$a$ and covariance~$\Sigma$, with~$\Nlaw(a,0)=\delta_a$, and~$\Id_3$ for the identity on~$\R^3$.

\begin{theoremA}[Delocalization and quantum diffusion]
\label{t.main}
Let~$0<\kappa\leq\nf1{12}$ and let~$I\subset(-2,2)$ be a compact interval. There are~$M_0,C<\infty$, depending only on~$\kappa$ and~$I$, such that, for every~$M\geq M_0$, there is a deterministic H\"older continuous function~$d_M:I\to(0,\infty)$ with
\begin{equation*}
	\bigl\lvert d_M(E)-\kappa\sqrt{4-E^2}\bigr\rvert\leq CM^{-\nf13}\qquad(E\in I)\,,
\end{equation*}
and almost surely~$H$ is essentially self-adjoint on the finitely supported vectors and its closure, still denoted by~$H$, has the following properties.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.5em]
\item The spectrum of~$H$ contains~$I$ and is purely absolutely continuous in~$I$, with infinite multiplicity at almost every energy of~$I$.
\item For every unit vector~$\psi$ in the range of~$\one_I(H)$, as~$\lvert t\rvert\to\infty$,
\begin{equation*}
	\sum_{x\in\Z^3}\bigl\lVert P_xe^{-\ii tH}\psi\bigr\rVert^2\,\delta_{x/\sqrt{\lvert t\rvert}}\longrightarrow\int_I\Nlaw\bigl(0,2d_M(\lambda)\Id_3\bigr)\,\mu_\psi(d\lambda)\qquad\mbox{weakly}\,.
\end{equation*}
\item For every~$F\in C^\infty_c(\R)$ supported in the interior of~$I$ and every finitely supported~$\psi\in\Hil$, the vector~$\varphi\coloneqq F(H)\psi$ satisfies
\begin{equation*}
	\lim_{\lvert t\rvert\to\infty}\frac1{\lvert t\rvert}\sum_{x\in\Z^3}\lvert x\rvert^2\,\bigl\lVert P_xe^{-\ii tH}\varphi\bigr\rVert^2=6\int_Id_M(\lambda)\,\mu_\varphi(d\lambda)\,.
\end{equation*}
\end{enumerate}
\end{theoremA}

Clause~(ii) is a central limit theorem for the position of the particle. On the diffusive scale it says that, for every~$0\leq T<\infty$, as~$r\to\infty$ the law of~$x/r$ at the time~$r^2t$ converges weakly to the mixture of the laws~$\Nlaw(0,2\lvert t\rvert d_M(\lambda)\Id_3)$ with the weights~$\mu_\psi(d\lambda)$, uniformly for~$\lvert t\rvert\leq T$. Each energy of the state thus diffuses with its own constant, and different energies do not interfere: if~$\psi_1,\psi_2$ are unit vectors with disjoint energy supports in~$I$, then for~$(\psi_1+e^{\ii\alpha}\psi_2)/\sqrt2$ the limiting law is the mean of the two limiting laws, for every phase~$\alpha$. Clause~(iii) says that the mean square displacement of a finitely supported state, after a smooth energy cutoff, grows linearly in time. The cutoff removes the energies outside~$I$, about which the theorem says nothing. Since the entries are Gaussian, the spectrum of~$H$ is almost surely the whole real line: for every~$E\in\R$ there are orbitals whose couplings are as small, and whose diagonal entries are as close to~$E$, as we like. Far outside~$[-2,2]$ one expects pure point spectrum. A sharp cutoff would not do in general: already for the free Laplacian, a basis vector cut off sharply to an interval inside the spectrum has an infinite second moment.

In all the limit laws for a static random Hamiltonian cited in Section~\ref{s.earlier}, a second parameter tends to its limit together with the time: the width of a band tends to infinity, or the strength of the disorder relative to the hopping tends to zero. Of band matrices of width~$W$, Erd\H os and Knowles write that one would ideally study the long time limit for a fixed~$W$~\cite[Section~3]{ErdosKnowles2011}. In Theorem~\ref{t.main} only space and time tend to infinity. The number of orbitals is fixed,~$H$ is sampled once,~$\psi$ may be chosen after~$H$, and nothing is averaged over the disorder or over time.

The function~$d_M$ may depend on~$M$, but it does not depend on~$I$. It is obtained by homogenizing a random elliptic form built from two resolvents of~$H$ (Section~\ref{s.method}), and we know no formula for it. Its limit~$\kappa\sqrt{4-E^2}$ as~$M\to\infty$ is the diffusion constant of the walk~$S$ run at rate~$\sqrt{4-E^2}$, which is~$2\pi$ times the semicircle density at~$E$; we do not know whether~$d_M(E)$ differs from this limit. The constants~$M_0$ and~$C$ are not computed. They may grow as~$I$ approaches the band edges~$\pm2$, and~$M_0$ is very large: our choice of lengths alone requires~$M>10^{39}$ (Section~\ref{ss.lengths}).

Clause~(i) is the analog for Wegner's orbital model of Problem~1 of~\cite{Simon2000}, and clause~(iii) is the analog of Problem~3 with a smooth energy cutoff. By~(i) and the Riemann--Lebesgue lemma, a state with energy in~$I$ leaves every finite set of sites as~$\lvert t\rvert\to\infty$; clause~(ii) says how it spreads. Clause~(ii) implies that~$H$ has no eigenvalue in~$I$, since an eigenvector does not move, but we do not know how to deduce~(i) from it. Nor does~(i) imply~(ii): the free Laplacian on~$\Z^3$ has purely absolutely continuous spectrum and its wave packets spread ballistically, and for a random potential on a regular tree the transport is ballistic where the spectrum is absolutely continuous~\cite{AizenmanWarzel2012}.

\subsection{Random conductances and a single energy}
\label{s.hamiltonian}

The variances of the couplings may themselves be random. On the nearest-neighbor bonds of~$\Z^3$ we are given random conductances~$\mathbf c=(c_{xy})$ with~$c_{xy}=c_{yx}$, and~$c_{xy}=0$ if~$\lvert x-y\rvert\neq1$. Fix~$c_*\in(0,\nf1{12}]$ and an integer~$\Rdep\geq1$.
\begin{enumerate}[label=\textup{(C\arabic*)},leftmargin=3em]
\item\label{a.C1} \emph{Stationarity.} The law of~$\mathbf c$ is invariant under the translations of~$\Z^3$.
\item\label{a.C2} \emph{Finite range of dependence.} For every two sets of bonds whose sets of endpoints are at distance greater than~$\Rdep$, the restrictions of~$\mathbf c$ to them are independent.
\item\label{a.C3} \emph{Ellipticity.} Almost surely,~$c_{xy}\geq c_*$ on every nearest-neighbor bond, and~$\sum_yc_{xy}\leq\nf12$ at every site~$x$.
\end{enumerate}
The law of a conductance may depend on the direction of the bond, and neighboring conductances may be correlated. The associated walk has the symmetric transition matrix~$S$ with~$S_{xy}\coloneqq c_{xy}$ for~$x\neq y$ and~$S_{xx}\coloneqq1-\sum_yc_{xy}$.
\begin{enumerate}[label=\textup{(H)},leftmargin=3em]
\item\label{a.H} Conditionally on~$\mathbf c$, the entries of~$H$ on and above the diagonal are independent centered Gaussians, real on the diagonal and with independent real and imaginary parts of equal variance above it, with
\begin{equation}
	\E\bigl[\lvert\langle e_{x,o},He_{y,o'}\rangle\rvert^2\bigm\vert\mathbf c\bigr]=\frac{S_{xy}}{M}\,.
	\label{e.variance-c}
\end{equation}
\end{enumerate}
For~$c_{xy}=\kappa$ on every bond this is~\eqref{e.wegner}. The homogenized matrix~$\ahom$ of the walk is given, for~$\xi\in\R^3$, by
\begin{equation}
	\xi^{\mathrm t}\ahom\,\xi=\inf_u\E\Bigl[\sum_{j=1}^3c_{0,e_j}(\xi_j+u_j)^2\Bigr]\,,
	\label{e.ahom}
\end{equation}
where~$e_1,e_2,e_3$ are the coordinate vectors and the infimum is over the~$L^2$ closure, under the law of~$\mathbf c$, of the stationary gradients~$u_j(\mathbf c)=f(\tau_{e_j}\mathbf c)-f(\mathbf c)$, with~$(\tau_z\mathbf c)_{xy}\coloneqq c_{x+z,y+z}$ and the same bounded measurable function~$f$ in all three directions. For walks among stationary ergodic, uniformly elliptic nearest-neighbor conductances the quenched invariance principle holds. The limit is a Brownian motion with covariance~$2t\ahom$ at time~$t$, where~$\ahom$ is given by this variational formula; see the survey of Biskup~\cite[(3.9) and Section~4.4]{Biskup2011}. For constant conductances~$\kappa$ the gradients vanish and~$\ahom=\kappa\Id_3$. We write~$\preceq$ for the order of quadratic forms and~$\lVert\cdot\rVert$ for the operator norm.

\begin{theoremA}[Random conductances]
\label{t.random}
Assume~\ref{a.C1}--\ref{a.C3} and~\ref{a.H}, and let~$I\subset(-2,2)$ be a compact interval. There are~$M_0,C<\infty$, depending only on the law of~$\mathbf c$ and on~$I$, such that, for every~$M\geq M_0$, there is a deterministic H\"older continuous function~$\DM$ from~$I$ to the symmetric~$3\times3$ matrices with
\begin{equation}
	C^{-1}\Id_3\preceq\DM(E)\preceq C\Id_3\,,\qquad\bigl\lVert\DM(E)-\sqrt{4-E^2}\,\ahom\bigr\rVert\leq CM^{-\nf13}\qquad(E\in I)\,,
	\label{e.matrix}
\end{equation}
and almost surely~$H$ is essentially self-adjoint on the finitely supported vectors and its closure satisfies~(i)--(iii) of Theorem~\ref{t.main}, with~$d_M(\lambda)\Id_3$ replaced by~$\DM(\lambda)$ in~(ii) and~$6d_M(\lambda)$ by~$2\Tr\DM(\lambda)$ in~(iii).
\end{theoremA}

The matrix~$\ahom$ is the homogenized matrix of the conductances alone, while~$\DM(E)$, at fixed~$M$, comes from a form which depends on all the entries of~$H$. The matrix~$\DM(E)$ inherits the coordinate symmetries of the law of~$\mathbf c$: if a signed permutation~$Q$ of the coordinates preserves the law, then~$Q\DM(E)Q^{\mathrm t}=\DM(E)$. Constant conductances are invariant under all signed permutations, so that~$\DM(E)=d_M(E)\Id_3$ with~$d_M(E)=\nf13\Tr\DM(E)$, and Theorem~\ref{t.main} follows from Theorem~\ref{t.random}.

\smallskip

By clause~(i), no state has its energy concentrated at a single point of~$I$. To observe~$\DM(E)$ at one energy~$E$ we filter. Let~$x_0\in\Z^3$ and~$l\in\N_0\coloneqq\{0,1,\ldots\}$. A \emph{local preparation of radius~$l$ about~$x_0$} is a unit vector~$\psi\in\Hil$ supported on the sites~$x$ with~$\lvert x-x_0\rvert_1\leq l$, where~$\lvert\cdot\rvert_1$ is the sum of the absolute values of the coordinates. Fix a nonzero real function~$\chi\in C^\infty_c((-1,1))$. For an energy~$E$, a width~$\delta>0$ and a scale~$r>0$, let
\begin{equation}
	\varphi_t\coloneqq e^{-\ii r^2tH}\chi\Bigl(\frac{H-E}{\delta}\Bigr)\psi\qqand Z_H\coloneqq\Bigl\lVert\chi\Bigl(\frac{H-E}{\delta}\Bigr)\psi\Bigr\rVert^2=\lVert\varphi_t\rVert^2\,.
	\label{e.filtered}
\end{equation}
When~$Z_H>0$, the law of the rescaled position is
\begin{equation}
	\pi_t\coloneqq\frac1{Z_H}\sum_{x\in\Z^3}\lVert P_x\varphi_t\rVert^2\delta_{x/r}\,.
	\label{e.position}
\end{equation}
We write~$\dBL(\nu,\nu')$ for the supremum of~$\lvert\int f\,d\nu-\int f\,d\nu'\rvert$ over the functions~$f:\R^3\to\R$ bounded by one with Lipschitz constant at most one.

\begin{theoremA}[Diffusion at one energy]
\label{t.local}
Assume~\ref{a.C1}--\ref{a.C3} and~\ref{a.H}. Fix a compact interval~$I\subset(-2,2)$, a nonzero real~$\chi\in C^\infty_c((-1,1))$ and~$l\in\N_0$. There is~$M_0<\infty$, depending only on the law of~$\mathbf c$ and on~$I$,~$\chi$ and~$l$, such that, for every~$M\geq M_0$, almost surely the following holds for all~$\Csupp,T\in[0,\infty)$ and every family of widths~$\delta_r>0$ with
\begin{equation*}
	\delta_r\to0\qqand r^2\delta_r\to\infty\qquad\mbox{as }r\to\infty\,.
\end{equation*}
Define~$\varphi_t,Z_H,\pi_t$ by~\eqref{e.filtered} and~\eqref{e.position} with~$\delta=\delta_r$. Then, for all large~$r$, we have~$Z_H>0$ for all~$E\in I$, all~$\lvert x_0\rvert\leq\Csupp r$ and all local preparations~$\psi$ of radius~$l$ about~$x_0$, and
\begin{equation}
	\left\{
	\begin{aligned}
		&\lim_{r\to\infty}\,\sup_{E,\,x_0,\,\psi,\,\lvert t\rvert\leq T}\dBL\bigl(\pi_t,\Nlaw(x_0/r,2\lvert t\rvert\DM(E))\bigr)=0\,,\\
		&\lim_{r\to\infty}\,\sup_{E,\,x_0,\,\psi,\,\lvert t\rvert\leq T}\Bigl\lVert\frac1{r^2Z_H}\sum_{x\in\Z^3}(x-x_0)(x-x_0)^{\mathrm t}\lVert P_x\varphi_t\rVert^2-2\lvert t\rvert\DM(E)\Bigr\rVert=0\,,
	\end{aligned}
	\right.
	\label{e.local}
\end{equation}
where the suprema are over the same~$E$,~$x_0$ and~$\psi$, and~$\DM$ is the matrix of Theorem~\ref{t.random}.
\end{theoremA}

By the second limit, the mean square distance from~$x_0$ at time~$r^2t$, divided by~$r^2$, tends to~$2\lvert t\rvert\Tr\DM(E)$, which is~$6\lvert t\rvert d_M(E)$ for Wegner's orbital model.

The preparation may be chosen after~$H$ and may vary with~$r$. The mass~$Z_H$ retained by the filter depends strongly on it. In a fixed sample and at a fixed energy~$E$ in the interior of~$I$, it is of order~$\delta$ as~$\delta\to0$ for a single orbital~$e_{x_0,o}$, while for the unit vector proportional to~$(H-E)e_{x_0,o}$, a local preparation of radius one, it is of order~$\delta^3$. After division by~$Z_H$ the limit is the same. The errors are divided by~$Z_H$, which can be of order~$\delta^{2l+1}$ for a preparation of radius~$l$, and the proof compares them with~$Z_H$ by estimates that depend on~$\chi$ and~$l$. This is why~$M_0$ depends on them; at a fixed~$M$ the theorem covers the radii~$l$ for which~$M_0\leq M$. The bound~$\lvert x_0\rvert\leq\Csupp r$ cannot be relaxed to an arbitrary power of~$r$: if~$A$ is a large multiple of~$M$, a ball of radius~$r^A$ contains, for all large~$r$, orbitals whose couplings are much smaller than~$r^{-2}$ and whose diagonal entries lie where the filter is bounded below, say for~$\delta_r=r^{-1}$. A particle prepared on one of them and filtered has not left it at time~$r^2T$.

The condition~$r^2\delta_r\to\infty$ cannot be dropped when~$T>0$, because a state of energy width~$\delta$ hardly moves in a time much shorter than~$1/\delta$. Indeed, if~$r^2\delta_r$ stayed bounded along a sequence of scales, then~$\varphi_t$ would, up to a phase, differ from~$\varphi_0$ in norm by at most a constant times~$\lvert t\rvert\sqrt{Z_H}$, and~$\dBL(\pi_t,\pi_0)$ would be at most a constant times~$\lvert t\rvert$. The Gaussian laws in~\eqref{e.local} at times~$t$ and~$0$ are at distance of order~$\sqrt{\lvert t\rvert}$ for small~$t$, which is larger, so that~\eqref{e.local} would fail at every small~$t\neq0$.

\smallskip

\emph{The density of states.} The variances from one orbital sum to one, so for large~$M$ one expects the semicircle law on~$[-2,2]$ for the density of states of~$H$. The next proposition, proved in Section~\ref{s.M10}, gives this at a single site and on compact subintervals of~$(-2,2)$, together with moments of the resolvent down to the real axis. Let~$G(z)\coloneqq(H-z)^{-1}$, let~$G_{xx}(z)\coloneqq P_xG(z)P_x$, read as an~$M\times M$ matrix, and let~$\msc$ be the Stieltjes transform of the semicircle law, for which~$\msc(E+\ii0)=-\tfrac12E+\tfrac{\ii}2\sqrt{4-E^2}$.

\begin{proposition}[Moments of the resolvent]
\label{p.moments}
Assume~\ref{a.C1}--\ref{a.C3} and~\ref{a.H}, and let~$I\subset(-2,2)$ be a compact interval. For every~$m\geq1$ there is~$M_0(c_*,I,m)<\infty$ such that, for every~$M\geq M_0$, almost surely the limits~$G_{xx}(E+\ii0)\coloneqq\lim_{\eta\downarrow0}G_{xx}(E+\ii\eta)$ exist for all~$E\in I$ and~$x\in\Z^3$, and, for every site~$x$,
\begin{equation}
	\left\{
	\begin{aligned}
		&\E\Bigl[\,\sup_{E\in I,\;0\leq\eta\leq\exp(-12M^{0.9})}\Bigl(\lVert G_{xx}(E+\ii\eta)\rVert+\bigl\lVert(\Im G_{xx}(E+\ii\eta))^{-1}\bigr\rVert\Bigr)^m\Bigr]\leq C(c_*,I,m)\,,\\
		&\E\Bigl[\,\sup_{E\in I}\bigl\lvert M^{-1}\Tr G_{xx}(E+\ii0)-\msc(E+\ii0)\bigr\rvert\Bigr]\leq C(c_*,I)M^{-0.46}\,.
	\end{aligned}
	\right.
	\label{e.moments}
\end{equation}
\end{proposition}

The height~$\exp(-12M^{0.9})$ is~$J_0^{-12}$, where~$J_0$ is the first length of the induction described in Section~\ref{s.method}.

\subsection{Earlier work}
\label{s.earlier}

Several of the results below are in preprints, whose proofs we have not checked; for these we write that the authors state a result.

\emph{The type of the spectrum.} On the Bethe lattice, Klein proved that at small disorder the spectrum is almost surely purely absolutely continuous in any closed interval in the interior of the spectrum of the Laplacian~\cite{klein1994}. With a fixed number of orbitals at each vertex of the Bethe lattice, Klein and Sadel proved purely absolutely continuous spectrum at small disorder~\cite{KleinSadel2012}. Keller, Lenz and Warzel proved it for small random perturbations on a class of trees of finite cone type, on compact subsets of the unperturbed spectrum outside a finite set~\cite[Theorem~1]{KellerLenzWarzel2012}. On~$\Z^d$, three preprints since September 2026 state purely absolutely continuous spectrum for a random potential with deterministic hopping, at small fixed disorder. For uniform site potentials in dimensions at least three, OpenAI~\cite{OpenAI2026} states it on an open interval near the lower band edge, the same for all small disorders. For the three-dimensional Gaussian Anderson model, Barez and Long~\cite{BarezLong2026} state it on compact subsets of the free band. For the Gaussian Anderson model in dimensions at least three, Yang and Yin~\cite{YangYin2026draft} state it, in a draft, on compact subintervals of the free band, together with the continuity of the spectral densities at the sites. The type of the spectrum does not determine how the particle moves, as the ballistic examples of Section~\ref{s.main} show.

\emph{Orbital models and band matrices.} For a random band matrix of width~$W$ on a torus with~$N$ sites, the eigenvectors in the bulk are conjectured to be delocalized if~$W$ is much larger than~$\sqrt N$ in dimension one, much larger than~$\sqrt{\log N}$ in dimension two, and larger than a constant in dimensions at least three~\cite[(1.2)]{DubovaYangYauYin2025}; in one dimension Yau and Yin state delocalization and universality when the width exceeds~$N^{\nf12+c}$~\cite{YauYin2025}; for complex Hermitian matrices in dimension two the predicted width is only of order~$(\log N)^{\nf14}$~\cite[Section~1.2]{FanLaiYangYin2026}. Results up to 2018 are surveyed by Bourgade~\cite{Bourgade2018}. Theorem~\ref{t.main} proves a dynamical form of the conjecture in dimension three, in infinite volume, for the orbital model~\eqref{e.wegner}, in which~$M$ takes the place of~$W^3$. The closest relative of Theorem~\ref{t.main} is due to Dubova, Yang, Yau and Yin and concerns the same variances~\eqref{e.wegner}. On a torus of dimension at least three, with a number of orbitals that is at least a fixed power of the volume, they state delocalization, quantum unique ergodicity, bulk universality and a diffusion profile for block averages of the squared Green function~\cite{DubovaYangYauYin2025}. For block sizes or band widths at least a power of the side length, Yang and Yin state weak delocalization and a diffusive expansion of the expected squared Green function in dimensions at least seven~\cite{YangYin2025}, and Yang, Yau and Yin proved delocalization of most bulk eigenvectors in dimensions at least eight~\cite{YangYauYin2026}. In two dimensions the volume may be exponentially large in the width~$W$: Lai and Yang state delocalization for widths slightly larger than the logarithm of the volume~\cite{LaiYang2026}, and Fan, Lai, Yang and Yin state lower bounds~$\exp(\varepsilon W^2)$ in the real case and, for most bulk eigenvectors,~$\exp(\varepsilon W^4)$ in the complex case for the localization length of block band matrices~\cite{FanLaiYangYin2026}. In all these results the width grows with the volume. Most of the proofs use bounds on the resolvent which hold at every site with high probability; for a fixed number of orbitals and a growing volume no such bound holds, by the second difficulty of Section~\ref{s.hard}.

With a fixed number of orbitals, Peled, Schenker, Shamis and Sodin proved localization, as exponential decay of fractional moments of the Green function, when the coupling between neighboring sites, relative to the coupling inside a site, is at most a constant times~$M^{-\nf12}$, and they call this dependence on~$M$ conjecturally sharp for~$d$ at least three~\cite{PeledSchenkerShamisSodin2019}. In the normalization~\eqref{e.wegner} this is the range~$\kappa\leq C/M$, while in Theorem~\ref{t.main} the number~$\kappa$ is fixed and~$M$ is large. The averaged density of states is better understood. Constantinescu, Felder, Gaw\c{e}dzki and Kupiainen proved that it is real analytic in a gauge-invariant Wegner orbital model with dominant diagonal disorder, including bulk energies at a sufficiently large finite number of orbitals~\cite{ConstantinescuEtAl1987}, and for a three-dimensional Gaussian band matrix of large fixed width, Disertori, Pinson and Spencer proved in infinite volume that it is smooth in the bulk and within~$O(W^{-2})$ of the semicircle~\cite{DisertoriPinsonSpencer2002}. These theorems average one resolvent, while the motion is seen only in products of two. For such products the only earlier theorem at fixed parameters in three dimensions that we know concerns a simplified model: Disertori, Spencer and Zirnbauer proved that a supersymmetric hyperbolic sigma model has a diffusive phase at low temperature~\cite{DisertoriSpencerZirnbauer2010}.

\emph{Diffusion in a limit of weak disorder.} For band matrices of width~$W$, Erd\H os and Knowles proved that the expected position law at times~$W^{d\gamma}T$,~$\gamma<\nf13$, converges to a superposition of heat kernels as~$W$ tends to infinity, uniformly in the side~$N>W^{1+d/6}$ of the torus~\cite{ErdosKnowles2011}. For a particle in a weak random potential, Spohn derived the linear Boltzmann equation on the kinetic time scale for short times~\cite{Spohn1977}, and Erd\H os and Yau derived it globally in kinetic time~\cite{ErdosYau2000}. Erd\H os, Salmhofer and Yau derived a heat equation for the expected Wigner distribution of the three-dimensional Anderson model at times~$\lambda^{-2-\gamma}$,~$\gamma<\nf1{9800}$, as the disorder~$\lambda$ tends to zero~\cite{ErdosSalmhoferYau2007}. Black, Drogin and Hern\'andez state, for Gaussian potentials of strength~$\lambda$ in dimension three, time-averaged diffusive lower bounds up to times~$\lambda^{-2-\nf29+\varepsilon}$, and a scaling limit of the squared resolvent~\cite{BlackDroginHernandez2025}. For the block Anderson model on the torus, Fu states time-averaged diffusive bounds and a scaling limit of the squared resolvent, for a block size that may stay fixed while the hopping tends to infinity~\cite{Fu2026}.

Two recent preprints state limit laws for the position itself. Fu and Wang state, for the Gaussian Anderson model on tori of side~$L$ equal to a fixed power of~$1/\lambda$, as~$\lambda$ tends to zero and for times much larger than~$\lambda^{-2}$ and much smaller than~$\lambda^2L^2$, weak convergence of the rescaled position law of a particle started at one site to a mixture of Gaussians over energies~\cite{FuWang2026}. Goel states, for uniform potentials in dimensions at least three, as the disorder tends to zero and with no upper bound on the time, convergence in probability of the position law of an energy-filtered point source to a mixture of Gaussians, and at fixed small disorder diffusive bounds for the disorder-averaged law~\cite{Goel2026}. In both limit laws the error tends to zero only with the disorder, so that at a fixed disorder the law at large times is not identified. If the potential changes in time as a stationary Markov process, Kang and Schenker proved convergence of the averaged position law to a heat equation~\cite{KangSchenker2009}, and De Roeck and Kupiainen proved diffusion for a particle coupled to a thermal field in dimensions at least three~\cite{DeRoeckKupiainen2013}; there the environment has its own dynamics, while in Theorems~\ref{t.main}--\ref{t.local} the same matrix acts at all times.

\emph{Random walks and homogenization.} For a classical walk in a static environment, diffusion at a fixed small disorder is a theorem. Bricmont and Kupiainen proved that small random perturbations of the simple random walk in~$d>2$ remain diffusive for almost every environment~\cite{BricmontKupiainen1991}, and Sznitman and Zeitouni proved an invariance principle for isotropic diffusions in random environment that are small perturbations of Brownian motion in~$d\geq3$~\cite{SznitmanZeitouni2004,SznitmanZeitouni2006}. For small isotropic perturbations of simple random walk in~$d\geq3$, Bolthausen and Zeitouni propagated estimates on exit distributions through infinitely many scales~\cite{BolthausenZeitouni2007}, and Baur and Bolthausen completed and extended this multiscale analysis to anisotropic walks~\cite{BaurBolthausen2015}. Our induction, in which a small error must not be multiplied, is in the spirit of these works. They start from a Markov kernel, whereas here the elliptic form must first be found in the product of two resolvents.

Once the form is found, it is homogenized with approximate correctors that depend on finitely many inputs and a two-scale expansion. Armstrong and Smart proved an algebraic rate for uniformly convex integral functionals with random coefficients~\cite{ArmstrongSmart2016}; the quantitative theory for equations with stationary coefficients of finite range of dependence is presented in the monograph of Armstrong, Kuusi and Mourrat~\cite{ArmstrongKuusiMourrat2019}. Coarse-grained coefficients are also followed from scale to scale, as a rigorous renormalization group, in~\cite{ArmstrongBouRabeeKuusi2024,ArmstrongKuusi2025}. With these coefficients, quantitative homogenization was proved for diffusions in a small random drift which is isotropic in law and need be neither divergence free nor a gradient, in~$d\geq3$~\cite{ArmstrongBouRabeeFehrmanKuusiLoher2026} and in two dimensions~\cite{ArmstrongBouRabeeKuusi2026}, where the drift has the same strength at every scale up to logarithms.

\subsection{Why a fixed number of orbitals is hard}
\label{s.hard}

For large~$M$ the product of two resolvents of~$H$ at the spectral parameters~$E\pm\ii\eta$, averaged over the orbitals of two sites, is close to the Green function of the walk~$S$ killed at a rate of order~$\eta$. This Green function spreads over the distance~$\eta^{-\nf12}$, which we call the \emph{length}. On a given cube, whose side is a fixed power of the length, we prove the comparison with high probability and with an error that is a negative power of~$M$, up to the length~$\exp(M^{0.9})$. But~$M$ is fixed while the length tends to infinity, so the comparison has to be carried through infinitely many lengths with the same~$M$. Three difficulties follow.

First, the error inherited from one length must enter the next with coefficient exactly one. Any fixed factor larger than one, applied at infinitely many lengths, would make the bound grow without limit, however small the first error is.

Second, at every large length the matrix is atypical somewhere. With probability at least~$\exp(-CM\log M)$, which does not depend on the length, all the entries of~$H$ that join a given orbital to the others are smaller than~$M^{-2}$ and its diagonal entry is within~$M^{-2}$ of the energy considered. Such an orbital is almost decoupled from its surroundings, and the resolvent is large there at spectral parameters close to this energy. A given cube of side much larger than~$\exp(CM\log M)$ contains such orbitals with high probability, larger cubes contain still stronger resonances, and no bound on the resolvent that is independent of the length holds at every site. Physicists expect such rare regions inside the metallic phase, where they produce anomalously localized states that govern the far tails of distributions~\cite{Mirlin2000}.

Third, the product of two resolvents is averaged over the orbitals of a site, while the theorem concerns every vector. For one vector~$\psi$ at a site,~$G(z)\psi$ could be concentrated on a few sites although the average over the orbitals is spread out like the Green function of the walk. The spreading has to be proved for every unit vector of~$\C^M$.

\subsection{The method}
\label{s.method}

The proof is an induction over lengths for the product of two resolvents, in which an error measured relative to the Dirichlet energy of a random walk passes from each length to the next with coefficient one. Section~\ref{s.mechanism} explains it step by step; here is the plan.

At time~$r^2t$ the amplitudes at two energies~$E_1,E_2$ carry the relative phase~$e^{-\ii r^2t(E_1-E_2)}$. The position law is therefore read from products of resolvents at two spectral parameters~$z_1=E_1+\ii\eta$ and~$z_2=E_2-\ii\eta$, where~$E_1-E_2$ and~$\eta$ are of order~$r^{-2}$. We average over the orbitals of two sites. For large~$M$, and to leading order near an energy~$E$,
\begin{equation}
	\frac1M\Tr\bigl(P_xG(z_1)P_yG(z_2)\bigr)\approx\sqrt{4-E^2}\,\Bigl(2\eta-\ii(E_1-E_2)+\sqrt{4-E^2}\,(\Id-S)\Bigr)^{-1}_{xy}\,.
	\label{e.toy}
\end{equation}
This is a multiple of the resolvent of the walk~$S$ run at rate~$\sqrt{4-E^2}$, at the frequency conjugate to the time. We show that at every length the left side is described by an elliptic form close to that of the walk, and that at fixed~$M$ the homogenized coefficients of these forms have a limit as the length tends to infinity. The same~$M$ serves all lengths for three reasons: the leading part of the evolution in the length does not increase an error measured relative to the energy of the walk; in three dimensions the remaining part is smaller by a power of the length; and what is lost when cubes are joined is summable over the lengths.

\emph{The flow.} We reveal the variance of~$H$ gradually, along a Hermitian Brownian motion, and replace the part not yet revealed by its average effect, a shift of the spectral parameter which depends on the resolvent itself. The length grows along this flow. The leading term in the evolution of the product of two resolvents is a quadratic equation which the Green function of the walk solves exactly. The other terms are smaller by a power of the length, because the walk in three dimensions is back at its starting point after~$k$ steps with probability at most~$Ck^{-\nf32}$. This has to be shown for every vector of~$\C^M$ at a site, and we follow the columns of the resolvent for all unit vectors at a site.

\emph{The coefficient one.} The Ward identity, which expresses the conservation of probability, shows that an error which is small in operator norm is amplified without bound on slowly varying functions. We therefore compare quadratic forms. The \emph{relative error} is the least~$\mathsf e$ for which the form obtained from~$H$ and the form of the walk differ by at most~$\mathsf e$ times the latter. The quadratic equation acts on both forms through the same scalar function, which is operator monotone and concave on~$[0,\infty)$ and vanishes at zero, and such a function does not increase a relative error.

\emph{Infinitely many lengths.} The estimates at one length fail with a probability that is a negative power of the length, so they cannot hold everywhere at once. We use them as the step of an induction over the lengths~$J_0\coloneqq\exp(M^{0.9})$ and~$J_{j+1}\coloneqq J_j^B$, with~$B$ large and fixed, on cubes whose side is a power of the length. On a subcube where the matrix is atypical we change it on a set of sites whose number is at most a power of~$J_j$, follow the changed matrix from~$J_j$ to~$J_{j+1}$, and undo the change by the resolvent identity. This costs the norm of the original resolvent at the changed sites, which must not exceed a small power of the length. We bound it by counting: near each site the imaginary part of the resolvent has more than~$M$ eigenvalues that are not small, and the~$M$ Gaussian columns which join the site to its neighbors are unlikely to avoid them all.

To pass from the subcubes to the cube one would cut a test function into pieces, but cutting a function of slope~$p$ changes its energy by a comparable amount, however large the pieces are. We first fold the function into a triangular wave, which has the same slopes up to sign and a small amplitude, and can be cut at little cost. This adds a power of~$1/\log J_{j+1}$ to the relative error and does not multiply it: if~$\mathsf e_j$ bounds the relative error at~$J_j$, then
\begin{equation*}
	\mathsf e_{j+1}\leq\mathsf e_j+C(\log J_{j+1})^{-0.47}\,.
\end{equation*}
Since~$\log J_j=B^jM^{0.9}$ grows geometrically, the added errors have a sum bounded by a negative power of~$M$.

\emph{The diffusion matrix.} At the length~$J$ the form obtained from~$H$ is random, and up to a small error it depends only on the entries of~$H$ and the conductances within a distance that is a power of~$J$. On larger scales it homogenizes: there are a deterministic matrix~$a_J(E)$ and a number~$\rho_J(E)$. Two successive lengths describe the same product of resolvents at a common scale, so that their coefficients differ by at most a negative power of the smaller length. Hence~$a_J(E)$ and~$\rho_J(E)$ converge as~$J\to\infty$ at fixed~$M$, to~$a_M(E)$ and~$\rho_M(E)$, and
\begin{equation*}
	\DM(E)=\sqrt{4-E^2}\,\frac{a_M(E)}{\rho_M(E)}\,.
\end{equation*}
The number~$\rho_M(E)$ is the density of states of~$H$ at~$E$ divided by that of the semicircle law, so that this has the form of an Einstein relation. The induction over lengths holds for every fixed field~$\mathbf c$ satisfying~\ref{a.C3}, and~\ref{a.C1} and~\ref{a.C2} are used only for the homogenization and the identification of its coefficients.

\emph{From resolvents to states.} Fourier inversion in~$E_1-E_2$ gives the position law at fixed times. The changes of the resolvent from one length to the next can be summed down to the real axis, so that the boundary values~$G(E+\ii0)$ exist and the spectrum in~$I$ is absolutely continuous. The blocks of~$\Im G(E+\ii0)$ between distant sites are small and those on the diagonal are not, which gives the infinite multiplicity.

\smallskip

As far as we know, the following steps are new: the gluing of cubes with coefficient one, the lower bound on the number of eigenvalues, the elliptic operator built from the form, with the identification of its homogenized coefficients through two successive lengths, and the passage from the average over the orbitals to every state. The other tools come from recent work on band matrices and on the Anderson model at weak disorder, and Section~\ref{ss.sources} gives their sources. In the work on band matrices the width grows with the volume, every entry of the resolvent is controlled, and the flow leads to a hierarchy of equations for longer and longer products of resolvents~\cite{YauYin2025,DubovaYangYauYin2025}. Here no bound independent of the length holds at every site, so we compare quadratic forms instead of entries, and we need no such hierarchy.

\smallskip

Section~\ref{s.mechanism} explains the mechanism of the proof. Section~\ref{s.principal} states the principal estimates and the induction hypothesis, and Section~\ref{s.deduction} deduces Theorems~\ref{t.main}--\ref{t.local} from them. Part~\ref{part.II} proves the principal estimates: Sections~\ref{s.M1}--\ref{s.M9} the induction over lengths, Sections~\ref{s.M10}--\ref{s.M12} the boundary values of the resolvent and the diffusion matrix, and Sections~\ref{s.M13}--\ref{s.M16} the passage from the two-resolvent matrix to states.

\subsection{Use of AI}
\label{s.ai}

The proof was developed, and this paper was written, by AI agents. Every statement and every proof was checked by agents other than those which wrote it. Theorems~\ref{t.main}, \ref{t.random} and~\ref{t.local}, with everything they use, have been proved in Lean from the standard library Mathlib. The Lean code was also written by AI agents. It is available at
\begin{center}
\url{https://github.com/scottnarmstrong/quantum-diffusion}\,.
\end{center}
\section{The mechanism}
\label{s.mechanism}

This section explains the proof in a simplified setting, in which random quantities are replaced by their leading order. The Ward identity, the solution of the deterministic flow and its action on the relative error, the passage to time one and the identity~\eqref{e.heat} are exact. The comparisons with the walk and the sizes of the noise are heuristic, and Part~\ref{part.II} supplies the estimates. The three difficulties of Section~\ref{s.hard} are met in Sections~\ref{ss.ward} and~\ref{ss.gluing} (the coefficient one), Section~\ref{ss.rare} (rare regions) and Sections~\ref{ss.gain} and~\ref{ss.motion} (every direction). The constants~$C,c\in(0,\infty)$ may change from line to line and do not depend on~$M$. A number in a formula between matrices stands for that multiple of the identity.

\subsection{Two resolvents and a walk}
\label{ss.walk}

Let~$\psi$ be a unit vector supported at the site~$y$ and let~$G(z)=(H-z)^{-1}$. Plancherel's identity in time gives, for every~$\eta>0$,
\begin{equation*}
\int_0^\infty e^{-2\eta t}\,\bigl\lVert P_xe^{-\ii tH}\psi\bigr\rVert^2\,dt=\frac1{2\pi}\int_\R\bigl\lVert P_xG(E+\ii\eta)\psi\bigr\rVert^2\,dE\,.
\end{equation*}
The position at times of order~$\eta^{-1}$ is thus encoded in the squared blocks of the resolvent at height~$\eta$. Averaging over the orbitals at~$y$ leads to the \emph{two-resolvent matrix}, which acts on functions of the sites:
\begin{equation*}
X(z_1,z_2)_{xy}=\frac1M\Tr\bigl(P_xG(z_1)P_yG(z_2)\bigr)\,.
\end{equation*}
For~$z_2=\bar z_1$ the entry is~$M^{-1}\lVert G_{xy}(z_1)\rVert_{\rm HS}^2\geq0$, where~$G_{xy}\coloneqq P_xGP_y$ and~$\lVert\cdot\rVert_{\rm HS}$ is the Hilbert--Schmidt norm.

For large~$M$ the diagonal blocks~$G_{xx}$ are close to a multiple of the identity. Remove an orbital~$a$ at~$x$, let~$u_a$ be the column of entries that join it to the other orbitals, and let~$G^{(a)}$ be the resolvent of the remaining matrix, which is independent of~$u_a$ given the conductances. By the Schur complement formula,
\begin{equation*}
G_{aa}=\bigl(H_{aa}-z-u_a^*G^{(a)}u_a\bigr)^{-1}\,.
\end{equation*}
The quadratic form is close to its conditional mean, which is close to~$(Sg)_x$ with~$g_x\coloneqq M^{-1}\Tr G_{xx}$. Hence~$g$ is close to~$-(z+Sg)^{-1}$.

Since the rows of~$S$ sum to one, this equation is solved by the constant~$\msc(z)$, the Stieltjes transform of the semicircle law:~$\msc+1/\msc=-z$ and~$\Im\msc>0$ for~$\Im z>0$. In the bulk,~$\lvert\msc(E+\ii0)\rvert=1$ and~$v_*(E)\coloneqq\Im\msc(E+\ii0)=\sqrt{4-E^2}/2$.

The same reasoning along a column gives a factor~$\msc(z_1)\msc(z_2)$ and a transition probability of the walk for every step, so that, heuristically,
\begin{equation}
\label{e.walk}
X(z_1,z_2)\approx\Bigl(\frac1{\msc(z_1)\msc(z_2)}-S\Bigr)^{-1}=\Bigl(1-S+\frac{z_1-z_2}{\msc(z_1)-\msc(z_2)}\Bigr)^{-1}.
\end{equation}
The equality is exact. For~$z_2=\bar z_1$ the last term is~$\Im z_1/\Im\msc(z_1)>0$, and the right side is the Green function of the walk killed at this rate, which spreads a source over the distance~$r$ if~$\Im z_1=r^{-2}$. For~$z_1,z_2$ near~$E$ in opposite half-planes the rate is asymptotic to~$\Delta/v_*$, where~$\Delta\coloneqq(z_1-z_2)/(2\ii)$.

The theorems concern a fixed~$M$, and a particle that returns to a site meets the same matrix entries again. Nothing forces~$X$ to be the Green function of the walk at large distances, and the proof does not show that it is. It shows that~$X$ is described at every length by an elliptic form whose coefficients are within a negative power of~$M$ of those of the walk, and that on large scales this form has deterministic constant coefficients. Erd\H os, Knowles, Yau and Yin computed the diffusion profile of the squared Green function, with its diffusion constant, for band matrices of width growing with the volume~\cite{ErdosKnowlesYauYin2013}.

\subsection{The flow}
\label{ss.flow}

We reach long distances gradually, and on cubes, because the estimates hold with a probability that depends on the volume. On a cube~$\Lambda$, with the walk~$S$ reflected at the faces as in Section~\ref{ss.setting}, let~$H^\Lambda_s$,~$0\leq s\leq1$, be a Hermitian Brownian motion whose entries have the variances~$sS_{xy}/M$, driven by the same paths as the motion on the lattice. The fraction~$\tau\coloneqq1-s$ of the variance is not yet revealed, and we replace it by its average effect, a shift that depends on the resolvent itself:
\begin{equation}
\label{e.shifted}
\left\{
\begin{aligned}
&G_s(z)\coloneqq\bigl(H^\Lambda_s-z-\tau\diag(Sg)\bigr)^{-1}\,,\qquad g_x\coloneqq\frac1M\Tr\bigl(G_s(z)\bigr)_{xx}\,,\\
&X_s(z_1,z_2)_{xy}\coloneqq\frac1M\Tr\bigl(P_xG_s(z_1)P_yG_s(z_2)\bigr)\,.
\end{aligned}
\right.
\end{equation}
Here~$\diag(Sg)$ multiplies the fiber at~$x$ by~$(Sg)_x$. For~$\Im z>0$ the first line has a unique solution with~$\Im g\geq0$. At~$s=0$ it is~$\msc(z)\Id$, and at~$s=1$ the shift is gone.

The shift is chosen so that the leading terms cancel in It\^o's formula: the covariance of the increments gives~$dH^\Lambda_s\,G_s\,dH^\Lambda_s=\diag(Sg)\,ds$, which the derivative of~$\tau$ removes. When one increment falls on each resolvent in~$X_s$, the covariance produces the drift~$X_sSX_s\,ds$; the remaining terms are the noise of Section~\ref{ss.gain}. Keeping the drift gives the \emph{deterministic continuation}
\begin{equation}
\label{e.flow}
\frac{d}{ds}X_s=X_sSX_s\,,\qquad\mbox{so that}\quad X_{s'}=\bigl(1-(s'-s)X_sS\bigr)^{-1}X_s
\end{equation}
for~$s'\geq s$ as long as the inverse exists. Where~$X_s$ is invertible, this says that~$X_s^{-1}+sS$ is constant. Starting from~$X_0=\msc(z_1)\msc(z_2)\Id$ gives the matrix of the walk,~$K_s(z_1,z_2)\coloneqq(1/(\msc(z_1)\msc(z_2))-sS)^{-1}$.

At~$E\pm\ii0$ the matrix of the walk is~$\sum_{k\geq0}s^kS^k$: the walk survives each step with probability~$s$, takes about~$\tau^{-1}$ steps and travels the distance~$J=\tau^{-\nf12}$. At the time~$s_J\coloneqq1-J^{-2}$ the resolvent therefore sees the disorder up to the length~$J$, and the flow in~$s$ is a flow in the length.

\subsection{Conservation of probability and the coefficient one}
\label{ss.ward}

Let~$z=E+\ii\eta$ with~$\eta\geq0$ (if~$\eta=0$, boundary values on the positive branch of Section~\ref{ss.setting}, where it exists),~$X^+\coloneqq X_s(z,\bar z)$ and~$v\coloneqq\Im g(z)$. Since~$\Im G_s=G_s\diag(\eta+\tau Sv)G_s^*=G_s^*\diag(\eta+\tau Sv)G_s$, the diagonal blocks give the exact \emph{Ward identity}
\begin{equation}
\label{e.conservation}
v=X^+(\eta+\tau Sv)\qqand v=(X^+)^{\mathrm t}(\eta+\tau Sv)\,,
\end{equation}
which expresses the conservation of probability.

The identity shows how~$\tau$ and~$\eta$ are traded: the term~$\tau Sv$ contributed by the shift plays the role of~$\eta$. At a real energy and~$s<1$ it keeps the shifted resolvent finite. For~$\eta>0$ the two add up, the resolvent sees the length~$(\tau+\eta)^{-\nf12}$, and for the walk the columns of~$K_s(z,\bar z)$ sum to~$(\tau+\eta/\Im\msc(z))^{-1}$.

At~$\eta=0$ the identity fixes a weighted sum of each column of~$X^+$, of order~$\tau^{-1}=J^2$ if~$v$ is bounded above and below. It does not say where this sum sits, and this is what the proof has to find out. It also shows how the error must be measured. The matrix~$1-\tau X^+S$, whose inverse gives the continuation to time one by~\eqref{e.flow} when~$\eta>0$, vanishes on~$v$ at~$\eta=0$. An error in~$X^+$ that is small in operator norm is therefore amplified without bound on slowly varying functions; it must be small relative to an energy. We pass from~$X^+$ to
\begin{equation}
\label{e.transform}
\mathcal F\coloneqq1-\bigl(1+\tau X^+(1-S)\bigr)^{-1}\tau X^+\,,\qquad\T\coloneqq1+\diag\Bigl(\frac v{v_*}-1\Bigr)\mathcal Q\,,\qquad\mathcal C\coloneqq\T^{\mathrm t}\mathcal F\T\,,
\end{equation}
where~$\mathcal Q$ averages over the cells of a grid of side about~$J^{0.6}$. The matrix~$\mathcal F$ is chosen so that, where the inverses exist,
\begin{equation}
\label{e.timeone}
\tau^{-1}\bigl(\mathcal F^{-1}-1\bigr)=\bigl(1-\tau X^+S\bigr)^{-1}X^+
\end{equation}
is the continuation of~$X^+$ to time one.

For the walk at a real energy,~$\mathcal F=(1-S)(1-S+\tau)^{-1}$. On functions that vary on lengths beyond~$J$ this is close to the Dirichlet form~$\tau^{-1}(1-S)$, and on rapidly varying functions it is close to the identity. For~$H$, at a real energy,~$\mathcal Fv=\mathcal F^{\mathrm t}v=0$ by~\eqref{e.conservation} and~$\T1=v/v_*$, so the rows and columns of~$\mathcal C$ sum to zero, as those of~$1-S$ do.

The cells are needed because~$v$ is close to~$v_*$ only in mean square on a cell, not at every site (Section~\ref{ss.rare}). The reference is the energy of the walk after the same change of variables,
\begin{equation}
\label{e.energy}
f^{\mathrm t}\,\mathcal U f\coloneqq\min_w\Bigl\{\lVert\T(f-w)\rVert^2+\tau^{-1}w^{\mathrm t}(1-S)w\Bigr\}\,,
\end{equation}
and the \emph{relative error} at the length~$J$ is the smallest~$\mathsf e$ with~$\lvert f^{\mathrm t}(\mathcal C-\mathcal U)w\rvert\leq\mathsf e\,(f^{\mathrm t}\mathcal Uf)^{\nf12}(w^{\mathrm t}\mathcal Uw)^{\nf12}$ for all real~$f,w$.

\emph{The exact flow~\eqref{e.flow} does not increase the relative error, and this is why the coefficient is one.} Let~$s<s'<1$ and~$\tau'=1-s'$. The flow does not change the continuation to time one, so by~\eqref{e.timeone} it multiplies~$\mathcal F^{-1}-1$ by~$\tau'/\tau$. With~$\T$ fixed it therefore acts through a scalar function; at~$\eta=0$, where~$\mathcal F$ is singular, the same formula follows by multiplying out the factors:
\begin{equation*}
\mathcal F\longmapsto\phi(\mathcal F)\,,\qquad\phi(\lambda)\coloneqq\frac{\tau\lambda}{\tau'+(\tau-\tau')\lambda}\,,
\end{equation*}
and the same function maps the reference form~$\T^{-\mathrm t}\mathcal U\T^{-1}=k(k+\tau)^{-1}$,~$k\coloneqq\T^{-\mathrm t}(1-S)\T^{-1}$, to~$k(k+\tau')^{-1}$.

The function~$\phi$ is operator monotone and concave on~$[0,\infty)$ with~$\phi(0)=0$. Hence if a symmetric~$\mathcal F$ lies between~$(1\mp\mathsf e)\mathcal F_*$ for some~$\mathcal F_*\succeq0$ and~$\mathsf e\in[0,1]$, then~$\phi(\mathcal F)$ lies between~$(1\mp\mathsf e)\phi(\mathcal F_*)$. The relative error passes through the flow with coefficient one.

This meets the first difficulty of Section~\ref{s.hard} on one cube, and Section~\ref{ss.gluing} keeps the coefficient one when cubes are joined. The matrix~$\mathcal F$ is not symmetric, and Part~\ref{part.II} proves the statement without symmetry. The motion of~$v$, and hence of~$\T$, belongs to the noise.

\subsection{The power gained in three dimensions}
\label{ss.gain}

The noise omitted from~\eqref{e.flow} is governed by the squares of the entries of~$X^+$, not by their sums. For the walk at the length~$J$, with~$K^+=K_{s_J}(E+\ii0,E-\ii0)$ on a cube of side~$n\geq J$,
\begin{equation}
\label{e.column}
\sum_xK^+_{xy}=J^2\qqand\sum_x(K^+_{xy})^2=\sum_{k\geq0}(k+1)s_J^k(S^k)_{yy}\leq CJ\,,
\end{equation}
since the walk is at~$y$ after~$k\geq1$ steps with probability at most~$C(k^{-\nf32}+n^{-3})$. The column sum~$J^2$ is spread over about~$J^3$ sites. The leading terms of the quadratic variation suggest that, while the length doubles, the square of the relative error grows by a random amount of order~$J^{-2}\sum_x(K^+_{xy})^2\leq CJ^{-1}$. In dimension two the same computation gives a quantity of order one, and nothing is gained.

The martingale part of~$dX_s$ contains products of three resolvents. We write no equations for such products; their blocks are bounded through the columns~$G_s\psi$ and~$G_s^*\psi$ of the vectors~$\psi$ at a site, by the Cauchy--Schwarz inequality and the Ward identity. An average over orbitals could hide a vector~$\psi$ whose column sits on a few sites; this is the third difficulty of Section~\ref{s.hard}. For every unit vector~$\psi$ supported at a site, the proof therefore follows the fourth power sum of its column. With~$h=(\tau+\eta)^{-\nf12}$, and with~$s_J$ the time at which the flow starts, the test is
\begin{equation}
\label{e.fourth}
\sum_x\lVert P_xG_s(z)\psi\rVert^4\leq Ch\,\bigl\langle\psi,\Im G_{s_J}(z)\psi\bigr\rangle^2\,.
\end{equation}
The same test is made with~$G_s^*$ in place of~$G_s$ on the left. In both, a small multiple of~$\lVert\psi\rVert^2$ is added to the inner product on the right, and for~$h$ close to~$J$ the constant is replaced by a small power of~$J$. Spatial moments of the columns are tested in the same way. Divided by a function of the length that grows slightly faster than its bound, each tested quantity acquires a negative drift. The flow is stopped when a test fails, and this has small probability.

If the estimates listed in Section~\ref{ss.hypothesis} hold at the length~$J$, then with high probability the flow adds at most~$CJ^{-0.1}$ to the relative error at a real energy, up to the side of the cube. The distances from the walk at complex parameters have their own bounds.

\subsection{Infinitely many lengths}
\label{ss.lengths}

The estimates of Section~\ref{ss.gain} start from estimates at the length~$J$. Given these, they fail with a probability which is exponentially small in a power of~$J$; but on a cube whose side is a power of~$J$ the estimates at~$J$ are themselves known only outside an event whose probability is a negative power of the side. They cannot be continued from one length to all lengths at once. We use them as the step of an induction over the lengths
\begin{equation*}
J_0\coloneqq\exp(M^{0.9})\,,\qquad J_{j+1}\coloneqq J_j^B\,,
\end{equation*}
with a large constant~$B$. On cubes of side at most~$J_0^{B^3}$ the logarithm of the side is at most~$M^{0.95}$, so bounds that fail at a site with probability~$e^{-cM}$ hold at all sites at once, and the flow started at~$s=0$ gives the estimates at~$J_0$ with an error that is a negative power of~$M$. This requires~$M$ to be very large: the cubes of the induction have side at least~$J_j^{90}$, so that~$B^3\geq90$, and already~$90M^{0.9}\leq M^{0.95}$ means~$M\geq90^{20}>10^{39}$. If~$\mathsf e_j$ bounds the relative error at~$J_j$, the step gives
\begin{equation}
\label{e.step}
\mathsf e_{j+1}\leq\mathsf e_j+C\bigl((\log J_{j+1})^{-0.47}+J_{j+1}^{-\gamma}\bigr)
\end{equation}
with a small~$\gamma>0$; the flow of Section~\ref{ss.gain} contributes~$CJ_j^{-0.1}\leq CJ_{j+1}^{-\gamma}$.

The logarithmic term comes from Section~\ref{ss.gluing}. Such terms are summable because~$\log J_j$ grows geometrically, which is why we take each length to be a fixed power of the preceding one: since~$\log J_i=B^iM^{0.9}$,
\begin{equation*}
\sum_{i\geq1}(\log J_i)^{-0.47}=\frac{M^{-0.423}}{B^{0.47}-1}\,,
\end{equation*}
and one large value of~$M$ serves all lengths. The coefficient of~$\mathsf e_j$ is one. With a factor~$1+\varepsilon>1$ in its place the iterated bound would be at least~$(1+\varepsilon)^j\mathsf e_0$, which tends to infinity with~$j$ at fixed~$M$.

\subsection{Rare regions, changed sites and the count}
\label{ss.rare}

The second difficulty of Section~\ref{s.hard} is that the matrix is atypical somewhere at every large scale. A cube of side~$n$ contains, with probability at least~$1-\exp(-cn^3e^{-CM\log M})$, an orbital whose couplings are all below~$M^{-2}$ and whose diagonal entry is close to~$E$. With~$b$ its basis vector and~$\varepsilon\coloneqq\lVert(H-E)b\rVert$, Jensen's inequality gives~$\Im\langle b,G(E+\ii\varepsilon)b\rangle\geq1/(2\varepsilon)$. No bound on the blocks of the resolvent that is independent of the length holds at every site of a large cube.

The step to~$J_{j+1}$ needs the estimates at~$J_j$ on all the subcubes of a much larger cube, and a union bound does not give back the same power. We change the matrix instead. It suffices that the estimates at~$J_j$, with a small margin, hold on a subcube with probability greater than~$\nf14$. The Gaussian isoperimetric inequality then shows that, outside probability~$J_{j+1}^{-D}$, the matrix is at Hilbert--Schmidt distance~$C(D)(M^{-1}\log J_{j+1})^{\nf12}$ from one that satisfies them. A row of the difference has at most seven nonzero blocks, so the blocks below a fixed fraction of the margin can be discarded; the number of the others is at most the squared distance divided by the square of this threshold. This gives a matrix~$V$ on a set~$A$ of at most a power of~$J_j$ sites such that~$H^\Lambda_s-V$ satisfies the estimates.

We add the later increments to~$H^\Lambda_s-V$, apply the preceding subsections to its resolvent~$\tilde G$, and undo the change at~$J_{j+1}$. Let~$G$ be the resolvent of the original matrix with the shift of~$\tilde G$. Then~$G=\tilde G-\tilde G(V-VG_{AA}V)\tilde G$, and the correction is small once~$\lVert G_{AA}\rVert$ is at most a small power of~$J_{j+1}$. The stability of the equation for the shift then gives the resolvent with the shift of the original matrix itself.

A resonance of a fixed strength has a probability which does not depend on the length, and this is why no bound independent of the length holds at every site. A block of the resolvent larger than a small power of~$J_{j+1}$ is much rarer: for every~$D$, if~$M$ is large, its probability at a given site is at most~$J_{j+1}^{-D}$, as the step requires. We prove this first for the resolvent~$G^0$ of the original matrix at a deterministic scalar parameter, and then compare with the shift of~$\tilde G$.

The orbitals at~$x$ are joined to their neighbors by an~$M$-column Gaussian matrix~$W$. Since the parameter is deterministic,~$W$ is, given the conductances, independent of the resolvent~$G^{(x)}$ of the matrix without~$x$, and by the Schur complement formula~$-\Im(G^0_{xx})^{-1}\succeq W^*(\Im G^{(x)})W$. Suppose that~$\Im G^{(x)}$, compressed to the neighbors of~$x$, has at least~$(1+c)M$ eigenvalues above~$J_{j+1}^{-\nu}$. Then~$\lVert G^0_{xx}\rVert\leq J_{j+1}^{C\nu}$ outside conditional probability~$J_{j+1}^{-cM}$, because a Gaussian matrix with~$M$ columns and~$(1+c)M$ rows is rarely close to singular.

These eigenvalues come from the \emph{count}: outside probability~$J_{j+1}^{-D}$, the compression of~$\Im G^0$ to the orbitals of a bounded number of sites, within a small multiple of~$\log J_{j+1}/\log M$ of~$x$, has at least~$3M$ eigenvalues above a small negative power of~$J_{j+1}$. It is proved by contradiction. In a box the trace of the imaginary part of the resolvent, a local density of states, is bounded below. Suppose the count failed with a probability~$e^{-\Theta}$ larger than allowed, and condition the Brownian motion on the failure. The conditioned law has relative entropy~$\Theta$, so by Girsanov's theorem it adds a drift whose squared Hilbert--Schmidt norm, integrated in time, has mean at most~$2\Theta/M$. Over each of a sequence of time intervals the drift splits into a part which is small between resolvents and a part of small rank, and together they move too few eigenvalues to destroy the trace of a whole box.

Gaussian minors then carry the count from the box to the sites near~$x$, and from these to three neighbors of~$x$: a path of orbitals gives a nonzero monomial in a minor, and a polynomial in Gaussian variables is rarely much smaller than its coefficients. At least~$(2+c)M$ eigenvalues arrive there, above a smaller threshold, and deleting~$x$ removes at most~$M$ of them.

\subsection{Gluing with alternating slopes}
\label{ss.gluing}

We have the relative error on subcubes and need it on the full cube with coefficient one. A slowly varying~$f$ is nearly affine, with a slope~$p$, on a region of size~$a\gg J$, and by~\eqref{e.energy} its energy density is about~$J^2\lvert p\rvert^2$. For a cutoff~$\zeta$ varying on the length~$a$, the second term in~$\nabla(\zeta\,p\cdot x)=\zeta p+(p\cdot x)\nabla\zeta$ is as large as the first, however large~$a$ is. Cutting changes the energy by an amount comparable to the energy, which~\eqref{e.step} does not allow.

A quadratic form does not see the sign of a slope. We replace~$p\cdot x$ by a triangular wave~$\sigma$ in the direction of~$p$, with slopes~$\pm p$ in alternation and~$N$ periods over the length~$a$. Then~$\lvert\sigma\rvert\leq\lvert p\rvert a/N$, and away from the turns
\begin{equation*}
\bigl\lvert\nabla(\zeta\sigma)\mp\zeta p\bigr\rvert=\lvert\sigma\nabla\zeta\rvert\leq CN^{-1}\lvert p\rvert\,.
\end{equation*}
In this simplified picture, for cutoffs with~$\sum_i\zeta_i^2=1$, the energies of the pieces add up to the energy of~$f$ with an error of order~$1/N$ away from the turns. The rapidly varying part of~$f$ is multiplied by the sign of the slope, which does not change its energy away from the turns, and an average over the phase makes the turns negligible.

In the proof the minimizer~$w$ in~\eqref{e.energy} is cut and folded in this way, and the difference~$f-w$ is treated like the rapidly varying part. For~$\mathcal C$ one uses that its entries decay beyond~$J$ and that its rows and columns sum to zero. After averaging over the phase, the decay shows that the form of the folded function is the sum of the forms of its pieces, up to a small error, and trial functions in~\eqref{e.energy} bound the sum of the reference energies from above. The separation into slow and rapid parts discards a band of intermediate frequencies, whose ends differ by a power of a large number~$q$; among about~$\log J/\log q$ disjoint bands there is one with little energy. With~$q=(\log J)^{12}$ and waves with about~$q^{\nf13}$ periods, smoothed at the turns, the relative error on the cube is at most the largest one on the subcubes plus~$C(q^{-\nf13}+(\log q/\log J)^{\nf12})\leq C(\log J)^{-0.47}$, the logarithmic term in~\eqref{e.step}.

This applies to the symmetric part of~$\mathcal C$. Complex conjugation of the Gaussian entries preserves their law and transposes~$X^+$ and~$\mathcal C$, while~$v$ and the grid do not change. On an event invariant under conjugation the antisymmetric part therefore has mean zero, and its fluctuations are small because resampling the entries in one region changes~$\mathcal C$ only near that region.

\subsection{One matrix at two lengths}
\label{ss.coefficients}

At the length~$J=J_j$ the form~$\mathcal C$ is random. Sliding averages, symmetrization and restriction to cubes whose side is a large power of~$J$ turn it into a stationary, uniformly elliptic operator on edge and site fields. Its range is slightly larger than~$J$, and it depends on the matrix entries and the conductances within a distance that is a larger power of~$J$, so that by~\ref{a.C2} it has a finite range of dependence. On larger scales it homogenizes. We prove this with approximate correctors that depend on finitely many inputs, whose residuals have small averages over large cells by~\ref{a.C2}, and a two-scale expansion. The result is a deterministic positive matrix~$a_J(E)$ and a deterministic~$\rho_J(E)>0$, the mean of a local average of~$\Im g/v_*$, taken at a small height above~$E$ and clipped to a fixed interval.

The form lives at the time~$s_J$; the theorems concern time one. Where~$\mathcal F$ is invertible, the continuation of~$X_{s_J}$ to time one is~$\tau^{-1}(\mathcal F^{-1}-1)$ by~\eqref{e.timeone}, the Green function of the form. At a real energy~$\mathcal F$ vanishes on~$v$, and there is no such inverse. For~$z_1=E_1+\ii\eta$ and~$z_2=E_2-\ii\eta$ near~$E$ the trade of Section~\ref{ss.ward} gives the form a mass: after the change of variables,~$\mathcal C$ is, up to a small error, the real form at~$E$ plus a diagonal term with the factor~$\Delta/(\Delta+\tau v_*)$.

The noise from~$s_J$ to time one changes~$X_1$ by at most~$CJ^{-0.1}/\eta$ in norm, which is small against its size~$r^2$ when~$\eta$ is of order~$r^{-2}$.

Hence, for~$z_1,z_2$ at distance of order~$r^{-2}$ from~$E$ and~$J^{200}\leq r\leq J^{200B}$, the matrix~$X_1$ acts on functions of~$x/r$ as the Fourier multiplier
\begin{equation}
\label{e.multiplier}
r^{-2}X_1(z_1,z_2)\approx\frac{\rho_J^2}{\xi\cdot a_J\xi+\rho_Jr^2\Delta/v_*}\,,\qquad\xi\in\R^3\,.
\end{equation}
For the walk~$\rho_J=1$ and~$a_J=\ahom$, its homogenized matrix; in general they differ from these values by at most~$CM^{-0.38}$. This bound holds at every length, but it gives no limit as~$J\to\infty$ at fixed~$M$.

The limit comes from the left side of~\eqref{e.multiplier}, which does not depend on~$J$. At the scale~$r=J_j^{200B}=J_{j+1}^{200}$ the coefficients of~$J_j$ and of~$J_{j+1}$ describe the same matrix~$X_1$.

The multiplier determines the coefficients: at~$\xi=0$ and~$r^2\Delta=1$ its value is~$\rho_Jv_*$, and the increment of its reciprocal from~$0$ to~$\xi$ is~$\xi\cdot a_J\xi/\rho_J^2$. Wave packets near the frequencies~$0$,~$e_i$ and~$e_i+e_k$ recover~$\rho_J$ and~$a_J$, and hence
\begin{equation}
\label{e.twolengths}
\lVert a_{J_{j+1}}-a_{J_j}\rVert+\lvert\rho_{J_{j+1}}-\rho_{J_j}\rvert\leq CJ_j^{-c}\,.
\end{equation}

The coefficients therefore converge to limits~$a_M(E)$ and~$\rho_M(E)$, and the diffusion matrix at the given~$M$ is
\begin{equation}
\label{e.DM}
\DM(E)=\frac{2v_*(E)}{\rho_M(E)}\,a_M(E)\,.
\end{equation}
It is within~$CM^{-0.38}$ of~$2v_*(E)\ahom$, the diffusion matrix of the walk which makes~$2v_*(E)$ steps per unit of time; Theorems~\ref{t.main} and~\ref{t.random} state the rounder bound~$M^{-\nf13}$. In the setting of Theorem~\ref{t.main} it is a multiple~$d_M(E)$ of the identity by symmetry.

At time one the Ward identity needs no walk:~$G_1G_1^*=\Im G_1/\eta$ at~$z=E+\ii\eta$, so the column~$y$ of~$X_1(z,\bar z)$ sums to~$\Im g_y(z)/\eta$. At~$\xi=0$ and~$\Delta=\eta=r^{-2}$ the multiplier has the value~$\rho_Jv_*/\eta$ on the original scale. This suggests that~$\rho_M(E)v_*(E)$ is the mean of~$\Im g(E+\ii0)$, but~\eqref{e.multiplier} holds only for pairings with compactly supported functions of~$x/r$ and does not give full column sums. Sections~\ref{s.M10} and~\ref{s.M12} prove the identity by comparing the local average in the definition of~$\rho_J$ directly with the boundary values. This mean is~$\pi$ times the density of states of~$H$ at~$E$, while~$v_*(E)/\pi$ is that of the semicircle law. Thus~$\rho_M$ is the density of states relative to the semicircle law, and~\eqref{e.DM} has the form of an Einstein relation: the diffusion matrix times the density of states is~$2v_*^2a_M/\pi$, which is determined by the form.

\subsection{Two energies and the motion}
\label{ss.motion}

The motion is recovered by Fourier inversion in the difference of two energies. Let~$F\in C^\infty_c((-2,2))$ be real, let~$\mathsf m_q$ multiply the fiber at the site~$u$ by~$e^{\ii q\cdot u/r}$, and let~$\eta$ be small compared with~$r^{-2}$. The Poisson formula~$F(H)e^{-\ii r^2tH}\approx\pi^{-1}\int_\R F(\lambda)e^{-\ii r^2t\lambda}\,\Im G(\lambda+\ii\eta)\,d\lambda$ gives, at each fixed time~$t$,
\begin{equation*}
F(H)e^{\ii r^2tH}\mathsf m_qe^{-\ii r^2tH}F(H)\approx\frac1{\pi^2}\iint F(\lambda_1)F(\lambda_2)\,e^{\ii r^2t(\lambda_1-\lambda_2)}\,\Im G(\lambda_1+\ii\eta)\,\mathsf m_q\,\Im G(\lambda_2+\ii\eta)\,d\lambda_1\,d\lambda_2\,.
\end{equation*}
No average over~$t$ is taken. Each product of two imaginary parts is a combination of four products of two resolvents. If~$F$ is supported in a window slightly wider than~$r^{-2}$, the two products with both parameters in the same half-plane are negligible, and the other two are described by the multiplier~\eqref{e.multiplier}. A fixed~$F$ is an average of such filters.

For~$z_1=E_1+\ii\eta$ and~$z_2=E_2-\ii\eta$ we have~$2\Delta=2\eta-\ii(E_1-E_2)$, and the limiting multiplier on the original scale is
\begin{equation}
\label{e.heat}
\frac{\rho_Mv_*}{\Delta+\frac12\,\xi\cdot\DM(E)\xi}=2\rho_Mv_*\int_0^\infty e^{-2\eta t}\,e^{\ii(E_1-E_2)t}\,e^{-t\,\xi\cdot\DM(E)\xi}\,dt\,.
\end{equation}
The last factor is the characteristic function of~$\Nlaw(0,2t\DM(E))$, and~$e^{\ii(E_1-E_2)t}$ removes the phase that the evolution gives to the product of the components at~$E_1$ and~$E_2$. Thus~\eqref{e.heat} is the Laplace--Fourier transform of a heat flow with covariance~$2t\DM(E)$. In a window slightly wider than~$r^{-2}$ the matrix~$\DM$ is constant in the limit. Each energy diffuses by itself, and the limit law of the position for the state~$\psi$ is the mixture of~$\Nlaw(0,2\lvert t\rvert\DM(E))$ with the weights~$\mu_\psi(dE)$.

Two points complete the answer to the third difficulty of Section~\ref{s.hard}. First,~$X_1$ averages over orbitals, while the theorems concern one vector chosen after~$H$. A vector~$\psi$ at a site is followed by its own column~$G_s\psi$, and the test~\eqref{e.fourth} for every~$\psi$ keeps the noise small in every direction. The result is~\eqref{e.heat} with~$\rho_Mv_*$ replaced by~$\langle\psi,\Im G(E+\ii0)\psi\rangle$, which is~$\pi$ times the density of~$\mu_\psi$ at~$E$.

Second, this density must exist. By the trade of Section~\ref{ss.ward},~$G(E+\ii\eta)$ for~$J_j^{-12B}\leq\eta\leq J_j^{-12}$ is compared with the shifted resolvent at~$E$ and the length~$J_j$. The changes of each block over these heights are at most~$CJ_j^{-\nf14}$ with high probability and can be summed over~$j$ down to the real axis. There the blocks of~$\Im G(E+\ii0)$ between distant sites are small and the diagonal ones are bounded below, so~$\Im G(E+\ii0)$ is positive definite on the orbitals of~$k$ sites chosen far enough apart. The spectrum in the bulk is therefore absolutely continuous with infinite multiplicity, and a filter selecting a narrow window of energies isolates one point of it, as Theorem~\ref{t.local} states.

\subsection{The structure of the proof and the sources of its tools}
\label{ss.sources}

Figure~\ref{f.proof} shows where each step is proved. The steps that we believe to be new are listed at the end of Section~\ref{s.method}. The other tools have the following sources.

\emph{The flow and the forms.} A self-consistent shift which is kept constant on successive stages is used in the preprint of OpenAI~\cite[Sections~1.3 and~2.3]{OpenAI2026}, and on short time intervals in the draft of Yang and Yin~\cite[Section~1.2.2]{YangYin2026draft}. In the preprints of Fan, Lai, Yang and Yin~\cite[p.~8]{FanLaiYangYin2026} and of Fu and Wang~\cite[(3.1) and Lemma~3.1]{FuWang2026} it is imposed continuously along the flow, where the It\^o term of the increments cancels the derivative of~$\tau$. Its scalar version is the method of characteristics, with which von Soosten and Warzel derived the local law for Wigner matrices~\cite{vonSoostenWarzel2019b} and which was applied to band matrices in~\cite{DubovaYang2026,YauYin2025}. Inverses which make the equation~\eqref{e.flow} linear are used by Fu and Wang for a weighted diffusion form~\cite[(3.8)]{FuWang2026} and by Yang and Yin for a compensated form~\cite[Proposition~4.11]{YangYin2026draft}; we use the same observation to see that the relative error does not increase. The Ward identity appears as the vanishing of a graph Laplacian on constants in~\cite[(5)]{OpenAI2026}, and without symmetry in~\cite[Lemma~4.2]{FanLaiYangYin2026}. Variational energies like ours are in~\cite[Lemma~3.1]{OpenAI2026} and~\cite[(4.11)]{FanLaiYangYin2026}, and an invariance of the law is used for the antisymmetric part in~\cite[Proposition~4.16]{FanLaiYangYin2026}.

\emph{Every direction and rare regions.} Fourth moments of rows appear in~\cite{BlackDroginHernandez2025,OpenAI2026}, and tests in every direction with stopping and damping in~\cite[Section~3.1.1, (3.16), (3.68)--(3.70) and Theorem~4.19]{FanLaiYangYin2026}; a different three-dimensional gain is in~\cite[Lemma~3.2]{OpenAI2026}. Trials that may fail at some sites, whose potential is restored later, are in~\cite[Sections~5--8]{OpenAI2026}, and a matrix used for the estimates whose difference from the given one is removed at the end is in~\cite[Chapter~11]{FanLaiYangYin2026}; our changes of the matrix sit on few sites and are undone by the count and the Gaussian minors. The drift produced by conditioning is F\"ollmer's, in the form of~\cite[Theorem~2]{Lehec2010}, and is also used in~\cite[Sections~6.1 and~6.4.1]{FanLaiYangYin2026}. Upper bounds on averages of determinants which extend Minami's estimate to higher order are due to Graf and Vaghi~\cite{GrafVaghi2007} and to Bellissard, Hislop and Stolz~\cite{BellissardHislopStolz2007}.

\emph{States.} Two energies are used to reach fixed times in~\cite[Sections~1.5 and~11]{FuWang2026}, and point sources with a fixed smooth energy filter by Goel~\cite[Section~4]{Goel2026}.

\begin{figure}[p]
\centering
\begin{tikzpicture}[
    x=1pt,y=-1pt,
    every node/.style={align=center,font=\small,inner xsep=4pt,inner ysep=5pt,outer sep=1pt},
    stage/.style={draw=black!55,rounded corners=2pt,line width=.5pt,minimum width=196pt,minimum height=36pt},
    main/.style={stage,draw=black,fill=black!6,line width=.8pt},
    result/.style={inner ysep=3pt},
    use/.style={->,>=latex,draw=black!60,line width=.6pt,shorten >=1pt,shorten <=1pt}
]
\node[stage] (walk) at (0,0) {\textsection\textsection\,\ref{s.M1}--\ref{s.M2.local}\\The walk, the shifted resolvent and its flow};
\node[stage] (tests) at (-116,60) {\textsection\textsection\,\ref{s.M3},~\ref{s.M4}\\Fourth powers and orbital tests};
\node[stage] (minors) at (116,60) {\textsection\,\ref{s.M5}\\Gaussian minors};
\node[stage] (start) at (-116,126) {\textsection\textsection\,\ref{s.M3b},~\ref{s.M6}--\ref{s.M7b}\\Short lengths and one step of the flow};
\node[stage] (count) at (116,126) {\textsection\,\ref{s.M8}\\The count of eigenvalues};
\node[main] (induction) at (0,190) {\textsection\,\ref{s.M9}, Theorem~\ref{t.induction}\\\textbf{The induction over lengths}};
\node[stage] (boundary) at (-116,254) {\textsection\,\ref{s.M10}, Proposition~\ref{p.boundaryvalues}\\Boundary values of the resolvent};
\node[stage] (homog) at (116,254) {\textsection\textsection\,\ref{s.M11},~\ref{s.M12}, Propositions~\ref{p.onelength},~\ref{p.coefficients}\\Homogenization and the matrix~$\DM$};
\node[stage] (mass) at (-116,320) {\textsection\,\ref{s.M14}\\The mass retained by a filter};
\node[stage] (rows) at (116,320) {\textsection\textsection\,\ref{s.M13},~\ref{s.M15}\\Columns of one vector, increments in time};
\node[stage] (local) at (-116,382) {\textsection\,\ref{s.M16}, Proposition~\ref{p.preparations}\\Filtered local preparations};
\node[stage] (pairs) at (116,382) {\textsection\,\ref{s.M17}, Proposition~\ref{p.evolution}\\Evolution between two sites};
\node[result] (spectrum) at (-184,452) {\textbf{Clause (i)}\\The spectrum};
\node[result] (one) at (-74,452) {\textbf{Theorem~\ref{t.local}}\\One energy};
\node[result] (msd) at (42,452) {\textbf{Clause (iii)}\\Mean square\\displacement};
\node[result] (law) at (164,452) {\textbf{Clause (ii)}\\The limit law\\of every state};
\draw[use] (walk) -- (tests);
\draw[use] (tests) -- (start);
\draw[use] (tests) -- (count);
\draw[use] (minors) -- (start);
\draw[use] (minors) -- (count);
\draw[use] (start) -- (count);
\draw[use] (start) -- (induction);
\draw[use] (count) -- (induction);
\draw[use] (induction) -- (boundary);
\draw[use] (induction) -- (homog);
\draw[use] (boundary) -- (mass);
\draw[use] (boundary) -- (rows);
\draw[use] (homog) -- (rows);
\draw[use] (mass) -- (local);
\draw[use] (rows) -- (pairs);
\draw[use] (rows) -- (local);
\draw[use] (pairs) -- (local);
\draw[use,rounded corners=5pt] (boundary.west) -- (-226,254) -- (-226,426) -- (spectrum);
\draw[use] (local) -- (one);
\draw[use] (local) -- (msd);
\draw[use] (law) -- (msd);
\draw[use] (pairs) -- (law);
\end{tikzpicture}
\captionsetup{font=small,labelfont=bf,labelsep=period}
\caption{The main steps of the proof. An arrow shows a principal use of one step in another, and the clauses are those of Theorems~\ref{t.main} and~\ref{t.random}. The Gaussian minors are used again in the induction step, to undo the change of the matrix, and, with the count, in the lower bound on the mass retained by a filter. At each new length the count uses the induction hypothesis only at earlier lengths.}
\label{f.proof}
\end{figure}
\section{The principal statements}
\label{s.principal}

This section states the induction hypothesis, the theorem that it holds at every length, and the five propositions from which Section~\ref{s.deduction} deduces Theorems~\ref{t.main},~\ref{t.random} and~\ref{t.local}. Part~\ref{part.II} proves these six statements. Section~\ref{s.deduction} uses only Propositions~\ref{p.boundaryvalues}--\ref{p.preparations}, which can be read without the first two subsections.

\subsection{The setting}
\label{ss.setting}

Only two numbers accumulate along the induction: the error~$\mathsf a$ of the density in mean square on boxes whose side is~$J^{0.6}$, and the relative error~$\mathsf e$ of the form~$\mathcal C$ of Section~\ref{ss.ward} against the form~$\mathcal U$ of the walk. These are the two senses in which the matrix stays close to the walk despite rare regions. Since no bound independent of the length holds at every site, the induction hypothesis also contains crude bounds at every site, which grow slowly with~$J$, and sharp bounds in mean. Everything else is proved afresh at each length. This subsection defines the lengths and the quantities in which the hypothesis is expressed.

\emph{Lengths and cubes.} We use the lengths~$J_0=\exp(M^{0.9})$ and~$J_{j+1}=J_j^B$. At level~$j$ we write~$J=J_j$,~$\tau=J^{-2}$ and~$\ell_J=\lceil J^{0.6}\rceil$, and evaluate at the time~$s_J=1-J^{-2}$. A \emph{box} is a product of three intervals of sites. A \emph{grid of level~$j$} on a cube is a product of partitions of its sides into intervals of lengths in~$[\ell_J,3\ell_J]$, and its \emph{cells} are the resulting boxes.

A \emph{cube} of side~$n$ is a translate~$\Lambda$ of~$\{1,\ldots,n\}^3$. The walk on~$\Lambda$ keeps the bonds inside~$\Lambda$ and adds the conductance of every bond that leaves~$\Lambda$ to the holding probability of its endpoint; we write~$S$ also for its transition matrix. Let~$H^\Lambda_s$,~$0\leq s\leq1$, be the Hermitian Brownian motion on~$\Lambda$, started at zero, whose law at time~$s$ is given by~\ref{a.H} with these variances multiplied by~$s$. All cubes use one family of Brownian paths on the lattice, with~$H$ as the matrix at time one; the site blocks next to the faces of a cube are rescaled to their variances in the cube.

The structural parameters, among them~$\nu_0\in(0,10^{-16}]$,~$\gamma_3>0$,~$q_0$,~$C_{\rm pr}$,~$C_{\rm emp}$ and~$B$, and the constant~$C_{\rm G}$ of Definitions~\ref{d.regular} and~\ref{d.good}, are fixed in Part~\ref{part.II}, in a prescribed order. They depend only on~$c_*$, the interval~$I$ and the orders of decay needed in the application, which are chosen first; the exponent~$D_0$ of Theorem~\ref{t.induction} and then the threshold for~$M$ are chosen last. Constants~$C$ depend only on the structural parameters.

\emph{The shifted resolvent.} The shifted resolvent~$G_s$, its trace field~$g$ and the two-resolvent matrix~$X_s$ on~$\Lambda$ are defined by~\eqref{e.shifted}, and
\begin{equation*}
K_s(z_1,z_2)\coloneqq\Bigl(\frac1{\msc(z_1)\msc(z_2)}-sS\Bigr)^{-1}.
\end{equation*}

An \emph{upper parameter} is a~$z\in\C$ with~$\Im z>0$; then~\eqref{e.shifted} has a unique solution with~$\Im g\geq0$. For~$\Im z<0$ we use the adjoint at~$\bar z$. At a real energy~$E$ and~$s<1$ we use the solution with~$S\Im g>0$ for which~$1-\tau X_s(E+\ii0,E+\ii0)S$ is invertible. It is unique when it exists, and we call it the \emph{positive branch}.

For an upper parameter~$z$ let~$X^+\coloneqq X_s(z,\bar z)$,~$X^{++}\coloneqq X_s(z,z)$ and~$h\coloneqq(\tau+\Im z)^{-\nf12}$. At a real energy,~$X^+\coloneqq X_s(E+\ii0,E-\ii0)$ and~$X^{++}\coloneqq X_s(E+\ii0,E+\ii0)$ on the positive branch, and~$h=\tau^{-\nf12}$. We write~$K^+,K^{++}$ in the same way.

\emph{Forms.} Let~$z_1$ be an upper and~$z_2$ a lower parameter with~$\lvert\Im z_1\rvert=\lvert\Im z_2\rvert$, let~$X=X_s(z_1,z_2)$, and let~$\mathcal Q$ average over the cells of a grid. Let~$\Delta=(z_1-z_2)/(2\ii)$,~$v=(g(z_1)-g(z_2))/(2\ii)$ and~$v_*=(\msc(z_1)-\msc(z_2))/(2\ii)$, which is the number~$v_*(E)$ of Section~\ref{ss.walk} for~$z_1=E+\ii0$ and~$z_2=E-\ii0$, and let
\begin{equation}
\label{e.forms}
\left\{
\begin{aligned}
&\T\coloneqq1+\frac\tau{\Delta+\tau v_*}\diag(v-v_*)\mathcal Q\,,\qquad\alpha_\tau\coloneqq\frac\Delta{\Delta+\tau v_*}\,,\\
&\mathcal F\coloneqq1-\bigl(1+\tau X(1-S)\bigr)^{-1}\tau X\,,\qquad\mathcal C\coloneqq\T^{\mathrm t}\mathcal F\T\,,\\
&\mathcal P\coloneqq\T^{\mathrm t}\T\,,\qquad\mathcal U\coloneqq\mathcal P-\tau\mathcal P(1-S+\tau\mathcal P)^{-1}\mathcal P\,.
\end{aligned}
\right.
\end{equation}
At a real energy~$E$, with~$z_1=E+\ii0$ and~$z_2=E-\ii0$, these matrices are real, and we write~$\T^0,\mathcal F^0,\mathcal C^0,\mathcal U^0$. Then~$\mathcal U^0$ is the minimum in~\eqref{e.energy}. The matrices~$\mathcal F$ and~$\mathcal C$ are defined where~$1+\tau X(1-S)$ is invertible. The matrix~$\mathcal U$ is used for~$s<1$, when~$z_2=\bar z_1$ or at a real energy; then~$v>0$, so~$\T$ is invertible and~$1-S+\tau\mathcal P$ is positive definite.

For real symmetric~$\Phi\succeq0$, let~$\lVert Y\rVert_\Phi$ be the least constant with~$\lvert f^*Yw\rvert\leq\lVert Y\rVert_\Phi\lVert\Phi^{\nf12}f\rVert\lVert\Phi^{\nf12}w\rVert$ for all~$f,w$. We write~$\lVert\cdot\rVert_\tau$ for~$\Phi=(1-S)(1-S+\tau)^{-1}$ and~$\lVert\cdot\rVert_{\mathcal U}$ for~$\Phi=\mathcal U^0$. The \emph{relative error} of Section~\ref{ss.ward}, at a real energy, is~$\lVert\mathcal C^0-\mathcal U^0\rVert_{\mathcal U}$.

\emph{Errors.} For the same pair~$(z_1,z_2)$ and~$K=K_s(z_1,z_2)$, the \emph{distance from the walk} is
\begin{equation*}
\mathsf d(z_1,z_2)\coloneqq\bigl\lVert\diag(v-v_*)\mathcal Q\bigr\rVert+(\tau+\lvert\Delta\rvert)\lVert X-K\rVert+\bigl\lVert(1+S(\T-1))^{\mathrm t}(1-\tau XS)\T-(1-\tau KS)\bigr\rVert_{\Phi}
\end{equation*}
with~$\Phi=(1-S+\lvert\Delta\rvert)(1-S+\lvert\Delta\rvert+\tau)^{-1}$. Its three terms compare three objects with those of the walk: the density, the product of two resolvents, and the matrix~$1-\tau XS$, whose inverse gives the continuation to time one. For two parameters on the same side at the same height the \emph{same-sign error} is~$h^{-2}\lVert X_s(z_1,z_2)-K_s(z_1,z_2)\rVert$, and for one upper parameter the three \emph{displacement errors} are
\begin{equation*}
h^{-2}\Bigl\lVert\Bigl(\Bigl(\frac{x_i-y_i}h\Bigr)^{200}(X^+-K^+)_{xy}\Bigr)_{x,y\in\Lambda}\Bigr\rVert\,,\qquad i=1,2,3\,.
\end{equation*}

\emph{Excesses and profile.} The \emph{excesses} on a box are the~$L^{1000}$ norms of~$(\lVert G_{xx}\rVert-C_{\rm emp})_+$ and of~$((\Im g_x)^{-1}-C_{\rm emp})_+$ for the uniform probability measure on its sites. The \emph{profile} of order~$q$ at the length~$J$ is
\begin{equation*}
p_J(x,y)\coloneqq\bigl(1+\lvert x-y\rvert_\infty\bigr)^{-\nf12}\Bigl(1+\frac{\lvert x-y\rvert_\infty}{C_{\rm pr}qJ}\Bigr)^{-\nf q2}\,.
\end{equation*}
A Hermitian matrix~$H'$ on~$\Lambda$ of \emph{range one}, that is, with blocks only at sites and on nearest-neighbor bonds, satisfies the \emph{crude bounds with constant~$R$} at a parameter if~\eqref{e.shifted} with~$H'$ in place of~$H^\Lambda_s$ has a solution there, on the positive branch at a real energy, and for all~$x,y\in\Lambda$
\begin{equation*}
\lVert H'\rVert\leq R\,,\qquad R^{-1}\Id_M\preceq\Im G_{xx}\preceq R\,\Id_M\,,\qquad\lVert G_{xy}\rVert\leq R\,p_J(x,y)\,,
\end{equation*}
with~$p_J$ of order~$q_0$.

For a compact interval~$I\subset(-2,2)$, let~$I_{\rm sym}\coloneqq[-b_{\rm bulk},b_{\rm bulk}]$ with~$b_{\rm bulk}\coloneqq1+\nf12\max_{E\in I}\lvert E\rvert$, and let~$I_j$ be~$I_{\rm sym}$ enlarged at each end by~$C_{\rm bulk}\sum_{i>j}J_i^{-2}$. The constant~$C_{\rm bulk}$ is fixed in Part~\ref{part.II} for the shifts of energy in the count.

\subsection{The induction hypothesis}
\label{ss.hypothesis}

The hypothesis is tested at one real energy and at most two nearby complex parameters. A \emph{datum at level~$j$} is a deterministic~$\mathfrak d=(\Lambda,E,\mathcal G,Z)$: a cube~$\Lambda$ of side~$n$ with~$J^{90}\leq n\leq J^{B^3}$, an energy~$E\in I_j$, a grid~$\mathcal G$ of level~$j$ on~$\Lambda$, and a list~$Z$ of at most two upper parameters~$E'+\ii\eta$ with a common height~$n^{-2}\leq\eta\leq J^{-10}$ and with~$\lvert E'-E\rvert\leq J^{-10}$. The list may be empty, and it need not contain~$E+\ii\eta$.

\begin{definition}[Regular input]
\label{d.regular}
Let~$\mathfrak d=(\Lambda,E,\mathcal G,Z)$ be a datum at level~$j$ and~$\mathsf a,\mathsf e\in(0,1]$. A Hermitian matrix~$H'$ of range one on~$\Lambda$ is \emph{regular at~$E$ with error bounds~$(\mathsf a,\mathsf e)$} if:
\begin{enumerate}[label=\textup{(G\arabic*)},leftmargin=3em]
\item at~$E$ it satisfies the crude bounds with constant~$J^{\nu_0/2}$, the same-sign error~$J^{-2}\lVert X^{++}-K^{++}\rVert$ is at most~$M^{-0.43}$, and each displacement error is at most~$\nf15$;
\item on every box with sides at least~$\ell_J$, the root mean square of~$g-\msc$ at~$E$ and the excesses at~$E$ are at most~$\mathsf a$;
\item on~$\mathcal G$, the relative error is at most~$\mathsf e$;
\item on~$\mathcal G$,~$\lVert\mathcal C^0-(\mathcal C^0)^{\mathrm t}\rVert_{\mathcal U}\leq C_{\rm G}J^{-3\gamma_3}$.
\end{enumerate}
\end{definition}

\begin{definition}[Good input]
\label{d.good}
In the setting of Definition~\ref{d.regular}, the matrix~$H'$ is \emph{good for~$\mathfrak d$ with error bounds~$(\mathsf a,\mathsf e)$}, written~$\mathsf{Good}_J(H';\mathfrak d;\mathsf a,\mathsf e)$, if it is regular at~$E$ with these error bounds and:
\begin{enumerate}[label=\textup{(G\arabic*)},leftmargin=3em,start=5]
\item at the parameters of~$Z$ it satisfies the crude bounds with constant~$J^{3\nu_0/4}$; on boxes of sides at least~$J$ the excesses are at most~$C_{\rm G}M^{-0.41}$; for all~$z_1,z_2\in Z$ the distance~$\mathsf d(z_1,\bar z_2)$ is at most~$C_{\rm G}M^{-0.41}$ and the same-sign error of~$(z_1,z_2)$ at most~$C_{\rm G}M^{-0.43}$; and the displacement errors are at most~$\nf15$;
\item for~$z_1,z_2\in Z$, the matrix~$\mathcal C$ in~\eqref{e.forms} for the pair~$(z_1,\bar z_2)$ at~$\tau=J^{-2}$ on~$\mathcal G$ exists and satisfies
\begin{equation}
\label{e.centred}
\bigl\lVert\mathcal C-\alpha_\tau\diag(\T^{\mathrm t}1)-\mathcal C^0\bigr\rVert_\tau\leq C_{\rm G}J^{-4}\,.
\end{equation}
\end{enumerate}
\end{definition}

Clauses~(G2) and~(G3) carry the two accumulating numbers. Clause~(G1) contains the crude bounds and the stability of the shift: since~$1-\tau X^{++}S$ is the derivative of the equation for~$g$ in~\eqref{e.shifted}, the bound on~$X^{++}$ makes the shift depend smoothly on the matrix, so that it can be followed along the flow. Clause~(G4) lets us work with symmetric forms. Clauses~(G5) and~(G6) transfer the estimates to the complex parameters from which the flow reaches time one: (G5) compares each pair with the walk at its own parameters, and~(G6) with the real form at~$E$. In~\eqref{e.centred} the diagonal term is the mass produced by the distance between the two parameters, and the rows and the columns of the matrix on the left sum to zero by the Ward identities.

The error bounds at level~$j$ are
\begin{equation}
\label{e.errorbounds}
\mathsf a_j\coloneqq2M^{-0.46}+C_{\mathsf a}\sum_{i=1}^j\bigl(J_{i-1}^{-0.1}+J_i^{-0.0001}\bigr)\,,\qquad\mathsf e_j\coloneqq2M^{-0.46}+C_{\mathsf e}\sum_{i=1}^j\bigl((\log J_i)^{-0.47}+J_i^{-\gamma_3}\bigr)\,,
\end{equation}
with the constants~$C_{\mathsf a},C_{\mathsf e}$ of the next theorem.

\begin{theorem}[The induction over lengths]
\label{t.induction}
Let~$I\subset(-2,2)$ be a compact interval. For every~$D_0$ above a threshold depending only on the structural parameters, there are~$C_{\mathsf a},C_{\mathsf e},M_0<\infty$ such that, for every~$M\geq M_0$, every deterministic field~$\mathbf c$ satisfying~\ref{a.C3}, every level~$j\geq0$ and every datum~$\mathfrak d$ at level~$j$ with a cube of side~$n$,
\begin{equation*}
\P\bigl[\mathsf{Good}_J(H^\Lambda_{s_J};\mathfrak d;\mathsf a_j,\mathsf e_j)\bigr]\geq1-n^{-D_0}\,,\qquad\mathsf a_j\leq M^{-0.45}\,,\qquad\mathsf e_j\leq M^{-0.41}\,.
\end{equation*}
\end{theorem}

The bounds on~$\mathsf a_j$ and~$\mathsf e_j$ hold for all~$j$ because~$\log J_i=B^iM^{0.9}$ grows geometrically. Each datum has its own exceptional event; for a prescribed list of~$O(n^k)$ data,~$D_0$ is chosen larger than the desired exponent plus~$k+2$. Table~\ref{tab.numbers} gives the role of each number in the definitions.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}ll@{}}
\hline
number & role\\
\hline
$0.9$; $B$ & below~$J_0^{B^3}$ the logarithm of the side is at most~$M^{0.95}$; $\log J_j$ grows geometrically\\
$90$, $B^3$ & cubes contain the subcubes of side~$\lceil J^{80}\rceil$; the confidence~$n^{-D_0}$ is a power of~$J$\\
$0.6$; $10$ & cells between the range one and~$J$; parameters of~$Z$ near~$E$, seen by the real form\\
$\nu_0/2$, $3\nu_0/4$; $1000$ & crude bounds, growing with~$J$; mean of the excesses, allowing a few bad sites\\
$200$, $\nf15$; $0.43$ & decay of~$X^+-K^+$ beyond~$h$; stability of the shift\\
$0.46$; $0.45$, $0.41$ & errors at~$J_0$; bounds on~$\mathsf a_j$,~$\mathsf e_j$ and on the errors at~$Z$\\
$0.1$, $0.0001$; $0.47$, $\gamma_3$ & increments of~$\mathsf a$: flow, removal; of~$\mathsf e$: gluing, flow\\
$3\gamma_3$, $4$ & antisymmetric part and mixed form, renewed at each length\\
\hline
\end{tabular}
\captionsetup{font=small,labelfont=bf,labelsep=period}
\caption{The numbers in Definitions~\ref{d.regular} and~\ref{d.good} and in~\eqref{e.errorbounds}.}
\label{tab.numbers}
\end{table}

Theorem~\ref{t.induction} is the only statement that passes from one length to the next. At the level~$j=0$ it follows from the flow started at~$s=0$, which we use at the length~$J_0$ and at the auxiliary length~$J_0^{1/B}$ in place of a preceding level. For the step, the hypothesis at the preceding level is used at polynomial confidence, together with its image under conjugation of the matrix, on subcubes of side~$\lceil J^{80}\rceil$. Such a subcube is coupled to the cube that contains it by keeping the common blocks away from its new faces and completing the variance of the site blocks there with independent noise. Only the selection of a change of the matrix on few sites uses the probability greater than~$\nf14$ of Section~\ref{ss.rare}. The flow adds a negative power of the length to the inherited errors, with coefficient one; the count and the Gaussian minors undo the change; alternating slopes join the subcubes and add~$C(\log J)^{-0.47}$; conjugation controls the antisymmetric part. The proof is in Section~\ref{s.M9}.

\subsection{One resolvent}
\label{ss.oneresolvent}

Once~$H$ is known to be essentially self-adjoint,~$G(z)=(H-z)^{-1}$ is its resolvent on the whole lattice. The first consequence of the induction is that its blocks have boundary values on the real axis. Their positivity on arbitrarily many sites at once gives the infinite multiplicity.

\begin{proposition}[Boundary values]
\label{p.boundaryvalues}
Let~$I\subset(-2,2)$ be a compact interval. There exists~$M_0(c_*,I)<\infty$ such that, for every~$M\geq M_0$ and every deterministic field~$\mathbf c$ satisfying~\ref{a.C3}, almost surely:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.5em]
\item $H$ is essentially self-adjoint on the finitely supported vectors;
\item for all~$x,y\in\Z^3$ the limit~$G_{xy}(E+\ii0)\coloneqq\lim_{\eta\downarrow0}G_{xy}(E+\ii\eta)$ exists uniformly in~$E\in I$, and~$\mu_\psi(dE)=\pi^{-1}\Im\langle\psi,G(E+\ii0)\psi\rangle\,dE$ on~$I$ for every finitely supported~$\psi$;
\item for every~$k\in\N$ there are sites~$x_1,\ldots,x_k$ such that the matrix with the blocks~$[\Im G]_{x_ix_{i'}}(E+\ii0)\coloneqq(G_{x_ix_{i'}}-G_{x_{i'}x_i}^*)(E+\ii0)/(2\ii)$,~$1\leq i,i'\leq k$, is positive definite for every~$E\in I$. For~$k=1$ every site has this property.
\end{enumerate}
\end{proposition}

Let~$D>0$, let~$x$ be a prescribed site and let~$J=J_j$. If~$M$ is large, depending also on~$D$, then outside probability~$C_DJ^{-D}$, simultaneously for~$E\in I$, the blocks of~$\Im G(E+\ii0)$ between~$x$ and the sites at distance at least~$J^{50}$ in the maximum norm have norm at most~$CJ^{-\nf14}$, and the diagonal block at~$x$ is at least~$cJ^{-\nu_0}\Id_M$. Almost surely both bounds hold at~$x$ for all large~$j$; the rest of the argument is at the end of Section~\ref{ss.motion}. The proof is in Section~\ref{s.M10}.

\subsection{Two resolvents}
\label{ss.tworesolvents}

From now on the conductances are random and satisfy~\ref{a.C1}--\ref{a.C3}. On scales that are large powers of~$J$, the two-resolvent matrix is the Green function of an elliptic operator with constant coefficients. In the units of the scale~$r$ the killing rate~$\Delta/v_*$ becomes~$r^2\Delta/v_*$, which may lie between a small negative and a small positive power of~$J$.

\begin{proposition}[Homogenization at one length]
\label{p.onelength}
Let~$I\subset(-2,2)$ be a compact interval. There are~$c,C,M_0\in(0,\infty)$, depending only on~$I$ and the law of~$\mathbf c$, such that for~$M\geq M_0$,~$E\in I$ and~$J=J_j$ there are a deterministic symmetric matrix~$a_J$ and~$\rho_J>0$ with
\begin{equation*}
\lVert a_J-\ahom\rVert+\lvert\rho_J-1\rvert\leq CM^{-0.38}\,,
\end{equation*}
and the following holds. Let~$J^{200}\leq r\leq J^{200B}$, let~$\Lambda$ be the cube of side~$\lceil r^4\rceil$ centered within one site of the origin, let~$z_1=E_1+\ii\eta$ and~$z_2=E_2-\ii\eta$ with~$r^2\lvert E_i-E\rvert\leq J^c$ and~$J^{-c}\leq r^2\eta\leq J^c$, and let~$f_1,f_2\in C^\infty_c(\R^3)$. Then, with probability at least~$1-C'r^{-1}$,
\begin{equation*}
\biggl\lvert\frac1{r^5}\sum_{x,y\in\Lambda}f_2\Bigl(\frac xr\Bigr)X_1(z_1,z_2)_{xy}f_1\Bigl(\frac yr\Bigr)-\rho_J\int_{\R^3}f_2\,\bar u\biggr\rvert\leq C'J^{-c}\,,
\end{equation*}
where~$\bar u$ is the decaying solution of~$-\nabla\cdot a_J\nabla\bar u+r^2\Delta v_*(E)^{-1}\rho_J\bar u=\rho_Jf_1$ with~$\Delta=(z_1-z_2)/(2\ii)$, and~$C'$ depends only on~$f_1,f_2,I$ and the law of~$\mathbf c$.
\end{proposition}

This is where stationarity and the finite range of dependence of the conductances enter, through the operator on edge and site fields described in Section~\ref{ss.coefficients}. Its approximate correctors depend on finitely many inputs and their residuals have small averages over large cells, and~$a_J$ is its homogenized matrix; the mass~$\rho_J$ is the mean of a clipped sliding average of~$\Im g/v_*$. A two-scale expansion and coercivity compare the homogenized equation with the one on the cube, and clause~(G6) adds the term with~$\Delta$. The proofs are in Sections~\ref{s.M11} and~\ref{s.M12}.

\begin{proposition}[The limit of the coefficients]
\label{p.coefficients}
In the setting of Proposition~\ref{p.onelength}, for~$M\geq M_0$ there are a deterministic symmetric matrix~$a_M(E)$ and a deterministic number~$\rho_M(E)>0$, H\"older continuous in~$E\in I$, such that for every~$E\in I$ and~$J=J_j$,
\begin{equation*}
\lVert a_J(E)-a_M(E)\rVert+\lvert\rho_J(E)-\rho_M(E)\rvert\leq CJ^{-c}\,.
\end{equation*}
Moreover, for~$z=E+\ii r^{-2}$ and all~$f_1,f_2\in C^\infty_c(\R^3)$, in probability as~$r\to\infty$,
\begin{equation*}
\frac1{r^5}\sum_{x,y\in\Z^3}f_2\Bigl(\frac xr\Bigr)\frac{\lVert G_{xy}(z)\rVert_{\rm HS}^2}Mf_1\Bigl(\frac yr\Bigr)\longrightarrow\rho_M\int_{\R^3}f_2\,\bar u\,,
\end{equation*}
where~$\bar u$ is the decaying solution of~$-\nabla\cdot a_M\nabla\bar u+v_*(E)^{-1}\rho_M\bar u=\rho_Mf_1$.
\end{proposition}

By Proposition~\ref{p.onelength}, two successive lengths describe the same matrix~$X_1$ at~$r=J_{j+1}^{200}$, which determines their coefficients (Section~\ref{ss.coefficients}); two nearby energies are compared in the same way. The proof is in Section~\ref{s.M12}.

\subsection{The evolution}
\label{ss.evolution}

For a compact interval~$I\subset(-2,2)$ and~$M\geq M_0$ as in Proposition~\ref{p.coefficients}, the \emph{diffusion matrix} is
\begin{equation}
\label{e.DMdef}
\DM(E)\coloneqq\frac{2v_*(E)}{\rho_M(E)}\,a_M(E)\,,\qquad E\in I\,.
\end{equation}
By the second assertion of Proposition~\ref{p.coefficients}, it does not depend on the interval~$I\ni E$ used in the construction. The next proposition concerns pairs of sites, which can be summed over the finite support of a vector. After a fixed smooth energy cutoff, each energy~$\lambda$ contributes a Gaussian with covariance~$2\lvert t\rvert\DM(\lambda)$, weighted by the spectral density between the two sites.

\begin{proposition}[Evolution between two sites]
\label{p.evolution}
Let~$F\in C^\infty_c((-2,2))$ be real. There are~$b,c>0$ and~$M_0<\infty$, depending only on~$F$ and the law of~$\mathbf c$, and for every~$M\geq M_0$ a constant~$C_M<\infty$, such that for all large integers~$r$, with probability at least~$1-C_Mr^{-3}$, simultaneously for~$\lvert t\rvert\leq1$,~$\lvert q\rvert\leq r^b$ and~$\lvert x\rvert,\lvert y\rvert\leq r$,
\begin{equation*}
\biggl\lVert P_xF(H)e^{\ii r^2tH}\mathsf m_qe^{-\ii r^2tH}F(H)P_y-\frac{e^{\ii q\cdot x/r}}\pi\int_{\supp F}F(\lambda)^2e^{-\lvert t\rvert q\cdot\DM(\lambda)q}\,[\Im G]_{xy}(\lambda+\ii0)\,d\lambda\biggr\rVert\leq C_Mr^{-c}\,,
\end{equation*}
where~$\mathsf m_q$ multiplies the fiber at each site~$u$ by~$e^{\ii q\cdot u/r}$.
\end{proposition}

Here~$G(\lambda+\ii0)$ is given by Proposition~\ref{p.boundaryvalues} on a compact interval containing~$\supp F$. A vector at a site is followed by its own column, with the bounds on~$\sum_x\lVert P_xG_s\psi\rVert^4$ for every~$\psi$. Fourier inversion turns the resulting multiplier into a heat flow for filters slightly wider than~$r^{-2}$, and~$F$ is an average of such filters. The proof is in Sections~\ref{s.M13},~\ref{s.M15} and~\ref{s.M17}.

\smallskip

For Theorem~\ref{t.local} and for second moments we need the law~$\pi_t$ of~\eqref{e.position}, uniformly in the filter and the preparation. It is the mixture of Gaussians over the energies in the filter, up to an error which is small when the filter is much wider than~$r^{-2}$.

\begin{proposition}[Filtered local preparations]
\label{p.preparations}
Let~$I,\chi,l$ be as in Theorem~\ref{t.local} and let~$\delta_0\in(0,1]$ satisfy~$I+[-3\delta_0,3\delta_0]\subset(-2,2)$. There are~$c,C,M_0\in(0,\infty)$, depending only on these data and the law of~$\mathbf c$, and constants~$C_M$ such that, for every~$M\geq M_0$ and every large integer~$r$, the following holds with probability at least~$1-C_Mr^{-3}$. For all~$E\in I$,~$\delta\in[r^{-2},\delta_0]$,~$\lvert x_0\rvert\leq r$,~$\lvert t\rvert\leq1$ and all local preparations~$\psi$ of radius~$l$ about~$x_0$, we have~$Z_H>0$ and
\begin{equation*}
\left\{
\begin{aligned}
&\int_{\R^3}\lvert x\rvert^4\,\pi_t(dx)\leq C_M\,,\\
&\dBL\Bigl(\pi_t\,,\frac1{Z_H}\int_\R\Nlaw\Bigl(\frac{x_0}r,2\lvert t\rvert\DM(\lambda)\Bigr)\chi^2\Bigl(\frac{\lambda-E}\delta\Bigr)\mu_\psi(d\lambda)\Bigr)\leq\frac C{\sqrt{r^2\delta}}+C_Mr^{-c}\,.
\end{aligned}
\right.
\end{equation*}
Here~$\DM$ is defined by~\eqref{e.DMdef} on the interval~$I+[-\delta_0,\delta_0]$.
\end{proposition}

A filter of width~$\delta$ superposes time translates of the preparation over times of order~$\delta^{-1}$, and the first error term is the effect of this spread on the scale~$r^2$. An identity with an explicit remainder expresses the filtered state through vectors on the shells at distances~$l$ and~$l+1$ from~$x_0$; the form~$R^*\Im G(\lambda+\ii0)R$ of the map~$R$ that loads these shells, defined in Section~\ref{s.M14}, is bounded below on the data it loads, uniformly over the energies~$\lambda$ in the filter. The preparation can be recovered from these data, and this gives~$Z_H\geq r^{-1}\delta^{2l+1}$ for large~$r$.

For the fourth moment we compare~$\pi_t$ with a law whose fourth moment is bounded, at a bounded Lipschitz distance of at most~$r^{-c}$. For~$\delta$ close to~$r^{-2}$ this law is a mixture of the Gaussian laws at the times~$t-\omega/(r^2\delta)$ over the frequencies~$\omega$ of the filter, with weights that depend on the preparation, and for wider filters it is the mixture above. On the ball of radius~$r^{\varepsilon}$, in the units of~$\pi_t$ and with~$\varepsilon<c/4$, the smoothly truncated fourth moments then differ by a negative power of~$r$. Outside this ball the filtered evolution is smaller than a power of~$r$ fixed in advance, which absorbs the division by~$Z_H$. The proof is in Sections~\ref{s.M13}--\ref{s.M16}.
\section{Proof of the main theorems}
\label{s.deduction}

We deduce Theorems~\ref{t.main},~\ref{t.random} and~\ref{t.local} from Propositions~\ref{p.boundaryvalues}--\ref{p.preparations}. We assume~\ref{a.C1}--\ref{a.C3} and~\ref{a.H}. Theorem~\ref{t.main} is the case~$c_{xy}=\kappa$ of Theorem~\ref{t.random}, combined with a symmetry argument. Indeed, constant conductances~$\kappa\leq\nf1{12}$ satisfy~\ref{a.C1}--\ref{a.C3} with~$c_*=\kappa$, the law~\ref{a.H} is then~\eqref{e.wegner}, and~\eqref{e.ahom} gives~$\ahom=\kappa\Id_3$, because a stationary gradient field has mean zero.

\emph{Choices.} Let~$I=[E_-,E_+]\subset(-2,2)$ be a compact interval, possibly a point, and let
\begin{equation*}
m_I\coloneqq\min\{2+E_-,2-E_+\}\,,\qquad I'\coloneqq\Bigl[E_--\frac{m_I}2,E_++\frac{m_I}2\Bigr]\,,\qquad\delta_0\coloneqq\frac{m_I}{12}\,.
\end{equation*}
Then~$I+[-3\delta_0,3\delta_0]=[E_--m_I/4,E_++m_I/4]$ lies in the interior of~$I'$, and~$I'+[-3\delta_0,3\delta_0]=[E_--3m_I/4,E_++3m_I/4]$ lies in~$(-2,2)$.

Fix a real~$\theta\in C^\infty_c((-1,1))$ with~$\theta\geq0$ and~$\sum_{k\in\Z}\theta(\lambda-k/2)=1$ for all~$\lambda\in\R$, and let
\begin{equation*}
F_0(\lambda)\coloneqq\sum_{k\in K}\theta\Bigl(\frac{\lambda-E_k}{\delta_0}\Bigr)\,,\qquad E_k\coloneqq\frac{k\delta_0}2\,,\qquad K\coloneqq\bigl\{k\in\Z:E_k\in I+[-2\delta_0,2\delta_0]\bigr\}\,.
\end{equation*}
The set~$K$ is finite,~$0\leq F_0\leq1$,~$F_0=1$ on~$I+[-\delta_0,\delta_0]$, since every omitted term vanishes there, and~$F_0$ is supported in~$I+[-3\delta_0,3\delta_0]$. These choices depend only on~$I$.

Let~$C_1$ be the constant of Proposition~\ref{p.onelength} on~$I'$. Let~$M_0$ be larger than the thresholds of Propositions~\ref{p.boundaryvalues},~\ref{p.onelength} and~\ref{p.coefficients} on~$I'$, of Proposition~\ref{p.evolution} for~$F=F_0$, and of Proposition~\ref{p.preparations} on~$I'$ with~$\chi=\theta$,~$l=0$ and~$\delta_0$, and so large that
\begin{equation}
\label{e.Mzero}
6C_1M_0^{-0.38}\leq\frac12\min\Bigl\{1,c_*\min_{E\in I'}\sqrt{4-E^2}\Bigr\}\,.
\end{equation}
It can be chosen depending only on~$I$ and the law of~$\mathbf c$. We fix~$M\geq M_0$ and write~$C_H$ for a random constant which is almost surely finite and may change from line to line.

\subsection{The spectrum and the diffusion matrix}

\begin{proof}[Proof of clause~\textup{(i)} in Theorems~\ref{t.main} and~\ref{t.random}]
We apply Proposition~\ref{p.boundaryvalues} on~$I'$, conditionally on~$\mathbf c$. Its first assertion is the essential self-adjointness.

\emph{Absolute continuity.} By Proposition~\ref{p.boundaryvalues}(ii) on~$I'$, every finitely supported~$\psi$ satisfies
\begin{equation}
\label{e.spectraldensity}
\mu_\psi(dE)=\frac1\pi\bigl\langle\psi,\Im G(E+\ii0)\psi\bigr\rangle\,dE\qquad\mbox{on }I'\,,
\end{equation}
with a continuous density. If~$N\subset I$ is a Borel set of Lebesgue measure zero, then~$\lVert\one_N(H)\psi\rVert^2=\mu_\psi(N)=0$ for every finitely supported~$\psi$, hence~$\one_N(H)=0$ by density. The spectrum of~$H$ in~$I$ is purely absolutely continuous.

\emph{The spectrum contains~$I$.} For a basis vector~$\psi$ at a site~$x$, the density in~\eqref{e.spectraldensity} is positive on the interior of~$I'$, because~$[\Im G]_{xx}(E+\ii0)$ is positive definite by the last assertion of Proposition~\ref{p.boundaryvalues}. Hence every~$E\in I$ lies in the support of~$\mu_\psi$, which is contained in the spectrum.

\emph{Multiplicity.} Since the spectrum in~$I$ is purely absolutely continuous, the spectral theorem represents~$H$ on the range of~$\one_I(H)$ as multiplication by~$E$ on a direct integral of Hilbert spaces~$\mathfrak h_E$ over~$I$ with respect to Lebesgue measure; some fibers may be zero.

Let~$k\in\N$ and let~$x_1,\ldots,x_k$ be the sites of Proposition~\ref{p.boundaryvalues}(iii). For almost every~$E\in I$, the Gram matrix in~$\mathfrak h_E$ of the components of the~$kM$ basis vectors at these sites is, by polarization of~\eqref{e.spectraldensity}, the matrix with the blocks~$\pi^{-1}[\Im G]_{x_ix_{i'}}(E+\ii0)$. It is positive definite, so that~$\dim\mathfrak h_E\geq kM$. This holds for almost every~$E\in I$ simultaneously for all~$k\in\N$, and the multiplicity is infinite.
\end{proof}

\begin{proof}[Proof of the assertions on~$\DM$ and~$d_M$]
Let~$a_M,\rho_M$ be as in Proposition~\ref{p.coefficients} on~$I'$ and~$\DM$ as in~\eqref{e.DMdef}. Letting~$J\to\infty$ in the first estimate of Proposition~\ref{p.onelength} gives~$\lVert a_M(E)-\ahom\rVert+\lvert\rho_M(E)-1\rvert\leq C_1M^{-0.38}$ for~$E\in I'$. By~\eqref{e.Mzero},~$\rho_M\geq\nf12$. By~\eqref{e.ahom} and~\ref{a.C3},~$c_*\Id_3\preceq\ahom\preceq\nf12\Id_3$. Since~$2v_*(E)=\sqrt{4-E^2}\leq2$,
\begin{equation}
\label{e.DMrate}
\bigl\lVert\DM(E)-\sqrt{4-E^2}\,\ahom\bigr\rVert=\frac{2v_*(E)}{\rho_M(E)}\bigl\lVert a_M(E)-\ahom+(1-\rho_M(E))\ahom\bigr\rVert\leq6C_1M^{-0.38}\,,
\end{equation}
and~$M^{-0.38}\leq M^{-\nf13}$.

By~\eqref{e.Mzero} we obtain~$\nf12c_*\sqrt{4-E^2}\,\Id_3\preceq\DM(E)\preceq4\Id_3$ for~$E\in I'$. The matrix~$\DM$ is deterministic. It is H\"older continuous, because~$a_M$,~$\rho_M$ and~$v_*$ are and~$\rho_M\geq\nf12$.

\emph{Symmetry.} Let~$Q$ be a signed permutation matrix of the coordinates such that~$x\mapsto Qx$ preserves the law of~$\mathbf c$. It then preserves the law of~$H$, so the random variable in the second assertion of Proposition~\ref{p.coefficients} has the same law for the pair~$(f_1,f_2)$ as for~$(f_1\circ Q^{-1},f_2\circ Q^{-1})$. The two limits are deterministic and therefore agree. After a change of variables, this says that~$(a_M,\rho_M)$ and~$(Q^{\mathrm t}a_MQ,\rho_M)$ define the same form
\begin{equation*}
(f_1,f_2)\longmapsto\rho_M\int_{\R^3}f_2\,\bar u=\int_{\R^3}\mathsf m(\xi)\,\hat f_1(\xi)\,\overline{\hat f_2(\xi)}\,\frac{d\xi}{(2\pi)^3}\,,\qquad\mathsf m(\xi)\coloneqq\frac{\rho_M^2}{\xi\cdot a_M\xi+\rho_M/v_*}\,,
\end{equation*}
on real~$f_1,f_2\in C^\infty_c(\R^3)$.

This form determines the continuous function~$\mathsf m$. Its value at~$\xi=0$ is~$\rho_Mv_*$, and~$1/\mathsf m(\xi)-1/\mathsf m(0)=\xi\cdot a_M\xi/\rho_M^2$. Hence the form determines~$\rho_M$ and the symmetric matrix~$a_M$, so that~$Q^{\mathrm t}a_MQ=a_M$ and~$Q\DM Q^{\mathrm t}=\DM$.

In Theorem~\ref{t.main} every signed permutation is allowed. Reflections of one coordinate show that~$\DM(E)$ is diagonal, and exchanges of two coordinates that it is a multiple of the identity. Thus~$\DM(E)=d_M(E)\Id_3$, where~$d_M$ is H\"older continuous and positive on~$I$, and~\eqref{e.DMrate} gives~$\lvert d_M(E)-\kappa\sqrt{4-E^2}\rvert\leq6C_1M^{-0.38}$.
\end{proof}

\subsection{The limit law of every state}

\begin{proof}[Proof of clause~\textup{(ii)} in Theorems~\ref{t.main} and~\ref{t.random}]
The exceptional probabilities in Proposition~\ref{p.evolution} for~$F=F_0$ are summable over the integers~$r$. By the Borel--Cantelli lemma, there is an event of probability one on which the estimate of that proposition holds for all large integers~$r$ and clause~(i) holds. We work on this event, which does not depend on~$\psi$.

\emph{Step 1.} Let~$u$ be finitely supported. We sum the estimate of Proposition~\ref{p.evolution} over the sites~$x,y$ in the support of~$u$. The factors~$e^{\ii q\cdot x/r}$ tend to one on this finite set, uniformly for bounded~$q$. Since~$F_0$ is supported in the interior of~$I'$, we may use~\eqref{e.spectraldensity}, and~$\mu_{F_0(H)u}=F_0^2\mu_u$. Hence, as the integer~$r$ tends to infinity,
\begin{equation}
\label{e.characteristic}
\sum_{x\in\Z^3}e^{\ii q\cdot x/r}\bigl\lVert P_xe^{-\ii r^2tH}F_0(H)u\bigr\rVert^2-\int_{I'}e^{-\lvert t\rvert q\cdot\DM(\lambda)q}\,\mu_{F_0(H)u}(d\lambda)\longrightarrow0\,,
\end{equation}
uniformly for~$\lvert t\rvert\leq1$ and bounded~$q$.

\emph{Step 2.} Let~$\psi$ be a unit vector in the range of~$\one_I(H)$, and let~$u_k$ be finitely supported vectors converging to~$\psi$. Since~$F_0(H)\psi=\psi$, also~$\psi_k\coloneqq F_0(H)u_k\to\psi$. Both terms in~\eqref{e.characteristic} are quadratic forms in~$F_0(H)u$ of operators of norm at most one, so replacing~$\psi_k$ by~$\psi$ changes each by at most~$(1+\lVert\psi_k\rVert)\lVert\psi-\psi_k\rVert$, uniformly in the other variables. Letting~$r\to\infty$ and then~$k\to\infty$ gives~\eqref{e.characteristic} for~$\psi$.

\emph{Step 3.} For~$\lvert s\rvert\geq1$ let~$r$ be the least integer with~$r^2\geq\lvert s\rvert$, and~$t\coloneqq s/r^2\in[-1,1]$. The characteristic function at~$q$ of the law of~$x/\lvert s\rvert^{\nf12}$ is the first term of~\eqref{e.characteristic} at~$q'\coloneqq qr/\lvert s\rvert^{\nf12}$, and~$\lvert q'\rvert\leq2\lvert q\rvert$. Since~$\lvert t\rvert\,q'\cdot\DM q'=q\cdot\DM q$, it converges as~$\lvert s\rvert\to\infty$ to
\begin{equation*}
\int_Ie^{-q\cdot\DM(\lambda)q}\,\mu_\psi(d\lambda)\,,
\end{equation*}
the characteristic function of~$\int_I\Nlaw(0,2\DM(\lambda))\,\mu_\psi(d\lambda)$. L\'evy's continuity theorem gives clause~(ii).

\emph{The diffusive scale.} For real~$r\geq1$ and~$\lvert t\rvert\leq T$, let~$n$ be the least integer above~$r\max\{1,\sqrt T\}$ and~$t'\coloneqq tr^2/n^2\in[-1,1]$. The characteristic function at~$q$ of the law of~$x/r$ at the time~$r^2t$ is the first term of~\eqref{e.characteristic} at~$(n,t',qn/r)$.

This characteristic function therefore converges to that of~$\nu_t\coloneqq\int_I\Nlaw(0,2\lvert t\rvert\DM(\lambda))\,\mu_\psi(d\lambda)$, uniformly for~$\lvert t\rvert\leq T$ and bounded~$q$. Since~$\nu_t$ is weakly continuous in~$t$, L\'evy's theorem along sequences~$r_k\to\infty$,~$t_k\to t$ gives the form of clause~(ii) stated after Theorem~\ref{t.main}, uniformly for~$\lvert t\rvert\leq T$.
\end{proof}

\subsection{The mean square displacement}

\begin{proof}[Proof of clause~\textup{(iii)} in Theorems~\ref{t.main} and~\ref{t.random}]
The limit law of clause~(ii) does not control second moments. We bound fourth moments for the fixed cutoff~$F_0$ and transfer this bound to every smooth~$F$ by Fourier inversion.

\emph{Step 1.} We prove that, almost surely, for all~$y\in\Z^3$, all vectors~$w$ supported at~$y$ and all~$s\in\R$,
\begin{equation}
\label{e.fourthmoment}
\Bigl(\sum_{x\in\Z^3}(1+\lvert x\rvert^2)^2\,\bigl\lVert P_xe^{-\ii sH}F_0(H)w\bigr\rVert^2\Bigr)^{\nf12}\leq C_H(1+\lvert y\rvert)^2(1+\lvert s\rvert)\lVert w\rVert\,.
\end{equation}

By the Borel--Cantelli lemma there is an almost surely finite~$n_*$ such that the estimates of Proposition~\ref{p.preparations}, on~$I'$ with~$\chi=\theta$,~$l=0$ and~$\delta_0$, hold at every integer~$n\geq n_*$. We use them at the energies~$E_k$,~$k\in K$, all in~$I'$, with the width~$\delta_0$.

By homogeneity we may assume~$\lVert w\rVert=1$; then~$w$ is a local preparation of radius zero about~$y$, and~$Z_H\leq1$. For~$\lvert y\rvert\leq n$ and~$\lvert t\rvert\leq1$ the first estimate of the proposition gives
\begin{equation*}
\sum_{x\in\Z^3}\lvert x\rvert^4\,\Bigl\lVert P_xe^{-\ii n^2tH}\theta\Bigl(\frac{H-E_k}{\delta_0}\Bigr)w\Bigr\rVert^2=n^4Z_H\int_{\R^3}\lvert x\rvert^4\,\pi_t(dx)\leq C_Mn^4\,.
\end{equation*}

By the triangle inequality in the norm with the weight~$\lvert x\rvert^2$, over the finitely many terms of~$F_0$, the same bound holds for~$F_0(H)$ with~$C_M$ multiplied by~$\lvert K\rvert^2$. The norm without weight is at most~$\lVert F_0\rVert_\infty=1$ by unitarity.

Given~$y$ and~$s$, we use these bounds for the least integer~$n$ that is at least~$\max\{1,n_*,\lvert y\rvert,\lvert s\rvert^{\nf12}\}$ and for~$t=s/n^2$. Since~$n\leq(n_*+2)(1+\lvert y\rvert)(1+\lvert s\rvert)^{\nf12}$, this proves~\eqref{e.fourthmoment}.

\emph{Step 2.} We transfer~\eqref{e.fourthmoment} to~$\varphi=F(H)\psi$, where~$F\in C^\infty_c(\R)$ is supported in the interior of~$I$ and~$\psi$ is finitely supported. With~$\hat F(a)=\int_\R e^{-\ii aE}F(E)\,dE$ and~$FF_0=F$, the spectral theorem gives
\begin{equation*}
e^{-\ii sH}\varphi=\frac1{2\pi}\int_\R\hat F(a)\,e^{-\ii(s-a)H}F_0(H)\psi\,da\,.
\end{equation*}
We write~$\psi$ as the sum of its finitely many components~$P_y\psi$. Minkowski's inequality in the norm on the left side of~\eqref{e.fourthmoment}, applied first with the weight restricted to~$\lvert x\rvert\leq L$ and then with~$L\to\infty$, and the bound~$1+\lvert s-a\rvert\leq(1+\lvert s\rvert)(1+\lvert a\rvert)$ show that
\begin{equation*}
\Bigl(\sum_{x\in\Z^3}\lvert x\rvert^4\,\bigl\lVert P_xe^{-\ii sH}\varphi\bigr\rVert^2\Bigr)^{\nf12}\leq C_H(1+\lvert s\rvert)\int_\R\lvert\hat F(a)\rvert(1+\lvert a\rvert)\,da\,\sum_{y\in\Z^3}(1+\lvert y\rvert)^2\lVert P_y\psi\rVert\,.
\end{equation*}
The integral is finite because~$F$ is smooth with compact support.

\emph{Step 3.} We may assume~$\varphi\neq0$. Since~$F$ vanishes off~$I$, the vector~$\varphi$ lies in the range of~$\one_I(H)$. For~$\lvert s\rvert\geq1$, let~$\pi^\varphi_s$ give the mass~$\lVert P_xe^{-\ii sH}\varphi\rVert^2$ to the point~$x/\lvert s\rvert^{\nf12}$. By clause~(ii) applied to~$\varphi/\lVert\varphi\rVert$, the measures~$\pi^\varphi_s$ converge weakly to~$\int_I\Nlaw(0,2\DM(\lambda))\,\mu_\varphi(d\lambda)$ as~$\lvert s\rvert\to\infty$.

By Step~2 the fourth moments of~$\pi^\varphi_s$ are bounded uniformly in~$\lvert s\rvert\geq1$, so that~$\lvert x\rvert^2$ is uniformly integrable and the second moments converge:
\begin{equation*}
\frac1{\lvert s\rvert}\sum_{x\in\Z^3}\lvert x\rvert^2\,\bigl\lVert P_xe^{-\ii sH}\varphi\bigr\rVert^2\longrightarrow2\int_I\Tr\DM(\lambda)\,\mu_\varphi(d\lambda)\,.
\end{equation*}
In Theorem~\ref{t.main} the trace is~$3d_M(\lambda)$, and the limit is~$6\int_Id_M\,d\mu_\varphi$.
\end{proof}

\subsection{One energy}

\begin{proof}[Proof of Theorem~\ref{t.local}]
Let~$\chi$ and~$l$ be as in the theorem. We assume that~$M$ also exceeds the threshold of Proposition~\ref{p.preparations} on~$I'$ with~$\chi$,~$l$ and~$\delta_0$; the threshold of the theorem depends only on the law of~$\mathbf c$,~$I$,~$\chi$ and~$l$. By the Borel--Cantelli lemma the estimates of this proposition hold almost surely for all large integers~$n$, simultaneously in all the parameters. We work on this event.

\emph{Integer scales.} Let~$n$ be a large integer,~$\delta\in[n^{-2},\delta_0]$,~$E\in I$,~$\lvert x_0\rvert\leq n$,~$\lvert t\rvert\leq1$ and~$\psi$ a local preparation of radius~$l$ about~$x_0$. Then~$Z_H>0$, and the measure~$Z_H^{-1}\chi^2((\lambda-E)/\delta)\,\mu_\psi(d\lambda)$ is a probability measure on~$[E-\delta,E+\delta]\subset I'$.

We couple the Gaussians at~$\lambda$ and at~$E$ through one standard Gaussian vector. With the second estimate of Proposition~\ref{p.preparations}, the law~$\pi_t$ at the scale~$n$ satisfies
\begin{equation}
\label{e.oneenergy}
\dBL\Bigl(\pi_t\,,\Nlaw\Bigl(\frac{x_0}n,2\lvert t\rvert\DM(E)\Bigr)\Bigr)\leq\frac C{\sqrt{n^2\delta}}+C_Mn^{-c}+C\sup_{\lvert\lambda-E\rvert\leq\delta}\bigl\lVert\DM(\lambda)^{\nf12}-\DM(E)^{\nf12}\bigr\rVert\,.
\end{equation}
Since~$\DM$ is continuous and positive definite on~$I'$, the last term tends to zero as~$\delta\to0$, uniformly in~$E\in I$.

The same holds for the centered second moments. The fourth moments of~$\pi_t$ about~$x_0/n$ and of the Gaussians are bounded by~$C_M$, because~$\lvert x_0/n\rvert\leq1$. For~$L\geq1$, cut off the product of two coordinates of~$x-x_0/n$ by a Lipschitz function of~$\lvert x-x_0/n\rvert$ that equals one up to~$L$ and vanishes beyond~$2L$. The resulting function is bounded by~$4L^2$ and has Lipschitz constant at most~$CL$, so its integrals against the two laws differ by at most~$CL^2$ times their distance~$\dBL$. The cutoff changes either integral by at most~$C_ML^{-2}$. Since~$L$ is arbitrary, the centered second moments of~$\pi_t$ and of the Gaussian in~\eqref{e.oneenergy} differ by a quantity which tends to zero, uniformly in the other parameters, as~$n\to\infty$,~$\delta\to0$ and~$n^2\delta\to\infty$.

\emph{Dilation.} Let~$\Csupp,T\in[0,\infty)$ and a family of widths~$\delta_r$ be as in the theorem, and let~$R\coloneqq\max\{1,\sqrt T,\Csupp\}$. For a real scale~$r$, let~$n$ be the least integer above~$Rr$. For~$\lvert t\rvert\leq T$ and~$\lvert x_0\rvert\leq\Csupp r$, let~$t'\coloneqq tr^2/n^2$. Then
\begin{equation*}
n^2t'=r^2t\,,\qquad\lvert t'\rvert\leq\frac T{R^2}\leq1\,,\qquad\lvert x_0\rvert\leq Rr\leq n\,,\qquad n^2\delta_r\geq R^2r^2\delta_r\,.
\end{equation*}

By~\eqref{e.filtered}, the filtered state and~$Z_H$ at the scale~$r$, the time~$t$ and the width~$\delta_r$ are those at the scale~$n$, the time~$t'$ and the same width.

By~\eqref{e.position}, the law~$\pi_t$ at the scale~$r$ is the image of the law~$\pi_{t'}$ at the scale~$n$ under the dilation~$x\mapsto(n/r)x$. The same dilation maps~$\Nlaw(x_0/n,2\lvert t'\rvert\DM(E))$ to~$\Nlaw(x_0/r,2\lvert t\rvert\DM(E))$. It multiplies the bounded Lipschitz distance by at most~$n/r\leq R+1$ and the centered second moments by~$(n/r)^2$.

As~$r\to\infty$ we have~$n\to\infty$,~$\delta_r\to0$ and~$n^2\delta_r\to\infty$, so that eventually~$\delta_r\in[n^{-2},\delta_0]$, and~$Z_H>0$. Both limits in~\eqref{e.local} therefore follow from the bounds at integer scales, uniformly in~$E,x_0,\psi$ and~$\lvert t\rvert\leq T$.
\end{proof}

\part{Proofs}
\label{part.II}

\section{Walks and the shifted resolvent}
\label{s.M1}\label{s.M1.pairs}

We study the shifted resolvent of~\eqref{e.shifted} for a fixed field~$\mathbf c$ satisfying~\ref{a.C3} and an arbitrary Hermitian input~$H'$. The difficulty in continuing the two-resolvent matrix in time is present even for the walk. At a real energy paired with its conjugate, the reference matrix sends the constant function~$\one$ to~$(1-s)^{-1}\one$ for~$s<1$. We use two Ward identities to remove this singularity from the comparison, and a quadratic form depending on the trace of the shifted resolvent to obtain an estimate with coefficient one.

Let~$\Lambda$ be a cube of side length~$n$ in~$\Z^3$, with the walk~$S$ of Section~\ref{ss.setting}. The walk estimates also hold on coordinate boxes of bounded aspect ratio, with~$n$ the largest side length. We use counting measure, the Euclidean operator norm and the distance~$\lvert x-y\rvert_\infty$. We suppress the dependence on~$\Lambda$ and~$\mathbf c$ throughout this section. Sums over sites are over~$\Lambda$ unless otherwise specified.

\subsection{The positive branch}

On~$\ell^2(\Lambda;\C^M)$, the diagonal of a site function~$f$ acts by multiplication by~$f_x$ on the range of~$P_x$, so that~$\diag(f)=\sum_{x\in\Lambda}f_xP_x$. On~$\ell^2(\Lambda)$ we use the same notation for scalar multiplication at each site. For~$s\in[0,1]$ let~$\tau\coloneqq1-s$. With the input~$H'$ in place of~$H^\Lambda_s$, the equation for the shifted resolvent and its trace field is
\begin{equation}
\label{e.M1.shift}
	G_s(z)=\bigl(H'-z\Id-\tau\diag(Sg(z))\bigr)^{-1}\,,\qquad g_x(z)=M^{-1}\Tr\bigl(P_xG_s(z)\bigr)\,.
\end{equation}
We use~$G_s(\bar z)=G_s(z)^*$, also for the two boundary values at a real energy. For two spectral parameters at the same input and time, let
\begin{equation}
\label{e.M1.pair}
	X_s(z_1,z_2)_{xy}\coloneqq M^{-1}\Tr\bigl(P_xG_s(z_1)P_yG_s(z_2)\bigr)\,.
\end{equation}
Interchanging the parameters transposes the matrix. For the upper parameter~$z$ we write~$X_s^{++}=X_s(z,z)$ and~$X_s^+=X_s(z,\bar z)$. The entries of~$X_s^+$ are~$M^{-1}\lVert P_xG_s(z)P_y\rVert_{\mathrm{HS}}^2$, where the Hilbert--Schmidt norm uses the unnormalized trace. We omit a fixed spectral parameter in~$G_s$ and~$g$.

\begin{proposition}[The shifted resolvent]
\label{p.stability}
Let~$H'$ be Hermitian on~$\ell^2(\Lambda;\C^M)$ and let~$s\in[0,1]$. For~$\Im z>0$, there is a unique solution of~\eqref{e.M1.shift} with~$\Im g\ge0$. It satisfies
\begin{equation}
\label{e.ward}
	\Im g_x=\sum_{y\in\Lambda}X_s(z,\bar z)_{xy}\bigl(\Im z+\tau(S\Im g)_y\bigr)\,.
\end{equation}
The matrix~$\Id-\tau X_s^{++}S$ is invertible. For~$z=E$ real and~$\tau>0$, a solution with~$\tau S\Im g>0$ and~$\Id-\tau X_s^{++}S$ invertible is unique among such solutions and is the limit from the upper half-plane.
\end{proposition}

We call the solution specified in Proposition~\ref{p.stability} the positive branch. We first give both orders of the Ward identity, since the matrix~$X_s^+$ need not be symmetric.

\begin{lemma}
\label{l.M1.ward}
For every solution of~\eqref{e.M1.shift} with~$\eta\coloneqq\Im z\ge0$ and~$\eta\one+\tau S\Im g>0$, we have
\begin{equation}
\label{e.M1.ward.matrix}
	\Im G_s=G_s\diag(\eta\one+\tau S\Im g)G_s^*=G_s^*\diag(\eta\one+\tau S\Im g)G_s\succ0\,.
\end{equation}
In particular,~\eqref{e.ward} holds also with~$(X_s^+)^{\mathrm t}$ in place of~$X_s^+$.
\end{lemma}
\begin{proof}
For a matrix~$Y$, let~$\Im Y\coloneqq(Y-Y^*)/(2\ii)$. Multiplying~$-\Im G_s^{-1}=\diag(\eta\one+\tau S\Im g)$ on the left by~$G_s$ and on the right by~$G_s^*$, or in the opposite order, gives~\eqref{e.M1.ward.matrix}. Take the normalized trace at~$x$ in the two products.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{p.stability}]
Let~$\eta=\Im z>0$. For every trial trace in the product of the closed upper half-disks of radius~$1/\eta$, the imaginary part of the matrix to be inverted in~\eqref{e.M1.shift} is at most~$-\eta\Id$. Its inverse has norm at most~$1/\eta$ and positive definite imaginary part by the same multiplication as in~\eqref{e.M1.ward.matrix}. The map taking the trial trace to the trace of this inverse is continuous and preserves the product. Brouwer's fixed point theorem gives existence. Lemma~\ref{l.M1.ward} gives~\eqref{e.ward} and~$\Im g>0$ for every solution with~$\Im g\ge0$.

For two such solutions, distinguish the second by a tilde and let~$Y_{xy}\coloneqq M^{-1}\Tr(P_xG_sP_y\tilde G_s)$. The resolvent identity and the Hilbert--Schmidt inequality give
\begin{equation*}
	g-\tilde g=\tau YS(g-\tilde g)\,,\qquad \lvert Y_{xy}\rvert\le\sqrt{(X_s^+)_{xy}(\tilde X_s^+)_{yx}}\,.
\end{equation*}
Let~$f\coloneqq\sqrt{\Im g\,\Im\tilde g}$, with pointwise products and square roots. By the Cauchy--Schwarz inequality in each row of~$S$,
\begin{equation*}
	\tau Sf<\sqrt{(\eta\one+\tau S\Im g)(\eta\one+\tau S\Im\tilde g)}\,.
\end{equation*}
Consequently, by a second application of the Cauchy--Schwarz inequality,
\begin{equation*}
	\tau\sum_y\lvert Y_{xy}\rvert(Sf)_y<\sqrt{\bigl(X_s^+(\eta\one+\tau S\Im g)\bigr)_x\bigl((\tilde X_s^+)^{\mathrm t}(\eta\one+\tau S\Im\tilde g)\bigr)_x}=f_x\,.
\end{equation*}
The strict inequality follows since both diagonal blocks at~$x$ have positive definite imaginary part. Thus~$\tau YS$ is a strict contraction in the norm~$\max_x\lvert u_x\rvert/f_x$. This proves uniqueness. For coincident solutions,~$Y=X_s^{++}$, so~$\Id-\tau X_s^{++}S$ is invertible. This matrix is the derivative in~$g$ of the left side minus the right side of the trace equation.

At a real energy with the two stated properties, the implicit function theorem continues the solution to a neighborhood of~$E$. The strict lower bound on~$\eta\one+\tau S\Im g$ persists there, so Lemma~\ref{l.M1.ward} identifies the continuation in the upper half-plane with the unique solution just constructed. This proves both the limit and uniqueness at~$E$.
\end{proof}

The branch depends smoothly on~$H'$,~$z$ and~$\tau$ by the implicit function theorem. At~$H'=0$ and~$s=0$, it is~$G_0(z)=\msc(z)\Id$ for bulk parameters, since~$\msc+1/\msc=-z$ and~$S\one=\one$. At a real bulk energy,~$\msc(E+\ii0)^2$ is outside~$[1,\infty)$ and~$0\preceq S\preceq\Id$ by~\ref{a.C3}, so the required Jacobian is invertible.

\begin{lemma}
\label{l.M1.path}
Let~$(H',z,s)$ vary continuously, starting on the positive branch, with~$\Im z\ge0$ and~$s<1$ whenever~$\Im z=0$. For fixed~$c'>0$ and~$C'<\infty$, the branch continues uniquely along the path as long as
\begin{equation*}
	\Im z\,\one+\tau S\Im g\ge c'\one\,,\qquad \lVert(\Id-\tau X_s^{++}S)^{-1}\rVert\le C'\,.
\end{equation*}
If both inequalities are strict initially, the continuation includes the first point of equality.
\end{lemma}
\begin{proof}
The first inequality bounds~$\lVert G_s\rVert$ by~$1/c'$. At an endpoint of the continuation, every limit point solves~\eqref{e.M1.shift}, since the same lower bound keeps the inverse defined. The second inequality passes to the limit by continuity of the least singular value. Proposition~\ref{p.stability} identifies all limit points, and the implicit function theorem extends the solution if both bounds are strict.
\end{proof}

\begin{lemma}
\label{l.M1.inverse}
On the positive branch with~$\eta\ge0$, let~$v=\Im g$ and~$\varrho\coloneqq\max v/\min v$. If~$\lVert\tau X_s^{++}S\rVert\le\frac12$, then
\begin{equation}
\label{e.M1.end.norms}
	\max\bigl\{\lVert(\Id-\tau X_s^{++}S)^{-1}\rVert_{\infty\to\infty},\lVert(\Id-\tau X_s^{++}S)^{-1}\rVert_{1\to1}\bigr\}\le\bigl\lceil\log_2(\lvert\Lambda\rvert+1)\bigr\rceil\varrho+1\,.
\end{equation}
\end{lemma}
\begin{proof}
Let~$Y=\tau X_s^{++}S$. The two orders of~\eqref{e.ward} in Lemma~\ref{l.M1.ward} and~$\lvert(X_s^{++})_{xy}\rvert\le((X_s^+)_{xy}(X_s^+)_{yx})^{\nf12}$ give~$\tau\lvert X_s^{++}\rvert Sv\le v$, with absolute values taken entrywise. Thus~$\lvert Y\rvert v\le v$ and, since~$X_s^{++}$ and~$S$ are symmetric,~$\lvert Y\rvert^{\mathrm t}Sv\le Sv$, where~$Sv$ takes values between~$\min v$ and~$\max v$. Hence~$\lVert Y^j\rVert_{\infty\to\infty}$ and~$\lVert Y^j\rVert_{1\to1}$ are at most~$\varrho$ for every~$j$. Cutting the Neumann series after~$k\coloneqq\lceil\log_2(\lvert\Lambda\rvert+1)\rceil$ terms and estimating the remainder by~$2\lvert\Lambda\rvert^{\nf12}2^{-k}\le1$ gives~\eqref{e.M1.end.norms}.
\end{proof}

\subsection{The resolvent of the walk}

Fix a compact interval~$I\subset(-2,2)$. We consider~$z_1,z_2$ with real parts in~$I$ and~$\lvert\Im z_1\rvert=\lvert\Im z_2\rvert=\eta\in[0,1]$, specifying upper or lower boundary values when~$\eta=0$. For~$\tau+\eta>0$ let
\begin{equation}
\label{e.M1.walk}
	h\coloneqq(\tau+\eta)^{-\nf12}\,,\qquad \lambda\coloneqq\bigl(\msc(z_1)\msc(z_2)\bigr)^{-1}\,,\qquad K_s(z_1,z_2)\coloneqq(\lambda\Id-sS)^{-1}\,.
\end{equation}
We write~$K_s$ for a fixed pair,~$K_s^+$ for a parameter paired with its conjugate and~$K_s^{++}$ for a repeated upper parameter. For opposite signs, taking the upper parameter first, let
\begin{equation}
\label{e.M1.gap}
	\Delta\coloneqq\frac{z_1-z_2}{2\ii}\,,\qquad v_*(z_1,z_2)\coloneqq\frac{\msc(z_1)-\msc(z_2)}{2\ii}\,.
\end{equation}
We omit the arguments of~$v_*$ for a fixed pair. For~$z_1=E+\ii0$ and~$z_2=E-\ii0$ this gives~$v_*(E)$. Unless indicated otherwise, constants~$c,C>0$ may change from line to line and depend only on~$c_*$,~$I$, the bound on the aspect ratio and, in estimates requiring~$h\le Cn$, the fixed factor in this restriction. They are uniform in the conductances,~$M$,~$n$ and the times.

We first record the scalar bounds which distinguish the two choices of signs. For~$z=E\pm\ii\eta$ as above, the semicircle equation gives~$\lvert\Im\msc(z)\rvert\asymp1$ by continuity up to the bulk, and
\begin{equation*}
	\lvert\msc(z)\rvert^{-2}=1+\frac{\eta}{\lvert\Im\msc(z)\rvert}\,.
\end{equation*}
Thus~$\lvert\msc(z)\rvert\le1$,~$\lvert\lambda\rvert\ge1+\eta$ and~$\lvert s/\lambda\rvert\le\exp(-c/h^2)$. Since~$2S-\Id$ is symmetric and stochastic by~\ref{a.C3}, we have~$0\preceq S\preceq\Id$ and~$\lVert K_s\rVert\le h^2$.

For opposite signs, subtracting the two semicircle equations gives~$\lambda=1+\Delta/v_*$, with~$\Re v_*\ge c$. For every~$u\in[0,1]$,
\begin{equation}
\label{e.M1.symbol}
	\lvert\lambda-su\rvert\asymp\lvert\Delta\rvert+\tau+1-u\,.
\end{equation}
Indeed,~$\lvert\lambda-su\rvert\ge1-su\ge(\tau+1-u)/2$ and~$\lvert\lambda-1\rvert\le2\lvert\lambda-su\rvert$. This argument also applies when~$\Re(\Delta/v_*)<0$. In particular, if~$\eta=0$ and~$\Delta\ne0$, the same inverse defines~$K_1$ for opposite signs.

For equal signs, uniformly in~$0\le s\le1$,
\begin{equation}
\label{e.M1.same}
	\bigl\lvert\bigl((\Id-(s/\lambda)S)^{-1}\bigr)_{xy}\bigr\rvert\le C\exp(-c\lvert x-y\rvert_\infty)\,.
\end{equation}
The arguments of the two semicircle transforms belong to the same closed subinterval of~$(0,\pi)$ or of~$(-\pi,0)$. Thus~$\Re(s/\lambda)\le1-c$, and the expansion
\begin{equation*}
	(\Id-(s/\lambda)S)^{-1}=\frac{2\lambda}{2\lambda-s}\sum_{k\ge0}\Bigl(\frac{s}{2\lambda-s}\Bigr)^k(2S-\Id)^k
\end{equation*}
has ratio of modulus at most~$1-c$. The entry at~$(x,y)$ vanishes in every power of order less than~$\lvert x-y\rvert_\infty$.

The next estimate on the columns of~$K_s$ is used in the fourth-power estimate of Section~\ref{s.M4}. Its dependence on~$h$ comes from summing the square of the Green function over shells in~$\Z^3$.

\begin{lemma}
\label{l.M1.walk}
For every integer~$k\ge1$ and~$x,y\in\Lambda$,
\begin{equation}
\label{e.M1.heat}
	(S^k)_{xy}\le C\bigl((1+k)^{-\nf32}+n^{-3}\bigr)\exp\Bigl(-c\frac{\lvert x-y\rvert_\infty^2}{k}\Bigr)\,.
\end{equation}
For~$K_s$ as in~\eqref{e.M1.walk} with~$h\le Cn$ and either choice of signs,
\begin{equation}
\label{e.M1.kernel}
	\lvert(K_s)_{xy}\rvert\le\frac{C}{1+\lvert x-y\rvert_\infty}\exp\Bigl(-c\frac{\lvert x-y\rvert_\infty}{h}\Bigr)\,,
\end{equation}
\begin{equation}
\label{e.M1.column}
	\lVert K_s\rVert_{1\to2}+\lVert K_s\rVert_{2\to\infty}\le C\sqrt h\,.
\end{equation}
For every fixed~$m\ge0$, the absolute row and column sums of~$\bigl((\lvert x-y\rvert_\infty/h)^m(K_s)_{xy}\bigr)_{x,y\in\Lambda}$ are at most~$C_mh^2$.
\end{lemma}
\begin{proof}
\emph{Step 1.} Let~$Q\subset\Lambda$ be a coordinate box with side lengths~$R_i$,~$i\in\{1,2,3\}$, and let~$R\coloneqq\max_i R_i$. For a function~$f$ of mean~$f_Q$ on~$Q$, we have
\begin{equation}
\label{e.M1.poincare}
	\sum_{x\in Q}\lvert f_x-f_Q\rvert^2\le CR^2\sum_{x,y\in Q}S_{xy}\lvert f_x-f_y\rvert^2\,.
\end{equation}
Indeed, the left side is the sum of squared pair differences divided by~$2\lvert Q\rvert$. Change the coordinates one at a time, telescope on each coordinate line and apply the Cauchy--Schwarz inequality. For an interval of length~$R_i$ each edge occurs in at most~$R_i^2$ ordered pairs on its line, and the line average divides by~$R_i$. The other factor~$R_i$ comes from the length of the telescoping sum. Summing over the remaining coordinates gives~\eqref{e.M1.poincare} since every internal bond has weight at least~$c_*$. On~$\Lambda$ the sum on the right, without~$CR^2$, is~$2\langle f,(\Id-S)f\rangle$. Thus~$\Id-S$ has kernel the constants and is bounded below by~$cn^{-2}\Id$ on~$\one^\perp$.

\smallskip
\emph{Step 2.} Let~$\phi\colon\Z^3\to\Lambda$ fold~$\Z^3$ onto~$\Lambda$ by the reflections in the six planes at distance~$\nf12$ outside its faces. A bond of~$\Z^3$ whose endpoints have distinct images receives the conductance of the image bond. A bond whose endpoints have the same image~$y$ crosses a reflecting plane and receives the conductance of the bond that leaves~$\Lambda$ at~$y$ across the image of this plane. The walk~$\tilde S$ with these conductances has holding probabilities at least~$\nf12$ by~\ref{a.C3}, and~$\sum_{\phi(\tilde y)=y}\tilde S_{\tilde x\tilde y}=S_{\phi(\tilde x)y}$. Hence~$(S^k)_{xy}=\sum_{\phi(\tilde y)=y}(\tilde S^k)_{x\tilde y}$, and~$\tilde S(u\circ\phi)=(Su)\circ\phi$ for functions~$u$ on~$\Lambda$. The conductances of~$\tilde S$ are at least~$c_*$, so that comparison with the simple random walk gives the Poincar\'e inequality on balls. Delmotte's theorems~\cite[Theorems~1.7 and~3.8]{Delmotte1999} then gives~$(\tilde S^k)_{x\tilde y}\le Ck^{-\nf32}\exp(-c\lvert x-\tilde y\rvert_\infty^2/k)$ for~$k\ge1$, with~$C,c$ depending only on~$c_*$. The images of~$y$ are no closer to~$x$ than~$y$, and at most~$C(1+R/n)^3$ of them lie within distance~$R$ of~$x$. Summing over them gives~\eqref{e.M1.heat}. Since~$S$ is symmetric,~$\lVert S^ke_x\rVert_2^2=(S^{2k})_{xx}$, and hence
\begin{equation}
\label{e.M1.row}
	\lVert S^ke_x\rVert_2\le C\bigl((1+k)^{-\nf34}+n^{-\nf32}\bigr)\,.
\end{equation}

\smallskip
\emph{Step 3.} Expand~$K_s=\lambda^{-1}\sum_{k\ge0}(s/\lambda)^k S^k$. For~$R=\lvert x-y\rvert_\infty$, half the exponential decay in~\eqref{e.M1.heat} and in~$\lvert s/\lambda\rvert^k$ gives~$\exp(-cR/h)$ since~$R^2/k+k/h^2\ge2R/h$. Summing the remainder gives
\begin{equation*}
	\sum_{k\ge1} k^{-\nf32}\exp(-cR^2/k)+n^{-3}\sum_{k\ge1}\exp(-ck/h^2)\le\frac{C}{1+R}+Ch^2n^{-3}\,.
\end{equation*}
For the first sum use dyadic intervals below and above~$1+R^2$. Since~$R<n$ and~$h\le Cn$, the second term is at most~$C/(1+R)$. This proves~\eqref{e.M1.kernel}, including the diagonal term~$k=0$. Each shell of radius~$R$ contains at most~$C(1+R)^2$ sites, so the sum of the squared entries in each row or column is at most~$Ch$. The same shell count with the power~$(R/h)^m$ gives the last assertion.
\end{proof}

For the conjugate pair,~$K_s^+\one=(\lvert\msc(z)\rvert^{-2}-s)^{-1}\one$. Every column therefore has Euclidean norm at least~$ch^2n^{-\nf32}$, which explains the restriction on~$h$ in~\eqref{e.M1.column}. Let~$\eps\ge0$,~$h\le Cn$ and let~$X$ be a site matrix with~$\lVert X-K_s\rVert\le\eps h^2$. For every site vector~$f$,
\begin{equation}
\label{e.M1.quadratic}
	\max\bigl\{\lvert f^{\mathrm t}XSf\rvert,\lvert f^{\mathrm t}X^{\mathrm t}Sf\rvert\bigr\}\le C\sqrt h\,\lVert f\rVert_1\lVert f\rVert_2+\eps h^2\lVert f\rVert_2^2\,.
\end{equation}
Indeed, use~\eqref{e.M1.column} on the reference terms and~$\lVert Sf\rVert_2\le\lVert f\rVert_2$ on both differences.

\subsection{Oscillation of the rows}

For a conjugate pair, a linear combination of rows whose coefficients sum to zero is smaller than the estimate obtained by applying~\eqref{e.M1.column} to each row separately, provided the rows are taken at distances small compared with~$h$.

\begin{lemma}
\label{l.M1.oscillation}
There exists~$\vartheta\in(0,\frac12)$ depending only on~$c_*$ and the aspect ratio bound such that, for~$h\le Cn$ and every~$x,y\in\Lambda$,
\begin{equation}
\label{e.M1.oscillation}
	\lVert(e_x-e_y)^{\mathrm t}K_s^+\rVert_2\le C\sqrt h\min\Bigl\{1,\Bigl(\frac{1+\lvert x-y\rvert_\infty}{h}\Bigr)^\vartheta\Bigr\}\,.
\end{equation}
\end{lemma}
\begin{proof}
We first prove a contraction of the oscillation for harmonic functions, including at the faces of~$\Lambda$. We then subtract a solution of a Dirichlet problem to apply the contraction to~$K_s^+f$.

\smallskip
\emph{Step 1.} Fix~$x\in\Lambda$ and let~$Q_R\coloneqq\{y\in\Lambda:\lvert x-y\rvert_\infty\le R\}$. For every sufficiently large integer~$R\le n/8$ and every real~$u$ with~$(\Id-S)u=0$ on~$Q_{4R-1}$, we show that
\begin{equation}
\label{e.M1.harmonic}
	\osc_{Q_R}u\le(1-c)\osc_{Q_{4R}}u\,.
\end{equation}
With~$\phi$ and~$\tilde S$ as in the proof of Lemma~\ref{l.M1.walk}, the function~$u\circ\phi$ is~$\tilde S$-harmonic within distance~$4R-1$ of~$x$, since~$\phi$ fixes~$x$ and does not increase distances to~$x$. By Delmotte's theorems~\cite[Theorems~3.8 and~3.10]{Delmotte1999}, applied to solutions constant in time, there is~$C_{\rm H}$ depending only on~$c_*$ such that, for~$r\ge198$, a function that is nonnegative on the ball of radius~$r+1$ about~$x$ in the graph distance and~$\tilde S$-harmonic on the ball of radius~$r$ has supremum at most~$C_{\rm H}$ times its infimum on the ball of radius~$0.99r$. For~$r=4R-1$ this ball contains~$Q_R$. Applying this to~$u\circ\phi-\min_{Q_{4R}}u$ and~$\max_{Q_{4R}}u-u\circ\phi$, which are nonnegative within distance~$4R$ of~$x$, and adding the two inequalities gives~\eqref{e.M1.harmonic} with~$1-c=(C_{\rm H}-1)/(C_{\rm H}+1)$.

\smallskip
\emph{Step 2.} For real~$f$ with~$\lVert f\rVert_2=1$ let~$u=K_s^+f$. By~\eqref{e.M1.column} and the spectral theorem,
\begin{equation*}
	\lVert u\rVert_\infty\le C\sqrt h\,,\qquad \lVert(\Id-S)u\rVert_2\le1\,.
\end{equation*}
For the second bound use~$1-u'\le\lvert\msc(z)\rvert^{-2}-su'$ for~$0\le u'\le1$. Let~$S_R$ be the compression of~$S$ to~$Q_R$, with~$1\le R\le n/8$. The larger box~$Q_{2R}$ has a fixed fraction of its sites outside~$Q_R$, as is seen in a longest coordinate direction. Applying~\eqref{e.M1.poincare} there to functions supported on~$Q_R$, and using~$S_R\succeq0$, we obtain~$\lVert S_R\rVert\le1-c/R^2$.

Let~$w$ vanish outside~$Q_R$ and solve~$(\Id-S)w=(\Id-S)u$ on~$Q_R$. Then
\begin{equation*}
	\lVert w\rVert_\infty\le\sum_{j\ge0}\lVert S_R^j\rVert_{2\to\infty}\le C\sqrt R\,.
\end{equation*}
Indeed, up to~$\lfloor R^2\rfloor$ the killed walk is dominated entrywise by the original walk and~\eqref{e.M1.row} sums to~$C\sqrt R$. The row norm at~$\lfloor R^2\rfloor$ is at most~$CR^{-\nf32}$, and the remaining sum is bounded by this times~$\sum_{j\ge1}(1-c/R^2)^j$.

\smallskip
\emph{Step 3.} Apply~\eqref{e.M1.harmonic} to~$u-w$ at radius~$\lfloor R/4\rfloor$. For all~$R$ above a fixed constant and at most~$n/8$, this gives
\begin{equation*}
	\osc_{Q_{R/8}}u\le(1-c)\osc_{Q_R}u+C\sqrt R\,.
\end{equation*}
Choose~$0<\vartheta<\frac12$ with~$8^\vartheta(1-c)<1$. Starting at~$\min(h,n/8)\ge ch$, divide the radius successively by eight. After division by~$\sqrt h(R/h)^\vartheta$, the error is bounded by~$C(R/h)^{1/2-\vartheta}$ and the coefficient of the preceding oscillation is strictly less than one. Thus~$\osc_{Q_R}u\le C\sqrt h(R/h)^\vartheta$ at every such radius. Use the smallest of these boxes containing~$y$, including the last box of bounded radius for bounded separations. For~$y$ outside the initial box or bounded~$h$ use~\eqref{e.M1.column}. Taking the supremum over real~$f$ proves~\eqref{e.M1.oscillation}, since~$K_s^+$ is real.
\end{proof}

For complex coefficients~$u_y$, subtracting the row at~$x$ from every row and using~\eqref{e.M1.column} and~\eqref{e.M1.oscillation} gives
\begin{equation}
\label{e.M1.weighted}
	\Bigl\lVert\sum_y u_y e_y^{\mathrm t}K_s^+\Bigr\rVert_2\le C\sqrt h\Bigl(\Bigl\lvert\sum_y u_y\Bigr\rvert+h^{-\vartheta}\sum_y\lvert u_y\rvert(1+\lvert x-y\rvert_\infty)^\vartheta\Bigr)\,.
\end{equation}

\subsection{Continuation of the two-resolvent matrix}

For opposite signs take the upper parameter first as in~\eqref{e.M1.gap}, and let~$v\coloneqq(g(z_1)-g(z_2))/(2\ii)$. For~$X=X_s(z_1,z_2)$ the two orders of the resolvent identity give
\begin{equation}
\label{e.M1.ward.pair}
	X(\Delta\one+\tau Sv)=X^{\mathrm t}(\Delta\one+\tau Sv)=v\,.
\end{equation}
Indeed,~$G_s(z_2)^{-1}-G_s(z_1)^{-1}=2\ii\diag(\Delta\one+\tau Sv)$. Multiply on the left by~$G_s(z_1)$ and on the right by~$G_s(z_2)$, or in the opposite order, and take the normalized trace at each site. When interchanging the parameters we transpose~$X$ and keep the differences~$\Delta,v,v_*$ in the upper-first order. The reference pair~$(v_*\one,K_s)$ satisfies~\eqref{e.M1.ward.pair} since~$\lambda=1+\Delta/v_*$.

For~$s\le s'\le1$ let~$\tau'\coloneqq1-s'$. We define the \emph{continuation} of data~$(v,X)$ satisfying~\eqref{e.M1.ward.pair} by keeping~$v$ and replacing~$X$ by
\begin{equation}
\label{e.M1.continue}
	\mathcal Y\coloneqq\bigl(\Id-(s'-s)XS\bigr)^{-1}X=X\bigl(\Id-(s'-s)SX\bigr)^{-1}
\end{equation}
whenever the inverse exists. For equal signs we continue~$X$ alone by the same formula. The admissible times satisfy~$\lvert\Delta\rvert+\tau'>0$ for opposite signs and~$\eta+\tau'>0$ for equal signs. We distinguish this operation on matrices from solving~\eqref{e.M1.shift} along a path. In particular, when~$\eta=0$ and~$\Delta\ne0$, continuation to~$s'=1$ need not involve a shifted resolvent at time one.

The continuation sends~$K_s$ to~$K_{s'}$ and preserves~\eqref{e.M1.ward.pair} with~$\tau'$ in place of~$\tau$, since~$X(\Delta\one+\tau'Sv)=(\Id-(s'-s)XS)v$ and the same identity holds for~$X^{\mathrm t}$. Two successive continuations agree with the direct one. Indeed, for~$s''\ge s'$,
\begin{equation}
\label{e.M1.compose}
	\bigl(\Id-(s'-s)XS\bigr)\bigl(\Id-(s''-s')\mathcal Y S\bigr)=\Id-(s''-s)XS\,.
\end{equation}

We will use the cancellation also when the coefficients of the shift and of the continuation vary together. Replace~$\tau S$ in~\eqref{e.M1.shift} by a real symmetric site matrix~$\Phi_0$ and~$(s'-s)S$ in~\eqref{e.M1.continue} by~$\Phi_1$, with~$\Phi_0-\Phi_1=\tau'S$. Wherever the solutions and the inverse exist,
\begin{equation}
\label{e.M1.residual}
	\mathcal Y(\Delta\one+\tau'Sv)=\mathcal Y^{\mathrm t}(\Delta\one+\tau'Sv)=v\,.
\end{equation}
Indeed, subtracting the inverses gives~$X(\Delta\one+\Phi_0v)=X^{\mathrm t}(\Delta\one+\Phi_0v)=v$. Subtract~$X\Phi_1v$ in the first identity and~$X^{\mathrm t}\Phi_1v$ in the second, and use~$\mathcal Y^{\mathrm t}=(\Id-X^{\mathrm t}\Phi_1)^{-1}X^{\mathrm t}$.

\begin{lemma}
\label{l.M1.majorization}
For two solutions on the branches of Proposition~\ref{p.stability}, including their adjoints, and~$\eta+\tau'>0$, the continuation exists and satisfies
\begin{equation}
\label{e.M1.majorization}
	\lvert\mathcal Y(z_1,z_2)_{xy}\rvert\le\sqrt{\mathcal Y(z_1,\bar z_1)_{xy}\mathcal Y(\bar z_2,z_2)_{xy}}\,.
\end{equation}
For an upper parameter~$z$ with~$\eta>0$, at~$s'=1$ both sums of~$\mathcal Y(z,\bar z)$ equal~$\Im g(z)/\eta$.
\end{lemma}
\begin{proof}
For~$\eta>0$, the Ward identity gives~$(s'-s)X_s^+S\Im g\le\Im g-\eta X_s^+\one<\Im g$, since every row of blocks of~$G_s$ is nonzero. For~$\eta=0$ the left side equals~$((s'-s)/\tau)\Im g$ and~$s'-s<\tau$. The same bounds hold for the transpose. Thus both series converge in the operator norm associated with~$\max_x\lvert f_x\rvert/\Im g_x$.

For a general pair let~$X=X_s(z_1,z_2)$. Expand~$\sum_{k\ge0}(s'-s)^kX(SX)^k$ over the intermediate sites. By~\eqref{e.M1.pair} and the Hilbert--Schmidt inequality every entry of~$X$ satisfies the bound in~\eqref{e.M1.majorization} with the initial matrices. Split every factor~$S_{xy}$ into two square roots and apply the Cauchy--Schwarz inequality over the paths and over~$k$. This gives absolute convergence and~\eqref{e.M1.majorization}. Multiplying the series on the right by~$(s'-s)S$ gives the inverse series without its constant term, so the inverse exists even if~$X$ is singular. The last assertion follows from~\eqref{e.M1.ward.pair} at~$\tau'=0$.
\end{proof}

\subsection{The distance between two pairs}

For a real energy paired with its conjugate,~\eqref{e.M1.ward.pair} gives~$\tau X_s^+S\Im g=\Im g$. Thus the inverse in~\eqref{e.M1.continue} is singular at~$s'=1$. Even before time one, comparing the inverses in operator norm alone leads to a factor which grows as~$\tau'/\tau$ tends to zero. We compare~$\Id-\tau XS$ with its value for the walk after a change of variables which makes both sums vanish at a real conjugate pair.

Fix a grid, by which we mean a partition of~$\Lambda$ into nonempty cells~$Q$, and let~$\mathcal Q$ average on each cell. For every site function~$f$, the matrix~$\diag(f)\mathcal Q$ is a direct sum of matrices of rank at most one, so
\begin{equation}
\label{e.M1.rms}
	\lVert\diag(f)\mathcal Q\rVert=\max_Q\Bigl(\frac1{\lvert Q\rvert}\sum_{x\in Q}\lvert f_x\rvert^2\Bigr)^{\nf12}\,.
\end{equation}
For opposite signs with~$\lvert\Delta\rvert+\tau>0$, let
\begin{equation}
\label{e.M1.transform}
	\alpha_\tau\coloneqq\frac{\Delta}{\Delta+\tau v_*}\,,\qquad \T_\tau\coloneqq\Id+\frac{\tau}{\Delta+\tau v_*}\diag(v-v_*\one)\mathcal Q\,,\qquad \mathcal S_\tau\coloneqq\Id+S(\T_\tau-\Id)\,.
\end{equation}
By~\eqref{e.M1.symbol} at~$u=1$,~$\lvert\Delta+\tau v_*\rvert\asymp\lvert\Delta\rvert+\tau$. The two matrices to be compared with their values at~$(v_*\one,K_s)$ are
\begin{equation}
\label{e.M1.centred}
	C_\tau\coloneqq\mathcal S_\tau^{\mathrm t}(\Id-\tau XS)\T_\tau\,,\qquad C_\tau^\circ\coloneqq C_\tau-\alpha_\tau\diag(\T_\tau^{\mathrm t}\one)\,.
\end{equation}
For complex data, too, the transpose acts without conjugation. We write~$\T^{-\mathrm t}$ for the transpose of the inverse when it exists. A subscript~$*$ on~$C_\tau$ denotes evaluation at the reference. In particular,~$C_{\tau,*}=\Id-\tau K_sS$.

For a real symmetric positive semidefinite matrix~$\Phi$, let~$\lVert Y\rVert_\Phi$ be the relative norm of Section~\ref{ss.setting}. This norm is finite precisely when~$Y$ and~$Y^{\mathrm t}$ annihilate~$\ker\Phi$. It then equals~$\lVert\Phi^{-\nf12}Y\Phi^{-\nf12}\rVert$, where inverse powers of a nonnegative form act on the orthogonal complement of its kernel and are extended by zero on the kernel. We use the relative norm~$\lVert\cdot\rVert_\tau$ for the form
\begin{equation}
\label{e.M1.energy}
	\mathcal E_\tau\coloneqq(\Id-S+\lvert\Delta\rvert\Id)\bigl(\Id-S+(\lvert\Delta\rvert+\tau)\Id\bigr)^{-1}\,.
\end{equation}
At~$\Delta=0$, finiteness requires both row and column sums to vanish. When comparing different spectral pairs we indicate explicitly which value of~$\Delta$ is used in the norm. For~$a\ge0$ we write~$\mathcal E_{\tau,a}$ and~$\lVert\cdot\rVert_{\tau,a}$ for~\eqref{e.M1.energy} and its relative norm with~$a$ in place of~$\lvert\Delta\rvert$.

For two sets of data at the same parameters, time and grid, write~$[\,\cdot\,]$ for the difference of the indicated quantities. The distance~$\dist_\tau$ for opposite signs is
\begin{equation}
\label{e.M1.distance}
	\lVert\diag([v])\mathcal Q\rVert+(\tau+\lvert\Delta\rvert)\lVert[X]\rVert+\lVert[C_\tau]\rVert_\tau\,.
\end{equation}
For equal signs we take~$\dist_\tau=(\tau+\eta)\lVert[X]\rVert$ and the reference is~$K_s$. When the time is fixed we write~$\dist$.

\begin{lemma}
\label{l.M1.sums}
For data satisfying~\eqref{e.M1.ward.pair}, both sums of~$C_\tau^\circ$ vanish. For two such pairs,
\begin{equation}
\label{e.M1.diagonal}
	[C_\tau]\one=[C_\tau]^{\mathrm t}\one=\frac{\alpha_\tau\tau}{\Delta+\tau v_*}\mathcal Q[v]\,,\qquad \lVert[C_\tau-C_\tau^\circ]\rVert_\tau\le C\lVert\mathcal Q[v]\rVert_\infty\,.
\end{equation}
The same conclusions hold at~$\tau'$ in~\eqref{e.M1.residual}.
\end{lemma}
\begin{proof}
Since~$\mathcal Q\one=S\one=\one$,
\begin{equation*}
	\T_\tau\one=\frac{\Delta\one+\tau v}{\Delta+\tau v_*}\,,\qquad \mathcal S_\tau\one=S\T_\tau\one\,,\qquad \mathcal S_\tau^{\mathrm t}\one=\T_\tau^{\mathrm t}\one\,.
\end{equation*}
By~\eqref{e.M1.ward.pair}, both~$(\Id-\tau XS)\T_\tau\one$ and~$(\Id-\tau SX^{\mathrm t})\mathcal S_\tau\one$ equal~$\alpha_\tau\one$. Thus both sums of~$C_\tau$ are~$\alpha_\tau\T_\tau^{\mathrm t}\one$. This is precisely the diagonal removed in~$C_\tau^\circ$ in~\eqref{e.M1.centred}. Subtraction gives~\eqref{e.M1.diagonal}, since~$\mathcal Q$ is symmetric,~$\lvert\alpha_\tau\rvert\le C\lvert\Delta\rvert/(\lvert\Delta\rvert+\tau)$ and~$\mathcal E_\tau\succeq\lvert\Delta\rvert(\lvert\Delta\rvert+\tau)^{-1}\Id$. For~$\Delta=0$ the subtracted diagonal vanishes identically.
\end{proof}

Here are some consequences of~\eqref{e.M1.energy} used when the time varies. The eigenvalue corresponding to~$u\in[0,1]$ of~$\Id-S$ is~$(u+\lvert\Delta\rvert)/(u+\lvert\Delta\rvert+\tau)$. It increases with~$\lvert\Delta\rvert$, and~$\lvert\Delta\rvert\ge\eta$. Thus, if~$h_0\le h\le2h_0$, the spectral theorem gives
\begin{equation}
\label{e.M1.floor}
	\mathcal E_\tau\succeq\frac12\min\{\Id,h_0^2(\Id-S)\}\,,\qquad \mathcal E_\tau\succeq\eta h^2\Id\,.
\end{equation}
For two times in this range with~$\tau'\le\tau$ we have~$\mathcal E_\tau\preceq\mathcal E_{\tau'}\preceq4\mathcal E_\tau$, by the ratio of the two denominators. If~$\lvert\Delta\rvert\ge n^{-2}$, then~$\lVert\mathcal E_\tau^{-1}\rVert\le1+\tau n^2$. For every~$\Delta$, the inverse on~$\one^\perp$ has norm at most~$1+C\tau n^2$ by~\eqref{e.M1.poincare}. The latter bound suffices for matrices with both sums zero even when~$0<\lvert\Delta\rvert<n^{-2}$. Thus, for~$a\ge0$ and~$0\le\tau'\le\tau$ with~$a+\tau'>0$,
\begin{equation}
\label{e.M1.norms}
	\lVert Y\rVert_{\tau,a}\le(1+C\tau n^2)\lVert Y\rVert\,,\qquad \lVert Y\rVert_{\tau,a}\le\bigl(1+Cn^2(\tau-\tau')\bigr)\lVert Y\rVert_{\tau',a}
\end{equation}
if both sums of~$Y$ vanish, and the first bound holds for every~$Y$ if~$a\ge n^{-2}$. The second follows from the ratio~$1+(\tau-\tau')/(u+a+\tau')$ of the two denominators, since~$u\ge cn^{-2}$ on~$\one^\perp$.

\subsection{The comparison at a real energy}

To continue a real conjugate pair through arbitrarily many changes of length, we need to preserve the preceding error with coefficient one. We use a second matrix in which the change in time acts by the same scalar function on the matrix and on the positive form used to measure its error.

For opposite signs and~$\tau>0$, whenever the indicated inverse exists, define the transfer matrix and the comparison matrix by
\begin{equation}
\label{e.M1.transfer}
	\mathcal F_\tau\coloneqq\Id-\bigl(\Id+\tau X(\Id-S)\bigr)^{-1}\tau X\,,\qquad \mathcal C_\tau\coloneqq\T_\tau^{\mathrm t}\mathcal F_\tau\T_\tau\,.
\end{equation}
At fixed time we often omit the subscript~$\tau$ on~$\T_\tau,\mathcal S_\tau,\mathcal F_\tau$ and~$\mathcal C_\tau$. The two comparison matrices~$\mathcal C_\tau$ and~$C_\tau$ have the same sums. Indeed,
\begin{equation}
\label{e.M1.factor}
	\mathcal F_\tau=\bigl(\Id+\tau X(\Id-S)\bigr)^{-1}(\Id-\tau XS)\,.
\end{equation}
By~\eqref{e.M1.ward.pair}, this gives~$\mathcal F_\tau(\Delta\one+\tau v)=\Delta\one$. The same identity holds for~$\mathcal F_\tau^{\mathrm t}$, since transposing~\eqref{e.M1.transfer} replaces~$X$ by~$X^{\mathrm t}$ in the formula for~$\mathcal F_\tau$. Consequently,
\begin{equation}
\label{e.M1.transfer.sums}
	\mathcal C_\tau\one=\mathcal C_\tau^{\mathrm t}\one=\alpha_\tau\T_\tau^{\mathrm t}\one\,.
\end{equation}
This holds also for the continuation in~\eqref{e.M1.residual} at~$\tau'>0$ wherever the transfer is defined.

For a real conjugate pair let~$\Delta=0$,~$v>0$ and let~$X$ have nonnegative entries and satisfy~\eqref{e.M1.ward.pair}, as for~$v=\Im g$ and~$X=X_s^+$. The transform~$\T=\Id+\diag(v/v_*-\one)\mathcal Q$ is independent of~$\tau$ at fixed~$v$. Its determinant on each cell is the mean of~$v/v_*$ there, by the rank-one determinant formula. It is therefore invertible. Let
\begin{equation}
\label{e.M1.reference}
	\mathcal K\coloneqq\T^{-\mathrm t}(\Id-S)\T^{-1}\,,\qquad \mathcal F_{*,\tau}\coloneqq\mathcal K(\mathcal K+\tau\Id)^{-1}\,,\qquad \mathcal U_\tau\coloneqq\T^{\mathrm t}\mathcal F_{*,\tau}\T\,.
\end{equation}
The form~$\mathcal F_{*,\tau}$ depends on the actual trace through~$\T$. Its kernel is spanned by~$v$, since~$\T\one=v/v_*$. Hence~$\mathcal U_\tau$ has kernel the constants. This conclusion holds for any real invertible transform of this form, also under the perturbations in~\eqref{e.M1.residual}, independently of the existence of the transfer. By~\eqref{e.M1.transfer.sums}, the \emph{relative error}
\begin{equation}
\label{e.M1.error}
	\eps(\tau)\coloneqq\lVert\mathcal C_\tau-\mathcal U_\tau\rVert_{\mathcal U_\tau}=\lVert\mathcal F_\tau-\mathcal F_{*,\tau}\rVert_{\mathcal F_{*,\tau}}
\end{equation}
is finite when the transfer is defined. The equality follows by applying~$\T$ to both test vectors in the definition of the relative norm. At~$X=K_s^+$,~$\mathcal F_\tau=\mathcal E_\tau$, since~$(K_s^+)^{-1}=\Id-sS$ at a real energy.

\begin{proposition}[Continuation]
\label{p.continuation}
Fix the spectral parameters and grid. There exist~$R_0>0$ and~$C<\infty$ such that, within distance~$R_0$ of the reference, the continuation~\eqref{e.M1.continue} exists at every admissible~$s'$ and is~$C$-Lipschitz from~$\dist_\tau$ to~$\dist_{\tau'}$. For equal signs the Lipschitz bound is~$C(\tau'+\eta)/(\tau+\eta)$.

Consider a chain of admissible continuations. At the end of each step, including the last, suppose that the continued data and the new data are both within~$R_0$ of the reference at that time. The distance between the last data and the direct continuation of the initial data is at most~$C$ times the sum of the distances between continued and new data at the ends of the steps.

\label{p.M1.nonincrease}For a real conjugate pair with~$\eps(\tau)\le1$ and~$0<\tau'\le\tau$, the continuation has~$\eps(\tau')\le\eps(\tau)$.
\end{proposition}

The smallness of~$R_0$ is needed for the comparison of two continuations. The last assertion uses only the bound in~\eqref{e.M1.error} and the positivity of the data specified above. We prove it first.

\begin{proof}[Proof of the relative error estimate in Proposition~\ref{p.continuation}]
Let~$\iota\coloneqq\tau'/\tau$. The nonnegative matrix~$(s'-s)XS$ has norm~$1-\iota$ in the supremum norm with weight~$v$, by~\eqref{e.M1.ward.pair}. Thus~$\mathcal Y$ exists. The transfer at the new time satisfies
\begin{equation}
\label{e.M1.fraction}
	\mathcal F_{\tau'}=\mathcal F_\tau\bigl(\iota\Id+(1-\iota)\mathcal F_\tau\bigr)^{-1}\,.
\end{equation}
Indeed, multiplying~$\Id+\tau'\mathcal Y(\Id-S)$ on the left by~$\Id-(s'-s)XS$ gives
\begin{equation*}
	\Id-(s'-s)XS+\tau'X(\Id-S)=\bigl(\Id+\tau X(\Id-S)\bigr)\bigl(\iota\Id+(1-\iota)\mathcal F_\tau\bigr)\,.
\end{equation*}
Using~\eqref{e.M1.factor} gives~\eqref{e.M1.fraction} once we check invertibility of its denominator. By~\eqref{e.M1.reference} the same fractional map sends~$\mathcal F_{*,\tau}$ to~$\mathcal F_{*,\tau'}$.

Both matrices annihilate~$v$ and preserve~$v^\perp$ by~\eqref{e.M1.transfer.sums} and invertibility of~$\T$. On the span of~$v$ the denominator is~$\iota\Id$. On~$v^\perp$ let
\begin{equation*}
	\Phi\coloneqq\mathcal F_{*,\tau}^{-\nf12}(\mathcal F_\tau-\mathcal F_{*,\tau})\mathcal F_{*,\tau}^{-\nf12}\,,\qquad \Psi\coloneqq(1-\iota)\mathcal F_{*,\tau}\bigl(\iota\Id+(1-\iota)\mathcal F_{*,\tau}\bigr)^{-1}\,.
\end{equation*}
We have~$\lVert\Phi\rVert=\eps(\tau)\le1$ and~$0\preceq\Psi\prec\Id$. Conjugating the denominator in~\eqref{e.M1.fraction} on the left by~$\mathcal F_{*,\tau}^{-\nf12}$ and on the right by~$\mathcal F_{*,\tau}^{\nf12}$ gives
\begin{equation*}
	(\Id+\Phi\Psi)\bigl(\iota\Id+(1-\iota)\mathcal F_{*,\tau}\bigr)\,,
\end{equation*}
which is invertible. Subtract the two fractions, multiplying the difference of the numerators on the left and right by the respective inverse denominators and by the scalar~$\iota$. Since~$\Id-\Psi=\iota(\iota\Id+(1-\iota)\mathcal F_{*,\tau})^{-1}$, the resulting difference normalized on both sides by~$\mathcal F_{*,\tau'}^{-\nf12}$ is
\begin{equation*}
	(\Id-\Psi)^{\nf12}(\Id+\Phi\Psi)^{-1}\Phi(\Id-\Psi)^{\nf12}\,.
\end{equation*}
For a vector~$f\in v^\perp$, let~$w=(\Id+\Phi\Psi)^{-1}\Phi(\Id-\Psi)^{\nf12}f$. Then
\begin{equation*}
	w=\Phi\bigl((\Id-\Psi)^{\nf12}f-\Psi w\bigr)\,,\qquad \lVert w\rVert_2^2\le\eps(\tau)^2\bigl(\lVert f\rVert_2^2+\lVert\Psi^{\nf12}w\rVert_2^2\bigr)\,.
\end{equation*}
Indeed, the row operator~$\bigl((\Id-\Psi)^{\nf12},-\Psi^{\nf12}\bigr)$ times its adjoint is the identity. Subtracting~$\lVert\Psi^{\nf12}w\rVert_2^2$ gives~$\lVert(\Id-\Psi)^{\nf12}w\rVert_2\le\eps(\tau)\lVert f\rVert_2$, as desired. We used nonnegativity of the entries of~$X$ only to obtain existence of the continuation. The estimate holds without symmetry of~$X$.
\end{proof}

\subsection{Uniform stability of the continuation}

We compare two continuations at a common time~$s'$. The two factors obtained by differentiating an inverse can each grow like~$\tau/\tau'$. The following lemma shows how the relative norm reduces these losses to square roots, whose product is canceled by the coefficient of the derivative.

Let~$\tau>0$,~$0\le\tau'\le\tau$ and~$\lvert\Delta\rvert+\tau'>0$. For~$\iota=\tau'/\tau$ and site matrices~$\Phi,\Psi$, let
\begin{equation}
\label{e.M1.interpolate}
	\Upsilon\coloneqq\iota\Id+(1-\iota)\mathcal E_\tau\,,\qquad \mathcal W\coloneqq\iota\Psi+(1-\iota)\Phi\,.
\end{equation}
Thus~$\Upsilon\succeq\mathcal E_\tau$,~$\Upsilon\succeq\iota\Id$ and~$\mathcal E_{\tau'}=\mathcal E_\tau\Upsilon^{-1}$. The first use of the lemma is with~$\Phi=C_\tau$ and~$\Psi=\mathcal S_\tau^{\mathrm t}\T_\tau$. The second is with~$\Phi=\mathcal C_\tau$ and~$\Psi=\T^{\mathrm t}\T$ at a real conjugate pair.

\begin{lemma}
\label{l.M1.segment}
Let~$\Phi_*$ be either~$C_{\tau,*}$ or~$\mathcal E_\tau$. If~$\lVert\Psi-\Id\rVert+\lVert\Phi-\Phi_*\rVert_\tau\le c$ for sufficiently small~$c$, then~$\mathcal W$ is invertible and
\begin{equation}
\label{e.M1.inverse}
	\lVert\Upsilon^{\nf12}\mathcal W^{-1}\Upsilon^{\nf12}\rVert\le C\,.
\end{equation}
For two pairs in this neighborhood of the same reference,
\begin{equation}
\label{e.M1.segment}
	\lVert[\Phi\mathcal W^{-1}\Psi]\rVert_{\tau'}\le C\bigl(\lVert[\Phi]\rVert_\tau+\lVert[\Psi]\rVert\bigr)\,.
\end{equation}
\end{lemma}
\begin{proof}
We first estimate the inverse at the reference. To estimate its variation, we split the spectrum of~$\mathcal E_\tau$ at~$\iota$, where the two terms in~\eqref{e.M1.interpolate} are of comparable size for small~$\iota$.

\smallskip
\emph{Step 1.} In the case~$\Phi_*=C_{\tau,*}$, the symbols of~$\Phi_*$ and~$\iota\Id+(1-\iota)\Phi_*$ at a spectral value~$u$ of~$S$ are
\begin{equation*}
	\frac{\lambda-u}{\lambda-su}\,,\qquad \frac{\lambda-s'u}{\lambda-su}\,.
\end{equation*}
By~\eqref{e.M1.symbol}, their moduli are comparable to the symbols of~$\mathcal E_\tau$ and~$\Upsilon$, respectively. For~$\Phi_*=\mathcal E_\tau$ these comparisons are equalities. Thus~$\lVert\Phi\rVert_\tau\le C$, and~\eqref{e.M1.inverse} holds at the reference. Since
\begin{equation*}
	\bigl\lVert\Upsilon^{-\nf12}\bigl(\iota(\Psi-\Id)+(1-\iota)(\Phi-\Phi_*)\bigr)\Upsilon^{-\nf12}\bigr\rVert\le\lVert\Psi-\Id\rVert+\lVert\Phi-\Phi_*\rVert_\tau\,,
\end{equation*}
the inverse bound persists throughout the indicated neighborhood. If~$\iota=0$, then~$\mathcal E_{\tau'}=\Id$ and~$\Phi\mathcal W^{-1}\Psi=\Psi$, which proves~\eqref{e.M1.segment} in this case.

\smallskip
\emph{Step 2.} For~$\iota>0$, we prove
\begin{equation}
\label{e.M1.products}
	\lVert\mathcal E_{\tau'}^{-\nf12}\Psi\mathcal W^{-1}\mathcal E_\tau^{\nf12}\rVert\le C\iota^{-\nf12}\,,\qquad \lVert\mathcal E_{\tau'}^{-\nf12}\Phi\mathcal W^{-1}\rVert\le C\,.
\end{equation}
On the output subspace where~$\mathcal E_\tau>\iota\Id$, we have~$\mathcal E_{\tau'}\succeq\frac12\Id$. The first estimate follows from~\eqref{e.M1.inverse} using~$\lVert\Upsilon^{-\nf12}\rVert\le\iota^{-\nf12}$ and~$\lVert\Upsilon^{-\nf12}\mathcal E_\tau^{\nf12}\rVert\le1$. For the second estimate, if~$\iota\le\frac12$, use
\begin{equation}
\label{e.M1.split}
	\iota\Psi\mathcal W^{-1}=\Id-(1-\iota)\Phi\mathcal W^{-1}
\end{equation}
and~$\iota\lVert\mathcal W^{-1}\rVert\le C$. For~$\iota>\frac12$ the inverse is bounded.

Let~$P$ be the spectral projection of~$\mathcal E_\tau$ on~$(0,\iota]$. We have~$\lVert P\mathcal E_{\tau'}^{-\nf12}\mathcal E_\tau^{\nf12}\rVert=\lVert P\Upsilon^{\nf12}\rVert\le\sqrt{2\iota}$. Factor~$\Phi$ through~$\mathcal E_\tau^{\nf12}$ on both sides, using~$\lVert\Phi\rVert_\tau\le C$. By~\eqref{e.M1.inverse},
\begin{equation*}
	\lVert P\mathcal E_{\tau'}^{-\nf12}\Phi\mathcal W^{-1}\Upsilon^{\nf12}\rVert\le C\sqrt\iota\,.
\end{equation*}
Removing~$\Upsilon^{\nf12}$ gives the second bound of~\eqref{e.M1.products} on this subspace. Replacing it by~$\mathcal E_\tau^{\nf12}$ keeps the factor~$\sqrt\iota$, so~\eqref{e.M1.split} gives the first bound. When~$\Delta=0$,~$\one^{\mathrm t}\Phi=0$ and~\eqref{e.M1.split} imply that both products have range in~$\one^\perp$ before the inverse square root is applied. Applying the estimates to~$\Phi^{\mathrm t},\Psi^{\mathrm t}$ and transposing gives the two bounds with the order of the factors reversed, including the corresponding kernel conditions.

\smallskip
\emph{Step 3.} The segment joining the two pairs stays in the same neighborhood. By~\eqref{e.M1.split} we have~$\Phi\mathcal W^{-1}\Psi=\Psi\mathcal W^{-1}\Phi$. Differentiation along the segment gives
\begin{equation*}
	\frac{d}{du}\bigl(\Phi\mathcal W^{-1}\Psi\bigr)=\iota\Psi\mathcal W^{-1}\dot\Phi\mathcal W^{-1}\Psi+(1-\iota)\Phi\mathcal W^{-1}\dot\Psi\mathcal W^{-1}\Phi\,,
\end{equation*}
where~$u\in[0,1]$ parametrizes the segment. Insert the two factors~$\mathcal E_\tau^{\nf12}$ of~$\dot\Phi$ and use~\eqref{e.M1.products} in both orders. The coefficient~$\iota$ cancels the two factors~$\iota^{-\nf12}$, and the second term is bounded in the relative norm by~$C\lVert\dot\Psi\rVert$. Integration proves~\eqref{e.M1.segment}.
\end{proof}

\begin{proof}[Proof of the stability and summation estimates in Proposition~\ref{p.continuation}]
For opposite signs we first keep the transforms at time~$s$, so that Lemma~\ref{l.M1.segment} applies. We then change the transforms to those at~$s'$. The difference of their scalar coefficients will compensate for the small eigenvalues of~$\mathcal E_{\tau'}$.

\smallskip
\emph{Step 1.} Suppose~$\tau>0$, the case~$\tau=0$ being the identity. For data within~$R_0$ of the reference in~\eqref{e.M1.distance}, both~$\T_\tau$ and~$\mathcal S_\tau$ are within~$CR_0$ of~$\Id$ by~\eqref{e.M1.rms} and~\eqref{e.M1.transform}. Their differences for the two pairs are bounded by~$C\lVert\diag([v])\mathcal Q\rVert$. For~$\Phi=C_\tau$ and~$\Psi=\mathcal S_\tau^{\mathrm t}\T_\tau$, choose~$R_0$ small enough that the hypotheses of Lemma~\ref{l.M1.segment} hold with~$\Phi_*=C_{\tau,*}$. We have
\begin{equation}
\label{e.M1.identify}
	\mathcal W=\mathcal S_\tau^{\mathrm t}\bigl(\Id-(s'-s)XS\bigr)\T_\tau\,,\qquad \mathcal Y=\T_\tau\mathcal W^{-1}\mathcal S_\tau^{\mathrm t}X\,,
\end{equation}
so the continuation exists. Since~$\Id-\tau'\mathcal Y S=(\Id-(s'-s)XS)^{-1}(\Id-\tau XS)$, we get
\begin{equation*}
	\mathcal S_\tau^{\mathrm t}(\Id-\tau'\mathcal Y S)\T_\tau=\Psi\mathcal W^{-1}\Phi=\Phi\mathcal W^{-1}\Psi\,.
\end{equation*}
By~\eqref{e.M1.segment}, the difference of these matrices in~$\lVert\cdot\rVert_{\tau'}$ is at most~$C$ times the distance at~$\tau$. Comparing each to the continuation of the reference also bounds its relative norm by~$C$, by the symbol comparison in Step~1 of Lemma~\ref{l.M1.segment}.

\smallskip
\emph{Step 2.} To recover~$C_{\tau'}$, multiply the last display on the right by~$\T_\tau^{-1}\T_{\tau'}$ and on the left by the transpose of~$\mathcal S_\tau^{-1}\mathcal S_{\tau'}$. If~$\Delta=0$ both factors are the identity. Otherwise,
\begin{equation*}
	\Bigl\lvert\frac{\tau'}{\Delta+\tau'v_*}-\frac{\tau}{\Delta+\tau v_*}\Bigr\rvert=\frac{(\tau-\tau')\lvert\Delta\rvert}{\lvert\Delta+\tau'v_*\rvert\lvert\Delta+\tau v_*\rvert}\le\frac{C\lvert\Delta\rvert}{\lvert\Delta\rvert+\tau'}\,.
\end{equation*}
It follows from~\eqref{e.M1.transform} that~$\T_\tau^{-1}(\T_{\tau'}-\T_\tau)$ has norm at most the last bound times~$CR_0$, and its difference between the two data sets is bounded by the same bound times~$C\lVert\diag([v])\mathcal Q\rVert$. The estimates hold also for~$\mathcal S$. Multiplication on the left by~$\mathcal E_{\tau'}^{\nf12}$ and on the right by~$\mathcal E_{\tau'}^{-\nf12}$ introduces at most~$\sqrt{(\lvert\Delta\rvert+\tau')/\lvert\Delta\rvert}$. Thus the two changes of variables are bounded and Lipschitz in the norm needed for multiplying the expression in Step~1. This proves the estimate for~$[C_{\tau'}]$.

\smallskip
\emph{Step 3.} By~\eqref{e.M1.inverse} and the inverse difference formula,
\begin{equation*}
	\lVert\Upsilon^{\nf12}[\mathcal W^{-1}]\Upsilon^{\nf12}\rVert\le C\lVert\Upsilon^{-\nf12}[\mathcal W]\Upsilon^{-\nf12}\rVert\le C\bigl(\lVert[\Psi]\rVert+\lVert[\Phi]\rVert_\tau\bigr)\,.
\end{equation*}
Since~$\lVert\Upsilon^{-1}\rVert=(\lvert\Delta\rvert+\tau)/(\lvert\Delta\rvert+\tau')$, the norm of~$(\Id-(s'-s)XS)^{-1}$ is at most~$C$ times this ratio by~\eqref{e.M1.identify}, and its difference is at most this bound times the initial distance. Each~$\lVert X\rVert$ is at most~$C/(\lvert\Delta\rvert+\tau)$ by~\eqref{e.M1.symbol} and~\eqref{e.M1.distance}. Thus~$(\lvert\Delta\rvert+\tau')\lVert[\mathcal Y]\rVert$ is bounded by~$C$ times the initial distance. The first term in~\eqref{e.M1.distance} is unchanged.

\smallskip
\emph{Step 4.} For equal signs,~$(\Id-(s'-s)K_sS)^{-1}=(\lambda\Id-s'S)^{-1}(\lambda\Id-sS)$ is uniformly bounded by~\eqref{e.M1.same}. Since~$(s'-s)\lVert X-K_s\rVert\le R_0$, the same holds for the perturbed inverse and for the order with~$S$ on the left. For two inputs~$X,\tilde X$ we have
\begin{equation*}
	\mathcal Y-\tilde{\mathcal Y}=\bigl(\Id-(s'-s)XS\bigr)^{-1}(X-\tilde X)\bigl(\Id-(s'-s)S\tilde X\bigr)^{-1}\,.
\end{equation*}
Multiplication by~$\tau'+\eta$ gives the asserted factor for either sign.

\smallskip
\emph{Step 5.} At each junction continue the arriving and the new data directly to the last time. The resulting differences telescope by~\eqref{e.M1.compose}, which also gives existence of the direct continuation. Each difference is bounded by the estimate just proved with the same final time. At the last junction the continuation is the identity. The triangle inequality gives the sum with a single constant.
\end{proof}

\subsection{Changes of the trace and the grid}

The real comparison form has a variational description which separates the dependence on~$\T$ from the energy of the walk. Throughout this subsection~$\Delta=0$ and~$\tau>0$.

\begin{lemma}
\label{l.M1.variational}
For a real conjugate pair and every real~$f$,
\begin{equation}
\label{e.M1.minimum}
	\langle f,\mathcal U_\tau f\rangle=\min_{w\in\R^\Lambda}\bigl\{\lVert\T(f-w)\rVert_2^2+\tau^{-1}\langle w,(\Id-S)w\rangle\bigr\}\,.
\end{equation}
Consequently, if~$\lVert\T-\Id\rVert\le1$, then
\begin{equation}
\label{e.M1.comparable}
	(1-\lVert\T-\Id\rVert)^2\mathcal E_\tau\preceq\mathcal U_\tau\preceq(1+\lVert\T-\Id\rVert)^2\mathcal E_\tau\,.
\end{equation}
The upper bound holds without the restriction on~$\T$.
\end{lemma}
\begin{proof}
For every real symmetric positive definite~$\Psi$, replacing the first term in~\eqref{e.M1.minimum} by~$\langle f-w,\Psi(f-w)\rangle$ gives the minimizer and minimum
\begin{equation}
\label{e.M1.general.minimum}
	w=\tau(\Id-S+\tau\Psi)^{-1}\Psi f\,,\qquad \bigl\langle f,\bigl(\Psi-\tau\Psi(\Id-S+\tau\Psi)^{-1}\Psi\bigr)f\bigr\rangle\,,
\end{equation}
by the normal equation. With~$\Psi=\T^{\mathrm t}\T$, factor~$\Id-S+\tau\Psi=\T^{\mathrm t}(\mathcal K+\tau\Id)\T$ to identify the minimum by~\eqref{e.M1.reference}. With~$\Psi=\Id$ the minimum is~$\langle f,\mathcal E_\tau f\rangle$. Comparing the two objectives at each~$w$ gives~\eqref{e.M1.comparable}.
\end{proof}

For two transforms~$\T,\tilde{\T}$ within~$\frac14$ of~$\Id$, the two objectives in~\eqref{e.M1.minimum} differ by at most~$C\lVert[\T]\rVert$ times either one. Comparing the minima gives
\begin{equation}
\label{e.M1.forms}
	\mathcal U_\tau\preceq(1+C\lVert[\T]\rVert)\tilde{\mathcal U}_\tau\,,\qquad \lVert[\mathcal U_\tau]\rVert_\tau\le C\lVert[\T]\rVert\,,
\end{equation}
and the reverse comparison. By the triangle inequality applied to~\eqref{e.M1.error}, whenever both transfers are defined,
\begin{equation}
\label{e.M1.increment}
	\tilde\eps(\tau)\le(1+C\lVert[\T]\rVert)\eps(\tau)+C\lVert[\mathcal C_\tau]\rVert_\tau+C\lVert[\T]\rVert\,.
\end{equation}
Here the multiplicative factor compares the norms of the old difference against the two forms, and the last two terms measure the changes of the two matrices separately.

\begin{corollary}
\label{c.M1.real.chain}
Let~$s_0\le\dots\le s_k<1$,~$\tau_j\coloneqq1-s_j$, and let~$(v_j,X_j)$ be real conjugate pairs at~$s_j$, at the same energy and on the same grid. Suppose that~$(v_0,X_0)$, and for~$j\ge1$ both~$(v_j,X_j)$ and the continuation of~$(v_{j-1},X_{j-1})$ to~$s_j$, have a transfer and satisfy~$\eps+\lVert\T-\Id\rVert\le c$. Let~$\delta_j\coloneqq\lVert[\mathcal C_{\tau_j}]\rVert_{\tau_j}+\lVert[\T]\rVert$ for these two data at~$s_j$. Then the relative errors~$\eps_j$ of~$(v_j,X_j)$ satisfy
\begin{equation}
\label{e.M1.real.chain}
	\eps_k\le\eps_0+C\sum_{j=1}^k\delta_j\,.
\end{equation}
\end{corollary}
\begin{proof}
Let~$\eps_j^-$ be the relative error of the continuation of~$(v_{j-1},X_{j-1})$ to~$s_j$. The last assertion of Proposition~\ref{p.continuation} gives~$\eps_j^-\le\eps_{j-1}$, and~\eqref{e.M1.increment} gives~$\eps_j\le\eps_j^-+C\delta_j$, since~$\eps_j^-\le1$. Summing over~$j$ proves~\eqref{e.M1.real.chain}.
\end{proof}

The definition of the transfer requires an inverse. At the real reference,~$\Id+\tau K_s^+(\Id-S)=K_s^+(\Id-S+\tau\Id)\succeq\Id$. Thus~$\tau\lVert X-K_s^+\rVert<1$ suffices for existence of~$\mathcal F_\tau$. We give the converse estimate needed along a continuous path.

\begin{lemma}
\label{l.M1.recover}
If the relative error is defined and~$\eps(\tau)+\lVert\T-\Id\rVert\le c$, then
\begin{equation}
\label{e.M1.recover}
	\tau\lVert X-K_s^+\rVert+\lVert\mathcal C_\tau-\mathcal E_\tau\rVert_\tau\le C\bigl(\eps(\tau)+\lVert\T-\Id\rVert\bigr)\,.
\end{equation}
\end{lemma}
\begin{proof}
The form comparison~\eqref{e.M1.comparable} and~\eqref{e.M1.error} give the second term. Since~$\mathcal E_\tau\preceq\Id$, the same estimate holds in operator norm. Conjugating back by~$\T^{-1}$ gives~$\lVert\mathcal F_\tau-\mathcal E_\tau\rVert\le C(\eps(\tau)+\lVert\T-\Id\rVert)$. To recover~$X$, use
\begin{equation}
\label{e.M1.reconstruction}
	\Id-(\Id-\mathcal F_\tau)(\Id-S)=\bigl(\Id+\tau X(\Id-S)\bigr)^{-1}\,,\qquad \tau X=\bigl(\Id-(\Id-\mathcal F_\tau)(\Id-S)\bigr)^{-1}(\Id-\mathcal F_\tau)\,.
\end{equation}
The norm of~$(\Id-\mathcal E_\tau)(\Id-S)$ is at most~$\tau/(1+\tau)\le\frac12$. Hence for small~$c$ the inverse in the second identity stays bounded, and subtraction of the identity at~$K_s^+$ proves~\eqref{e.M1.recover}.
\end{proof}

Along a continuous path starting with a defined transfer, the inverse cannot become singular while the smallness condition of Lemma~\ref{l.M1.recover} holds. Indeed, for~$c$ sufficiently small,~$\tau\lVert X-K_s^+\rVert\le\frac14$ would persist at the first singularity by continuity.

\begin{lemma}
\label{l.M1.two}
Consider two real conjugate pairs on the same grid at the same energy, both satisfying~$\eps(\tau)+\lVert\T-\Id\rVert\le c$. For their continuations to~$0<\tau'\le\tau$,
\begin{equation}
\label{e.M1.two}
	\lVert[\mathcal C_{\tau'}]\rVert_{\tau'}+\lVert[\mathcal F_{\tau'}]\rVert+\lVert[\mathcal C_{\tau'}-\mathcal U_{\tau'}]\rVert_{\tau'}\le C\bigl(\lVert[\mathcal C_\tau]\rVert_\tau+\lVert[\T]\rVert\bigr)\,.
\end{equation}
\end{lemma}
\begin{proof}
Use~$\Phi=\mathcal C_\tau$ and~$\Psi=\T^{\mathrm t}\T$ in Lemma~\ref{l.M1.segment}, with~$\Phi_*=\mathcal E_\tau$. The smallness assumption there follows from~\eqref{e.M1.recover}. Since~$\mathcal W=\T^{\mathrm t}(\iota\Id+(1-\iota)\mathcal F_\tau)\T$, the identity~\eqref{e.M1.fraction} gives~$\Phi\mathcal W^{-1}\Psi=\mathcal C_{\tau'}$. This proves the first bound. Comparing each pair with the reference also gives~$\lVert\mathcal C_{\tau'}\rVert_{\tau'}\le C$. Thus~$\mathcal F_{\tau'}=\T^{-\mathrm t}\mathcal C_{\tau'}\T^{-1}$ gives the second bound in operator norm, and~\eqref{e.M1.forms} at~$\tau'$ gives the third.
\end{proof}

When only the grid changes, the transfer matrix stays fixed. The following estimate takes advantage of this fact for cells much smaller than the length~$h=\tau^{-\nf12}$.

\begin{lemma}
\label{l.M1.grid}
Keep~$v,X$ fixed at a real conjugate pair with defined transfer. Let~$\T,\tilde{\T}$ correspond to two grids whose cells lie in boxes of largest side length at most~$R$, with~$1\le R\le C h$. If both transforms are within~$c$ of~$\Id$, then
\begin{equation}
\label{e.M1.grid}
	\tilde\eps(\tau)\le\eps(\tau)+C\frac Rh\bigl(\lVert\T-\Id\rVert+\lVert\tilde{\T}-\Id\rVert\bigr)(1+\eps(\tau))\,.
\end{equation}
Here the constants may depend also on the bound for~$R/h$.
\end{lemma}
\begin{proof}
Both transforms send~$\one$ to~$v/v_*$. The two reference transfers thus have the same kernel. For~$f\perp v$ we have
\begin{equation}
\label{e.M1.grid.inverse}
	\langle f,\mathcal F_{*,\tau}^{-1}f\rangle=\lVert f\rVert_2^2+\tau\lVert(\Id-S)^{-\nf12}\T^{\mathrm t}f\rVert_2^2\,.
\end{equation}
Indeed,~$\T^{\mathrm t}f\perp\one$, so we can solve~$(\Id-S)w=\T^{\mathrm t}f$ with~$w\perp\one$. Then~$\mathcal K\T w=f$, determining~$\T w$ modulo~$v$. Use~$\mathcal F_{*,\tau}^{-1}=\Id+\tau\mathcal K^{-1}$ on~$v^\perp$.

The difference of the transforms satisfies
\begin{equation*}
	\lVert[\T]w\rVert_2\le CR\bigl(\lVert\T-\Id\rVert+\lVert\tilde{\T}-\Id\rVert\bigr)\lVert(\Id-S)^{\nf12}w\rVert_2\,.
\end{equation*}
To see this, divide each coordinate interval into intervals of lengths between~$\lceil R\rceil$ and~$2\lceil R\rceil$, keeping shorter intervals whole. Enlarge each resulting box by~$\lceil R\rceil$ in all directions and intersect with~$\Lambda$. The enlarged boxes have bounded overlap and contain all cells of either grid meeting the original box. On each original box we may thus subtract from~$w$ its mean on the enlarged box, since~$[\T]\one=0$. Apply the operator norm bound to the resulting function restricted to the enlarged box and then~\eqref{e.M1.poincare}. Summing the squares gives the estimate.

By duality, the norm of~$\sqrt\tau(\Id-S)^{-\nf12}[\T]^{\mathrm t}f$ is bounded by
\begin{equation*}
	C\frac Rh\bigl(\lVert\T-\Id\rVert+\lVert\tilde{\T}-\Id\rVert\bigr)\lVert f\rVert_2\,.
\end{equation*}
The square roots of the two inverse forms in~\eqref{e.M1.grid.inverse} differ by at most this quantity by the triangle inequality in the direct sum. Both dominate~$\lVert f\rVert_2$. Hence the inverse forms, and by inversion the forms themselves on~$v^\perp$, agree within a factor~$1+C(R/h)(\lVert\T-\Id\rVert+\lVert\tilde{\T}-\Id\rVert)$ in both directions. Use the second expression in~\eqref{e.M1.error} and the triangle inequality to obtain~\eqref{e.M1.grid}.
\end{proof}

For~$R\le Ch^{0.6}$, the increase is thus at most~$Ch^{-0.4}(1+\eps(\tau))$. For~$R\le Ch$ we retain the two transform differences from the identity in~\eqref{e.M1.grid}.

\begin{lemma}
\label{l.M1.average}
Let~$\mathcal Q,\tilde{\mathcal Q}$ have nonnegative entries vanishing at distance greater than~$R\ge1$, with~$\mathcal Q\one=\tilde{\mathcal Q}\one=\one$. Let~$\T,\tilde\T$ be given by~\eqref{e.M1.transform} with these averages, both within~$\frac12$ of~$\Id$, and let~$V\coloneqq\T^{-1}\tilde\T$. Let~$\mathscr E$ be a function of~$\Id-S$ with~$c_1\min\{\Id,r^2(\Id-S)\}\preceq\mathscr E\preceq\Id$, and~$\theta\coloneqq\max\{1,R/r\}(\lVert\T-\Id\rVert+\lVert\tilde\T-\Id\rVert)$. Then~$\tilde{\mathcal C}_\tau=V^{\mathrm t}\mathcal C_\tau V$ where the transfer exists, and for every~$f$ and every site matrix~$Y$,
\begin{equation}
\label{e.M1.average}
	\lVert(\tilde\T-\T)f\rVert\le C\theta\lVert\mathscr E^{\nf12}f\rVert\,,\qquad \lVert V^{\mathrm t}YV-Y\rVert_{\mathscr E}\le C\theta(1+\theta)\lVert Y\rVert_{\mathscr E}\,,
\end{equation}
where~$C$ depends also on~$c_1$.
\end{lemma}
\begin{proof}
The congruence follows from~\eqref{e.M1.transfer}, since~$\tilde\T=\T V$ and the transfer matrix depends only on~$X$. The difference~$\tilde\T-\T$ annihilates~$\one$, vanishes at distance greater than~$R$ and has norm at most~$\lVert\T-\Id\rVert+\lVert\tilde\T-\Id\rVert$. The argument for~$[\T]$ in the proof of Lemma~\ref{l.M1.grid} gives~$\lVert(\tilde\T-\T)w\rVert\le CR\lVert\tilde\T-\T\rVert\lVert(\Id-S)^{\nf12}w\rVert$. Applying it to the spectral part of~$f$ where~$\Id-S\preceq r^{-2}\Id$, and the operator norm to the rest, gives the first bound. Since~$\lVert\T^{-1}\rVert\le2$ and~$\mathscr E\preceq\Id$, it also gives~$\lVert\mathscr E^{\nf12}(V-\Id)f\rVert\le C\theta\lVert\mathscr E^{\nf12}f\rVert$. The second bound follows by inserting this into~$V^{\mathrm t}YV-Y=(V-\Id)^{\mathrm t}YV+Y(V-\Id)$ in the definition of the relative norm.
\end{proof}

\subsection{Comparison with the walk for opposite signs}

We return to~\eqref{e.M1.distance}. We need to pass from the error in~$\mathcal C_\tau$ to an estimate on~$C_\tau$ also for two nearby spectral parameters. The reference for the transfer at~$X=K_s$ is then complex. By~\eqref{e.M1.transfer} and~$\lambda=1+\Delta/v_*$, it is
\begin{equation}
\label{e.M1.mixed}
	\mathcal E_\tau^\Delta\coloneqq\bigl(\Id-S+(\Delta/v_*)\Id\bigr)\bigl(\Id-S+(\tau+\Delta/v_*)\Id\bigr)^{-1}\,.
\end{equation}
Its symbol has modulus comparable to the symbol of~$\mathcal E_\tau$. Indeed, at a spectral value~$u\in[0,1]$ of~$\Id-S$ the numerator is~$\lambda-(1-u)$ and the denominator is~$\lambda-(s-u)$. The estimate~\eqref{e.M1.symbol} at time one applies to the numerator and, when~$u\le s$, also to the denominator. When~$u>s$, the denominator is bounded away from zero since the argument of~$\lambda$ is the difference of the arguments of two upper semicircle transforms, each bounded away from~$0$ and~$\pi$, and~$\lvert\lambda\rvert\ge1$. In this case~$u+\tau+\lvert\Delta\rvert\asymp1$.

\begin{lemma}
\label{l.M1.exit}
Let~$\tau>0$ and suppose~\eqref{e.M1.ward.pair} holds, the transfer exists and~$\T$ is invertible. Then
\begin{equation}
\label{e.M1.exit}
	C_\tau=\mathcal C+(\Id-\mathcal C\T^{-1})(\Id-S)\bigl(\Id+\tau X(\Id-S)\bigr)\T^{-\mathrm t}\mathcal C\,.
\end{equation}
If~$\lvert\Delta\rvert\le c\tau$ and~$\lVert\mathcal C-\mathcal E_\tau^\Delta\rVert_\tau+\lVert\T-\Id\rVert\le c$, then
\begin{equation}
\label{e.M1.exit.bound}
	\lVert C_\tau-C_{\tau,*}\rVert_\tau\le C\bigl(\lVert\mathcal C-\mathcal E_\tau^\Delta\rVert_\tau+\lVert\T-\Id\rVert\bigr)\,.
\end{equation}
For a real conjugate pair with~$\eps(\tau)+\lVert\T-\Id\rVert\le c$,
\begin{equation}
\label{e.M1.real.distance}
	\dist_\tau\bigl((v,X),(v_*\one,K_s^+)\bigr)\le C\bigl(\eps(\tau)+\lVert\T-\Id\rVert\bigr)\,.
\end{equation}
\end{lemma}
\begin{proof}
The point is to keep~$\Id-S$ next to the inverse square root of the energy whenever the comparison matrix does not supply a square root on that side.

\smallskip
\emph{Step 1.} In this proof let~$\Psi\coloneqq\Id+\tau X(\Id-S)$. By~\eqref{e.M1.factor} and~\eqref{e.M1.reconstruction},
\begin{equation*}
	\Id-\tau XS=\Psi\mathcal F\,,\qquad \Psi-\Id=(\Id-\mathcal F)(\Id-S)\Psi\,.
\end{equation*}
Since~$\mathcal S^{\mathrm t}=\T^{\mathrm t}+(\Id-\T^{\mathrm t})(\Id-S)$, we get
\begin{equation*}
	\mathcal S^{\mathrm t}\Psi=\T^{\mathrm t}+(\Id-\T^{\mathrm t}\mathcal F)(\Id-S)\Psi\,.
\end{equation*}
Multiplication on the right by~$\mathcal F\T=\T^{-\mathrm t}\mathcal C$ proves~\eqref{e.M1.exit}.

\smallskip
\emph{Step 2.} In the rest of the proof take differences with the reference~$(v_*\one,K_s)$. By~\eqref{e.M1.mixed} and the symbol comparison,~$\lVert\mathcal E_\tau^\Delta\rVert_\tau\le C$. Since~$\mathcal F=\T^{-\mathrm t}\mathcal C\T^{-1}$ and~$\mathcal E_\tau\preceq\Id$,
\begin{equation*}
	\lVert[\mathcal F]\rVert\le C\bigl(\lVert[\mathcal C]\rVert_\tau+\lVert[\T]\rVert\bigr)\,.
\end{equation*}
For~$\lvert\Delta\rvert\le c\tau$ we may take~$\lvert\Delta/v_*\rvert\le\tau/4$. Consequently,
\begin{equation*}
	\lVert(\Id-\mathcal E_\tau^\Delta)(\Id-S)\rVert\le\max_{0\le u\le1}\frac{\tau u}{u+3\tau/4}\le\frac47\,.
\end{equation*}
By the first identity in~\eqref{e.M1.reconstruction}, the matrix~$\Psi$ is bounded and~$\lVert[\Psi]\rVert\le C\lVert[\mathcal F]\rVert$ for small enough~$c$.

\smallskip
\emph{Step 3.} Let~$\Phi\coloneqq\mathcal E_\tau^{-\nf12}\mathcal C\mathcal E_\tau^{-\nf12}$. At~$\Delta=0$, both sums of~$\mathcal C$ vanish by~\eqref{e.M1.transfer.sums}, and hence so do both sums of the second term on the right of~\eqref{e.M1.exit}. In all cases~$\mathcal C=\mathcal E_\tau^{\nf12}\Phi\mathcal E_\tau^{\nf12}$. Multiplying that term on both sides by~$\mathcal E_\tau^{-\nf12}$ gives
\begin{equation*}
	\bigl(\mathcal E_\tau^{-\nf12}(\Id-S)-\Phi\mathcal E_\tau^{\nf12}\T^{-1}(\Id-S)\bigr)\Psi\T^{-\mathrm t}\mathcal E_\tau^{\nf12}\Phi\,.
\end{equation*}
The symbol of~$\mathcal E_\tau^{-\nf12}(\Id-S)$ is bounded by~$\sqrt{1+\tau}$, including on the complement of the constants for~$\Delta=0$. All factors are bounded. Subtracting the product at the reference one factor at a time gives~\eqref{e.M1.exit.bound}, since~$\lVert[\Phi]\rVert=\lVert[\mathcal C]\rVert_\tau$. This argument uses the complex transpose throughout.

For a real conjugate pair,~$\mathcal E_\tau^\Delta=\mathcal E_\tau$ and~$\lVert\diag(v-v_*\one)\mathcal Q\rVert=v_*\lVert\T-\Id\rVert$. The other two terms in~\eqref{e.M1.distance} are bounded by~\eqref{e.M1.recover} and~\eqref{e.M1.exit.bound}, proving~\eqref{e.M1.real.distance}.
\end{proof}
\section{Stochastic calculus and localization}
\label{s.M2}
\label{s.M2.local}

For a Hermitian semimartingale~$H'_s$ in place of~$H^\Lambda_s$ in~\eqref{e.shifted}, the inverse of the shifted resolvent~$G=G_s(z)$ has differential
\begin{equation}
\label{e.M2.inverse}
d(G^{-1})=dH'_s+\diag(Sg)\,ds-\tau\diag(S\,dg)\,.
\end{equation}
The last term involves~$dG$ itself, through the trace field~$g$. Taking the trace first reduces the computation of both the martingale part and the drift to solving the same linear equation on the sites. When the input moves by the increments of~$H^\Lambda_s$, the second term cancels the leading contribution of the quadratic variation in the formula for~$dG$. We will need this cancellation separately for the Brownian motions on each bond and at each site. This will allow us to estimate the increments of the centered matrices of~\eqref{e.M1.centred} on boxes, before summing over the cube.

\smallskip

Throughout the section we fix a conductance field~$\mathbf c$ satisfying~\ref{a.C3} and use~\ref{a.H} conditionally on~$\mathbf c$. We work on a cube~$\Lambda$ of side~$n$ with the walk matrix~$S$ of Section~\ref{s.principal}, and use the~$\ell^\infty$ distance between sites. The operator norms are for counting measure. For a matrix~$Z$ on~$\ell^2(\Lambda;\C^M)$ and a site field~$f$ we write
\begin{equation*}
\langle Z\rangle_x\coloneqq M^{-1}\Tr(P_xZP_x)\,,\qquad \diag(f)\coloneqq\sum_{x\in\Lambda}f_xP_x\,.
\end{equation*}
On site space the same multiplication operator has scalar blocks. We write~$e_x$ for the coordinate vector at~$x$,~$\one$ for the constant vector of ones and~$\Im Z\coloneqq(Z-Z^*)/(2\ii)$. We omit the time and spectral parameters when they are fixed. Except in Section~\ref{ss.M2.agreement}, the real parts of the spectral parameters belong to a bulk interval~$I$ and their imaginary parts have common absolute value~$\eta\in[0,1]$. We use the branch of Proposition~\ref{p.stability}, with upper and lower limits at~$\eta=0$ only for~$\tau>0$. Constants~$C,c>0$ may change from line to line and depend only on~$I$ and~$c_*$ unless otherwise indicated.

\subsection{The differentials along the Brownian path}
\label{ss.M2.ito}

A \emph{root}~$b$ is a site or an unordered nearest-neighbor bond of~$\Lambda$. Write~$S_b$ for the matrix equal to~$S$ on that diagonal entry or on the two orientations of that bond, and zero elsewhere. Thus~$\sum_bS_b=S$. We assign each bond to one of its endpoints, so that a box of sites specifies a set of roots, at most seven per site.

For each strictly upper triangular entry in the blocks of~$b$, at sites~$x,y$, take the two Hermitian matrices with that entry equal to~$\sqrt{S_{xy}/(2M)}$ and~$\ii\sqrt{S_{xy}/(2M)}$, respectively, and all their other entries on and above the diagonal zero. For each diagonal entry at~$x$ take just the real direction of size~$\sqrt{S_{xx}/M}$. Denote these directions by~$V_\iota$, writing~$\iota\in b$ for those belonging to~$b$. By~\eqref{e.variance-c} we may write
\begin{equation*}
H^\Lambda_s=\sum_\iota V_\iota W_\iota(s)\,,
\end{equation*}
where the~$W_\iota$ are independent standard real Brownian motions, independent of~$\mathbf c$. Each site contributes~$M^2$ directions and each bond contributes~$2M^2$, making at most~$7n^3M^2$ in all. They are orthogonal for the Hilbert--Schmidt inner product and~$\lVert V_\iota\rVert_{\rm HS}^2\leq M^{-1}$.

The three contractions we use are, for each root~$b$ and every orbital matrix~$Z$,
\begin{equation}
\label{e.M2.covariance}
\left\{
\begin{aligned}
&\sum_{\iota\in b} V_\iota Z V_\iota=\diag(S_b\langle Z\rangle)\,,\\
&\sum_{\iota\in b}\lvert\Tr ZV_\iota\rvert^2=M^{-1}\sum_{x,y}(S_b)_{xy}\lVert Z_{yx}\rVert_{\rm HS}^2\,,\\
&\sum_{\iota\in b}(V_\iota)_{xy}\Tr ZV_\iota=M^{-1}(S_b)_{xy}Z_{xy}\,.
\end{aligned}
\right.
\end{equation}
Indeed, summing the products of two entries of~$V_\iota$ pairs an entry with its reverse, with weight~$(S_b)_{xy}/M$. Conjugating the second entry pairs the first with itself instead. The two directions at a strictly upper triangular entry have squares of opposite signs.

\smallskip

Let~$\mathscr F_s$ denote the information at time~$s$. We require~$W=(W_\iota)_\iota$ to be Brownian with respect to this filtration. In particular, its increments after~$s$ are independent of~$\mathscr F_s$. On a \emph{Brownian interval} starting at a deterministic time~$s_{\rm in}$, the Hermitian input~$H'_{s_{\rm in}}$ is known at~$s_{\rm in}$ and~$dH'_s=\sum_\iota V_\iota\,dW_\iota$. Here the measurability at the start is required of the input of the path itself, even when a different input is used to define the weights of the tests. The formulas apply up to a stopping time and separately between finitely many adapted corrections inserted at times fixed in advance. We specify below the additional terms for an absolutely continuous change of input.

For an upper spectral parameter suppose~$\Id-\tau X_s^{++}S$ is invertible and let
\begin{equation}
\label{e.M2.solve}
\mathcal I\coloneqq(\Id-\tau X^{++}_sS)^{-1}\,,\qquad f_\iota\coloneqq-\mathcal I\langle GV_\iota G\rangle\,,\qquad V'_\iota\coloneqq V_\iota-\tau\diag(Sf_\iota)\,.
\end{equation}
Thus the modification of each direction is scalar on the site diagonal and vanishes off it. In the quadratic term we separate the product of the two unmodified directions. For every root~$b$ let
\begin{equation}
\label{e.M2.drift}
\left\{
\begin{aligned}
&\Upsilon_b^0\coloneqq\sum_{\iota\in b}(V'_\iota GV'_\iota-V_\iota GV_\iota)\,,\qquad f_b^{\rm dr}\coloneqq\mathcal I\langle G\Upsilon_b^0G\rangle\,,\\
&\Upsilon_b\coloneqq\Upsilon_b^0+\tau\diag(Sf_b^{\rm dr})\,,\qquad \mathcal W_b\coloneqq G\Upsilon_bG\,,\qquad \Upsilon\coloneqq\sum_b\Upsilon_b\,.
\end{aligned}
\right.
\end{equation}

\begin{lemma}[Differential of the shifted resolvent]
\label{l.M2.ito}
On a Brownian interval on which~\eqref{e.M2.solve} is defined,
\begin{equation}
\label{e.ito}
dG=-\sum_\iota GV'_\iota G\,dW_\iota+\mathcal W\,ds\,,\qquad \mathcal W\coloneqq G\Upsilon G\,,
\end{equation}
and~$dg=\sum_\iota f_\iota\,dW_\iota+\sum_b f_b^{\rm dr}\,ds$. For an adapted locally integrable Hermitian process~$H'_{{\rm dr},s}$, an additional input drift~$H'_{{\rm dr},s}\,ds$ adds to the drifts of~$g$ and~$G$, respectively,
\begin{equation}
\label{e.M2.derivative}
f_{\rm dr}\coloneqq-\mathcal I\langle GH'_{{\rm dr},s}G\rangle\,,\qquad -G\bigl(H'_{{\rm dr},s}-\tau\diag(Sf_{\rm dr})\bigr)G\,.
\end{equation}
For the lower parameter take adjoints and conjugate the trace coefficients.
\end{lemma}

\begin{proof}
The derivative in~$g$ of the equation for the trace, with its right side brought to the left, is~$\Id-\tau X^{++}_sS$, since~$\langle G\diag(f)G\rangle=X^{++}_sf$. Thus the implicit function theorem gives smooth dependence on the input and time locally. For the martingale coefficient of~$g$ in direction~$\iota$, the inverse rule applied to~\eqref{e.M2.inverse} yields
\begin{equation*}
f_\iota=-\langle GV_\iota G\rangle+\tau X^{++}_sSf_\iota\,.
\end{equation*}
This gives~\eqref{e.M2.solve} and the martingale coefficient in~\eqref{e.ito}. If the trace drift is~$f$, the drift of~$G$ is
\begin{equation*}
-G\diag(Sg)G+\tau G\diag(Sf)G+\sum_\iota GV'_\iota GV'_\iota G\,.
\end{equation*}
By~\eqref{e.M2.covariance}, the part of the sum with both directions unmodified is~$G\diag(S_bg)G$ at root~$b$. This cancels the contribution of~$S_b$ in the first term. Tracing what remains gives~$(\Id-\tau X^{++}_sS)f=\sum_b\langle G\Upsilon_b^0G\rangle$, so~$f=\sum_b f_b^{\rm dr}$ and~$\mathcal W=\sum_b\mathcal W_b$ by~\eqref{e.M2.drift}. The additional drift enters only the first derivative, which gives~\eqref{e.M2.derivative} by the same trace equation.
\end{proof}

For a pair of spectral parameters, with either choice of signs, write
\begin{equation*}
\mathscr X(Z,Z')_{xy}\coloneqq M^{-1}\Tr(P_xZP_yZ')\,,\qquad X=\mathscr X(G_s(z_1),G_s(z_2))\,.
\end{equation*}
Let~$N_\iota$ be the sum of the two terms obtained by replacing one factor of~$X$ by its martingale coefficient in~\eqref{e.ito}. Similarly, let~$\Psi_b$ be the sum of the two terms with~$\mathcal W_b$ in one place, plus the terms with the martingale coefficients of the same~$\iota\in b$ in both places, summed over~$\iota\in b$, omitting in each the product in which both directions are unmodified. All coefficients are evaluated at the spectral parameter of their place. There is no conjugation in this product beyond that already in the choice of the resolvents.

Fix a deterministic horizon~$s'\geq s$ and let~$\tau'\coloneqq1-s'$. The continuation~\eqref{e.M1.continue} uses
\begin{equation}
\label{e.M2.factors}
\mathcal R\coloneqq(\Id-(s'-s)XS)^{-1}\,,\qquad \mathcal R'\coloneqq(\Id-(s'-s)SX)^{-1}\,,\qquad \mathcal Y\coloneqq\mathcal RX=X\mathcal R'\,.
\end{equation}

\begin{lemma}[Differential of the continuation]
\label{l.M2.continuation}
Under the hypotheses of Lemma~\ref{l.M2.ito} for both parameters, on the Brownian interval,
\begin{equation}
\label{e.M2.pair}
dX=\sum_\iota N_\iota\,dW_\iota+\sum_b(XS_bX+\Psi_b)\,ds\,.
\end{equation}
Wherever the inverses in~\eqref{e.M2.factors} exist,
\begin{equation}
\label{e.M2.continued}
d\mathcal Y=\sum_\iota\mathcal RN_\iota\mathcal R'\,dW_\iota+\sum_b\mathcal R\Bigl(\Psi_b+(s'-s)\sum_{\iota\in b}N_\iota S\mathcal R N_\iota\Bigr)\mathcal R'\,ds\,.
\end{equation}
For an additional input drift add the derivative of~$X$ given by~\eqref{e.M2.derivative} in each place and the same derivative multiplied on the left by~$\mathcal R$ and on the right by~$\mathcal R'$ for~$\mathcal Y$.
\end{lemma}

\begin{proof}
In the product rule for~$X_{xy}$ we have, by~\eqref{e.M2.covariance},
\begin{equation*}
\sum_{\iota\in b} V_\iota G_s(z_1)P_yG_s(z_2)V_\iota=\diag(S_bXe_y)\,.
\end{equation*}
Indeed, the normalized block trace of the matrix between the directions is the column~$Xe_y$. Inserting this diagonal between the outer resolvents and taking the trace at~$x$ gives~$(XS_bX)_{xy}$, proving~\eqref{e.M2.pair}.

At fixed times the change of~$\mathcal Y$ when~$X$ is increased by~$Z$ is
\begin{equation*}
\mathcal R Z\mathcal R'+(s'-s)\mathcal R ZS\mathcal R Z\mathcal R'+O(\lVert Z\rVert^3)\,,
\end{equation*}
by the resolvent identity and~$S\mathcal R=\mathcal R'S$. At fixed~$X$ its derivative in~$s$ is~$-\mathcal R XSX\mathcal R'$, canceling the sum of the terms~$\mathcal R XS_bX\mathcal R'$. The quadratic term of the expansion gives the second term in parentheses in~\eqref{e.M2.continued}.
\end{proof}

\subsection{Cancellation on a single site or bond}
\label{ss.M2.sums}

For an opposite-sign pair, upper first, let
\begin{equation*}
\Delta\coloneqq\frac{z_1-z_2}{2\ii}\,,\qquad v\coloneqq\frac{g(z_1)-g(z_2)}{2\ii}\,,\qquad v_*(z_1,z_2)\coloneqq\frac{\msc(z_1)-\msc(z_2)}{2\ii}\,.
\end{equation*}
We omit the arguments of~$v_*$, which at a real conjugate pair agrees with~$v_*(E)$. Suppose~$\lvert\Delta\rvert+\tau'>0$. Since~$\Re\Delta=\eta\geq0$,~$\Re v_*\geq c$ and~$\lvert v_*\rvert\leq C$ by the bulk bounds on~$\msc$, we have~$\lvert\Delta+\tau'v_*\rvert\geq c(\lvert\Delta\rvert+\tau')$.

We recall explicitly the transforms of Section~\ref{s.M1.pairs} at the continued data~$(v,\mathcal Y)$. Let~$\mathcal Q$ be orthogonal averaging on a fixed partition into cells and let
\begin{equation}
\label{e.M2.transform}
\left\{
\begin{aligned}
&\alpha_{\tau'}\coloneqq\frac{\Delta}{\Delta+\tau'v_*}\,,\qquad \T\coloneqq\Id+\frac{\tau'}{\Delta+\tau'v_*}\diag(v-v_*\one)\mathcal Q\,,\\
&\mathcal L\coloneqq\Id+S(\T-\Id)\,,\qquad C_{\tau'}\coloneqq\mathcal L^{\mathrm t}(\Id-\tau'\mathcal YS)\T\,,\\
&C^\circ_{\tau'}\coloneqq C_{\tau'}-\alpha_{\tau'}\diag(\T^{\mathrm t}\one)\,.
\end{aligned}
\right.
\end{equation}
The transpose here and below does not conjugate. For the other transform, whenever the indicated inverse exists, let
\begin{equation}
\label{e.M2.transfer}
\mathcal F\coloneqq\Id-\bigl(\Id+\tau'\mathcal Y(\Id-S)\bigr)^{-1}\tau'\mathcal Y\,,\qquad \mathcal C_{\tau'}\coloneqq\T^{\mathrm t}\mathcal F\T\,.
\end{equation}
At a real conjugate pair~$\Delta=0$, the subtracted diagonal vanishes. For invertible~$\T$, let~$\mathcal U_{\tau'}$ be the real reference form given for every real~$f$ by
\begin{equation}
\label{e.M2.minimum}
\langle f,\mathcal U_{\tau'}f\rangle=\min_{u\in\R^\Lambda}\bigl(\lVert\T(f-u)\rVert^2+(\tau')^{-1}\langle u,(\Id-S)u\rangle\bigr)\,.
\end{equation}
Indeed, minimizing gives the matrix~$\T^{\mathrm t}\T-\tau'\T^{\mathrm t}\T(\Id-S+\tau'\T^{\mathrm t}\T)^{-1}\T^{\mathrm t}\T$.

The Ward identities determine the action of~$\mathcal Y$ and its transpose on the same vector, which generally varies from site to site. The purpose of the two factors in~\eqref{e.M2.transform} is to obtain identities on constants. For localization it matters that differentiation preserves these identities before summation over the roots.

\begin{lemma}[Cancellation at each root]
\label{l.M2.cancellation}
Under the hypotheses of Lemma~\ref{l.M2.continuation}, each of the matrices
\begin{equation*}
C^\circ_{\tau'}\,,\qquad \mathcal C_{\tau'}-\alpha_{\tau'}\diag(\T^{\mathrm t}\one)\,,
\end{equation*}
and, at a real conjugate pair,~$\mathcal U_{\tau'}$, wherever defined, has zero row and column sums. So do each martingale coefficient and the drift of each root, including all terms of the It\^o formula in~$(v,\mathcal Y)$. The same holds for derivatives in Hermitian input directions and differences at fixed spectral parameters and horizon.
\end{lemma}

\begin{proof}
Fix a root~$b$. Driving only its directions while leaving the time dependence unchanged would destroy both cancellations in the proof of Lemma~\ref{l.M2.continuation}. We vary the two matrices multiplying the trace and the two-resolvent matrix together, keeping their difference fixed.

\smallskip

\emph{Step 1.} In the equation for~$G$ replace~$\tau S$ by a real symmetric matrix~$\mathscr S_0$, and in the continuation replace~$(s'-s)S$ by a real symmetric matrix~$\mathscr S_1$, with~$\mathscr S_0-\mathscr S_1=\tau'S$. These are~$\Phi_0,\Phi_1$ of~\eqref{e.M1.residual}, so Lemma~\ref{l.M1.sums} and~\eqref{e.M1.transfer.sums} give both cancellations after the diagonal subtraction. In~\eqref{e.M2.minimum} take~$u=f=\one$ and use positivity.

\smallskip

\emph{Step 2.} Near the given data, use the family
\begin{equation*}
\mathscr S_0=\tau S-rS_b\,,\qquad \mathscr S_1=(s'-s)S-rS_b\,.
\end{equation*}
The implicit function theorem at the two invertible trace derivatives gives the resolvents for small changes of~$r$ and the input. All the other required inverses persist locally. Apply at~$r=0$ the generator
\begin{equation*}
\partial_r+\frac12\sum_{\iota\in b}\partial_{V_\iota}^2\,,
\end{equation*}
where the directional derivatives act on the Hermitian input. In the inverse rule applied to~\eqref{e.M2.inverse}, the variation of~$\mathscr S_0$ gives~$-G\diag(S_bg)G$, canceling precisely the unmodified quadratic product at~$b$. The variation of~$\mathscr S_1$ contributes~$-\mathcal YS_b\mathcal Y$, canceling~$\mathcal R XS_bX\mathcal R'$. Thus the drifts of~$g$ and~$G$ are~$f_b^{\rm dr}$ and~$\mathcal W_b$, and the drift of~$\mathcal Y$ is exactly the summand of~$b$ in~\eqref{e.M2.continued}. In the transforms the second derivatives also differentiate both factors depending on~$v$ and give the mixed derivatives in~$v$ and~$\mathcal Y$. These generators sum to the full generator, since~$\sum_bS_b=S$.

Apply the generator and each first derivative to the identically vanishing sums in Step~1. This gives the two cancellations for the drift of~$b$ and for each of its martingale coefficients. Ordinary differentiation or subtraction of the identities gives the last assertion.
\end{proof}

For the uncentered~$C_{\tau'}$, the two sums of a difference at fixed spectral parameters and horizon are therefore both~$\alpha_{\tau'}\tau'\mathcal Q(v_2-v_1)/(\Delta+\tau'v_*)$, where~$v_1,v_2$ are the initial and final trace data. There is no corresponding cancellation for two parameters of the same sign. For example, take~$s'=s<1$, a repeated upper parameter with~$\eta>0$ and zero input. The resolvent is scalar, with~$g_y=\tau^{-1/2}\msc(z/\sqrt\tau)$ at every~$y$, since~$S\one=\one$. On varying the input in the direction~$P_x$ it stays diagonal with scalar blocks. At zero input~\eqref{e.M2.derivative} gives
\begin{equation*}
\dot g=-g_x^2(\Id-\tau g_x^2S)^{-1}e_x\,,\qquad \dot X\one=\dot X^{\mathrm t}\one=2g_x\dot g\,.
\end{equation*}
On a cube with more than one site~$\dot g$ is nonconstant, since~$\Id-\tau g_x^2S$ maps constant vectors to constant vectors. For a same-sign pair the distance of~\eqref{e.M1.distance} measures an increment of~$\mathcal Y$ by~$(\tau'+\eta)\lVert\delta\mathcal Y\rVert$.

\subsection{Displacements}
\label{ss.M2.displacements}

Multiplying a block~$G_{xy}$ by a power of~$x-y$ measures how far that block is from the site diagonal. In the evolution the length used to normalize this power increases with time. We specify the normalization before estimating the brackets, since the displacement also acts on the Brownian directions.

For~$k\in\N_0^3$ let~$\lvert k\rvert\coloneqq\sum_i k_i$,~$k!\coloneqq\prod_i k_i!$ and~$(x-y)^k\coloneqq\prod_i(x_i-y_i)^{k_i}$. Let~$(\gamma_j)_{j\in\N_0}$ be a sequence of positive denominators with~$\gamma_0=1$. For a site or orbital matrix~$Z$ write
\begin{equation*}
Z^{[k]}_{xy}\coloneqq(x-y)^k Z_{xy}\,,\qquad Z^{(k)}\coloneqq\gamma_{\lvert k\rvert}^{-1}Z^{[k]}\,.
\end{equation*}
In particular~$(Z^*)^{(k)}=(-1)^{\lvert k\rvert}(Z^{(k)})^*$. Displacements of positive order vanish on the site diagonal. On a bond~$\lVert Z^{[k]}_{xy}\rVert\leq\lVert Z_{xy}\rVert$, since the coordinates of the displacement have modulus at most one.

The product rule for three matrices follows by summing over the intermediate sites~$x',y'$ in the identity
\begin{equation}
\label{e.split}
\left\{
\begin{aligned}
&\frac{(x-y)^k}{\gamma_{\lvert k\rvert}}=\sum_{k_1+k_2+k_3=k}c(k_1,k_2,k_3)\,\frac{(x-x')^{k_1}}{\gamma_{\lvert k_1\rvert}}\,\frac{(x'-y')^{k_2}}{\gamma_{\lvert k_2\rvert}}\,\frac{(y'-y)^{k_3}}{\gamma_{\lvert k_3\rvert}}\,,\\
&c(k_1,k_2,k_3)\coloneqq\frac{k!}{k_1!\,k_2!\,k_3!}\,\frac{\gamma_{\lvert k_1\rvert}\gamma_{\lvert k_2\rvert}\gamma_{\lvert k_3\rvert}}{\gamma_{\lvert k\rvert}}\,.
\end{aligned}
\right.
\end{equation}
Here~$k_1,k_2,k_3\in\N_0^3$. A split with one index equal to~$k$ is \emph{pure} and has coefficient one. All other splits are \emph{mixed}. The multinomial theorem gives the same formula for every number of factors, in particular two. All these identities hold for arbitrary positive denominators with~$\gamma_0=1$.

For every multi-index~$j\in\N_0^3$ the superscript on a Brownian direction acts on the modified direction. We write~$V_\iota^{(j)}\coloneqq\gamma_{\lvert j\rvert}^{-1}(V'_\iota)^{[j]}$, so~$V_\iota^{(0)}=V'_\iota$. On a Brownian interval with absolutely continuous deterministic denominators,~\eqref{e.ito} and~\eqref{e.split} give
\begin{equation*}
dG^{(k)}=-\sum_\iota\sum_{k_1+k_2+k_3=k}c(k_1,k_2,k_3)G^{(k_1)}V_\iota^{(k_2)}G^{(k_3)}\,dW_\iota+\bigl(\mathcal W^{(k)}-(\log\gamma_{\lvert k\rvert})'G^{(k)}\bigr)\,ds\,.
\end{equation*}

Write~$\lVert Z\rVert_p\coloneqq(\Tr\lvert Z\rvert^p)^{1/p}$ for the unnormalized Schatten norm, where~$\lvert Z\rvert=(Z^*Z)^{1/2}$ and~$1\leq p<\infty$.

\begin{lemma}[Interpolation of displacements]
\label{l.M2.interp}
Let~$\lVert\cdot\rVert_\star$ be the operator norm or a Schatten norm. For~$0<\lvert k\rvert<q$ with~$q$ an integer,
\begin{equation}
\label{e.interp}
\bigl\lVert Z^{[k]}\bigr\rVert_\star\leq C_q\lVert Z\rVert_\star^{1-\lvert k\rvert/q}\Bigl(\max_i\bigl\lVert Z^{[qe_i]}\bigr\rVert_\star\Bigr)^{\lvert k\rvert/q}\,.
\end{equation}
For two coordinate boxes~$Q,Q'$ at distance at least~$b>0$ in coordinate~$i$,
\begin{equation}
\label{e.M2.separation}
\lVert P_QZP_{Q'}\rVert_\star\leq C_q b^{-q}\lVert Z^{[qe_i]}\rVert_\star\,,
\end{equation}
where~$P_Q\coloneqq\sum_{x\in Q}P_x$ for every set of sites~$Q$. These bounds apply also to a row or column of matrices concatenated along a further index, with displacement acting on the site indices alone.
\end{lemma}

\begin{proof}
For~$\chi_1\in C^\infty_c(\R^3)$ the multiplier~$\chi_1((x-y)/b)$ has norm at most~$C\lVert\widehat{\chi_1}\rVert_1$, uniformly in~$b>0$. Indeed, Fourier inversion writes its action as an integral of multiplications on the left and right by diagonal unitaries, also on the direct sums occurring in a concatenation. Taking~$\chi_1$ equal to one on the unit ball, the part of~$Z^{[k]}$ with this cutoff has norm at most~$C_k b^{\lvert k\rvert}\lVert Z\rVert_\star$, by applying the same observation to the monomial times the cutoff.

Decompose the complementary multiplier into smooth annuli of radii~$2^j b$,~$j\geq0$, and each annulus into three smooth pieces on which~$\lvert x_i-y_i\rvert\geq c2^jb$ for one choice of~$i$. Dividing out~$(x_i-y_i)^q$ on this piece leaves, after rescaling, a smooth compactly supported multiplier times~$(2^jb)^{\lvert k\rvert-q}$. Summing the geometric series gives
\begin{equation*}
\lVert Z^{[k]}\rVert_\star\leq C_q\Bigl(b^{\lvert k\rvert}\lVert Z\rVert_\star+b^{\lvert k\rvert-q}\max_i\lVert Z^{[qe_i]}\rVert_\star\Bigr)\,.
\end{equation*}
Balancing the terms proves~\eqref{e.interp}, taking a limit if either norm vanishes. For~\eqref{e.M2.separation} use just the coordinate~$i$, a cutoff vanishing for~$\lvert x_i-y_i\rvert\leq b/2$ and equal to one for~$\lvert x_i-y_i\rvert\geq b$, and the same annular sum with~$k=0$.
\end{proof}

Multiplication by fixed site weights or projections at either end commutes with displacement, so these may be included in~$Z$ throughout Lemma~\ref{l.M2.interp}. For example, through the order~$q$ of a family,~\eqref{e.interp} applies with~$\Phi_k$ of Definition~\ref{d.displaced} on the left and~$\Phi_0,\Phi_{qe_i}$ on the right, since~$\gamma_{\lvert k\rvert}=\gamma_q^{\lvert k\rvert/q}$.

\subsection{Brackets of the modified directions}
\label{ss.M2.brackets}

For a family~$B=(B_\iota)$ of rectangular matrices of the same size, let
\begin{equation}
\label{e.M2.variance}
\mathcal V(B)\coloneqq\max\Bigl(\Bigl\lVert\sum_\iota B_\iota B_\iota^*\Bigr\rVert,\Bigl\lVert\sum_\iota B_\iota^*B_\iota\Bigr\rVert\Bigr)\,.
\end{equation}
Its square root is the larger of the operator norms of the row and column concatenations. Hence restriction to a subset of directions decreases it, and transposition or conjugation preserves it. For matrices~$Z,Z'$ independent of the index and a second family~$B'$, in compatible sizes, we have
\begin{equation*}
\mathcal V(ZBZ')^{1/2}\leq\lVert Z\rVert\mathcal V(B)^{1/2}\lVert Z'\rVert\,,\qquad \Bigl\lVert\sum_\iota B_\iota ZB'_\iota\Bigr\rVert\leq\mathcal V(B)^{1/2}\lVert Z\rVert\mathcal V(B')^{1/2}\,.
\end{equation*}
Indeed, the sum is the product of the row, the direct sum of copies of~$Z$ and the column. Lemma~\ref{l.M2.interp} applies to~$\mathcal V^{1/2}$ by using both concatenations.

For the brackets we need the following bound at the current upper parameter,
\begin{equation}
\label{e.M2.gap}
\lVert\mathcal I\rVert+\tau\lVert X^+_s\rVert\leq C_0\,.
\end{equation}
It holds with~$C_0$ depending only on~$I$ if~$\lVert X^+_s\rVert\leq4h^2$ and~$\lVert X^{++}_s-K^{++}_s\rVert\leq\varepsilon_2h^2$ with~$\varepsilon_2$ sufficiently small depending on~$I$. Indeed,~$0\preceq S\preceq\Id$ by~\ref{a.C3} and
\begin{equation*}
(\Id-\tau K^{++}_sS)^{-1}=(\Id-s\msc(z)^2S)(\Id-\msc(z)^2S)^{-1}\,.
\end{equation*}
The right side is bounded uniformly since~$\Im\msc(z)\geq c(I)>0$ and~$\lvert\msc(z)\rvert\leq1$. Use~$\tau h^2\leq1$ and a Neumann series to obtain~\eqref{e.M2.gap}.

\begin{lemma}[Brackets]
\label{l.M2.bracket}
Assume~\eqref{e.M2.gap}. For every~$j\in\N_0^3$,~$Z\succeq0$ and~$Z'$ of rank one, with~$C$ depending only on~$C_0$,
\begin{equation}
\label{e.bracket}
\left\{
\begin{aligned}
&\sum_\iota V_\iota^{(j)}Z(V_\iota^{(j)})^*\preceq C\gamma_{\lvert j\rvert}^{-2}\diag(S\langle Z\rangle)\,,\\
&\sum_\iota\lvert\Tr Z'V_\iota^{(j)}\rvert^2\leq C\gamma_{\lvert j\rvert}^{-2}M^{-1}\sum_{x,y}S_{xy}\lVert Z'_{yx}\rVert_{\rm HS}^2\,.
\end{aligned}
\right.
\end{equation}
The first estimate holds also with the adjoint order reversed. For arbitrary~$Z'$ multiply the second right side by~$M$. The bounds hold for every subset of directions on the left, and~$\lVert V'_\iota\rVert\leq C/\sqrt M\leq(n+M)^C$.
\end{lemma}

\begin{proof}
The diagonal correction in~\eqref{e.M2.solve} is generally nonzero at every site. We first bound the map from the Brownian coordinates to this site field. For complex numbers~$u_\iota$ with~$\sum_\iota\lvert u_\iota\rvert^2=1$ we have
\begin{equation}
\label{e.M2.map}
\Bigl\lVert\tau S\sum_\iota u_\iota f_\iota\Bigr\rVert_2\leq7\tau\lVert\mathcal I\rVert\lVert X^+_s\rVert M^{-1/2}\,.
\end{equation}
Indeed,~$Z_0\coloneqq\sum_\iota u_\iota V_\iota$ has Hilbert--Schmidt norm at most~$M^{-1/2}$. The contribution of its block~$(x,y)$ to~$\langle GZ_0G\rangle_{x'}$ has absolute value at most
\begin{equation*}
M^{-1}\lVert G_{yx'}G_{x'x}\rVert_{\rm HS}\lVert (Z_0)_{xy}\rVert_{\rm HS}\leq\sqrt{(X^+_s)_{x'x}(X^+_s)_{yx'}}\,\lVert (Z_0)_{xy}\rVert_{\rm HS}\,.
\end{equation*}
For each of the seven possible shifts~$y-x$, the matrix of square roots, with indices~$x',x$, has norm at most~$\lVert X^+_s\rVert$. To see this, pair it with nonnegative unit vectors on the two sides and apply Cauchy--Schwarz to the sum over~$x',x$. The two factors squared are pairings with~$X^+_s$ and its transpose, with one vector shifted and extended by zero. Summing over the shifts and using~\eqref{e.M2.solve} proves~\eqref{e.M2.map}, hence also the bound on~$\lVert V'_\iota\rVert$.

By duality, for every~$Z'$,
\begin{equation}
\label{e.M2.diagonal}
\sum_\iota\bigl\lvert\Tr Z'\tau\diag(Sf_\iota)\bigr\rvert^2\leq CM^{-1}\sum_x\lvert\Tr Z'_{xx}\rvert^2\,.
\end{equation}
For rank one,~$\lvert\Tr Z'_{xx}\rvert\leq\lVert Z'_{xx}\rVert_{\rm HS}$, and for a general matrix the bound has the additional factor~$\sqrt M$. Since~$S_{xx}\geq\frac12$, combining~\eqref{e.M2.diagonal} with~\eqref{e.M2.covariance} gives the second bound of~\eqref{e.bracket} at~$j=0$.

For the first bound, test against a vector~$u$. Apply~\eqref{e.M2.map} by duality in each coordinate of~$Z^{1/2}\diag(\tau S\bar f_\iota)u$ and sum, obtaining
\begin{equation*}
\sum_\iota\lVert Z^{1/2}\diag(\tau S\bar f_\iota)u\rVert^2\leq CM^{-1}\sum_x\lVert Z^{1/2}P_xu\rVert^2\leq C\langle u,\diag(S\langle Z\rangle)u\rangle\,.
\end{equation*}
The last step uses~$Z_{xx}\preceq(\Tr Z_{xx})\Id$ and~$S_{xx}\geq\frac12$. The same bound holds without conjugating~$f_\iota$. Adding the unmodified part by the two-square inequality and~\eqref{e.M2.covariance} proves both orders at~$j=0$.

For~$j\ne0$ the diagonal correction vanishes after displacement. More generally, if a scalar weight on oriented blocks vanishes on site blocks, the conjugated covariance pairs only identical entries and multiplies their variances by the squared modulus of the weight. Thus both positive orders and the trace estimate for arbitrary rank hold with the squared supremum of the weight multiplying the unmodified bounds. On bonds~$\lvert(x-y)^j\rvert\leq1$. This proves~\eqref{e.bracket}, and restriction follows by positivity.
\end{proof}

\subsection{Martingale estimates}
\label{ss.M2.martingales}

We give the maximal estimate used for increments and the differential inequality used when it is the Schatten norm itself that must be propagated. For a rectangular matrix~$Z$ let~$\mathscr D(Z)$ be the Hermitian matrix with zero diagonal blocks and off-diagonal blocks~$Z,Z^*$ in that order. Its largest eigenvalue is~$\lVert Z\rVert$, and~$\lVert\sum_\iota\mathscr D(B_\iota)^2\rVert=\mathcal V(B)$ by~\eqref{e.M2.variance}.

\begin{lemma}[Maximal inequality]
\label{l.M2.maximal}
Let~$B_\iota$ be predictable~$n_1\times n_2$ matrices, set to zero after a stopping time. On an interval starting at~$s_0$, assume~$\mathcal V(B)\leq b(s)$, where~$b$ is deterministic given the information at~$s_0$ and has integral at most~$v_0>0$. Conditionally on that information, for every~$u>0$,
\begin{equation}
\label{e.M2.maximal}
\P\Bigl[\sup_s\Bigl\lVert\int_{s_0}^s\sum_\iota B_\iota\,dW_\iota\Bigr\rVert\geq u\Bigr]\leq(n_1+n_2)\exp\Bigl(-\frac{u^2}{2v_0}\Bigr)\,.
\end{equation}
\end{lemma}

\begin{proof}
For~$\lambda>0$ apply It\^o's formula to~$\Tr\exp(\lambda Y)$ with~$Y$ the dilation of the stochastic integral. In an eigenbasis of~$Y$ with eigenvalues~$\lambda_i$, the second derivative in a Hermitian direction~$Z$ is
\begin{equation*}
\lambda^2\sum_{i,j}\lvert Z_{ij}\rvert^2\int_0^1e^{\lambda((1-r)\lambda_i+r\lambda_j)}\,dr\leq\lambda^2\Tr\bigl(e^{\lambda Y}Z^2\bigr)\,.
\end{equation*}
The formula follows by differentiating the exponential series, and the inequality by bounding the integral by the mean of its endpoint values. Summing with~$Z=\mathscr D(B_\iota)$ shows that
\begin{equation*}
\exp\Bigl(-\frac{\lambda^2}2\int_{s_0}^sb(r)\,dr\Bigr)\Tr e^{\lambda Y_s}
\end{equation*}
is a nonnegative local supermartingale starting at~$n_1+n_2$. At the first passage of the norm through~$u$ it is at least~$\exp(\lambda u-\lambda^2v_0/2)$. Optional stopping and~$\lambda=u/v_0$ give~\eqref{e.M2.maximal}.
\end{proof}

For a complex scalar the prefactor is two and~$\mathcal V(B)=\sum_\iota\lvert B_\iota\rvert^2$. Thus for every~$w>0$ and~$N$ entries with Euclidean norms of their noise coefficients at most~$b_1$ and absolute drifts at most~$b_2$, over an interval of length~$a_1$, every increment from the start is bounded by
\begin{equation}
\label{e.M2.entries}
b_1\sqrt{2a_1\bigl(\log(2N)+w\bigr)}+b_2a_1
\end{equation}
outside an event of conditional probability at most~$e^{-w}$, provided the bounds are known at the start. This is the union bound in~\eqref{e.M2.maximal}.

A nonnegative adapted damping rate~$b$ with locally integrable paths increases the maximal bound on the martingale term by at most a factor of two. Indeed, if~$dZ=-bZ\,ds+dY$ with~$Y$ a continuous martingale and~$Y_{s_0}=Z_{s_0}=0$, multiplication by the adapted integrating factor~$\exp(\int_{s_0}^s b)$ and integration by parts give
\begin{equation*}
Z_s=Y_s-\int_{s_0}^s b(r)\exp\Bigl(-\int_r^s b\Bigr)Y_r\,dr\,,\qquad \lVert Z_s\rVert\leq2\sup_{r\leq s}\lVert Y_r\rVert\,.
\end{equation*}
The kernel has integral at most one. A finite number of jumps adds at most the sum of their norms to the bound.

For estimates uniform in a unit vector at a site we use, for~$0<\varepsilon<1$, an~$\varepsilon$-net of the complex unit sphere of cardinality at most~$(1+2/\varepsilon)^{2M}$. This follows by comparing volumes of balls of radius~$\varepsilon/2$ about a maximal separated set. By the triangle inequality the supremum of a seminorm is at most~$(1-\varepsilon)^{-1}$ times its maximum on the net. For a matrix, testing~$\lvert u^*Zu'\rvert$ on two nets gives the factor~$(1-2\varepsilon)^{-1}$ when~$\varepsilon<1/2$. For a positive definite quadratic form known at the start, map the net by the inverse square root of its matrix. One extends the fourth root of a sum of fourth powers of norms of linear images, and the square root of a sum of squares, since these are seminorms.

\smallskip

The gradient below is taken for the real inner product~$\Re\Tr Z^*Z'$.

\begin{lemma}[It\^o inequality for the Schatten norm]
\label{l.M2.schatten}
Let~$q_{\rm pol}\geq1$ be an integer and~$dZ=\sum_\iota B_\iota\,dW_\iota+D_Z\,ds$ a rectangular matrix differential. The gradient of~$\lVert Z\rVert_{2q_{\rm pol}}^2$ has dual Schatten norm~$2\lVert Z\rVert_{2q_{\rm pol}}$ and nuclear norm at most~$2\operatorname{rank}(Z)^{1/(2q_{\rm pol})}\lVert Z\rVert_{2q_{\rm pol}}$. At~$Z\ne0$ the drift from second derivatives is bounded above by
\begin{equation}
\label{e.schattenito}
Cq_{\rm pol}\max\Bigl(\Bigl\lVert\sum_\iota B_\iota^*B_\iota\Bigr\rVert_{q_{\rm pol}},\Bigl\lVert\sum_\iota B_\iota B_\iota^*\Bigr\rVert_{q_{\rm pol}}\Bigr)\,,
\end{equation}
with an absolute constant. The integrated upper inequality, with the gradient paired against~$dZ$ and~\eqref{e.schattenito} integrated in time, holds also through zeros of~$Z$.
\end{lemma}

\begin{proof}
For an integer~$q\geq1$ write~$F_q(Z)\coloneqq\Tr\lvert Z\rvert^{2q}=\frac12\Tr\mathscr D(Z)^{2q}$. At~$Z\ne0$ the gradient of~$F_q^{1/q}$ is~$2F_q^{1/q-1}Z\lvert Z\rvert^{2q-2}$. Its singular values give the asserted norm at exponent~$2q/(2q-1)$, and H\"older's inequality over the nonzero singular values gives the nuclear bound. The gradient is zero at the origin.

For~$q=1$ the second-order term is~$\sum_\iota\lVert B_\iota\rVert_{\rm HS}^2$. For~$q>1$, differentiating the trace polynomial twice in an eigenbasis of~$\mathscr D(Z)$ gives, against~$\lvert\mathscr D(B_\iota)_{ij}\rvert^2$, the coefficient
\begin{equation*}
q\frac{\lambda_i^{2q-1}-\lambda_j^{2q-1}}{\lambda_i-\lambda_j}\leq Cq^2\bigl(\lvert\lambda_i\rvert^{2q-2}+\lvert\lambda_j\rvert^{2q-2}\bigr)
\end{equation*}
with the derivative at coincident eigenvalues. Hence
\begin{equation*}
\sum_\iota D^2F_q(Z)[B_\iota,B_\iota]\leq Cq^2\Tr\Bigl(\lvert\mathscr D(Z)\rvert^{2q-2}\sum_\iota\mathscr D(B_\iota)^2\Bigr)\,.
\end{equation*}
Trace H\"older with exponents~$q/(q-1),q$ gives a factor~$(2F_q)^{1-1/q}$ and at most twice the maximum in~\eqref{e.schattenito} for~$q_{\rm pol}=q$. By concavity of the outer power we need only multiply by~$F_q^{1/q-1}/q$, which cancels the power of~$F_q$.

The same upper bound holds for~$(F_q+\varepsilon)^{1/q}$ with~$\varepsilon>0$, including at zero, and its gradient satisfies the same bounds. On bounded stopped intervals the gradients converge in the drift integral and, by the It\^o isometry and the maximal inequality for square-integrable martingales, in the stochastic integral uniformly in probability. Letting~$\varepsilon$ tend to zero and removing the localization proves the integrated inequality.
\end{proof}

\subsection{From local estimates to relative estimates}
\label{ss.M2.relative}

The gain from Lemma~\ref{l.M2.cancellation} is that we can subtract a different constant in each box, on both sides of the matrix. We use the relative norm~$\lVert Z\rVert_{\mathscr E}$ of Section~\ref{ss.setting}.
For the localization estimates let~$\mathscr E$ be a spectral function of~$\Id-S$ satisfying, for some~$r>0$ and~$c_1>0$,
\begin{equation}
\label{e.M2.floor}
\mathscr E\succeq c_1\min\bigl(\Id,r^2(\Id-S)\bigr)\,.
\end{equation}
Its kernel is at most the constants. When they are in the kernel, finiteness of the relative norm requires both sums of~$Z$ to vanish, and the inverse square roots are taken on~$\one^\perp$. The form~$\mathcal E_{\tau,a}$ of~\eqref{e.M1.energy}, with~$a\geq0$ and~$\tau>0$, satisfies~\eqref{e.M2.floor} with~$c_1=1/2$ and every~$r\leq\tau^{-1/2}$, since~$(x+a)/(x+a+\tau)\geq x/(x+\tau)$ for~$x\geq0$. We use~$f_Q$ for the mean on a coordinate box~$Q$ and~$\one_Q$ for its indicator.

\begin{lemma}[Localization in the relative norm]
\label{l.M2.boxes}
Assume~\eqref{e.M2.floor}. Let~$n'\geq r$. For boxes~$Q$ of side lengths at most~$n'$ and overlap at most~$m$, with~$C$ depending on~$c_1$ and~$c_*$,
\begin{equation}
\label{e.M2.poincare}
\sum_Q\lVert\one_Q(f-f_Q)\rVert^2\leq Cm(n'/r)^2\langle f,\mathscr E f\rangle\,.
\end{equation}
If each~$Z_Q$ is supported in~$Q\times Q$ and has zero row and column sums, then
\begin{equation}
\label{e.M2.boxes}
\Bigl\lVert\sum_QZ_Q\Bigr\rVert_{\mathscr E}\leq Cm(n'/r)^2\max_Q\lVert Z_Q\rVert\,.
\end{equation}
\end{lemma}

\begin{proof}
Let~$f_<$ and~$f_>$ be the spectral projections of~$f$ for~$\Id-S$ on~$[0,r^{-2}]$ and~$(r^{-2},\infty)$, respectively. Subtracting the mean is an orthogonal projection on each box, so the upper part contributes at most~$m\lVert f_>\rVert^2$. For the lower part we use
\begin{equation*}
\lVert\one_Q(f_<-(f_<)_Q)\rVert^2\leq C(n')^2\sum_{x,y\in Q,\,x\sim y}S_{xy}\lvert f_<(x)-f_<(y)\rvert^2\,.
\end{equation*}
Indeed, telescoping along an interval and applying Cauchy--Schwarz gives the bound on each coordinate line with unit weights. Average successively in the three coordinates and use~$S_{xy}\geq c_*$ on every internal bond. Each bond occurs at most~$m$ times, so the sum is bounded by~$Cm(n')^2\langle f_<,(\Id-S)f_<\rangle$. Now~\eqref{e.M2.floor} gives~\eqref{e.M2.poincare} on combining the two parts. In each pairing~$f^{\mathrm t}Z_Qg$ subtract~$f_Q$ and~$g_Q$ on~$Q$ and apply Cauchy--Schwarz over~$Q$ with~\eqref{e.M2.poincare}. This proves~\eqref{e.M2.boxes}.
\end{proof}

Truncation to a box need not preserve the cancellations.

\begin{definition}[Anchored parts]
\label{d.M2.anchor}
Let~$Z$ be a site matrix with both sums zero and let~$o\in\Lambda$. For~$\mathcal P\subset\Lambda\times\Lambda$, the \emph{part of~$Z$ in~$\mathcal P$ anchored at~$o$} is
\begin{equation}
\label{e.M2.anchor}
Z^{\mathcal P}\coloneqq\sum_{(x,y)\in\mathcal P}Z_{xy}(e_x-e_o)(e_y-e_o)^{\mathrm t}\,.
\end{equation}
\end{definition}

The part in~$\Lambda\times\Lambda$ is~$Z$. Indeed, all additional terms vanish on expanding. Every partial sum has both sums zero and norm at most twice the sum of the absolute values of its selected entries~$\lvert Z_{xy}\rvert$. For zero column sums alone replace~$e_y-e_o$ by~$e_y$ and the factor two by~$\sqrt2$.

\begin{proposition}[Localization]
\label{p.M2.localization}
Assume~\eqref{e.M2.floor}. Let~$(Y_U)_U$ be a finite family of site matrices with both sums zero. For each~$U$ let~$U_1\subset U_2$ be boxes and~$o_U\in U_1$. Suppose that the boxes~$U_i$ have side lengths at most~$n_i$ and overlap at most~$m_i$, for~$i=1,2$, and that~$r\leq n_1\leq n_2$. Let~$B_U$ and~$T_U$ be the parts of~$Y_U$ in~$(U_2\times U_2)\setminus(U_1\times U_1)$ and in the complement of~$U_2\times U_2$, anchored at~$o_U$. Then
\begin{equation}
\label{e.M2.localization}
\begin{aligned}
\Bigl\lVert\sum_UY_U\Bigr\rVert_{\mathscr E}&\leq Cm_1(n_1/r)^2\max_U\bigl(\lVert Y_U\rVert+\lVert B_U+T_U\rVert\bigr)\\
&\qquad+Cm_2(n_2/r)^2\max_U\lVert B_U\rVert+\Bigl\lVert\sum_UT_U\Bigr\rVert_{\mathscr E}\,.
\end{aligned}
\end{equation}
If~$U_1=U_2$ for every~$U$, then~$B_U=0$ and the second term is absent.
\end{proposition}

\begin{proof}
Let~$A_U$ be the part of~$Y_U$ in~$U_1\times U_1$ anchored at~$o_U$. Then~$Y_U=A_U+B_U+T_U$ and~$\lVert A_U\rVert\leq\lVert Y_U\rVert+\lVert B_U+T_U\rVert$. Since~$o_U\in U_1$, the matrices~$A_U$ and~$B_U$ are supported in~$U_1\times U_1$ and~$U_2\times U_2$, respectively. Apply~\eqref{e.M2.boxes} to~$(A_U)$ with the boxes~$U_1$ and to~$(B_U)$ with the boxes~$U_2$, and add~$\lVert\sum_UT_U\rVert_{\mathscr E}$.
\end{proof}

\begin{corollary}[Localization with small entries]
\label{c.M2.entries}
In Proposition~\ref{p.M2.localization} let
\begin{equation*}
\beta_1\coloneqq\max_U\sum_{(x,y)\in(U_2\times U_2)\setminus(U_1\times U_1)}\lvert(Y_U)_{xy}\rvert\,,\qquad \beta_2\coloneqq\sum_U\,\sum_{(x,y)\notin U_2\times U_2}\lvert(Y_U)_{xy}\rvert\,.
\end{equation*}
If~$\mathscr E=\mathcal E_{\tau,a}$ with~$0<\tau\leq1$ and~$a\geq0$, then
\begin{equation}
\label{e.M2.entries.bound}
\Bigl\lVert\sum_UY_U\Bigr\rVert_{\tau,a}\leq Cm_1(n_1/r)^2\Bigl(\max_U\lVert Y_U\rVert+\beta_1+\beta_2\Bigr)+Cm_2(n_2/r)^2\beta_1+C(1+\tau n^2)\beta_2\,.
\end{equation}
\end{corollary}

\begin{proof}
By the bound on anchored parts,~$\lVert B_U\rVert\leq2\beta_1$ and~$\lVert B_U+T_U\rVert\leq2(\beta_1+\beta_2)$. The matrix~$\sum_UT_U$ has both sums zero and norm at most~$2\beta_2$, so its relative norm is at most~$(1+C\tau n^2)2\beta_2$ by~\eqref{e.M1.norms}.
\end{proof}

For a symmetric matrix one can dispense with a decomposition into individually centered matrices. We say a matrix has range~$n'$ if its blocks vanish at distances greater than~$n'$.

\begin{lemma}[Matrices of finite range]
\label{l.M2.range}
Assume~\eqref{e.M2.floor}. Let~$Z$ have range~$n'\geq r$ and zero column sums. Then
\begin{equation*}
\lVert\mathscr E^{-1/2}Z\rVert\leq C(n'/r)\lVert Z\rVert\,.
\end{equation*}
If also~$Z=Z^{\mathrm t}$, then
\begin{equation}
\label{e.M2.range}
\lVert Z\rVert_{\mathscr E}\leq C(n'/r)^2\lVert Z\rVert\,.
\end{equation}
The constants depend only on~$c_1$ and~$c_*$.
\end{lemma}

\begin{proof}
For~$n'<1$ the matrix vanishes. Otherwise partition the cube into boxes of side lengths comparable to~$n'$, using the whole cube if~$n'\geq n$. For each box~$Q$ let~$Q^+$ be a fixed enlargement containing all boxes within distance~$n'$ of~$Q$. The enlargements have bounded overlap. The vector~$Z(\one_Qg)$ is supported on~$Q^+$ and has zero sum. Consequently
\begin{equation*}
\lvert f^{\mathrm t}Zg\rvert\leq\lVert Z\rVert\Bigl(\sum_Q\lVert\one_{Q^+}(f-f_{Q^+})\rVert^2\Bigr)^{1/2}\lVert g\rVert\,,
\end{equation*}
which proves the first bound by~\eqref{e.M2.poincare}.

For the second, split both functions into box means and fluctuations. The term with two fluctuations satisfies the required bound by~\eqref{e.M2.poincare}. In the term with a fluctuation on~$Q$ on the left, subtract~$g_Q$ from every contributing mean~$g_{Q'}$ on the right, using~$Z\one=0$. For these neighbors,
\begin{equation*}
\lvert Q'\rvert^{1/2}\lvert g_{Q'}-g_Q\rvert\leq C\lVert\one_{Q^+}(g-g_{Q^+})\rVert
\end{equation*}
by subtracting~$g_{Q^+}$ and using comparability of their volumes. There are boundedly many neighbors per box, so Cauchy--Schwarz and~\eqref{e.M2.poincare} give the bound for this term and its transpose.

For the two means, the matrix with entries~$a_{QQ'}\coloneqq\one_Q^{\mathrm t}Z\one_{Q'}$ is symmetric with zero sums. Hence
\begin{equation*}
\sum_{Q,Q'}a_{QQ'}f_Qg_{Q'}=-\frac12\sum_{Q,Q'}a_{QQ'}(f_Q-f_{Q'})(g_Q-g_{Q'})\,.
\end{equation*}
Use~$\lvert a_{QQ'}\rvert\leq\lVert Z\rVert\sqrt{\lvert Q\rvert\lvert Q'\rvert}$, the bound for neighboring means and~\eqref{e.M2.poincare} once more.
\end{proof}

When combining estimates on different boxes we use the following consequence of the two cancellations.

\begin{lemma}[Expansion about cell means]
\label{l.M2.cells}
Let~$Z=Z^{\mathrm t}$ with~$Z\one=0$. Let~$Z_{QQ'}$ be its blocks on a partition of~$\Lambda$, and let~$f_0$ be constant on each cell, with value~$f_0(Q)$. Write~$w_Q$ and~$\one_Q$ for the restrictions of~$f-f_0$ and of~$\one$ to~$Q$. Then
\begin{align}
f^{\mathrm t}Zf & =\sum_{Q,Q'}w_Q^{\mathrm t}Z_{QQ'}w_{Q'}+2\sum_{Q,Q'}w_Q^{\mathrm t}Z_{QQ'}\one_{Q'}\bigl(f_0(Q')-f_0(Q)\bigr)
\notag \\ & \qquad
-\frac12\sum_{Q,Q'}\one_Q^{\mathrm t}Z_{QQ'}\one_{Q'}\bigl(f_0(Q')-f_0(Q)\bigr)^2\,.
\label{e.M1.cells}
\end{align}
\end{lemma}

\begin{proof}
Expand the quadratic form about~$f_0$. In the cross term subtract~$f_0(Q)$ from~$f_0(Q')$ by the zero row sums. In the last term the squares of the two individual values sum to zero by the row and column sums, leaving only their product.
\end{proof}

\subsection{Localization of the coefficients}
\label{ss.M2.localization}

We use two ways of localizing an inverse. For the shifted resolvent of a range-one input we can use exponential decay even if its norm is large. For the inverses in the trace and continuation equations we will have bounds on the norms of the matrices and their inverses, but only approximate locality of the matrices.

\begin{lemma}[Two estimates for inverses]
\label{l.M2.inverses}
Let~$Z$ be an invertible block matrix. If it has range one with off-diagonal blocks of norm at most~$b_1$ and~$\lVert Z^{-1}\rVert\leq b_2$, then with an absolute~$c>0$,
\begin{equation}
\label{e.M2.exponential}
\lVert(Z^{-1})_{xy}\rVert\leq2b_2\exp\Bigl(-\frac{c\lvert x-y\rvert_\infty}{1+b_1b_2}\Bigr)\,.
\end{equation}
If~$\lVert Z\rVert+\lVert Z^{-1}\rVert\leq C_1$ and~$\lVert Z-Z_b\rVert\leq\varepsilon$ for a matrix~$Z_b$ of range~$b$, then for~$\varepsilon$ sufficiently small and~$k\geq1$,
\begin{equation}
\label{e.M2.polynomial}
\Bigl\lVert Z^{-1}-\beta_0\sum_{j=0}^{k-1}(\Id-\beta_0 Z_b^*Z_b)^jZ_b^*\Bigr\rVert\leq C(\varepsilon+e^{-ck})\,,
\end{equation}
with~$\beta_0,c,C>0$ and the smallness threshold depending only on~$C_1$. The polynomial has range at most~$(2k+1)b$.
\end{lemma}

\begin{proof}
For~\eqref{e.M2.exponential} conjugate~$Z$ by multiplication by~$\exp(\lambda\lvert x-y\rvert_\infty)$ at~$x$, keeping~$y$ fixed. The diagonal is unchanged. For~$0<\lambda\leq1$ the change has absolute block row and column sums at most~$C\lambda b_1$ by bounded degree. With~$\lambda=c/(1+b_1b_2)$ these are at most~$1/(2b_2)$. The conjugated inverse has norm at most~$2b_2$, giving~\eqref{e.M2.exponential} on its column at~$y$.

For~\eqref{e.M2.polynomial} first replace~$Z$ by~$Z_b$. The inverse changes by at most~$C\varepsilon$ by the resolvent identity. The spectrum of~$Z_b^*Z_b$ lies in a fixed compact subinterval of~$(0,\infty)$ depending only on~$C_1$. Choose~$\beta_0$ so that~$\lVert\Id-\beta_0 Z_b^*Z_b\rVert\leq1-c$. The geometric series for~$(Z_b^*Z_b)^{-1}Z_b^*$ gives the bound, and ranges add in a product. In this order of approximation the factor on~$\varepsilon$ is independent of~$k$.
\end{proof}

\smallskip

Here is the summation of the errors when the side of the cube is much larger than the current length. Suppose the hypotheses of Lemma~\ref{l.M2.locality} hold uniformly up to the stopping time, first with~$\mathsf W=\mathsf W_1$ and then with~$\mathsf W=\mathsf W_2\geq n+M$. Let~$b'_1\leq b'_2$ be the two resulting radii in~\eqref{e.M2.width} at precisions~$\mathsf W_1^{-p_1},\mathsf W_2^{-p_2}$, respectively, each increased by one to include the other endpoint of every assigned bond. Assign the roots to boxes and use Corollary~\ref{c.M2.entries} on the integrated centered increments of each box, with the anchor in that box, the first accuracy between its enlargements by~$b'_1$ and~$b'_2$ and the second accuracy outside the second.

Indeed, for an entry having an index outside the corresponding enlargement the drift of one root is bounded by~$\mathsf W_i^{-p_i}$ and the Euclidean norm of its noise coefficients by~$\sqrt2 M \mathsf W_i^{-p_i}$. For a box with~$N_b$ roots we can bound the two by~$N_b\mathsf W_i^{-p_i}$ and~$\sqrt{2N_b}M \mathsf W_i^{-p_i}$. Formula~\eqref{e.M2.entries} gives the integrated bounds, with the logarithm computed for the actual number of entries and events under consideration.

Thus if the second radius, the counts of entries and roots per enlarged box, overlap, relative norm factors, fixed displacement powers and the logarithmic factors in the intermediate estimate are bounded by fixed powers of~$\mathsf W_1$, its error is at most~$C \mathsf W_1^{C-p_1}$. The exterior error is at most~$C \mathsf W_2^{C-p_2}$ when those factors and the total counts are bounded by fixed powers of~$\mathsf W_2$. Choose the target precisions after these powers, and the two input precisions after the targets, using the widths available at those input precisions. Only the errors are summed over the roots in this way. The estimates for the full increments use the brackets and drifts restricted to the given set of roots.

\subsection{Passing from deterministic horizons to the current time}
\label{ss.M2.horizons}

The stochastic integral in~\eqref{e.M2.continued} uses a deterministic horizon. At the end of a stopped interval we want to compare the current data with the continuation of the initial data up to that same, possibly random, time. The following observation requires regularity only in the horizon of the algebraic continuation.

\begin{lemma}[Choice of the horizon]
\label{l.M2.mesh}
Let~$a\geq0$,~$\delta>0$ and~$0\leq s_{\rm in}<s_{\rm fin}\leq1$ with~$a+1-s_{\rm fin}>0$. Let~$\mathcal N\subset[s_{\rm in},s_{\rm fin}]$ be a finite set containing~$s_{\rm fin}$ and meeting every interval~$[s,s+\delta]$ with~$s_{\rm in}\leq s\leq s_{\rm fin}-\delta$. For~$s\in[s_{\rm in},s_{\rm fin}]$ let~$s'$ be the least point of~$\mathcal N$ with~$s'\geq s$. For~$s\leq\sigma\leq s'$ let~$D(\sigma)$ be site matrices with both sums zero, differentiable in~$\sigma$, and let~$\beta,K\geq0$ satisfy
\begin{equation*}
\lVert D(s')\rVert_{1-s',a}\leq\beta\,,\qquad \lVert\partial_\sigma D(\sigma)\rVert\leq K\quad(s\leq\sigma\leq s')\,.
\end{equation*}
Then~$s'\leq s+\delta$ and
\begin{equation}
\label{e.M2.mesh}
\lVert D(s)\rVert_{1-s,a}\leq(1+Cn^2\delta)\beta+(1+Cn^2)K\delta\,.
\end{equation}
For matrices~$D(\sigma)$ with arbitrary sums, the same hypotheses with the operator norm in the first one give~$\lVert D(s)\rVert\leq\beta+K\delta$.
\end{lemma}

\begin{proof}
If~$s\leq s_{\rm fin}-\delta$, then~$\mathcal N$ meets~$[s,s+\delta]$, and otherwise~$s'\leq s_{\rm fin}<s+\delta$. If~$s'=s$ there is nothing to prove. Otherwise let~$\tau=1-s$ and~$\tau'=1-s'$, so that~$0\leq\tau'<\tau\leq1$ and~$a+\tau'>0$. By~\eqref{e.M1.norms}, applied to~$D(s')$ and to~$D(s)-D(s')$,
\begin{equation*}
\lVert D(s')\rVert_{\tau,a}\leq(1+Cn^2\delta)\beta\,,\qquad \lVert D(s)-D(s')\rVert_{\tau,a}\leq(1+C\tau n^2)K\delta\,.
\end{equation*}
The triangle inequality gives~\eqref{e.M2.mesh}. In operator norm no energy is changed.
\end{proof}

\begin{lemma}[Derivatives in the horizon]
\label{l.M2.derivatives}
Let~$(v,X)$ satisfy~\eqref{e.M1.ward.pair} at time~$s$ and let~$P\geq1$. Suppose that for~$s\leq\sigma\leq s'$, with~$\tau_\sigma=1-\sigma$, the continuation~$\mathcal Y_\sigma$ to~$\sigma$ exists and~$\lVert\mathcal Y_\sigma\rVert+\lVert v\rVert_\infty+(\lvert\Delta\rvert+\tau_\sigma)^{-1}\leq P$. Then the derivatives in~$\sigma$ of~$\mathcal Y_\sigma$ and of~$\T,\mathcal L,C_{\tau_\sigma},C^\circ_{\tau_\sigma}$ in~\eqref{e.M2.transform} for~$(v,\mathcal Y_\sigma)$, one-sided at the ends, are at most~$CP^C$ in norm. If also~$\lVert(\Id+\tau_\sigma\mathcal Y_\sigma(\Id-S))^{-1}\rVert\leq P$, the same holds for~$\mathcal F$ and~$\mathcal C_{\tau_\sigma}$. The exponent is absolute.
\end{lemma}

\begin{proof}
Write~$\tau=\tau_\sigma$ and~$d=\Delta+\tau v_*$, so that~$\lvert d\rvert\geq c(\lvert\Delta\rvert+\tau)\geq cP^{-1}$. The continuation keeps~$v$, and~$\partial_\sigma\mathcal Y_\sigma=\mathcal Y_\sigma S\mathcal Y_\sigma$ by~\eqref{e.M1.compose}. The coefficients~$\tau/d$ and~$\alpha_\tau=\Delta/d$ are bounded, with derivatives~$-\Delta/d^2$ and~$\Delta v_*/d^2$ of modulus at most~$CP$. Since~$\mathcal Q$ is an orthogonal projection, the factors in~\eqref{e.M2.transform}, the vector~$\T^{\mathrm t}\one$ and their derivatives are bounded by~$CP^2$, and the product rule gives the first assertion. With~$\Xi\coloneqq\Id+\tau\mathcal Y_\sigma(\Id-S)$,
\begin{equation*}
\partial_\sigma\mathcal F=\Xi^{-1}\partial_\sigma(\tau\mathcal Y_\sigma)(\Id-S)\Xi^{-1}\tau\mathcal Y_\sigma-\Xi^{-1}\partial_\sigma(\tau\mathcal Y_\sigma)\,,\qquad \partial_\sigma(\tau\mathcal Y_\sigma)=-\mathcal Y_\sigma+\tau\mathcal Y_\sigma S\mathcal Y_\sigma\,.
\end{equation*}
With~$\lVert\Xi^{-1}\rVert\leq P$ this is at most~$CP^C$, and the product rule gives the bound for~$\mathcal C_\tau$.
\end{proof}

\subsection{Agreement on a common region}
\label{ss.M2.agreement}

When the cube is cut, the shifted resolvent changes even at sites where both the matrix entries and the conductances stay the same. In fact the diagonal shift there still depends on the trace on the new cube. To compare the traces, we divide their difference by the geometric mean of their imaginary parts. The two orders of the Ward identity then give a strict contraction at positive imaginary part.

Let~$\Lambda_2\subseteq\Lambda_1$ be cubes of sides at most~$n\leq J^{B^3}$, with~$B\geq1$ fixed and~$J$ sufficiently large. At~$s_J=1-J^{-2}$ let~$G_{\Lambda_i}$ be the shifted resolvent on~$\Lambda_i$ with Hermitian input~$H'_i$ of range one and norm at most~$J$, walk matrix~$S_i$, and~$z=E+\ii J^{-10}$ with~$\lvert E\rvert\leq2$. Write~$g_{\Lambda_i}$ for its trace field. Let~$\mathcal A\subseteq\Lambda_2$ be a set on which the entire rows of~$H'_1,S_1$ are supported in~$\Lambda_2$ and agree with those of~$H'_2,S_2$, respectively. Denote by~$\widehat G_{\Lambda_2}$ the extension of~$G_{\Lambda_2}$ by zero. On~$\Lambda_2$ let
\begin{equation*}
w_x\coloneqq\frac{\lvert g_{\Lambda_2,x}-g_{\Lambda_1,x}\rvert}{\sqrt{\Im g_{\Lambda_1,x}\Im g_{\Lambda_2,x}}}\,.
\end{equation*}

\begin{lemma}[Agreement in the interior]
\label{l.M2.agreement}
In the above setting~$\lVert G_{\Lambda_i}\rVert\leq J^{10}$ and~$\Im g_{\Lambda_i}\geq cJ^{-30}$. For every~$N>0$ and~$\dist(x,\Lambda_1\setminus\mathcal A)>J^{30}$,
\begin{equation}
\label{e.M2.contraction}
w_x\leq(1-cJ^{-18})\max_{y\in\Lambda_2,\,\lvert y-x\rvert_\infty\leq J^{30}}w_y+C_Nn^{-N}\,.
\end{equation}
If~$\dist(x,\Lambda_1\setminus\mathcal A)\geq2J^{52}$, then
\begin{equation}
\label{e.M2.agreement}
\lvert g_{\Lambda_2,x}-g_{\Lambda_1,x}\rvert+\lVert P_x(G_{\Lambda_1}-\widehat G_{\Lambda_2})\rVert+\lVert(G_{\Lambda_1}-\widehat G_{\Lambda_2})P_x\rVert\leq C_Nn^{-N}\,.
\end{equation}
The constants depend only on~$B$ and~$N$.
\end{lemma}

\begin{proof}
We first isolate the change of the diagonal shift in the resolvent identity. We then prove~\eqref{e.M2.contraction} and iterate it before returning to the rows and columns.

\smallskip

\emph{Step 1.} Here~$\tau=J^{-2}$ and~$\eta=J^{-10}$. By Proposition~\ref{p.stability},~$-\Im G_{\Lambda_i}^{-1}\succeq\eta\Id$, giving~$\lVert G_{\Lambda_i}\rVert\leq J^{10}$. Thus~$\lVert G_{\Lambda_i}^{-1}\rVert\leq J+\lvert z\rvert+\tau J^{10}\leq CJ^8$. The matrix identity underlying~\eqref{e.ward} gives
\begin{equation}
\label{e.M2.ward}
\Im G_{\Lambda_i}=G_{\Lambda_i}\diag(\eta\one+\tau S_i\Im g_{\Lambda_i})G_{\Lambda_i}^*=G_{\Lambda_i}^*\diag(\eta\one+\tau S_i\Im g_{\Lambda_i})G_{\Lambda_i}\,.
\end{equation}
It follows by taking the difference of the resolvent and its adjoint in the two orders. Hence~$\Im G_{\Lambda_i}\succeq cJ^{-26}\Id$ and in particular the stated trace lower bound holds.

On the complement of~$\Lambda_2$ in~$\Lambda_1$ use the inverse of the compression of~$H'_1-z$ to that complement. Let~$\widehat G$ be its direct sum with~$G_{\Lambda_2}$. Then~$\lVert\widehat G\rVert\leq J^{10}$, and by~\eqref{e.M2.exponential} both~$\widehat G$ and~$G_{\Lambda_1}$ have blocks bounded by~$2J^{10}\exp(-cJ^{-11}\lvert x-y\rvert_\infty)$. Let~$\Psi\coloneqq\widehat G^{-1}-G_{\Lambda_1}^{-1}$. We have
\begin{equation}
\label{e.M2.difference}
G_{\Lambda_1}-\widehat G=\widehat G\Psi G_{\Lambda_1}=G_{\Lambda_1}\Psi\widehat G\,.
\end{equation}
The norm of~$\Psi$ is at most~$CJ^8$. In every row~$y\in\mathcal A$, only its diagonal block can be nonzero, and that block is~$-\tau(S_2(g_{\Lambda_2}-g_{\Lambda_1}))_y\Id$, with the first-cube trace restricted to~$\Lambda_2$. The same holds for columns by Hermiticity of the inputs.

\smallskip

\emph{Step 2.} Fix~$x$ as in~\eqref{e.M2.contraction}. In the normalized trace at~$x$ of~$\widehat G\Psi G_{\Lambda_1}$, the rows of~$\Psi$ at distance greater than~$J^{30}/2$ from~$x$ contribute at most~$CJ^{30}n^3e^{-cJ^{19}}$ by the block decay of~$\widehat G$. Let~$w_{\max}$ be the maximum in~\eqref{e.M2.contraction}. For every remaining~$y$, all neighbors are within distance~$J^{30}$ of~$x$. By nonnegativity and equality of the walk rows, Cauchy--Schwarz gives
\begin{equation*}
\lvert(S_2(g_{\Lambda_2}-g_{\Lambda_1}))_y\rvert\leq w_{\max}\sqrt{(S_1\Im g_{\Lambda_1})_y(S_2\Im g_{\Lambda_2})_y}\,.
\end{equation*}
In each factor we gain from the positive imaginary part, since~$\tau S_i\Im g_{\Lambda_i}\leq J^8\one$ implies
\begin{equation*}
\tau S_i\Im g_{\Lambda_i}\leq(1-cJ^{-18})(\eta\one+\tau S_i\Im g_{\Lambda_i})\,.
\end{equation*}
Take the Hilbert--Schmidt inequality in the block trace and Cauchy--Schwarz in~$y$. After squaring the two factors multiplying~$w_{\max}$, we obtain the sums
\begin{equation*}
\sum_y\frac{\tau(S_2\Im g_{\Lambda_2})_y}{M}\lVert(G_{\Lambda_2})_{xy}\rVert_{\rm HS}^2\,,\qquad \sum_y\frac{\tau(S_1\Im g_{\Lambda_1})_y}{M}\lVert(G_{\Lambda_1})_{yx}\rVert_{\rm HS}^2\,,
\end{equation*}
over~$\lvert y-x\rvert_\infty\leq J^{30}/2$. By the two orders in~\eqref{e.M2.ward}, extending these sums to the respective cubes bounds them by~$(1-cJ^{-18})\Im g_{\Lambda_i,x}$ for~$i=2,1$, respectively. Dividing by the geometric mean proves~\eqref{e.M2.contraction}, with error bounded by~$CJ^{60}n^3e^{-cJ^{19}}$. This is at most~$C_Nn^{-N}$ since~$\log n\leq B^3\log J$.

\smallskip

\emph{Step 3.} Initially~$w_y\leq CJ^{40}$. Iterate~\eqref{e.M2.contraction} with the exponential error just obtained, increasing the distance to the complement by~$J^{30}$ at every step. After~$\lceil J^{22}\rceil$ steps, at distances greater than~$J^{52}+2J^{30}$,
\begin{equation*}
w_y\leq CJ^{40}e^{-cJ^4}+CJ^{83}n^3e^{-cJ^{19}}\leq C_N J^{-30}n^{-N}\,.
\end{equation*}
For~$x$ as in~\eqref{e.M2.agreement}, this applies throughout the ball of radius~$J^{30}/2$ about~$x$ and at all of its neighbors. There the absolute trace difference is at most~$C_NJ^{-20}n^{-N}$. In the row at~$x$ of~$\widehat G\Psi G_{\Lambda_1}$ the diagonal part of~$\Psi$ on this ball thus has norm at most~$C_NJ^{-22}n^{-N}$, which suffices since the two resolvents have norms at most~$J^{10}$. The rest is bounded by the exponential estimate of Step~2, also in row norm. For the column use the last product in~\eqref{e.M2.difference} with the decay of~$\widehat G$ on the right. The row and column of~$\widehat G$ at~$x$ agree with those of~$\widehat G_{\Lambda_2}$, as required.
\end{proof}
\section{Coefficients from fourth powers}
\label{s.M3}

We estimate the fluctuations of the shifted resolvent~$G_s$ and of the two-resolvent matrix~$X_s$ of~\eqref{e.shifted} on the cube~$\Lambda$. For a unit vector~$\psi\in\C^M$ at a site~$x_0$ we need a bound on the fourth powers of the norms of the vectors in the column~$G_s\psi$. In terms of the length~$h$ of~\eqref{e.shifted}, we assume that, for some~$0<\upsilon\le1$ and with~$G=G_s(z)$,
\begin{equation}
\label{e.M3.fourth}
p_x\coloneqq\lVert G_{xx_0}\psi\rVert^2\,,\qquad \lVert p\rVert_2=\Bigl(\sum_{x\in\Lambda}\lVert G_{xx_0}\psi\rVert^4\Bigr)^{1/2}\le\upsilon h\,.
\end{equation}
We omit the time and the spectral parameter when they are fixed. We require~\eqref{e.M3.fourth} at every site, for every unit vector and in both orientations, that is, for~$G$ and~$G^*$. The Ward identity bounds the sum of the weights~$p_x$, as in Lemma~\ref{l.M3.ward} below. For a fixed sum the norm~$\lVert p\rVert_2$ is smaller when the column is spread over many sites.

\smallskip

For the noise in one block of~$G$, the two columns at the ends of the block enter through the product of their weights, summed over equal or neighboring sites. The Cauchy--Schwarz inequality gives a factor~$\upsilon$ from each column. The difficulty with~$X$ is to estimate the noise as an operator on all the sites at once. We separate the blocks with squared norm larger than~$\upsilon$. On these blocks~\eqref{e.M3.fourth} controls both sums in Schur's test. On the other blocks we can sum the squares of the remaining factors over the whole cube.

\subsection{Increments on a short interval}
\label{s.M3b}

Fix the field~$\mathbf c$ satisfying~\ref{a.C3} and work conditionally on it, with~\ref{a.H}. Let~$n$ be the side length of~$\Lambda$ and~$S$ its walk matrix. We use~\eqref{e.shifted} on the branch of Proposition~\ref{p.stability}, allowing a Hermitian input~$H'_s$ in place of~$H^\Lambda_s$. For an upper parameter~$z=E+\ii\eta$ we take~$E\in I$ and~$0\le\eta\le1$, with~$\tau>0$ if~$\eta=0$. For a pair~$z_1,z_2$ we take~$\lvert\Im z_1\rvert=\lvert\Im z_2\rvert=\eta$, with the upper parameter first for opposite signs. Constants~$C,c>0$ may change from line to line and depend only on~$I$ and~$c_*$ unless indicated otherwise.

\smallskip

Let~$L\ge2$ be the initial length and~$R\coloneqq L^{\nu_0}$, where~$0<\nu_0\le10^{-16}$ is fixed. We take~$L$ sufficiently large and~$\varepsilon_2>0$ sufficiently small, depending only on~$I$ and~$c_*$. We impose the following bounds at each upper parameter, for all sites~$x,y$,
\begin{equation}
\label{e.M3.data}
\left\{
\begin{aligned}
&\log(n+M)\le R\,,\qquad h\ge L/2\,,\qquad \lVert G_{xy}\rVert\le R^2\,,\qquad R^{-2}\le\Im g_x\le R^2\,,\\
&\lVert X_s^+\rVert\le4h^2\,,\qquad \lVert X_s^{++}-K_s^{++}\rVert\le\varepsilon_2h^2\,.
\end{aligned}
\right.
\end{equation}
The estimates for displacements have the additional hypotheses of~\eqref{e.M3.displaced} below. We may retain only order zero when estimating the increments.

\smallskip

Consider a deterministic interval starting at~$s_{\rm in}$ on which~$h_0\le h\le2h_0$. The input~$H'_{s_{\rm in}}$ is known at~$s_{\rm in}$. In the Hermitian directions~$V_\iota$ of Section~\ref{s.M2} we have
\begin{equation*}
H'_s-H'_{s_{\rm in}}=H_s^\Lambda-H_{s_{\rm in}}^\Lambda=\sum_\iota V_\iota\bigl(W_\iota(s)-W_\iota(s_{\rm in})\bigr)\,,
\end{equation*}
where the~$W_\iota$ are independent standard real Brownian motions with increments after each time independent of the information at that time. A root is one site or one unordered bond, and~$\iota$ belongs to the root carrying~$V_\iota$. All probabilities for this interval are conditional on the information at~$s_{\rm in}$. The spectral parameters, grid and groups of roots are prescribed at the start. We work up to a common stopping time, with~$\upsilon$ allowed to vary and bounded above by~$\upsilon_*\le1$ known at the start.

\smallskip

Fix a deterministic horizon~$s'$ in the interval, with~$s'<1$ if~$\eta=0$, and let~$\tau'\coloneqq1-s'$. For~$s\le s'$ the continuation~\eqref{e.M1.continue} is
\begin{equation}
\label{e.M3.continued}
\mathcal Y=\bigl(\Id-(s'-s)X_sS\bigr)^{-1}X_s\,.
\end{equation}
For opposite signs it keeps~$v=(g(z_1)-g(z_2))/(2\ii)$, and we use~$\Delta=(z_1-z_2)/(2\ii)$. Let~$C^\circ_{\tau'}$ be the centered matrix of Section~\ref{s.M1.pairs} at~$(v,\mathcal Y)$ and, for a real conjugate pair, let~$\mathcal C_{\tau'}$ be its real comparison matrix. Up to the stopping time we require the distances~\eqref{e.M1.distance} to the reference to be at most~$\varepsilon_2$ for the pair under consideration and for the conjugate pair at each parameter. For a real conjugate pair we use the relative error~\eqref{e.M1.error} and the largest root mean square of~$\Im g-v_*(E)\one$ over the grid cells, both at most~$\varepsilon_2$.

\smallskip

For a group of roots the increment of a matrix means the integral of the noise in their directions and of their contributions to the drift, including the quadratic terms in It\^o's formula (Lemma~\ref{l.M2.ito} and~\eqref{e.M2.pair}). With all roots this is the difference of the matrices at the two times. For~$w\ge1$ let
\begin{equation}
\label{e.M3.size}
b\coloneqq CR^{2000}\bigl(\sqrt{w\upsilon_*}+\upsilon_*\bigr)\,.
\end{equation}

\begin{proposition}[Increments from fourth powers]
\label{p.increments}
Let~$w\ge1$. On the stopped interval above, assume~\eqref{e.M3.fourth} and~\eqref{e.M3.data} for each parameter, with~\eqref{e.M3.displaced} through the retained orders. For each box of roots and for the whole cube, outside an event of probability at most~$Cn^3e^{-cw}$, the increments of~$h_0^{-2}\mathcal Y$ and the applicable centered matrices have operator norm at most~$b$ on every subinterval up to~$s'$. For each fixed block~$(x,y)$ of~$G$, outside an event of probability at most~$Ce^{CM-cw}$, on every such subinterval with endpoints~$s_1,s_2$,
\begin{equation}
\label{e.M3.blockchange}
\bigl\lVert(G_{s_2}-G_{s_1})_{xy}\bigr\rVert\le CR^{200}\upsilon_*\bigl(1+\sqrt{w/M}\bigr)\,.
\end{equation}
\end{proposition}

In the uncorrected term of the distance at~$s'$, the bound for opposite signs is~$Cb\sup_s h^2(\tau+\lvert\Delta\rvert)$, and for equal signs it is~$Cb$, since the corresponding weights on the increment of~$\mathcal Y$ are~$\tau'+\lvert\Delta\rvert$ and~$\tau'+\eta$, respectively. The change in~$g_x$ is bounded by the change of the diagonal block in~\eqref{e.M3.blockchange}.

\smallskip

For the relative norm of a centered increment we use Proposition~\ref{p.M2.localization}. By the cancellation for each root in Lemma~\ref{l.M2.cancellation}, the increment~$Y$ of a centered matrix for a group of roots has~$Y\one=Y^{\mathrm t}\one=0$. The inverse hypotheses of that cancellation hold by~\eqref{e.M3.solve} and Step~1 of the proof of Proposition~\ref{p.increments}.

\subsection{The coefficients of the shifted resolvent}

The estimates in this subsection are pointwise in time. We start with the inverse in the equation for the trace field. Its Euclidean norm controls a sum over the outputs of one root. For a fixed output and a sum over the roots we will need its norm on~$\ell^\infty$.

\begin{lemma}
\label{l.M3.ward}
Under~\eqref{e.M3.data}, in both orientations, for every site~$x$,
\begin{equation}
\label{e.M3.ward}
\lVert G\rVert\le R^2h^2\,,\qquad \max\bigl(\lVert P_xG\rVert,\lVert GP_x\rVert\bigr)\le R^2h\,,\qquad \max\bigl(\lVert X^+\rVert_{1\to1},\lVert X^+\rVert_{\infty\to\infty}\bigr)\le R^4h^2\,.
\end{equation}
The inverse~$\mathcal I\coloneqq(\Id-\tau X^{++}S)^{-1}$ satisfies
\begin{equation}
\label{e.M3.solve}
\lVert\mathcal I\rVert\le2\,,\qquad \lVert\mathcal I\rVert_{1\to1}+\lVert\mathcal I\rVert_{\infty\to\infty}\le CR^{10}\,.
\end{equation}
Under~\eqref{e.M3.fourth} alone every row and column of the matrix with entries~$\lVert G_{xy}\rVert^2$ has Euclidean norm at most~$M\upsilon h$.
\end{lemma}

\begin{proof}
For the upper parameter, factoring~$G-G^*$ in both orders in~\eqref{e.shifted} gives
\begin{equation*}
\Im G=G\diag(\eta\one+\tau S\Im g)G^*=G^*\diag(\eta\one+\tau S\Im g)G\,.
\end{equation*}
Consequently,
\begin{equation}
\label{e.M3.wardoperator}
GG^*,\,G^*G\preceq R^2h^2\Im G\,,
\end{equation}
since~$\eta\one+\tau S\Im g\ge R^{-2}h^{-2}\one$. Taking norms, then compressing to a site and using~$\lVert\Im G_{xx}\rVert\le R^2$, gives the first two bounds of~\eqref{e.M3.ward}. The last follows by taking the normalized traces, as in~\eqref{e.ward}, in both orders. These estimates only use the block and trace bounds of~\eqref{e.M3.data}.

\smallskip

By the same-sign bound for the reference in~\eqref{e.M1.same},~$\lVert K_s^{++}\rVert\le C$. Thus~$\lVert\tau X^{++}S\rVert\le4CL^{-2}+\varepsilon_2\le1/2$. This gives the first bound of~\eqref{e.M3.solve}. The other two follow from Lemma~\ref{l.M1.inverse}, since~$\varrho\le R^4$ and~$\log(n+M)\le R$.

\smallskip

Finally, for an orthonormal basis~$(\psi_o)_{o=1}^M$ at~$y$, we have~$\lVert G_{xy}\rVert^2\le\sum_o\lVert G_{xy}\psi_o\rVert^2$. The triangle inequality in~$\ell^2(\Lambda)$ and~\eqref{e.M3.fourth} give the column bound, and passage to the adjoint gives the row bound.
\end{proof}

Fix a set~$\mathcal S$ of roots. In sums over~$\iota$ we include just their directions, and write~$\iota\in\mathsf r$ for the directions at the root~$\mathsf r$. For an orbital matrix~$Y$ we use the normalized site traces~$\langle Y\rangle_x=M^{-1}\Tr(P_xYP_x)$ of Section~\ref{s.M2} and denote by~$\lVert Y\rVert_{m,M}$ the Schatten norm of order~$m$ computed with the trace~$M^{-1}\Tr$. Thus~$\lVert Y\rVert_{2,M}=M^{-1/2}\lVert Y\rVert_{\rm HS}$. The coefficients of~$dW_\iota$ in~$g$ and~$G$ are, by the It\^o formula in Lemma~\ref{l.M2.ito},
\begin{equation}
\label{e.M3.direction}
g'_\iota=-\mathcal I\langle GV_\iota G\rangle\,,\qquad V'_\iota=V_\iota-\tau\diag(Sg'_\iota)\,,\qquad G'_\iota=-GV'_\iota G\,.
\end{equation}
For a lower parameter the inverse and the trace coefficients are conjugated and the matrix coefficients are adjointed. Here~$\diag$ on orbital space has the indicated scalar times the identity in each diagonal block.

\begin{lemma}[Trace and block fluctuations]
\label{l.M3.trace}
Assume~\eqref{e.M3.fourth} and~\eqref{e.M3.data}. For every~$\mathcal S$ and~$\mathsf r\in\mathcal S$, and for unit vectors~$u,u'$ at~$x,y$, respectively,
\begin{equation}
\label{e.M3.trace}
\sup_x\Bigl(\sum_\iota\lvert g'_\iota(x)\rvert^2\Bigr)^{1/2}+\Bigl(\sum_x\sum_{\iota\in\mathsf r}\lvert g'_\iota(x)\rvert^2\Bigr)^{1/2}\le CR^{30}\upsilon h\,,\qquad \sum_\iota\lvert u^*(G'_\iota)_{xy}u'\rvert^2\le CM^{-1}\upsilon^2h^2\,.
\end{equation}
The trace estimates hold also for~$Sg'_\iota$.
\end{lemma}

\begin{proof}
Write a root as~$\{y,y'\}$, with~$y=y'$ at a site. By the covariance in~\eqref{e.M2.covariance}, the squared norm over that root before applying~$\mathcal I$ is
\begin{equation}
\label{e.M3.bare}
\sum_{\iota\in\mathsf r}\lvert\langle GV_\iota G\rangle_x\rvert^2=M^{-2}\sum_{(y,y')\in\mathsf r}^{\rm or}S_{yy'}\lVert G_{y'x}G_{xy}\rVert_{2,M}^2\,,
\end{equation}
where we sum both orientations of a bond and count a site once. For each fixed output~$x$ apply the~$\ell^\infty$ bound of~\eqref{e.M3.solve} to the vector of coefficients by the triangle inequality. For the sum over outputs apply its Euclidean bound to each direction.

\smallskip

For the first bound of~\eqref{e.M3.trace}, use~$\lVert G_{y'x}G_{xy}\rVert_{2,M}\le\lVert G_{y'x}\rVert\lVert G_{xy}\rVert$. For each of the seven shifts~$y'-y$, Cauchy--Schwarz and the last assertion of Lemma~\ref{l.M3.ward} bound the sum of the squared products over~$y$ by~$M^2\upsilon^2h^2$, and give the same bound on summing over~$x$. The factor~$M^{-2}$ in~\eqref{e.M3.bare} cancels~$M^2$. Apply~\eqref{e.M3.solve} as above. The matrix~$S$ contracts both norms.

\smallskip

By~\eqref{e.M3.solve} and~$\tau\lVert X^+\rVert\le4$, the rank-one bracket of Lemma~\ref{l.M2.bracket} applies. Regarding the two vectors as supported at their sites, we get
\begin{equation*}
\sum_\iota\lvert u^*G'_\iota u'\rvert^2\le CM^{-1}\sum_{y,y'}S_{yy'}\lVert P_yG^*u\rVert^2\lVert P_{y'}Gu'\rVert^2\le CM^{-1}\upsilon^2h^2\,.
\end{equation*}
The last step uses Cauchy--Schwarz,~$\lVert S\rVert\le1$ and~\eqref{e.M3.fourth}.
\end{proof}

The drift of~$G$ summed over~$\mathcal S$ is~$\mathcal W=G\Upsilon G$. To estimate the matrix between the two resolvents, recall from the trace equation of~\eqref{e.M2.drift} that
\begin{equation}
\label{e.M3.inner}
\Upsilon^0=-\tau\sum_\iota\bigl(V_\iota G\diag(Sg'_\iota)+\diag(Sg'_\iota)GV_\iota\bigr)+\tau^2\sum_\iota\diag(Sg'_\iota)G\diag(Sg'_\iota)\,.
\end{equation}
The corresponding drift~$g_{\rm d}$ of~$g$ and the matrix~$\Upsilon$ are
\begin{equation}
\label{e.M3.insertion}
g_{\rm d}=\mathcal I\langle G\Upsilon^0G\rangle\,,\qquad \Upsilon=\Upsilon^0+\tau\diag(Sg_{\rm d})\,.
\end{equation}
In particular, it is the norm of the sum in~\eqref{e.M3.inner} that we have to bound. Taking norms before summing over the roots would lose the spatial summation in the first two products.

\smallskip

To include displacements, we use the matrices~$G^{(k)}$ and the product rule of~\eqref{e.split}. Thus~$Y^{[k]}$ multiplies the blocks of~$Y$ by~$(x-y)^k$ and~$Y^{(k)}=\gamma_{\lvert k\rvert}^{-1}Y^{[k]}$, for~$k\in\N_0^3$. For the orders~$0\le\lvert k\rvert\le q_{\max}$ take positive denominators with~$\gamma_0=1$,~$\gamma_1\ge h$ if~$q_{\max}\ge1$, and assume that the coefficients~$c(k_1,k_2,k_3)$ for the splits of each~$k$ sum to at most~$C_q$. The constant~$C_q$ may depend also on a fixed base order~$q$ and the fixed bounds of the family. It is independent of~$q_{\max}$, which may grow with~$L$. For~$\mathsf f\ge1$ assume, in both orientations, for these orders and every~$x$,
\begin{equation}
\label{e.M3.displaced}
\lVert G^{(k)}\rVert\le C_qR^4\mathsf fh^2\,,\qquad \lVert P_xG^{(k)}\rVert+\lVert G^{(k)}P_x\rVert\le C_qR^4h\,,\qquad \upsilon\mathsf f\le1\,.
\end{equation}
For~$q_{\max}=0$ we take~$\mathsf f=1$ and~\eqref{e.M3.displaced} follows from~\eqref{e.M3.ward}.

\begin{definition}[Tested multi-indices and denominators]
\label{d.families}
Let~$L\geq2$ and let~$q_*\geq1$ be an integer. We give the denominators for the tests for the continuation and the tests with jumps described in Definition~\ref{d.sequences}. In the tests for the continuation~$L=J$,~$s\geq s_J=1-J^{-2}$ and~$\tilde h=h$. Fix~$C_{\rm d}\geq1$ for the base family of order~$q_*$. Its displacement length and denominators are
\begin{equation}
\label{e.hd}
h_{\rm d}\coloneqq h\max\bigl(C_{\rm d},J^{10^{-8}}(h(s_J)/h)^{1/4}\bigr)\,,\qquad \gamma_j\coloneqq h_{\rm d}^{\,j}\,.
\end{equation}
For a further family fix an integer~$q\geq q_*$ and~$C_{\rm fam}\geq C_{\rm d}$. Replace~$C_{\rm d}$ and~$J^{10^{-8}}$ in~\eqref{e.hd} by~$C_{\rm fam}$ and~$J^8$, respectively. A family of order~$q$ tests~$\lvert k\rvert=q$.

In the tests with jumps~$s<1$ and~$\tilde h=\tau^{-1/2}$. For a given integer~$q_{\max}\geq q_*$ the family of order~$q_*$ tests~$q_*\leq\lvert k\rvert\leq q_{\max}$. Its denominators are
\begin{equation}
\label{e.second}
\gamma_j\coloneqq\tilde h^{\,j}L^{2\cdot10^{-8}j+10(j-q_*)_+}(j!)^{2\cdot\one_{j>q_*}}\,.
\end{equation}
\end{definition}

Unless a further family is specified,~$h_{\rm d}$ refers to the base family. Both~\eqref{e.hd} and~\eqref{e.second} give~$\gamma_1\geq\tilde h\geq h$ and~$\gamma_j=\gamma_1^j$ through the order of the family.

\begin{lemma}[Drift of the shifted resolvent]
\label{l.M3.drift}
Assume~\eqref{e.M3.fourth},~\eqref{e.M3.data} and the displacement hypotheses of~\eqref{e.M3.displaced}. For every set~$\mathcal S$ of roots, both orientations, all retained~$k$ and all~$x,y$,
\begin{equation}
\label{e.M3.drift}
\left\{
\begin{aligned}
&\lVert\Upsilon^{(k)}\rVert\le C_qR^{150}\upsilon\,,\qquad \lVert g_{\rm d}\rVert_\infty\le CR^{140}\upsilon h^2\,,\qquad \lVert\mathcal W^{(k)}\rVert\le C_qR^{200}\upsilon\mathsf f^2h^4\,,\\
&\lVert P_x\mathcal W^{(k)}\rVert+\lVert\mathcal W^{(k)}P_x\rVert\le C_qR^{200}\upsilon\mathsf fh^3\,,\qquad \lVert\mathcal W^{(k)}_{xy}\rVert\le C_qR^{200}\upsilon h^2\,.
\end{aligned}
\right.
\end{equation}
At order zero these bounds hold with~$C$ in place of~$C_q$ and~$\mathsf f=1$ without hypotheses on the positive orders.
\end{lemma}

\begin{proof}
We first sum the mixed products in~\eqref{e.M3.inner} at each displacement of a bond, then estimate the term with two diagonal factors and solve for the trace. The mixed products require two different square sums, one in the output of the trace equation and the other in the position of the bond.

\smallskip

\emph{Step 1.} For a shift~$u\in\{0,\pm e_1,\pm e_2,\pm e_3\}$ let~$x'=x+u$. We keep only~$x,x'\in\Lambda$ with~$\{x,x'\}\in\mathcal S$. For the other sites the contribution is zero. The contribution of this shift to block~$(x,y)$ of the first term of~\eqref{e.M3.inner} is
\begin{equation}
\label{e.M3.mixed}
\frac{\tau}{M^2}S_{xx'}\Psi_{xy}G_{x'y}\,,\qquad \Psi_{xy}\coloneqq\sum_{y'\in\Lambda}(S\mathcal I)_{yy'}G_{xy'}G_{y'x'}\,.
\end{equation}
Indeed, insert~\eqref{e.M3.direction}. The covariance at the root contracts~$(V_\iota)_{xx'}$ against~$\Tr(GP_{y'}GV_\iota)$ to give~$M^{-1}S_{xx'}(GP_{y'}G)_{xx'}$. The second factor~$M^{-1}$ is the normalization of the trace.

\smallskip

We have
\begin{equation}
\label{e.M3.mixedrow}
\sum_y\lVert\Psi_{xy}\rVert^2\le4\sum_{y'}\lVert G_{xy'}G_{y'x'}\rVert_{\rm HS}^2\le4M\sum_{y'}\lVert G_{xy'}\rVert^2\lVert G_{y'x'}\rVert^2\le4M^3\upsilon^2h^2\,.
\end{equation}
The first inequality uses~$\lVert S\mathcal I\rVert\le2$ on each matrix entry, and the last uses the two Euclidean bounds of Lemma~\ref{l.M3.ward}.

\smallskip

\emph{Step 2.} Split~$x-y=(x-x')+(x'-y)$ in~\eqref{e.M3.mixed}. The two-factor coefficients are included among the three-factor ones. A positive-order multiplier on the first displacement vanishes at a site and is at most~$C_q/h$ on a bond. Indeed, the split of~$je_i$ into~$e_i,(j-1)e_i,0$ gives~$j\gamma_1\gamma_{j-1}/\gamma_j\le C_q$ for~$j\ge2$, whence~$\gamma_j^{-1}\le C_q^{j-1}/(j!h^j)$, uniformly bounded by a constant depending on~$q$ times~$h^{-1}$. On the last factor we use, for each~$k_2$ in the split,
\begin{equation*}
\sum_x\lVert G^{(k_2)}_{x'y}\rVert^2\le\lVert G^{(k_2)}P_y\rVert_{\rm HS}^2\le M\lVert G^{(k_2)}P_y\rVert^2\le C_qMR^8h^2\,,
\end{equation*}
since the shift is injective. For unit vectors~$u_1,u_2$ on the orbital space, Cauchy--Schwarz gives
\begin{equation*}
\sum_{x,y}\lVert P_xu_1\rVert\lVert\Psi_{xy}\rVert\lVert G^{(k_2)}_{x'y}\rVert\lVert P_yu_2\rVert\le\Bigl(\sup_x\sum_y\lVert\Psi_{xy}\rVert^2\Bigr)^{1/2}\Bigl(\sup_y\sum_x\lVert G^{(k_2)}_{x'y}\rVert^2\Bigr)^{1/2}\,.
\end{equation*}
Multiplying by~$\tau/M^2$ and using~$\tau h^2\le1$, we obtain~$C_qR^4\upsilon$ from~\eqref{e.M3.mixedrow}. This holds after summing the splits and the seven shifts. The other mixed product is the adjoint of the first for~$G^*$, with the factor~$(-1)^{\lvert k\rvert}$ on commuting displacement and adjunction. At order zero we used only~\eqref{e.M3.ward} for the last factor.

\smallskip

\emph{Step 3.} In the last term of~\eqref{e.M3.inner} the whole displacement falls on~$G$. By Cauchy--Schwarz for the two families of diagonal matrices, its norm after displacement is at most
\begin{equation*}
\tau^2\lVert G^{(k)}\rVert\sup_x\sum_\iota\lvert(Sg'_\iota)_x\rvert^2\le C_qR^{64}\upsilon^2\mathsf f\le C_qR^{64}\upsilon\,.
\end{equation*}
Here we used~\eqref{e.M3.trace}. At order zero~\eqref{e.M3.ward} again suffices. By~\eqref{e.M3.insertion} and Lemma~\ref{l.M3.ward},
\begin{equation*}
\lVert g_{\rm d}\rVert_\infty\le CR^{10}\sup_x\lVert P_xG\rVert\lVert GP_x\rVert\lVert\Upsilon^0\rVert\le CR^{78}\upsilon h^2\,.
\end{equation*}
The addition to~$\Upsilon^0$ in~\eqref{e.M3.insertion} is thus bounded by~$CR^{78}\upsilon$ and vanishes at positive orders. In the product rule for~$G\Upsilon G$ each unrestricted exterior factor contributes at most~$C_qR^4\mathsf fh^2$ and each end restricted to a site at most~$C_qR^4h$. This gives~\eqref{e.M3.drift}.
\end{proof}

\subsection{The coefficients of the two-resolvent matrix}

For a pair of parameters let~$X'_\iota$ be the coefficient of~$dW_\iota$ in~$X$. Let~$S_{\mathsf r}$ be the part of~$S$ on the site or the two orientations of the bond~$\mathsf r$. Denote by~$X_{\rm res}$ the drift summed over~$\mathcal S$ after subtracting~$\sum_{\mathsf r\in\mathcal S}XS_{\mathsf r}X$. Thus for all roots together we have
\begin{equation}
\label{e.M3.evolution}
dX=\sum_\iota X'_\iota\,dW_\iota+(XSX+X_{\rm res})\,ds\,.
\end{equation}
By the product formula in~\eqref{e.M2.pair},~$X'_\iota$ is the sum obtained by replacing one of the two resolvents in~\eqref{e.shifted} by~$G'_\iota$ at its parameter. The residual drift consists of the two terms with~$\mathcal W$ in one position and the products of the two noise coefficients with the same~$\iota$, except for the product of the two terms~$-GV_\iota G$. This last product summed over the directions of~$\mathsf r$ gives~$XS_{\mathsf r}X$.

\smallskip

For a site vector~$f$ the two factors on either side of~$\diag(f)$ in the trace will be estimated together. Let
\begin{equation}
\label{e.M3.product}
\Phi(f)\coloneqq G_s(z_1)\diag(f)G_s(z_2)\,,\qquad \widetilde\Phi(f)\coloneqq G_s(z_2)\diag(f)G_s(z_1)\,.
\end{equation}
Let~$u_f$ be the sum of~$X^+\lvert f\rvert+(X^+)^{\mathrm t}\lvert f\rvert$ over the distinct upper parameters underlying the pair. For a conjugate pair and the indicator~$f=\one_{\mathcal A}$ of a set~$\mathcal A\subset\Lambda$ with projection~$P_{\mathcal A}=\sum_{x\in\mathcal A}P_x$, the estimates involve only the mass in~$\mathcal A\times\mathcal A$ and the squared norms of the two images of~$f$. Let
\begin{equation}
\label{e.M3.box}
\left\{
\begin{aligned}
&b_f\coloneqq f^{\mathrm t}X^+f=\lVert P_{\mathcal A}GP_{\mathcal A}\rVert_{2,M}^2\,,\qquad u_1\coloneqq X^+f\,,\qquad u_2\coloneqq(X^+)^{\mathrm t}f\,,\\
&\mathsf Q_f\coloneqq h^{-2}\bigl(\lVert u_1\rVert_2^2+\lVert u_2\rVert_2^2\bigr)\,,
\end{aligned}
\right.
\end{equation}
where the two images satisfy~$u_f=u_1+u_2$.

\begin{lemma}
\label{l.M3.products}
Under the block, trace and~$X^+$ bounds of~\eqref{e.M3.data} for both parameters, for every~$f$ and~$x,y$,
\begin{equation}
\label{e.M3.productbounds}
\lVert\Phi(f)\rVert_{2,M}\le R^4h^3\lVert f\rVert_2\,,\qquad \lVert\Phi(f)_{xy}\rVert_{2,M}^2\le M u_f(x)u_f(y)\,,\qquad \lVert u_f\rVert_2\le16h^2\lVert f\rVert_2\,.
\end{equation}
For~$\lVert f\rVert_\infty\le1$,
\begin{equation}
\label{e.M3.productrow}
\max\bigl(\lVert P_x\Phi(f)\rVert_{2,M},\lVert\Phi(f)P_x\rVert_{2,M}\bigr)\le R^4h^3\,,\qquad \lVert\Phi(f)_{xy}\rVert\le R^4h^2\,.
\end{equation}
For the test of~\eqref{e.M3.box},
\begin{equation}
\label{e.M3.compressed}
\lVert\Phi(f)\rVert_{2,M}=\lVert GP_{\mathcal A}\rVert_{4,M}^2\le R^2h^2\sqrt{b_f}\,.
\end{equation}
The same estimates hold for~$\widetilde\Phi$, with~$P_{\mathcal A}G$ in the last formula.
\end{lemma}

\begin{proof}
By~\eqref{e.M3.ward} we have~$\lVert\diag(f)G_s(z_2)\rVert_{2,M}\le R^2h\lVert f\rVert_2$. Taking the first factor in operator norm gives the first estimate. For the block estimate, expand the product over the middle site~$y'$. By Cauchy--Schwarz,
\begin{equation*}
\lVert\Phi(f)_{xy}\rVert_{\rm HS}^2\le\Bigl(\sum_{y'}\lvert f_{y'}\rvert\lVert G_s(z_1)_{xy'}\rVert_{\rm HS}^2\Bigr)\Bigl(\sum_{y'}\lvert f_{y'}\rvert\lVert G_s(z_2)_{y'y}\rVert_{\rm HS}^2\Bigr)\le M^2u_f(x)u_f(y)\,.
\end{equation*}
The bound on~$u_f$ follows from the one-parameter norms, and~\eqref{e.M3.productrow} follows from~\eqref{e.M3.ward} by restricting one or both ends. For~\eqref{e.M3.compressed}, we compress the inequality of~\eqref{e.M3.wardoperator} for~$G^*G$ to~$\mathcal A$. By eigenvalue monotonicity,
\begin{equation*}
\lVert GP_{\mathcal A}\rVert_{4,M}^2\le R^2h^2\lVert P_{\mathcal A}\Im G P_{\mathcal A}\rVert_{2,M}\le R^2h^2\lVert P_{\mathcal A}GP_{\mathcal A}\rVert_{2,M}\,.
\end{equation*}
Compressing~$GG^*$ gives the other order.
\end{proof}

The noise estimate uses only the Euclidean bound on the inverse in~\eqref{e.M3.solve}. When this is given directly, we may take any~$L\ge2$ and~$R\ge1$ in the next lemma, without restrictions on~$h$ or~$\log(n+M)$ beyond~$\tau+\eta>0$. Its constant is numerical.

\begin{lemma}[Noise of the two-resolvent matrix]
\label{l.M3.noise}
Assume the hypotheses of Lemma~\ref{l.M3.products},~$\lVert\mathcal I\rVert\le2$ at both parameters and~\eqref{e.M3.fourth}. For every subset of directions,
\begin{equation}
\label{e.M3.noise}
\sum_\iota\bigl(\lVert X'_\iota f\rVert_2^2+\lVert(X'_\iota)^{\mathrm t}f\rVert_2^2\bigr)\le CR^{12}\upsilon h^6\lVert f\rVert_2^2\,,
\end{equation}
and for~$\lVert f\rVert_\infty\le1$ and every site~$x$,
\begin{equation}
\label{e.M3.noiserow}
\sum_\iota\bigl(\lvert(X'_\iota f)_x\rvert^2+\lvert((X'_\iota)^{\mathrm t}f)_x\rvert^2\bigr)\le CR^{12}\upsilon h^6\,.
\end{equation}
For the test of~\eqref{e.M3.box} the sum of the two squared Euclidean norms over the directions is at most~$CR^8\upsilon h^4(b_f+\mathsf Q_f)$.
\end{lemma}

\begin{proof}
We first reduce the variance to seven sums involving the squared block norms of one resolvent. We need the two different bounds on~$\Phi(f)$ in~\eqref{e.M3.productbounds}.

\smallskip

\emph{Step 1.} By cyclicity of the trace, the contribution from the second resolvent to~$(X'_\iota f)_x$ is
\begin{equation*}
-M^{-1}\Tr\bigl(G_s(z_2)P_x\Phi(f)V'_\iota(z_2)\bigr)\,.
\end{equation*}
For the first resolvent it is~$-M^{-1}\Tr(\Phi(f)P_xG_s(z_1)V'_\iota(z_1))$. For the transpose interchange the parameters, since this transposes~$X$. For every orbital matrix~$Y$, the covariance and the trace bracket of~\eqref{e.M2.covariance} and~\eqref{e.M2.diagonal} give
\begin{equation}
\label{e.M3.generaltrace}
\sum_\iota\lvert M^{-1}\Tr(YV'_\iota)\rvert^2\le CM^{-2}\sum_{y,y'}S_{yy'}\lVert Y_{y'y}\rVert_{2,M}^2+CM^{-3}\sum_y\lvert\Tr Y_{yy}\rvert^2\,.
\end{equation}
Indeed,~$\lVert\mathcal I\rVert+\tau\lVert X^+\rVert\le6$. Here~$Y=G_s(z_2)P_x\Phi(f)$, and by Cauchy--Schwarz~$\lVert Y_{y'y}\rVert_{2,M}^2\le M\lVert G_s(z_2)_{y'x}\rVert_{2,M}^2\lVert\Phi(f)_{xy}\rVert_{2,M}^2$ and~$\lvert\Tr Y_{yy}\rvert^2\le M^2\lVert G_s(z_2)_{yx}\rVert_{2,M}^2\lVert\Phi(f)_{xy}\rVert_{2,M}^2$. Thus the sum of squares for the second resolvent is at most a constant times the sum over the seven shifts~$u$ of
\begin{equation}
\label{e.M3.shifts}
M^{-1}\sum_y\lVert G_s(z_2)_{yx}\rVert_{2,M}^2\lVert\Phi(f)_{x,y+u}\rVert_{2,M}^2\,.
\end{equation}
A block outside~$\Lambda$ counts as zero. For the first resolvent the two blocks are~$G_s(z_1)_{xy}$ and~$\Phi(f)_{y+u,x}$. In both estimates the sum of squares can only decrease on restriction to a subset of directions.

\smallskip

\emph{Step 2.} Where~$\lVert G_s(z_2)_{yx}\rVert_{2,M}^2\le\upsilon$, summing~\eqref{e.M3.shifts} in~$x$ gives at most~$\upsilon\lVert\Phi(f)\rVert_{2,M}^2$. On the remaining set,
\begin{equation*}
\lVert G_s(z_2)_{yx}\rVert_{2,M}^2\one_{\{\lVert G_s(z_2)_{yx}\rVert_{2,M}^2>\upsilon\}}\le\upsilon^{-1}\lVert G_s(z_2)_{yx}\rVert_{2,M}^4\,,
\end{equation*}
so the row and column sums are at most~$\upsilon h^2$ by the triangle inequality and~\eqref{e.M3.fourth} in both orientations, since~$\lVert G_s(z_2)_{yx}\rVert_{2,M}^2$ is the average of~$\lVert G_s(z_2)_{yx}\psi_o\rVert^2$ over an orthonormal basis~$(\psi_o)$ at~$x$. The block bound in~\eqref{e.M3.productbounds} cancels the factor~$M^{-1}$ in~\eqref{e.M3.shifts}. By Schur's test against~$u_f(x)$ and~$u_f(y+u)$ we obtain at most~$\upsilon h^2\lVert u_f\rVert_2^2$. Combining the two parts gives~\eqref{e.M3.noise}. For~\eqref{e.M3.box} use instead~\eqref{e.M3.compressed} and~$\lVert u_f\rVert_2^2\le2h^2\mathsf Q_f$. At a fixed~$x$, for~$\lVert f\rVert_\infty\le1$, the two bounds from~\eqref{e.M3.productrow} give at most
\begin{equation*}
\upsilon\lVert P_x\Phi(f)\rVert_{2,M}^2+M^{-1}\upsilon h^2 R^8h^4\le CR^9\upsilon h^6\,.
\end{equation*}
For the first resolvent, use the row in place of the column of squared block norms and~$\Phi(f)P_x$ in place of~$P_x\Phi(f)$. This proves~\eqref{e.M3.noiserow}.
\end{proof}

\begin{lemma}[Residual drift]
\label{l.M3.residual}
Under~\eqref{e.M3.fourth} and~\eqref{e.M3.data} at both parameters, for every set~$\mathcal S$ of roots,
\begin{equation}
\label{e.M3.residual}
\lVert X_{\rm res}\rVert+\lVert X_{\rm res}\rVert_{\infty\to\infty}+\lVert X_{\rm res}^{\mathrm t}\rVert_{\infty\to\infty}\le CR^{1000}\upsilon h^4\,.
\end{equation}
For the test of~\eqref{e.M3.box},
\begin{equation}
\label{e.M3.residualbox}
\lVert X_{\rm res}f\rVert_2+\lVert X_{\rm res}^{\mathrm t}f\rVert_2\le C_{\rm V}R^{154}\upsilon h^3\sqrt{b_f+\mathsf Q_f}\,.
\end{equation}
Here~$C_{\rm V}$ depends only on~$I$ and~$c_*$ and may also be used for the box estimate of Lemma~\ref{l.M3.noise}.
\end{lemma}

\begin{proof}
We test against a unit site vector~$u'$ in the Euclidean norm. The terms with a single drift are estimated by the norm of~$\Upsilon$. In the quadratic terms with one diagonal factor, we have to keep the position of its root in the sum until we can use both square sums in~\eqref{e.M3.trace}.

\smallskip

\emph{Step 1.} By cyclicity and~\eqref{e.M3.product}, the two single drifts in~$(u')^{\mathrm t}X_{\rm res}f$ contribute
\begin{equation*}
M^{-1}\Tr\bigl(\Phi(f)\diag(u')G_s(z_1)\Upsilon(z_1)\bigr)+M^{-1}\Tr\bigl(\Phi(f)\Upsilon(z_2)G_s(z_2)\diag(u')\bigr)\,.
\end{equation*}
By~\eqref{e.M3.ward} and~\eqref{e.M3.drift} at order zero their sum in absolute value is at most~$CR^{152}\upsilon h\lVert\Phi(f)\rVert_{2,M}$. Hence~\eqref{e.M3.productbounds} gives the required operator bound, while~\eqref{e.M3.compressed} gives~$CR^{154}\upsilon h^3\sqrt{b_f}$ for the box.

\smallskip

\emph{Step 2.} In the product of the noise coefficients, the term with a diagonal factor at~$z_2$ and a direction~$V_\iota$ at~$z_1$ is
\begin{equation}
\label{e.M3.cross}
-\frac{\tau}{M}\Tr\Bigl(\widetilde\Phi(u')\sum_\iota V_\iota\Phi(f)\diag\bigl(Sg'_\iota(z_2)\bigr)\Bigr)\,.
\end{equation}
Fix a shift~$u$ and let~$\mathcal J_x$ contain the retained directions whose root contains both~$x$ and~$x+u$. For~$u=0$ we may include all the roots incident to~$x$. At this shift the block~$(x,y)$ of the sum in~\eqref{e.M3.cross} is
\begin{equation*}
\Bigl(\sum_{\iota\in\mathcal J_x}(Sg'_\iota(z_2))_y(V_\iota)_{x,x+u}\Bigr)\Phi(f)_{x+u,y}\,.
\end{equation*}
The squared Hilbert--Schmidt norm of the matrix in parentheses is at most~$M^{-1}k_{xy}$, where
\begin{equation*}
k_{xy}\coloneqq\sum_{\iota\in\mathcal J_x}\lvert(Sg'_\iota(z_2))_y\rvert^2\,.
\end{equation*}
Indeed, for every~$M\times M$ matrix~$Y$, the covariance at these roots gives
\begin{equation*}
\sum_{\iota\in\mathcal J_x}\bigl\lvert\Tr\bigl(Y^*(V_\iota)_{x,x+u}\bigr)\bigr\rvert^2\le M^{-1}S_{x,x+u}\lVert Y\rVert_{\rm HS}^2\,,
\end{equation*}
and the bound follows by duality. Each row of~$(k_{xy})$ involves at most seven roots, and each root occurs at most twice in the sum down a column. By~\eqref{e.M3.trace} the row and column sums are bounded by~$CR^{60}\upsilon^2h^2$. The factor~$M^{-1}$ cancels the factor~$M$ in~\eqref{e.M3.productbounds}, and Schur's test gives
\begin{equation*}
M^{-1}\sum_{x,y}k_{xy}\lVert\Phi(f)_{x+u,y}\rVert_{2,M}^2\le\sum_{x,y}k_{xy}u_f(x+u)u_f(y)\le CR^{60}\upsilon^2h^2\lVert u_f\rVert_2^2\,.
\end{equation*}
Taking square roots and summing the seven shifts bounds the normalized Hilbert--Schmidt norm of the sum in~\eqref{e.M3.cross}. Since~$\lVert\widetilde\Phi(u')\rVert_{2,M}\le R^4h^3$ and~$\tau h^2\le1$, we obtain~$CR^{34}\upsilon h^2\lVert u_f\rVert_2$. For the box,~$\lVert u_f\rVert_2\le\sqrt2 h\sqrt{\mathsf Q_f}$.

\smallskip

For the term with the diagonal factor at~$z_1$ the shift acts on the right, with blocks $\Phi(f)_{y,x+u}(V_\iota)_{x+u,x}$. The covariance uses~$S_{x+u,x}=S_{x,x+u}$ and the same two sums with~$g'_\iota(z_1)$.

\smallskip

\emph{Step 3.} The term with two diagonal factors is
\begin{equation*}
\frac{\tau^2}{M}\Tr\Bigl(\widetilde\Phi(u')\sum_\iota\diag\bigl(Sg'_\iota(z_1)\bigr)\Phi(f)\diag\bigl(Sg'_\iota(z_2)\bigr)\Bigr)\,.
\end{equation*}
By Cauchy--Schwarz in~$\iota$ and~\eqref{e.M3.trace}, the scalar multiplying each block of~$\Phi(f)$ is bounded by~$CR^{60}\upsilon^2h^2$. The normalized Hilbert--Schmidt norm is the square root of the sum of its squared block norms, so the last display is bounded by~$CR^{64}\upsilon^2 h\lVert\Phi(f)\rVert_{2,M}$. For the box this gives~$CR^{66}\upsilon^2h^3\sqrt{b_f}$. For the transposed drift, interchanging the parameters interchanges~$\Phi(f)$ and~$\widetilde\Phi(f)$, and~$u_1,u_2$ in the box estimate. This proves~\eqref{e.M3.residualbox} and the Euclidean bound.

\smallskip

\emph{Step 4.} To bound a row sum in absolute value, take~$\lVert f\rVert_\infty\le1$ and test at a single site~$x$. The terms with~$\mathcal W$ are bounded by~$CR^{202}\upsilon h^4$ by pairing its row or column in~\eqref{e.M3.drift} with the other resolvent in~\eqref{e.M3.ward}. For either parameter we have
\begin{equation*}
\sum_\iota\lVert P_xGV_\iota G\rVert_{2,M}^2\le CR^8h^4\,,\qquad \sum_\iota\lVert P_xG\tau\diag(Sg'_\iota)G\rVert_{2,M}^2\le CR^{68}\upsilon^2h^4\,.
\end{equation*}
Indeed, in the first sum the covariance replaces~$\sum_\iota V_\iota GG^*V_\iota$ by at most~$\diag(S\langle GG^*\rangle)\preceq R^4h^2\Id$. In the second take the rightmost~$G$ in operator norm and use~\eqref{e.M3.trace} on the diagonal factors. Interchanging the ends gives the column estimates with~$G^*G$ in the first calculation. Every remaining product has at least one diagonal factor. Cauchy--Schwarz over the directions and the other site, using~$\lvert f_y\rvert\le1$, gives~\eqref{e.M3.residual} in both orders.
\end{proof}

For the two box estimates we can also take any~$L\ge2$ and~$R=L^{\nu_0}$ with arbitrary~$\nu_0>0$ if we retain~\eqref{e.M3.fourth} and~\eqref{e.M3.data} and supply the following bounds directly. For the chosen set of roots we need the two trace sums of~\eqref{e.M3.trace} and~$\lVert\Upsilon\rVert\le CR^{150}\upsilon$. A bound on the norm of the sum over all roots need not bound a partial sum. Here~$C_{\rm V}$ depends only on~$I$ and the constants in the supplied bounds. To see why the large-length requirement can be dropped, use the same-sign estimate of~\eqref{e.M1.same} and the identity
\begin{equation*}
\Id-\tau K_s^{++}S=\bigl(\Id-\msc(z)^2 S\bigr)\bigl(\Id-s\msc(z)^2S\bigr)^{-1}\,.
\end{equation*}
Its inverse is bounded in terms of~$I$ alone. The perturbation has norm at most~$\varepsilon_2$, so the bound on~$\mathcal I$ needed in~\eqref{e.M3.generaltrace} holds with a constant depending only on~$I$. Under the original size and largeness assumptions, the required bounds for~\eqref{e.M3.evolution} follow for the set of all roots from Lemmas~\ref{l.M3.trace} and~\ref{l.M3.drift} with~$q_{\max}=0$ and~$\mathsf f=1$. They involve no restriction on spatial moments.

\subsection{The mass observed in a box}

For the spectral count we need the drift of~$\mathsf Q_f$ in~\eqref{e.M3.box}. The normalization~$h^{-2}$ supplies a negative term of size~$h^2\mathsf Q_f$. Estimating~$X^+$ in operator norm in the quadratic drift would give a positive term of the same size. We use instead the~$\ell^1$ norms of the two images of~$f$ and the decay of the reference.

\begin{lemma}
\label{l.M3.boxdrift}
Fix an upper parameter and the set~$\mathcal A$ of~\eqref{e.M3.box} before the evolution. On a stopped Brownian interval assume the hypotheses of Lemma~\ref{l.M3.residual} for the conjugate pair and
\begin{equation}
\label{e.M3.boxsmall}
\lVert X^+-K_s^+\rVert\le h^2/16\,,\qquad \lVert K_s^+\rVert_{1\to2}\le C_{\rm P}\sqrt h\,,\qquad 32C_{\rm V}R^{1000}\upsilon\le1\,.
\end{equation}
With all roots included, write~$d\mathsf Q_f=\mathcal A_f\,ds+d\mathcal M_f$ for the drift and martingale decomposition. Then
\begin{equation}
\label{e.M3.boxdrift}
\left\{
\begin{aligned}
&\mathcal A_f\le-\tfrac12 h^2\mathsf Q_f+32C_{\rm P}^2R^8h\lvert\mathcal A\rvert^2+4C_{\rm V}R^{1000}\upsilon h^2b_f\,,\\
&\frac{d\langle\mathcal M_f\rangle}{ds}\le8C_{\rm V}R^{1000}\upsilon h^2\mathsf Q_f(b_f+\mathsf Q_f)\,.
\end{aligned}
\right.
\end{equation}
\end{lemma}

The walk estimate of~\eqref{e.M1.column} gives the middle inequality of~\eqref{e.M3.boxsmall} for~$h\le n$, with~$C_{\rm P}$ depending only on~$I$ and~$c_*$. The proof uses the two box estimates and therefore applies also under the preceding alternative hypotheses with the bounds supplied for all roots. Lemma~\ref{l.M3.boxdrift} imposes no comparison of~$h$ with the side length of the observation box.

\begin{proof}
For a matrix~$Y$ write~$Y^{\langle1\rangle}=Y$ and~$Y^{\langle2\rangle}=Y^{\mathrm t}$ in this proof. Since~$d(h^{-2})=-ds$, It\^o's formula and~\eqref{e.M3.evolution} for~$X=X^+$ give
\begin{equation}
\label{e.M3.itoQ}
\mathcal A_f=-h^2\mathsf Q_f+h^{-2}\sum_{j=1}^2\Bigl(2\langle u_j,X^{\langle j\rangle}Su_j\rangle+2\langle u_j,X_{\rm res}^{\langle j\rangle} f\rangle+\sum_\iota\lVert (X'_\iota)^{\langle j\rangle}f\rVert_2^2\Bigr)\,,
\end{equation}
and the two orientations use the same Brownian motions,
\begin{equation*}
d\mathcal M_f=2h^{-2}\sum_\iota\bigl(\langle u_1,X'_\iota f\rangle+\langle u_2,(X'_\iota)^{\mathrm t}f\rangle\bigr)\,dW_\iota\,.
\end{equation*}
Squaring the sum of the two coefficients and applying Cauchy--Schwarz and Lemma~\ref{l.M3.noise} gives the second inequality of~\eqref{e.M3.boxdrift}.

\smallskip

Since~$u_j\ge0$, by~\eqref{e.M3.ward} we have~$\lVert Su_j\rVert_1=\lVert u_j\rVert_1\le R^4h^2\lvert\mathcal A\rvert$. The reference is symmetric, so~\eqref{e.M3.boxsmall} gives
\begin{equation*}
\lVert X^{\langle j\rangle}Su_j\rVert_2\le\tfrac1{16}h^2\lVert u_j\rVert_2+C_{\rm P}R^4h^{5/2}\lvert\mathcal A\rvert\,.
\end{equation*}
By Young's inequality the first inner products in~\eqref{e.M3.itoQ}, including their prefactors, sum to at most~$\frac3{16}h^2\mathsf Q_f+32C_{\rm P}^2R^8h\lvert\mathcal A\rvert^2$. The remaining terms in the sum are bounded by Lemmas~\ref{l.M3.residual} and~\ref{l.M3.noise} by
\begin{equation*}
C_{\rm V}R^{1000}\upsilon h^2\bigl(4\sqrt{\mathsf Q_f(b_f+\mathsf Q_f)}+b_f+\mathsf Q_f\bigr)\le C_{\rm V}R^{1000}\upsilon h^2(4b_f+8\mathsf Q_f)\,.
\end{equation*}
The last condition in~\eqref{e.M3.boxsmall} leaves at most~$-1+3/16+1/4=-9/16$ as the coefficient of~$h^2\mathsf Q_f$.
\end{proof}

\subsection{Proof of the increment estimates}

For a family of matrices~$(Y_\iota)$ let
\begin{equation}
\label{e.M3.bracket}
\mathcal V(Y)\coloneqq\max\Bigl(\Bigl\lVert\sum_\iota Y_\iota Y_\iota^*\Bigr\rVert,\Bigl\lVert\sum_\iota Y_\iota^*Y_\iota\Bigr\rVert\Bigr)\,.
\end{equation}
Its square root is the larger of the norms of the row and column concatenations. In particular, for a matrix~$Y_0$ independent of~$\iota$,
\begin{equation*}
\Bigl\lVert\sum_\iota Y_\iota Y_0Y'_\iota\Bigr\rVert\le\mathcal V(Y)^{1/2}\lVert Y_0\rVert\mathcal V(Y')^{1/2}\,.
\end{equation*}

\begin{proof}[Proof of Proposition~\ref{p.increments}]
The continuation removes the term~$XSX$ of~\eqref{e.M3.evolution}. We estimate its remaining coefficients for each group of roots and then differentiate the centered matrices. The latter calculation also involves the noise in~$v$ and its products with the noise in~$\mathcal Y$.

\smallskip

\emph{Step 1.} We first bound the two inverses
\begin{equation*}
Y_1\coloneqq\bigl(\Id-(s'-s)X_sS\bigr)^{-1}\,,\qquad Y_2\coloneqq\bigl(\Id-(s'-s)SX_s\bigr)^{-1}\,.
\end{equation*}
Since~$h(s')\le2h(s)$, we have~$s'-s\le\frac34 h^{-2}$. The semicircle equation gives~$\lvert\msc(z_1)\msc(z_2)\rvert^{-1}\ge1+\eta$, so~$\lVert K_s\rVert\le h^2$. Both products subtracted from the identity at the reference therefore have norm at most~$3/4$. For opposite signs,~$\lvert\Delta\rvert\ge\eta$, and hence the uncorrected term of the distance controls~$h^{-2}\lVert X_s-K_s\rVert$. For equal signs this is the distance itself. For the real comparison, Lemma~\ref{l.M1.recover} gives~$\tau\lVert X_s-K_s^+\rVert\le C\varepsilon_2$. By perturbation, for all these pairs,
\begin{equation}
\label{e.M3.inverses}
\lVert Y_1\rVert+\lVert Y_2\rVert\le C\,,\qquad \lVert\mathcal Y-K_{s'}\rVert\le C\lVert X_s-K_s\rVert\,,\qquad \lVert\mathcal Y\rVert\le Ch_0^2\,.
\end{equation}
The middle bound follows by subtracting the two continuations, with one inverse at~$X_s$ and the other at~$K_s$. At a real conjugate pair~$K_{s'}^+=(\tau'\Id+s'(\Id-S))^{-1}$. The spectrum of~$\Id+\tau' K_{s'}^+(\Id-S)$ lies in~$[1,1+\tau']$. Since~$\tau'\lVert\mathcal Y-K_{s'}^+\rVert\le C\varepsilon_2$, the two inverses with~$\mathcal Y$ in place of~$K_{s'}^+$ and the factors in either order are bounded as well.

\smallskip

\emph{Step 2.} In~\eqref{e.M3.continued}, the explicit derivative in~$s$ cancels the leading drift. By Lemma~\ref{l.M2.continuation}, the noise coefficient and the drift summed over~$\mathcal S$ are
\begin{equation}
\label{e.M3.contcoeff}
Y_1X'_\iota Y_2\,,\qquad Y_1\Bigl(X_{\rm res}+(s'-s)\sum_\iota X'_\iota SY_1X'_\iota\Bigr)Y_2\,.
\end{equation}
By~\eqref{e.M3.bracket}, the bounds for~$X'_\iota$ and its transpose in~\eqref{e.M3.noise} give~$\mathcal V(X')\le CR^{12}\upsilon h^6$, by conjugating the test vector for the adjoint. Using~\eqref{e.M3.inverses} and~\eqref{e.M3.residual}, we conclude that for~$h_0^{-2}\mathcal Y$ both~$\mathcal V$ of the noise and the norm of the drift are bounded by
\begin{equation}
\label{e.M3.shortcoeff}
CR^{1000}\upsilon h_0^2\,.
\end{equation}
Indeed, for the last term of~\eqref{e.M3.contcoeff} the two concatenations give the factor~$\mathcal V(X')$, multiplied by at most~$Ch_0^{-2}(s'-s)\le Ch_0^{-4}$ after normalization.

\smallskip

\emph{Step 3.} Let~$\mathcal Q$ denote averaging over the grid cells, and let~$\T_{\tau'}$,~$\alpha_{\tau'}$,~$C^\circ_{\tau'}$ and~$\mathcal C_{\tau'}$ be as in~\eqref{e.M1.transform},~\eqref{e.M1.centred} and~\eqref{e.M1.transfer} at~$(v,\mathcal Y)$, with~$v_*$ as in~\eqref{e.forms}. For a real conjugate pair~$\Delta=0$,~$v=\Im g$ and~$v_*=v_*(E)$. Since~$\Re v_*\ge c$ and~$\Re\Delta=\eta\ge0$, we have~$\lvert\Delta+\tau'v_*\rvert\ge c(\lvert\Delta\rvert+\tau')$. The norm of~$\diag(v-v_*\one)\mathcal Q$ is the largest root mean square on a cell. Thus the undifferentiated factors are bounded by the hypotheses and~\eqref{e.M3.inverses}.

\smallskip

The coefficients of~$\tau'\mathcal Y$ satisfy~\eqref{e.M3.shortcoeff} since~$\tau'\le h_0^{-2}$. For~$\diag(v)$ the largest squared sum of the coefficients at a site is at most~$CR^{60}\upsilon^2 h_0^2$ by~\eqref{e.M3.trace}, and this is the bound for~$\mathcal V$ of the diagonal family. Multiplication by~$S$ or~$\mathcal Q$ preserves it, as does averaging the diagonal entries by Jensen's inequality. This last assertion applies to~$\diag(\T_{\tau'}^{\mathrm t}\one)$ by~\eqref{e.M1.transform}. For the drift of~$\diag(v)$ we use the bound for~$g_{\rm d}$ in~\eqref{e.M3.drift}. Differentiating the inverse in~$\mathcal F_{\tau'}$ once inserts a differentiated~$\tau'\mathcal Y$ between bounded factors. The second derivative inserts two such factors in the two possible orders. All quadratic terms, including those between~$v$ and~$\mathcal Y$, are therefore bounded by the product of the two concatenation norms. We obtain for both~$C^\circ_{\tau'}$ and~$\mathcal C_{\tau'}$, for~$\mathcal V$ of the noise and the norm of the drift summed over~$\mathcal S$, the bound
\begin{equation}
\label{e.M3.centercoeff}
CR^{2000}\upsilon h_0^2\,.
\end{equation}

\emph{Step 4.} The duration is at most~$h_0^{-2}$. Extend the integrands by zero after the stopping time or~$s'$. With~$\upsilon_*$ in place of~$\upsilon$,~\eqref{e.M3.shortcoeff} and~\eqref{e.M3.centercoeff} are deterministic given the starting information. The matrix martingale inequality of Lemma~\ref{l.M2.maximal} bounds the probability that a martingale starting at zero exceeds~$u>0$ in operator norm by~$2n^3\exp(-u^2/(2v_0))$ when the integral of the bound on~$\mathcal V$ is at most~$v_0$. With~$v_0=CR^{2000}\upsilon_*$ and~$u=\sqrt{wv_0}$ this gives~\eqref{e.M3.size} after including the drift integral and taking twice the maximum to cover all subintervals.

\smallskip

For a fixed block the second bound of~\eqref{e.M3.trace} gives an integrated variance at most~$CM^{-1}\upsilon_*^2$ in each pair of unit directions. Apply the scalar estimate on two~$1/4$-nets of the complex unit sphere, each of cardinality at most~$9^{2M}$. Approximating each test vector by its net point bounds the norm by twice the maximum on the nets. The drift integral of the block is at most~$CR^{200}\upsilon_*$ by~\eqref{e.M3.drift}. This proves~\eqref{e.M3.blockchange}.
\end{proof}

We make precise how far a direction at one root can affect the coefficients. Say that a matrix has a band approximation of width~$b'$ to accuracy~$\varepsilon$ if it differs in operator norm by at most~$\varepsilon$ from a matrix of range~$b'$. For the input resolvents we impose this bound on both absolute block sums of the difference, that is, on the maxima over rows and over columns of the sums of the block norms. Write~$b_{\mathcal Q}$ for the largest diameter of an averaging cell, zero if no averaging occurs.

\begin{lemma}[Localization at one root]
\label{l.M2.locality}
Fix~$\mathsf W\geq2$ and~$p>0$. In~\eqref{e.M2.solve}--\eqref{e.M2.transfer} suppose~$M$ and all factor norms, including those of the resolvents, are bounded by fixed powers of~$\mathsf W$. For each inverse after the resolvents, assume that after scalar normalization the matrix and its inverse are bounded by a fixed constant. For sufficiently large~$q=q(p)$ suppose the resolvents admit the above approximations with~$b'\geq1$ and~$\varepsilon=\mathsf W^{-q}$. The noise and drift coefficients at one root for~$G,g,X,\mathcal Y,C^\circ_{\tau'}$ and the centered~$\mathcal C_{\tau'}$ then have approximations to accuracy~$\mathsf W^{-p}$ in operator norm for matrices and Euclidean norm for vectors, supported within distance
\begin{equation}
\label{e.M2.width}
C_p(b'+b_{\mathcal Q})(1+\log \mathsf W)^C
\end{equation}
of that root in every site index. Constants depend also on the fixed powers and inverse bounds.
\end{lemma}

\begin{proof}
We first approximate the undifferentiated factors by bands. Then we keep track of the support of every term containing a given direction. A trace followed by an inverse on the sites requires care, since a bound on each trace separately could introduce the volume of the cube.

\smallskip

\emph{Step 1.} An error in both absolute block sums bounds the operator norm error by the Schur test. For a fixed number of sums and products, widths add and errors are multiplied by at most a fixed power of~$\mathsf W$, by telescoping the products. Taking the normalized block trace followed by multiplication on the diagonal has operator norm at most one. For the bilinear expression defining~$X$, the map~$\mathscr J$ sending the site vector~$e_x$ to~$M^{-1/2}\sum_{o=1}^M e_{x,o}\otimes e_{x,o}$ is an isometry and
\begin{equation}
\label{e.M2.compression}
\mathscr X(Z,Z')=\mathscr J^*(Z\otimes (Z')^{\mathrm t})\mathscr J\,.
\end{equation}
Thus its error is bounded by the product estimate without a factor depending on~$n$. A band in either argument gives the same band in the result. For each normalized inverse use~\eqref{e.M2.polynomial} with~$k$ a sufficiently large multiple of~$1+\log \mathsf W$, applying it to the approximation already obtained. This multiplies the width by at most~$C_p(1+\log \mathsf W)$ and gives each prescribed inverse power for the polynomial error. The averaging matrix has range~$b_{\mathcal Q}$, and the walk matrix has range one. This gives bands of width~\eqref{e.M2.width} for each fixed composition of these operations with local factors of range one or~$b_{\mathcal Q}$. We choose the input precision and the polynomial degrees backwards from the desired accuracy.

\smallskip

\emph{Step 2.} In~$GV_\iota G$ the two band factors restrict both sites to a neighborhood of the endpoints of the root. For its approximation error we may use the Hilbert--Schmidt norm, by putting~$V_\iota$ in this norm and the other factors in operator norm. In the trace equation use
\begin{equation*}
\lVert\langle Z\rangle\rVert_2\leq M^{-1/2}\lVert Z\rVert_{\rm HS}\,,\qquad \lVert\diag(f)\rVert_{\rm HS}=\sqrt M\lVert f\rVert_2\,.
\end{equation*}
The second equality is on orbital space. The band for~$\mathcal I$ maps a vector supported near the root into the corresponding enlargement and acts on its error in~$\ell^2$. Thus~$\diag(Sf_\iota)$ is localized there in Hilbert--Schmidt norm. The same argument applies to~$f_b^{\rm dr}$ and~$\mathcal W_b$ in~\eqref{e.M2.drift}, since each product in~$\Upsilon_b^0$ contains a direction or its diagonal correction. Summing over the at most~$2M^2$ directions of the root only changes the required input exponent.

\smallskip

\emph{Step 3.} In~\eqref{e.M2.compression} a factor supported near the root in both indices restricts both indices of the result. This treats~$N_\iota$ and~$\Psi_b$. Multiplication by the bands in~\eqref{e.M2.factors} enlarges the neighborhood by their widths, also in the quadratic term of~\eqref{e.M2.continued}. Each derivative of an inverse inserts the differentiated matrix between two inverse factors. Each derivative of~$\mathcal T$ inserts a diagonal trace variation followed by~$\mathcal Q$, enlarging the neighborhood by at most~$b_{\mathcal Q}$. In the subtracted diagonal the variation is an average of the trace variation by~\eqref{e.M2.transform}. Every differentiated term, including the products of first derivatives, therefore retains both restrictions. The number of operations is fixed, so the loss in accuracy is at most a fixed power of~$\mathsf W$ at each step. This gives the assertion by taking~$q$ sufficiently large.
\end{proof}

The same proof treats a derivative in a Hermitian input direction~$Y''$ supported within distance~$b'$ of the root, with operator and Hilbert--Schmidt norms bounded by a fixed power of~$\mathsf W$, using~\eqref{e.M2.derivative}. In Step~2 the error of~$GY''G$ is bounded with~$Y''$ in Hilbert--Schmidt norm, and the bands are constructed around the support of~$Y''$, which changes~\eqref{e.M2.width} only by a constant factor. One can integrate such derivatives along a path on which the hypotheses hold uniformly. For the real reference form~$\mathcal U_{\tau'}$ we use Lemma~\ref{l.M1.two} to bound its change. The inverse in the minimum formula need not have the uniform bound required by Lemma~\ref{l.M2.locality}.

\subsection{Displacements of the two-resolvent matrix}

For a conjugate pair we also need to bound the mass carried far from the diagonal in site space. Here the displacement is measured in units of~$h$ and is applied to~$X^+$ itself. For a coordinate~$i$ let
\begin{equation}
\label{e.M3.moment}
Y\coloneqq X^+-K_s^+\,,\qquad \mathsf m_i(s)\coloneqq h^{-202}\lVert Y^{[200e_i]}\rVert\,.
\end{equation}
Recall that the brackets~$[k]$ denote the unnormalized displacement. We first give the consequence for separated boxes used in the column estimates. It requires no information about the evolution.

\begin{lemma}[Separated boxes]
\label{l.M3.separated}
Let~$h\le n$,~$\lVert X^+\rVert\le4h^2$ and~$\max_i\mathsf m_i(s)\le1$. For every two coordinate boxes~$\Lambda',\Lambda''\subset\Lambda$, with distance in~$\ell^\infty$,
\begin{equation}
\label{e.M3.separated}
\lVert\one_{\Lambda'}X^+\one_{\Lambda''}\rVert+\lVert\one_{\Lambda'}(X^+)^{\mathrm t}\one_{\Lambda''}\rVert\le Ch^2\bigl(1+\dist(\Lambda',\Lambda'')/h\bigr)^{-200}\,.
\end{equation}
\end{lemma}

\begin{proof}
At distance at most~$h$ use the norm bound. Otherwise choose a coordinate~$i$ in which the projected intervals have distance~$\dist(\Lambda',\Lambda'')$. The walk estimates of Lemma~\ref{l.M1.walk} and Schur's test give, for~$0\le j\le200$,
\begin{equation}
\label{e.M3.walkmoments}
\bigl\lVert(K_s^+)^{[je_i]}\bigr\rVert\le C_jh^{j+2}\,.
\end{equation}
Thus~\eqref{e.M3.moment} gives~$\lVert(X^+)^{[200e_i]}\rVert\le Ch^{202}$. The one-coordinate displacement estimate of~\eqref{e.M2.separation} bounds the restricted norm by this last norm times~$C\dist(\Lambda',\Lambda'')^{-200}$. Exchanging the boxes gives the second term of~\eqref{e.M3.separated}.
\end{proof}

To preserve the hypothesis of Lemma~\ref{l.M3.separated}, we use the damping due to the growth of~$h$. Consider an interval starting at~$s_{\rm in}$ with~$h_0=h(s_{\rm in})\ge1$,~$h\le2h_0$ and~$h\le n$. For~$h\le C_0n$ the same argument applies with constants depending also on~$C_0$ in~\eqref{e.M3.walkmoments}. Up to a stopping time assume
\begin{equation}
\label{e.M3.momentdata}
\lVert Y\rVert\le\varepsilon_2 h^2\,,\qquad \max_i\mathsf m_i(s)\le1\,.
\end{equation}
Fix~$i$, and let~$\mathsf m_{\rm in}\coloneqq\mathsf m_i(s_{\rm in})$ and~$\mathsf m_*\coloneqq\sup_s\mathsf m_i(s)$ on the stopped interval. Let~$\Delta_i$ be the supremum on the stopped interval of the norm of the solution starting from zero of
\begin{equation}
\label{e.M3.damped}
dY_i=-101h^2Y_i\,ds+h^{-202}\Bigl(\sum_\iota(X'_\iota)^{[200e_i]}\,dW_\iota+X_{\rm res}^{[200e_i]}\,ds\Bigr)\,,
\end{equation}
with all roots included. This is the contribution of the noise and residual drift after damping. For the deterministic continuation of~$X^+$ we omit both terms in parentheses.

\begin{lemma}[Moment of order two hundred]
\label{l.M3.moment}
Under~\eqref{e.M3.momentdata} and~\eqref{e.M3.evolution}, let~$\mathsf t(s)\coloneqq\int_{s_{\rm in}}^s h(s_1)^2\,ds_1$ and~$\varepsilon_3\coloneqq C_{200}(\varepsilon_2^{1/200}+h_0^{-1})$. At every time of the stopped interval,
\begin{equation}
\label{e.M3.shortened}
\mathsf m_i(s)\le e^{-101\mathsf t(s)}\mathsf m_{\rm in}+\frac{1-e^{-101\mathsf t(s)}}{101}(10\mathsf m_*+\varepsilon_3)+\Delta_i\,.
\end{equation}
In particular,
\begin{equation}
\label{e.M3.sup}
\mathsf m_*\le\mathsf m_{\rm in}+\tfrac{10}{101}\mathsf m_*+\tfrac1{101}\varepsilon_3+\Delta_i\,.
\end{equation}
At a full doubling the coefficient of~$\mathsf m_{\rm in}$ in~\eqref{e.M3.shortened} is~$2^{-202}$.
\end{lemma}

\begin{proof}
By~$(\log h)'=h^2/2$, differentiating~$h^{-202}$ gives damping at rate~$101h^2$. Since~$\partial_s K_s^+=K_s^+SK_s^+$, the forcing left after~\eqref{e.M3.damped} in the equation for~$h^{-202}Y^{[200e_i]}$ is
\begin{equation}
\label{e.M3.forcing}
h^{-202}\bigl(YSX^++K_s^+SY\bigr)^{[200e_i]}\,.
\end{equation}
The two terms with the whole displacement on~$Y$ have combined norm at most~$5h^2\mathsf m_i(s)$, since~$\lVert K_s^+\rVert\le h^2$ and~$\lVert X^+\rVert\le(1+\varepsilon_2)h^2\le4h^2$. For~$0\le j<200$, by interpolation in~\eqref{e.interp},
\begin{equation*}
h^{-j}\lVert Y^{[je_i]}\rVert\le C_{200}\varepsilon_2^{1-j/200}h^2\le C_{200}\varepsilon_2^{1/200}h^2\,.
\end{equation*}
Together with~\eqref{e.M3.walkmoments} this bounds~$h^{-j}\lVert(X^+)^{[je_i]}\rVert$ by~$C_{200}h^2$ through order~$200$. A positive order on~$S$ gives~$h^{-j}\lVert S^{[je_i]}\rVert\le h^{-1}$ by its support and Schur's test. Thus all the remaining terms of the product rule have combined norm at most~$\varepsilon_3h^2$. Integrating~\eqref{e.M3.forcing} with the damping factor gives~\eqref{e.M3.shortened}, since
\begin{equation*}
\int_{s_{\rm in}}^s e^{-101(\mathsf t(s)-\mathsf t(s_1))}h(s_1)^2\,ds_1=\frac{1-e^{-101\mathsf t(s)}}{101}\,,\qquad \mathsf t(s)=2\log\bigl(h(s)/h_0\bigr)\,.
\end{equation*}
Taking the supremum gives~\eqref{e.M3.sup}.
\end{proof}

If~$\varepsilon_3\le1$,~$\mathsf m_{\rm in}\le1/4$ and~$\Delta_i\le1/10$, then Lemma~\ref{l.M3.moment} gives~$\mathsf m_*<1/2$ and the endpoint of a full doubling has value below~$1/4$. If~$\varepsilon_2\to0$,~$h_0\to\infty$ and~$\Delta_i\to0$, substitution of~\eqref{e.M3.sup} into~\eqref{e.M3.shortened} bounds that endpoint by
\begin{equation*}
(2^{-202}+10/91)\mathsf m_{\rm in}+o(1)\le\tfrac14\mathsf m_{\rm in}+o(1)\,.
\end{equation*}
For the deterministic continuation,~$\partial_s X^+=X^+SX^+$ by differentiation of~\eqref{e.M3.continued} in the horizon. Provided the uncorrected bound of~\eqref{e.M3.momentdata} holds along it, if~$\varepsilon_3\le1$ and the three entering moments are at most one, then
\begin{equation*}
\mathsf m_i(s)\le e^{-101\mathsf t(s)}+\tfrac{11}{101}(1-e^{-101\mathsf t(s)})\,.
\end{equation*}
Indeed, up to a first crossing of~$1+\varepsilon$ for~$0<\varepsilon<1$, interpolation above gains at most a factor two in the lower moments, which may be included in~$C_{200}$. The right side of~\eqref{e.M3.shortened} with~$\mathsf m_*\le1+\varepsilon$ and~$\Delta_i=0$ is then at most one. Letting~$\varepsilon$ decrease to zero proves the bound, also for an entering moment equal to one.

\smallskip

It remains to estimate~$\Delta_i$ on a Brownian interval. Assume the pointwise hypotheses of Lemma~\ref{l.M3.residual} up to the stopping time, with the upper bound~$\upsilon_*$ known at the start. Fix~$n'\ge h_0$ and a smooth cutoff equal to one on the unit cube in the maximum norm and zero outside twice that cube. Split the two coefficients in parentheses in~\eqref{e.M3.damped}, including~$h^{-202}$, with this cutoff at~$(x-y)/n'$ and its complement. For the complementary part suppose that the integral of a bound on~$\mathcal V$ of the noise is at most~$u_1^2$ and the time integral of the drift norm is at most~$u_2$, with the bracket bound deterministic given the starting information. The bounds may be supplied directly or by band approximations from Lemma~\ref{l.M2.locality} at the two precisions of Section~\ref{ss.M2.localization}. For simultaneous control of the three moments one includes the three events of Lemma~\ref{l.M3.cutoff} below. When using band approximations, one includes the displacement in the entry estimates and uses Schur's test on the row and column sums of the Euclidean norms of the coefficient vectors to bound both concatenations.

\begin{lemma}
\label{l.M3.cutoff}
Under these hypotheses, for each~$i$ and~$w\ge1$, outside a further event of probability at most~$Cn^3e^{-cw}$,
\begin{equation}
\label{e.M3.cutoff}
\Delta_i\le C_{200}(n'/h_0)^{200}b+C\sqrt w\,u_1+u_2\,,
\end{equation}
where~$b$ is given by~\eqref{e.M3.size}. The constant~$C_{200}$ depends also on the cutoff.
\end{lemma}

\begin{proof}
For~$h^{-2}X'_\iota$ and~$h^{-2}X_{\rm res}$ the bounds on~$\mathcal V$ and on the drift norm are at most~$CR^{1000}\upsilon_*h_0^2$ by~\eqref{e.M3.noise} and~\eqref{e.M3.residual}. By the smooth multiplier bound of Lemma~\ref{l.M2.interp}, the remaining factor~$((x_i-y_i)/h)^{200}$ times the cutoff increases the bracket square root and the drift norm by at most a factor~$C_{200}(n'/h_0)^{200}$. Integrate over time at most~$h_0^{-2}$. Add~$u_1$ to the square root of the integrated bracket bound by the triangle inequality in~$L^2$ of time, and~$u_2$ to the integrated drift bound. The matrix maximal inequality used in the proof of Proposition~\ref{p.increments} now gives~\eqref{e.M3.cutoff}, since integration by parts bounds the damped martingale by twice the maximum of the undamped one and the drift by its integrated norm.
\end{proof}
\section{Orbital tests}
\label{s.M4}

Throughout this section the conductance field~$\mathbf c$ is fixed, and no property of it other than~\ref{a.C3} is used. Fix a site~$x_0$ of the cube~$\Lambda$ and a unit vector~$\psi\in\C^M$ at~$x_0$, and let~$G=G_s(z)$ be the shifted resolvent at the time~$s$ of Definition~\ref{d.setting}. The column of~$G$ through~$\psi$ consists of the vectors~$G_{xx_0}\psi\in\C^M$, one for each site~$x$, with the weights
\begin{equation*}
p_x=\bigl\lVert G_{xx_0}\psi\bigr\rVert^2\,.
\end{equation*}
These weights need not sum to one. The four orbital tests of Definition~\ref{d.tests} bound this column, and the matrix~$G$, in four ways. The fourth-power test bounds~$\sum_xp_x^2$, which is large when the column concentrates on few sites. The column test bounds the spatial moments of the column: the weights~$p_x$, multiplied by the squared displacements~$\lvert(x-x_0)^k\rvert^2$ for a multi-index~$k$, divided by the square of a denominator~$\gamma_{\lvert k\rvert}$ that grows with the order and with the length of the evolution, and summed over~$x$ against a positive weight. The block test bounds every displaced block~$(x-y)^kG_{xy}/\gamma_{\lvert k\rvert}$, and the Schatten test bounds the matrix with these displaced blocks, weighted on both sides, on a box at one end, in a Schatten norm of high order. The tests are imposed at every site, for every unit vector and in both orientations, for~$G$ and for~$G^*$.

\smallskip

The tests serve the estimates of Section~\ref{s.M3}, which bound the increments of the two-resolvent matrix and of the blocks of~$G_s$ along the Brownian path under column, row and operator bounds on~$G_s$ and on its blocks multiplied by powers of the displacement~$x-y$. Proposition~\ref{p.orbitalbounds} derives these bounds from the tests. The evolution does not keep the tests by itself, and Proposition~\ref{p.persist} propagates them in time: if they hold at the initial time with one eighth of their right sides, then, with high probability, they hold with three quarters of their right sides at every time up to the exit time of Definition~\ref{d.exit}, the first time at which the basic bounds, the conditions of the evolution or the tests fail. The tests must stay strictly below their thresholds, for two reasons. On this event they are never the condition that fails, so the evolution continues until another condition fails or the final time is reached; and part of the margin absorbs the jumps of the tests at the inserted corrections, hypothesis~\ref{i.P3}.

\smallskip

The mechanism is the same for the four tests. Each test is divided by a threshold that contains a power of a growing length, and the logarithmic derivative of this threshold damps the normalized test. The It\^o forcing of the normalized test is at most a constant times the damping rate, with a constant that does not depend on the order of the displacement, so that a large order lets the damping win. The noise of a displaced column is a sum over the ways of splitting the displacement among three factors. The two splits that put the whole displacement on one factor carry the leading forcing, and they are paid for by the test itself and by the Ward identity. Every other split has a coefficient that grows with the order, and has to be made small rather than bounded; this is where most of the work lies.

\smallskip

The tests are used with two choices of thresholds: for the continuation of Section~\ref{s.M7a}, and with jumps along the comparison of Section~\ref{s.M8}. Section~\ref{ss.M4.setting} states the setting, the two systems and the tests with the denominators of Definition~\ref{d.families}; Section~\ref{ss.M4.bounds} states the two propositions and the hypotheses of the persistence; Section~\ref{ss.M4.inputs} lists the estimates of the earlier sections that we use; and Sections~\ref{ss.M4.proofbounds} and~\ref{ss.M4.persist} contain the proofs.

\subsection{Setting and the tests}
\label{ss.M4.setting}

\begin{definition}[Setting of the orbital tests]
\label{d.setting}
The \emph{setting} consists of the field~$\mathbf c$ of~\ref{a.C3}, with the Hermitian Brownian motion~$H^\Lambda_s$ of Section~\ref{s.M2} conditional on~$\mathbf c$; a cube~$\Lambda$ of side length~$n$ with walk matrix~$S$;~$z=E+\ii\eta$ with~$E\in I$ and~$0\le\eta\le1$; times~$s_0\le s_{\rm in}<s_{\rm fin}$ in~$[\frac12,1]$, with~$s_{\rm fin}<1$ if~$\eta=0$; a length~$L\ge2$ and~$R\coloneqq L^{\nu_0}$, where~$0<\nu_0\le10^{-16}$ is fixed separately for each application of Section~\ref{s.M3}; the shifted resolvent~$G_{s_0}$ at~$s_0$ of an input known at~$s_{\rm in}$, with trace field~$g_{s_0}$; and an \emph{input path}, an adapted Hermitian path~$H'_s$ on~$\Lambda$,~$s_{\rm in}\le s\le s_{\rm fin}$, such that the increments of~$H^\Lambda_s$ after every time~$s$ are independent of the information at~$s$, and~$H'_s-H^\Lambda_s$ is constant except at finitely many times fixed in advance, the \emph{inserted corrections}, where it jumps by a matrix measurable with respect to the information at that time. Then~$G=G_s(z)$,~$g$ and~$X_s$ are as in~\eqref{e.shifted} with~$H'_s$ in place of~$H^\Lambda_s$, on the branch of Proposition~\ref{p.stability}.
\end{definition}

The time~$\tau$, the length~$h$ and the matrices~$K^+_s$ and~$K^{++}_s$ are as in Section~\ref{s.principal}; the time is dropped where it is fixed.

\begin{definition}[The two systems of tests]
\label{d.sequences}
In the setting of Definition~\ref{d.setting}, the tests are used in one of two \emph{systems}:
\begin{enumerate}[label=\textup{(\roman*)}]
\item\label{i.first} the \emph{tests for the continuation}:~$L=J$,~$s_{\rm in}\ge s_J$,~$M\le R$, no inserted corrections,~$(H'_{s_{\rm in}})_{xy}=0$ for~$\lvert x-y\rvert_1>1$,~$\tilde h\coloneqq h$,~$q_{\rm pol}\coloneqq10^9$, and finitely many \emph{tested families}: the \emph{base family}, of order~$q_*\ge1$ with constant~$C_{\rm d}\ge1$, and \emph{further families}, of orders~$q\ge q_*$ with constants~$C_{\rm fam}\ge C_{\rm d}$;
\item\label{i.second} the \emph{tests with jumps}:~$\nu_0=10^{-16}$,~$s_{\rm fin}<1$,~$\tilde h\coloneqq\tau^{-1/2}$, an integer~$q_{\rm pol}\ge1$ with~$(M\lvert\Lambda\rvert)^{1/(2q_{\rm pol})}\le L^{5\cdot10^{-6}}$, one \emph{tested family}, of order~$q_*\ge1$, and a \emph{largest order}~$q_{\max}\ge q_*$, constant between the inserted corrections and decreased by three at each.
\end{enumerate}
\end{definition}

For the family under consideration we take the tested indices and denominators of Definition~\ref{d.families}. In particular, we use~\eqref{e.hd} for the continuation and~\eqref{e.second} with jumps.

Where no family is named,~$h_{\rm d}$ is that of the base family. In both systems~$\gamma_1\ge\tilde h\ge h$, and~$\gamma_j=\gamma_1^{\,j}$ for~$j\le q$, the order of the family. Constants~$C$,~$c$ depend only on~$I$ and~$c_*$ unless their dependence is indicated, and may change from line to line;~$C_q$ depends also on the order~$q$ of the family under consideration, and with jumps only on~$q_*$.

We use the displaced matrices, weights and column masses of Definition~\ref{d.displaced}, with the initial time~$s_0$ of Definition~\ref{d.setting}.

\begin{definition}[Displaced matrices]
\label{d.displaced}
Fix a site~$x_0$, a unit vector~$\psi$ there and a shifted resolvent~$G_{s_0}$ at a time~$s_0\leq s$, with trace field~$g_{s_0}$, for the same spectral parameter. Its Hermitian input may differ from that of the current path at~$s_0$. For a family of Definition~\ref{d.families}, the displaced resolvent, its weighted form and its column weights are
\begin{equation}
\label{e.displaced}
\left\{
\begin{aligned}
&G^{(k)}=\gamma_{\lvert k\rvert}^{-1}G^{[k]}\,,\qquad \Phi_k\coloneqq(S\Im g_{s_0})^{1/2}G^{(k)}(S\Im g_{s_0})^{1/2}\,,\\
&p^{(k)}_x\coloneqq\lVert G^{(k)}_{xx_0}\psi\rVert^2\,,\qquad p_x\coloneqq p^{(0)}_x\,,\qquad U(\psi)\coloneqq\langle\psi,\Im(G_{s_0})_{x_0x_0}\psi\rangle\,,
\end{aligned}
\right.
\end{equation}
where the weight acts by multiplication. In the reverse orientation replace~$G$ by~$G^*$, keeping~$S\Im g_{s_0}$ and~$U(\psi)$ unchanged.
\end{definition}

A test concerns one site~$x_0$, one unit vector~$\psi$ at~$x_0$ and one orientation. We write everything for~$G$; in the reverse orientation the transpose of~$X^+_s$ also replaces~$X^+_s$, while~$g_{s_0}$ and~$U(\psi)$ do not change.

\begin{definition}[Thresholds and boxes]
\label{d.thresholds}
In the setting of Definitions~\ref{d.setting} and~\ref{d.sequences}, the thresholds~$\mathsf w$ and~$\mathsf b$, the displacement factor~$\mathsf f$ and the fourth-power parameter~$\upsilon$ are, for the continuation, with~$h_{\rm d}$ of the base family,
\begin{equation*}
\mathsf w\coloneqq h_{\rm d}U(\psi)^2\,,\qquad\mathsf b\coloneqq J^{10^{-4}}h^{-1/2}\,,\qquad\mathsf f\coloneqq h^{10^{-4}}\,,\qquad\upsilon\coloneqq R^2h_{\rm d}^{1/2}h^{-1}\,,
\end{equation*}
and with jumps
\begin{equation*}
\mathsf w\coloneqq L^{-0.08}h^2\,,\qquad\mathsf b\coloneqq L^{-0.01}\,,\qquad\mathsf f\coloneqq L^{10^{-4}}\,,\qquad\upsilon\coloneqq L^{-0.04}\,.
\end{equation*}
The interval~$[s_{\rm in},s_{\rm fin}]$ is cut into consecutive half-open \emph{doubling intervals}, on each of which~$h$ increases from some~$h_0$ to~$2h_0$, starting from~$h_0=h(s_{\rm in})$; the last one is closed and may be shorter. For the continuation~$\mathcal K(h_0)$ is the set of boxes~$\Lambda'\subset\Lambda$ of side length~$\min(n,\lceil h_0^4\rceil)$ in every coordinate, and with jumps~$\mathcal K(h_0)\coloneqq\{\Lambda\}$. The Schatten norm is~$\lVert Z\rVert_{2q_{\rm pol}}\coloneqq(\Tr(Z^*Z)^{q_{\rm pol}})^{1/(2q_{\rm pol})}$, and~$P_A\coloneqq\sum_{x\in A}P_x$ for a set~$A$ of sites.
\end{definition}

\begin{definition}[Orbital tests]
\label{d.tests}
In the setting of Definitions~\ref{d.setting}--\ref{d.thresholds}, the \emph{orbital tests} hold at time~$s$ if, in both orientations, at every site~$x_0$, for every unit vector~$\psi\in\C^M$ at~$x_0$, every tested multi-index~$k$ of every tested family and every~$\Lambda'\in\mathcal K(h_0)$, where~$h_0$ starts the doubling interval containing~$s$,
\begin{equation}
\label{e.tests}
\left\{
\begin{aligned}
&\sum_xp_x^2\le\mathsf w\,,\qquad\sum_x(S\Im g_{s_0})_x\,p^{(k)}_x\le h^2U(\psi)\,,\qquad\max_{x,y}\bigl\lVert G^{(k)}_{xy}\bigr\rVert\le\mathsf b\,,\\
&\max\bigl(\lVert P_{\Lambda'}\Phi_k\rVert_{2q_{\rm pol}},\lVert\Phi_kP_{\Lambda'}\rVert_{2q_{\rm pol}}\bigr)\le\mathsf fh^2\,.
\end{aligned}
\right.
\end{equation}
These are the \emph{fourth-power}, \emph{column}, \emph{block} and \emph{Schatten tests}; the left side of one of them divided by its right side, with the Schatten norms squared, is a \emph{normalized test}.
\end{definition}

None of the tests sums over several sites with coherent phases. The tests are used under the following bounds at the time considered.

\begin{definition}[Basic bounds]
\label{d.basic}
In the setting of Definitions~\ref{d.setting} and~\ref{d.sequences}, the \emph{basic bounds} hold at time~$s$ if, for all sites~$x$,
\begin{equation}
\label{e.basic}
\left\{
\begin{aligned}
&\log(n+M)\le R\,,\qquad h\ge L/2\,,\qquad R^{-1}\Id\preceq\Im(G_{s_0})_{xx}\preceq R\Id\,,\\
&\lVert G_{xx}-(G_{s_0})_{xx}\rVert\le R^{-2}/10\,,
\end{aligned}
\right.
\end{equation}
and, for the continuation, also
\begin{equation}
\label{e.offdiagonal}
\Bigl\lVert H'_s-\sum_xP_xH'_sP_x\Bigr\rVert\le R^2\,.
\end{equation}
\end{definition}

Since~$S$ is stochastic, the basic bounds give~$R^{-1}\le\Im g_{s_0,x}\le R$, the same bounds for~$(S\Im g_{s_0})_x$ and~$U(\psi)$, and~$\lvert\Im g_x-\Im g_{s_0,x}\rvert\le\Im g_{s_0,x}/(10R)$. For the sharp weighted column bound for the continuation when~$\tau<\eta$, and for the persistence in the tests for the continuation, we use the following bounds.

\begin{definition}[Empirical bounds]
\label{d.empirical}
In the setting of Definition~\ref{d.setting}, let~$C_{\rm w}\ge1$ and~$c_{\rm w}\in(0,1]$. The \emph{empirical bounds} hold if, for every box~$\Lambda'\subset\Lambda$ of side lengths at least~$\min(n,J)$,
\begin{equation}
\label{e.empirical}
\frac1{\lvert\Lambda'\rvert}\sum_{x\in\Lambda'}(S\Im g_{s_0})_x^{-1000}\le C_{\rm w}\,,\qquad\Bigl(\frac1{\lvert\Lambda'\rvert}\sum_{x\in\Lambda'}\bigl((S\Im g_{s_0})_x-C_{\rm w}\bigr)_+^2\Bigr)^{1/2}\le c_{\rm w}\,.
\end{equation}
\end{definition}

We use the product rule~\eqref{e.split} for both pure and mixed splits.

At every time with~$h\ge L/2$ and for large~$L$, every~$\Lambda'\in\mathcal K(h_0)$ satisfies
\begin{equation}
\label{e.rank}
\bigl(M\lvert\Lambda'\rvert\bigr)^{1/(2q_{\rm pol})}\le\mathsf f^{1/20}\,,
\end{equation}
for the continuation because~$M\le R\le h_0$,~$\lvert\Lambda'\rvert\le(2h_0^4)^3$ and~$\mathsf f\ge h_0^{10^{-4}}$, and with jumps by the choice of~$q_{\rm pol}$. The left side bounds the rank factor of a matrix with one end on~$\Lambda'$.

\subsection{The bounds from the tests and their persistence}
\label{ss.M4.bounds}

The sharp weighted column bound~\eqref{e.interpolation} below holds in three cases:
\begin{enumerate}[label=\textup{(\alph*)}]
\item\label{i.caseL} the tests with jumps, with~$C_{\rm w}\coloneqq0$;
\item\label{i.caseJ} the tests for the continuation and~$\tau\ge\eta$, with~$C_{\rm w}\coloneqq0$;
\item\label{i.caseE} the tests for the continuation,~$\tau<\eta\le J^{-10}$,~$C_{\rm d}\ge100$, and the empirical bounds of Definition~\ref{d.empirical} with~$c_{\rm w}\le C_{\rm d}^{-4}$.
\end{enumerate}

\begin{proposition}[Bounds from the orbital tests]
\label{p.orbitalbounds}
Let~$L$ be larger than a constant depending on~$I$,~$c_*$,~$q_{\rm pol}$, the orders of the families and~$C_{\rm d}$. When the bounds of Definition~\ref{d.basic} and the tests of Definition~\ref{d.tests} hold, in both orientations, for every site~$x_0$, unit vector~$\psi$ at~$x_0$, family of order~$q$ and~$k$ with~$\lvert k\rvert\le q$, or~$\lvert k\rvert\le q_{\max}$ with jumps,
\begin{equation}
\label{e.Mthree}
\left\{
\begin{aligned}
&\sum_xp_x\le2Rh^2U(\psi)\,,\qquad\lVert p\rVert_2\le\upsilon h\,,\qquad\upsilon\mathsf f\le1\,,\\
&\bigl\lVert G^{(k)}\bigr\rVert\le28R\mathsf fh^2\,,\qquad\bigl\lVert P_{x_0}G^{(k)}\bigr\rVert+\bigl\lVert G^{(k)}P_{x_0}\bigr\rVert\le5R^2h\,.
\end{aligned}
\right.
\end{equation}
If one of~\ref{i.caseL}--\ref{i.caseE} holds, then for every~$k$ with~$\lvert k\rvert\le q$
\begin{equation}
\label{e.interpolation}
\sum_x(S\Im g_{s_0})_x\,p^{(k)}_x\le12(1+C_{\rm w})\,(\tilde h^2)^{1-\lvert k\rvert/q}(h^2)^{\lvert k\rvert/q}\,U(\psi)\,.
\end{equation}
\end{proposition}

The tests supply the fourth-power and displacement bounds in Lemma~\ref{l.M3.drift}, by~\eqref{e.Mthree} and Lemma~\ref{l.coefficients}. We also need the size conditions above and the bounds~\eqref{e.basic} and~\eqref{e.further}. In particular the comparison of~$X^{++}_s$ with~$K^{++}_s$ controls the inverse in the trace equation.

Persistence is proved up to the first time at which another condition of the evolution fails. The estimates of Sections~\ref{s.M1}--\ref{s.M3} that we use require the bounds~\eqref{e.further} below.

\begin{definition}[Conditions of the evolution]
\label{d.evolution}
In the setting of Definitions~\ref{d.setting} and~\ref{d.sequences}, let~$\varepsilon_2>0$. The \emph{conditions of the evolution} with~$\varepsilon_2$ hold at time~$s$ if, for all sites~$x,y$,
\begin{equation}
\label{e.further}
\lVert G_{xy}\rVert\le R^2\,,\qquad R^{-2}\le\Im g_x\le R^2\,,\qquad\lVert X^+_s\rVert\le4h^2\,,\qquad\lVert X^{++}_s-K^{++}_s\rVert\le\varepsilon_2h^2\,,
\end{equation}
and~$h\le n$ and~$\lVert X^+_s-K^+_s\rVert\le\varepsilon_2h^2$; for the continuation also
\begin{equation}
\label{e.hyp}
\max_ih^{-200}\bigl\lVert(X^+_s-K^+_s)^{[200e_i]}\bigr\rVert\le h^2\,,
\end{equation}
and with jumps, if~$\tilde h\le hL^{10^{-8}}$, for~$0<\lvert k\rvert<q_*$ and every site~$y$,
\begin{equation}
\label{e.O11}
\sum_x(S\Im g_{s_0})_x\frac{\lvert(x-y)^k\rvert^2}{\gamma_{\lvert k\rvert}^2}\bigl((X^+_s)_{xy}+(X^+_s)_{yx}\bigr)\le\frac{3^{-2q_*}}{100}\,(\tilde h^2)^{1-\lvert k\rvert/q_*}(h^2)^{\lvert k\rvert/q_*}\,\Im g_{s_0,y}\,.
\end{equation}
\end{definition}

\begin{definition}[Exit time]
\label{d.exit}
Let~$\varepsilon_2>0$. We stop at the infimum of the times in~$[s_{\rm in},s_{\rm fin}]$ at which one of the bounds in Definitions~\ref{d.basic},~\ref{d.evolution} or~\ref{d.tests} fails, with parameter~$\varepsilon_2$ in Definition~\ref{d.evolution}. The \emph{exit time}~$s_{\rm ex}$ is this infimum capped at~$s_{\rm fin}$, with~$\inf\varnothing=+\infty$. At a correction we test the value after the jump, and at a change of boxes we use the family assigned to that time.

For~$\eta=0$ we require the positive branch at the initial input and at each correction reached without a strictly earlier exit, including a correction at which we stop. Between corrections the branch continues up to the stopping time by Lemma~\ref{l.M1.path}. The test maxima are continuous between the finitely many changes of data and tests, by compactness of the unit spheres. Testing for strict violations at rational times on these intervals and separately at their endpoints gives a stopping time in the right-continuous filtration.
\end{definition}

The persistence uses the following hypotheses, with the constants~$C_{\rm w},C_{\rm cor}\ge1$ of Proposition~\ref{p.persist}.
\begin{enumerate}[label=\textup{(P\arabic*)}]
\item\label{i.P1} For the continuation,~$\eta\le J^{-10}$, and the empirical bounds of Definition~\ref{d.empirical} hold with~$C_{\rm w}$ and some~$c_{\rm w}\le C_{\rm d}^{-4}$.
\item\label{i.P2} With jumps, there are at most~$C_{\rm cor}\log L$ inserted corrections,~$q_{\max}-q_*\le C_{\rm cor}\log L$, and~$\int_{s_{\rm in}}^{s_{\rm fin}}h^2\,ds\le C_{\rm cor}\log L$.
\item\label{i.P3} With jumps, for every site, unit vector, orientation, box and multi-index~$k$, the absolute jumps of every normalized fourth-power, column and Schatten test of Definition~\ref{d.tests} at the inserted corrections in~$(s_{\rm in},s_{\rm ex}]$ after which~$k$ is tested sum to at most~$\frac18$, and so do the norms of the jumps of~$G^{(k)}_{xy}/\mathsf b$ at these corrections, for all sites~$x,y$.
\end{enumerate}

\begin{proposition}[The orbital tests persist]
\label{p.persist}
Let~$C_{\rm w},C_{\rm cor}\ge1$, let~$\varepsilon_2$ be smaller than a constant depending on~$I$ and~$c_*$, let~$q_*$ be larger than one depending on~$I$,~$c_*$,~$C_{\rm w}$ and~$q_{\rm pol}$, and let the constant of each family be larger than one depending on~$I$,~$c_*$,~$C_{\rm w}$ and its order. Assume~\ref{i.P1}--\ref{i.P3} and the orbital tests of Definition~\ref{d.tests} at~$s_{\rm in}$ with right sides multiplied by~$\frac18$. If~$L$ is larger than a constant depending on~$I$,~$c_*$,~$C_{\rm w}$,~$C_{\rm cor}$,~$q_{\rm pol}$ and the tested families, their orders and constants, then outside an event of probability at most~$\exp(-L^{0.00004})$ given the information at~$s_{\rm in}$, the orbital tests hold with right sides multiplied by~$\frac34$ at every time~$s\le s_{\rm ex}$ of Definition~\ref{d.exit}.
\end{proposition}

\subsection{Inputs from Sections~\ref{s.M1}--\ref{s.M3}}
\label{ss.M4.inputs}

We use the following estimates of the earlier sections. Those on the shifted resolvent (It\^o's formula, the brackets and the drifts) hold at a time at which~\eqref{e.basic} and~\eqref{e.further} hold, with~$\varepsilon_2$ smaller and~$L$ larger than constants depending only on~$I$ and~$c_*$.
\begin{itemize}
\item By~\eqref{e.M1.column}, if~$h\le n$, every column of~$K^+_s$ has Euclidean norm at most~$C\sqrt h$.
\item Between inserted corrections the input has the Brownian differential of Section~\ref{s.M2}, with at most~$7n^3M^2$ independent real Brownian motions. We use~\eqref{e.ito} for~$G$ and~\eqref{e.bracket} for its noise directions. Indeed, the last two estimates in~\eqref{e.further} give~\eqref{e.M2.gap} for sufficiently small~$\varepsilon_2$. In a nonzero displacement the site blocks of~$V'_\iota$ vanish and the monomial multiplying a bond block has absolute value at most one.
\item We use the integrated It\^o inequality of Lemma~\ref{l.M2.schatten}, including at zeros of the matrix process, and the interpolation estimate~\eqref{e.interp} for both operator and Schatten norms.
\item For the drifts we use Lemma~\ref{l.M3.drift}. Let the denominators satisfy~$\gamma_0=1$ and~$\gamma_1\ge h$, and let the coefficients of~\eqref{e.split} sum to at most~$C_q$ for every~$k$ of order at most the largest tested order; let~$\mathsf f\ge1$ and~$\upsilon\mathsf f\le1$. If, in both orientations,~$\lVert p\rVert_2\le\upsilon h$ at every site and unit vector, and~$\lVert G^{(k)}\rVert\le C_qR^4\mathsf fh^2$ and~$\lVert P_xG^{(k)}\rVert+\lVert G^{(k)}P_x\rVert\le C_qR^4h$ for these~$k$ and all sites~$x$, then for these~$k$ and all sites~$x,y$
\begin{equation}
\label{e.drift}
\left\{
\begin{aligned}
&\lVert\Upsilon\rVert\le CR^{150}\upsilon\,,\qquad\bigl\lVert\mathcal W^{(k)}\bigr\rVert\le C_qR^{200}\upsilon\mathsf f^2h^4\,,\\
&\bigl\lVert\mathcal W^{(k)}P_x\bigr\rVert+\bigl\lVert P_x\mathcal W^{(k)}\bigr\rVert\le C_qR^{200}\upsilon\mathsf fh^3\,,\qquad\bigl\lVert\mathcal W^{(k)}_{xy}\bigr\rVert\le C_qR^{200}\upsilon h^2\,,
\end{aligned}
\right.
\end{equation}
where~$\mathcal W^{(k)}$ is formed from~$\mathcal W$ as~$G^{(k)}$ from~$G$.
\item For separated boxes we use Lemma~\ref{l.M3.separated}. If~$h\le n$,~$\lVert X^+_s\rVert\le4h^2$ and~\eqref{e.hyp} holds, then for all coordinate boxes~$\Lambda',\Lambda''\subset\Lambda$, with~$\dist$ the~$\ell^\infty$ distance,
\begin{equation}
\label{e.separated}
\bigl\lVert\one_{\Lambda'}X^+_s\one_{\Lambda''}\bigr\rVert+\bigl\lVert\one_{\Lambda'}(X^+_s)^{\mathrm t}\one_{\Lambda''}\bigr\rVert\le Ch^2\bigl(1+\dist(\Lambda',\Lambda'')/h\bigr)^{-200}\,.
\end{equation}
\end{itemize}

\subsection{Proof of the bounds from the tests}
\label{ss.M4.proofbounds}

Under~\eqref{e.basic},~$R^{-1}\le U(\psi)\le R$, so in both systems
\begin{equation}
\label{e.fourthparameter}
\mathsf w^{1/2}\le\upsilon h\le R^3\mathsf w^{1/2}\,,
\end{equation}
and~$\upsilon\le\mathsf b$ for large~$L$:~$\upsilon/\mathsf b=L^{-0.03}$ with jumps, and~$\upsilon/\mathsf b\le R^2C_{\rm d}^{1/2}J^{10^{-8}/2-10^{-4}}$ for the continuation, since~$h_{\rm d}\le C_{\rm d}J^{10^{-8}}h$ there.

\begin{lemma}[Ward bounds at order zero]
\label{l.ward}
Assume~\eqref{e.basic} at time~$s$. For every site~$x_0$, unit vector~$\psi$ at~$x_0$ and orientation,
\begin{equation}
\label{e.wardcolumn}
\sum_x\bigl(\eta+\tau(S\Im g)_x\bigr)p_x=\langle\psi,\Im G_{x_0x_0}\psi\rangle\le\frac{11}{10}U(\psi)\,,\qquad\sum_xp_x\le2Rh^2U(\psi)\,.
\end{equation}
In each of the cases~\ref{i.caseL}--\ref{i.caseE}, if in~\ref{i.caseE} the column tests of the base family and the fourth-power test at~$(x_0,\psi)$ hold,
\begin{equation}
\label{e.wardweighted}
\sum_x(S\Im g_{s_0})_xp_x\le4(1+C_{\rm w})\tilde h^2U(\psi)\,.
\end{equation}
For the continuation, if the orbital tests and the first bound of~\eqref{e.empirical} hold, then
\begin{equation}
\label{e.wardunweighted}
\sum_xp_x\le C(1+C_{\rm w})(h_{\rm d}/h)^{1/10}h^2U(\psi)\,.
\end{equation}
\end{lemma}

\begin{proof}
The first two bounds are the Ward identity. In the case~\ref{i.caseE} the weight is split into a bounded part, an excess paid for by the fourth-power test, and a far region paid for by the pure column tests; for~\eqref{e.wardunweighted} each dyadic shell around~$x_0$ is split at a threshold of the weight in the same way.

By~\eqref{e.shifted},~$G^{-1}-(G^*)^{-1}=-2\ii\diag(\eta\one+\tau S\Im g)$, so~$G-G^*=G((G^*)^{-1}-G^{-1})G^*=G^*((G^*)^{-1}-G^{-1})G$, that is,
\begin{equation}
\label{e.wardmatrix}
\Im G=G^*\diag(\eta\one+\tau S\Im g)G=G\diag(\eta\one+\tau S\Im g)G^*\,.
\end{equation}
The identity in~\eqref{e.wardcolumn} is the~$(x_0,x_0)$ block of~\eqref{e.wardmatrix} tested against~$\psi$: the first form gives~$\sum_x(\eta+\tau(S\Im g)_x)\lVert G_{xx_0}\psi\rVert^2$ and the second the same sum for~$G^*$. By~\eqref{e.basic},~$\langle\psi,\Im G_{x_0x_0}\psi\rangle\le U(\psi)+R^{-2}/10\le\frac{11}{10}U(\psi)$, and~$\Im g\ge(1-\frac1{10R})\Im g_{s_0}\ge\frac9{10}R^{-1}$, so that~$S\Im g\ge\frac9{10}S\Im g_{s_0}$ and~$\eta+\tau S\Im g\ge\frac9{10}R^{-1}(\eta+\tau)=\frac9{10}R^{-1}h^{-2}$. This gives the unweighted bound. With jumps~$\tau=\tilde h^{-2}$ and~$\tau\sum_x(S\Im g_{s_0})_xp_x\le\frac{11}9U(\psi)$; for the continuation with~$\tau\ge\eta$,~$\tau^{-1}\le2h^2$. Both give~\eqref{e.wardweighted} in the cases~\ref{i.caseL} and~\ref{i.caseJ}.

Let~$\tau<\eta\le J^{-10}$ for the continuation. Then~$h^2\ge(2\eta)^{-1}\ge J^{10}/2$, and since~$h(s_J)\le J$ the second term in the maximum~\eqref{e.hd} is at most~$J^{10^{-8}}(2^{1/2}J^{-4})^{1/4}<1$, so~$h_{\rm d}=C_{\rm d}h$. Moreover,~$\eta\sum_xp_x\le\frac{11}{10}U(\psi)$ gives~$\sum_xp_x\le\frac{11}5h^2U(\psi)$. Let~$\mathcal A_{x_0}$ be the set of sites~$x$ with~$\lvert x-x_0\rvert_\infty\le C_{\rm d}h_{\rm d}$, a box of side lengths at least~$\min(n,J)$. Split
\begin{equation*}
\sum_x(S\Im g_{s_0})_xp_x\le C_{\rm w}\sum_xp_x+\sum_{x\in\mathcal A_{x_0}}\bigl((S\Im g_{s_0})_x-C_{\rm w}\bigr)_+p_x+\sum_{x\notin\mathcal A_{x_0}}(S\Im g_{s_0})_xp_x\,.
\end{equation*}
The first term is at most~$\frac{11}5C_{\rm w}h^2U(\psi)$. By the Cauchy--Schwarz inequality,~\eqref{e.empirical} and the fourth-power test, the second is at most~$c_{\rm w}\lvert\mathcal A_{x_0}\rvert^{1/2}\mathsf w^{1/2}\le6c_{\rm w}C_{\rm d}^{7/2}h^2U(\psi)$. For the third, let~$x\notin\mathcal A_{x_0}$ and let~$i$ be a coordinate with~$\lvert x_i-x_{0,i}\rvert=\lvert x-x_0\rvert_\infty$. Then~$1\le(C_{\rm d}^{-1}(x_i-x_{0,i})/h_{\rm d})^{2q_*}$, and~$p_x$ times this factor is~$C_{\rm d}^{-2q_*}p^{(q_*e_i)}_x$. Summing over the three coordinates and using the column tests at~$q_*e_i$, the third term is at most~$3C_{\rm d}^{-2q_*}h^2U(\psi)$. Since~$c_{\rm w}\le C_{\rm d}^{-4}$ and~$C_{\rm d}\ge100$, the three terms add up to at most~$4(1+C_{\rm w})h^2U(\psi)$, which is~\eqref{e.wardweighted} in the case~\ref{i.caseE}.

For~\eqref{e.wardunweighted}, if~$\tau<\eta$, then~$\sum_xp_x\le\frac{11}5h^2U(\psi)$. Let~$\tau\ge\eta$, so that~$\sum_x(S\Im g_{s_0})_xp_x\le4h^2U(\psi)$. Let~$\mathcal A_0$ be a box in~$\Lambda$ of side length~$\min(n,\lceil2h_{\rm d}^2/h\rceil+1)$ in every coordinate that contains every site~$x$ with~$\lvert x-x_0\rvert_\infty\le h_{\rm d}^2/h$, and, for~$m\ge1$, let~$\mathcal S_m$ be the set of sites with~$2^{m-1}h_{\rm d}^2/h<\lvert x-x_0\rvert_\infty\le2^mh_{\rm d}^2/h$. Splitting each set at a threshold of the weight,
\begin{align*}
\sum_xp_x&\le\Bigl(\frac{h_{\rm d}}h\Bigr)^{1/10}\sum_x(S\Im g_{s_0})_xp_x+\sum_{x\in\mathcal A_0,\,(S\Im g_{s_0})_x<(h/h_{\rm d})^{1/10}}p_x
\notag\\&\qquad+\sum_{m\ge1}\Bigl(\frac{2^mh_{\rm d}^2}{h^2}\sum_{x\in\mathcal S_m}(S\Im g_{s_0})_xp_x+\sum_{x\in\mathcal S_m,\,(S\Im g_{s_0})_x<2^{-m}h^2/h_{\rm d}^2}p_x\Bigr)\,.
\end{align*}
The first term is at most~$4(h_{\rm d}/h)^{1/10}h^2U(\psi)$. The box~$\mathcal A_0$ has side lengths at least~$\min(n,2h_{\rm d}^2/h)\ge\min(n,J)$ and at most~$4h_{\rm d}^2/h$, since~$h_{\rm d}\ge h\ge J/2$. By Chebyshev's inequality and~\eqref{e.empirical} on~$\mathcal A_0$, the sites of the second sum number at most~$C_{\rm w}(4h_{\rm d}^2/h)^3(h_{\rm d}/h)^{-100}$, so by the Cauchy--Schwarz inequality and the fourth-power test the second term is at most~$CC_{\rm w}^{1/2}(h_{\rm d}/h)^{-46}h^2U(\psi)$. On~$\mathcal S_m$, in the sector where the~$i$-th coordinate of~$x-x_0$ has the largest modulus,~$\lvert x_i-x_{0,i}\rvert/h_{\rm d}>2^{m-1}h_{\rm d}/h$, so the column tests at~$q_*e_i$ give~$\sum_{x\in\mathcal S_m}(S\Im g_{s_0})_xp_x\le3(2^{m-1}h_{\rm d}/h)^{-2q_*}h^2U(\psi)$. The sites of~$\Lambda$ within~$2^mh_{\rm d}^2/h$ of~$x_0$ form a box of side lengths at least~$\min(n,J)$, so the low-weight sites of~$\mathcal S_m$ number at most~$C_{\rm w}(3\cdot2^mh_{\rm d}^2/h)^3(2^mh_{\rm d}^2/h^2)^{-1000}$ and contribute at most~$CC_{\rm w}^{1/2}(h_{\rm d}/h)^{1/2}(2^mh_{\rm d}^2/h^2)^{3/2-500}h^2U(\psi)$. Since~$q_*\ge1$ and~$h_{\rm d}\ge h$, the sum over~$m$ is at most~$C(1+C_{\rm w}^{1/2})h^2U(\psi)$, which gives~\eqref{e.wardunweighted}.
\end{proof}

For a family of order~$q$ and a multi-index~$k$ let~$\vartheta_k\coloneqq\min(\lvert k\rvert/q,1)$.

\begin{lemma}[Displaced columns]
\label{l.columns}
Assume~\eqref{e.basic} and the orbital tests at time~$s$. For every family, site~$x_0$, unit vector~$\psi$ at~$x_0$, orientation and multi-index~$k$ with~$\lvert k\rvert$ at most the largest tested order of the family,
\begin{equation}
\label{e.crude}
\left\{
\begin{aligned}
&\sum_x(S\Im g_{s_0})_xp^{(k)}_x\le6R^2h^2U(\psi)\,,\qquad\bigl\lVert P_{x_0}G^{(k)}\bigr\rVert+\bigl\lVert G^{(k)}P_{x_0}\bigr\rVert\le5R^2h\,,\\
&\bigl\lVert p^{(k)}\bigr\rVert_2\le5R^2h\,\upsilon^{1-\vartheta_k}\mathsf b^{\vartheta_k}\,.
\end{aligned}
\right.
\end{equation}
\end{lemma}

\begin{proof}
Let~$0<\lvert k\rvert<q$, let~$\mathcal A_i$ be the set of sites at which~$\lvert x_i-x_{0,i}\rvert=\lvert x-x_0\rvert_\infty$, and~$\vartheta\coloneqq\lvert k\rvert/q$. On~$\mathcal A_i$,~$\lvert(x-x_0)^k\rvert^2/\gamma_{\lvert k\rvert}^2\le\bigl((x_i-x_{0,i})^{2q}/\gamma_q^2\bigr)^\vartheta$, since~$\gamma_{\lvert k\rvert}=\gamma_q^{\,\vartheta}$. By H\"older's inequality for the measure~$(S\Im g_{s_0})_xp_x$ on~$\mathcal A_i$,
\begin{equation}
\label{e.sector}
\sum_{x\in\mathcal A_i}(S\Im g_{s_0})_xp^{(k)}_x\le\Bigl(\sum_x(S\Im g_{s_0})_xp_x\Bigr)^{1-\vartheta}\Bigl(\sum_x(S\Im g_{s_0})_xp^{(qe_i)}_x\Bigr)^\vartheta\,.
\end{equation}
With the column test at~$qe_i$ and~$\sum_x(S\Im g_{s_0})_xp_x\le R\sum_xp_x\le2R^2h^2U(\psi)$ by~\eqref{e.wardcolumn}, the sum over~$i$ gives the first bound of~\eqref{e.crude} for~$\lvert k\rvert<q$; at tested orders it is the column test. Since~$S\Im g_{s_0}\ge R^{-1}$ and~$U(\psi)\le R$, it gives~$\lVert G^{(k)}P_{x_0}\psi\rVert^2=\sum_xp^{(k)}_x\le6R^4h^2$, and the reverse orientation gives the same bound for~$\lVert(G^{(k)})^*P_{x_0}\rVert=\lVert P_{x_0}G^{(k)}\rVert$, since~$(G^{(k)})^*=(-1)^{\lvert k\rvert}(G^*)^{(k)}$. At a tested~$k$,
\begin{equation*}
\bigl\lVert p^{(k)}\bigr\rVert_2^2=\sum_x\bigl\lVert G^{(k)}_{xx_0}\psi\bigr\rVert^4\le\max_x\bigl\lVert G^{(k)}_{xx_0}\psi\bigr\rVert^2\sum_xp^{(k)}_x\le6R^4h^2\mathsf b^2\,,
\end{equation*}
by the block test, and~$\lVert p\rVert_2\le\mathsf w^{1/2}\le\upsilon h$ by the fourth-power test and~\eqref{e.fourthparameter}. For~$0<\lvert k\rvert<q$, H\"older's inequality on~$\mathcal A_i$ for the measure~$p_x^2$ interpolates these two bounds as in~\eqref{e.sector}, and gives the last bound of~\eqref{e.crude}.
\end{proof}

\begin{lemma}[Weighted displaced columns]
\label{l.weighted}
Assume~\eqref{e.basic}, the orbital tests and one of~\ref{i.caseL}--\ref{i.caseE} at time~$s$. For every family of order~$q$, site~$x_0$, unit vector~$\psi$ at~$x_0$, orientation, site~$y$ and multi-index~$k$ with~$\lvert k\rvert\le q$, the bound~\eqref{e.interpolation} holds, and
\begin{equation}
\label{e.weighted}
\sum_x(S\Im g_{s_0})_x\frac{\lvert(x-y)^k\rvert^2}{\gamma_{\lvert k\rvert}^2}\bigl((X^+_s)_{xy}+(X^+_s)_{yx}\bigr)\le24(1+C_{\rm w})(\tilde h^2)^{1-\lvert k\rvert/q}(h^2)^{\lvert k\rvert/q}\Im g_{s_0,y}\,.
\end{equation}
\end{lemma}

\begin{proof}
With~\eqref{e.wardweighted} at order zero and the column test at~$qe_i$, the sum over~$i$ of~\eqref{e.sector} gives~\eqref{e.interpolation} for~$0<\lvert k\rvert<q$; for~$k=0$ it is~\eqref{e.wardweighted} and for~$\lvert k\rvert=q$ the column test. For~\eqref{e.weighted}, sum~\eqref{e.interpolation} over an orthonormal basis~$\psi'=e_{y,o}$,~$o=1,\dots,M$, at the site~$y$, in the orientation of~$G$ for~$(X^+_s)_{xy}=M^{-1}\sum_o\lVert G_{xy}e_{y,o}\rVert^2$ and in that of~$G^*$ for~$(X^+_s)_{yx}=M^{-1}\sum_o\lVert(G^*)_{xy}e_{y,o}\rVert^2$, and use~$M^{-1}\sum_oU(e_{y,o})=\Im g_{s_0,y}$.
\end{proof}

The Schatten test controls one box at a time. For the continuation the blocks of~$G$ beyond a distance much smaller than the side length of the boxes are negligible, because the input has range one: the following bound~\eqref{e.combes} is the Combes--Thomas estimate.

\begin{lemma}[Weighted displaced matrices]
\label{l.operator}
Assume the basic bounds of Definition~\ref{d.basic} and the orbital tests at time~$s$, and let~$L$ be larger than a constant depending on~$I$,~$c_*$,~$q_{\rm pol}$ and the orders of the families. For a family of order~$q$ and~$\lvert k\rvert\le q$, and for~$(P,P')$ equal to~$(P_{\Lambda'},\Id)$ or~$(\Id,P_{\Lambda'})$ with~$\Lambda'\in\mathcal K(h_0)$ for the doubling interval containing~$s$,
\begin{equation}
\label{e.operator}
\lVert P\Phi_kP'\rVert_{2q_{\rm pol}}\le C_q\mathsf f^{0.1+0.9\lvert k\rvert/q}h^2\,,\qquad\lVert\Phi_k\rVert\le C_q\mathsf f^{0.1+0.9\lvert k\rvert/q}h^2\,.
\end{equation}
At the tested orders,~$\lVert\Phi_k\rVert\le28\mathsf fh^2$. For the continuation, if~$h_0\le h\le2h_0$, then for all sites~$x,y$, with an absolute~$c>0$,
\begin{equation}
\label{e.combes}
\lVert G_{xy}\rVert\le3Rh^2\exp\bigl(-c\lvert x-y\rvert_\infty/(R^3h^2)\bigr)\,.
\end{equation}
\end{lemma}

\begin{proof}
By~\eqref{e.wardmatrix},~$\lVert\diag(\eta\one+\tau S\Im g)^{1/2}Gu\rVert^2=\langle u,\Im Gu\rangle\le\lVert G\rVert$ for every unit vector~$u$, and~$\eta+\tau S\Im g\ge\frac9{10}R^{-1}h^{-2}$ by the proof of Lemma~\ref{l.ward}, so~$\lVert G\rVert\le\frac{10}9Rh^2$. For the continuation~$H'_s$ has range one, since~$H'_{s_{\rm in}}$ and the increments of~$H^\Lambda_s$ do, and its blocks off the site diagonal have norm at most~$R^2$ by~\eqref{e.offdiagonal}. Hence~\eqref{e.M2.exponential} with~$b_1=R^2$ and~$b_2=\frac{10}9Rh^2$ gives~\eqref{e.combes}.

At order zero, by~\eqref{e.rank} and~$S\Im g_{s_0}\le R$,~$\lVert P\Phi_0P'\rVert_{2q_{\rm pol}}\le\mathsf f^{1/20}R\lVert G\rVert\le\mathsf f^{0.1}h^2$ for large~$L$; at the pure tested orders the Schatten test gives~$\mathsf fh^2$. Multiplication by the displacement commutes with the weights and with~$P,P'$, and~$\gamma_{\lvert k\rvert}=\gamma_1^{\lvert k\rvert}$ for~$\lvert k\rvert\le q$, so~\eqref{e.interp} with~$Z=P\Phi_0P'$ gives the first bound of~\eqref{e.operator}. With jumps the second bound follows, since~$P=P'=\Id$ and the operator norm is at most the Schatten norm. For the continuation let~$\Phi_k^{\rm near}$ keep the blocks of~$\Phi_k$ with~$\lvert x-y\rvert_\infty\le h_0^4/100$. By~\eqref{e.combes},~$h\le2h_0$ and~$\log(n+M)\le R\le h_0^{1/100}$, the Hilbert--Schmidt norm of~$\Phi_k-\Phi_k^{\rm near}$ is at most~$Cn^{3+q}M^{1/2}R^2h^2\exp(-ch_0^2/R^3)\le h^2$ for large~$J$. If~$n\le\lceil h_0^4\rceil$, the Schatten test applies to~$P_\Lambda=\Id$ and there is nothing to prove. Otherwise, partition~$\Lambda$ into boxes~$\mathcal A_m$ whose side lengths lie between~$\frac12\lceil h_0^4\rceil$ and~$\lceil h_0^4\rceil$; each is contained in a box of~$\mathcal K(h_0)$. Since~$h_0^4/100$ is less than half a side length, the near part connects~$\mathcal A_m$ only to the at most~$27$ boxes~$\mathcal A_{m'}$ adjacent to it or equal to it, so by Schur's test on the matrix of block norms
\begin{equation*}
\bigl\lVert\Phi_k^{\rm near}\bigr\rVert\le27\max_{m,m'}\bigl\lVert P_{\mathcal A_m}\Phi_k^{\rm near}P_{\mathcal A_{m'}}\bigr\rVert\le27\max_{\Lambda'\in\mathcal K(h_0)}\lVert P_{\Lambda'}\Phi_k\rVert_{2q_{\rm pol}}+27h^2\,,
\end{equation*}
which with the first bound of~\eqref{e.operator} and~$\lVert\Phi_k\rVert\le\lVert\Phi_k^{\rm near}\rVert+h^2$ gives the second. At~$\lvert k\rvert=q$ the Schatten test bounds the maximum by~$\mathsf fh^2$, so that~$\lVert\Phi_k\rVert\le27\mathsf fh^2+28h^2\le28\mathsf fh^2$, since~$\mathsf f\ge(L/2)^{10^{-4}}\ge28$ for large~$L$. At the tested orders with jumps the Schatten test is global and gives~$\lVert\Phi_k\rVert\le\mathsf fh^2$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{p.orbitalbounds}]
The first bound of~\eqref{e.Mthree} is~\eqref{e.wardcolumn}, the second is the fourth-power test with~\eqref{e.fourthparameter}, and the last is~\eqref{e.crude}. Since~$S\Im g_{s_0}\ge R^{-1}$,~$\lVert G^{(k)}\rVert\le R\lVert\Phi_k\rVert$. At the tested orders Lemma~\ref{l.operator} gives~$\lVert\Phi_k\rVert\le28\mathsf fh^2$. For~$\lvert k\rvert<q$,~\eqref{e.operator} gives~$\lVert\Phi_k\rVert\le C_q\mathsf f^{1-0.9/q}h^2\le\mathsf fh^2$ for large~$L$, since~$\mathsf f\ge(L/2)^{10^{-4}}$ in both systems. Hence~$\lVert G^{(k)}\rVert\le28R\mathsf fh^2$. With jumps~$\upsilon\mathsf f=L^{-0.04+10^{-4}}\le1$. For the continuation,~$h_{\rm d}\le C_{\rm d}J^{10^{-8}}h$ and~$h\ge J/2$, so~$\upsilon\mathsf f\le R^2C_{\rm d}^{1/2}J^{10^{-8}/2}h^{-1/2+10^{-4}}\le1$ for~$J$ larger than a constant depending on~$C_{\rm d}$. In the cases~\ref{i.caseL}--\ref{i.caseE},~\eqref{e.interpolation} is Lemma~\ref{l.weighted}.
\end{proof}

\subsection{Proof of the persistence}
\label{ss.M4.persist}

The Schatten and column tests are controlled through the noise of a displaced factor, after the displacement is split by~\eqref{e.split}; the coefficients of the split are bounded first.

\begin{lemma}[Coefficients of the product rule]
\label{l.coefficients}
For a family of order~$q$ and every~$k$ with~$\lvert k\rvert\le q$, or~$\lvert k\rvert\le q_{\max}$ with jumps, the coefficients of~\eqref{e.split} satisfy~$\sum c(k_1,k_2,k_3)\le C_q$. With jumps, if~$\lvert k\rvert>q_*$, the sum over the mixed splits is at most~$C_qL^{-10}$. The same holds for two factors.
\end{lemma}

\begin{proof}
If~$\gamma_j=\gamma_1^{\,j}$ for~$j\le\lvert k\rvert$, then~$c(k_1,k_2,k_3)$ is the multinomial coefficient and the sum is~$3^{\lvert k\rvert}$ by the multinomial theorem. This covers the tests for the continuation, and those with jumps if~$\lvert k\rvert\le q_*$. With jumps let~$m\coloneqq\lvert k\rvert>q_*$, and consider two factors first. By Vandermonde's identity in each coordinate, the coefficients of the splits~$k=k_1+k_2$ with~$\lvert k_1\rvert=m_1$ sum to~$\binom m{m_1}\gamma_{m_1}\gamma_{m-m_1}/\gamma_m$. By~\eqref{e.second}, the powers of~$\tilde h$ and of~$L^{2\cdot10^{-8}}$ cancel in this ratio. For~$0<m_1<m$ the remaining power of~$L$ is~$L^{10[(m_1-q_*)_++(m-m_1-q_*)_+-(m-q_*)]}\le L^{-10}$, since~$q_*\ge1$ and the exponent in brackets is~$-(m-q_*)$,~$-(m-m_1)$,~$-m_1$ or~$-q_*$ according as neither, only~$m_1$, only~$m-m_1$, or both exceed~$q_*$. The factorials contribute at most~$\binom m{m_1}(m_1!\,(m-m_1)!)^2/(m!)^2=\binom m{m_1}^{-1}$, and~$\sum_{0<m_1<m}\binom m{m_1}^{-1}\le1$: it is~$\frac12$ for~$m=2$, and at most~$2/m+(m-3)\binom m2^{-1}\le1$ for~$m\ge3$. Hence, the mixed two-factor coefficients sum to at most~$L^{-10}$, and all of them to at most~$2+L^{-10}$. For three factors split~$k=k_1+k'$ and then~$k'=k_2+k_3$; the coefficient of~$(k_1,k_2,k_3)$ is the product of the two two-factor coefficients. A three-factor split is mixed only if the first split is mixed, or~$k_1=0$ and the second split is mixed, so the two-factor bounds at the orders~$\lvert k'\rvert\le m$, with the sum~$2^{\lvert k'\rvert}\le2^{q_*}$ when~$\lvert k'\rvert\le q_*$, give both assertions.
\end{proof}

We apply the differential to each fourth-power or column test and to each normalized block as a matrix, before taking maxima. Each such quantity~$Y$ is the quotient of a function of the entries of~$G$ that does not depend on the denominators by a normalization~$\Xi$, the product of a threshold and a power of~$\gamma_{\lvert k\rvert}$, which is nondecreasing in the time and known at~$s_{\rm in}$. Its It\^o differential is
\begin{equation}
\label{e.form}
dY=\bigl(-(\log\Xi)'\,Y+Y_{\rm d}\bigr)\,ds+dY_{\rm m}\,,
\end{equation}
where~$Y_{\rm m}$ is a continuous martingale and the prime is the derivative in~$s$. The first term is the damping. For a block we bound the remaining drift in matrix norm. For the squared Schatten ratio we use the integrated upper inequality of Lemma~\ref{l.M2.schatten}, with the square of the normalization. The next four lemmas bound the drift~$Y_{\rm d}$, which consists of the It\^o forcing and a linear term, and the quadratic variation of~$Y_{\rm m}$. They hold in the setting of Definitions~\ref{d.families},~\ref{d.setting} and~\ref{d.sequences} under~\ref{i.P1}--\ref{i.P3}, with constants~$C_{\rm w},C_{\rm cor}\ge1$ (with jumps the bounds below hold with~$C_{\rm w}\coloneqq0$ of the case~\ref{i.caseL}, hence with every~$C_{\rm w}\ge1$), with~$C_{\rm d}\ge100$ for the continuation and~$\varepsilon_2$ smaller than the constant of Section~\ref{ss.M4.inputs}, at times~$s<s_{\rm ex}$ between two inserted corrections, for every site, orientation, unit vector, family, tested multi-index~$k$ and box, and for~$L$ larger than a constant depending on~$I$,~$c_*$,~$q_{\rm pol}$,~$C_{\rm w}$,~$C_{\rm cor}$ and the tested families, their orders and constants. At these times the basic bounds, the conditions of the evolution with~$\varepsilon_2$ and the orbital tests hold, and one of the cases~\ref{i.caseL}--\ref{i.caseE} holds by~\ref{i.P1}; so Proposition~\ref{p.orbitalbounds} and Lemma~\ref{l.weighted} apply, and with Lemma~\ref{l.coefficients} they give the hypotheses of~\eqref{e.drift}. The rates come from~$(\log h)'=h^2/2$,~$(\log\tilde h)'=\tilde h^2/2$ with jumps, and~$(\log h_{\rm d})'\ge\frac38h^2$ for the continuation, since the maximum in~\eqref{e.hd} decreases at most like~$h^{-1/4}$; thus in both systems, almost everywhere,
\begin{equation}
\label{e.rates}
(\log\gamma_{\lvert k\rvert})'\ge\frac38\lvert k\rvert\tilde h^2\,.
\end{equation}

\begin{lemma}[Fourth-power test]
\label{l.fourth}
Let~$Y\coloneqq\sum_xp_x^2/\mathsf w$, so that~$\Xi=\mathsf w$. Then~$(\log\Xi)'\ge\frac38h^2$ and, in~\eqref{e.form},
\begin{equation*}
Y_{\rm d}\le C\varepsilon_2h^2+C(1+C_{\rm w})(h_{\rm d}/h)^{-2/5}h^2+CR^{155}\upsilon^{1/2}h^2\,,\qquad d\langle Y_{\rm m}\rangle\le CRM^{-1}\upsilon^{1/2}h^2\,ds\,,
\end{equation*}
where the middle term of the bound on~$Y_{\rm d}$ is present only for the continuation.
\end{lemma}

\begin{proof}
The quadratic It\^o terms are controlled through the two-resolvent matrix by the walk bound; the linear term and the martingale are controlled by bounds on~$G^*u_1$, for the vector~$u_1$ below, which the fourth-power tests at the other sites give.

With jumps~$(\log\mathsf w)'=h^2$; for the continuation,~$(\log\mathsf w)'=(\log h_{\rm d})'\ge\frac38h^2$. Let~$u_0\coloneqq GP_{x_0}\psi$, so that~$p_x=\lVert P_xu_0\rVert^2$, and~$u_1\coloneqq\sum_xp_xP_xu_0$. By~\eqref{e.ito},~$du_0=-\sum_\iota GV'_\iota u_0\,dW_\iota+\mathcal W\psi\,ds$, and It\^o's formula for~$\sum_xp_x^2$ gives the drift
\begin{equation*}
4\Re\langle u_1,\mathcal W\psi\rangle+\sum_x\sum_\iota\Bigl(2p_x\lVert P_xGV'_\iota u_0\rVert^2+4\bigl(\Re\langle P_xu_0,P_xGV'_\iota u_0\rangle\bigr)^2\Bigr)\,,
\end{equation*}
and the martingale~$-\sum_\iota4\Re\langle u_1,GV'_\iota u_0\rangle\,dW_\iota$. By the Cauchy--Schwarz inequality the quadratic terms are at most~$6\sum_xp_x\sum_\iota\lVert P_xGV'_\iota u_0\rVert^2$. By~\eqref{e.bracket} with~$Z=u_0u_0^*$, whose~$\langle Z\rangle$ is~$M^{-1}p$,
\begin{equation*}
\sum_\iota\lVert P_xGV'_\iota u_0\rVert^2=\Tr P_xG\Bigl(\sum_\iota V'_\iota u_0u_0^*V_\iota'^*\Bigr)G^*P_x\le CM^{-1}\sum_y(Sp)_y\lVert G_{xy}\rVert_{\rm HS}^2=C(X^+_sSp)_x\,.
\end{equation*}
By the walk bound, since~$S$ is stochastic and~$\lVert X^+_s-K^+_s\rVert\le\varepsilon_2h^2$,
\begin{equation*}
p^{\mathrm t}X^+_sSp\le\lVert p\rVert_2\bigl(\lVert K^+_sSp\rVert_2+\varepsilon_2h^2\lVert Sp\rVert_2\bigr)\le C\sqrt h\,\lVert p\rVert_1\lVert p\rVert_2+\varepsilon_2h^2\lVert p\rVert_2^2\,,
\end{equation*}
with~$\lVert p\rVert_2\le\mathsf w^{1/2}$ by the test. For the continuation~\eqref{e.wardunweighted} and~$\mathsf w=h_{\rm d}U(\psi)^2$ give~$\sqrt h\lVert p\rVert_1/\mathsf w^{1/2}\le C(1+C_{\rm w})(h_{\rm d}/h)^{-2/5}h^2$. With jumps,~\eqref{e.wardcolumn} gives~$\sqrt h\lVert p\rVert_1/\mathsf w^{1/2}\le2R^2L^{0.04}h^{-1/2}h^2$, which is at most~$R^{155}\upsilon^{1/2}h^2$ since~$h\ge L/2$.

To bound~$G^*u_1$, let~$u$ be a unit vector at a site~$y$. By H\"older's inequality with the exponents~$4$ and~$\frac43$ and the fourth-power test at~$(y,u)$,
\begin{equation*}
\lvert\langle u,G^*u_1\rangle\rvert\le\sum_x\lVert G_{xy}u\rVert p_x^{3/2}\le\Bigl(\sum_x\lVert G_{xy}u\rVert^4\Bigr)^{1/4}\Bigl(\sum_xp_x^2\Bigr)^{3/4}\le(\upsilon h)^{1/2}\mathsf w^{3/4}\,,
\end{equation*}
using~\eqref{e.fourthparameter} for the threshold at~$(y,u)$. In the same way, for a unit vector~$u'$,~$\lvert\langle Gu',u_1\rangle\rvert\le(\sum_x\lVert P_xGu'\rVert^4)^{1/4}\mathsf w^{3/4}$, and~$\sum_x\lVert P_xGu'\rVert^4\le\max_x\lVert P_xG\rVert^2\lVert G\rVert^2\le2R^2h^2\cdot2R^2h^4$ by~\eqref{e.wardcolumn} in the reverse orientation and the bound~$\lVert G\rVert\le\frac{10}9Rh^2$ of the proof of Lemma~\ref{l.operator}. Hence
\begin{equation}
\label{e.Gstaru}
\max_y\lVert P_yG^*u_1\rVert\le(\upsilon h)^{1/2}\mathsf w^{3/4}\,,\qquad\lVert G^*u_1\rVert\le2Rh^{3/2}\mathsf w^{3/4}\,.
\end{equation}
For the linear term, by~\eqref{e.ito},~\eqref{e.drift},~\eqref{e.Gstaru} and~$\lVert u_0\rVert^2=\sum_xp_x\le2R^2h^2$,
\begin{equation*}
4\lvert\langle u_1,G\Upsilon G\psi\rangle\rvert\le4\lVert G^*u_1\rVert\lVert\Upsilon\rVert\lVert u_0\rVert\le CR^{153}\upsilon h^{5/2}\mathsf w^{3/4}\le CR^{155}\upsilon^{1/2}h^2\mathsf w\,,
\end{equation*}
since~$\mathsf w^{-1/4}\le R^{3/2}(\upsilon h)^{-1/2}$ by~\eqref{e.fourthparameter}. For the martingale, the coefficient~$\langle u_1,GV'_\iota u_0\rangle=\Tr V'_\iota u_0(G^*u_1)^*$ is a trace against a matrix of rank one, so by~\eqref{e.bracket}, the Cauchy--Schwarz inequality and~\eqref{e.Gstaru},
\begin{align*}
\sum_\iota\lvert\langle u_1,GV'_\iota u_0\rangle\rvert^2&\le CM^{-1}\sum_{x,y}S_{xy}\lVert P_xG^*u_1\rVert^2p_y
\notag\\&\le CM^{-1}\max_x\lVert P_xG^*u_1\rVert\,\lVert G^*u_1\rVert\,\lVert p\rVert_2\le CRM^{-1}\upsilon^{1/2}h^2\mathsf w^2\,.
\end{align*}
Dividing by~$\mathsf w^2$ gives the bound on~$\langle Y_{\rm m}\rangle$. In the reverse orientation~$G^*$ replaces~$G$, the adjoint is on the other side in~\eqref{e.bracket}, and~$(X^+_s)^{\mathrm t}$ replaces~$X^+_s$ in the walk bound, which holds for it as well since~$K^+_s$ is symmetric.
\end{proof}

Let, for every multi-index~$j$ of order at most the largest tested order,
\begin{equation*}
w_j\coloneqq24(1+C_{\rm w})(\tilde h^2)^{1-\vartheta_j}(h^2)^{\vartheta_j}\,,
\end{equation*}
so that~$\sum_x(S\Im g_{s_0})_x\gamma_{\lvert j\rvert}^{-2}\lvert(x-y)^j\rvert^2(X^+_s)_{xy}\le w_j\Im g_{s_0,y}$, and the same with~$(X^+_s)_{yx}$, for every site~$y$, by~\eqref{e.weighted}; at the tested orders this is the column test averaged over a basis. By~\eqref{e.crude} the same sums are also at most~$6R^2h^2\Im g_{s_0,y}$.

\begin{lemma}[Schatten test]
\label{l.schatten}
Let~$(P,P')$ be~$(P_{\Lambda'},\Id)$ or~$(\Id,P_{\Lambda'})$ for~$\Lambda'\in\mathcal K(h_0)$ of the current doubling interval. Let~$Y\coloneqq\lVert P\Phi_kP'\rVert_{2q_{\rm pol}}^2/(\mathsf fh^2)^2$ and~$\Xi\coloneqq\gamma_{\lvert k\rvert}^2\mathsf f^2h^4$. Then~$(\log\Xi)'\ge\frac34\lvert k\rvert\tilde h^2$, and~\eqref{e.form} holds as an inequality, in its integrated form, with
\begin{equation*}
Y_{\rm d}\le C_{\rm S}q_{\rm pol}\tilde h^2+C_qR^{201}\upsilon\mathsf f^{1.05}h^2\,,\qquad d\langle Y_{\rm m}\rangle\le C_qM^{-1}R^6\mathsf f^{-0.8}h^2\,ds\,,
\end{equation*}
where~$C_{\rm S}$ depends only on~$I$,~$c_*$ and~$C_{\rm w}$.
\end{lemma}

\begin{proof}
The forcing is the Schatten norm of the two positive brackets of the noise, by~\eqref{e.schattenito}. Each split of the displacement contributes a bracket that~\eqref{e.bracket} bounds by a factor of lower order times a tested one (Step~1). For the continuation the test restricts only one end, and the bracket at the other end would involve a norm on the whole cube that is not tested; Step~2 cuts that end to a bounded enlargement of the box, using the range of the noise and~\eqref{e.combes}. Step~3 sums the splits, and Step~4 bounds the linear term and the martingale.

Let~$Z\coloneqq P\Phi_kP'$. By~\eqref{e.ito} and~\eqref{e.split},~$dZ=\sum_\iota B_\iota\,dW_\iota+\bigl(D_Z-(\log\gamma_{\lvert k\rvert})'Z\bigr)ds$ with~$D_Z\coloneqq P(S\Im g_{s_0})^{1/2}\mathcal W^{(k)}(S\Im g_{s_0})^{1/2}P'$ and
\begin{equation*}
B_\iota=-\sum_{k_1+k_2+k_3=k}c(k_1,k_2,k_3)\,P(S\Im g_{s_0})^{1/2}G^{(k_1)}V^{(k_2)}_\iota G^{(k_3)}(S\Im g_{s_0})^{1/2}P'\,.
\end{equation*}
Since the gradient of~$\lVert Z\rVert_{2q_{\rm pol}}^2$ applied to~$Z$ is~$2\lVert Z\rVert_{2q_{\rm pol}}^2$, the last term of~$dZ$ and the derivative of~$(\mathsf fh^2)^{-2}$ give the damping~$-(\log\Xi)'Y$, and~$(\log\Xi)'\ge2(\log\gamma_{\lvert k\rvert})'\ge\frac34\lvert k\rvert\tilde h^2$ by~\eqref{e.rates}.

\smallskip

\emph{Step 1.} One split. Put~$\widehat w_j\coloneqq\min(w_j,6R^2h^2)$. Both bounds apply to the weighted sums before we take the Schatten norm. For a split~$(k_1,k_2,k_3)$ and a projection~$P''$ onto a set of sites, let~$B'_\iota\coloneqq P(S\Im g_{s_0})^{1/2}G^{(k_1)}V^{(k_2)}_\iota G^{(k_3)}(S\Im g_{s_0})^{1/2}P''$. Then
\begin{equation}
\label{e.onesplit}
\sum_\iota B'_\iota B_\iota'^*\preceq C\gamma_{\lvert k_2\rvert}^{-2}\widehat w_{k_3}\,P\Phi_{k_1}\Phi_{k_1}^*P\,,\qquad\sum_\iota B_\iota'^*B'_\iota\preceq C\gamma_{\lvert k_2\rvert}^{-2}\widehat w_{k_1}\,P''\Phi_{k_3}^*\Phi_{k_3}P''\,.
\end{equation}
Indeed, since~$P''\preceq\Id$,
\begin{equation*}
\sum_\iota B'_\iota B_\iota'^*\preceq P(S\Im g_{s_0})^{1/2}G^{(k_1)}\Bigl(\sum_\iota V^{(k_2)}_\iota G^{(k_3)}(S\Im g_{s_0})G^{(k_3)*}V^{(k_2)*}_\iota\Bigr)G^{(k_1)*}(S\Im g_{s_0})^{1/2}P\,.
\end{equation*}
The diagonal trace of~$G^{(k_3)}(S\Im g_{s_0})G^{(k_3)*}$ at the site~$y$ is~$\sum_x(S\Im g_{s_0})_x\gamma_{\lvert k_3\rvert}^{-2}\lvert(x-y)^{k_3}\rvert^2(X^+_s)_{yx}\le \widehat w_{k_3}\Im g_{s_0,y}$, so~\eqref{e.bracket} bounds the middle factor by~$C\gamma_{\lvert k_2\rvert}^{-2}\widehat w_{k_3}\diag(S\Im g_{s_0})$, which gives the first inequality. The second follows in the same way from~$G^{(k_1)*}(S\Im g_{s_0})G^{(k_1)}$, whose diagonal trace involves~$(X^+_s)_{xy}$. Both sides of~\eqref{e.onesplit} are positive, so their Schatten~$q_{\rm pol}$ norms are ordered in the same way. The Schatten norm of the row concatenation~$(B'_\iota)_\iota$ is~$\lVert\sum_\iota B'_\iota B_\iota'^*\rVert_{q_{\rm pol}}^{1/2}$, and that of the column concatenation is~$\lVert\sum_\iota B_\iota'^*B'_\iota\rVert_{q_{\rm pol}}^{1/2}$.

\smallskip

\emph{Step 2.} The far end of a restricted test. For the continuation let~$(P,P')=(P_{\Lambda'},\Id)$; the other case is the same with the roles of the ends exchanged. Let~$\mathcal A'$ be the set of sites within~$\ell^\infty$ distance~$\min(n,\lceil h_0^4\rceil)$ of~$\Lambda'$. Every block~$(x,y)$ of the noise with~$x\in\Lambda'$ and~$y\notin\mathcal A'$ is a sum of products~$G_{xx'}(V'_\iota)_{x'y'}G_{y'y}$ with~$\lvert x'-y'\rvert_\infty\le1$, so one of~$\lvert x-x'\rvert_\infty$,~$\lvert y'-y\rvert_\infty$ exceeds~$h_0^4/3$. By~\eqref{e.combes},~$\log(n+M)\le R$,~$\lVert V'_\iota\rVert\le(n+M)^C$ and the polynomial number of directions, the families~$(B_\iota(\Id-P_{\mathcal A'}))_\iota$ have both concatenations of Hilbert--Schmidt norm at most~$h^2$. Write~$B_\iota=B_\iota P_{\mathcal A'}+B_\iota(\Id-P_{\mathcal A'})$, and apply~\eqref{e.onesplit} with~$P''=P_{\mathcal A'}$ to the first part. The set~$\mathcal A'$ is covered by at most~$27$ boxes of~$\mathcal K(h_0)$, so~$\lVert\Phi_{k_3}P_{\mathcal A'}\rVert_{2q_{\rm pol}}\le27\max_{\Lambda''\in\mathcal K(h_0)}\lVert\Phi_{k_3}P_{\Lambda''}\rVert_{2q_{\rm pol}}$, a norm bounded by the Schatten test or by~\eqref{e.operator}. With jumps take~$P''=\Id$ and no cut.

\smallskip

\emph{Step 3.} Summing the splits. By the triangle inequality for the concatenations over the splits, the row and the column concatenation norms of~$(B_\iota)_\iota$ are at most~$h^2$ plus the left sides of the first and of the second line of
\begin{equation*}
\left\{
\begin{aligned}
&\sum_{k_1+k_2+k_3=k}c(k_1,k_2,k_3)\,C\gamma_{\lvert k_2\rvert}^{-1}\widehat w_{k_3}^{1/2}\lVert P\Phi_{k_1}\rVert_{2q_{\rm pol}}\le\bigl(C(1+C_{\rm w})^{1/2}+o(1)\bigr)\tilde h\mathsf fh^2\,,\\
&\sum_{k_1+k_2+k_3=k}c(k_1,k_2,k_3)\,C\gamma_{\lvert k_2\rvert}^{-1}\widehat w_{k_1}^{1/2}\max_{\Lambda''\in\mathcal K(h_0)}\lVert\Phi_{k_3}P_{\Lambda''}\rVert_{2q_{\rm pol}}\le\bigl(C(1+C_{\rm w})^{1/2}+o(1)\bigr)\tilde h\mathsf fh^2\,,
\end{aligned}
\right.
\end{equation*}
respectively. Indeed, bound the factors~$\Phi$ by~\eqref{e.operator} and by the Schatten test. The pure split~$(k,0,0)$ contributes at most~$C(1+C_{\rm w})^{1/2}\tilde h\mathsf fh^2$ to the first line, from the factor of order~$k$ against~$\widehat w_0\le w_0=24(1+C_{\rm w})\tilde h^2$, and~$C_q(1+C_{\rm w})^{1/2}\mathsf f^{0.1}h^3$ to the second, from the factor of order zero against~$w_k\le24(1+C_{\rm w})h^2$; the pure split~$(0,0,k)$ does the same with the lines exchanged. A split with~$k_2\ne0$ has~$\gamma_{\lvert k_2\rvert}^{-1}\le h^{-1}$, and with the bound~$6R^2h^2$ for its factor~$\widehat w$ it contributes at most~$C_qR\mathsf fh^2$. A mixed split with~$k_2=0$ and~$\lvert k\rvert=q$ has two exterior factors of orders at most~$q-1$, so~\eqref{e.operator} bounds it by~$C_q\mathsf f^{1-0.9/q}\tilde hh^2$. With jumps and~$\lvert k\rvert>q_*$, all exterior factors are at most~$C_q\mathsf fh^2$, and the mixed coefficients sum to at most~$C_qL^{-10}$ by Lemma~\ref{l.coefficients}, which gives at most~$C_qL^{-10}R\mathsf fh^3$. All these contributions other than the two leading ones are~$o(\tilde h\mathsf fh^2)$, since~$h\le\tilde h$,~$h\ge L/2$ and~$\mathsf f\to\infty$ as~$L\to\infty$. Hence, both concatenation norms are at most~$(C(1+C_{\rm w})^{1/2}+o(1))\tilde h\mathsf fh^2$, and~\eqref{e.schattenito} gives the forcing~$C_{\rm S}q_{\rm pol}\tilde h^2$ after division by~$(\mathsf fh^2)^2$.

\smallskip

\emph{Step 4.} Linear term and martingale. By~\eqref{e.rank}, the gradient~$\nabla$ of~$\lVert Z\rVert_{2q_{\rm pol}}^2$ has nuclear norm at most~$2\mathsf f^{0.05}\lVert Z\rVert_{2q_{\rm pol}}\le2\mathsf f^{1.05}h^2$. With~$\lVert D_Z\rVert\le R\lVert\mathcal W^{(k)}\rVert$ and~\eqref{e.drift} this gives the linear term. For the martingale write~$\nabla=\sum_iv_iv_i'^*$ by singular value decomposition, with~$\sum_i\lVert v_i\rVert\lVert v'_i\rVert$ equal to the nuclear norm; by Minkowski's inequality in~$\iota$,
\begin{equation*}
\Bigl(\sum_\iota\lvert\langle\nabla,B_\iota\rangle\rvert^2\Bigr)^{1/2}\le2\mathsf f^{1.05}h^2\sup_{u,u'}\Bigl(\sum_\iota\lvert u^*B_\iota u'\rvert^2\Bigr)^{1/2}\,,
\end{equation*}
the supremum over unit vectors. For one split, the coefficient~$u^*B'_\iota u'$ is the trace~$\Tr V^{(k_2)}_\iota u_3u_1^*$, where~$u_1\coloneqq G^{(k_1)*}(S\Im g_{s_0})^{1/2}Pu$ and~$u_3\coloneqq G^{(k_3)}(S\Im g_{s_0})^{1/2}P'u'$. By the rank-one bound of~\eqref{e.bracket}, since~$S$ is stochastic,
\begin{equation*}
\sum_\iota\lvert u^*B'_\iota u'\rvert^2\le CM^{-1}\min\Bigl(\lVert u_1\rVert^2\max_y\lVert P_yu_3\rVert^2,\ \max_x\lVert P_xu_1\rVert^2\lVert u_3\rVert^2\Bigr)\,.
\end{equation*}
The site maxima are at most~$5R^{5/2}h$ by~\eqref{e.crude}. The factor of smaller order is bounded in operator norm: at~$\lvert k\rvert=q$ this order is at most~$q/2$, and~\eqref{e.operator} gives~$\lVert u_1\rVert\le R^{1/2}\lVert\Phi_{k_1}\rVert\le C_qR^{1/2}\mathsf f^{0.55}h^2$, or the same for~$u_3$. With jumps and~$\lvert k\rvert>q_*$, the pure splits have a factor of order zero, and the mixed ones have total coefficient~$C_qL^{-10}\le\mathsf f^{-0.45}$. Summing the splits in amplitude,~$\sup_{u,u'}(\sum_\iota\lvert u^*B_\iota u'\rvert^2)^{1/2}\le C_qM^{-1/2}R^3\mathsf f^{0.55}h^3$, and the quadratic variation of~$Y_{\rm m}$ is at most~$(\mathsf fh^2)^{-4}(2\mathsf f^{1.05}h^2)^2C_qM^{-1}R^6\mathsf f^{1.1}h^6$, which is the assertion.
\end{proof}

The column test needs more: its leading forcing must not grow with the order, and at the base order the mixed splits must be small, not only bounded. For~$k_1+k_2+k_3=k$ let
\begin{equation}
\label{e.Iterm}
\Psi(k_1,k_2,k_3)\coloneqq\sum_{x,y,y'}(S\Im g_{s_0})_x(X^+_s)_{xy}S_{yy'}p_{y'}\,\frac{\lvert(x-y)^{k_1}\rvert^2}{\gamma_{\lvert k_1\rvert}^2}\,\frac{\lvert(y-y')^{k_2}\rvert^2}{\gamma_{\lvert k_2\rvert}^2}\,\frac{\lvert(y'-x_0)^{k_3}\rvert^2}{\gamma_{\lvert k_3\rvert}^2}\,.
\end{equation}
Summing first over~$x$, then using~$\sum_y\Im g_{s_0,y}S_{yy'}=(S\Im g_{s_0})_{y'}$ and~$\lvert y-y'\rvert_\infty\le1$ on the support of~$S$,
\begin{equation}
\label{e.Ibound}
\Psi(k_1,k_2,k_3)\le\gamma_{\lvert k_2\rvert}^{-2}w_{k_1}w_{k_3}U(\psi)\,,
\end{equation}
and the same with~$6R^2h^2$ in place of either~$w$. The first leg is paid for by the column bound at~$y$ averaged over a basis, the middle leg by the range of~$S$, and the last leg by the column bound at~$x_0$; only the two pure splits, with one factor~$w_0=24(1+C_{\rm w})\tilde h^2$, are of leading order.

\begin{lemma}[Column test]
\label{l.column}
Let~$\Xi\coloneqq\gamma_{\lvert k\rvert}^2h^2U(\psi)$ and let~$Y$ be the column test divided by its threshold,~$Y\coloneqq\sum_x(S\Im g_{s_0})_xp^{(k)}_x/(h^2U(\psi))$. Then~$(\log\Xi)'\ge\frac34\lvert k\rvert\tilde h^2+h^2$ and, in~\eqref{e.form},
\begin{equation*}
Y_{\rm d}\le C(1+C_{\rm w})^2\tilde h^2+C_qR^{201}\upsilon\mathsf fh^2\,,\qquad d\langle Y_{\rm m}\rangle\le C_qM^{-1}R^{10}\mathsf b\mathsf fh^2\,ds\,.
\end{equation*}
For the continuation this holds if~$C_{\rm d}$, or~$C_{\rm fam}$ for a further family, is larger than a constant depending only on~$I$,~$c_*$,~$C_{\rm w}$ and the order of the family.
\end{lemma}

\begin{proof}
The forcing is the positive bracket of the noise of the displaced column, weighted by~$S\Im g_{s_0}$; by~\eqref{e.bracket} it is controlled by the two-resolvent matrix, and its square root splits over the three factors of~\eqref{e.split}. The pure splits are paid for by the column test and by the Ward bound~\eqref{e.wardweighted} (Step~1). At the base order the mixed splits carry coefficients that grow with the order and must be made small: by cutoffs at multiples of~$h_{\rm d}$ and the decay~\eqref{e.separated} for the continuation (Step~2), and by~\eqref{e.O11} with jumps (Step~3).

The rate follows from~\eqref{e.rates} and~$(\log h^2)'=h^2$. Let~$u^{(k)}\coloneqq G^{(k)}P_{x_0}\psi$. By It\^o's formula the drift of~$\sum_x(S\Im g_{s_0})_xp^{(k)}_x$, apart from the damping, is~$2\Re\langle(S\Im g_{s_0})u^{(k)},\mathcal W^{(k)}\psi\rangle$ plus the forcing~$\sum_x(S\Im g_{s_0})_x\sum_\iota\lVert P_x(GV'_\iota G)^{(k)}\psi\rVert^2$, where~$(GV'_\iota G)^{(k)}$ is formed from~$GV'_\iota G$ as~$G^{(k)}$ from~$G$.

\smallskip

\emph{Step 1.} Forcing. As in the proof of Lemma~\ref{l.fourth},~$\sum_\iota\lVert P_x(GV'_\iota G)^{(k)}\psi\rVert^2\le C\gamma_{\lvert k\rvert}^{-2}\lvert(x-x_0)^k\rvert^2(X^+_sSp)_x$. Expanding~$(x-x_0)^k/\gamma_{\lvert k\rvert}$ along~$x,y,y',x_0$ by~\eqref{e.split} and applying Minkowski's inequality in the measure~$(S\Im g_{s_0})_x(X^+_s)_{xy}S_{yy'}p_{y'}$,
\begin{equation}
\label{e.minkowski}
\Bigl(\sum_x(S\Im g_{s_0})_x\sum_\iota\bigl\lVert P_x(GV'_\iota G)^{(k)}\psi\bigr\rVert^2\Bigr)^{1/2}\le C\sum_{k_1+k_2+k_3=k}c(k_1,k_2,k_3)\,\Psi(k_1,k_2,k_3)^{1/2}\,.
\end{equation}
By~\eqref{e.Ibound}, the two pure splits with~$k_2=0$ contribute at most~$(w_kw_0U(\psi))^{1/2}\le24(1+C_{\rm w})\tilde hh\,U(\psi)^{1/2}$ each. A split with~$k_2\ne0$ has~$\gamma_{\lvert k_2\rvert}^{-1}\le h^{-1}$, and with the bounds~$6R^2h^2$ it contributes at most~$C_qR^2h\,U(\psi)^{1/2}$. With jumps and~$\lvert k\rvert>q_*$, the mixed splits have total coefficient~$C_qL^{-10}$ and contribute at most~$C_qL^{-10}R^2h^2U(\psi)^{1/2}$. In Steps~2 and~3 we show that, at~$\lvert k\rvert=q$, the mixed splits with~$k_2=0$ contribute at most~$\tilde hh\,U(\psi)^{1/2}$ in total. Squaring~\eqref{e.minkowski} and dividing by~$h^2U(\psi)$ then gives the forcing~$C(1+C_{\rm w})^2\tilde h^2$ for large~$L$.

\smallskip

\emph{Step 2.} Mixed splits for the continuation. In this step~$h_{\rm d}$ denotes the length of the family under test. Here~$\tilde h=h$, and~$h_{\rm d}/h$ is at least the constant of the family under test. Let~$c_{\rm cut}\in(0,1)$, to be chosen, and fix a mixed split with~$k_2=0$, so that~$\lvert k_1\rvert,\lvert k_3\rvert\ge1$ and~$\lvert k_1\rvert+\lvert k_3\rvert=q$. Divide the sum~\eqref{e.Iterm} into three parts.
\begin{enumerate}[label=(\alph*)]
\item The part where~$\lvert x-y\rvert_\infty>h_{\rm d}/c_{\rm cut}$ or~$\lvert y'-x_0\rvert_\infty>h_{\rm d}/c_{\rm cut}$. Where~$\lvert x-y\rvert_\infty>h_{\rm d}/c_{\rm cut}$ and the~$i$-th coordinate of~$x-y$ has the largest modulus,~$\lvert(x-y)^{k_1}\rvert/\gamma_{\lvert k_1\rvert}\le c_{\rm cut}^{\lvert k_3\rvert}\lvert(x_i-y_i)^q\rvert/\gamma_q$; hence, this part is at most~$\sum_ic_{\rm cut}^2\Psi(qe_i,0,k_3)\le C(1+C_{\rm w})^2c_{\rm cut}^2h^4U(\psi)$. The part where~$\lvert y'-x_0\rvert_\infty>h_{\rm d}/c_{\rm cut}$ is bounded in the same way, with the roles of the two legs exchanged.
\item The part where~$\lvert x-y\rvert_\infty\le c_{\rm cut}h_{\rm d}$ and~$\lvert y'-x_0\rvert_\infty\le h_{\rm d}/c_{\rm cut}$. Here~$\lvert(x-y)^{k_1}\rvert/\gamma_{\lvert k_1\rvert}\le c_{\rm cut}$, and the part is at most~$c_{\rm cut}^2w_0w_{k_3}U(\psi)\le C(1+C_{\rm w})^2c_{\rm cut}^2h^4U(\psi)$.
\item The remaining part, where~$c_{\rm cut}h_{\rm d}<\lvert x-y\rvert_\infty\le h_{\rm d}/c_{\rm cut}$ and~$\lvert y'-x_0\rvert_\infty\le h_{\rm d}/c_{\rm cut}$. Both multipliers are at most~$c_{\rm cut}^{-q}$ in total, the sum over~$y'$ extends to all sites by positivity, and~$x,y$ lie in the box~$\mathcal A_{x_0}$ of sites within~$2h_{\rm d}/c_{\rm cut}+1$ of~$x_0$, which has side lengths at least~$\min(n,J)$. Partition~$\mathcal A_{x_0}$ into at most~$Cc_{\rm cut}^{-6}$ boxes of side lengths at most~$c_{\rm cut}h_{\rm d}/4$. If~$x\in\Lambda'$ and~$y\in\Lambda''$ satisfy~$\lvert x-y\rvert_\infty>c_{\rm cut}h_{\rm d}$, the distance between the two boxes is at least~$c_{\rm cut}h_{\rm d}/2$. By~\eqref{e.separated}, the bound~$\lVert\one_{\mathcal A_{x_0}}S\Im g_{s_0}\rVert_2\le(C_{\rm w}+1)\lvert\mathcal A_{x_0}\rvert^{1/2}$ from~\eqref{e.empirical}, and~$\lVert Sp\rVert_2\le\lVert p\rVert_2\le\mathsf w^{1/2}\le h_{\rm d}^{1/2}U(\psi)$, the part is at most~$c_{\rm cut}^{-2q}\sum_{\Lambda',\Lambda''}\lVert\one_{\Lambda'}S\Im g_{s_0}\rVert_2\lVert\one_{\Lambda'}X^+_s\one_{\Lambda''}\rVert\lVert\one_{\Lambda''}Sp\rVert_2$, and so at most
\begin{equation*}
Cc_{\rm cut}^{-2q-12}(C_{\rm w}+1)\Bigl(\frac{5h_{\rm d}}{c_{\rm cut}}\Bigr)^{3/2}h^2\Bigl(\frac{2h}{c_{\rm cut}h_{\rm d}}\Bigr)^{200}h_{\rm d}^{1/2}U(\psi)\le C(q,c_{\rm cut},C_{\rm w})\Bigl(\frac{h_{\rm d}}h\Bigr)^{-198}h^4U(\psi)\,.
\end{equation*}
\end{enumerate}
By Lemma~\ref{l.coefficients} the coefficients of the mixed splits sum to at most~$3^q$, so these splits contribute to~\eqref{e.minkowski} at most
\begin{equation*}
3^q\Bigl(C(1+C_{\rm w})c_{\rm cut}+C(q,c_{\rm cut},C_{\rm w})^{1/2}(h_{\rm d}/h)^{-99}\Bigr)h^2U(\psi)^{1/2}\,.
\end{equation*}
We choose~$c_{\rm cut}$ depending only on~$I$,~$c_*$,~$C_{\rm w}$ and~$q$ so that the first term is at most~$\frac12h^2U(\psi)^{1/2}$; the second is at most~$\frac12h^2U(\psi)^{1/2}$ when the constant of the family, a lower bound for~$h_{\rm d}/h$, is larger than a constant depending on the same quantities.

\smallskip

\emph{Step 3.} Mixed splits with jumps. Let~$\lvert k\rvert=q_*$ and~$k_2=0$, with~$\lvert k_1\rvert,\lvert k_3\rvert\ge1$. If~$\tilde h\le hL^{10^{-8}}$, bound the sum over~$x$ in~\eqref{e.Iterm} by~\eqref{e.O11}, and the last leg by~\eqref{e.interpolation} with~$C_{\rm w}=0$; since~$\vartheta_{k_1}+\vartheta_{k_3}=1$,
\begin{equation*}
\Psi(k_1,0,k_3)\le\frac{3^{-2q_*}}{100}(\tilde h^2)^{1-\vartheta_{k_1}}(h^2)^{\vartheta_{k_1}}\cdot12(\tilde h^2)^{1-\vartheta_{k_3}}(h^2)^{\vartheta_{k_3}}U(\psi)=\frac{12\cdot3^{-2q_*}}{100}\,\tilde h^2h^2U(\psi)\,.
\end{equation*}
If~$\tilde h>hL^{10^{-8}}$, the bounds~$6R^2h^2$ give~$\Psi(k_1,0,k_3)\le36R^4L^{-2\cdot10^{-8}}\tilde h^2h^2U(\psi)$, where~$R^4=L^{4\nu_0}$ with~$4\nu_0<2\cdot10^{-8}$. Since the coefficients of the mixed splits sum to at most~$3^{q_*}$, these splits contribute at most~$(3^{q_*}(12\cdot3^{-2q_*}/100)^{1/2}+o(1))\tilde hh\,U(\psi)^{1/2}\le\tilde hh\,U(\psi)^{1/2}$.

\smallskip

\emph{Step 4.} Linear term and martingale. Since~$\lVert(S\Im g_{s_0})u^{(k)}\rVert^2\le R\sum_x(S\Im g_{s_0})_xp^{(k)}_x\le Rh^2U(\psi)$ by the test,~\eqref{e.drift} and~$U(\psi)\ge R^{-1}$ give the linear term. The martingale has the coefficients~$-2\Re\langle(S\Im g_{s_0})u^{(k)},(GV'_\iota G)^{(k)}\psi\rangle$. By~\eqref{e.split}, for one split this is a trace of~$V^{(k_2)}_\iota$ against~$u_3u_1^*$ with~$u_3\coloneqq G^{(k_3)}P_{x_0}\psi$ and~$u_1\coloneqq G^{(k_1)*}(S\Im g_{s_0})u^{(k)}$, and the rank-one bound of~\eqref{e.bracket} with the Cauchy--Schwarz inequality gives at most
\begin{equation*}
CM^{-1}\bigl\lVert p^{(k_3)}\bigr\rVert_2\max_x\lVert P_xu_1\rVert\,\lVert u_1\rVert\le CM^{-1}\cdot5R^2h\mathsf b\cdot5R^{5/2}h^2\cdot28R^{3/2}\mathsf fh^3\cdot U(\psi)\,,
\end{equation*}
by~\eqref{e.crude},~$\upsilon\le\mathsf b$, the bound~$\lVert G^{(k_1)}\rVert\le28R\mathsf fh^2$ of~\eqref{e.Mthree} and~$\lVert(S\Im g_{s_0})u^{(k)}\rVert\le R^{1/2}h\,U(\psi)^{1/2}$. Summing the splits in amplitude and dividing by~$(h^2U(\psi))^2$ gives the assertion.
\end{proof}

\begin{lemma}[Block test]
\label{l.block}
For sites~$x,y$ let~$Y\coloneqq G^{(k)}_{xy}/\mathsf b$, an~$M\times M$ matrix, and~$\Xi\coloneqq\gamma_{\lvert k\rvert}\mathsf b$. Then~$dY=(-(\log\Xi)'Y+D_Y)ds+dY_{\rm m}$ with~$dY_{\rm m}=\sum_\iota B_\iota\,dW_\iota$, where~$(\log\Xi)'\ge(\frac38\lvert k\rvert-\frac14)h^2$ for the continuation and~$(\log\Xi)'\ge0$ with jumps,~$\lVert D_Y\rVert\le C_qR^{200}(\upsilon/\mathsf b)h^2$, and for unit vectors~$u$ at~$x$ and~$u'$ at~$y$
\begin{equation*}
\sum_\iota\lvert u^*B_\iota u'\rvert^2\le C_qM^{-1}R^4h^2\bigl(\upsilon/\mathsf b+\one_{\lvert k\rvert>q_*}L^{-20}\bigr)\,,
\end{equation*}
with the last term only with jumps.
\end{lemma}

\begin{proof}
The test is linear in~$G$, so its drift has no It\^o forcing. The damping rate is~$(\log\gamma_{\lvert k\rvert})'+(\log\mathsf b)'$, with~$(\log\mathsf b)'=-h^2/4$ for the continuation and~$0$ with jumps, and~\eqref{e.rates} gives the bounds. The drift~$D_Y=\mathcal W^{(k)}_{xy}/\mathsf b$ is bounded by~\eqref{e.drift}. By~\eqref{e.split},~$u^*B_\iota u'=-\mathsf b^{-1}\sum c(k_1,k_2,k_3)\Tr V^{(k_2)}_\iota u_3u_1^*$, with~$u_3\coloneqq G^{(k_3)}P_yu'$ and~$u_1\coloneqq G^{(k_1)*}P_xu$. The squared site norms of~$u_3$ are the column weights~$p^{(k_3)}$ at~$(y,u')$, and those of~$u_1$ are the column weights of order~$k_1$ at~$(x,u)$ in the reverse orientation. By the rank-one bound of~\eqref{e.bracket}, the Cauchy--Schwarz inequality and~\eqref{e.crude}, one split contributes at most
\begin{equation*}
CM^{-1}\cdot25R^4h^2\,\upsilon^{2-\vartheta_{k_1}-\vartheta_{k_3}}\mathsf b^{\vartheta_{k_1}+\vartheta_{k_3}}\,.
\end{equation*}
At~$\lvert k\rvert=q$,~$\vartheta_{k_1}+\vartheta_{k_3}\le1$, and~$\upsilon\le\mathsf b$ bounds this by~$CM^{-1}R^4h^2\upsilon\mathsf b$. With jumps and~$\lvert k\rvert>q_*$ the same bound holds for the three pure splits, and the others contribute at most~$CM^{-1}R^4h^2\mathsf b^2$ with total coefficient~$C_qL^{-10}$. Summing in amplitude and dividing by~$\mathsf b^2$ gives the assertion.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{p.persist}]
Each normalized test is damped at the rate~$(\log\Xi)'$ and forced at a rate that, by Lemmas~\ref{l.fourth}--\ref{l.block}, is at most a constant independent of the order times~$\tilde h^2$, plus terms that integrate to~$o(1)$. We first choose the parameters so that the forcing is a small fraction of the damping, then integrate the damped inequality~\eqref{e.form}, bound the martingales on nets, and finally pass from one doubling interval to the next for the Schatten test for the continuation.

\smallskip

\emph{Step 1.} Choices. Let~$C\ge1$ be the largest of the constants of Lemmas~\ref{l.fourth} and~\ref{l.column} that multiply~$\varepsilon_2$,~$(1+C_{\rm w})$ and~$(1+C_{\rm w})^2$ there; it depends only on~$I$ and~$c_*$. Let~$C_{\rm S}\ge1$ be the constant of Lemma~\ref{l.schatten}, which depends also on~$C_{\rm w}$. We choose~$\varepsilon_2$,~$q_*$ and~$C_{\rm d}$, in this order, with
\begin{equation*}
\varepsilon_2\le\frac1{2^{10}C}\,,\qquad q_*\ge\max\bigl(2^6C(1+C_{\rm w})^2,\,2^{40}C_{\rm S}q_{\rm pol}\bigr)\,,\qquad C_{\rm d}\ge\max\bigl((2^{10}C(1+C_{\rm w}))^{5/2},100\bigr)\,,
\end{equation*}
with~$C_{\rm d}$, and~$C_{\rm fam}$ for a further family, also larger than the constant of Lemma~\ref{l.column} for the order of the family, and~$\varepsilon_2$ smaller than the constant of Section~\ref{ss.M4.inputs}. These choices satisfy, for every tested multi-index~$k$ and large~$L$,
\begin{equation}
\label{e.margin}
\frac{C(\varepsilon_2+(1+C_{\rm w})C_{\rm d}^{-2/5})}{3/8}\le\frac1{16}\,,\qquad\frac{C(1+C_{\rm w})^2}{3\lvert k\rvert/4}\le\frac1{16}\,,\qquad\frac{C_{\rm S}q_{\rm pol}}{3\lvert k\rvert/4}+2^{-3\lvert k\rvert/2}\le10^{-4}\cdot16^{-6}\,,
\end{equation}
since~$\lvert k\rvert\ge q_*$ and~$h_{\rm d}/h\ge C_{\rm d}$. Let~$c_{\rm f}\coloneqq\frac1{16}$ for the fourth-power and column tests,~$c_{\rm f}\coloneqq10^{-4}\cdot16^{-6}$ for the Schatten test and~$c_{\rm f}\coloneqq0$ for the block test. By Lemmas~\ref{l.fourth}--\ref{l.block}, the drift of every normalized test satisfies~$Y_{\rm d}\le c_{\rm f}(\log\Xi)'+(Y_{\rm d}-c_{\rm f}(\log\Xi)')_+$, and the last term is at most the sum of the terms of the lemmas with a factor~$R^{155}\upsilon^{1/2}$,~$C_qR^{201}\upsilon\mathsf f^{1.05}$,~$C_qR^{201}\upsilon\mathsf f$ or~$C_qR^{200}\upsilon/\mathsf b$ in front of~$h^2$.

\smallskip

\emph{Step 2.} Integration with damping. Let~$Y$ be a normalized test with normalization~$\Xi$, and~$s_1\le s'\le s_{\rm ex}$. Between the inserted corrections~\eqref{e.form} reads~$d(\Xi Y)=\Xi Y_{\rm d}\,ds+\Xi\,dY_{\rm m}$, with~$\Xi$ nondecreasing and known at~$s_{\rm in}$. Integrating, adding the jumps at the corrections, each multiplied by a ratio~$\Xi_s/\Xi_{s'}\le1$, and using~$\int_{s_1}^{s'}(\Xi_s/\Xi_{s'})(\log\Xi)'_s\,ds=1-\Xi_{s_1}/\Xi_{s'}$ and, by integration by parts,~$\lvert\int_{s_1}^{s'}(\Xi_s/\Xi_{s'})\,dY_{{\rm m},s}\rvert\le2\sup_{s_1\le s\le s'}\lvert Y_{{\rm m},s}-Y_{{\rm m},s_1}\rvert$, we obtain
\begin{equation}
\label{e.comparison}
Y_{s'}\le\frac{\Xi_{s_1}}{\Xi_{s'}}Y_{s_1}+c_{\rm f}\Bigl(1-\frac{\Xi_{s_1}}{\Xi_{s'}}\Bigr)+\int_{s_1}^{s'}\bigl(Y_{\rm d}-c_{\rm f}(\log\Xi)'\bigr)_+\,ds+2\sup_{s_1\le s\le s'}\lvert Y_{{\rm m},s}-Y_{{\rm m},s_1}\rvert+\sum\lvert\Delta Y\rvert\,,
\end{equation}
where the last sum runs over the absolute jumps of~$Y$ at the inserted corrections in~$(s_1,s']$, and is absent for the continuation. For the Schatten test this holds by the integrated form of~\eqref{e.schattenito}. For the block test the same computation applies to the matrix~$Y$: it gives~\eqref{e.comparison} for~$\lVert Y_{s'}\rVert$, with the norms of the matrix jumps, and with the norm of the matrix integral~$\int_{s_1}^{s'}(\Xi_s/\Xi_{s'})\,dY_{{\rm m},s}$ in place of the martingale term, which integration by parts bounds by~$2\sup_{s_1\le s\le s'}\lVert Y_{{\rm m},s}-Y_{{\rm m},s_1}\rVert$.

\smallskip

\emph{Step 3.} Integrated drifts and variances. For the continuation, the bounds~$h\le n$,~$h\ge J/2$ and~$\log n\le R$ before~$s_{\rm ex}$ give~$\int_{s_{\rm in}}^{s_{\rm ex}}h^2\,ds=2\log\bigl(h(s_{\rm ex})/h(s_{\rm in})\bigr)\le2R$. Moreover,~$h_{\rm d}\le C_{\rm d}J^{10^{-8}}h$ gives~$\upsilon\le R^2C_{\rm d}^{1/2}J^{10^{-8}/2}h^{-1/2}$, so that, for large~$J$,
\begin{equation*}
\upsilon^{1/2}\le J^{-0.2}\,,\qquad\upsilon\mathsf f^{1.05}+\mathsf b\mathsf f\le J^{-0.4}\,,\qquad\upsilon/\mathsf b\le J^{-0.00009}\,,\qquad\mathsf f^{-0.8}\le J^{-0.00007}\,.
\end{equation*}
With jumps,~$\int h^2\,ds\le C_{\rm cor}\log L$ by~\ref{i.P2},~$\upsilon^{1/2}=L^{-0.02}$,~$\upsilon\mathsf f^{1.05}\le L^{-0.03}$,~$\mathsf b\mathsf f\le L^{-0.0099}$,~$\upsilon/\mathsf b=L^{-0.03}$ and~$\mathsf f^{-0.8}=L^{-0.00008}$. Since~$R=L^{\nu_0}$ with~$\nu_0\le10^{-16}$, Lemmas~\ref{l.fourth}--\ref{l.block} give, for large~$L$ in either system,
\begin{equation}
\label{e.integrated}
\int_{s_{\rm in}}^{s_{\rm ex}}\bigl(Y_{\rm d}-c_{\rm f}(\log\Xi)'\bigr)_+\,ds\le L^{-0.00001}\,,\qquad\langle Y_{\rm m}\rangle_{s_{\rm ex}}\le M^{-1}L^{-0.00006}\,,
\end{equation}
for every scalar martingale of the four lemmas, including~$\Re(u^*Y_{\rm m}u')$ for the block test. Both bounds hold surely, because the integrands, taken at left limits, are set to zero after~$s_{\rm ex}$, outside the doubling interval of the boxes of a Schatten test for the continuation, and from the first correction after which~$k$ is not tested;~\eqref{e.comparison} is used only within these windows.

\smallskip

\emph{Step 4.} Nets and probability. For each site~$x_0$ fix at~$s_{\rm in}$ a~$\frac1{10}$-net of the unit sphere of~$\C^M$ at~$x_0$, with at most~$21^{2M}$ points. For the column tests in both systems and for the fourth-power test for the continuation, the test vectors are~$\psi=(\Im(G_{s_0})_{x_0x_0})^{-1/2}u$, rescaled to unit length, with~$u$ in the net. Since~$U(\psi)=\lVert(\Im(G_{s_0})_{x_0x_0})^{1/2}\psi\rVert^2$, the quantities~$(\sum_x(S\Im g_{s_0})_xp^{(k)}_x/(h^2U(\psi)))^{1/2}$ and, for the continuation,~$(\sum_xp_x^2/\mathsf w)^{1/4}$ are seminorms in~$u$ divided by~$\lVert u\rVert$. For the fourth-power test with jumps, whose threshold does not contain~$U(\psi)$, the test vectors are the points~$\psi$ of the net, and~$(\sum_xp_x^2/\mathsf w)^{1/4}$ is a seminorm in~$\psi$. A seminorm on~$\C^M$ is at most~$\frac{10}9$ times its maximum over the net. For the block test take the nets at both ends: for every~$M\times M$ matrix~$Z$,~$\lVert Z\rVert\le\frac54\max\Re(u^*Zu')$ over the pairs of points~$u,u'$ of the two nets. By Doob's maximal inequality applied to its exponential martingales, a continuous real martingale that vanishes at~$s_{\rm in}$ and has quadratic variation at most~$v$ up to~$s_{\rm ex}$ exceeds~$L^{-0.000005}$ in absolute value with probability at most~$2\exp(-L^{-0.00001}/(2v))$. With~\eqref{e.integrated}, each scalar martingale exceeds~$L^{-0.000005}$ with probability at most~$2\exp(-ML^{0.00005}/2)$. The scalar martingales are indexed by the sites, orientations, tested multi-indices, net points or pairs of net points, boxes and doubling intervals. For the continuation there are at most~$(n+M)^C21^{4M}\le e^{CR}$ of them, and with jumps at most~$L^C21^{4M}\le L^Ce^{13M}$, with~$C$ depending on~$C_{\rm cor}$ and~$q_{\rm pol}$, since~$M\lvert\Lambda\rvert\le L^{10^{-5}q_{\rm pol}}$. Since~$M\ge1$, the probability that one of them exceeds~$L^{-0.000005}$ is at most~$\exp(-L^{0.00004})$ for large~$L$, conditionally on the information at~$s_{\rm in}$. On the complementary event, by~\eqref{e.comparison} with~$s_1=s_{\rm in}$ and~\ref{i.P3}, every normalized fourth-power and column test at a net point satisfies, at every~$s'\le s_{\rm ex}$,
\begin{equation*}
Y_{s'}\le\frac18+\frac1{16}+L^{-0.00001}+2L^{-0.000005}+\frac18\le\frac38\,,
\end{equation*}
and the block test satisfies~$\lVert Y_{s'}\rVert\le\frac18+L^{-0.00001}+\frac54\cdot2L^{-0.000005}+\frac18\le\frac38$. Passing from the nets to all unit vectors multiplies these bounds by~$(10/9)^4$ for the fourth-power test and~$(10/9)^2$ for the column test, and~$(10/9)^4\cdot\frac38\le\frac34$. With jumps the Schatten test is global, and~\eqref{e.comparison} gives~$Y_{s'}\le\frac1{64}+\frac1{16}+o(1)+\frac18\le\frac14$, so its norm is at most half its threshold.

\smallskip

\emph{Step 5.} The Schatten test for the continuation. On one doubling interval, from~$h_0$ to~$2h_0$, assume that at its start every box~$\Lambda'\in\mathcal K(h_0)$ has both restricted norms at most~$\frac12\mathsf fh^2$, that is~$Y\le\frac14$; for the first interval this is the hypothesis at~$s_{\rm in}$. By~\eqref{e.comparison} and~\eqref{e.margin}, during the interval~$Y\le\frac14+10^{-4}+o(1)\le\frac9{16}$, so the norm is at most~$\frac34\mathsf fh^2$. If the interval is complete,~$\int h^2\,ds=2\log2$ over it, so~$\Xi_{s_1}/\Xi_{s'}\le\exp(-\frac34\lvert k\rvert\cdot2\log2)=2^{-3\lvert k\rvert/2}$ at its end, and~\eqref{e.comparison} with~\eqref{e.margin} gives~$Y\le2\cdot10^{-4}\cdot16^{-6}+o(1)$ there. A box of~$\mathcal K(2h_0)$ has side length~$\min(n,\lceil16h_0^4\rceil)\le16\min(n,\lceil h_0^4\rceil)$, so it is the union of at most~$16^3$ disjoint boxes, each contained in a box of~$\mathcal K(h_0)$. By the triangle inequality for~$\lVert\cdot\rVert_{2q_{\rm pol}}$ its restricted norms are at most
\begin{equation*}
16^3\bigl(2\cdot10^{-4}\cdot16^{-6}+o(1)\bigr)^{1/2}\mathsf fh^2\le\frac12\mathsf fh^2\,,
\end{equation*}
which is the assumption for the next interval. A last interval shortened by~$s_{\rm fin}$ or~$s_{\rm ex}$ needs no new boxes.
\end{proof}
\section{Gaussian minors}
\label{s.M5}

We study the imaginary part of a compression of the resolvent. Fix~$C_z<\infty$ and a scalar spectral parameter~$z$ with~$\Im z>0$ and~$\lvert z\rvert\le C_z$. Let~$H'$ be Hermitian on a finite set of sites with~$M$ orbitals at each site. For a set~$\Omega$ of these sites, let
\begin{equation}
\label{e.M5.resolvent}
\mathcal Y\coloneqq(H'-z\Id)^{-1}\,,\qquad Y\coloneqq\mathcal Y_{\Omega\Omega}\,,\qquad \mathcal K\coloneqq Y^{-1}\,,\qquad \Gamma\coloneqq-\Im\mathcal K\,.
\end{equation}
Here~$\Im Z\coloneqq(Z-Z^*)/(2\ii)$ for a square matrix~$Z$. Since~$\Im\mathcal Y=(\Im z)\mathcal Y^*\mathcal Y\succ0$, the compression~$Y$ is invertible. We will pass from a lower bound for several eigenvalues of~$\Im Y$ to a lower bound in every direction at one prescribed site. The estimates must be uniform as~$\Im z$ tends to zero.

\smallskip

Throughout this section, we fix the conductances~$\mathbf c$ and use no property of them other than~\ref{a.C3}. We take probabilities and expectations conditionally on~$\mathbf c$. Prescribed data, including~$z$, may depend on~$\mathbf c$ and are fixed before sampling the Gaussian entries. For a cube~$\Lambda$ and a prescribed time~$s\in[\frac12,1]$ we take~$H'=H^\Lambda_s$, with the convention of Section~\ref{s.principal} for bonds leaving the cube. At~$s=1$,~$\mathcal Y=G_1(z)$ of~\eqref{e.shifted}. At earlier times the shift in~\eqref{e.M5.resolvent} is still scalar. By~\ref{a.H} and~\eqref{e.variance-c}, the variance on each internal bond is at least~$c_*/(2M)$ and the variance in each diagonal block is at least~$1/(4M)$.

\smallskip

We will also delete sets of sites, keeping the entries on the remaining sites unchanged. We therefore give the determinant estimates on a finite graph of bounded degree. The entries of~$H'$ on and above the diagonal are independent centered Gaussians, real on the diagonal and circular complex above it. The blocks on the sites and edges are full, with a common variance in each block between~$c_{\rm g}/M$ and~$C_{\rm g}/M$, where~$0<c_{\rm g}\le C_{\rm g}<\infty$. The remaining blocks vanish. For the walk matrix~$S$ on a cube this includes the variances~$sS_{xy}/M$ at sites~$x,y$ for every fixed multiplier~$s\in[\frac12,2]$. The law is invariant under separate unitary changes of basis at the sites, since each diagonal block has density proportional to an exponential of a negative multiple of the trace of its square, and each bond block has a density depending only on its Hilbert--Schmidt norm. The constants~$C,c>0$ may change from line to line and depend only on the variance bounds, the degree bound and~$C_z$, unless otherwise indicated. We take~$M$ sufficiently large.

\subsection{Estimates on sets of sites}
\label{ss.M5.estimates}

Let~$k_\Omega\coloneqq M\lvert\Omega\rvert$. In~\eqref{e.M5.resolvent} we retain all~$k_\Omega$ orbitals. For all sets of orbitals~$\mathcal I,\mathcal J$ we write~$Z_{\mathcal I,\mathcal J}$ for the submatrix with these rows and columns, and~$P_{\mathcal I}$ for the orthogonal projection onto the indicated coordinates. A dot in one index keeps all the corresponding rows or columns, and a site index keeps all orbitals at that site. The \emph{orbital graph} of~$\Omega$ joins two distinct orbitals if they are at the same site or at neighboring sites in~$\Omega$. We order the eigenvalues~$\lambda_j$ of Hermitian matrices and the singular values~$s_j$ of arbitrary matrices decreasingly, counting multiplicity. For a matrix~$Z$, possibly rectangular, let
\begin{equation*}
\varsigma(Z)\coloneqq\prod_j\max(1,s_j(Z))\,.
\end{equation*}
The product bounds the modulus of every minor of~$Z$ by the exterior power formula in the proof of Proposition~\ref{p.products}. In Proposition~\ref{p.M5.minors} we allow a constant factor per orbital. Integrating just the real diagonal entries at scale~$M^{-1/2}$ by~\eqref{e.M5.fresh} would instead give a power of~$M$ per orbital. The resulting loss of order~$M\log M$ in the exponent on a fixed cube would exceed the gain of order~$M$ in~\eqref{e.M5.site} below.

\begin{proposition}[Gaussian minors]
\label{p.M5.minors}
For every prescribed set~$\Omega$ of sites on the graph,
\begin{equation}
\label{e.M5.moments}
\E\bigl[\varsigma(Y)^{1/8}+\varsigma(\mathcal K)^{1/8}\bigr]\le 2\exp(Ck_\Omega)\,.
\end{equation}
Let~$1\le k\le k_\Omega$. If every two sets of~$k$ orbitals in~$\Omega$ are joined by~$k$ vertex-disjoint paths in its orbital graph, then for every two prescribed such sets~$\mathcal I,\mathcal I'$,
\begin{equation}
\label{e.M5.ratio}
\E\biggl[\biggl(\frac{\det(\Im Y)_{\mathcal I'\mathcal I'}}{\det(\Im Y)_{\mathcal I\mathcal I}}\biggr)^{1/64}\biggr]\le\exp(Ck_\Omega)\,.
\end{equation}
\end{proposition}

Estimate~\eqref{e.M5.moments} bounds the large singular values even when some sites have been removed. With~\eqref{e.M5.ratio} we can transfer a lower bound for a principal minor from one set of orbitals to another. When paths are available only from a prescribed set, we will use Proposition~\ref{p.M5.prescribed} below.

\smallskip

In a cube~$\Lambda\subset\Z^3$, a \emph{local region} for~$x\in\Lambda$ is a union~$\Omega\subset\Lambda$ of a chain of one or more cubes of side length at least four. Consecutive cubes overlap on a set containing a cube of side length three, and~$\Omega$ contains all sites~$y\in\Lambda$ with~$\lvert x-y\rvert_1\le2$. For~$b_0\ge1$ let
\begin{equation}
\label{e.M5.count}
\mathcal E_\Omega(b_0)\coloneqq\bigl\{\lambda_{3M}\bigl((\Im\mathcal Y)_{\Omega\Omega}\bigr)\ge e^{-b_0}\bigr\}\,.
\end{equation}
By interlacing it suffices to have the count on a single compression to a possibly random subset of~$\Omega$. Separate counts on the diagonal blocks would not suffice, since a block matrix with every block equal to~$\Id_M$ has rank~$M$.

\begin{proposition}[From a count to all directions]
\label{p.M5.directions}
\label{t.G.directions}
Let~$H'$ have the above Gaussian law on the nearest-neighbor graph of~$\Lambda$, and let~$\Omega_x$ be a prescribed local region for~$x$. For every~$b\ge b_0\ge1$,
\begin{equation}
\label{e.M5.site}
\P\Bigl[\mathcal E_{\Omega_x}(b_0)\cap\bigl\{\max\bigl(\lVert\mathcal Y_{xx}\rVert,\lVert((\Im\mathcal Y)_{xx})^{-1}\rVert\bigr)>e^{500b}\bigr\}\Bigr]\le\exp(Ck_{\Omega_x}-Mb/8)\,.
\end{equation}
For two distinct sites~$x,y$ with prescribed local regions~$\Omega_x,\Omega_y$,
\begin{equation}
\label{e.M5.pair}
\P\bigl[\mathcal E_{\Omega_x}(b_0)\cap\mathcal E_{\Omega_y}(b_0)\cap\{\lVert\mathcal Y_{xy}\rVert>e^{500b}\}\bigr]\le\exp\bigl(C(k_{\Omega_x}+k_{\Omega_y})-Mb/8\bigr)\,.
\end{equation}
\end{proposition}

We estimate the probability of the intersection because conditioning on~\eqref{e.M5.count} may change the Gaussian law. For a prescribed finite list of regions or pairs of regions we sum the right sides over the list. When~$\lvert\Omega_x\rvert$ and~$b_0$ are bounded, for every prescribed~$D>0$ we can take~$b$ independent of~$M$ so that the right side of~\eqref{e.M5.site} is at most~$e^{-DM}$. This is the bound needed at short lengths in Proposition~\ref{p.short}.

\subsection{Products of eigenvalues and disjoint paths}
\label{ss.M5.products}

For~$\Omega$ fixed, let~$\mathscr F_\Omega$ be the~$\sigma$-field generated by the exterior matrix and the blocks joining~$\Omega$ to its exterior. Let~$\partial^+\Omega$ consist of the exterior sites adjacent to~$\Omega$, let~$\mathcal W\coloneqq H'_{\partial^+\Omega,\Omega}$, and let~$\mathcal Y^{(\Omega)}$ be the resolvent at~$z$ of the matrix with~$\Omega$ deleted. Schur complementation gives
\begin{equation}
\label{e.M5.schur}
\mathcal K=H'_{\Omega\Omega}-z\Id-\mathcal W^*\mathcal Y^{(\Omega)}_{\partial^+\Omega,\partial^+\Omega}\mathcal W\,.
\end{equation}
In particular,~$\Gamma$ is determined by~$\mathscr F_\Omega$, whereas~$H'_{\Omega\Omega}$ is independent of~$\mathscr F_\Omega$. Taking imaginary parts in~\eqref{e.M5.schur} and using the identity for the imaginary part of an inverse, we obtain
\begin{equation}
\label{e.M5.imaginary}
\Gamma\succeq(\Im z)\Id\,,\qquad \Im Y=Y^*\Gamma Y=Y\Gamma Y^*\,.
\end{equation}

\begin{proposition}[Products of imaginary parts]
\label{p.products}
If~$\Im Z\succeq0$, then~$\varsigma(\Im Z)\le\varsigma(Z)$. For every~$1\le k\le k_\Omega$,
\begin{equation}
\label{e.products}
\prod_{j=1}^k\lambda_j(\Im Y)\le\varsigma(Y)^2\prod_{j=1}^k\lambda_j(\Gamma)\,.
\end{equation}
\end{proposition}

\begin{proof}
The singular value decomposition gives~$\lVert\bigwedge^k Z\rVert=\prod_{j=1}^k s_j(Z)$. The maximum over~$k$, including the value one for~$k=0$, is~$\varsigma(Z)$. Taking the exterior power of~\eqref{e.M5.imaginary} and using submultiplicativity gives~\eqref{e.products}.

\smallskip

Let~$\Upsilon$ be an isometry onto the spectral subspace of~$\Im Z$ for eigenvalues above one. If this subspace is zero the first assertion follows from~$\varsigma(Z)\ge1$. Otherwise let~$\Phi\coloneqq\Upsilon^*(\Im Z)\Upsilon$. Factoring~$\Phi^{1/2}$ out on both sides of the compression gives
\begin{equation*}
\lvert\det(\Upsilon^*Z\Upsilon)\rvert=\det\Phi\,\bigl\lvert\det\bigl(\Phi^{-1/2}\Upsilon^*\tfrac12(Z+Z^*)\Upsilon\Phi^{-1/2}+\ii\Id\bigr)\bigr\rvert\ge\det\Phi=\varsigma(\Im Z)\,.
\end{equation*}
Indeed, each eigenvalue of the matrix inside the last determinant has imaginary part one. The exterior power of order equal to the number of columns of~$\Upsilon$ bounds the left side by~$\varsigma(Z)$.
\end{proof}

We apply the first assertion to~$Y$ and to~$-\mathcal K$, obtaining
\begin{equation}
\label{e.M5.positive}
\varsigma(\Im Y)\le\varsigma(Y)\,,\qquad \varsigma(\Gamma)\le\varsigma(\mathcal K)\,.
\end{equation}
Thus a lower bound on the product on the left of~\eqref{e.products} gives information on several eigenvalues of the exterior data. Indeed, for every pair of integers~$q,k$ with~$1\le q\le k\le k_\Omega$,
\begin{equation}
\label{e.M5.exterior}
\prod_{j=1}^k\lambda_j(\Im Y)\le\varsigma(Y)^2\varsigma(\mathcal K)\lambda_q(\Gamma)^{k-q+1}\,.
\end{equation}
Here the product of the first~$q-1$ eigenvalues of~$\Gamma$ is at most~$\varsigma(\Gamma)$, and each subsequent eigenvalue is at most~$\lambda_q(\Gamma)$.

\smallskip

We will need paths from a prescribed set of orbitals to distinct elements of a possibly larger set. In testing for separation we allow deletion of the end vertices as well. Two vertices are connected if they are equal or joined by a path.

\begin{proposition}[Vertex-disjoint paths]
\label{p.paths}
Let~$\mathcal V$ and~$\mathcal V'$ be sets of vertices of a finite graph, with~$\lvert\mathcal V\rvert=k\le\lvert\mathcal V'\rvert$. Suppose that after every deletion of fewer than~$k$ vertices some remaining vertex of~$\mathcal V$ is connected to a remaining vertex of~$\mathcal V'$. Then there are~$k$ vertex-disjoint paths from~$\mathcal V$ to distinct vertices of~$\mathcal V'$, with paths of length zero at the vertices of~$\mathcal V\cap\mathcal V'$.
\end{proposition}

\begin{proof}
A~$\mathcal V$--$\mathcal V'$ path meets~$\mathcal V$ only in its first vertex and~$\mathcal V'$ only in its last, and a vertex of~$\mathcal V\cap\mathcal V'$ is such a path of length zero. Every connection from~$\mathcal V$ to~$\mathcal V'$ contains such a path. By the hypothesis, every set of vertices meeting all~$\mathcal V$--$\mathcal V'$ paths has at least~$k$ elements. Menger's theorem~\cite[p.~112]{Goering2002} gives~$k$ disjoint~$\mathcal V$--$\mathcal V'$ paths. They start at the~$k$ vertices of~$\mathcal V$, and those starting in~$\mathcal V'$ have length zero.
\end{proof}

\subsection{Fresh diagonal entries}
\label{ss.M5.diagonal}

In the proof of Proposition~\ref{p.count} we have to compare a minor before and after a small imaginary shift on some of the diagonal entries. For this purpose we can integrate one diagonal entry at a time~\cite{GrafVaghi2007,BellissardHislopStolz2007}. We also use the resulting estimate on a small set of orbitals chosen before the last Gaussian increments in Section~\ref{s.M9}.

\begin{proposition}[Fresh diagonal noise]
\label{p.multiaffine}
\label{p.G.shift}
Conditionally on given information, let~$\mathbf x=(x_1,\ldots,x_k)$ consist of independent real Gaussians of arbitrary means and standard deviations at least~$\sigma_{\rm g}>0$. Let~$p\not\equiv0$ be a complex polynomial affine in each variable separately, with coefficients fixed by this information. Let~$\one$ be the vector of ones. For every~$a\in(0,1)$ and~$v\ge0$, the conditional expectation satisfies
\begin{equation}
\label{e.multiaffine}
\E\Bigl\lvert\frac{p(\mathbf x-\ii v\one)}{p(\mathbf x)}\Bigr\rvert^a\le\bigl(1+C_a(v/\sigma_{\rm g})^a\bigr)^k\,.
\end{equation}
If~$Y^{-1}=\diag(\mathbf x)+\Psi$, with~$\Psi$ fixed by the same information and~$\Im\Psi\preceq0$, then the conditional expectation satisfies
\begin{equation}
\label{e.M5.fresh}
\E\,\varsigma(Y)^{1/2}\le\bigl(1+C\sigma_{\rm g}^{-1/2}\bigr)^k\,.
\end{equation}
\end{proposition}

\begin{proof}
For a subset~$\mathcal A$ of~$\{1,\ldots,k\}$ write~$\partial_{\mathcal A}$ for differentiation once in each variable indexed by~$\mathcal A$. Multiaffinity gives
\begin{equation*}
p(\mathbf x-\ii v\one)=\sum_{\mathcal A\subset\{1,\ldots,k\}}(-\ii v)^{\lvert\mathcal A\rvert}\partial_{\mathcal A}p(\mathbf x)\,.
\end{equation*}
We may omit terms with~$\partial_{\mathcal A}p\equiv0$. For every~$j\in\mathcal A$, the numerator~$\partial_{\mathcal A}p$ is constant in~$x_j$ and the denominator~$p$ is affine with slope~$\partial_jp$. A nonzero polynomial vanishes on a null set by successive one-variable evaluation, so this slope is nonzero for almost every choice of the other variables. With the other variables fixed, for every~$w\in\C$ we have
\begin{equation*}
\E\,\lvert x_j-w\rvert^{-a}\le\sigma_{\rm g}^{-a}+\frac{C}{\sigma_{\rm g}}\int_0^{\sigma_{\rm g}}u^{-a}\,du\le C_a\sigma_{\rm g}^{-a}\,.
\end{equation*}
Indeed, we use the density bound within distance~$\sigma_{\rm g}$ of~$\Re w$ and the first term outside. Taking~$w$ to be the root of this affine function of~$x_j$ thus replaces the denominator by~$\partial_jp$ with a factor~$C_a\sigma_{\rm g}^{-a}$. Repeating in the other variables of~$\mathcal A$ gives
\begin{equation*}
\E\Bigl\lvert\frac{\partial_{\mathcal A}p(\mathbf x)}{p(\mathbf x)}\Bigr\rvert^a\le(C_a\sigma_{\rm g}^{-a})^{\lvert\mathcal A\rvert}\,.
\end{equation*}
Subadditivity of the power~$a$ and the binomial formula yield~\eqref{e.multiaffine}.

\smallskip

For the second assertion take~$p(\mathbf x)=\det(\diag(\mathbf x)+\Psi)$, whose full product of diagonal variables has coefficient one. We have~$\Im Y=-Y^*(\Im\Psi)Y\succeq0$ almost surely. For every matrix~$Y$ with this sign,
\begin{equation}
\label{e.M5.shift}
\varsigma(Y)^2\le\det(\Id+Y^*Y)\le\lvert\det(\Id-\ii Y)\rvert^2\,,
\end{equation}
since~$(\Id-\ii Y)^*(\Id-\ii Y)=\Id+Y^*Y+2\Im Y$. Since~$\det(\Id-\ii Y)=p(\mathbf x-\ii\one)/p(\mathbf x)$, we conclude by~\eqref{e.multiaffine} with~$v=1$ and~$a=\frac12$.
\end{proof}

For the compression of a scalar resolvent to the selected coordinates, Schur complementation gives precisely the form in~\eqref{e.M5.fresh} when all the other entries have been fixed. A complementary minor of the matrix being inverted is also multiaffine in the selected diagonal entries. The estimate~\eqref{e.multiaffine} needs no sign for this polynomial. If it vanishes identically after conditioning, it also vanishes after the shift. Both statements apply to a random choice of coordinates made with the conditioning information, provided the indicated conditional Gaussian law holds.

\subsection{Polynomials of Gaussian entries}
\label{ss.M5.polynomials}

When we keep whole sites, we group the Gaussian variables by the row in which they occur on or above the diagonal. Although the number of entries in a row grows with~$M$, each group enters a determinant through just one row and one column. The following estimate depends only on the number of groups.

\begin{lemma}
\label{l.M5.groups}
Let~$p$ be a nonzero complex polynomial of~$q$ independent groups of independent standard real Gaussians, of total degree at most two in each group. For every~$0<a<2/5$,
\begin{equation}
\label{e.M5.groups}
\E\lvert p\rvert^{-a}\le C_a^q\lVert p\rVert_{L^2}^{-a}\,,\qquad \log\lVert p\rVert_{L^2}-C_a q\le\E\log\lvert p\rvert\le\log\lVert p\rVert_{L^2}\,.
\end{equation}
\end{lemma}

\begin{proof}
We first bound the probability that a quadratic polynomial of one group is small. We then pass to several groups by a convexity argument which retains the squared norms of all the coefficients.

\smallskip

\emph{Step 1.} Let~$p_{\rm r}$ be the real or imaginary part of~$p$ of larger~$L^2$ norm, at least~$\lVert p\rVert_{L^2}/\sqrt2$. It has degree at most two and the Gaussian measure is log-concave, so the Carbery--Wright inequality~\cite[Theorem~8]{CarberyWright2001} gives~$\P[\lvert p_{\rm r}\rvert\le\varepsilon\lVert p_{\rm r}\rVert_{L^2}]\le C\varepsilon^{1/2}$ for~$\varepsilon>0$, with an absolute constant~$C$. Integrating this probability against~$a\varepsilon^{-1-a}\,d\varepsilon$ near zero gives the first estimate of~\eqref{e.M5.groups} for one group.

\smallskip

\emph{Step 2.} Expand in an orthonormal polynomial basis of the first group and let~$p_j$ be the nonzero coefficient polynomials of the remaining groups. Integration in the first group gives the bound~$C_a(\sum_j\lvert p_j\rvert^2)^{-a/2}$ for the conditional inverse moment. By orthogonality the weights~$\lVert p_j\rVert_{L^2}^2/\lVert p\rVert_{L^2}^2$ sum to one. Convexity of~$u\mapsto u^{-a/2}$ gives
\begin{equation*}
\biggl(\sum_j\lvert p_j\rvert^2\biggr)^{-a/2}\le\lVert p\rVert_{L^2}^{-a}\sum_j\frac{\lVert p_j\rVert_{L^2}^2}{\lVert p\rVert_{L^2}^2}\Bigl\lvert\frac{p_j}{\lVert p_j\rVert_{L^2}}\Bigr\rvert^{-a}\,.
\end{equation*}
The induction hypothesis applies to each normalized coefficient, and gives the inverse moment with one factor~$C_a$ per group. Jensen's inequality applied to~$\lvert p\rvert^{-a}$ and~$\lvert p\rvert^2$ gives the logarithmic estimates.
\end{proof}

We next show how the number of permutations in the determinant compensates for the variance of order~$M^{-1}$ of a single entry. Call a bijection from the columns of a minor to its rows \emph{allowed} if each column is sent to a row at its own site or at a neighboring site. Let~$\E_\Omega$ denote expectation conditional on~$\mathscr F_\Omega$, and let~$\lVert\cdot\rVert_{L^2_\Omega}$ be the corresponding~$L^2$ norm.

\begin{lemma}[Linear combinations of minors]
\label{l.M5.polynomial}
Let~$p$ be a linear combination of minors of order~$k$ of~$\mathcal K$, with coefficients determined by~$\mathscr F_\Omega$. Suppose that, after collecting identical minors, one minor admitting an allowed bijection has coefficient of modulus at least~$e^{-C_0k_\Omega}$. Then, with~$C$ depending also on~$C_0$,
\begin{equation}
\label{e.M5.polynomial}
\lVert p\rVert_{L^2_\Omega}\ge e^{-Ck_\Omega}\,,\qquad \E_\Omega\lvert p\rvert^{-1/4}\le e^{Ck_\Omega}\,.
\end{equation}
\end{lemma}

\begin{proof}
Under the conditioning on~$\mathscr F_\Omega$, only~$H'_{\Omega\Omega}$ in~\eqref{e.M5.schur} is random. Order its orbitals and group each real diagonal variable with the real and imaginary parts of the Gaussian entries strictly above the diagonal in its row. In terms of the underlying independent standard real Gaussians, each group affects only one row and one column of~$\mathcal K$. Thus~$p$ has degree at most two in each of~$k_\Omega$ groups. By Lemma~\ref{l.M5.groups} with~$a=\frac14$, it suffices to prove the first bound of~\eqref{e.M5.polynomial}.

\smallskip

Consider the homogeneous part of degree~$k$ in the entries of the full blocks, treating the two conjugate entries of each off-diagonal pair as distinct formal variables. Every monomial of this degree specifies its ordered entries and hence the row set, the column set and the bijection. Its coefficient cannot cancel against that of another minor or another permutation. For the minor in the hypothesis, let~$k_x$ count its rows at site~$x$. We may permute the rows at each site among the columns sent to that site by the given bijection, since the corresponding blocks are full. We obtain distinct monomials with the same coefficient modulus, numbering at least
\begin{equation}
\label{e.M5.factorials}
\prod_{x\in\Omega}k_x!\ge M^k\exp\biggl(-k-\sum_{x\in\Omega\,:\,k_x>0}k_x\log\frac{M}{k_x}\biggr)\ge M^ke^{-2k_\Omega}\,.
\end{equation}
We used~$k_x!\ge(k_x/e)^{k_x}$ for~$k_x>0$ and~$u\log(1/u)\le1/e$ for~$0<u\le1$.

\smallskip

To pass to real Gaussian variables, give a homogeneous polynomial with coefficients~$u_\iota$ on the monomials of multi-index~$\iota$ the squared norm
\begin{equation*}
\sum_{\lvert\iota\rvert=k}\iota!\,\lvert u_\iota\rvert^2\,.
\end{equation*}
This is~$k!$ times the squared Euclidean norm of its symmetric coefficient tensor, since the entries for~$\iota$ occur~$k!/\iota!$ times and sum to~$u_\iota$. For a conjugate pair of entries of variance~$\sigma_{\rm g}^2$, the substitution from two standard real variables to the formal pair has matrix
\begin{equation*}
\frac{\sigma_{\rm g}}{\sqrt2}\begin{pmatrix}1&\ii\\1&-\ii\end{pmatrix}\,.
\end{equation*}
This is a unitary matrix times~$\sigma_{\rm g}$, and for a diagonal entry the substitution is multiplication by its standard deviation. The squared norm after substitution is therefore at least~$(c_{\rm g}/M)^k$ times the original one, by applying the substitution in each tensor factor. In real Gaussian variables the resulting squared norm is exactly that of the projection of~$p$ onto the Hermite polynomials of total degree~$k$. Indeed, the products of the monic Hermite polynomials have the corresponding leading monomials and are orthogonal with squared norms~$\iota!$ by Gaussian integration by parts. Terms of lower degree do not contribute. By~\eqref{e.M5.factorials},
\begin{equation*}
\lVert p\rVert_{L^2_\Omega}^2\ge e^{-2C_0k_\Omega}M^ke^{-2k_\Omega}(c_{\rm g}/M)^k\ge e^{-Ck_\Omega}\,.
\end{equation*}
The argument includes~$k=0$, with empty determinant one.
\end{proof}

\subsection{Moments of the large singular values}
\label{ss.M5.moments}

We prove~\eqref{e.M5.moments} by comparing two determinants which differ by an imaginary shift. We first make the comparison on one site, uniformly in the matrix obtained by eliminating the other sites. We will add the logarithms of these comparisons before taking a moment on~$\Omega$.

\smallskip

We use two consequences of the exterior power formula in the proof of Proposition~\ref{p.products}. For compatible matrices and, in the second inequality, for a sum with at most~$q$ singular values,
\begin{equation}
\label{e.M5.sum}
\varsigma(Z_1Z_2)\le\varsigma(Z_1)\varsigma(Z_2)\,,\qquad \varsigma(Z_1+Z_2)\le2^q\varsigma(Z_1)\varsigma(Z_2)\,.
\end{equation}
Indeed, factor the sum through~$Z_1\oplus Z_2$ by duplicating the input and adding the two outputs. The first and last maps have norm~$\sqrt2$, and the product for the direct sum is the product of the two separate ones.

\smallskip

For~$Z=H'_{\Omega\Omega}$ or~$Z=\mathcal W$, and for a fixed~$a>0$, we have
\begin{equation}
\label{e.M5.gaussian}
\E\,\varsigma(Z)^a\le e^{C_a k_\Omega}\,.
\end{equation}
Indeed, the sum~$\Tr(Z^*Z)$ of squared absolute entries is bounded by~$C/M$ times a sum of at most~$Ck_\Omega M$ independent standard real Gaussian squares, by the degree bound. For every~$b\ge1$,
\begin{equation*}
\varsigma(Z)^a\le b^{ak_\Omega}\exp\bigl(a\Tr(Z^*Z)/(2b^2)\bigr)\,.
\end{equation*}
Taking~$b$ large enough that~$Ca/b^2\le\frac12$, the Gaussian integral gives~\eqref{e.M5.gaussian}.

\begin{lemma}[An imaginary shift on one site]
\label{l.M5.block}
For every site~$x$ and all fixed Hermitian~$M\times M$ matrices~$\Psi,\Phi$ with~$\Phi\succeq0$,
\begin{equation}
\label{e.M5.block}
\E\biggl\lvert\frac{\det(\Psi+H'_{xx}-\ii\Phi-\ii\Id)}{\det(\Psi+H'_{xx}-\ii\Phi)}\biggr\rvert^{1/8}\le e^{CM}\,.
\end{equation}
\end{lemma}

\begin{proof}
For a Hermitian offset we can compare the~$L^2$ norms of the two determinants to the same product~$\varsigma(\Psi)$. To allow a nonzero~$\Phi$ we make this comparison on the boundary of the upper half-plane and apply the mean value inequality.

\smallskip

\emph{Step 1.} We show that for~$0\le v\le2$,
\begin{equation}
\label{e.M5.offset}
\lVert\det(\Psi+H'_{xx})\rVert_{L^2}\ge e^{-CM}\varsigma(\Psi)\,,\qquad \lVert\det(\Psi+H'_{xx}-\ii v\Id)\rVert_{L^2}\le e^{CM}\varsigma(\Psi)\,.
\end{equation}
The upper bound follows from~\eqref{e.M5.sum} and~\eqref{e.M5.gaussian} on a single site, since~$\varsigma(\ii v\Id)\le2^M$. For the lower bound we diagonalize~$\Psi$ by unitary invariance. Fix~$b\ge1$ large and let~$\mathcal I$ consist of the indices with~$\lvert\lambda_j(\Psi)\rvert>2b$. With probability at least~$\frac12$, the compression of~$H'_{xx}$ to~$\mathcal I$ has norm at most~$b$. Indeed, each unit quadratic form has variance at most~$C/M$. A~$\frac14$-net of the complex unit sphere of this subspace has at most~$9^{2M}$ points by volume comparison and bounds the norm by twice the maximum absolute quadratic form on the net. The probability of exceeding~$b$ is therefore at most~$2\cdot9^{2M}e^{-cMb^2}$.

\smallskip

On this event the determinant of the compression of~$\Psi+H'_{xx}$ to~$\mathcal I$ has modulus at least~$2^{-\lvert\mathcal I\rvert}\prod_{j\in\mathcal I}\lvert\lambda_j(\Psi)\rvert$. Indeed, after factoring out the diagonal matrix the perturbation of the identity has norm at most~$\frac12$. Condition on the block on~$\mathcal I$ and the entries joining it to the other~$q\coloneqq M-\lvert\mathcal I\rvert$ coordinates. The remaining Schur determinant has a fixed offset and a fresh Gaussian block of size~$q$. Its squared~$L^2$ norm is at least
\begin{equation*}
q!\,(c_{\rm g}/M)^q\ge e^{-CM}\,.
\end{equation*}
Indeed, the degree~$q$ terms in the proof of Lemma~\ref{l.M5.polynomial} give all~$q!$ permutations with the variance scale still given by~$M$, and~\eqref{e.M5.factorials} applies with one site. The indices outside~$\mathcal I$ contribute at most~$(2b)^M$ to~$\varsigma(\Psi)$. Integrating the Schur determinant bound on the event above proves~\eqref{e.M5.offset}.

\smallskip

\emph{Step 2.} For~$0<\varepsilon<1$ and~$\Im w\ge0$, let
\begin{equation*}
\mathcal L_\varepsilon(w)\coloneqq\frac{\det(\Psi+H'_{xx}-w\Phi-\ii(1+\varepsilon)\Id)}{\det(\Psi+H'_{xx}-w\Phi-\ii\varepsilon\Id)}\,.
\end{equation*}
For real~$w$, the offset~$\Psi-w\Phi$ is Hermitian, and deleting the shift~$-\ii\varepsilon\Id$ in the denominator can only decrease its modulus. For two polynomials~$p_1,p_2$ of the type in Lemma~\ref{l.M5.groups} with~$q$ groups and~$p_2\not\equiv0$, Cauchy--Schwarz and~\eqref{e.M5.groups} give
\begin{equation}
\label{e.M5.quotient}
\E\lvert p_1/p_2\rvert^{1/8}\le\bigl(\E\lvert p_1\rvert^{1/4}\bigr)^{1/2}\bigl(\E\lvert p_2\rvert^{-1/4}\bigr)^{1/2}\le e^{Cq}\biggl(\frac{\lVert p_1\rVert_{L^2}}{\lVert p_2\rVert_{L^2}}\biggr)^{1/8}\,.
\end{equation}
Applying this to the numerator and the unshifted denominator with~$q=M$, we obtain~$\E\lvert \mathcal L_\varepsilon(w)\rvert^{1/8}\le e^{CM}$ on the real axis by~\eqref{e.M5.offset}, since the factors~$\varsigma(\Psi-w\Phi)$ cancel.

\smallskip

The imaginary part of the denominator matrix is at most~$-\varepsilon\Id$, so its inverse has norm at most~$\varepsilon^{-1}$. Factoring the quotient through this inverse gives~$\lvert \mathcal L_\varepsilon(w)\rvert\le(1+\varepsilon^{-1})^M$ throughout the closed upper half-plane. Compose~$\mathcal L_\varepsilon$ with~$w=\ii(1+w')/(1-w')$ on the unit disk. For each realization the modulus to the power~$1/8$ of this holomorphic function is subharmonic, so its value at zero is bounded by its mean on every circle centered there. Let the radius increase to one. The uniform bound for fixed~$\varepsilon$ gives bounded convergence under both the angular and Gaussian integrals, and all boundary points except~$w'=1$ map to the real axis. Thus~$\E\lvert \mathcal L_\varepsilon(\ii)\rvert^{1/8}\le e^{CM}$. The limiting denominator as~$\varepsilon\downarrow0$ is nonzero almost surely by its full-degree diagonal monomial. Fatou's lemma gives~\eqref{e.M5.block}.
\end{proof}

\begin{proof}[Proof of~\eqref{e.M5.moments}]
We start with~$Y$. By~\eqref{e.M5.shift},
\begin{equation*}
\varsigma(Y)\le\lvert\det(\Id-\ii Y)\rvert=\biggl\lvert\frac{\det(\mathcal K-\ii\Id)}{\det\mathcal K}\biggr\rvert\,.
\end{equation*}
Condition on all entries except the diagonal blocks at sites of~$\Omega$, and denote this conditional expectation by~$\E_{\rm diag}$. Order the sites of~$\Omega$ as~$x_1,\ldots,x_{\lvert\Omega\rvert}$. For~$0\le j\le\lvert\Omega\rvert$ let~$\mathcal K^{(j)}\coloneqq\mathcal K-\ii\sum_{i=1}^j P_{x_i}$ on the space of orbitals of~$\Omega$. All~$\mathcal K^{(j)}$ have imaginary part at most~$-(\Im z)\Id$. We have
\begin{equation}
\label{e.M5.telescope}
\E_{\rm diag}\log\biggl\lvert\frac{\det(\mathcal K-\ii\Id)}{\det\mathcal K}\biggr\rvert=\sum_{j=1}^{\lvert\Omega\rvert}\E_{\rm diag}\log\biggl\lvert\frac{\det\mathcal K^{(j)}}{\det\mathcal K^{(j-1)}}\biggr\rvert\le Ck_\Omega\,.
\end{equation}
Indeed, in the~$j$th term condition further on every diagonal block except~$H'_{x_jx_j}$. The Schur complement of~$\mathcal K^{(j-1)}$ on~$x_j$ has the form~$H'_{x_jx_j}+\Psi-\ii\Phi$, with~$\Psi$ Hermitian and~$\Phi\succeq0$ fixed under this conditioning. To see the sign, extend an input at~$x_j$ by solving the eliminated equations with zero right side. The quadratic form of the Schur complement is that of~$\mathcal K^{(j-1)}$ on the extended input, and~$\Im\mathcal K^{(j-1)}\preceq-(\Im z)\Id$. Passing to~$\mathcal K^{(j)}$ subtracts~$\ii\Id$ just on this Schur block. The determinants of the eliminated block cancel, leaving the ratio in~\eqref{e.M5.block}. Jensen's inequality bounds the expectation of its logarithm by~$CM$. Averaging back and summing gives~\eqref{e.M5.telescope}.

\smallskip

Under the common conditioning of~\eqref{e.M5.telescope} both determinants are polynomials in~$k_\Omega$ row groups of degree at most two per group. Apply the lower logarithmic bound in~\eqref{e.M5.groups} to the numerator and the upper one to the denominator. In the conditional~$L^2$ norms this gives
\begin{equation*}
\lVert\det(\mathcal K-\ii\Id)\rVert_{L^2}\le e^{Ck_\Omega}\lVert\det\mathcal K\rVert_{L^2}\,.
\end{equation*}
Thus~\eqref{e.M5.quotient} yields~$\E_{\rm diag}\varsigma(Y)^{1/8}\le e^{Ck_\Omega}$. Adding the logarithms in~\eqref{e.M5.telescope} has kept the constant per orbital independent of the number of sites, even though the ratios need not be independent.

\smallskip

For the term involving~$\mathcal K$ in~\eqref{e.M5.moments}, the Schur formula~\eqref{e.M5.schur} and~\eqref{e.M5.sum} give
\begin{equation*}
\varsigma(\mathcal K)\le e^{Ck_\Omega}\varsigma(H'_{\Omega\Omega})\varsigma(\mathcal W)^2\varsigma(\mathcal Y^{(\Omega)}_{\partial^+\Omega,\partial^+\Omega})\,.
\end{equation*}
The three random factors are independent. The exterior graph satisfies the same variance and degree bounds, and~$\lvert\partial^+\Omega\rvert\le C\lvert\Omega\rvert$. Apply the estimate for~$Y$ just proved on that graph with the set~$\partial^+\Omega$, and~\eqref{e.M5.gaussian} at exponents~$1/8$ and~$1/4$ to~$H'_{\Omega\Omega}$ and~$\mathcal W$, respectively.
\end{proof}

\subsection{Comparison of principal minors}
\label{ss.M5.comparison}

The paths enter the determinant expansion through the following observation. Suppose~$k$ vertex-disjoint paths join a set~$\mathcal I$ of~$k$ orbitals to a set~$\mathcal J$ of the same size. Take complements in the orbitals of~$\Omega$. At each step of a path use the column at departure and the row at arrival. Matching each vertex off the paths to itself gives an allowed bijection
\begin{equation}
\label{e.M5.matching}
\mathcal J^c\longrightarrow\mathcal I^c\,.
\end{equation}
Indeed, the only missing columns are the ends and the only missing rows are the starts. A path of length zero uses its vertex and no matrix entry.

\smallskip

In the two arguments below all eigenvectors of~$\Gamma$ and all choices of index sets and paths needed to apply Lemma~\ref{l.M5.polynomial} can be made from~$\mathscr F_\Omega$. We orthonormalize the projections of the coordinate vectors in a fixed order in each eigenspace and use a fixed ordering to resolve ties among the finitely many sets and simple paths.

\begin{proof}[Proof of~\eqref{e.M5.ratio}]
We cancel the dependence on small eigenvalues of~$\Gamma$ by using complementary minors. By~\eqref{e.M5.imaginary},~$(\Im Y)^{-1}=\mathcal K^*\Gamma^{-1}\mathcal K$. Jacobi's complementary minor identity gives
\begin{equation*}
\det(\Im Y)_{\mathcal I\mathcal I}=\frac{\det\Gamma}{\lvert\det\mathcal K\rvert^2}\det\bigl(\mathcal K_{\cdot,\mathcal I^c}^*\Gamma^{-1}\mathcal K_{\cdot,\mathcal I^c}\bigr)\,.
\end{equation*}
Let~$\Upsilon$ have as columns orthonormal eigenvectors for the largest~$k_\Omega-k$ eigenvalues of~$\Gamma^{-1}$. In the Cauchy--Binet expansion of the Gram determinant in the eigenbasis, retain the term for these columns. For~$\mathcal I'$ bound each eigenvalue product by that of the largest~$k_\Omega-k$ eigenvalues. The remaining squared minors sum to the squared volume of the columns~$\mathcal K_{\cdot,(\mathcal I')^c}$, at most~$\varsigma(\mathcal K)^2$. Canceling the common eigenvalue product gives
\begin{equation*}
\frac{\det(\Im Y)_{\mathcal I'\mathcal I'}}{\det(\Im Y)_{\mathcal I\mathcal I}}\le\frac{\varsigma(\mathcal K)^2}{\lvert\det(\Upsilon^*\mathcal K_{\cdot,\mathcal I^c})\rvert^2}\,.
\end{equation*}
By Cauchy--Binet the squared maximal minors of the isometry~$\Upsilon$ sum to one. Hence there exists a set~$\mathcal J$ of size~$k$ with
\begin{equation*}
\bigl\lvert\det\Upsilon_{\mathcal J^c,\cdot}\bigr\rvert\ge\binom{k_\Omega}{k}^{-1/2}\ge 2^{-k_\Omega/2}\,.
\end{equation*}
In the expansion of~$\det(\Upsilon^*\mathcal K_{\cdot,\mathcal I^c})$ the conjugate of this minor is the coefficient of~$\det\mathcal K_{\mathcal J^c,\mathcal I^c}$. The assumed paths from~$\mathcal J$ to~$\mathcal I$ give the required bijection from~$\mathcal I^c$ to~$\mathcal J^c$ by~\eqref{e.M5.matching}. Apply~\eqref{e.M5.polynomial} conditionally and then integrate over~$\mathscr F_\Omega$. Raising the ratio bound to the power~$1/64$ and applying Cauchy--Schwarz requires moments of order~$4/64$ of~$\varsigma(\mathcal K)$ and of the reciprocal absolute determinant. These follow from~\eqref{e.M5.moments} and~\eqref{e.M5.polynomial}, respectively.
\end{proof}

In the spectral count of Section~\ref{s.M8} and in the exterior of the ball in Section~\ref{s.M14}, we may have paths only from a particular set~$\mathcal I$. We use the large eigenvalues of~$\Gamma$ directly. Let~$1\le k\le q\le k_\Omega$, let~$\mathcal I$ be a prescribed set of~$k$ orbitals and let~$\Upsilon_0$ have as columns orthonormal eigenvectors for the largest~$q$ eigenvalues of~$\Gamma$. By Cauchy--Binet we can choose a set~$\mathcal J_0$ of~$q$ rows with
\begin{equation}
\label{e.M5.rows}
\lvert\det(\Upsilon_0)_{\mathcal J_0,\cdot}\rvert\ge\binom{k_\Omega}{q}^{-1/2}\,.
\end{equation}
For a choice~$\Upsilon$ of~$k$ columns of~$\Upsilon_0$, consider
\begin{equation}
\label{e.M5.complement}
p\coloneqq\det\mathcal K\,\det\bigl(\Upsilon^*Y_{\cdot,\mathcal I}\bigr)\,.
\end{equation}

\begin{proposition}[Minors on a prescribed set]
\label{p.M5.prescribed}
Choose~$\Upsilon_0$ and~$\mathcal J_0$ in~\eqref{e.M5.rows} using only~$\mathscr F_\Omega$. On the event that there are~$k$ vertex-disjoint paths from~$\mathcal I$ to~$\mathcal J_0$, one can choose~$\Upsilon$ using only~$\mathscr F_\Omega$ so that, for every~$\varepsilon>0$, the polynomial in~\eqref{e.M5.complement} satisfies
\begin{equation}
\label{e.M5.prescribed}
\P\bigl[\lvert p\rvert<\varepsilon\mid\mathscr F_\Omega\bigr]\le e^{Ck_\Omega}\varepsilon^{1/4}\,,\qquad \det(\Im Y)_{\mathcal I\mathcal I}\ge\lambda_q(\Gamma)^k\frac{\lvert p\rvert^2}{\varsigma(\mathcal K)^2}\,.
\end{equation}
\end{proposition}

\begin{proof}
Let~$\mathcal J\subset\mathcal J_0$ be the set of ends of the paths. Expand the determinant in~\eqref{e.M5.rows} along the rows~$\mathcal J$. Each complementary minor of~$\Upsilon_0$ has modulus at most one, so for some choice of~$k$ columns,
\begin{equation*}
\lvert\det\Upsilon_{\mathcal J,\cdot}\rvert\ge\binom{k_\Omega}{q}^{-1/2}\binom qk^{-1}\ge e^{-Ck_\Omega}\,.
\end{equation*}
Cauchy--Binet and Jacobi's identity give, for signs fixed by the row and column order,
\begin{equation*}
p=\sum_{\lvert\mathcal A\rvert=k}\pm\overline{\det\Upsilon_{\mathcal A,\cdot}}\,\det\mathcal K_{\mathcal I^c,\mathcal A^c}\,,
\end{equation*}
where the sum is over sets of orbitals in~$\Omega$. The term with~$\mathcal A=\mathcal J$ admits the bijection~\eqref{e.M5.matching} from~$\mathcal J^c$ to~$\mathcal I^c$. Lemma~\ref{l.M5.polynomial} applies to the whole sum. Markov's inequality gives the first estimate in~\eqref{e.M5.prescribed}.

\smallskip

For the second, use~$\Gamma\succeq\lambda_q(\Gamma)\Upsilon\Upsilon^*$ in~$\Im Y=Y^*\Gamma Y$. Taking the determinant on~$\mathcal I$ gives
\begin{equation*}
\det(\Im Y)_{\mathcal I\mathcal I}\ge\lambda_q(\Gamma)^k\lvert\det(\Upsilon^*Y_{\cdot,\mathcal I})\rvert^2=\lambda_q(\Gamma)^k\frac{\lvert p\rvert^2}{\lvert\det\mathcal K\rvert^2}\,.
\end{equation*}
We conclude by~$\lvert\det\mathcal K\rvert\le\varsigma(\mathcal K)$.
\end{proof}

For a collection of prescribed regions we may thus use~\eqref{e.M5.moments} before conditioning on the exterior, and the first estimate of~\eqref{e.M5.prescribed} conditionally on each exterior and the crossing blocks. After summing the exceptional probabilities we may select the region by a count on the actual matrix and use~\eqref{e.M5.exterior} and the second estimate of~\eqref{e.M5.prescribed} there.

\subsection{From a count to all directions}
\label{ss.M5.directions}

We return to a cube~$\Lambda$ in dimension three. The first step is to put more than~$2M$ large eigenvalues on every triple of sites of a local region by means of Proposition~\ref{p.M5.minors}. This will leave more than~$M$ directions even after deleting one site, as required to estimate the least singular value of the matrix joining the site to its neighbors.

\begin{lemma}
\label{l.M5.triples}
Let~$\Omega$ be a prescribed local region and let~$b\ge\max(b_0,\lvert\Omega\rvert)$. Outside an event of probability at most~$\exp(Ck_\Omega-Mb/8)$, on~$\mathcal E_\Omega(b_0)$ every set~$\mathcal A$ of three sites in~$\Omega$ satisfies
\begin{equation}
\label{e.M5.triples}
\lambda_{\lceil 2.25M\rceil}\bigl((\Im\mathcal Y)_{\mathcal A\mathcal A}\bigr)\ge e^{-100b}\,.
\end{equation}
\end{lemma}

\begin{proof}
Let~$k\coloneqq\lfloor5M/2\rfloor$. We verify the hypothesis of~\eqref{e.M5.ratio} by showing that deleting fewer than~$3M$ orbitals leaves the orbital graph connected. At most two whole sites disappear. In each cube of the chain mark on each axis the coordinates of the missing sites. The planes at the unmarked coordinates form a connected union, since perpendicular planes intersect and each axis has an unmarked coordinate. From a remaining site outside this union the three axial lines meet only at the given site. At least one of these lines contains no missing site and leads to an unmarked plane. Consecutive cubes have a surviving site in their overlap. Since the orbitals at each surviving site form a clique and the bonds carry full blocks, this proves connectivity also for the orbitals. Fewer than~$k$ deletions leave a vertex of each of two given sets of size~$k$. Proposition~\ref{p.paths} gives the paths.

\smallskip

By Markov's inequality,~\eqref{e.M5.moments} and~\eqref{e.M5.ratio}, outside an event of probability at most~$\exp(Ck_\Omega-Mb/8)$, we have~$\varsigma(Y)\le e^{Mb}$ and the ratios of all principal minors of order~$k$ of~$\Im Y$ are at most~$e^{8Mb}$. Here there are at most~$4^{k_\Omega}$ ordered pairs of minors. The sum of the principal minors of order~$k$ is the elementary symmetric polynomial of order~$k$ in the eigenvalues of~$\Im Y$. On~$\mathcal E_\Omega(b_0)$ this sum is at least~$e^{-kb_0}$. Comparing with the largest minor, we obtain for every set~$\mathcal I$ of~$k$ orbitals
\begin{equation*}
\det(\Im Y)_{\mathcal I\mathcal I}\ge\binom{k_\Omega}{k}^{-1}e^{-kb_0-8Mb}\ge e^{-11.5Mb}\,,
\end{equation*}
since~$k_\Omega\log 2\le Mb$. If~\eqref{e.M5.triples} failed, take~$\mathcal I$ among the orbitals of that triple. By interlacing at least~$k-2.25M\ge0.2M$ eigenvalues on~$\mathcal I$ would be below~$e^{-100b}$ for~$M\ge20$. The product of those above one is at most~$\varsigma(\Im Y)\le e^{Mb}$ by~\eqref{e.M5.positive}. This gives a determinant at most~$e^{Mb-20Mb}$, a contradiction.
\end{proof}

By interlacing, taking a principal submatrix of~$\Im\mathcal Y$ reduces the count above a given threshold by at most the number of deleted orbitals. Deleting the same orbitals before inversion may also remove directions through the output of the resolvent.

\begin{lemma}[Deletion of orbitals]
\label{l.M5.deletion}
Suppose that at least~$q$ eigenvalues of the compression of~$\Im\mathcal Y$ to a set~$\mathcal A$ of coordinates are greater than or equal to~$\lambda$. Delete a set~$\mathcal B$ of coordinates from~$H'$ and denote the resolvent of the remaining matrix at~$z$ by~$\mathcal Y^\circ$. Then the number of eigenvalues of the compression of~$\Im\mathcal Y^\circ$ to~$\mathcal A\setminus\mathcal B$ greater than or equal to~$\lambda$ is at least~$q-\lvert\mathcal B\rvert-\lvert\mathcal A\cap\mathcal B\rvert$.
\end{lemma}

\begin{proof}
On the subspace spanned by~$q$ corresponding orthonormal eigenvectors, extended by zero off~$\mathcal A$, impose that both the input~$u$ and the output~$\mathcal Y u$ vanish on~$\mathcal B$. These are at most~$\lvert\mathcal A\cap\mathcal B\rvert$ and~$\lvert\mathcal B\rvert$ linear conditions, respectively. The equation~$(H'-z\Id)\mathcal Y u=u$ restricted to the remaining coordinates gives~$\mathcal Y^\circ u=\mathcal Y u$ there. Thus the imaginary quadratic form on this subspace is unchanged, and the result follows by the min--max principle.
\end{proof}

We will use the following elementary estimate twice. If a centered circular complex Gaussian vector~$w$ has at least~$q\ge1$ covariance eigenvalues at least~$\sigma_{\rm g}^2>0$, then for~$\varepsilon>0$,
\begin{equation}
\label{e.M5.ball}
\P[\lVert w\rVert\le\varepsilon]\le(\pi\sigma_{\rm g}^2)^{-q}\frac{\pi^q\varepsilon^{2q}}{q!}\le\biggl(\frac{e\varepsilon^2}{q\sigma_{\rm g}^2}\biggr)^q\,.
\end{equation}
Indeed, project onto these eigenvectors and multiply the maximum density by the volume of the complex ball.

\begin{proof}[Proof of Proposition~\ref{p.M5.directions}]
To bound the norm from above we remove one or two directions and expose their Gaussian columns. For the lower bound on the imaginary part we remove a whole site and expose its~$M$ columns together. In both arguments we first deduce a necessary count involving only the matrix left after deletion.

\smallskip

We can assume that~$b$ is larger than a fixed constant depending only on the variance and spectral parameter bounds and that~$b\ge\lvert\Omega_x\rvert$, with~$b\ge\lvert\Omega_y\rvert$ as well for~\eqref{e.M5.pair}. Otherwise the corresponding right side is at least one upon increasing~$C$. We use Lemma~\ref{l.M5.triples} on each of the prescribed regions, retaining its exceptional probabilities for the final sum.

\smallskip

\emph{Step 1.} Let~$\mathcal A_x$ be the set of neighbors of~$x$ in~$\Lambda$ and let~$\mathcal Y^{(x)}$ be the resolvent with~$x$ deleted. We will estimate the blocks~$\mathcal Y_{xx}$ and~$\mathcal Y_{xy}$, and all blocks of~$\mathcal Y^{(x)}_{\mathcal A_x\mathcal A_x}$. For a diagonal block take a fixed unit vector at its site. For an off-diagonal block take a fixed unit vector at each of its two sites. Rotate these vectors to coordinate vectors in their respective sites, which preserves the Gaussian law and the counts on whole sites. Let~$\Psi$ be the compression of the resolvent under consideration to the chosen vector or pair of vectors. Remove the corresponding one or two coordinates as well, and let~$\mathcal Y^\circ$ be the resulting resolvent.

\smallskip

The star of a site consists of the site and its neighbors. Even at a corner it contains at least four sites. For~$\mathcal Y_{xx}$ or~$\mathcal Y_{xy}$ each tested star is contained in the local region of the corresponding site. For a block of~$\mathcal Y^{(x)}_{\mathcal A_x\mathcal A_x}$ the stars of the tested neighbors lie within two steps of~$x$ and still contain at least three sites when~$x$ is omitted. Choose three such sites in each star, before removing the one or two individual directions. For each tested site let~$\mathcal A$ consist of the remaining orbitals of its star. By~\eqref{e.M5.triples} and Lemma~\ref{l.M5.deletion}, the necessary count is
\begin{equation}
\label{e.M5.star}
\lambda_M\bigl((\Im\mathcal Y^\circ)_{\mathcal A\mathcal A}\bigr)\ge e^{-100b}\,.
\end{equation}
Indeed, at most~$M+2$ outputs and two inputs are lost, and~$2.25M-M-4\ge M$ for~$M\ge20$. Each condition~\eqref{e.M5.star} is determined by the remaining matrix.

\smallskip

\emph{Step 2.} Let~$\mathcal W^\circ$ consist of the columns joining the chosen directions to the remaining coordinates. Schur complementation gives
\begin{equation*}
-\Im\Psi^{-1}=(\Im z)\Id+(\mathcal W^\circ)^*(\Im\mathcal Y^\circ)\mathcal W^\circ\,.
\end{equation*}
If~$\lVert\Psi\rVert>e^{120b}$, there is a unit vector~$u$ with~$\lVert\Psi^{-1}u\rVert<e^{-120b}$. Taking the imaginary part of its quadratic form yields~$\lVert(\Im\mathcal Y^\circ)^{1/2}\mathcal W^\circ u\rVert<e^{-60b}$. Some coefficient of~$u$ has modulus at least~$1/\sqrt2$. The corresponding column of~$(\Im\mathcal Y^\circ)^{1/2}\mathcal W^\circ$ is thus within~$\sqrt2 e^{-60b}$ of the span of the other column, or of zero if there is only one.

\smallskip

Condition on the remaining matrix. The columns of~$\mathcal W^\circ$ are independent centered circular complex Gaussians, since their entries come from distinct pairs with one removed and one remaining coordinate. The covariance of each column is at least~$(c_{\rm g}/M)P_{\mathcal A}$ for its own star, including the remaining orbitals at the tested site. Consequently the transformed column has covariance at least
\begin{equation*}
\frac{c_{\rm g}}M(\Im\mathcal Y^\circ)^{1/2}P_{\mathcal A}(\Im\mathcal Y^\circ)^{1/2}\,.
\end{equation*}
Up to the factor~$c_{\rm g}/M$, the nonzero eigenvalues of this lower bound are those of the compression in~\eqref{e.M5.star}, since~$Z^*Z$ and~$ZZ^*$ have the same nonzero spectrum for every rectangular matrix~$Z$. In the two-column case condition also on the other column and project orthogonally to its span. This loses at most one covariance direction by interlacing. On the remaining matrices satisfying~\eqref{e.M5.star}, we therefore have at least~$M-1$ covariance eigenvalues at least~$c_{\rm g}e^{-100b}/M$. By~\eqref{e.M5.ball} at radius~$\sqrt2 e^{-60b}$, the conditional probability of~$\lVert\Psi\rVert>e^{120b}$ is at most
\begin{equation*}
2\biggl(\frac{2eM e^{-120b}}{(M-1)c_{\rm g}e^{-100b}}\biggr)^{M-1}\le 2(Ce^{-20b})^{M-1}\,.
\end{equation*}
The factor two allows either column. We integrate this bound on the necessary conditions~\eqref{e.M5.star} alone.

\smallskip

\emph{Step 3.} Take fixed nets of mesh~$\frac18$ in the unit spheres at the tested sites, each with at most~$17^{2M}$ points. For an off-diagonal block the two-direction tests bound the bilinear forms on the two nets. Approximation in the two arguments loses at most a quarter of the operator norm. For a diagonal block~$Z$, complex polarization gives~$\lVert Z\rVert\le2\sup_{\lVert u\rVert=1}\lvert u^*Zu\rvert$, and the same approximation in the quadratic form gives a bound of four times its maximum on the net. There are at most six neighbors. Summing over the nets and the blocks, we obtain, when~\eqref{e.M5.triples} holds on~$\Omega_x$,
\begin{equation}
\label{e.M5.neighbours}
\lVert\mathcal Y_{xx}\rVert\le e^{122b}\,,\qquad \lVert\mathcal Y^{(x)}_{\mathcal A_x\mathcal A_x}\rVert\le24e^{120b}\le e^{122b}
\end{equation}
outside an event of probability at most~$e^{CM}(Ce^{-20b})^{M-1}$. With~\eqref{e.M5.triples} in both regions, the same argument gives~$\lVert\mathcal Y_{xy}\rVert\le e^{122b}$ with the same probability bound on the exception. Together with the two exceptions of Lemma~\ref{l.M5.triples} this proves~\eqref{e.M5.pair}.

\smallskip

\emph{Step 4.} For the lower bound at~$x$, take three of its neighbors in~\eqref{e.M5.triples} and delete~$x$ alone. No input is lost, so by Lemma~\ref{l.M5.deletion},
\begin{equation}
\label{e.M5.surviving}
\lambda_{\lceil1.2M\rceil}\bigl((\Im\mathcal Y^{(x)})_{\mathcal A_x\mathcal A_x}\bigr)\ge e^{-100b}\,.
\end{equation}
Condition on the matrix with~$x$ deleted. On~\eqref{e.M5.surviving}, let~$P_+$ project onto the span of~$\lceil1.2M\rceil$ leading orthonormal eigenvectors of the compression in that display, chosen from the remaining matrix. Let~$\mathcal W_x\coloneqq H'_{\mathcal A_x,x}$ be the hopping from~$x$. For each fixed unit vector~$u\in\C^M$, the conditional law of~$\mathcal W_xu$ is circular Gaussian with covariance at least~$(c_{\rm g}/M)\Id$. By~\eqref{e.M5.ball}, the conditional probability of~$\lVert P_+\mathcal W_xu\rVert\le2e^{-20b}$ is at most~$(Ce^{-40b})^{\lceil1.2M\rceil}$.

\smallskip

On fixed unit vectors, the quadratic forms of~$H'_{xx}$ and the bilinear forms of~$\mathcal W_x$ are Gaussian with variance at most~$C/M$. Using fixed nets of mesh~$\frac14$ as in the proof of Lemma~\ref{l.M5.block} on the input and output spheres gives
\begin{equation*}
\P\bigl[\lVert\mathcal W_x\rVert+\lVert H'_{xx}\rVert>e^b\bigr]\le\exp(CM-cMe^{2b})\,.
\end{equation*}
On the complementary event, approximation of~$u$ by a net of mesh~$e^{-21b}/2$ changes~$P_+\mathcal W_xu$ by at most~$e^{-20b}/2$. The probability that~\eqref{e.M5.surviving} and the norm bound hold but the least singular value of~$P_+\mathcal W_x$ is below~$e^{-20b}$ is therefore at most
\begin{equation*}
(Ce^{21b})^{2M}(Ce^{-40b})^{\lceil1.2M\rceil}\le\exp(CM+42Mb-48Mb)\,.
\end{equation*}
The excess over~$M$ in the number of directions in~\eqref{e.M5.surviving} makes the exponent negative for large~$b$.

\smallskip

\emph{Step 5.} By Schur complementation on~$x$,
\begin{equation*}
\mathcal K_x\coloneqq(\mathcal Y_{xx})^{-1}=H'_{xx}-z\Id-\mathcal W_x^*\mathcal Y^{(x)}_{\mathcal A_x\mathcal A_x}\mathcal W_x\,.
\end{equation*}
On~$\mathcal E_{\Omega_x}(b_0)$, outside the exceptions just estimated,~\eqref{e.M5.neighbours} and~\eqref{e.M5.surviving} give
\begin{equation*}
\lVert\mathcal K_x\rVert\le e^b+C_z+e^{2b}e^{122b}\le e^{126b}\,,\qquad -\Im\mathcal K_x\succeq e^{-100b}\mathcal W_x^*P_+\mathcal W_x\succeq e^{-140b}\Id\,.
\end{equation*}
Inverting yields
\begin{equation*}
(\Im\mathcal Y)_{xx}=\mathcal Y_{xx}^*(-\Im\mathcal K_x)\mathcal Y_{xx}\succeq e^{-140b}\lVert\mathcal K_x\rVert^{-2}\Id\succeq e^{-392b}\Id\,.
\end{equation*}
Together with~\eqref{e.M5.neighbours} this implies the two bounds in~\eqref{e.M5.site}. The exceptional probabilities of Lemma~\ref{l.M5.triples} and Steps~3 and~4 sum to at most~$\exp(Ck_{\Omega_x}-Mb/8)$, since for sufficiently large~$b$ the coefficient of~$M$ in the Gaussian norm exponent is at most~$-b$.
\end{proof}

\subsection{Positive forms and a perturbation of small rank}
\label{ss.M5.clipping}

In the proof of Proposition~\ref{p.box} we need a positive form satisfying the trace estimates~\eqref{e.box} and bounded above by a multiple of the imaginary part of a resolvent. The comparison gives the latter inequality up to a matrix of small rank. We remove this error while controlling the loss in trace.

\begin{lemma}[Positive clipping]
\label{l.M5.clipping}
\label{l.G.clipping}
Let~$\Phi,\Psi,\Upsilon$ be Hermitian matrices of the same size, with~$\Phi\succeq0$,~$0\preceq\Psi\preceq\Phi+\Upsilon$ and~$\operatorname{rank}\Upsilon\le k$. Then there exists~$\Psi'$ with~$0\preceq\Psi'\preceq\Phi$ and~$\Psi'\preceq\Psi$ such that
\begin{equation}
\label{e.M5.clipping}
\operatorname{rank}(\Psi-\Psi')\le k\,,\qquad \Tr(\Psi-\Psi')\le\bigl(k\Tr(\Psi^2)\bigr)^{1/2}\,.
\end{equation}
\end{lemma}

\begin{proof}
For~$\Phi\succ0$, let
\begin{equation*}
\Psi'\coloneqq\Phi^{1/2}\min\bigl(\Id,\Phi^{-1/2}\Psi\Phi^{-1/2}\bigr)\Phi^{1/2}\,,
\end{equation*}
where the minimum truncates the eigenvalues at one. On the kernel of~$\Phi^{-1/2}\Upsilon\Phi^{-1/2}$ the quadratic form of~$\Phi^{-1/2}\Psi\Phi^{-1/2}$ is at most the identity form. By the min--max principle at most~$k$ eigenvalues exceed one. Thus~$\Psi'$ has the required order bounds and~$\Psi-\Psi'$ has rank at most~$k$. Since~$0\preceq\Psi-\Psi'\preceq\Psi$, Cauchy--Schwarz on its nonzero eigenvalues and eigenvalue monotonicity yield~\eqref{e.M5.clipping}. For singular~$\Phi$, apply the construction to~$\Phi+\varepsilon\Id$ and pass to a convergent subsequence in~$[0,\Psi]$ as~$\varepsilon\downarrow0$. All the inequalities are closed, including the rank bound by vanishing of the minors of order~$k+1$.
\end{proof}

\subsection{Two adjacent cells}
\label{ss.M5.pairs}

In Section~\ref{s.M9} estimates at~$E+\ii k^{-2}$ on a cube give estimates on the restriction to a neighborhood of two adjacent cells. The comparison must work for all dense subsets of the cells at once.

\begin{lemma}[Local pairs]
\label{l.G.pairs}
Let~$I$ be a bulk interval and~$\rho\in(0,1]$. There are~$c>0$ and~$k_0$, depending only on~$\rho,c_*,I$, such that the following holds. Let~$k\ge k_0$, let~$\Lambda_{\rm a}\subset\Z^3$ be a cube with walk matrix~$S_{\rm a}$, let~$Q,Q'\subset\Lambda_{\rm a}$ be cubes of side~$k$ sharing a face, and let~$Q\cup Q'\subset\Omega\subset\Lambda_{\rm a}$. Let~$\Omega^+$ consist of~$\Omega$ and the sites of~$\Lambda_{\rm a}$ adjacent to it, and~$\partial\Omega$ of the sites of~$\Omega$ adjacent to~$\Lambda_{\rm a}\setminus\Omega$. For~$E\in I$ let~$z\coloneqq E+\ii k^{-2}$ and~$K^+_{\rm a}\coloneqq(\lvert\msc(z)\rvert^{-2}\Id-S_{\rm a})^{-1}$. Let~$H_{\rm a}$ be Hermitian on~$\ell^2(\Lambda_{\rm a};\C^M)$ with no entry joining~$\Omega$ to~$\Lambda_{\rm a}\setminus\Omega^+$, let~$G_{\rm a}\coloneqq(H_{\rm a}-z)^{-1}$,~$X^+_{\rm a}\coloneqq(M^{-1}\lVert(G_{\rm a})_{xy}\rVert_{\rm HS}^2)_{x,y}$ and~$G_\Omega\coloneqq((H_{\rm a})_{\Omega\Omega}-z)^{-1}$. Suppose that~$\lvert\Omega^+\rvert\le k^{3.1}$, that~$\lVert X^+_{\rm a}-K^+_{\rm a}\rVert\le ck^2$ and~$\lVert(H_{\rm a})_{\Omega,\Omega^+\setminus\Omega}\rVert\le k$, and that~$\lVert(G_{\rm a})_{xy}\rVert\le k^{-100}$ for~$x\in Q\cup Q'$ and~$y\in\partial\Omega\cup(\Omega^+\setminus\Omega)$. Then for all~$A''\subset Q$ and~$A'\subset Q'$ with at least~$\rho k^3$ sites each,
\begin{equation*}
\lVert(G_\Omega)_{A''A'}\rVert_{\rm HS}^2\ge cMk^5\,,\qquad \lVert(G_\Omega)_{Q\cup Q',\partial\Omega}\rVert\,\lVert(H_{\rm a})_{\Omega,\Omega^+\setminus\Omega}\rVert\le k^{-40}\,.
\end{equation*}
\end{lemma}

\begin{proof}
At this parameter~$\lvert\msc\rvert^{-2}-1=k^{-2}/\Im\msc$, so
\begin{equation*}
w\coloneqq k^{-2}K^+_{\rm a}\one_{A'}=\bigl((\Im\msc)^{-1}\Id+k^2(\Id-S_{\rm a})\bigr)^{-1}\one_{A'}\,.
\end{equation*}
By the maximum principle~$0\le w\le\Im\msc$. We show that~$\sum_{A''}w\ge c_1k^3$ independently of the two subsets, with~$c_1>0$ depending only on~$\rho,c_*,I$.

\smallskip

Take a cutoff~$f$ equal to one on the rectangle~$Q\cup Q'$, supported within distance~$2k$ of it, with slope at most~$C/k$, restricted to~$\Lambda_{\rm a}$. Test the equation with~$f^2/(w+\varepsilon)$ for~$0<\varepsilon<1$. Writing~$w_\varepsilon=w+\varepsilon$, the identity on a bond is
\begin{equation*}
(w_x-w_y)\Bigl(\frac{f_x^2}{w_{\varepsilon,x}}-\frac{f_y^2}{w_{\varepsilon,y}}\Bigr)=(f_x-f_y)^2-\Bigl(f_x\sqrt{\frac{w_{\varepsilon,y}}{w_{\varepsilon,x}}}-f_y\sqrt{\frac{w_{\varepsilon,x}}{w_{\varepsilon,y}}}\Bigr)^2\,.
\end{equation*}
The zero-order term and~$k^2$ times the cutoff energy are bounded by~$Ck^3$. On internal bonds of the rectangle the square dominates~$(\log w_{\varepsilon,x}-\log w_{\varepsilon,y})^2$. Thus, writing~$x\sim y$ for an unordered bond within the rectangle and using~\ref{a.C3},
\begin{equation*}
\sum_{A'}w_\varepsilon^{-1}\le Ck^3\,,\qquad \sum_{x\sim y}\lvert\log w_{\varepsilon,x}-\log w_{\varepsilon,y}\rvert^2\le Ck\,.
\end{equation*}
The first bound gives a positive fraction of sites on which~$\log w_\varepsilon$ is bounded below. The second and the box Poincar\'e inequality bound its squared deviations from its mean by~$Ck^3$ in sum. Hence the mean is bounded below and fewer than~$\rho k^3/2$ sites lie below a sufficiently negative fixed level. Letting~$\varepsilon\downarrow0$ gives the assertion for~$A''$. We take~$c\le c_1/3$. Applying the bound on~$X^+_{\rm a}-K^+_{\rm a}$ to the two indicators yields
\begin{equation*}
M^{-1}\lVert(G_{\rm a})_{A''A'}\rVert_{\rm HS}^2\ge(c_1-c)k^5\ge2ck^5\,.
\end{equation*}

\smallskip

Since no entry joins~$\Omega$ to~$\Lambda_{\rm a}\setminus\Omega^+$, on the rows of~$Q\cup Q'$ the resolvent identity gives
\begin{equation*}
(G_{\rm a})_{Q\cup Q',\Omega}-(G_\Omega)_{Q\cup Q',\Omega}=-(G_{\rm a})_{Q\cup Q',\Omega^+\setminus\Omega}(H_{\rm a})_{\Omega^+\setminus\Omega,\Omega}G_\Omega\,.
\end{equation*}
The norm on the right is at most~$Ck^{3.05-100}k\,k^2\le k^{-80}$ by the hypotheses and~$\lVert G_\Omega\rVert\le k^2$. This proves the boundary estimate. For the first estimate take square roots before subtracting the Hilbert--Schmidt error~$\sqrt{Mk^3}\,k^{-80}$.
\end{proof}
\section{Short lengths}
\label{s.M6}

At the start of the evolution the shifted resolvent is~$G_0=\msc\Id$ and the two-resolvent matrices~$X_0^+,X_0^{++}$ agree with their references~$K_0^+,K_0^{++}$. We will follow them until the length~$h$ reaches a large fixed power of~$M$. The difficulty is to retain the spatial decay of the blocks of~$G_s$ over this whole interval. In fact, the estimate on~$X_s^+$ that is stable under continuation controls a bilinear form, whereas the variance of a block of~$G_s$ depends on individual entries of~$X_s^+$. We recover the entries by comparing the rows of~$X_s^+$ and~$K_s^+$ in Euclidean norm. For this comparison we will need the spatial regularity of the walk resolvent, in addition to its decay.

Throughout the section we fix the conductances satisfying~\ref{a.C3} and use~\ref{a.H} conditionally on them. We use the cube~$\Lambda$ of side~$n$, the path~$H^\Lambda_s$ starting at zero and the notation of~\eqref{e.shifted}. The real parts of the spectral parameters belong to a fixed bulk interval~$I$. At~$\eta=0$ we always restrict to~$s<1$. We omit the spectral parameter and the time when they are fixed. The constants~$C,c>0$ may change from line to line and depend only on~$I$,~$c_*$ and the fixed multiple of~$n$ allowed in the bound on~$h$. We indicate further dependences where they occur.

\subsection{Estimates up to a power of the number of orbitals}

Let~$C_{\rm pr}\geq1$ be a constant depending only on the walk estimate below. For~$q\geq1$ and~$h>0$ define the squared profile~$f_h$ and the profile~$p_h$ of order~$q$ by
\begin{equation}
\label{e.M6.profile}
f_h(x,y)\coloneqq\frac{1}{1+\lvert x-y\rvert_\infty}\biggl(1+\frac{\lvert x-y\rvert_\infty}{C_{\rm pr}qh}\biggr)^{-q}\,,\qquad p_h(x,y)\coloneqq\sqrt{f_h(x,y)}\,.
\end{equation}
By~\eqref{e.M1.kernel}, for~$h\leq Cn$,
\begin{equation*}
0\leq(K_s^+)_{xy}\leq\frac{C}{1+\lvert x-y\rvert_\infty}\exp\Bigl(-c\frac{\lvert x-y\rvert_\infty}{h}\Bigr)\leq Cf_h(x,y)\,.
\end{equation*}
The last inequality holds for all~$q$ with the same~$C$ by taking~$C_{\rm pr}\geq1/c$.

We use the singleton grid, in which every cell consists of one site.

\begin{proposition}[The short lengths]
\label{p.short}
Fix~$b>0$,~$q\geq1$ and~$D>0$. Suppose that~$\log(n+1)\leq M^{0.95}$ and prescribe~$z=E+\ii\eta$ with~$\eta=0$ or~$n^{-2}\leq\eta\leq1$. For sufficiently large~$M$, outside an event of probability at most~$(n+M)^{-D}$, at every time~$s$ with~$h\leq\min(M^b,Cn)$ the upper solution exists, on the positive branch if~$\eta=0$, and for every~$x,y\in\Lambda$,
\begin{equation}
\label{e.short}
\left\{
\begin{aligned}
&\lVert(G_s)_{xy}\rVert\leq C_qp_h(x,y)\,,\qquad \lvert g_x-\msc\rvert\leq C_qM^{-0.50}\,,\\
&\dist\bigl((\Im g,X^+_s),(\Im\msc\one,K_s^+)\bigr)\leq M^{-0.49}\,.
\end{aligned}
\right.
\end{equation}
For each prescribed time~$s_L=1-L^{-2}$ with~$L$ sufficiently large,~$\eta\leq2L^{-10}$ and~$h(s_L)$ in the same range, outside a further event of probability at most~$(n+M)^{-D}$, for every~$x\in\Lambda$,
\begin{equation}
\label{e.M6.diagonal}
c\Id\preceq\Im(G_{s_L})_{xx}\preceq C\Id\,.
\end{equation}
\end{proposition}

Here~$\dist$ is the distance~\eqref{e.M1.distance}, also at~$\eta=0$. The constants~$C_q$ may depend on~$b$. The threshold on~$M$ may also depend on~$D$. By adjunction we have the block estimate for the lower parameter and~\eqref{e.M6.diagonal} with the sign of the imaginary part reversed. For a prescribed list of parameters and times of polynomial size in~$n+M$, with orders bounded by a fixed~$q$, we increase~$D$ by more than the degree of the polynomial and take the union of the exceptions.

\smallskip

The continuation estimate of Section~\ref{s.M7a} starts from the following data at a length~$J\geq2$. Let~$0<\nu_0\leq10^{-16}$,~$R\coloneqq J^{\nu_0}$,~$n\geq J^{90}$ and~$\max(M,\log(n+M))\leq R$. Prescribe one upper parameter with~$\eta=0$ or~$n^{-2}\leq\eta\leq J^{-10}$. In the latter case we also allow a second upper parameter~$z'$ with the same imaginary part and~$\lvert(z-\bar z')/(2\ii)\rvert\leq J^{0.005}\eta$. We include the adjoints and all pairs, including repetitions.

At time~$s_J$ we allow a given Hermitian input of range one in place of~$H^\Lambda_{s_J}$ in~\eqref{e.shifted}. Fix a grid with cell sides at most~$CJ$, an order~$q_0\geq4$ and the threshold~$C_{\rm emp}$ for the empirical norms, also used in property~(G2) of Definition~\ref{d.regular}. We use the crude bounds, the excesses and the displacement errors of Section~\ref{ss.setting}.

\begin{definition}[Initial estimate at length~$J$]
\label{d.initial}
The \emph{initial estimate at length~$J$ with error~$\mu$}, for~$0<\mu\leq1$, consists of the following bounds at~$s_J$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.5em]
\item The input satisfies the crude bounds with constant~$R$ at each upper parameter.
\item On every box with sides at least~$J$ the excesses are at most~$\mu$ for each upper parameter.
\item For each pair the distance to the reference, as defined in~\eqref{e.M1.distance}, is at most~$\mu$. For the conjugate pair at~$\eta=0$ use instead the relative error~\eqref{e.M1.error} and the largest root mean square of~$g-\msc$ over the grid cells, each at most~$\mu$. For each upper parameter the three displacement errors are at most~$\frac14$.
\end{enumerate}
\end{definition}

The path from zero supplies the initial estimate for one upper parameter with its adjoint and repetition. The comparison for two distinct upper parameters requires a further argument.

\begin{proposition}[Initial estimate at the length~$M^b$]
\label{p.initial}
The event in Proposition~\ref{p.short} on which~\eqref{e.short} holds can be chosen so that, simultaneously in the same range of times,
\begin{equation}
\label{e.M6.additional}
\lVert H^\Lambda_s\rVert\leq C\,,\qquad (X^+_s)_{xy}\leq Cf_h(x,y)\,,\qquad \lvert(X^{++}_s-K_s^{++})_{xy}\rvert\leq C_qM^{-0.50}f_h(x,y)\,.
\end{equation}
The displacement errors are at most~$M^{-0.47}$ and at~$\eta=0$ the relative error is at most~$M^{-0.49}$.

Suppose that~$b>10^3/\nu_0$,~$L_0\coloneqq M^b$,~$n\geq L_0^{90}$ and~$\log(n+1)\leq M^{0.95}$. Take~$C_{\rm emp}$ sufficiently large and~$q\geq\max(4,q_0)$. Prescribe one upper parameter with~$\eta=0$ or~$n^{-2}\leq\eta\leq L_0^{-10}$, together with its adjoint and repetition. For sufficiently large~$M$, outside an event of probability at most~$(n+M)^{-D}$, the initial estimate of Definition~\ref{d.initial} holds on the singleton grid at~$L_0$ with error~$CM^{-0.49}$. The bounds in~\textup{(i)} hold with a fixed constant in place of~$R$, the excesses in~\textup{(ii)} vanish and the displacement errors are at most~$M^{-0.47}$.
\end{proposition}

We estimate the stochastic differentials of~$g$ and~$X_s$ up to a common stopping time in Section~\ref{ss.M6.coefficients}, use the resulting comparison and the block bounds of Section~\ref{ss.M6.blocks} to recover the entries of~$X_s^+$ in Section~\ref{ss.M6.rows}, and prove~\eqref{e.M6.diagonal} separately at a prescribed time.

\subsection{Decay and the stopping time}
\label{ss.M6.stopping}

Since~$(1+a/q)^q$ increases with~$q$ for~$a\geq0$, it suffices to prove the bounds at a larger order. We write~$f,p$ for the profiles in~\eqref{e.M6.profile} at the current length. Powers of a profile act on entries and~$*$ denotes summation over the intermediate site. Since~$h\geq1/\sqrt2$, moving either site by one step changes the profile by a factor of at most~$2\exp(\sqrt2/C_{\rm pr})$, independently of~$q$.

\begin{lemma}
\label{l.M6.profiles}
For~$q\geq40$, uniformly in the initial site, we have
\begin{equation}
\label{e.M6.sums}
\sum_y f(x,y)\leq Ch^2\,,\qquad \sum_y f(x,y)^2\leq Ch\,,\qquad \sum_y p(x,y)\leq Ch^{\nf52}\,.
\end{equation}
The convolutions satisfy
\begin{equation}
\label{e.M6.convolutions}
\left\{
\begin{aligned}
&f*f\leq C_q\min(h,h^2f)\,,\qquad p*p\leq C_q\min(h^2,h^{\nf52}p)\,,\\
&f^2*f\leq C_qhf\,,\qquad f^{\nf32}*p\leq C_qh^{\nf32}p\,.
\end{aligned}
\right.
\end{equation}
For~$\lvert x-y\rvert_\infty\geq C_{\rm pr}q^2h$ we have, with~$C$ independent of~$q$,
\begin{equation}
\label{e.M6.far}
(f*f)(x,y)\leq Ch^2 f(x,y)\,,\qquad \partial_s\log f_h(x,y)\geq qh^2/4\,.
\end{equation}
\end{lemma}

\begin{proof}
A shell of radius~$r$ has at most~$C(1+r)^2$ sites. Summing with~$q=40$ gives~\eqref{e.M6.sums}, and Cauchy--Schwarz gives~$f*f\leq Ch$ and~$p*p\leq Ch^2$. If~$\ell=\lvert x-y\rvert_\infty$, one leg in each convolution has length at least~$\ell/2$. Bounding its profile by~$C_q$ times the profile at~$\ell$ and summing the other leg proves the first line of~\eqref{e.M6.convolutions}.

For~$\ell>h$, this argument gives the second line as well. If the greater power of~$f$ is on the longer leg, use~$f(x,y)\leq h^{-1}$ and~$\sum_y f(x,y)^{\nf32}\leq Ch^{\nf32}$. For~$\ell\leq h$, first sum within distance~$2(1+\ell)$ of either endpoint. Splitting according to the longer leg gives bounds~$C$ and~$C(1+\ell)$ for the two convolutions, respectively. On the complement the distances are comparable and shell summation gives~$C(1+\log_+(h/(1+\ell)))$ and~$Ch$. These bounds suffice since~$f(x,y)\geq c/(1+\ell)$ in this range.

The preceding comparison at half the distance would give a constant growing exponentially in~$q$. For the last estimate, let~$r_1\leq r_2$ be the two leg lengths. Since~$r_1+r_2\geq\ell$ and~$r_2\geq\ell/2$, for~$\ell\geq C_{\rm pr}qh$ we have
\begin{equation*}
\Bigl(1+\frac{r_1}{C_{\rm pr}qh}\Bigr)\Bigl(1+\frac{r_2}{C_{\rm pr}qh}\Bigr)\geq\Bigl(1+\frac{\ell}{C_{\rm pr}qh}\Bigr)\Bigl(1+\frac{r_1}{4C_{\rm pr}qh}\Bigr)\,.
\end{equation*}
The longer leg also gives~$(1+r_2)^{-1}\leq2/(1+\ell)$. Summing the shorter leg as in~\eqref{e.M6.sums} with~$4C_{\rm pr}$ proves the convolution estimate. The derivative in~\eqref{e.M6.far} is~$qh^2\ell/(2(C_{\rm pr}qh+\ell))$.
\end{proof}

For fixed sites~$x,y$ we call the interval on which~$\lvert x-y\rvert_\infty\geq C_{\rm pr}q^2h$ the far interval and its complement the near interval. The far interval comes first when both are nonempty. The constant independent of~$q$ in~\eqref{e.M6.far} allows us to use the growth of the profile to control the evolution there.

\smallskip

For the block~$G_{xy}$ we use the square of a normalized Schatten norm and a Hermitian dilation,
\begin{equation}
\label{e.M6.dilation}
Y_{xy}\coloneqq M^{-\nf18}\lVert G_{xy}\rVert_{16}^2\,,\qquad \mathcal K_{xy}\coloneqq\frac{1}{p(x,y)}\begin{pmatrix}0&G_{xy}\\G_{xy}^*&0\end{pmatrix}\,.
\end{equation}
Here~$\lVert\cdot\rVert_k$ is the unnormalized Schatten norm of order~$k$. Given~$C_{\rm op}>16$, let~$\lambda_{xy}>\lVert\mathcal K_{xy}\rVert$ solve
\begin{equation}
\label{e.M6.pole}
\frac{1}{2M}\Tr(\lambda_{xy}\Id-\mathcal K_{xy})^{-2}=(C_{\rm op}/16)^{-2}\,.
\end{equation}
The left side decreases strictly from infinity to zero, since the spectrum consists of the singular values of~$G_{xy}/p(x,y)$ and their negatives. The solution is smooth in the matrix entries. Jensen's inequality and comparison with the largest eigenvalue give
\begin{equation*}
C_{\rm op}/16\leq\lambda_{xy}\leq C_{\rm op}/16+\lVert\mathcal K_{xy}\rVert\,.
\end{equation*}
In particular,~$\lambda_{xy}\leq C_{\rm op}$ implies~$\lVert G_{xy}\rVert\leq C_{\rm op}p(x,y)$.

\smallskip

Let~$C_{\rm pos},C_{\rm mom}>4$ be the constants in the bounds on~$X_s^+$ and~$Y_{xy}$ below. We run the path up to the end of the range of Proposition~\ref{p.short} or the first equality in one of the following bounds, whichever comes first. We require~$\lVert H^\Lambda_s\rVert$ to be at most a sufficiently large fixed constant. We bound the distance in~\eqref{e.short} and, when~$\eta=0$, also the relative error~\eqref{e.M1.error}, by~$M^{-0.49}$. At all sites we require
\begin{equation}
\label{e.M6.stopping}
\left\{
\begin{aligned}
&\lvert g_x-\msc\rvert\leq M^{-0.49}\,,\qquad \lvert(X^{++}_s-K_s^{++})_{xy}\rvert\leq M^{-0.49} f(x,y)\,,\\
&(X_s^+)_{xy}\leq C_{\rm pos} f(x,y)\,,\qquad Y_{xy}\leq C_{\rm mom}f(x,y)\,,\qquad\lambda_{xy}\leq C_{\rm op}\,.
\end{aligned}
\right.
\end{equation}
We choose the constants in the order
\begin{equation*}
C_{\rm pos}\,,\qquad q\geq10003\,,\qquad C_{\rm mom}\,,\qquad C_{\rm op}\,,\qquad M_0\,.
\end{equation*}
We take~$C_{\rm pos}$ larger than four times the reference constant following~\eqref{e.M6.profile}. The working order~$q$ is sufficiently large depending on~$b,C_{\rm pos}$ and at least the prescribed order. We take~$C_{\rm mom}$ large depending on~$q$, then~$C_{\rm op}$ large depending on both. Below,~$C_q$ may depend on these choices, whereas~$C$ is independent of them. Only the threshold~$M_0$ needs to depend on~$D$. At~$s=0$ all bounds are strict by~$\msc+1/\msc=-z$ and~$S\one=\one$.

\smallskip

The solution cannot cease to exist before the stopping time. To see this, the trace bound gives~$ch^{-2}\one\leq\eta\one+\tau S\Im g\leq Ch^{-2}\one$. By the resolvent identity,
\begin{equation}
\label{e.M6.ward}
\Im G=G^*\diag(\eta\one+\tau S\Im g)G=G\diag(\eta\one+\tau S\Im g)G^*\,.
\end{equation}
Thus~$\lVert G\rVert\leq Ch^2$, and~\eqref{e.ward} holds also with~$(X_s^+)^{\mathrm t}$, by taking the block traces in both orders. In particular~$\lVert X_s^+\rVert\leq Ch^2$ by the row and column sums. The inverse of the Jacobian in the trace equation satisfies
\begin{equation}
\label{e.M6.jacobian}
\mathcal I\coloneqq(\Id-\tau X^{++}_s S)^{-1}\,,\qquad \lvert\mathcal I_{xy}\rvert\leq Ce^{-c\lvert x-y\rvert_\infty}+C_q\tau M^{-0.49} f(x,y)\,.
\end{equation}
Indeed, the reference inverse is~$(\Id-s\msc^2 S)(\Id-\msc^2 S)^{-1}$. The inverse of~$\Id-a\msc^2S$ has an exponentially decaying kernel uniformly for~$0\leq a\leq1$, by expansion in the contraction~$2S-\Id$ with ratio~$a\msc^2/(2-a\msc^2)$ of modulus bounded away from one in the bulk. Convolution with this kernel preserves the bound by~$C_qf$, by the polynomial bound on ratios of profiles. In the Neumann expansion about the reference, each further perturbation therefore contributes a factor at most~$C_q\tau M^{-0.49}h^2$ by~\eqref{e.M6.convolutions}. This gives~\eqref{e.M6.jacobian} and, for sufficiently large~$M$,
\begin{equation}
\label{e.M6.uniform}
\lVert\mathcal I\rVert+\tau\lVert X_s^+\rVert\leq C\,.
\end{equation}
Since~$-\Im(G^{-1})\succeq ch^{-2}\Id\succeq cM^{-2b}\Id$, compactness in finite volume, the implicit function theorem and uniqueness in Proposition~\ref{p.stability} give continuation up to and including the first equality. At~$\eta=0$ the relative error is also defined throughout. Indeed, the distance bound gives~$\tau\lVert X_s^+-K_s^+\rVert\leq M^{-0.49}$, so~$\Id+\tau X_s^+(\Id-S)$ is a small perturbation of a matrix bounded below by~$\Id$.

\subsection{The contribution of one site or bond}
\label{ss.M6.coefficients}

We estimate the stochastic differentials up to the stopping time of Section~\ref{ss.M6.stopping}. Write~$dH^\Lambda_s=\sum_\iota V_\iota\,dW_\iota$ in independent standard real Brownian motions. A group~$\mathcal A$ consists of the directions of one site or one unoriented bond. Let~$x_0$ be that site or one chosen endpoint, and~$S_{\mathcal A}$ the part of~$S$ on that site or on the two orientations of the bond, so that~$\sum_{\mathcal A}S_{\mathcal A}=S$. We write~$\langle Z\rangle_x=M^{-1}\Tr Z_{xx}$ for the normalized block trace and~$\lvert\cdot\rvert_{\mathcal A}$ for the Euclidean norm of scalar coefficients over the directions of~$\mathcal A$.

\smallskip

We use the covariance~\eqref{e.M2.covariance} and Lemma~\ref{l.M2.ito} from~$s=0$, with the notation of~\eqref{e.ito}. Denote the noise coefficients of~$g,G,X_s$ by~$\xi_\iota,\Phi_\iota,N_\iota$, respectively. For each group let~$b_{\mathcal A},\mathcal W_{\mathcal A}$ be the drifts of~$g,G$ from that group. Thus
\begin{equation}
\label{e.M6.noise}
\xi_\iota=-\mathcal I\langle GV_\iota G\rangle\,,\qquad \Phi_\iota=-G\bigl(V_\iota-\tau\diag(S\xi_\iota)\bigr)G\,.
\end{equation}
In the drift of~$G$ the quadratic variation with two factors~$V_\iota$ cancels the derivative of~$\tau$ in~\eqref{e.shifted}, since~$\sum_{\iota\in\mathcal A}V_\iota GV_\iota=\diag(S_{\mathcal A}g)$. Let~$\mathcal W_{\mathcal A}^0$ be the sum over~$\iota\in\mathcal A$ of the terms in
\begin{equation*}
G\bigl(V_\iota-\tau\diag(S\xi_\iota)\bigr)G\bigl(V_\iota-\tau\diag(S\xi_\iota)\bigr)G
\end{equation*}
containing at least one factor~$\xi_\iota$. Then
\begin{equation}
\label{e.M6.drifts}
b_{\mathcal A}=\mathcal I\langle\mathcal W_{\mathcal A}^0\rangle\,,\qquad \mathcal W_{\mathcal A}=\mathcal W_{\mathcal A}^0+\tau G\diag(Sb_{\mathcal A})G\,.
\end{equation}
For the second resolvent we use these same coefficients for the repeated parameter and their adjoints for the conjugate parameter. The noise~$N_\iota$ is the sum of the two terms in~\eqref{e.shifted} obtained by replacing one resolvent by its noise coefficient. Denote by~$\Psi_{\mathcal A}$ the analogous sum with one drift, plus the terms with noise in both positions summed over~$\iota\in\mathcal A$, omitting the product with two unmodified directions~$V_\iota$. This last product gives~$X_sS_{\mathcal A}X_s$, so that
\begin{equation}
\label{e.M6.two}
dX_s=\sum_\iota N_\iota\,dW_\iota+\Bigl(X_sSX_s+\sum_{\mathcal A}\Psi_{\mathcal A}\Bigr)\,ds\,.
\end{equation}

\begin{lemma}
\label{l.M6.group}
Up to the stopping time, for either choice of the second resolvent and every group~$\mathcal A$ with chosen site~$x_0$,
\begin{equation}
\label{e.M6.group}
\left\{
\begin{aligned}
&\lvert\xi(x)\rvert_{\mathcal A}+M\sqrt h\,\lvert b_{\mathcal A}(x)\rvert\leq C_qM^{-1}f(x,x_0)\,,\\
&\lvert N(x,y)\rvert_{\mathcal A}+M\sqrt h\,\lvert\Psi_{\mathcal A}(x,y)\rvert\leq C_qM^{-1}p(x,x_0)p(y,x_0)p(x,y)\,,\\
&\lVert(\mathcal W_{\mathcal A})_{xy}\rVert\leq C_qM^{-2}h^{-\nf12}p(x,x_0)p(y,x_0)\,.
\end{aligned}
\right.
\end{equation}
\end{lemma}

\begin{proof}
The diagonal terms in~\eqref{e.M6.noise} are spread over the cube. We use two bounds on the sum that arises when one of them is inserted between two resolvents. In the drift it is important to perform the Gaussian contraction before taking norms.

\smallskip

\emph{Step 1.} For the three sites in~\eqref{e.M6.group} let
\begin{equation}
\label{e.M6.three}
\mathcal S(x,y)\coloneqq\sum_u f(x_0,u)p(x,u)p(u,y)\leq C_q\min\bigl(h^2p(x,x_0)p(y,x_0),h^{\nf32}p(x,y)\bigr)\,.
\end{equation}
Indeed, weighted Cauchy--Schwarz and~\eqref{e.M6.convolutions} give the product of~$C_q\min(\sqrt h,hp(x,x_0))$ and the analogous bound at~$y$. One distance from~$x_0$ is at least half the distance between~$x$ and~$y$, which gives the second bound.

\smallskip

\emph{Step 2.} The covariance of~\ref{a.H} gives
\begin{equation*}
\sum_{\iota\in\mathcal A}\lvert\langle GV_\iota G\rangle_x\rvert^2=M^{-3}\sum_{a,a'}(S_{\mathcal A})_{aa'}\lVert G_{a'x}G_{xa}\rVert_{\rm HS}^2\leq C_qM^{-2}f(x,x_0)^2\,.
\end{equation*}
Here we used~$\lVert G_{xy}\rVert\leq C_{\rm op}p(x,y)$ and the bound~$\sqrt M$ for the ratio of Hilbert--Schmidt to operator norm. Applying~$\mathcal I$ and then~$S$ preserves the bound by~$C_qM^{-1}f(\cdot,x_0)$ on the Euclidean norm, by~\eqref{e.M6.jacobian} and~\eqref{e.M6.convolutions}. In the normalized trace for~$N_\iota(x,y)$, the term with~$V_\iota$ has one more block, bounded by~$C_{\rm op}p(x,y)$. The diagonal term is bounded in Euclidean norm by~$C_qM^{-1}\tau\mathcal S(x,y)p(x,y)$. The first bound in~\eqref{e.M6.three} and~$\tau h^2\leq1$ give the two noise estimates.

\smallskip

\emph{Step 3.} For a matrix~$Z$ on~$\ell^2(\Lambda;\C^M)$ the contraction in the mixed terms is
\begin{equation*}
\sum_{\iota\in\mathcal A}(V_\iota)_{aa'}\Tr(ZV_\iota)=M^{-1}(S_{\mathcal A})_{aa'}Z_{aa'}\,.
\end{equation*}
Thus the part of~$(\mathcal W_{\mathcal A}^0)_{xy}$ with the unmodified direction on the left is
\begin{equation}
\label{e.M6.mixed}
\frac{\tau}{M^2}\sum_{a,a',u,v}(S_{\mathcal A})_{aa'}(S\mathcal I)_{uv}G_{xa}G_{av}G_{va'}G_{a'u}G_{uy}\,.
\end{equation}
The sum in~$v$ of the norms of the two middle blocks multiplied by~$\lvert(S\mathcal I)_{uv}\rvert$ is bounded by~$C_qf(x_0,u)$, as in Step~2. The remaining sum in~$u$ is bounded by~$C_q(f^{\nf32}*p)(x_0,y)$. By~\eqref{e.M6.convolutions},~\eqref{e.M6.mixed} is bounded in norm by~$C_qM^{-2}h^{-\nf12}p(x,x_0)p(y,x_0)$. Placing the unmodified direction on the right interchanges the two ends of this estimate.

For the term with two diagonal factors, apply Cauchy--Schwarz in~$\iota$. The vector with entries~$p(x,u)f(x_0,u)$ has norm at most~$C_q\sqrt h\,p(x,x_0)$ by the estimate on~$f^2*f$. Between this vector and its counterpart at~$y$ the matrix~$p$ has norm at most~$Ch^{\nf52}$ by~\eqref{e.M6.sums}. The factor~$\tau^2$ gives~$\tau^2 h^{\nf72}\leq h^{-\nf12}$, as required. Taking the normalized diagonal trace and applying~\eqref{e.M6.jacobian} proves the bound for~$b_{\mathcal A}$. Its contribution in~\eqref{e.M6.drifts} is bounded by~$C_qM^{-2}h^{-\nf12}\tau\mathcal S(x,y)$, proving the last line of~\eqref{e.M6.group}.

\smallskip

\emph{Step 4.} Inserting this drift at one position of the two-resolvent matrix gives the extra factor~$C_{\rm op}p(x,y)$. In the quadratic variation with just one diagonal factor, the contraction of Step~3 gives the bound
\begin{equation*}
C_qM^{-2}\tau p(x,x_0)p(y,x_0)\mathcal S(x,y)\,.
\end{equation*}
Indeed, the two blocks from the unmodified direction end at~$x$ and~$y$, the two inside the trace coefficient sum to~$C_q f(x_0,u)$ as in~\eqref{e.M6.mixed}, and the other resolvent gives~$p(x,u)p(u,y)$. This uses the same contraction for the adjoint, since~$V_\iota$ is Hermitian. Apply the second bound in~\eqref{e.M6.three}. With two diagonal factors the bound is~$C_qM^{-2}\tau^2\mathcal S(x,y)^2$ by Cauchy--Schwarz in~$\iota$. Using one bound of~\eqref{e.M6.three} on each factor proves the remaining estimate.
\end{proof}

There are at most seven groups with the same chosen site. Summing the estimates of Lemma~\ref{l.M6.group} and applying Lemma~\ref{l.M6.profiles} yields
\begin{equation}
\label{e.M6.entries}
\left\{
\begin{aligned}
&\sum_\iota\lvert\xi_\iota(x)\rvert^2\leq C_qh/M^2\,,\qquad\sum_{\mathcal A}\lvert b_{\mathcal A}(x)\rvert\leq C_qh^{\nf32}/M^2\,,\\
&\Bigl(\sum_\iota\lvert N_\iota(x,y)\rvert^2\Bigr)^{\nf12}\leq C_qhf(x,y)/M\,,\qquad\sum_{\mathcal A}\lvert\Psi_{\mathcal A}(x,y)\rvert\leq C_qh^2f(x,y)/M^2\,.
\end{aligned}
\right.
\end{equation}
In the second line the sums of squared and unsquared products of three profiles give~$f(x,y)(f*f)(x,y)$ and~$p(x,y)(p*p)(x,y)$, respectively. For a family of matrices~$(B_\iota)$ let
\begin{equation*}
\mathcal V(B)\coloneqq\max\Bigl(\Bigl\lVert\sum_\iota B_\iota B_\iota^*\Bigr\rVert,\Bigl\lVert\sum_\iota B_\iota^*B_\iota\Bigr\rVert\Bigr)\,.
\end{equation*}
For every collection~$\mathcal B$ of groups we obtain
\begin{equation}
\label{e.M6.summed}
\mathcal V(N)^{\nf12}\leq C_qh^3/M\,,\qquad \Bigl\lVert\sum_{\mathcal A\in\mathcal B}\Psi_{\mathcal A}\Bigr\rVert\leq C_qh^4/M^2\,.
\end{equation}
Indeed, the triangle inequality in the direction index bounds the norm of the matrix formed by stacking the~$N_\iota$ by the norm of the matrix of entrywise Euclidean norms in~\eqref{e.M6.entries}. The same holds for the adjoints. Schur's test gives both estimates, also on restricting the noise to a subcollection.

\subsection{Comparison with the deterministic evolution}
\label{ss.M6.comparison}

We use Lemma~\ref{l.M2.maximal}. For a stopped matrix martingale starting from zero with noise coefficients~$B_\iota$ of size~$n_1\times n_2$, a deterministic bound~$\mathcal V(B)\leq a(s)$ gives, for~$u>0$,
\begin{equation}
\label{e.M6.maximum}
\P\biggl[\sup_{s'}\Bigl\lVert\int^{s'}\sum_\iota B_\iota\,dW_\iota\Bigr\rVert\geq u\Bigl(\int a(s)\,ds\Bigr)^{\nf12}\biggr]\leq(n_1+n_2)e^{-u^2/2}\,,
\end{equation}
where the integrals start at the left endpoint of the interval and the integral of~$a$ over it is positive. We take~$u=M^{0.48}$. In this subsection we may therefore make polynomially many comparisons in~$n+M$, with total exceptional probability at most~$(n+M)^{C_q}\exp(-cM^{0.96})$.

\smallskip

Since~$ds=2h^{-3}\,dh$, the bounds on the bracket and the absolute drift of~$g_x$ in~\eqref{e.M6.entries} both integrate to at most~$C_qM^{-2}$. Hence, up to the stopping time,
\begin{equation}
\label{e.M6.trace}
\max_x\lvert g_x-\msc\rvert\leq C_qM^{-0.52}\,.
\end{equation}
Partition the time interval deterministically by doubling the length from~$h(0)=(1+\eta)^{-\nf12}$, shortening the last interval if necessary. There are at most~$C_b(1+\log M)$ intervals. On each one,~$\int h^2\,ds\leq2\log2$, and the profile at the right endpoint is at most~$2^q$ times the profile at every earlier time in that interval.

\begin{lemma}
\label{l.M6.repeated}
Outside an event of probability at most~$(n+M)^{C_q}\exp(-cM^{0.96})$, up to the stopping time,
\begin{equation}
\label{e.M6.repeated}
\lvert(X_s^{++}-K_s^{++})_{xy}\rvert\leq C_qM^{-0.52}(1+\log M)f_h(x,y)\,.
\end{equation}
On the same event, for both choices of the second resolvent and every two times~$s_a\leq s$ up to the stopping time,
\begin{equation}
\label{e.M6.forcing}
\Bigl\lvert\Bigl(X_s-X_{s_a}-\int_{s_a}^s X_uSX_u\,du\Bigr)_{xy}\Bigr\rvert\leq C_qM^{-0.52}(1+\log M)f_h(x,y)\,.
\end{equation}
\end{lemma}

\begin{proof}
For~\eqref{e.M6.forcing} we apply~\eqref{e.M6.maximum} to each entry of the martingale in~\eqref{e.M6.two} on each doubling interval. By~\eqref{e.M6.entries} the square root of the integrated bracket is at most~$C_qM^{-1}$ times the profile~$f$ at the right endpoint, and the integrated absolute drift other than~$X_sSX_s$ satisfies the same bound with~$M^{-2}$. The difference at two times is bounded by twice the maximum from the left endpoint. Summing and using monotonicity of~$f_h$ in~$h$ gives~\eqref{e.M6.forcing} simultaneously in both times.

For the repeated parameter, let~$Z=X_s^{++}-K_s^{++}$ and~$\Xi_s\coloneqq\Id-s\msc^2 S$. The identities~$\partial_s K_s^{++}=K_s^{++}SK_s^{++}$ and~$\Xi_sK_s^{++}=K_s^{++}\Xi_s=\msc^2\Id$ give
\begin{equation*}
d(\Xi_sZ\Xi_s)=\sum_\iota\Xi_sN_\iota\Xi_s\,dW_\iota+\Xi_s\Bigl(ZSZ+\sum_{\mathcal A}\Psi_{\mathcal A}\Bigr)\Xi_s\,ds\,.
\end{equation*}
Both terms linear in~$Z$ have canceled. The factors~$\Xi_s$ have range one and bounded absolute row and column sums. The same calculation as for~\eqref{e.M6.forcing} applies, with the additional drift bounded entrywise by~$C_q M^{-0.98}h^2 f$ by~\eqref{e.M6.stopping} and~\eqref{e.M6.convolutions}. At time zero~$Z=0$. Convolution on both sides with the exponentially decaying kernels of~$\Xi_s^{-1}$ proves~\eqref{e.M6.repeated}.
\end{proof}

For the conjugate pair the analogous inverse grows with~$h$. Instead, we continue from the current time to a fixed horizon~$s'$ in the same doubling interval. The drift~$X_s^+SX_s^+$ then cancels exactly, including its part quadratic in the error. To sum the estimates over intervals we need a relative bound, which we obtain by using both cancellations of the centered matrix before summing over the groups of directions.

\smallskip

Consider an interval starting at~$s_a$ with length~$h_0=h(s_a)$. For~$s_a\leq s\leq s'$ let~$u=s'-s$,~$\tau'=1-s'$ and
\begin{equation}
\label{e.M6.continued}
\mathcal Y=(\Id-uX_s^+S)^{-1}X_s^+=X_s^+(\Id-uSX_s^+)^{-1}\,.
\end{equation}
We recall the matrices of~\eqref{e.M1.transform}--\eqref{e.M1.reference} on singletons, evaluated at~$(\Im g,\mathcal Y)$ with parameter~$\tau'$. Denote the energy defining the relative norm by~$\mathcal E_{\tau',\eta}$. Thus
\begin{equation*}
\mathcal E_{\tau',\eta}=(\Id-S+\eta\Id)\bigl(\Id-S+(\eta+\tau')\Id\bigr)^{-1}\,,\qquad \T=\frac{\eta\Id+\tau'\diag(\Im g)}{\eta+\tau'\Im\msc}\,.
\end{equation*}
The relative norm~$\lVert\cdot\rVert_{\tau'}$ is the operator norm after multiplication by~$\mathcal E_{\tau',\eta}^{-\nf12}$ on both sides, restricted at~$\eta=0$ to matrices with zero row and column sums and taken on the orthogonal complement of constants. The matrix in the distance and its centered part are
\begin{equation}
\label{e.M6.centred}
\left\{
\begin{aligned}
&C_{\tau'}=\bigl(\Id+S(\T-\Id)\bigr)^{\mathrm t}(\Id-\tau'\mathcal Y S)\T\,,\\
&C^\circ_{\tau'}=C_{\tau'}-\frac{\eta}{\eta+\tau'\Im\msc}\T\,.
\end{aligned}
\right.
\end{equation}
At~$\eta=0$ let~$\mathcal C_{\tau'}$ and~$\mathcal U_{\tau'}$ be the real comparison matrix and its reference form, respectively. For every site vector~$w$ we have
\begin{equation}
\label{e.M6.real}
\left\{
\begin{aligned}
&\mathcal C_{\tau'}=\T^{\mathrm t}\bigl(\Id-(\Id+\tau'\mathcal Y(\Id-S))^{-1}\tau'\mathcal Y\bigr)\T\,,\\
&\langle w,\mathcal U_{\tau'}w\rangle=\min_{w'}\bigl\{\lVert\T(w-w')\rVert^2+(\tau')^{-1}\langle w',(\Id-S)w'\rangle\bigr\}\,.
\end{aligned}
\right.
\end{equation}
The minimum is over site vectors. The relative error is the relative norm of~$\mathcal C_{\tau'}-\mathcal U_{\tau'}$ with respect to~$\mathcal U_{\tau'}$. In particular the reference form varies with the trace. See~\eqref{e.M1.distance},~\eqref{e.M1.error} and~\eqref{e.M1.minimum}.

\begin{lemma}
\label{l.M6.relative}
From the beginning of each doubling interval to every time reached in it, the distance of the actual data to the continuation of the initial data of the interval is at most~$C_qM^{-0.516}$. At~$\eta=0$ the difference of the two matrices~$\mathcal C$ in the relative norm at the time reached is also at most~$C_qM^{-0.516}$. The estimates hold simultaneously up to the stopping time outside an event of probability at most~$(n+M)^{C_q}\exp(-cM^{0.96})$.
\end{lemma}

\begin{proof}
We first estimate the noise and drift in operator norm for each collection of groups. We pass to relative norms on boxes a little larger than~$h_0$. An error small in a power of~$M$ on each box would still be too large if summed over the whole cube, since~$n$ can be exponential in a power of~$M$. We therefore localize at two different distances.

\smallskip

\emph{Step 1.} We keep~$s'$ fixed. For each of~$h_0^{-2}\mathcal Y,C^\circ_{\tau'}$ and, at~$\eta=0$,~$\mathcal C_{\tau'}$, let~$B_\iota$ be its noise coefficients and~$D_{\mathcal A}$ its drifts from the individual groups. For every collection~$\mathcal B$,
\begin{equation}
\label{e.M6.horizon}
\mathcal V(B)^{\nf12}\leq C_qh_0/M\,,\qquad \Bigl\lVert\sum_{\mathcal A\in\mathcal B}D_{\mathcal A}\Bigr\rVert\leq C_qh_0^2/M^2\,.
\end{equation}
Indeed,~$u\lVert K_s^+ S\rVert\leq uh^2=1-h^2/h(s')^2\leq3/4$, since~$\lvert\msc\rvert^{-2}=1+\eta/\Im\msc\geq1+\eta$. The distance bound gives~$u\lVert X_s^+-K_s^+\rVert\leq M^{-0.49}$. Both inverses in~\eqref{e.M6.continued} have norm at most eight, and~$\lVert\mathcal Y-K_{s'}^+\rVert\leq CM^{-0.49}h_0^2$ by subtraction. At~$\eta=0$ the inverse in~\eqref{e.M6.real} has norm at most two, by perturbation from the reference where~$K_{s'}^+(\Id-S)$ is positive semidefinite.

Write~$R_1,R_2$ for the left and right inverse factors of~\eqref{e.M6.continued}. Differentiating that identity in~\eqref{e.M6.two} gives
\begin{equation}
\label{e.M6.differential}
d\mathcal Y=\sum_\iota R_1N_\iota R_2\,dW_\iota+R_1\Bigl(\sum_{\mathcal A}\Psi_{\mathcal A}+u\sum_\iota N_\iota S R_1N_\iota\Bigr)R_2\,ds\,.
\end{equation}
The derivative in~$u$ in~\eqref{e.M6.continued} cancels the principal drift since~$du=-ds$. The norm of the last sum, including~$u$, is at most~$Cu\mathcal V(N)$, also for a subset of directions, by multiplication of a row and a column of matrices. Hence~\eqref{e.M6.summed} gives~\eqref{e.M6.horizon} for~$h_0^{-2}\mathcal Y$. For~$\T$ it follows from the first line of~\eqref{e.M6.entries}, since its variations are diagonal and~$\tau'/(\eta+\tau'\Im\msc)\leq C$. In~\eqref{e.M6.centred} and~\eqref{e.M6.real} every occurrence of~$\mathcal Y$ has a factor~$\tau'\leq h_0^{-2}$. All undifferentiated factors are bounded. The product rule and differentiation of an inverse, which inserts the negative of its differential between two inverse factors, give~\eqref{e.M6.horizon}. The quadratic terms, including the second variation of the inverse, are bounded by the product of the two square roots of~$\mathcal V$ by the same row and column inequality.

\smallskip

\emph{Step 2.} Both the row and column sums of each noise coefficient and of each separate group drift of~$C^\circ_{\tau'}$ and~$\mathcal C_{\tau'}$ vanish. This is the cancellation of Lemma~\ref{l.M2.cancellation}. The reason for the assertion about the drift is that the two Ward identities for the continued matrix depend on the difference~$\tau S-uS=\tau'S$. In the generator of a single group, decrease each of the two matrices~$\tau S,uS$ at rate~$S_{\mathcal A}$. Their difference is unchanged and the two contractions canceled in~\eqref{e.M6.drifts} and~\eqref{e.M6.differential} are exactly those for this group. Differentiating the zero sums of the centered expressions therefore gives both cancellations separately.

Partition the chosen sites of the groups into boxes of sides comparable to~$h_0 M^{0.002}$, using the whole cube if smaller. For each box~$\Lambda'$ let~$Y_{\Lambda'}$ be the increment obtained by integrating only the coefficients assigned to that box, for either centered expression. By~\eqref{e.M6.horizon},~\eqref{e.M6.maximum} and~$s'-s_a\leq h_0^{-2}$, simultaneously for every box and all integration endpoints up to~$s'$ and the stopping time,
\begin{equation}
\label{e.M6.box}
\lVert Y_{\Lambda'}\rVert\leq C_q M^{-0.52}\,.
\end{equation}
For~$h_0^{-2}\mathcal Y$ the same estimate with all groups together already bounds the required increment, since~$\eta+\tau'\leq h_0^{-2}$.

\smallskip

\emph{Step 3.} We specify the spatial approximations for the coefficients in Step~2. We apply Lemma~\ref{l.M2.locality}. If the absolute block sums in both orientations of~$G$ outside distance~$r$ are at most~$W^{-N}$, the coefficients from a single group are supported, up to an error~$W^{-N_0}$, within distance~$Cr(1+\log W)^C$ of its chosen site in both indices. Here~$W=M$ or~$n+M$, and for each fixed~$N_0$ we take~$N$ sufficiently large. The error is measured entrywise in the Euclidean norm of the noise coefficients of the group and in absolute value for its drift. Indeed,~$\lVert G\rVert\leq Ch^2\leq CM^{2b}$, and the matrices inverted after~$G$ in~\eqref{e.M6.jacobian},~\eqref{e.M6.continued} and~\eqref{e.M6.real} and their inverses have bounded norms. A polynomial of degree~$O_{N_0}(1+\log W)$ in a band approximation and its adjoint suffices for each such inverse, by the geometric series for the inverse of the positive square after scaling. The number of inversions is fixed. Each differentiated term contains a direction of the group, there are at most~$2M^2$ such directions, and the grid consists of singletons. Thus the powers needed in this approximation depend on~$b$ and the desired precision, independently of the order~$q$.

For the larger distance we use exponential conjugation of the range-one inverse, with~$\lVert G\rVert\leq Ch_0^2$ and bounded off-diagonal blocks of~$H^\Lambda_s$. It gives
\begin{equation*}
\lVert G_{xy}\rVert\leq Ch_0^2\exp\bigl(-c\lvert x-y\rvert_\infty/(1+h_0^2)\bigr)\,.
\end{equation*}
Beyond~$M^{3b+5}$ both absolute block sums are smaller than every prescribed power of~$(n+M)^{-1}$, since~$\log(n+M)\leq2M^{0.95}$. After the inversions the enlargement has radius at most~$M^{k}$ for a fixed sufficiently large~$k$ depending only on~$b$, since each inversion increases the width by at most a constant times~$1+\log(n+M)$. Take~$k>b+2$.

For the smaller distance, shell summation using~$\lVert G_{xy}\rVert\leq C_{\rm op}p(x,y)$ gives
\begin{equation*}
\sup_x\sum_{\lvert x-y\rvert_\infty>h_0M^{0.001}}\lVert G_{xy}\rVert\leq C_qh_0^{\nf52}M^{-0.001(q-5)/2}\,,
\end{equation*}
and the same bound for the columns. We take~$N_0=30k+3$ in the approximation with~$W=M$, then~$N$ as above, and~$q>5+2000(N+5b/2)$. This gives the required precision on increasing~$M$. The enlargement by~$Ch_0M^{0.001}(1+\log M)^C$ fits in a fixed enlargement of each box of Step~2.

\smallskip

\emph{Step 4.} We use these two approximations without destroying the cancellations. Fix~$o\in\Lambda'$ and split~$Y_{\Lambda'}$ into parts anchored at~$o$ (Definition~\ref{d.M2.anchor}), according as both sites are in the first enlargement, both are in the second but not both in the first, or one lies outside the second. For each tail entry,~\eqref{e.M6.maximum} and integration of the drift give at most~$C M^{0.48}$ times the coefficient error of Step~3 times the number of groups in the box. This estimate holds simultaneously for the polynomial list of entries and boxes. We apply Corollary~\ref{c.M2.entries} with~$\mathscr E=\mathcal E_{\tau',\eta}$ and~$r=h_0$, which is admissible by~\eqref{e.M1.floor}.

For the middle parts, the numbers of pairs per box, groups per box and overlapping enlarged boxes are at most~$CM^{6k},CM^{3k},CM^{3k}$, respectively. The squared ratio~$(n_2/h_0)^2$ in~\eqref{e.M2.entries.bound} is at most~$CM^{2k}$. Thus the precision~$M^{-30k-3}$ gives a total relative norm at most~$CM^{-2}$, and an operator norm at most~$CM^{-2}$ per box. For the outer parts we can sum over all sites and groups, using~$\lVert\mathcal E_{\tau',\eta}^{-1}\rVert\leq Cn^2$ on its support, by~$\eta\geq n^{-2}$ or the Poincar\'e inequality off constants at~$\eta=0$. There are at most~$Cn^9$ entry pairs counted with their groups. Taking precision~$(n+M)^{-20}$ gives the same two bounds. By subtraction in~\eqref{e.M6.box}, the first parts therefore have norm at most~$C_qM^{-0.52}$ per box. Their boxes have bounded overlap. Applying~\eqref{e.M2.entries.bound} with~$n_1\leq Ch_0M^{0.002}$ gives the desired bound~$C_qM^{-0.516}$.

\smallskip

\emph{Step 5.} Let~$\delta$ denote the difference of the data at two integration endpoints, continued to the same horizon. The diagonal subtracted in~\eqref{e.M6.centred} changes in relative norm by at most~$C\lVert\delta\Im g\rVert_\infty$, by the second bound in~\eqref{e.M1.diagonal}. By~\eqref{e.M6.trace} both this change and the trace contribution to the distance are bounded by~$C_qM^{-0.52}$.

For each doubling interval take a deterministic mesh of horizons including its endpoints, of spacing at most~$(n+M)^{-k'}$ for a sufficiently large fixed integer~$k'$. All the preceding estimates hold up to every mesh horizon, with the indicated joint exceptional probability. For a time reached in the interval use the next mesh point as horizon, ending the integration at the time reached. In both expressions being compared, vary only the horizon down to that time, keeping their respective data fixed. The derivatives in the horizon of~\eqref{e.M6.continued}--\eqref{e.M6.real} for the continued matrix and the two comparison matrices are bounded by a fixed power of~$n+M$ by Step~1,~$\eta+\tau'\geq M^{-2b}$ and Lemma~\ref{l.M2.derivatives}. Lemma~\ref{l.M2.mesh} with~$a=\eta$ therefore allows an error at most~$M^{-2}$ on taking~$k'$ sufficiently large. At the new horizon the later data are unchanged by continuation, which proves the lemma.
\end{proof}

We next sum the comparisons of Lemma~\ref{l.M6.relative} by the second assertion of Proposition~\ref{p.continuation}, at the preceding doubling times, including time zero, and the given time. In each comparison both data are in the neighborhood of Proposition~\ref{p.continuation}, by the distance bound up to the stopping time and the lemma. The data at zero continue to the reference, so
\begin{equation}
\label{e.M6.distance}
\dist\bigl((\Im g,X_s^+),(\Im\msc\one,K_s^+)\bigr)\leq C_qM^{-0.516}(1+\log M)\,.
\end{equation}
At~$\eta=0$ apply Corollary~\ref{c.M1.real.chain} at the same times. Its hypotheses hold for the data and their continuations by the bounds~$M^{-0.49}$ on the distance and the relative error, Proposition~\ref{p.continuation} and~\eqref{e.M6.trace}. At the junction the two transforms~$\T$ differ by at most~$C_qM^{-0.52}$ by~\eqref{e.M6.trace}. By Lemma~\ref{l.M6.relative} each~$\delta_j$ is at most~$C_qM^{-0.516}$. The relative error starts at zero and satisfies the same bound as the right side of~\eqref{e.M6.distance}.

\smallskip

For~$Z=X_s^+-K_s^+$ the distance bound up to the stopping time gives~$\lVert Z\rVert\leq M^{-0.49}h^2$. Multiplying its entries by~$((x_i-y_i)/h)^{10000}$ gives a matrix of norm at most~$C_qh^2$ by~\eqref{e.M6.stopping}, shell summation and Schur's test, since~$q\geq10003$. We use the interpolation inequality~\eqref{e.interp} of Lemma~\ref{l.M2.interp} on the site matrix tensored with~$\Id$ on the orbitals. This bounds each displacement error by
\begin{equation*}
C_qM^{-0.49(1-200/10000)}=C_qM^{-0.4802}\leq M^{-0.47}\,.
\end{equation*}

\subsection{Bounds on individual blocks}
\label{ss.M6.blocks}

The trace of~$G_{xy}G_{xy}^*$ controls the average of the squared singular values. A bound on the largest one obtained directly from this trace would lose a factor~$M$ in the square. We first control the higher moment in~\eqref{e.M6.dilation}. We then use this moment only on the part of the spectrum close to~$\lambda_{xy}$ in~\eqref{e.M6.pole}.

\begin{lemma}
\label{l.M6.bracket}
For each block~$G_{xy}$, the brackets~$\sum_\iota(\Phi_\iota)_{xy}(\Phi_\iota)_{xy}^*$ and~$\sum_\iota(\Phi_\iota)_{xy}^*(\Phi_\iota)_{xy}$ of~\eqref{e.M6.noise} are bounded in the positive semidefinite order by a constant times, respectively,
\begin{equation}
\label{e.M6.bracket}
\sum_{a,a'}S_{aa'}(X_s^+)_{a'y}G_{xa}G_{xa}^*\,,\qquad \sum_{a,a'}S_{aa'}(X_s^+)_{xa}G_{a'y}^*G_{a'y}\,.
\end{equation}
In operator norm and in the normalized Schatten norm~$M^{-\nf18}\lVert\cdot\rVert_8$, respectively, both brackets are bounded on the far interval by
\begin{equation}
\label{e.M6.farbrackets}
CC_{\rm op}^2 h^2 f(x,y)\,,\qquad CC_{\rm mom}h^2 f(x,y)\,,
\end{equation}
and on the near interval by
\begin{equation}
\label{e.M6.nearbrackets}
CC_{\rm op}^{\nf32}h\,,\qquad CC_{\rm mom}^{\nf34}h\,.
\end{equation}
For every pair of unit vectors~$\psi,\psi'\in\C^M$, at all times up to the stopping time,
\begin{equation}
\label{e.M6.scalar}
\sum_\iota\bigl\lvert\psi^*(\Phi_\iota)_{xy}\psi'\bigr\rvert^2\leq\frac{CC_{\rm op}^4}{M}(f*f)(x,y)\,,\qquad\Bigl\lVert\sum_{\mathcal A}(\mathcal W_{\mathcal A})_{xy}\Bigr\rVert\leq\frac{C_q}{M^2}\min(h^{\nf32},h^2p(x,y))\,.
\end{equation}
\end{lemma}

\begin{proof}
By~\eqref{e.M6.uniform} the positive and rank-one bracket estimates of Lemma~\ref{l.M2.bracket} apply at order zero with constants independent of~$q,C_{\rm mom},C_{\rm op}$. Applying the positive estimates to~$GP_yG^*$ and~$G^*P_xG$ gives~\eqref{e.M6.bracket}. For the scalar variance, the rank-one estimate gives the upper bound
\begin{equation*}
\frac{C}{M}\sum_{a,a'}S_{aa'}\lVert G_{xa}\rVert^2\lVert G_{a'y}\rVert^2\,.
\end{equation*}
Moving an endpoint by one step gives the first bound of~\eqref{e.M6.scalar}. Summing the last line of~\eqref{e.M6.group} and applying the bound on~$p*p$ gives the second. On the far interval,~\eqref{e.M6.farbrackets} follows from~\eqref{e.M6.far} using~\eqref{e.M6.stopping} and~$M^{-\nf18}\lVert G_{xa}G_{xa}^*\rVert_8=Y_{xa}$.

For the first matrix in~\eqref{e.M6.bracket} consider the unweighted sum over~$\lvert a-y\rvert_\infty\leq r$. By~\eqref{e.M6.ward} the sum over all~$a$ is bounded above by~$Ch^2\Im G_{xx}$. Also~$\sum_{\lvert a-y\rvert_\infty\leq r} f(x,a)\leq C(1+r)^2$, by summing inside distance~$2(1+r)$ of~$x$ and using the volume bound for the rest. We thus have the respective bounds in the two norms
\begin{equation*}
C\min\bigl(C_{\rm op}^2(1+r)^2,C_{\rm op}h^2\bigr)\,,\qquad C\min\bigl(C_{\rm mom}(1+r)^2,\sqrt{C_{\rm mom}}h^2\bigr)\,.
\end{equation*}
For the second we used~$M^{-\nf18}\lVert\Im G_{xx}\rVert_8\leq\sqrt{Y_{xx}}$ by H\"older's inequality. On a dyadic shell about~$y$ the weight~$\sum_{a'}S_{aa'}(X_s^+)_{a'y}$ is bounded by~$C/(1+r)$. Summing the two geometric series on either side of~$1+r=h/\sqrt{C_{\rm op}}$ in the first estimate and~$1+r=h/C_{\rm mom}^{\nf14}$ in the second gives~\eqref{e.M6.nearbrackets}. When the dividing value is below one, the Ward bound alone suffices. For the other bracket use the column sum in~\eqref{e.M6.ward} and shells about~$x$.
\end{proof}

For the rest of this subsection fix the block and omit~$x,y$ in~$Y,\mathcal K,\lambda,f,p$. On the near interval~$h\geq c_q(1+\lvert x-y\rvert_\infty)$ and~$f$ is comparable to~$(1+\lvert x-y\rvert_\infty)^{-1}$ with constants depending on~$q$. Thus, using~$ds=2h^{-3}\,dh$, we have
\begin{equation}
\label{e.M6.integral}
\int_{\rm near}\Bigl(\frac h f+\frac{h^{\nf32}}{\sqrt f}\Bigr)\,ds\leq C_q\,.
\end{equation}
In~\eqref{e.M6.integral} and in bounds that determine the choice of~$C_{\rm mom},C_{\rm op}$, the constant~$C_q$ depends only on the order in addition to the stated dependence of~$C$. Terms tending to zero with~$M$ may depend on all fixed choices.

\begin{lemma}
\label{l.M6.moment}
For~$q$ sufficiently large and~$C_{\rm mom}$ sufficiently large depending on~$q$, with~$C_{\rm op}$ fixed afterwards, we have~$Y\leq C_{\rm mom} f/2$ up to the stopping time, outside an event of probability at most~$C\exp(-cM/(1+\log M))$ for each block. Here~$c$ may depend on all the fixed choices.
\end{lemma}

\begin{proof}
We apply the Schatten norm It\^o inequality of Section~\ref{s.M2}, stated in~\eqref{e.schattenito}, with exponent eight. After normalization the nuclear norm of the gradient of~$Y$ is at most~$2\sqrt Y$. By singular value decomposition and the triangle inequality in~$\iota$, the bracket of~$Y$ is therefore bounded by~$4Y$ times the scalar variance bound of~\eqref{e.M6.scalar}. The first derivative against the drift is bounded by~$2\sqrt Y$ times the second bound of~\eqref{e.M6.scalar}. The second derivative contributes at most a constant times the larger normalized Schatten bound in Lemma~\ref{l.M6.bracket}. The integrated inequality holds through zeros of the block.

For the ratio~$Y/(C_{\rm mom} f)$ the drift on the far interval is thus bounded above by
\begin{equation*}
h^2\Bigl(C+o_M(1)-\frac q4\,\frac{Y}{C_{\rm mom}f}\Bigr)\,.
\end{equation*}
Indeed, the second derivative uses~\eqref{e.M6.farbrackets}, the first derivative contributes at most a fixed multiple of~$M^{-2}h^2$ for the chosen constants, and the negative term is from~\eqref{e.M6.far}. Take~$q$ large enough that the drift is nonpositive when the ratio is at least~$1/32$. The ratio starts at zero if this interval is nonempty, since~$x\ne y$. Reaching~$1/16$ requires a martingale oscillation of at least~$1/32$ since the last crossing of~$1/32$, hence an increment of at least~$1/64$ from the start. By~\eqref{e.M6.far} the bracket density of the ratio is bounded by a fixed multiple of~$h^2/M$, hence the integrated bracket by a fixed multiple of~$(1+\log M)/M$. The asserted probability follows from~\eqref{e.M6.maximum}.

On the near interval we discard the nonpositive term from differentiation of~$1/f$. The integrated upper bound on the drift is at most~$C_q C_{\rm mom}^{-\nf14}+o_M(1)$ by~\eqref{e.M6.nearbrackets} and~\eqref{e.M6.integral}. The bracket density is bounded by a fixed multiple of~$h/(Mf)$ and its integral by a fixed multiple of~$1/M$. The initial ratio is at most~$1/16$ from the far interval or~$1/C_{\rm mom}$ at time zero. We take~$C_{\rm mom}\geq16$ sufficiently large that the drift adds at most~$1/8$ and apply~\eqref{e.M6.maximum} once more.
\end{proof}

\begin{lemma}
\label{l.M6.pole}
For~$q$ sufficiently large and~$C_{\rm op}$ sufficiently large depending on~$q,C_{\rm mom}$, we have~$\lambda\leq3C_{\rm op}/4$ up to the stopping time, with the same exceptional probability per block as in Lemma~\ref{l.M6.moment}.
\end{lemma}

\begin{proof}
The equation~\eqref{e.M6.pole} lets us use the operator bracket away from the top of the spectrum and the smaller scalar bracket on the remaining eigenvectors. The number of the latter is bounded by the moment in~\eqref{e.M6.stopping}.

\smallskip

\emph{Step 1.} Let~$a=C_{\rm op}/16$ and write
\begin{equation*}
d\mathcal K=\sum_\iota L_\iota\,dW_\iota+\bigl(\mathcal W^{\rm dil}-(\partial_s\log p)\mathcal K\bigr)\,ds\,,
\end{equation*}
where~$\mathcal W^{\rm dil}$ is the Hermitian dilation of the block drift divided by~$p$. Suppose that~$\lVert\sum_\iota L_\iota^2\rVert\leq v_1$ and~$\sum_\iota\lvert\psi^*L_\iota\psi'\rvert^2\leq v_2/M$ for every two unit vectors in~$\C^{2M}$. We show that the bracket density of~$\lambda$ is at most~$v_2/M$ and its drift is bounded above by
\begin{equation}
\label{e.M6.poledrift}
-(\partial_s\log p)(\lambda-a)+\lVert\mathcal W^{\rm dil}\rVert+\frac{C}{a}\Bigl(v_1+\frac{v_2}{M}+v_2\Bigl(\frac{2\sqrt{C_{\rm mom}}}{a}\Bigr)^8\Bigr)\,.
\end{equation}
In an eigenbasis of~$\mathcal K$ let~$\lambda_j$ be the eigenvalues and~$r_j=(\lambda-\lambda_j)^{-1}$. The first variation of~$\lambda$ in direction~$L_\iota$ is
\begin{equation*}
\xi'_\iota=\frac{\sum_j r_j^3(L_\iota)_{jj}}{\sum_j r_j^3}\,.
\end{equation*}
Convexity gives the bracket bound. The same formula applied to the drift of~$\mathcal K$ gives the first two terms of~\eqref{e.M6.poledrift} as an upper bound, since~$\sum_j r_j^2/\sum_j r_j^3\leq a$ by the power mean inequality.

Let~$c_{jj'}=\sum_\iota\lvert(L_\iota-\xi'_\iota\Id)_{jj'}\rvert^2$. Expanding the two inverse factors in~\eqref{e.M6.pole} to second order gives the following contribution to the drift of~$\lambda$,
\begin{equation}
\label{e.M6.second}
\frac{\sum_{j,j'}(2r_j^3r_{j'}+r_j^2r_{j'}^2)c_{jj'}}{2\sum_j r_j^3}\leq\frac32\max_j\sum_{j'}c_{jj'}r_{j'}\,.
\end{equation}
In the numerator of~\eqref{e.M6.second}, the first term comes from two insertions in the same factor and the second from one in each factor. The denominator is the negative derivative of the unnormalized trace with respect to~$\lambda$. For the inequality use~$c_{jj'}=c_{j'j}$ and~$2r_j^2r_{j'}^2\leq r_j^3r_{j'}+r_jr_{j'}^3$.

The row sums of~$(c_{jj'})$ are at most~$2v_1+2v_2/M$, and each entry is at most~$4v_2/M$. For~$\lambda_{j'}\leq a/2$ use~$r_{j'}\leq2/a$ and the row sum. By~\eqref{e.M6.dilation} and~\eqref{e.M6.stopping},
\begin{equation*}
\frac{1}{2M}\sum_{j'}\lvert\lambda_{j'}\rvert^{16}=(Y/f)^8\leq C_{\rm mom}^8\,.
\end{equation*}
Thus at most a fraction~$(2\sqrt{C_{\rm mom}}/a)^{16}$ of the eigenvalues exceed~$a/2$. For these use the entry bound and Cauchy--Schwarz with~$\sum_{j'}r_{j'}^2=2M/a^2$. This gives the last term of~\eqref{e.M6.poledrift}.

\smallskip

\emph{Step 2.} The square of the Hermitian dilation of a block~$Z$ has diagonal blocks~$ZZ^*,Z^*Z$, and its bilinear tests are sums of two block tests. On the far interval, Lemma~\ref{l.M6.bracket} and~\eqref{e.M6.far} therefore allow
\begin{equation*}
v_1=CC_{\rm op}^2h^2\,,\qquad v_2=CC_{\rm op}^4h^2\,,\qquad \lVert\mathcal W^{\rm dil}\rVert\leq C_qM^{-2}h^2\,.
\end{equation*}
After division by~$C_{\rm op}$ the terms with~$v_2$ and~$\mathcal W^{\rm dil}$ in~\eqref{e.M6.poledrift} are bounded by~$C(C_{\rm op}^2/M+C_{\rm mom}^4C_{\rm op}^{-6})h^2+C_qM^{-2}h^2$. We make this at most~$h^2$ by taking~$C_{\rm op}$ large after~$C_{\rm mom}$ and then~$M$ large. The term with~$v_1$ is at most~$Ch^2$ independently of these choices. Since~$\partial_s\log p\geq qh^2/8$, a fixed lower bound on~$q$ makes the drift of~$\lambda/C_{\rm op}$ nonpositive above~$1/4$. The initial ratio is at most~$1/16+1/C_{\rm op}$. As in Lemma~\ref{l.M6.moment}, the integrated bracket is at most a fixed multiple of~$(1+\log M)/M$. Applying~\eqref{e.M6.maximum} to an increment from the start of at least half the oscillation needed to go from~$1/4$ to~$1/2$ gives the desired bound on this interval.

\smallskip

\emph{Step 3.} On the near interval we may take
\begin{equation*}
v_1=CC_{\rm op}^{\nf32}h/f\,,\qquad v_2=CC_{\rm op}^4h/f\,,\qquad \lVert\mathcal W^{\rm dil}\rVert\leq C_qM^{-2}h^{\nf32}/\sqrt f\,.
\end{equation*}
Here we used~$f*f\leq Ch$ from the proof of Lemma~\ref{l.M6.profiles}. By~\eqref{e.M6.integral}, the upper bound on the drift of~$\lambda/C_{\rm op}$ integrates to at most
\begin{equation*}
C_q\Bigl(C_{\rm op}^{-\nf12}+C_{\rm op}^2\Bigl(\frac{32\sqrt{C_{\rm mom}}}{C_{\rm op}}\Bigr)^8\Bigr)+o_M(1)\,.
\end{equation*}
The constant outside the parentheses is independent of~$C_{\rm op},C_{\rm mom}$. Choose~$C_{\rm op}$ large enough that this bound is below~$1/8$ for large~$M$. The integrated bracket is at most a fixed multiple of~$1/M$. The interval starts with ratio at most~$1/2$, and~\eqref{e.M6.maximum} bounds the martingale increment by~$1/8$ outside the stated exceptional event.
\end{proof}

\subsection{From the comparison of forms to individual entries}
\label{ss.M6.rows}

It remains to improve the bound~$X_s^+\leq C_{\rm pos}f_h$ entrywise. Although the operator error in~\eqref{e.M6.distance} is small in units of~$h^2$, even a whole row of~$K_s^+$ has Euclidean norm only of order at most~$\sqrt h$. We compare at this smaller scale by continuing from a time at which the length is a small fraction of~$h$.

\begin{lemma}
\label{l.M6.rows}
On the event of Lemma~\ref{l.M6.repeated}, uniformly up to the stopping time, the matrix~$Z_s=X_s^+-K_s^+$ satisfies
\begin{equation}
\label{e.M6.rows}
\lVert Z_s\rVert_{2\to\infty}+\lVert Z_s^{\mathrm t}\rVert_{2\to\infty}=o_M(1)\sqrt h\,.
\end{equation}
\end{lemma}

\begin{proof}
Fix~$\varrho>2$. Given the time~$s$ with length~$h$, take~$s_a$ of length~$h_a=\max(h(0),h/\varrho)$. Let~$\bar X_u$ be the deterministic continuation of~$X_{s_a}^+$ to~$u\in[s_a,s]$. We compare~$X_u^+$ with~$\bar X_u$ on this interval and then estimate the effect of the error already present at~$s_a$.

\smallskip

\emph{Step 1.} Both~$X_u^+$ and~$\bar X_u$ are nonnegative entrywise. Indeed, the series for the continuation has nonnegative terms and converges by~\eqref{e.ward}, since~$(u-s_a)X_{s_a}^+S\Im g_{s_a}<\Im g_{s_a}$ componentwise. The strict inequality follows from~$\eta>0$ or~$u<1$. Their row and column sums are at most~$Ch(u)^2$ by the Ward identities~\eqref{e.M1.residual} and the trace bounds. By Proposition~\ref{p.continuation} and the distance bound at~$s_a$,
\begin{equation}
\label{e.M6.continuederror}
\lVert\bar X_u-K_u^+\rVert\leq CM^{-0.49}h(u)^2\,.
\end{equation}

The matrix~$\bar X_u$ has derivative~$\bar X_u S\bar X_u$. For~$Z'_u=X_u^+-\bar X_u$, the difference of the two drifts is~$Z'_u S X_u^++\bar X_u S Z'_u$. In the maximum row norm the first product is bounded using~$\lVert X_u^+\rVert\leq Ch(u)^2$ and the second using the row sums of~$\bar X_u$. The column estimate uses the column sums of~$X_u^+$ and the norm of~$\bar X_u$. The remaining term in the integral equation is bounded in both norms by~$C_qM^{-0.52}(1+\log M)\sqrt h$ by~\eqref{e.M6.forcing} and~\eqref{e.M6.sums}. As~$\int_{s_a}^s h(u)^2\,du\leq2\log\varrho$, Gronwall's inequality gives
\begin{equation*}
\lVert Z'_s\rVert_{2\to\infty}+\lVert(Z'_s)^{\mathrm t}\rVert_{2\to\infty}\leq C_q\varrho^CM^{-0.52}(1+\log M)\sqrt h\,.
\end{equation*}

\emph{Step 2.} If~$s_a=0$, then~$\bar X_s=K_s^+$. Otherwise, subtracting the two continuation identities gives
\begin{equation}
\label{e.M6.subtract}
\bar X_s-K_s^+=Z_{s_a}+(s-s_a)X_{s_a}^+S(\bar X_s-K_s^+)+(s-s_a)Z_{s_a}SK_s^+\,.
\end{equation}
The first term has maximum row norm at most~$C_q\sqrt{h_a}$ by~\eqref{e.M6.stopping} and~\eqref{e.M6.sums}. For the second, the same row bound for~$X_{s_a}^+$,~\eqref{e.M6.continuederror} and~$s-s_a\leq h_a^{-2}$ give~$C_qM^{-0.49}\varrho^{\nf32}\sqrt h$.

For the last term we use Lemma~\ref{l.M1.oscillation}. For some~$\vartheta\in(0,\frac12)$ and~$h\leq Cn$ it gives
\begin{equation}
\label{e.M6.oscillation}
\lVert(\mathbf e_y-\mathbf e_x)^{\mathrm t}K_s^+\rVert_2\leq C\sqrt h\,\min\Bigl(1,\Bigl(\frac{1+\lvert x-y\rvert_\infty}{h}\Bigr)^\vartheta\Bigr)\,.
\end{equation}
The coefficients~$w_y=(Z_{s_a}S)_{xy}$ of a fixed row satisfy
\begin{equation}
\label{e.M6.mass}
\Bigl\lvert\sum_yw_y\Bigr\rvert\leq CM^{-0.49}h_a^2\,,\qquad\sum_y\lvert w_y\rvert(1+\lvert x-y\rvert_\infty)^\vartheta\leq C_q h_a^{2+\vartheta}\,.
\end{equation}
For the first inequality subtract the reference Ward equation from~\eqref{e.ward}. The constant weight~$\eta+(1-s_a)\Im\msc$ multiplying~$Z_{s_a}\one$ is comparable to~$h_a^{-2}$. The change of the right side is at most~$M^{-0.49}$, and the change of the weight multiplied by~$X_{s_a}^+$ is at most~$C(1-s_a)h_a^2 M^{-0.49}$. Since~$S\one=\one$, this proves the first inequality. The second follows by summing the profile with the additional power.

Subtract the row at~$x$ from every row of~$K_s^+$ in the last term of~\eqref{e.M6.subtract}. The row at~$x$ is multiplied by the signed sum in~\eqref{e.M6.mass}. On the differences apply~\eqref{e.M6.oscillation} and the second bound in~\eqref{e.M6.mass}. Including~$s-s_a$, the resulting bound is~$C_q(M^{-0.49}+\varrho^{-\vartheta})\sqrt h$. For the column estimate write the two continuations with the inverse on the right, transpose, and use the column Ward equation and symmetry of~$K_s^+$. Thus the upper limit as~$M$ tends to infinity of the left side of~\eqref{e.M6.rows} divided by~$\sqrt h$, uniformly in the times reached, is at most~$C_q(\varrho^{-\nf12}+\varrho^{-\vartheta})$. Letting~$\varrho$ tend to infinity proves the lemma.
\end{proof}

\begin{proof}[Proof of~\eqref{e.short} and the simultaneous estimates of Proposition~\ref{p.initial}]
We improve the remaining inequality of~\eqref{e.M6.stopping} by integrating~\eqref{e.M6.two}, first for entries in the near interval and then for those still in the far interval. We work on the events of the preceding estimates up to the stopping time.

\smallskip

\emph{Step 1.} Fix~$s,x,y$ and let~$\ell=\lvert x-y\rvert_\infty<C_{\rm pr}q^2h$. At an earlier time~$u$ of length~$h'=h(u)$, Lemma~\ref{l.M6.rows} and the row and column estimates from~\eqref{e.M6.sums} give
\begin{equation*}
\bigl\lvert(Z_u S X_u^++K_u^+S Z_u)_{xy}\bigr\rvert\leq o_M(1)h'\,.
\end{equation*}
We also have the upper bound~$C_q(h')^2f_{h'}(x,y)$ by~\eqref{e.M6.stopping} and~\eqref{e.M6.convolutions}. The first estimate suffices at lengths comparable to or larger than the distance. For~$a>2$, its integral over~$h'\geq(1+\ell)/a$ is at most~$o_M(1)2a/(1+\ell)$. For~$h'<(1+\ell)/a$ and~$\ell\geq1$ the integral of the second bound is at most
\begin{equation*}
\frac{C_q}{1+\ell}\int_{a/2}^\infty\Bigl(1+\frac{r}{C_{\rm pr}q}\Bigr)^{-q}\frac{dr}{r}\,,
\end{equation*}
by the substitution~$r=\ell/h'$. When~$\ell=0$ this range is empty. Since~$(1+\ell)^{-1}\leq C_q f_h(x,y)$ in the near interval, we may first make the integral small by choosing~$a$ large and then take~$M$ large. Subtracting~$\partial_u K_u^+=K_u^+SK_u^+$ in~\eqref{e.M6.forcing}, with~$Z_0=0$, yields~$\lvert Z_s(x,y)\rvert=o_M(1)f_h(x,y)$. This improves the pointwise upper bound by the choice of~$C_{\rm pos}$.

\smallskip

\emph{Step 2.} If~$\ell\geq C_{\rm pr}q^2h$, the entry is off the diagonal and all earlier times are in the far interval. With~$h'=h(u)$ as above, the bound~\eqref{e.M6.far}, including a one-step shift in one leg, gives
\begin{equation*}
(X_u^+ S X_u^+)_{xy}\leq CC_{\rm pos}^2 (h')^2 f_{h'}(x,y)\leq\frac{4CC_{\rm pos}^2}{q}\,\partial_u f_{h'}(x,y)\,.
\end{equation*}
We choose~$q$ large enough that~$4CC_{\rm pos}^2/q\leq C_{\rm pos}/2$. Since~$(X_0^+)_{xy}=0$, integrating and applying~\eqref{e.M6.forcing} gives a strict improvement also in this case.

\smallskip

\emph{Step 3.} The Hamiltonian bound holds with half its right side except on an event of probability at most~$Cn^3e^{-cM}$. Indeed, on each nonzero block take fixed~$1/4$-nets of the two unit spheres, with at most~$e^{CM}$ pairs. Each scalar test has bracket at most~$C/M$ over~$[0,1]$. Apply~\eqref{e.M6.maximum} at a large fixed threshold and use bounded degree. For the other estimates the total exceptional probability is bounded by
\begin{equation*}
(n+M)^{C_q}e^{-cM^{0.96}}+Cn^6\exp\bigl(-c_qM/(1+\log M)\bigr)\,,
\end{equation*}
by Section~\ref{ss.M6.comparison} and Lemmas~\ref{l.M6.moment} and~\ref{l.M6.pole}. Together these probabilities are at most~$(n+M)^{-D}$ for large~$M$, since~$\log(n+M)\leq2M^{0.95}$.

By~\eqref{e.M6.trace},~\eqref{e.M6.repeated},~\eqref{e.M6.distance} and the real comparison following it, all the bounds defining the stopping time are strict, including at a possible first equality. Continuity excludes this equality. We obtain~\eqref{e.short},~\eqref{e.M6.additional}, the relative error estimate and the displacement estimate on the whole interval. Decreasing the working order to the prescribed order only increases the profiles.
\end{proof}

\subsection{The imaginary part at a prescribed time}
\label{ss.M6.diagonal}

A lower bound on~$\Im g_x$ alone allows some eigenvalues of~$\Im G_{xx}$ to be small. We will use the pointwise estimate on~$X_s^+$ to obtain many large eigenvalues of the imaginary part on a fixed cube about~$x$. The Gaussian estimate of Section~\ref{s.M5} then gives a lower bound in every direction at~$x$. To use that estimate we first remove the random part of the spectral shift.

\begin{proof}[Proof of~\eqref{e.M6.diagonal}]
Let~$s=s_L$, so that~$\tau=L^{-2}$ and~$h=L(1+\eta L^2)^{-\nf12}$ is comparable to~$L$ by~$\eta\leq2L^{-10}$. Let
\begin{equation*}
z_*\coloneqq z+\tau\msc\,,\qquad G^0\coloneqq(H^\Lambda_s-z_*)^{-1}\,,\qquad w\coloneqq\tau(Sg-\msc\one)\,.
\end{equation*}
Given the conductances,~$z_*$ is fixed with~$\lvert z_*\rvert\leq C$ and~$\Im z_*\asymp h^{-2}$, even at~$\eta=0$. On the event of~\eqref{e.short} we have~$\lVert w\rVert_\infty\leq C_q\tau M^{-0.50}$ and
\begin{equation}
\label{e.M6.left}
G^0=(\Id+G\diag(w))^{-1}G\,,\qquad\lVert G\diag(w)\rVert\leq C_qM^{-0.50}\,.
\end{equation}
It matters here that the inverse factor is on the left. For each fixed input~$\psi$ this compares the norms of~$G^0\psi$ and~$G\psi$. Thus~\eqref{e.M6.ward} and~$\Im G^0=(\Im z_*)(G^0)^*G^0$ yield
\begin{equation}
\label{e.M6.forms}
c\Im G\preceq\Im G^0\preceq C\Im G\,.
\end{equation}
We also have~$\lVert P_xG\rVert+\lVert GP_x\rVert\leq C_qh$ by~\eqref{e.M6.ward} and~\eqref{e.short}. Using~\eqref{e.M6.left} for~$G^0P_x$ in~$G-G^0=G\diag(w)G^0$, we obtain
\begin{equation}
\label{e.M6.blockdifference}
\lVert G_{xx}-G^0_{xx}\rVert\leq C_qM^{-0.50}\,.
\end{equation}

Fix an integer~$l\geq5$, to be chosen large independently of~$q,b,D$. For each~$x$ take a deterministic cube~$\Lambda'\subset\Lambda$ of side~$l$ containing every site within two nearest-neighbor steps of~$x$ in~$\Lambda$. This is possible by shifting the cube inwards at a face, since~$h\leq Cn$ and~$L$ is sufficiently large. On this cube,
\begin{equation*}
\Tr(\Im G)_{\Lambda'\Lambda'}\geq cMl^3\,,\qquad\lVert(\Im G)_{\Lambda'\Lambda'}\rVert_{\rm HS}^2\leq CMl^5\,.
\end{equation*}
The first inequality is the trace estimate~\eqref{e.short} in the bulk. For the second, the square of the Hilbert--Schmidt norm of the compression of~$G$ is~$M\sum_{x',y'\in\Lambda'}(X_s^+)_{x'y'}$, which has the stated bound by~\eqref{e.M6.additional} and the sum of~$(1+\lvert x'-y'\rvert_\infty)^{-1}$ over the cube. Taking the imaginary part does not increase this norm. By~\eqref{e.M6.forms} and eigenvalue monotonicity both bounds hold for the compression of~$\Im G^0$, with changed constants. Eigenvalues below a sufficiently small fixed~$\delta\in(0,e^{-1}]$ contribute at most half the trace lower bound. By Cauchy--Schwarz, the number of the remaining eigenvalues is at least~$(cMl^3)^2/(CMl^5)\geq cMl$. We fix~$l$ so that this is at least~$3M$.

\smallskip

We apply~\eqref{e.M5.site} of Proposition~\ref{p.M5.directions}; the cube~$\Lambda'$ is a local region for~$x$. With~$s\in[\frac12,1]$, for a fixed scalar parameter as above, a fixed cube~$\Lambda'$ as just chosen and~$\beta\geq-\log\delta$, consider the simultaneous inequalities
\begin{equation*}
\lambda_{3M}\bigl((\Im G^0)_{\Lambda'\Lambda'}\bigr)\geq\delta\,,\qquad\max\bigl(\lVert G^0_{xx}\rVert,\lVert((\Im G^0)_{xx})^{-1}\rVert\bigr)>e^{500\beta}\,.
\end{equation*}
With eigenvalues in decreasing order, their joint probability is at most~$\exp(CMl^3-cM\beta)$. Here~$s_L\geq1/2$ and every internal bond has variance at least~$sc_*/M$ per entry by~\ref{a.C3} and~\ref{a.H}. We choose~$\beta$ large depending on~$l,\delta$ and sum over~$x$. The failure probability is at most~$Cn^3e^{-cM}\leq(n+M)^{-D}$. Since the path estimates imply the count, the joint probability bound applies without conditioning the Gaussian law on those estimates. Equations~\eqref{e.M6.forms} and~\eqref{e.M6.blockdifference} give~\eqref{e.M6.diagonal} and~$\lVert G_{xx}\rVert\leq C$, with constants independent of the order and the power~$b$ for sufficiently large~$M$.
\end{proof}

\begin{proof}[Proof of the initial estimate in Proposition~\ref{p.initial}]
Take~$J=L_0=M^b$. Since~$b\nu_0>10^3$ and~$\log(n+1)\leq M^{0.95}$, for large~$M$ we have
\begin{equation*}
\max(M,\log(n+M))\leq M^{b\nu_0}=R\,,\qquad J/2\leq h(s_J)=\frac{J}{\sqrt{1+\eta J^2}}\leq J\,.
\end{equation*}
Use Proposition~\ref{p.short} with power~$b+1$, so that the range includes lengths through~$2J$ by~$n\geq J^{90}$. The prescribed time~$s_J$ satisfies the hypotheses of~\eqref{e.M6.diagonal}. At a separate fixed order, say~$40$, take the bounds of Section~\ref{ss.M6.diagonal} for~$\lVert G_{xx}\rVert$ and~$\lVert(\Im G_{xx})^{-1}\rVert$. Choose~$C_{\rm emp}$ larger than both bounds by a fixed margin. This makes both excesses zero, since~$\Im g_x\geq\lambda_{\min}(\Im G_{xx})$.

The order for the spatial estimate can therefore be chosen after~$C_{\rm emp}$. In particular,~$S\Im g$ lies between fixed positive constants by~\eqref{e.short} and stochasticity of~$S$. The constant~$C_{\rm w}$ of~\eqref{e.empirical} can be fixed so that the first bound there holds and the second left side vanishes. This precedes the choice of the base order~$q_*$ in Proposition~\ref{p.persist}, its constant~$C_{\rm d}$ and the input order~$q_0$. Keeping the diagonal bounds, use~\eqref{e.short} and~\eqref{e.M6.additional} separately at the required order~$q\geq\max(4,q_0)$. By monotonicity of~\eqref{e.M6.profile} in the length and order,~$h(s_J)\leq J$ and~$q\geq q_0$ give the bound at length~$J$ and order~$q_0$. This proves item~\textup{(i)} with fixed bounds. The input~$H^\Lambda_{s_J}$ has range one.

For the repeated parameter, the row and column sums of~$f_h$ are at most~$C_qh^2$ for~$q\geq4$ by shell summation. Thus Schur's test in~\eqref{e.M6.additional} gives
\begin{equation*}
h(s_J)^{-2}\lVert X_{s_J}^{++}-K_{s_J}^{++}\rVert\leq C_qM^{-0.50}\,.
\end{equation*}
The same bound for the repeated lower parameter follows by adjunction. For the conjugate pair use~\eqref{e.short} at positive imaginary part, and at~$\eta=0$ use the relative error estimate and the uniform trace estimate, which bounds the root mean square on every singleton. The displacement errors have already been estimated at the actual length~$h(s_J)$. These bounds give item~\textup{(iii)} with the stated error for sufficiently large~$M$. Applying the estimates at the two orders with confidence exponent~$D+2$ and taking the union gives total failure probability at most~$(n+M)^{-D}$.
\end{proof}
\section{The continuation estimate}
\label{s.M7a}

For the two-resolvent matrix of~\eqref{e.shifted} we compare~$X_{s'}$ with the continuation of~$X_s$ from~$s$ to~$s'\ge s$, given by
\begin{equation}
\label{e.continued.pair}
\mathcal Y\coloneqq(\Id-(s'-s)X_sS)^{-1}X_s\,.
\end{equation}
The estimates of Section~\ref{s.M3b} give this comparison on an interval where the length~$h$ grows by at most a factor two. The number of doublings can be arbitrarily large. Even a fixed factor in the estimate of the error from one doubling to the next would therefore be a difficulty. We continue each difference to the same final time. In the comparison at a real spectral parameter we also need the coefficient of the initial error to be one, since the initial length itself will change.

\smallskip

Throughout this section, the field~$\mathbf c$ is fixed subject to~\ref{a.C3}. We use the cube~$\Lambda$, the length~$J$,~$R=J^{\nu_0}$ and the spectral parameters of Definition~\ref{d.initial}. Thus~$n\ge J^{90}$,~$M,\log(n+M)\le R$, and~$0<\nu_0\le10^{-16}$. We start at~$s_J=1-J^{-2}$ with a Hermitian input supported on the sites and nearest-neighbor bonds, known at~$s_J$. We add the increments of~$H^\Lambda$ of~\ref{a.H}, independent after each time of the information at that time, as in Definition~\ref{d.setting}. We write~$H^\Lambda_s$ for the resulting path in this section. For an upper parameter~$z=E+\ii\eta$, take~$s_0=s_{\rm in}=s_J$ and
\begin{equation*}
s_{\rm fin}=1-n^{-2}\quad(\eta=0)\,,\qquad s_{\rm fin}=1\quad(n^{-2}\le\eta\le J^{-10})\,.
\end{equation*}
In the second case we may take two upper parameters~$z,z'$ with this same imaginary part, provided~$\lvert(z-\bar z')/(2\ii)\rvert\le J^{0.005}\eta$. We include their adjoints, repetitions and all pairs. Each grid is fixed at~$s_J$ and has cells of diameter at most~$CJ$. Constants~$C,c$ may change from line to line and depend only on~$I$,~$c_*$ and the fixed choices of constants and orders, uniformly in the initial length and the cube.

\subsection{Comparison on the original grid}

For opposite signs take the upper parameter~$z_1$ first and the lower parameter~$z_2$ second. We use~$\Delta$,~$v$,~$v_*$, the transform~$\T_\tau$ and~$\alpha_\tau$ of~\eqref{e.forms}, with~$\mathcal Q$ the average over the cells, and the relative norms and the distance of Section~\ref{s.M1.pairs}. The continuation keeps~$v$ fixed. The two matrices used in the comparison are
\begin{equation}
\label{e.center.pair}
C_\tau\coloneqq\bigl(\Id+S(\T_\tau-\Id)\bigr)^{\mathrm t}(\Id-\tau X_s S)\T_\tau\,,\qquad C_\tau^\circ\coloneqq C_\tau-\alpha_\tau\diag(\T_\tau^{\mathrm t}\one)\,.
\end{equation}

\smallskip

For a real conjugate pair,~$v=\Im g_s$ and~$\T_\tau$ is independent of~$\tau$ at fixed trace. We drop its subscript in this case. Let~$\mathcal C$ denote the transformed matrix and~$\mathcal U$ the reference form of the current trace. Recall that
\begin{equation}
\label{e.transfer.real}
\mathcal C\coloneqq\T^{\mathrm t}\mathcal F\T\,,\qquad \mathcal F\coloneqq\Id-\bigl(\Id+\tau X_s^+(\Id-S)\bigr)^{-1}\tau X_s^+\,,
\end{equation}
and for real~$f$,
\begin{equation}
\label{e.current.form}
f^{\mathrm t}\mathcal U f=\min_{u\in\R^\Lambda}\bigl\{\lVert\T(f-u)\rVert^2+\tau^{-1}u^{\mathrm t}(\Id-S)u\bigr\}\,.
\end{equation}
The relative error of Section~\ref{ss.setting} is~$e(s)\coloneqq\lVert\mathcal C-\mathcal U\rVert_{\mathcal U}$. Both matrices in the difference use the current trace. When~$\T=\Id$,~$\mathcal U=\mathcal E_\tau$.

\smallskip

For a specified deterministic time~$s_a\in[s_J,s_{\rm fin}]$, let~$h_a\coloneqq h(s_a)$. The continuation error from~$s_a$ at time~$s\ge s_a$ is the distance between the data at~$s$ and the continuation of the data at~$s_a$ to~$s$. At a real parameter we include also the relative norm~$\lVert\cdot\rVert_\tau$ of the difference of~$\mathcal C$ and the operator norms of the differences of~$\T$ and~$\mathcal F$.

\smallskip

Fix the empirical threshold~$C_{\rm emp}$ of Definition~\ref{d.initial}. Choose~$C_{\rm w}$ sufficiently large depending on~$C_{\rm emp}$, and take~$C_{\rm cor}=1$ and~$\varepsilon_2$ sufficiently small in Proposition~\ref{p.persist} and Sections~\ref{s.M3} and~\ref{s.M3b}. In the tests for the continuation of Definition~\ref{d.sequences}, where~$q_{\rm pol}=10^9$, choose the base order~$q_*$ and then~$C_{\rm d}$ sufficiently large for Proposition~\ref{p.persist}, with
\begin{equation}
\label{e.continuation.orders}
10^{-6}q_*>10^8\,,\qquad C_{\rm d}\ge100\,,\qquad q_0>10^{13}(q_*+1)\,,\qquad 0<c_{\rm w}\le C_{\rm d}^{-4}\,.
\end{equation}
We take the input order~$q_0$ and~$c_{\rm w}$ after~$C_{\rm d}$, and then~$\mu_0>0$ sufficiently small. We may decrease~$\nu_0$ afterwards. For each of finitely many further families of Definition~\ref{d.families}, choose its constant~$C_{\rm fam}\ge C_{\rm d}$ sufficiently large for its order. These choices do not increase~$q_0$.

\begin{proposition}[The continuation estimate]
\label{p.propagation}
Assume the initial estimate of Definition~\ref{d.initial} with~$\mu\le\mu_0$. For large~$M,J$, outside an event of conditional probability at most~$\exp(-J^{0.00003})$, the solutions exist throughout~$[s_J,s_{\rm fin}]$ and the following estimates hold there. The distance errors are at most~$C\mu+CJ^{-0.1}$, and for equal signs at most~$C(h(s_J)/h)^2\mu+CJ^{-0.1}$. At a real parameter the largest cell root mean square of~$g_s-\msc$ is at most~$C\mu+CJ^{-0.1}$ and
\begin{equation}
\label{e.continuation.real}
e(s)\le e(s_J)+CJ^{-0.1}\,.
\end{equation}
The continuation error from~$s_a$ is at most~$Ch_a^{-0.1}$. The displacement errors are below~$\frac12$, and are~$o_M(1)$ for~$h\ge J^{40}$ if~$\mu=o_M(1)$. The orbital tests of Definition~\ref{d.tests} for the continuation hold.
\end{proposition}

For a prescribed list of spectral parameters, final times and starting times of size polynomial in~$n+M$, the probability of failure is at most~$\exp(-J^{0.00002})$, conditionally for common initial data. At separate starts we bound the probability of each failure intersected with the event that the corresponding initial estimate holds.

\smallskip

Non-increase in Proposition~\ref{p.M1.nonincrease} concerns one pair and its own reference matrix. Two conjugate pairs at a later starting time are compared by Lemma~\ref{l.M1.two}.

\subsection{Estimates up to the first exit}

Until the end of the proof of Proposition~\ref{p.propagation} we assume items~\textup{(i)} and~\textup{(iii)} of Definition~\ref{d.initial} with~$\mu\le\mu_0$. We will indicate where we add item~\textup{(ii)}. We stop the evolution at the common stop~$\sigma$, the first contact with one of the following bounds. We require the distances to the reference, the relative error and the largest cell root mean square of~$g_s-\msc$ at a real parameter to be below a small fixed number. We bound the change of each block of~$G_s$ from~$s_J$ by~$J^{-1/4}$, each displacement error by one, and impose the tests~\eqref{e.tests} and the two inequalities
\begin{equation}
\label{e.path.norm}
\lVert H^\Lambda_s\rVert\le R^2\,,\qquad \Bigl\lVert H^\Lambda_s-\sum_x P_x H^\Lambda_s P_x\Bigr\rVert\le R^2\,.
\end{equation}
We include loss of a defining inverse or of the positive branch in the definition of~$\sigma$. The boxes in the Schatten tests change at the deterministic doubling times of Definition~\ref{d.thresholds}. Within each interval the maxima in the tests are continuous, including the maxima over the unit spheres.

\smallskip

We choose the distance threshold small enough that the data and their continuations to the end of each doubling interval lie strictly inside the neighborhood of Proposition~\ref{p.continuation} and, at a real parameter, of Lemma~\ref{l.M1.two}. This is possible by comparison with the reference, which continues to the reference, and by non-increase of the relative error with the same trace. We also take the threshold below~$\varepsilon_2$ and small enough that
\begin{equation}
\label{e.continuation.small}
h^{-2}\lVert X_s^+-K_s^+\rVert+h^{-2}\lVert X_s^{++}-K_s^{++}\rVert\le\varepsilon_2\,.
\end{equation}
Here and below~$X_s^{++}$ in an estimate for one parameter uses the repeated upper parameter. The bound at a real parameter follows also from the relative error and the cell means of~$\lvert g_s-\msc\rvert^2$, by Lemma~\ref{l.M1.recover}. First choose~$\varepsilon_2$ as small as needed below and then take~$\mu_0$ small compared with the distance threshold.

\smallskip

These conditions give the basic bounds and the conditions of the evolution of Definitions~\ref{d.basic} and~\ref{d.evolution}. Indeed,~$h(s_J)=J(1+O(J^{-8}))$,~$J^{-1/4}=o(R^{-2})$ and~$\lVert K_s^+\rVert\le h^2$. The bound~\eqref{e.offdiagonal} is the second inequality in~\eqref{e.path.norm}, and~$h\le n$ by the choice of~$s_{\rm fin}$. The imaginary part of the negative inverse of~$G_s$ is at least~$R^{-2}h^{-2}\Id$. Since the bulk bound for equal signs gives~$\lVert K_s^{++}\rVert\le C$, we have
\begin{equation}
\label{e.continuation.inverse}
\lVert G_s\rVert\le R^2h^2\,,\qquad \lVert\tau X_s^{++}S\rVert\le CJ^{-2}+\varepsilon_2<\tfrac12\,.
\end{equation}
For the bulk bound, the arguments of the two upper semicircle transforms stay in a compact subinterval of~$(0,\pi)$ and the spectrum of~$S$ lies in~$[0,1]$. At a real parameter,~$\lVert\tau K_s^+(\Id-S)\rVert\le\tau$ by the spectral theorem. Thus~\eqref{e.continuation.small} also keeps the inverse in~\eqref{e.transfer.real} bounded. For fixed~$n$, compactness and the implicit function theorem at a limit point, with uniqueness by Proposition~\ref{p.stability}, extend the branch through first contact.

\begin{lemma}[Initial values of the orbital tests]
\label{l.continuation.initial}
Under items~\textup{(i)} and~\textup{(iii)} of Definition~\ref{d.initial} with~$\mu\le\mu_0$, the left sides in~\eqref{e.tests} at~$s_J$ are~$o(1)$ times their right sides as~$J\to\infty$. Item~\textup{(ii)} implies~\ref{i.P1}. The two norms in~\eqref{e.path.norm} stay below~$R^2/2$ outside an event of conditional probability at most~$Cn^3\exp(-cMJ^2R^4)$.
\end{lemma}

\begin{proof}
Sum the profile of Definition~\ref{d.initial} over shells in the maximum norm. There are at most~$C(1+k)^2$ sites at radius~$k$, and hence~$\sum_xp_J(x,x_0)^4\le C_{q_0}J$. By~\eqref{e.hd} and~$U(\psi)\ge R^{-1}$, the fourth-power ratio is at most~$C_{q_0}R^6J^{-10^{-8}}=o(1)$.

\smallskip

For the base family, cut off smoothly at distance~$J^{1+10^{-8}/2}$, with the cutoff equal to one up to this distance and zero beyond twice it. In this part displacement of order~$q_*$ divided by~$h_{\rm d}^{q_*}$ gives a factor~$C_{q_*}J^{-10^{-8}q_*/2}$, both pointwise and in operator norm. Indeed, Fourier inversion of the rescaled smooth multiplier gives an integral of left and right unitary diagonal multiplications with this bound on the integral of the absolute coefficients. Beyond the cutoff radius either absolute block sum of the displaced matrix is at most
\begin{equation*}
C_{q_0}R\,J^{(5/2)(1+10^{-8}/2)}J^{-10^{-8}q_0/4}J^{-10^{-8}q_*/2}\le J^{-100}\,,
\end{equation*}
by summing the profile over dyadic shells. For a further family of order~$q$, its initial denominator per degree is comparable to~$J^9$. Cutting at~$J^5$ gives a factor~$C_qJ^{-4q}$ inside. Outside, each initial block is bounded by
\begin{equation*}
2RJ^2\exp\bigl(-c\lvert x-y\rvert_\infty/(1+R^2J^2)\bigr)\,.
\end{equation*}
Indeed, conjugation of the inverse by an exponential of the distance from~$y$ with slope~$c/(1+R^2J^2)$ changes it by at most~$1/(2RJ^2)$, whereas~$\lVert G_{s_J}\rVert\le RJ^2$. This gives both absolute sums smaller than every fixed inverse power of~$n+M$, even after displacement, since~$\log(n+M)\le R$.

\smallskip

At either end the matrix Ward identity gives~$\sum_x(S\Im g_{s_J})_xp_x\le J^2U(\psi)$. The weighted matrix of order zero has norm at most~$R^2J^2$, and the rank factor at one end is at most~$\mathsf f^{1/20}$ by~\eqref{e.rank}. Together with the initial block bound~$R$, these estimates and Schur's test on the tails give the three remaining assertions about~\eqref{e.tests}. In particular the factor from the inner part is~$o(J^{-1})$ in both families, by~\eqref{e.continuation.orders}.

\smallskip

Enlarge each box by one lattice spacing within~$\Lambda$. Its volume increases by at most a fixed factor. Jensen's inequality for~$S$ and its unit column sums bound the average of~$(S\Im g_{s_J})^{-1000}$ by~$C(C_{\rm emp}+1)^{1000}$ and the root mean square of~$(S\Im g_{s_J}-C_{\rm w})_+$ by~$C\mu$ for~$C_{\rm w}\ge C_{\rm emp}$. Here~$\Im g_{s_J,x}\le\lVert(G_{s_J})_{xx}\rVert$. Taking~$C_{\rm w}$ large and then~$C\mu_0\le c_{\rm w}$ proves~\ref{i.P1}.

\smallskip

Finally, the initial norms in~\eqref{e.path.norm} are at most~$R$ and~$2R$. On each block, a scalar test of the increment against two unit vectors has quadratic variation at most~$C/(MJ^2)$ over the remaining time~$J^{-2}$. The Gaussian maximal inequality on fixed~$1/4$-nets at both ends bounds every block increment by~$R^2/20$ except on an event of probability at most~$Cn^3\exp(CM-cMJ^2R^4)$. Each block row and column has at most seven nonzero entries, so Schur's test gives both assertions.
\end{proof}

Fix a doubling interval beginning at length~$h_0$. For a deterministic final time~$s'$ in it, consider~\eqref{e.continued.pair} as a function of~$s\le s'$, and form~$C^\circ_{\tau'}$ and, at a real parameter,~$\mathcal C_{\tau'}$ from~$v_s,\mathcal Y$, with~$\tau'=1-s'$. We need the spatial dependence of their It\^o coefficients, and also of the coefficients in
\begin{equation}
\label{e.continuation.noise}
dX_s^+=X_s^+ S X_s^+\,ds+\sum_\iota N_\iota\,dW_\iota+\Upsilon_X\,ds\,.
\end{equation}
Here~$N_\iota$ is the noise coefficient for the real Brownian direction~$V_\iota$ in~\eqref{e.ito}. A root is one site or one unordered bond. Write~$\mathcal A(x,x')$ for the set of directions on the bond~$\{x,x'\}$, or on the site~$x$ when~$x'=x$. We assign a bond to one of its endpoints, fixed in advance. In~\eqref{e.continuation.noise}, the contraction of the two terms~$-G_s V_\iota G_s$ and their adjoints gives~$X_s^+ S X_s^+$, by the covariance of~\ref{a.H}. All remaining drift terms are included in~$\Upsilon_X$.

\begin{lemma}[Localization on a doubling interval]
\label{l.continuation.local}
Up to~$\sigma$, each noise coefficient and each contribution of one root to the drift of~$C^\circ_{\tau'}$ and~$\mathcal C_{\tau'}$ has zero row and column sums. For these coefficients and those of the last two terms of~\eqref{e.continuation.noise}, let
\begin{equation}
\label{e.continuation.radii}
n'\coloneqq h_0^{1+10^{-6}}\,,\qquad n''\coloneqq h_0^7\,.
\end{equation}
If either index is farther from the root than~$n'/100$, the entry is at most~$h_0^{-10^5}$ in modulus. Beyond~$n''/100$ it is at most~$(n+M)^{-N}$ for every fixed~$N$, for~$J$ large enough depending on~$N$.
\end{lemma}

\begin{proof}
We will sum the first estimate only over distances up to~$n''$. There is no bound by a fixed power of~$h_0$ on the number of sites of the cube. For this reason we approximate the coefficients twice, using the orbital tests for the first approximation and exponential decay for the second.

\smallskip

\emph{Step 1.} We verify the cancellation before making either approximation. Fix a root with direction set~$\mathcal A=\mathcal A(x,x')$. Let~$S_{\rm r}$ agree with~$S$ on this root and vanish elsewhere, keeping both entries of a bond. Vary the input by the Brownian directions of just this root for time~$u$, replacing~$\tau S$ in~\eqref{e.shifted} and~$(s'-s)S$ in~\eqref{e.continued.pair} by
\begin{equation*}
\tau S-uS_{\rm r}\,,\qquad (s'-s)S-uS_{\rm r}\,.
\end{equation*}
Their difference is~$\tau'S$. By~\eqref{e.M1.residual}, Lemma~\ref{l.M1.sums} and~\eqref{e.M1.transfer.sums} both sums of~$C^\circ_{\tau'}$ and, at a real parameter, of~$\mathcal C_{\tau'}$ vanish. These identities hold locally in the input and~$u$. Their first derivatives in the Brownian directions and the sum of the time derivative and half the second derivatives give the asserted cancellations. Indeed, the first variation in~$u$ cancels the contraction of the two uncorrected directions in the inverse, since~$\sum_{\iota\in\mathcal A}V_\iota G_sV_\iota=\diag(S_{\rm r}g_s)$. The change in the continuation cancels~$X_s S_{\rm r}X_s$. The sum of the root generators is the full generator, since the matrices~$S_{\rm r}$ sum to~$S$.

\smallskip

More explicitly, for an upper parameter write~$\langle Y\rangle_y=M^{-1}\Tr Y_{yy}$,~$\mathcal I=(\Id-\tau X_s^{++}S)^{-1}$ and suppress~$s$ on~$G$. Solving the trace equation for the coefficient~$\dot g_\iota$ of~$dW_\iota$ gives
\begin{equation*}
\dot g_\iota=-\mathcal I\langle GV_\iota G\rangle\,,\qquad V'_\iota=V_\iota-\tau\diag(S\dot g_\iota)\,.
\end{equation*}
The drift of~$G$ from this root is
\begin{equation*}
G\bigl(Y+\tau\diag(S\mathcal I\langle GYG\rangle)\bigr)G\,,\qquad
Y\coloneqq\sum_{\iota\in\mathcal A}(V'_\iota GV'_\iota-V_\iota GV_\iota)\,.
\end{equation*}
Indeed the second term in~$Y$ subtracts the contraction just canceled, and tracing the remaining drift determines the diagonal correction. Insert this drift in each factor of~$X_s$ and include the products of the two noise coefficients, omitting only the product giving~$X_s S_{\rm r} X_s$. To continue, multiply the resulting drift on the left by~$(\Id-(s'-s)X_s S)^{-1}$ and on the right by~$(\Id-(s'-s)S X_s)^{-1}$. Between these factors one must also add
\begin{equation*}
(s'-s)\sum_{\iota\in\mathcal A}N_\iota S(\Id-(s'-s)X_sS)^{-1}N_\iota\,,
\end{equation*}
where~$N_\iota$ here is the noise coefficient of the pair considered. This is the second derivative term from~\eqref{e.continued.pair}. Differentiating the transforms includes their products with the noise of~$\mathcal Y$ and with one another.

\smallskip

\emph{Step 2.} We give bounds on the inverses used in these derivatives. For~$s\le s'$ in the interval,~$s'-s\le3(\tau+\eta)/4$ and~$\lVert K_s\rVert\le h^2$, by~$\lvert\msc(z)\rvert^{-2}=1+\eta/\Im\msc(z)$ for an upper parameter. The small distance threshold therefore bounds both inverses in~\eqref{e.continued.pair}, with~$S$ on either side. At a real parameter the inverse difference formula gives~$\tau'\lVert\mathcal Y-K_{s'}^+\rVert\le C\varepsilon_2$. Since~$\lVert\tau' K_{s'}^+(\Id-S)\rVert\le\tau'$, both inverses with~$\tau'\mathcal Y(\Id-S)$ or~$\tau'(\Id-S)\mathcal Y$ added to~$\Id$ are bounded. The repeated trace equation has inverse Jacobian~$(\Id-\tau X_s^{++} S)^{-1}$ of norm at most two by~\eqref{e.continuation.inverse}. Each matrix being inverted here has bounded norm as well. For the trace multipliers we use~$\lvert\Delta+\tau'v_*\rvert\ge c(\lvert\Delta\rvert+\tau')$, since~$\Re\Delta\ge0$,~$\Re v_*\ge c$ and~$\lvert v_*\rvert\le C$ in the bulk. Indeed the real part controls~$\tau'$ and the triangle inequality then controls~$\lvert\Delta\rvert$.

\smallskip

\emph{Step 3.} For~$x\ne y$, choose a coordinate attaining~$\lvert x-y\rvert_\infty$. The block test at order~$q_*$ in that coordinate gives
\begin{equation*}
\lVert(G_s)_{xy}\rVert\le J^{10^{-4}}h^{-1/2}\bigl(h_{\rm d}/\lvert x-y\rvert_\infty\bigr)^{q_*}\,.
\end{equation*}
Since~$h_{\rm d}\le Ch_0^{1+10^{-8}}$, summation over shells beyond~$h_0^{1+10^{-6}/2}$ gives, in each absolute block sum, at most
\begin{equation*}
C_{q_*}h_0^{10^{-4}-1/2+3(1+10^{-6}/2)-q_*(10^{-6}/2-10^{-8})}\le h_0^{-10^6}\,.
\end{equation*}
On the other hand, by~\eqref{e.offdiagonal} and~\eqref{e.continuation.inverse}, exponential conjugation as in Lemma~\ref{l.continuation.initial} bounds every block beyond~$h_0^4/100$ by~$CR^2h_0^2\exp(-ch_0^2/R^4)$. This gives every fixed inverse power of~$n+M$ in both sums.

\smallskip

\emph{Step 4.} We pass these two bounds to the differentiated expressions. For an invertible matrix~$Y$ with~$\lVert Y\rVert+\lVert Y^{-1}\rVert\le C$, first replace~$Y$ by its band approximation and then approximate the inverse of the replacement by
\begin{equation*}
b\sum_{j=0}^{k-1}(\Id-bY^*Y)^jY^*\,,
\end{equation*}
with~$Y$ here denoting the replacement and~$b>0$ small and fixed. By the inverse difference formula and the geometric series, the error is bounded by a constant times the original error plus~$Ce^{-ck}$. The width grows by at most~$2k+1$. Taking~$k$ a sufficiently large multiple of~$1+\log h_0$ or~$1+\log(n+M)$ gives respective widths bounded by
\begin{equation*}
C(h_0^{1+10^{-6}/2}+J)(1+\log h_0)^3=o(n')\,,\qquad C_N(h_0^4+J)(1+\log(n+M))^3=o(n'')\,.
\end{equation*}
Indeed, after~$G_s$ the only inversions are those of Step~2. Differentiating an inverse repeats its factors in products, whose widths add. An averaging cell adds at most~$CJ$. Each differentiated term contains an insertion on the root, so both indices of the approximating term lie within these distances of the root. This includes a diagonal matrix formed from a trace after solving the trace equation.

\smallskip

In estimating the errors it matters that the trace in this equation is a vector. For an orbital matrix~$Y$ and a site vector~$u$, we use
\begin{equation*}
\sum_x\lvert M^{-1}\Tr Y_{xx}\rvert^2\le M^{-1}\lVert Y\rVert_{\rm HS}^2\,,\qquad \lVert\diag(Su)\rVert_{\rm HS}\le\sqrt M\lVert u\rVert_2\,,
\end{equation*}
where the diagonal in the second inequality acts on orbitals. We keep one inserted factor in Hilbert--Schmidt norm until taking the trace. The two-resolvent matrix is a compression of~$G_s(z_1)\otimes G_s(z_2)^{\mathrm t}$ to the orthonormal vectors~$M^{-1/2}\sum_o e_{x,o}\otimes e_{x,o}$. In the differentiated diagonal in~\eqref{e.center.pair} the vector is~$\tau'\mathcal Q\,\dot v/(\Delta+\tau'v_*)$, so no factor~$\lVert\one\rVert$ occurs. The undifferentiated trace multipliers are kept exact.

\smallskip

To check the precision, count a power~$j$ when the norm and the error divided by the input precision are bounded by~$Ch_0^j$ for the first approximation, or by~$C(n+M)^j$ for the second. Products add the powers, a bounded inverse preserves the error power, and a sum over directions at one root adds at most two. We can take three for~$G_s$, zero for a direction and six for~$X_s$, the inverse Jacobian and the continuation inverses. The first trace derivative has power at most~$6+2\cdot3=12$. The corrected direction has power~$13$ and the first resolvent derivative~$19$. Two corrected directions with the intervening resolvent, summed on one root, have power~$2+2\cdot13+3=31$. Taking the trace between two resolvents and solving gives~$43$, hence at most~$50$ for the resolvent drift. This gives~$22$ and~$53$ for the noise and remaining drift of~$X_s$, and~$34$ and~$65$ after continuation, the latter including the quadratic term of power~$6+2+22+6+22+6$. The extra inverses in~\eqref{e.transfer.real} have power at most~$12$ each. The quadratic term there has power at most~$3\cdot12+2\cdot34+2=106$. Even after differentiating both trace multipliers all powers are below~$10^3$. Thus the first precision gives the asserted error, and the second can be taken arbitrarily small.
\end{proof}

The displacement acts on the coefficients in~\eqref{e.continuation.noise} before integration. We give the bounds for these coefficients in the case needed here. They use the tests only up to~$\sigma$.

\begin{lemma}[Coefficients for a conjugate pair]
\label{l.continuation.coefficients}
Up to~$\sigma$, with~$\upsilon$ of Definition~\ref{d.thresholds},
\begin{equation}
\label{e.continuation.coefficients}
\Bigl\lVert\sum_\iota N_\iota^*N_\iota\Bigr\rVert+\Bigl\lVert\sum_\iota N_\iota N_\iota^*\Bigr\rVert+h^2\lVert\Upsilon_X\rVert\le CR^{1000}\upsilon h^6\,.
\end{equation}
The inverse Jacobian of the repeated upper parameter satisfies
\begin{equation}
\label{e.continuation.jacobian}
\lVert(\Id-\tau X_s^{++}S)^{-1}\rVert_{\infty\to\infty}\le CR^{10}\,.
\end{equation}
\end{lemma}

\begin{proof}
Proposition~\ref{p.orbitalbounds} gives~\eqref{e.Mthree} since the basic bounds and the orbital tests hold. At degree~$j$ the sum of the coefficients in~\eqref{e.split} is~$3^j$, and a positive degree gives at most~$h^{-1}$ on a bond. Thus~\eqref{e.drift} applies. We suppress the time in the proof.

\smallskip

\emph{Step 1.} The bound~\eqref{e.continuation.jacobian} follows from Lemma~\ref{l.M1.inverse}, by~\eqref{e.continuation.inverse},~$\varrho\le R^4$ and~$\log(n+M)\le R$.

\smallskip

Write~$w_\iota=S\dot g_\iota$, so that~$V'_\iota=V_\iota-\tau\diag(w_\iota)$ in~\eqref{e.ito}. For each root with direction set~$\mathcal A$ and each site~$x$,
\begin{equation}
\label{e.continuation.feedback}
\sum_{\iota}\lvert w_\iota(x)\rvert^2+\sum_{\iota\in\mathcal A}\sum_y\lvert w_\iota(y)\rvert^2\le CR^{60}\upsilon^2h^2\,.
\end{equation}
Indeed, every row and column of~$(\lVert G_{xy}\rVert^2)_{xy}$ has Euclidean norm at most~$M\upsilon h$, by Lemma~\ref{l.M3.ward}. Before applying the inverse Jacobian, the derivative at~$x$ is~$-M^{-1}\Tr(GV_\iota G)_{xx}$. For a direction on~$\{y,y'\}$ its modulus is bounded by~$C\lVert G_{xy}\rVert\lVert G_{y'x}\rVert$ plus the reversed term. The same bound with~$y'=y$ holds at a site. Squaring and summing over roots at fixed~$x$ or over~$x$ at a fixed root gives~$CM^4\upsilon^2h^2$ by Cauchy--Schwarz and the bound of~$2M^2$ directions per root. Apply~\eqref{e.continuation.jacobian} in the first case, with the triangle inequality over the directions in Euclidean norm, and~\eqref{e.continuation.inverse} in the second. Multiplication by~$S$ preserves both bounds.

\smallskip

\emph{Step 2.} For a unit site vector~$f$ in Euclidean norm, let~$Y_f=G\diag(f)G^*$ or~$G^*\diag(f)G$ and let~$w_f=(X^++(X^+)^{\mathrm t})\lvert f\rvert$. The Ward bound on an end of~$G$ is~$R^2h$, so
\begin{equation}
\label{e.continuation.product}
\lVert Y_f\rVert_{\rm HS}\le\sqrt M R^4h^3\,,\qquad \lVert(Y_f)_{xy}\rVert_{\rm HS}^2\le M^2 w_f(x)w_f(y)\,,\qquad \lVert w_f\rVert_2\le8h^2\,.
\end{equation}
For the first inequality use~$\lVert G\rVert\le R^2h^2$ on one factor and the site bound on the other. For the second use block Hilbert--Schmidt norms and Cauchy--Schwarz in the intermediate site. For~$Y_f=G\diag(f)G^*$, cyclicity of the trace gives
\begin{equation*}
(N_\iota f)_y=-M^{-1}\Tr\bigl(V'_\iota Y_fP_yG+(V'_\iota)^*G^*P_yY_f\bigr)\,.
\end{equation*}
Split~$P_y$ into its~$M$ orbital projections. Cauchy--Schwarz in this sum costs~$M$, while squaring the normalized trace gives~$M^{-2}$. Apply the rank-one bound of~\eqref{e.bracket} to each summand, taking adjoints in the second term. The sum of squares over~$\iota,y$ is then at most a constant times the sum over the seven shifts~$x'-x$ of
\begin{equation*}
\sum_{x,y}\lVert G_{yx}\rVert^2\lVert(Y_f)_{x'y}\rVert_{\rm HS}^2\,,
\end{equation*}
together with the corresponding expression for~$\bar f$ and with the ends interchanged when taking the transpose. On~$\lVert G_{yx}\rVert^2\le\upsilon$ use the first bound of~\eqref{e.continuation.product}. On the complement the matrix of squared block norms has row and column sums at most~$M^2\upsilon h^2$, by Step~1. Schur's test and the other two bounds of~\eqref{e.continuation.product} give~$CM^4\upsilon h^6$. For the transposed noise use~$G^*\diag(f)G$ and interchange the two ends of~$G$. This proves both noise bounds.

\smallskip

\emph{Step 3.} Test~$\Upsilon_X$ against two Euclidean unit vectors~$f,f'$. A drift~$G\Upsilon G$ inserted in one factor gives at most
\begin{equation*}
M^{-1}\lVert\Upsilon\rVert\,\lVert Y_f\rVert_{\rm HS}\lVert\diag(f')G\rVert_{\rm HS}\le CR^{156}\upsilon h^4\,,
\end{equation*}
by~\eqref{e.drift}, with the appropriate order of the factors. In the quadratic variation the product of the two uncorrected directions was removed in~\eqref{e.continuation.noise}. For a mixed product consider~$\sum_\iota V_\iota Y_f\diag(\bar w_\iota)$. At a fixed shift~$x'-x$, its block at~$(x,y)$ is obtained by left multiplication of~$(Y_f)_{x'y}$ by a matrix of squared norm at most~$CM^2\sum_{\iota\in\mathcal A(x,x')}\lvert w_\iota(y)\rvert^2$, by Cauchy--Schwarz. This scalar bound has row and column sums at most~$CM^2R^{60}\upsilon^2h^2$ by~\eqref{e.continuation.feedback}. By~\eqref{e.continuation.product} and Schur's test, the Hilbert--Schmidt norm of the sum is at most~$CM^2R^{30}\upsilon h^3$. Pair it with~$Y_{f'}$ and multiply by~$\tau/M$. Right multiplication gives the same bound. The two diagonal factors together multiply each block by at most~$CR^{60}\upsilon^2h^2$ before multiplication by~$\tau^2$. Using~$\tau h^2\le1$,~$\upsilon\le1$ and~$M\le R$ gives the drift bound in~\eqref{e.continuation.coefficients}.
\end{proof}

\begin{proposition}[One doubling along the continuation]
\label{p.F.continuation}
In the tests for the continuation, let~$q_*>10^{14}$, and let~$\sigma\le s_{\rm ex}$ be a common stop up to which the distances to the references of each pair and conjugate pair, and at a real parameter the relative error and the cell root mean square of~$\Im g-\Im\msc\one$, are at most~$\varepsilon_2$. Let the cells have diameter at most~$CJ$, and~$\lvert\Delta\rvert\le J^{0.005}\eta$ at every pair. For large~$J$, outside an event of probability at most~$\exp(-J^{0.00004})$ given~$\mathfrak F_{s_{\rm in}}$, for every doubling interval~$[s_a,s_b]$ and~$s_a\le s_1\le s_2\le s_b\wedge\sigma$:
\begin{enumerate}[label=\textup{(\alph*)}]
\item every block of~$G$ changes by at most~$J^{0.00003}h_a^{-1/2}$ between~$s_1$ and~$s_2$;
\item the distance at~$s_2$ of the data at~$s_2$ from the continuation of the data at~$s_1$ is at most~$h_a^{-0.2}$, and at a real parameter, with~$\tau_2=1-s_2$, so is~$\lVert[\mathcal C_{\tau_2}]\rVert_{\tau_2}+\lVert[\T]\rVert+\lVert[\mathcal F_{\tau_2}]\rVert$;
\item~$\Delta_i\le h_a^{-0.2}$ for~$i=1,2,3$, with~$\Delta_i$ of~\eqref{e.M3.damped} on~$[s_a,s_b\wedge\sigma]$.
\end{enumerate}
\end{proposition}

\begin{proof}
We first estimate differences of two continuations to a fixed final time. The relative norm requires cancellation on each box of roots. For the displacement estimate we need instead a bound on the coefficients summed over all roots, with the time-dependent displacement inside the integral.

\smallskip

\emph{Step 1.} The distance bounds give~\eqref{e.continuation.small} with~$2\varepsilon_2$ and the gap in~\eqref{e.continuation.inverse}. Proposition~\ref{p.orbitalbounds} gives~\eqref{e.Mthree} in both orientations without the empirical hypothesis. By~\eqref{e.hd}, on this interval we have the deterministic bound
\begin{equation*}
\upsilon\le\bar\upsilon\coloneqq CR^2J^{10^{-8}/2}h_0^{-1/2}\,,\qquad \bar\upsilon\mathsf f\le1\,.
\end{equation*}
Here we use the base family only. Take~$w=J^{0.00005}$. For a deterministic final time in the interval the bound of Proposition~\ref{p.increments} is
\begin{equation}
\label{e.continuation.size}
CR^{2000}(\sqrt{w\bar\upsilon}+\bar\upsilon)\le Ch_0^{-0.24}\,.
\end{equation}
Indeed,~$J\le2h_0$ and~$\nu_0\le10^{-16}$. The change of a block is at most~$CR^{200}\bar\upsilon(1+\sqrt{w/M})$, giving~(a). This also bounds the change of the trace in the maximum norm. For opposite signs the factor in passing from the estimate on~$h_0^{-2}\mathcal Y$ to the term with weight~$\tau'+\lvert\Delta\rvert$ is at most~$C\sup h^2(\tau+\lvert\Delta\rvert)\le CJ^{0.005}$, since~$\lvert\Delta\rvert\le J^{0.005}\eta$. For equal signs the factor is bounded. We can subtract the estimates from the left endpoint at two times before the final time, with a factor two.

\smallskip

\emph{Step 2.} Partition~$\Lambda$ into boxes with sides comparable to~$n'$ of~\eqref{e.continuation.radii}, taking the whole cube if~$n'\ge n$. The exact integrated increment~$Y$ of a centered matrix on one group of roots has zero sums by Lemma~\ref{l.continuation.local}. Split it into parts anchored at a site of its box (Definition~\ref{d.M2.anchor}), according to whether both indices lie in the enlargement by~$n'$, both lie in the enlargement by~$n''$ but not both in the first, or one lies outside the second. Intersect all enlargements with~$\Lambda$.

\smallskip

We estimate the last two parts of~\eqref{e.M2.anchor}. For a list of~$k$ entries with stopped drift and Euclidean norm of the noise coefficients at most~$b$, the scalar maximal inequality bounds their integrals by~$Cb(1+\sqrt{\log(2k)+w})$, except on an event of probability at most~$e^{-w}$. For polynomial lists in~$n+M$, the extra factor is at most~$Ch_0$. In the second part each entry is therefore bounded by~$Ch_0^{4+2+1-10^5}$, allowing~$Ch_0^4$ roots per box and~$Ch_0^2$ directions per root. There are at most~$Ch_0^{42}$ pairs of indices in the larger box. Each summand in~\eqref{e.M2.anchor} has norm at most twice the modulus of its coefficient. The overlap is at most~$C(1+n''/n')^3\le Ch_0^{21}$, and the remaining factor in~\eqref{e.M2.localization}, with~$r=h_0$ by~\eqref{e.M1.floor}, is~$h_0^{12}$. In the last part take~$N=2000$ in Lemma~\ref{l.continuation.local}. Even summing over the cube, the numbers of entries, directions and boxes, the maximal inequality and the inverse energy on~$\one^\perp$ give a factor at most~$C(n+M)^{20}$, since the cube Poincar\'e inequality bounds the inverse by~$1+Cn^2$. The last two terms in~\eqref{e.M2.localization} are thus at most~$Ch_0^{-10}$. The first part has bounded overlap and Proposition~\ref{p.M2.localization} gives the bound~\eqref{e.continuation.size} multiplied by~$Ch_0^{2\cdot10^{-6}}$, up to these tails. When~$n'\ge n$, apply~\eqref{e.M2.boxes} directly to the whole cube as one box, with no tails.

\smallskip

\emph{Step 3.} For each of the three coordinates, multiply the coefficients in~\eqref{e.continuation.noise} by~$h^{-2}((x_i-y_i)/h)^{200}$. With a smooth cutoff equal to one up to~$n'$ and zero beyond~$2n'$, the operator norm of this multiplication is at most~$Ch_0^{-2}(n'/h_0)^{200}$. The Fourier argument of Lemma~\ref{l.continuation.initial} applies to the summed drift and to the row and column concatenations of~$(N_\iota)_\iota$, using the same diagonal phases in every copy.

\smallskip

For the complementary part fix~$x$ and sum first over the roots within~$n''/100$ of both~$x$ and~$y$. There are at most~$Ch_0^{21}$ choices for the root and as many for~$y$. Since~$\lvert x-y\rvert_\infty>n'$, one index is farther than~$n'/100$ from the root. The absolute row sum is thus at most~$Ch_0^{42+2+1200-10^5}$, including all directions and the factor~$(n''/h_0)^{200}$. For all other roots the bound~$(n+M)^{-2000}$ absorbs the full volume, the directions and the factor~$n^{200}$. The column estimate is identical. Schur's test on the matrix of Euclidean norms over directions bounds both concatenations, by Cauchy--Schwarz at each site.

\smallskip

The interval has duration at most~$h_0^{-2}$. By~\eqref{e.continuation.coefficients}, the integrated squared norms of both noise concatenations and the integral of the drift norm are therefore at most, respectively,
\begin{equation*}
Ch_0^{400\cdot10^{-6}}R^{1000}\bar\upsilon+Ch_0^{-10}\,,\qquad Ch_0^{200\cdot10^{-6}}R^{1000}\bar\upsilon+Ch_0^{-10}\,.
\end{equation*}
Lemma~\ref{l.M2.maximal} bounds the noise integral by~$C\sqrt w$ times the square root of the first bound except on an event of probability at most~$Cn^3e^{-cw}$ for each coordinate. Indeed, for the Hermitian dilation of the integral the bracket has as its two diagonal blocks the integrals of the products in~\eqref{e.continuation.coefficients} after displacement. Integration by parts bounds the damped integral by twice the supremum of the undamped integrals. This proves~(c).

\smallskip

\emph{Step 4.} Take a deterministic mesh of final times including the endpoints of the interval, of spacing at most~$(n+M)^{-k}$ with~$k$ fixed and large. For a current time~$s_2$ up to~$\sigma$ and an earlier time~$s_1$ in the same interval, use the next mesh point~$s'\ge s_2$. The preceding estimates compare the continuations from~$s_1$ and~$s_2$ to~$s'$. Move both final times back to~$s_2$, holding the two data fixed. Indeed,~$\partial_{s'}\mathcal Y=\mathcal Y S\mathcal Y$ and~$\lVert\mathcal Y\rVert\le Ch_0^2$. The derivatives of the scalar multipliers in~\eqref{e.center.pair} are bounded by~$C/(\lvert\Delta\rvert+\tau')\le Cn^2$, and the inverses of Lemma~\ref{l.continuation.local}, Step~2, stay bounded. Thus all derivatives in the final time are polynomially bounded in~$n+M$.

\smallskip

The two centered differences still have zero sums. For a spectral value~$\lambda$ of~$\Id-S$, excluding the constant mode at~$\Delta=0$, the ratio of the energy at~$s'$ to that at~$s_2$ is
\begin{equation*}
1+\frac{s'-s_2}{\lambda+\lvert\Delta\rvert+1-s'}\le1+Cn^2(s'-s_2)\,.
\end{equation*}
Thus the rounding error in the relative estimate is at most~$C(n+M)^{-10}$ for sufficiently large~$k$. This argument uses the path only through~$s_2$, even if~$\sigma<s'$. At the actual final time, restore the diagonal of~\eqref{e.center.pair}. Its relative change is at most~$C\lVert\mathcal Q(v_{s_2}-v_{s_1})\rVert_\infty$, since~$\lvert\alpha_\tau\rvert\le C\lvert\Delta\rvert/(\lvert\Delta\rvert+\tau)$ and~$\mathcal E_\tau\succeq\lvert\Delta\rvert/(\lvert\Delta\rvert+\tau)$. At~$\Delta=0$ the diagonal is zero. At a real parameter the change in the trace transform is bounded by~(a) times a constant, and undoing the transforms gives the operator norm comparison of~$\mathcal F$.

\smallskip

All normalized errors are at most~$h_0^{-0.2}$ since~$-0.24+0.005+202\cdot10^{-6}<-0.2$. The integrands are zero after~$\sigma$ and on intervals never reached. Summing the failure bounds over the~$O(1+\log n)$ intervals, the boxes, blocks, mesh points, tail entries, pairs and the three displaced martingales gives at most
\begin{equation*}
C(n+M)^C\exp(CM-cJ^{0.00005})\le\exp(-J^{0.00004})\,,
\end{equation*}
by~$M,\log(n+M)\le R$.
\end{proof}

\subsection{Continuation through the doubling intervals}

\begin{proof}[Proof of Proposition~\ref{p.propagation}]
We first use only items~\textup{(i)} and~\textup{(iii)} of Definition~\ref{d.initial}. We work up to~$\sigma$ on the event of Proposition~\ref{p.F.continuation}.

\smallskip

\emph{Step 1.} We apply the second assertion of Proposition~\ref{p.continuation} at the time~$s_a$, the intervening doubling times and the time of comparison. All data and their continuations lie in the neighborhood of Proposition~\ref{p.continuation} by the choice of~$\sigma$. At a real parameter we use~\eqref{e.M1.two} for each difference, with the composition rule~\eqref{e.M1.compose}. The sum is bounded by
\begin{equation*}
C\sum_{h_0}h_0^{-0.2}\le Ch_a^{-0.2}\,,
\end{equation*}
where the first interval starts at length at least~$h_a/2$. We use the original boxes and orders also on the part of this interval after~$s_a$. Summation of Proposition~\ref{p.F.continuation}~(a) from~$s_J$ gives a bound~$CJ^{0.00003}h(s_J)^{-1/2}$ on the change of each block, hence also on the change of the trace at every site.

\smallskip

Taking~$s_a=s_J$, compare also with the continuation of the reference by Proposition~\ref{p.continuation}. For equal signs this gives the factor~$(h(s_J)/h)^2$ in the assertion. At a real parameter the distance to the reference is bounded by Lemma~\ref{l.M1.exit}.

\smallskip

To retain the coefficient one in~\eqref{e.continuation.real}, apply Corollary~\ref{c.M1.real.chain} at~$s_J$ and the marked times. The change of the transform costs at most a constant times the bound of Proposition~\ref{p.F.continuation}~(a), since the continued trace difference~$v$ stays fixed. By~(b) there, each term of the sum in~\eqref{e.M1.real.chain} is at most~$Ch_0^{-0.2}$, with the original grid throughout. This gives~\eqref{e.continuation.real} and strictly improves all the distance and block bounds for small enough~$\mu_0$ and large~$J$.

\smallskip

\emph{Step 2.} Let~$Y_{\rm in}$ be the largest of the displacement errors~$\mathsf m_i$ of~\eqref{e.M3.moment} at the beginning of a doubling interval, and~$Y_{\rm end}$ the largest at its end if a full doubling is reached. The stop gives the hypotheses of Lemma~\ref{l.M3.moment}, and Proposition~\ref{p.F.continuation}~(c) gives~$\Delta_i\le h_0^{-0.2}\le1/200$. Choose~$\varepsilon_2$ small and~$J$ large so that~$\varepsilon_3\le1$. From~$Y_{\rm in}\le1/4$ the lemma gives~$\mathsf m_i<3/10$ on the interval, and~$Y_{\rm end}<1/16$ since then~$h^2=4h_0^2$.

\smallskip

If~$\mu=o_M(1)$, Step~1 lets us replace~$\varepsilon_2$ in Lemma~\ref{l.M3.moment} by~$C(\mu+J^{-0.1})$. Thus~$\varepsilon_3=o_M(1)$ uniformly, and~\eqref{e.M3.sup} and~\eqref{e.M3.shortened} at a full doubling, for each coordinate, with Proposition~\ref{p.F.continuation}~(c), give
\begin{equation*}
Y_{\rm end}\le(2^{-202}+10/91)Y_{\rm in}+o_M(1)\le Y_{\rm in}/4+o_M(1)\,.
\end{equation*}
By the time~$h\ge J^{40}$ there have been at least~$\lfloor39\log_2 J\rfloor$ full doublings. Summing the geometric series and using the supremum bound on the last fraction proves the assertion.

\smallskip

\emph{Step 3.} For this step it suffices to add~\ref{i.P1}, which follows from item~\textup{(ii)} by Lemma~\ref{l.continuation.initial}. Apply Proposition~\ref{p.persist} to each upper parameter in the tests for the continuation of Definition~\ref{d.sequences}, with~$C_{\rm cor}=1$. There are no corrections, and~\ref{i.P2} and~\ref{i.P3} concern only the tests with jumps. The initial ratios are below~$1/8$ by Lemma~\ref{l.continuation.initial}. The common stop~$\sigma$ is no later than the exit time of Definition~\ref{d.exit} for either upper parameter, since the bounds of Definitions~\ref{d.basic} and~\ref{d.evolution} hold up to~$\sigma$. In particular~\eqref{e.hyp} is imposed there from the outset. Thus we can use the persistence up to~$\sigma$, without assuming the improved displacement bound of Step~2. It gives the factor~$3/4$ also at changes of the boxes, since Proposition~\ref{p.persist} includes the new boxes at each doubling time.

\smallskip

Consequently every inequality that could cause an exit is strict, including~\eqref{e.path.norm} on the event of Lemma~\ref{l.continuation.initial}. The extension of the branch proved after~\eqref{e.continuation.inverse} and continuity between the deterministic changes of boxes give the assertion through~$s_{\rm fin}$. The sum of the conditional failure bounds is at most
\begin{equation*}
Cn^3\exp(-cMJ^2R^4)+3\exp(-J^{0.00004})\le\exp(-J^{0.00003})\,.
\end{equation*}
For a prescribed list with separate starts at the same scale, let~$\Omega_j$ be the event that the initial estimate with~$\mu\le\mu_0$ holds at the~$j$th start,~$\mathcal G_j$ the information there and~$\mathcal B_j$ the subsequent failure. Then
\begin{equation*}
\P\Bigl(\bigcup_j(\Omega_j\cap \mathcal B_j)\Bigr)\le\sum_j\E\bigl[\one_{\Omega_j}\P(\mathcal B_j\mid\mathcal G_j)\bigr]\le C(n+M)^C\exp(-J^{0.00003})\le\exp(-J^{0.00002})\,.
\end{equation*}
Only the corresponding initial event enters each conditional estimate. At a common start we use the conditional union bound directly.
\end{proof}

\subsection{Blocks and columns}

\begin{proposition}[Blocks and profiles at long lengths]
\label{p.longprofile}
On the event of Proposition~\ref{p.propagation}, every block of~$G_s$ changes by at most~$J^{0.00004}h_a^{-1/2}$ between any two times of length at least~$h_a$, hence by at most~$J^{-1/4}$ on the entire interval. Fix~$q_1\ge1$ and include a further family of order~$q\ge q_*$ with~$2q\ge q_1+2$ and~$C_{\rm fam}\ge C_{\rm d}$ sufficiently large for~$q$. For large~$M,J$ depending also on~$q_1,q$, on this event at every time with~$h\ge J^{40}$,
\begin{equation}
\label{e.longprofile}
\lVert(G_s)_{xy}\rVert\le J^{25}p_h(x,y)\,,
\end{equation}
with~$p_h$ of order~$q_1$.
\end{proposition}

\begin{proof}
Sum~(a) of Proposition~\ref{p.F.continuation} from the interval containing the earlier time, starting at length at least~$h_a/2$. This gives~$CJ^{0.00003}h_a^{-1/2}\le J^{0.00004}h_a^{-1/2}$. The length~$J$ used in the thresholds is unchanged.

\smallskip

At~$h\ge J^{40}$ we have~$J^8(h(s_J)/h)^{1/4}\le J^{-7/4}$, so the displacement length of the further family is~$C_{\rm fam}h$. If~$r'\coloneqq\lvert x-y\rvert_\infty\ge h$, the block test on a largest coordinate gives
\begin{equation*}
\lVert(G_s)_{xy}\rVert\le J^{10^{-4}}h^{-1/2}(C_{\rm fam}h/r')^q\le C J^{10^{-4}}p_h(x,y)\,,
\end{equation*}
by~$2q\ge q_1+2$. If~$J^{40}\le r'<h$, apply this test at the earlier time of length~$r'$ and then the block increment from that time. The resulting bound is~$CJ^{10^{-4}}(r')^{-1/2}$. If~$r'<J^{40}$, the initial bound and the increment give~$R+J^{-1/4}$, while~$p_h(x,y)\ge cJ^{-20}$. These three estimates give~\eqref{e.longprofile}. To use a different length~$h'$ in the profile on the right, one multiplies the bound by at most~$\max(1,h/h')^{q_1/2}$.
\end{proof}

For the column estimates we take one prescribed upper parameter with its adjoint and repetition. We use~$p_x,U(\psi)$ of~\eqref{e.displaced} with~$s_0=s_J$, and put
\begin{equation*}
u_x\coloneqq1+\lVert\Im(G_{s_J})_{xx}\rVert\,,\qquad W_x\coloneqq1+(S\Im g_{s_J})_x+u_x+(Su)_x\,.
\end{equation*}
We extend~$u$ and~$Su$ by zero outside~$\Lambda$ when translating them.

\begin{proposition}[Column tests persist]
\label{p.columns}
Fix an integer~$m\ge q_*$ and use~$m$ as the base order in~\eqref{e.continuation.orders} before choosing~$C_{\rm d},q_0,c_{\rm w},\mu_0$. Under the hypotheses of Proposition~\ref{p.propagation}, for large~$M,J$ depending also on~$m$, outside conditional probability~$\exp(-J^{0.00003})$, at all times with~$J^2\le h\le n$, for both orientations, every site~$x_0$, unit vector~$\psi$ there and~$0\le q\le m$,
\begin{equation}
\label{e.columns}
\sum_xp_x^2\le C_mhU(\psi)^2\,,\qquad \sum_xW_x\bigl(1+\lvert x-x_0\rvert_\infty/h\bigr)^qp_x\le C_mh^2U(\psi)\,.
\end{equation}
The second estimate holds also with~$u+Su$ replaced by~$u(\cdot+b)+S(u(\cdot+b))$ or~$u(\cdot+b)+(Su)(\cdot+b')$ for fixed~$b,b'\in\Z^3$, with constants depending also on the shifts.
\end{proposition}

\begin{proof}
By the proof of Proposition~\ref{p.propagation}, items~\textup{(i)} and~\textup{(iii)} of Definition~\ref{d.initial} and~\ref{i.P1} suffice to keep all four tests of~\eqref{e.tests} throughout the interval. For~$h\ge J^2$,~\eqref{e.hd} gives~$h_{\rm d}=C_{\rm d}h$. Write~$w_x=(S\Im g_{s_J})_x$. The fourth-power test and the three pure column tests read
\begin{equation}
\label{e.column.pure}
\sum_xp_x^2\le C_{\rm d}hU(\psi)^2\,,\qquad
\sum_xw_x\Bigl\lvert\frac{x_i-(x_0)_i}{C_{\rm d}h}\Bigr\rvert^{2m}p_x\le h^2U(\psi)\qquad(1\le i\le3)\,.
\end{equation}
In the reverse orientation the displacement changes sign before taking the squared norm. The weights~$w_x$ and~$U(\psi)$ are unchanged.

\smallskip

Here we use item~\textup{(ii)} of Definition~\ref{d.initial}. For~$r'\ge h$, the set~$Q_{r'}\coloneqq\{x\in\Lambda:\lvert x-x_0\rvert_\infty<r'\}$ is a box of sides at least~$\min(n,\lceil r'\rceil)$ and at most~$2r'+1$. The averages of~$u^{16}$ and~$(\Im g_{s_J})^{-12}$ are bounded on~$Q_{r'}$ and on its enlargements by any fixed distance within~$\Lambda$. Indeed,~$u_x\le1+\lVert(G_{s_J})_{xx}\rVert$, and the block norm and inverse trace are each bounded by the fixed threshold plus their excess. Jensen's inequality gives~$w^{-12}\le S((\Im g_{s_J})^{-12})$,~$w\le Su$ and~$(Su)^{16}\le S(u^{16})$. Sum using the unit column sums and the range of~$S$. For either shifted expression, enlarge by~$1+\lvert b\rvert_\infty+\lvert b'\rvert_\infty$ and use zero extension for the translated term. In particular for every indicated~$W$, with~$w$ always unshifted,
\begin{equation*}
\sum_{Q_{r'}}(W^{16}+w^{-12})\le C(r')^3\,,\qquad \sum_{Q_{r'}}W^8w^{-6}\le C(r')^3\,,
\end{equation*}
the latter by Cauchy--Schwarz.

\smallskip

On~$Q_{2h}$ use Cauchy--Schwarz with~\eqref{e.column.pure}. The two factors are at most~$Ch^{3/2}$ and~$C_mh^{1/2}U(\psi)$. On~$Q_{2kh}\setminus Q_{kh}$ with~$k=2^j$,~$j\ge1$, one coordinate has displacement at least~$kh$. Summing the three tests of~\eqref{e.column.pure} gives~$\sum w_xp_x\le C_m k^{-2m}h^2U(\psi)$ there. On this shell H\"older's inequality gives
\begin{equation*}
\sum W_xp_x\le\Bigl(\sum w_xp_x\Bigr)^{3/4}\Bigl(\sum p_x^2\Bigr)^{1/8}\Bigl(\sum W_x^8w_x^{-6}\Bigr)^{1/8}\le C_m k^{-3m/2+3/8}h^2U(\psi)\,.
\end{equation*}
The series still converges after multiplication by~$(1+2k)^m$. This proves~\eqref{e.columns} on the same event.
\end{proof}

In particular the operator norms of~$G_sP_{x_0}$ and~$P_{x_0}G_s$ are at most~$C_mR^{1/2}h$, by~$W\ge1$ and~$U(\psi)\le R$. For two columns~$p,\widetilde p$ at lengths~$h_1,h_2$ with initial quadratic forms~$U,\widetilde U$, suppose a common nonnegative weight~$W$ is bounded pointwise by a fixed multiple of each of their weights in~\eqref{e.columns}. Cauchy--Schwarz with orders~$2k\le m$ and zero gives
\begin{equation*}
\sum_xW_x\bigl(1+\lvert x-x_0\rvert_\infty/h_1\bigr)^k\sqrt{p_x\widetilde p_x}\le C_mh_1h_2\sqrt{U\widetilde U}\,,
\end{equation*}
where~$x_0$ is the first center and the constant includes the comparison factors. The empirical bounds alone give no pointwise comparison of the two weights.
\section{Changes of data and the initial estimate at every length}
\label{s.M7b}

The continuation of Section~\ref{s.M7a} uses a fixed imaginary part for all the upper parameters in a comparison. To compare two different imaginary parts we change the spectral parameter while there is still a positive time~$\tau$ left. This gives bounds on the blocks and the two-resolvent matrix. For a change of the input at fixed parameters we need the stronger comparison in the relative norms, which uses the two cancellations in~\eqref{e.center.pair}.

\subsection{The spectral parameter}

Let~$h_*\ge J$,~$\tau=h_*^{-2}$ and~$s=1-\tau$. Write~$G=G_s$,~$g=g_s$ and~$X=X_s$ at this time, and mark the new data by a prime. We use a fixed Hermitian input on the cube~$\Lambda$ and the same~$S$ throughout the comparison. As in Section~\ref{s.M7a}, the field is fixed subject to~\ref{a.C3}. Constants in estimates may change from line to line and are uniform in the cube, the field and the lengths, with dependence on~$I,c_*$ and the fixed parameters of the statements.

\begin{proposition}[Change of the spectral parameter]
\label{p.paramchange}
For each old parameter, upper or a real energy~$E$, assume a solution on the branch of Proposition~\ref{p.stability}. Suppose all blocks of~$G$, the inverses of~$\Im G_{xx}$ and the inverse of~$\Id-\tau X^{++}S$ have norm at most~$h_*^{0.001}$, the last on~$\ell^\infty$, with strict inequalities at~$E$. Move one or both parameters by at most~$Ch_*^{-10}$, keeping all old and new imaginary parts in~$[0,Ch_*^{-10}]$. For~$h_*$ sufficiently large depending on~$C$, the new solutions are on the positive branch and, for either choice of signs,
\begin{equation}
\label{e.paramchange}
\left\{
\begin{aligned}
&\lVert g'-g\rVert_\infty+\max_{x,y}\lVert G'_{xy}-G_{xy}\rVert\le h_*^{-7}\,,\qquad \lVert G'-G\rVert\le h_*^{-5}\,,\\
&\lVert X'-X\rVert+\lVert X'-X\rVert_{\infty\to\infty}+\lVert X'-X\rVert_{1\to1}\le h_*^{-5}\,.
\end{aligned}
\right.
\end{equation}
\end{proposition}

\begin{proof}
For a matrix~$Y$ on the orbitals write~$\langle Y\rangle_x=M^{-1}\Tr Y_{xx}$. We first change one upper parameter. The estimate for the blocks gives a ball on which the trace equation is contractive after multiplication by the old inverse Jacobian. To obtain the operator bound we will need the smaller radius given by the error at the center of this ball. The matrix identity underlying~\eqref{e.ward} is
\begin{equation*}
\Im G=G^*\diag(\Im z+\tau S\Im g)G=G\diag(\Im z+\tau S\Im g)G^*\,.
\end{equation*}
The weight is at least~$h_*^{-2.001}$. Testing first on an arbitrary unit vector and then on one supported at a single site gives
\begin{equation*}
\lVert G\rVert\le h_*^{2.002}\,,\qquad \max_x\bigl(\lVert P_xG\rVert+\lVert GP_x\rVert\bigr)\le 2h_*^{1.002}\,.
\end{equation*}
Indeed, for the first bound use~$\lVert\Im G\rVert\le\lVert G\rVert$ and for the second use~$\lVert\Im G_{xx}\rVert\le h_*^{0.001}$.

\smallskip

\emph{Step 1.} Freeze the inverse~$\mathcal I=(\Id-\tau X^{++}S)^{-1}$ and consider on~$\lVert b\rVert_\infty\le h_*^{-7}$ the map
\begin{equation}
\label{e.trace.iteration}
b\mapsto b+\mathcal I\bigl(\langle G(b)\rangle-g-b\bigr)\,,\qquad
G(b)\coloneqq\bigl(G^{-1}-(z'-z)\Id-\tau\diag(Sb)\bigr)^{-1}\,.
\end{equation}
Put~$u\coloneqq\lvert z'-z\rvert+\tau\lVert b\rVert_\infty\le2h_*^{-9}$. Since~$u\lVert G\rVert\le1/2$, the resolvent identity with the old resolvent at both ends gives, for~$\delta G=G(b)-G$,
\begin{equation}
\label{e.trial.resolvent}
\lVert\delta G\rVert\le2h_*^{4.004}u\,,\qquad \max_{x,y}\lVert\delta G_{xy}\rVert\le2h_*^{2.004}u\,,\qquad \max_x\bigl(\lVert P_x\delta G\rVert+\lVert\delta G P_x\rVert\bigr)\le4h_*^{3.004}u\,.
\end{equation}
In particular the bounds on the two ends of~$G$ hold with a factor two for~$G(b)$.

\smallskip

To estimate the derivative in~\eqref{e.trace.iteration}, denote by~$X^{++}(b)$ the matrix with both resolvents replaced by~$G(b)$. For any two orbital matrices~$Y,Y'$ we have
\begin{equation}
\label{e.trace.ends}
\sum_y M^{-1}\lvert\Tr(Y_{xy}Y'_{yx})\rvert
\le M^{-1}\lVert P_xY\rVert_{\rm HS}\lVert Y'P_x\rVert_{\rm HS}
\le\lVert P_xY\rVert\,\lVert Y'P_x\rVert\,.
\end{equation}
This follows from Cauchy--Schwarz and the rank~$M$ of~$P_x$. The column estimate interchanges the two ends. Apply~\eqref{e.trace.ends} to~$(\delta G,G)$ and~$(G(b),\delta G)$. The row and column sums of absolute values of~$X^{++}(b)-X^{++}$ are at most~$Ch_*^{4.006}u$, and Schur's test gives the same operator bound. Thus the derivative of~\eqref{e.trace.iteration} is
\begin{equation*}
\mathcal I\tau\bigl(X^{++}(b)-X^{++}\bigr)S\,,
\end{equation*}
of norm at most~$Ch_*^{0.001-2+4.006-9}<1/2$ on~$\ell^\infty$.

\smallskip

\emph{Step 2.} At~$b=0$ we have~$u\le Ch_*^{-10}$. By the block estimate in~\eqref{e.trial.resolvent}, the image of zero has norm at most~$Ch_*^{0.001+2.004-10}$. The map therefore takes the ball strictly into itself. Its fixed point satisfies~$\lVert b\rVert_\infty\le Ch_*^{-7.9}$ and~$\langle G(b)\rangle=g+b$. Now~$u\le Ch_*^{-9.9}$. Inserting this improved bound in~\eqref{e.trial.resolvent} gives the first line of~\eqref{e.paramchange}. In particular~$\Im G(b)_{xx}$ is positive definite at every site. When~$\Im z'=0$ we also need the invertibility of
\begin{equation*}
\Id-\tau X^{++}(b)S=(\Id-\tau X^{++}S)\bigl(\Id-\mathcal I\tau(X^{++}(b)-X^{++})S\bigr)\,.
\end{equation*}
This follows from the contraction bound. Proposition~\ref{p.stability} identifies~$G(b)$ with~$G'$ in either case.

\smallskip

For a pair, change each upper representative in this way and take adjoints afterwards for lower parameters. Expand the difference of products by changing first the resolvent at~$z_1$ and then the one at~$z_2$. The estimate~\eqref{e.trace.ends} in both orientations gives~$Ch_*^{4.006-9.9}$ in each of the three norms in the second line of~\eqref{e.paramchange}. At an old real energy~$E$ the strict bounds persist at~$E+\ii\varepsilon$ for small~$\varepsilon>0$, since Proposition~\ref{p.stability} gives the branch at~$E$ as the limit from the upper half-plane, and the estimates there, with~$2C$ in place of~$C$, pass to the limit~$\varepsilon\downarrow0$. This proves the assertion. No estimate in the relative norm is used for a change of spectral parameter.
\end{proof}

\begin{corollary}[Two imaginary parts]
\label{c.twoheights}
Let~$2J^2\le h_*\le n$. For two parameters with the same bulk real part and imaginary parts in~$[n^{-2},h_*^{-10}]$, assume separately the hypotheses of Proposition~\ref{p.propagation} at length~$J$ on the same input path. On the intersection of the two events of that proposition, every block of the two resolvents at time one differs by at most~$3h_*^{-1/4}$.
\end{corollary}

\begin{proof}
Both imaginary parts are at most~$J^{-10}$ and both lengths at time one are at most~$n$. At~$s=1-h_*^{-2}>s_J$, each length is~$h_*(1+h_*^2\Im z)^{-1/2}=h_*(1+O(h_*^{-8}))$. By item~\textup{(i)} of Definition~\ref{d.initial} and Proposition~\ref{p.longprofile}, the blocks and the inverses of the diagonal imaginary parts have norm at most~$2R$. By~\eqref{e.continuation.jacobian} the inverse of the trace Jacobian has norm at most~$CR^{10}$ on~$\ell^\infty$. Both bounds are at most~$h_*^{0.001}$ for large~$J$. Thus~\eqref{e.paramchange} compares the two solutions at~$s$, by uniqueness in Proposition~\ref{p.stability}. From~$s$ to time one the block change for each parameter is at most~$CJ^{0.00004}h_*^{-1/2}\le h_*^{-1/4}$ by Proposition~\ref{p.longprofile}. Adding these changes and~$h_*^{-7}$ proves the result. The two applications of Proposition~\ref{p.propagation} have joint conditional failure at most~$2\exp(-J^{0.00003})$.
\end{proof}

\subsection{The input at the initial time}

We return to~$s=s_J$ and~$\tau=J^{-2}$, so~$h=J(1+O(J^{-8}))$. We keep the spectral parameters, the averaging grids and~$S$ fixed.

\begin{proposition}[Change of the input]
\label{p.inputchange}
Assume the initial estimate of Definition~\ref{d.initial} with~$\mu\le\mu_0$ for a range-one Hermitian input. Let~$B_0\ge10^6(q_0+201)$ and change the input by a range-one Hermitian matrix of norm at most~$J^{-B_0}$. For large~$J$ the branch persists. Every quantity bounded in that definition and every relative distance of Section~\ref{s.M1.pairs} changes by at most~$J^{-100}$ in its normalized units. At a real parameter the two deterministic continuations differ in~$\mathcal F$ by at most~$CJ^{-100}$ in operator norm for every remaining time~$0<\tau'\le\tau$.
\end{proposition}

For the profile the change is measured after division by~$p_J$, and for the empirical tests in the indicated normalized~$L^{1000}$ norms. Thus if the original inequalities have room greater than these changes, they still hold with a strict margin after the perturbation.

\begin{proof}
The trace equation gives bounds on the derivatives in operator norm. Direct passage from this norm to the relative norm could lose a power of the side of the cube. We therefore differentiate in one site or bond at a time and use the cancellations before summing these derivatives.

\smallskip

\emph{Step 1.} Parametrize the segment of inputs by length in operator norm. We use a dot for differentiation in a Hermitian direction~$V$ of norm at most one. Denote the current input by~$H'$ and impose temporarily
\begin{equation}
\label{e.relaxed.input}
\lVert H'\rVert\le J\,,\qquad \lVert G\rVert\le J^3\,,\qquad \lVert\tau X^{++}S\rVert\le\tfrac12\,,
\end{equation}
together with~$\lVert G_{xy}\rVert\le2R$ and~$(2R)^{-1}\Id\preceq\Im G_{xx}\preceq2R\Id$ for each upper parameter. Initially all bounds are strict. Indeed the matrix Ward identity gives~$\lVert G\rVert\le RJ^2$, and the bulk bound for~$K^{++}$ and the initial distance give~$\lVert\tau X^{++}S\rVert\le CJ^{-2}+\mu_0$. These conditions give a local solution along the segment by the implicit function theorem.

\smallskip

On this part of the segment, conjugate~$G^{-1}$ by the exponential of the distance from a site with slope~$cJ^{-4}$. Since the off-diagonal blocks of~$H'$ have norm at most~$J$ and range one, the conjugation changes~$G^{-1}$ by at most~$CJcJ^{-4}\le(2J^3)^{-1}$. Thus the blocks of~$G$ are bounded by~$2J^3\exp(-cJ^{-4}\lvert x-y\rvert_\infty)$. Beyond~$J^5$ both absolute block sums are bounded by~$(n+M)^{-N}$ for every fixed~$N$ and sufficiently large~$J$, since~$\log(n+M)\le R$. By~\eqref{e.trace.ends} the two-resolvent matrices admit the same approximation by matrices of width~$J^5$, with arbitrary fixed precision in powers of~$n+M$.

\smallskip

For~$\mathcal I=(\Id-\tau X^{++}S)^{-1}$ truncate the Neumann series after~$\lceil C_N\log(n+M)\rceil$ terms, replacing~$X^{++}$ by its band approximation. The new contraction has norm at most~$3/4$, and the inverse difference formula and the geometric remainder give error at most~$(n+M)^{-N}$ in operator norm, with width at most~$J^7$. Increasing~$N$ absorbs the factor~$n^{3/2}$ in passing to either absolute sum. Each row or column in the band contains at most~$CJ^{21}$ sites. By Cauchy--Schwarz and~$\lVert\mathcal I\rVert\le2$, both absolute sums of~$\mathcal I$ are bounded by~$CJ^{21/2}\le J^{12}$.

\smallskip

Differentiating the trace equation and then the inverse gives
\begin{equation}
\label{e.input.derivative}
\dot g=-\mathcal I\langle GVG\rangle\,,\qquad \dot G=-G\bigl(V-\tau\diag(S\dot g)\bigr)G\,.
\end{equation}
The first right side in~\eqref{e.input.derivative} is bounded in maximum norm by~$J^{12}J^6$. The second has norm at most~$J^6(1+J^{-2}J^{18})$. Applying~\eqref{e.trace.ends} to each differentiated factor, including adjoints, and then Schur's test gives
\begin{equation}
\label{e.input.bounds}
\lVert\dot g\rVert_\infty\le J^{18}\,,\qquad
\lVert\dot G\rVert\le J^{25}\,,\qquad
\lVert\dot X\rVert+\lVert\dot X\rVert_{\infty\to\infty}+\lVert\dot X\rVert_{1\to1}\le J^{30}\,.
\end{equation}
Integrating over length at most~$J^{-B_0}$ strictly improves all the temporary bounds, in particular the last bound of~\eqref{e.relaxed.input} by comparison with~$CJ^{-2}+\mu_0+J^{28-B_0}$. Compactness at a possible endpoint, the implicit function theorem and Proposition~\ref{p.stability} extend the solution through the whole segment.

\smallskip

\emph{Step 2.} The bounds~\eqref{e.input.bounds} already give the assertions for the trace, all cell root mean squares, the diagonal imaginary parts and the operator norms without displacements. Inversion of a diagonal imaginary block or of~$\Im g_x$ costs at most a factor~$4R^2$ in a difference. The positive part is Lipschitz, so the triangle inequality gives the empirical assertions on every box.

\smallskip

For~$\lvert x-y\rvert_\infty\le J^5$ the reciprocal of the profile is at most~$C_{q_0}J^{5/2+2q_0}$. For the pure displacement of degree~$200$ use a smooth cutoff at~$J^5$, zero beyond~$2J^5$. As in Lemma~\ref{l.continuation.initial}, the multiplier~$((x_i-y_i)/h)^{200}$ times the cutoff costs at most~$C(J^5/h)^{200}$ in operator norm. Either loss is bounded by~$J^{6(q_0+201)}$. Beyond~$J^5$ use the exponential estimate at both endpoints of the segment, with~$N>2q_0+1000$ to absorb the weights and the sums. Together with~\eqref{e.input.bounds} this proves the profile and displacement estimates.

\smallskip

\emph{Step 3.} We next estimate the centered derivatives. At a real parameter we first check the extra inverse of~\eqref{e.transfer.real} on the entire segment. Since~$\lVert\tau K^+(\Id-S)\rVert\le\tau$, Lemma~\ref{l.M1.recover} at the initial point and~\eqref{e.input.bounds} give
\begin{equation*}
\max\bigl(\lVert\tau X^+(\Id-S)\rVert,\lVert\tau(\Id-S)X^+\rVert\bigr)
\le\tau+C\mu_0+J^{28-B_0}<\tfrac12\,.
\end{equation*}
The two inverses therefore admit the band approximations of Step~1 with width~$J^7$. Differentiation gives
\begin{equation*}
\dot{\mathcal F}=-(\Id+\tau X^+(\Id-S))^{-1}\tau\dot X^+(\Id+\tau(\Id-S)X^+)^{-1}\,.
\end{equation*}

Split the range-one direction~$V$ of the segment into the matrices~$P_xVP_x$ and~$P_xVP_y+P_yVP_x$, one for each site and one for each unordered bond. Each matrix is Hermitian of norm at most one. Consider one such direction at a time, keeping both orientations of the bond together. For a small real variation in this direction the two Ward identities hold with the same~$\tau,S$ and parameters. Hence both sums of~$C_\tau^\circ$ and, at a real parameter, of~$\mathcal C$ are identically zero by~\eqref{e.center.pair} and~\eqref{e.transfer.real}. Differentiating gives both cancellations for each individual direction.

\smallskip

The transform and the left factor in~\eqref{e.center.pair} have bounded norms on the segment by the initial cell estimate and~\eqref{e.input.bounds}. Their derivatives have norm at most~$CJ^{18}$, since~$\lvert\Delta+\tau v_*\rvert\ge c(\lvert\Delta\rvert+\tau)$. The differentiated diagonal uses~$\mathcal Q\dot v$ and has the same bound. Also~$\tau\lVert X\rVert\le C$ by the initial distances and Step~1. Thus the product rule and~\eqref{e.input.bounds} give a bound~$J^{60}$ for either centered derivative per site or bond.

\smallskip

By~\eqref{e.input.derivative}, replacing the factors by the band approximations of Step~1 makes~$\dot g$ supported within distance~$J^5+J^7$ of the site or bond. The two outside factors of~$\dot G$ add at most~$2J^5+1$ to the width. The differentiated trace product for~$\dot X$ has both indices in this neighborhood. The two additional inverses for~$\dot{\mathcal F}$ each add at most~$J^7$ and each averaging cell adds at most~$CJ$. Thus both indices of each centered derivative lie within~$CJ^8$ of the site or bond up to an entrywise error~$(n+M)^{-N}$ for every fixed~$N$. Indeed the number of products is fixed, all factors have polynomial bounds in~$n+M$ and the input precision can be increased before taking the products.

\smallskip

\emph{Step 4.} Use~\eqref{e.M2.anchor} at the site or at one endpoint of the bond. The terms with an index outside the box of radius~$CJ^8$ have relative norm after summation at most~$Cn^{11}(n+M)^{-N}$, allowing~$Cn^3$ roots,~$n^6$ pairs and~$Cn^2$ for the inverse energy, on~$\one^\perp$ at~$\Delta=0$. The rest still has both sums zero and norm at most~$2J^{60}$ per box. The boxes clipped to~$\Lambda$ have comparable sides and overlap at most~$CJ^{24}$. By~\eqref{e.M2.boxes} at length~$h\asymp J$, each full centered derivative has relative norm at most
\begin{equation*}
CJ^{60}J^{24}(J^8/J)^2+Cn^{11}(n+M)^{-N}\le CJ^{98}\,.
\end{equation*}
Here we may take~$N=2000$. The energy~$\mathcal E_\tau$ is fixed during integration. For~$\Delta\ne0$, restoring the diagonal in~\eqref{e.center.pair} costs at most~$C\lVert\dot v\rVert_\infty$ for the full direction, since~$\lvert\alpha_\tau\rvert\le C\lvert\Delta\rvert/(\lvert\Delta\rvert+\tau)$ and the energy is bounded below by~$\lvert\Delta\rvert/(\lvert\Delta\rvert+\tau)$. At~$\Delta=0$ this diagonal vanishes.

\smallskip

Integration now gives the relative changes with bound~$CJ^{98-B_0}$. At a real parameter~\eqref{e.current.form} gives a relative change of the reference form bounded by~$C\lVert\delta\T\rVert\le CJ^{18-B_0}$. Comparing first to the initial form shows that the new relative error stays small. Applying~\eqref{e.M1.increment} in both orders bounds its absolute change by~$CJ^{98-B_0}$. Both endpoints are therefore in the neighborhood of Lemma~\ref{l.M1.two}. Applying~\eqref{e.M1.two} gives the assertion about~$\mathcal F$ for every~$0<\tau'\le\tau$.
\end{proof}

\subsection{The initial estimate at every length}

We now take the Brownian path of~\ref{a.H} on the cube, starting at zero, conditionally on a fixed field satisfying~\ref{a.C3}. For the initial estimate of Proposition~\ref{p.initial} and the one below, choose~$C_{\rm emp}$ above the fixed bounds for the diagonal block norm and the inverse of the imaginary trace, with room at least one. These bounds are taken from Proposition~\ref{p.short} at a separate fixed order, say four, before the choices in~\eqref{e.continuation.orders}.

\begin{proposition}[The initial estimate at every length]
\label{p.everylength}
Fix~$b>10^3/\nu_0$,~$D>0$ and~$C_{\rm emp}$ as above. Let~$J\ge M^b$,~$n\ge J^{90}$ and~$\log(n+1)\le M^{0.95}$. Take one prescribed parameter of Definition~\ref{d.initial} with its adjoint and repetition, on the singleton grid for~$\Im z>0$ and on any prescribed grid of sides comparable to~$J^{0.6}$ for~$\Im z=0$. For large~$M$, outside probability~$(n+M)^{-D}$, the initial estimate at~$J$ holds with error~$M^{-0.47}$, with~$\lVert g_{s_J}-\msc\rVert_\infty\le M^{-0.47}$, the displacement errors below~$1/5$ and~$J^{\nu_0/2}$ in place of~$R$ in the block bound.
\end{proposition}

\begin{proof}
Put~$L_0=M^b$. We have~$M,\log(n+M)\le L_0^{\nu_0}$ and~$n\ge L_0^{90}$. We first use the singleton grid in both cases. In all applications of Propositions~\ref{p.short} and~\ref{p.initial} take the confidence exponent~$D+3$.

\smallskip

\emph{Step 1.} If~$J<L_0^{100/\nu_0}$, apply Proposition~\ref{p.short} and the estimates of Proposition~\ref{p.initial} through the fixed power~$M^{100b/\nu_0+1}$, with profile order at least~$\max(4,q_0)$ and also at the separate order four. At the prescribed time~$s_J$ we have~$\Im z\le J^{-10}$ and~$h\le J\le n$, so the diagonal estimate applies there. This gives fixed upper and positive lower bounds on the imaginary diagonal blocks and zero empirical excesses. The block estimate with order~$q_0$ implies the required profile since~$p_h\le p_J$ at this order. For the repeated upper pair at~$s=s_J$ we have
\begin{equation*}
h^{-2}\lVert X_s^{++}-K_s^{++}\rVert\le C_{q_0}M^{-0.50}\,,
\end{equation*}
by Schur's test on the entry estimate of Proposition~\ref{p.initial}. Indeed the row and column sums of~$p_h^2$ are bounded by~$C_{q_0}h^2$, by sums over shells of size at most~$C(1+k)^2$ at radius~$k$. The conjugate distance, and the relative error if applicable, are at most~$M^{-0.49}$, the trace error is at most~$CM^{-0.50}$ and the displacement errors are at most~$M^{-0.47}$.

\smallskip

\emph{Step 2.} Suppose~$J\ge L_0^{100/\nu_0}$. Apply Proposition~\ref{p.initial} at~$L_0$ on this same cube, with the intended spectral parameter. Indeed, either~$\Im z=0$ or~$n^{-2}\le\Im z\le J^{-10}\le L_0^{-10}$. By~\eqref{e.short} and the prescribed-time estimate at~$s_{L_0}$ we have the trace bound~$CM^{-0.50}$ and the fixed diagonal bounds used to choose~$C_{\rm emp}$. Thus the initial error there is~$O(M^{-0.49})\le\mu_0$ and the displacement errors are below~$1/4$. Retain only the event of these bounds and the other initial and diagonal bounds at~$s_{L_0}$. This event is measurable at~$s_{L_0}$, even when the estimate proving its probability extends to later times.

\smallskip

Given the information at~$s_{L_0}$ the remaining increments have the required independent Gaussian law. On the retained event apply Proposition~\ref{p.propagation} starting at~$L_0$ with the further family of Proposition~\ref{p.longprofile} for~$q_1=q_0$. This choice requires no increase of the input order. The time~$s_J$ is reached, since at a real parameter~$J\le n$ and at a nonreal parameter the continuation goes to time one. At~$s_J$,
\begin{equation*}
L_0^{40}\le h=J(1+J^2\Im z)^{-1/2}\le J\,,\qquad L_0^{25}\le J^{\nu_0/4}\,.
\end{equation*}
Consequently~\eqref{e.longprofile} gives the required block estimate. By Proposition~\ref{p.longprofile}, every diagonal block changes by at most~$L_0^{-1/4}$. This preserves the fixed bounds with room in the empirical threshold and gives a trace error at most~$CM^{-0.50}+L_0^{-1/4}$ in maximum norm. By Proposition~\ref{p.propagation} all distance errors, including the relative error on the singleton grid, are at most~$CM^{-0.49}+CL_0^{-0.1}$. The displacement errors are~$o_M(1)$ and hence below~$1/5$.

\smallskip

\emph{Step 3.} At a real parameter change the grid at~$s_J$. The singleton transform and the new one are both within~$C\lVert g_{s_J}-\msc\rVert_\infty$ of the identity. Lemma~\ref{l.M1.grid} at length~$J$, with boxes of side~$CJ^{0.6}$, increases the relative error by at most~$CJ^{-0.4}(1+e(s_J))$. The cell root mean squares are bounded by the maximum trace error. Lemma~\ref{l.M1.exit} now also bounds the opposite-sign distance on the new grid. All the indicated errors are at most~$M^{-0.47}$ for large~$M$.

\smallskip

Finally, at~$s_J$ the Gaussian bound on fixed block nets as in Lemma~\ref{l.continuation.initial}, now over time at most one with a sufficiently large fixed block threshold, gives~$\lVert H^\Lambda_{s_J}\rVert\le C$ except with probability~$Cn^3\exp(-cM)$. This is less than~$(n+M)^{-D-3}$ for large~$M$ by the restriction on~$\log(n+1)$. In Step~2 the conditional failure on the initial event is at most~$\exp(-L_0^{0.00003})$, also less than~$(n+M)^{-D-3}$ since~$b>10^3/\nu_0$. Taking expectation on that initial event and summing the finitely many bounds gives the assertion.
\end{proof}

For each fixed~$B$ this applies at~$J_0=\exp(M^{0.9})$ on all sides~$J_0^{90}\le n\le J_0^{B^3}$, since~$\log(n+1)\le B^3M^{0.9}+\log 2\le M^{0.95}$ for large~$M$. Proposition~\ref{p.everylength} supplies no initial estimate for a pair of distinct upper parameters.
\section{The spectral count}
\label{s.M8}

Fix~$E\in I$ and~$\eta>0$. We estimate the number of large eigenvalues of the matrix
\begin{equation*}
\bigl[\Im G_1(E+\ii\eta)\bigr]_{\mathcal A\mathcal A}=\eta\bigl[G_1(E+\ii\eta)^*G_1(E+\ii\eta)\bigr]_{\mathcal A\mathcal A}
\end{equation*}
on the orbitals of a prescribed set of sites~$\mathcal A$. Here and throughout this section, the field~$\mathbf c$ is fixed, satisfies~\ref{a.C3} and the law of the entries is given by~\ref{a.H}. We use the cube~$\Lambda$ and the notation of~\eqref{e.shifted}, suppressing the cube and the fixed spectral parameter. The estimates are uniform for every prescribed~$E\in I$, with a separate exceptional event for each choice. We order eigenvalues decreasingly. Constants~$C,c$ may change from line to line and depend on~$I,c_*$ and the fixed parameters of the estimate in question.

\smallskip

The first estimate gives a lower bound on the trace in a cube, together with two upper bounds which prevent the trace from concentrating on a few sites or on a few eigenvectors. The second estimate takes a trace bound of this kind at a much smaller imaginary part and gives a count on a fixed number of prescribed sites. The comparison between the two imaginary parts is made in Section~\ref{s.M9}. The difficulty in both estimates is the probability of failure. It must be exponentially small in a parameter~$\Theta\ge M^{0.9}$ which can be arbitrarily large at fixed~$M$.

\subsection{The two estimates}
\label{ss.M8.estimates}

Fix~$2\le b_1\le b_2$,~$c_{\rm box}>0$,~$\Theta\ge M^{0.9}$ and~$\Theta^{b_1}\le\ell\le\Theta^{b_2}$. Let~$\Lambda$ have side length~$n=\lceil\ell^{100}\rceil$ and walk matrix~$S$, let~$k\coloneqq\lfloor\Theta^{\nf14}\rfloor$ and let~$\Lambda_{\rm obs}\subset\Lambda$ be a prescribed cube of side length~$n_{\rm obs}$. The comparison starts at length~$\ell_{\rm in}$. The two choices of lengths are
\begin{equation}
\label{e.M8.lengths}
(\ell_{\rm in},n_{\rm obs})\coloneqq
\begin{cases}
\bigl(\Theta^{10^{-9}},k\lfloor\Theta^{1.05}/k\rfloor\bigr)& M\le\Theta^{10^{-25}}\,,\\
\bigl(M^{10^{-9}},\lfloor c_{\rm box}\Theta/\log(eM)\rfloor\bigr)& M>\Theta^{10^{-25}}\,.
\end{cases}
\end{equation}
In the second case the side length~$n$ is bounded by a fixed power of~$M$, and we can start with the estimates of Section~\ref{s.M6}. In the first case we specify the initial estimate needed from the induction at earlier lengths.

\smallskip

Let~$s_0\coloneqq1-\ell_{\rm in}^{-2}$,~$s_{\rm fin}\coloneqq1-\ell^{-2}$ and~$R\coloneqq\ell_{\rm in}^{10^{-16}}$. We use the spectral parameters
\begin{equation}
\label{e.M8.parameters}
z_j\coloneqq\sqrt{s_{\rm fin}}E+\ii\eta_j\,,\qquad \eta_j\coloneqq2^j\ell^{-2}\,,\qquad 0\le j\le j_{\rm fin}\coloneqq\min\{j\ge0:\eta_j\ge\ell_{\rm in}^{-10}\}\,.
\end{equation}
We use the earlier estimates on a compact bulk interval containing~$I$ and~$0$, so that they apply also at~$\sqrt{s_{\rm fin}}E$. Each~$z_j$ is paired only with~$\bar z_j$ and with itself. We use a prescribed grid of boxes of side lengths at most~$C\ell_{\rm in}$ for the distance~\eqref{e.M1.distance}.

\begin{definition}[Initial estimate for the count]
\label{d.M8.initial}
For an order~$q_{\rm in}$ and an error~$\mu_0>0$, the initial estimate holds if~$\lVert H^\Lambda_{s_0}\rVert\le R$ and the following hold at~$s_0$ for every~$z_j$ in~\eqref{e.M8.parameters}.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For every~$x,y\in\Lambda$, with~$p_{\ell_{\rm in}}$ of order~$q_{\rm in}$ as in Section~\ref{s.M6},
\begin{equation*}
R^{-1}\Id\preceq\Im(G_{s_0})_{xx}\preceq R\Id\,,\qquad \lVert(G_{s_0})_{xy}\rVert\le R p_{\ell_{\rm in}}(x,y)\,.
\end{equation*}
\item The distances to the reference for the conjugate and repeated pairs and the root mean square of~$g_{s_0}-\msc(z_j)$ on~$\Lambda_{\rm obs}$ are at most~$\mu_0$.
\item The three normalized pure displacement errors of Section~\ref{ss.setting} are at most~$\frac14$.
\end{enumerate}
\end{definition}

\begin{proposition}[Starting estimate of the count]
\label{p.box}
Choose~$\mu_0(I,c_*)>0$ sufficiently small and~$q_{\rm in}(I,c_*,b_2)$ sufficiently large. In the first case of~\eqref{e.M8.lengths} assume that the event of Definition~\ref{d.M8.initial} for these choices has probability at least~$\frac9{10}$. For all sufficiently large~$M$, outside an event of probability at most~$e^{-2\Theta}$, there exists~$0\preceq Y\preceq\ell_{\rm in}[\Im G_1(E+\ii\ell^{-2})]_{\Lambda_{\rm obs}\Lambda_{\rm obs}}$ such that
\begin{equation}
\label{e.box}
\Tr Y\ge c M n_{\rm obs}^3\,,\qquad \sum_{x\in\Lambda_{\rm obs}}(\Tr Y_{xx})^2\le CM^2 n_{\rm obs}^3\,,\qquad \Tr Y^2\le\ell_{\rm in}^{100}M n_{\rm obs}^5\,.
\end{equation}
In the second case one also has~$\max_{x\in\Lambda_{\rm obs}}\lVert Y_{xx}\rVert\le C$. Only the threshold for~$M$ may depend on~$c_{\rm box}$.
\end{proposition}

For the second estimate, let~$\Lambda$ be a cube containing a prescribed cube~$\Lambda'$ of side length~$k\lfloor\Theta^{1.05}/k\rfloor$, with one corner distinguished. We call the three directions along its edges from this corner inward. Let~$C_\eta>0$ be fixed and let
\begin{equation}
\label{e.M8.range}
M\le\Theta^{0.001}\,,\qquad e^{-C_\eta\Theta}\le\eta\le\Theta^{-2}\,,\qquad G\coloneqq G_1(E+\ii\eta)\,.
\end{equation}
For constants~$c_{\rm tr},C_{\rm tr}>0$, the starting estimate here is the event that there exist~$1\le K'\le\Theta$,~$0\le\eta'\le c_{\rm tr}/100$ and a matrix~$Y$ on~$\Lambda'$ satisfying
\begin{equation}
\label{e.M8.start}
\left\{
\begin{aligned}
&0\preceq Y\preceq K'[\Im G]_{\Lambda'\Lambda'}+\eta'\Id\,,\qquad \Tr Y\ge c_{\rm tr}M\lvert\Lambda'\rvert\,,\\
&\sum_{x\in\Lambda'}(\Tr Y_{xx})^2\le C_{\rm tr}M^2\lvert\Lambda'\rvert\,,\qquad \Tr Y^2\le C_{\rm tr}(M\lvert\Lambda'\rvert)^2\Theta^{-\nf12}\,.
\end{aligned}
\right.
\end{equation}

Partition~$\Lambda'$ into cells of side length~$k$. For an ordered pair~$Q,Q'$ of cells sharing a face, let~$\Omega$ consist of the sites of~$\Lambda$ at~$\ell^\infty$ distance at most~$\lceil k^{1.02}\rceil$ from~$Q\cup Q'$, let~$\Omega^+$ be its union with all its nearest neighbors in~$\Lambda$, and let~$\partial\Omega$ consist of the sites of~$\Omega$ with a neighbor in~$\Lambda\setminus\Omega$. Use the actual restriction
\begin{equation*}
G_\Omega\coloneqq\bigl((H^\Lambda_1)_{\Omega\Omega}-E-\ii k^{-2}\bigr)^{-1}\,.
\end{equation*}
In particular the diagonal blocks at~$\partial\Omega$ keep their original variances. Fix~$c_{\rm dens}>0$ sufficiently small depending on~$c_{\rm tr},C_{\rm tr}$ and then~$c_{\rm loc}>0$. We call the pair good if, for all~$Q_1\subset Q$,~$Q'_1\subset Q'$ with at least~$c_{\rm dens} k^3$ sites each,
\begin{equation}
\label{e.M8.local}
\left\{
\begin{aligned}
&\lVert(G_\Omega)_{Q_1 Q'_1}\rVert_{\rm HS}^2\ge c_{\rm loc} M k^5\,,\\
&\lVert(G_\Omega)_{Q\cup Q',\partial\Omega}\rVert\,\lVert(H^\Lambda_1)_{\Omega,\Omega^+\setminus\Omega}\rVert\le k^{-40}\,.
\end{aligned}
\right.
\end{equation}
The local estimate is required only with polynomial probability of failure for each pair.

\begin{proposition}[Spectral count at prescribed sites]
\label{p.count}
Assume~\eqref{e.M8.range} and that for each ordered adjacent pair the probability of failure of~\eqref{e.M8.local} is at most~$\Theta^{-10}$. Fix an integer~$k_*\ge1$,~$\nu_*,D>0$ and an integer~$w_0>100(k_*+2)^2$. Prescribe~$k_*+1$ sites~$\mathcal A$ in the corner cube of side length~$w_0$, on distinct lines parallel to one axis, each with~$k_*+1$ consecutive sites in this cube starting at its site of~$\mathcal A$ and running inward. For sufficiently large~$M,\Theta$, outside an event of probability at most~$e^{-D\Theta}$,~\eqref{e.M8.start} implies
\begin{equation}
\label{e.count}
\lambda_{k_*M}\bigl([\Im G]_{\mathcal A\mathcal A}\bigr)\ge e^{-\nu_*\Theta}\,,
\end{equation}
where the eigenvalues are in decreasing order.
\end{proposition}

The proof of Proposition~\ref{p.box} occupies Sections~\ref{ss.M8.law}--\ref{ss.M8.square}. Lemma~\ref{l.G.pairs} gives a sufficient condition for~\eqref{e.M8.local} in terms of estimates on a larger cube. Sections~\ref{ss.M8.minors}--\ref{ss.M8.sites} prove Proposition~\ref{p.count}. The events we use for disjoint sets~$\Omega^+$ are the local events of~\eqref{e.M8.local}. Their independence will give the required probability even though a few pairs may fail. In particular, we do not condition on~\eqref{e.M8.start}.

\subsection{The comparison under a change of law}
\label{ss.M8.law}

Suppose the conclusion of Proposition~\ref{p.box} fails with probability greater than~$e^{-2\Theta}$. Conditioning on failure adds a drift to the Brownian path. The squared Hilbert--Schmidt norm of this drift, integrated in time, has expectation of order at most~$\Theta/M$, which is too large to treat it as a perturbation of the resolvent at~$E+\ii\ell^{-2}$. We will insert only part of each drift integral in a second path. The part inserted must be small when multiplied on both sides by the shifted resolvent. For the part left out it suffices to bound the rank, by Lemma~\ref{l.G.clipping}. This explains the need for the last bound of~\eqref{e.box}.

\smallskip

Realize the time-one matrix as~$H^\Lambda_{s_{\rm fin}}/\sqrt{s_{\rm fin}}$. The event that there exists a matrix as in Proposition~\ref{p.box}, including the diagonal bound when required, is closed in this matrix. Indeed, the inequalities are closed and the matrices under consideration lie between zero and~$\ell_{\rm in}\ell^2\Id$. Denote by~$\P'$ the law conditional on failure and by~$\E'$ its expectation. With respect to the filtration of the original driving Brownian motions, completed under~$\P'$, we have
\begin{equation}
\label{e.M8.law}
H^\Lambda_s=\widehat H^\Lambda_s+\int_0^s\dot H_u\,du\,,\qquad \E'\int_0^{s_{\rm fin}}M\lVert\dot H_u\rVert_{\rm HS}^2\,du\le C\Theta\,.
\end{equation}
Here~$\dot H$ is adapted and supported on the site and nearest-neighbor blocks. The driving motions of~$\widehat H^\Lambda$ are independent Brownian motions under~$\P'$, with increments after every~$s$ independent of the information at~$s$ in this filtration.

\smallskip

Indeed, if the failure has probability~$p$, the conditioned law of the driving Brownian motions has relative entropy~$\log(1/p)$, so by F\"ollmer's representation~\cite[Theorem~2]{Lehec2010} they are Brownian motions under~$\P'$ plus the integral of an adapted drift~$b_s$ with~$\E'\int_0^{s_{\rm fin}}\lvert b_s\rvert^2\,ds=2\log(1/p)$. The Hermitian directions are orthogonal in Hilbert--Schmidt norm and have squared norms at most~$C/M$ by~\ref{a.H}, which proves~\eqref{e.M8.law}.

\smallskip

We fix the correction times in advance. The first is~$s_0$, the others occur when~$\tilde h=\tau^{-\nf12}$ doubles successively from~$\ell_{\rm in}$ while staying below~$\ell$, and we include~$s_{\rm fin}$ once. At each such time let~$Y'$ be the integral of~$\dot H$ since the preceding time, starting at zero for the first integral. At a correction time~$s'$ we insert a Hermitian matrix~$\tilde Y'_{s'}$ chosen from the information through that time. The comparison path is
\begin{equation*}
H'_s=\widehat H^\Lambda_s+\sum_{s'\le s}\tilde Y'_{s'}\,,
\end{equation*}
where the sum runs over the correction times up to~$s$. We suppress the time index on~$Y',\tilde Y'$ and evaluate~$\tilde h$ at the right endpoint of each interval. Since each interval after the first has duration at most~$3\tilde h^{-2}$, Cauchy--Schwarz and~\eqref{e.M8.law} give
\begin{equation}
\label{e.M8.energy}
\E'\Bigl[M\lVert Y'_{\rm first}\rVert_{\rm HS}^2+\sum_{s>s_0}M\tilde h^2\lVert Y'\rVert_{\rm HS}^2\Bigr]\le C\Theta\,.
\end{equation}
The shifted resolvent of~$H'_s$ at each~$z_j$ is recomputed by~\eqref{e.shifted} and Proposition~\ref{p.stability}, also after a correction. For the initial data~$G_{s_0},g_{s_0}$ of Definition~\ref{d.setting} we always use~$\widehat H^\Lambda_{s_0}$, before the first correction. The starting time~$s_{\rm in}=s_0+$ in Definition~\ref{d.setting} is the same deterministic time, with the correction included.

\smallskip

Under~$\P'$ the initial data have precisely their original Gaussian input law. Thus in the first case Definition~\ref{d.M8.initial} holds with probability at least~$\frac9{10}$. In the second case~$\Theta<M^{10^{25}}$ and~$n_{\rm obs}\ge M^{0.89}$ for large~$M$. Apply Proposition~\ref{p.short} through~$h\le M^{10^{-9}}$ and the estimates on its event in Proposition~\ref{p.initial}, with the singleton grid. Indeed,~$\log(n+1)=O(\log M)$ and~$n^{-2}\le\eta_j\le2\ell_{\rm in}^{-10}$. Summing the repeated-pair bound by rows and columns uses~$\sup_x\sum_y p_h(x,y)^2\le C_{q_{\rm in}}h^2$, by summing on shells. The diagonal bounds at~$s_0$ and the pure displacement errors are therefore available together with the other initial bounds outside probability~$o(1)$, by summing over~$O(\log M)$ parameters. In this case require also~$\max_{x,y}\lVert(G_{s_0})_{xy}\rVert\le C_{q_{\rm in}}$, supplied by~\eqref{e.short} independently of~$c_{\rm box}$. We do not use the large lower bound on the exponent of~$M$ in the last assertion of Proposition~\ref{p.initial}.

\subsubsection{Orders and stopping time}

Use the tests with jumps of Definition~\ref{d.sequences} with~$L=\ell_{\rm in}$, exponent~$\nu_0=10^{-16}$ and~$C_{\rm w}=1$ in Proposition~\ref{p.persist}. At~$z_j$ the length~$h_j=(\tau+\eta_j)^{-\nf12}$ lies between~$\ell_{\rm in}/2$ and~$\tilde h\le\ell\le n$. Write~$h$ at one fixed parameter. We choose~$\varepsilon_2$ of Definition~\ref{d.evolution} small enough for Proposition~\ref{p.persist} and Section~\ref{s.M3}, and use a distance threshold~$\mu$ smaller than~$\varepsilon_2/2$. Choose~$\mu$ so small depending only on~$I,c_*$ that also~$C\mu$ after Proposition~\ref{p.continuation} lies within the stability radius and the range of the pure displacement estimate used below. Take~$\mu\le1/16$, and~$\mu_0$ sufficiently small that~$C\mu_0<\mu/2$ in the same continuation estimate and~$4\mu_0\le\inf_j\Im\msc(z_j)$ uniformly in the parameters.

\smallskip

In both cases of~\eqref{e.M8.lengths} we can choose an exponent~$C_{\rm vol}$ depending only on~$b_2$ and then integer orders satisfying
\begin{equation}
\label{e.M8.orders}
\Theta+\ell^2+n^3+M^2\le\ell_{\rm in}^{C_{\rm vol}}\,,\quad q_{\rm pol}\ge2\cdot10^5 C_{\rm vol}\,,\quad 10^{-8}q_*>10^{10}C_{\rm vol}\,,\quad q_{\rm in}>10^{13}(q_*+1)\,.
\end{equation}
Here~$q_*$ is also sufficiently large after~$q_{\rm pol}$ for Proposition~\ref{p.persist} and after the fixed powers in the localization below. In particular~$(Mn^3)^{1/(2q_{\rm pol})}\le\ell_{\rm in}^{5\cdot10^{-6}}$. With~$m$ corrections remaining let~$q_{\max}\coloneqq q_*+3m$. Just before an insertion we count the imminent correction. There are~$O(\log\ell_{\rm in})$ corrections and as many spectral parameters, and
\begin{equation*}
\int_{s_0}^{s_{\rm fin}}h^2\,ds=2\log\frac{h(s_{\rm fin})}{h(s_0)}\le2\log\frac{2\ell}{\ell_{\rm in}}\,.
\end{equation*}
This gives~\ref{i.P2} with a fixed~$C_{\rm cor}$.

\smallskip

On successful initialization stop at the first time, including either side of a correction, at which one of the following bounds reaches its threshold or is violated, at one of the parameters~\eqref{e.M8.parameters}.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The two distances in Definition~\ref{d.M8.initial} are at most~$\mu$ and every block of~$G_s$ has changed by at most~$\ell_{\rm in}^{-0.01}$ from its initial value.
\item While~$\tilde h\le2h$, the three normalized pure displacement errors are at most one.
\item The tests~\eqref{e.tests} with~\eqref{e.second} and the inequality~\eqref{e.O11} in its stated range hold in both orientations.
\end{enumerate}
We call a time reached if the initial estimate holds and the path has not been stopped strictly earlier, distinguishing left and right limits. After failure of initialization or after stopping, take every subsequent correction zero and continue decreasing~$q_{\max}$ as prescribed. This convention allows the use of Proposition~\ref{p.persist} with its own exit time even if a different bound ends the comparison first.

\smallskip

Before stopping,~\eqref{e.basic} follows from the initial bounds and~$\log(n+M)\le R$. The block change gives~$\lVert(G_s)_{xy}\rVert\le R^2$ and~$R^{-2}\le\Im g_x\le R^2$. Since~$\lvert\msc(z_j)\rvert^{-2}-1=\eta_j/\Im\msc(z_j)\ge\eta_j$, we have~$\lVert K_s^+\rVert\le h^2$. Thus the distances imply~\eqref{e.further} and~$\lVert X_s^+-K_s^+\rVert\le\mu h^2$. The walk estimate~\eqref{e.M1.column} gives~$\lVert K_s^+\rVert_{1\to2}\le C\sqrt h$. Proposition~\ref{p.orbitalbounds} gives~\eqref{e.Mthree}, also at the orders below~$q_*$, without using~\eqref{e.O11}. Here~$\upsilon\mathsf f=\ell_{\rm in}^{-0.0399}\le1$, and Lemma~\ref{l.coefficients} bounds the sum of the coefficients in~\eqref{e.split} independently of~$q_{\max}$. These are the size and displacement hypotheses for~\eqref{e.drift}.

\begin{lemma}
\label{l.M8.init}
On the initial event, before the first correction, all the normalized tests of Definition~\ref{d.tests} are~$o(1)$, uniformly in the orders through~$q_{\max}$. The left side of~\eqref{e.O11} is~$o(h^2)\Im g_{s_0,y}$.
\end{lemma}
\begin{proof}
The fourth powers sum to at most~$C_{q_{\rm in}}R^4\ell_{\rm in}$ by summing~$p_{\ell_{\rm in}}^4$ over shells in dimension three. This is~$o(\mathsf w)$. At order~$a$ between~$q_*$ and~$2q_*$, the multiplier of~\eqref{e.displaced} at distances up to~$\ell_{\rm in}^{1+10^{-8}}$ is at most~$\ell_{\rm in}^{-10^{-8}q_*}$. Beyond this distance the profile times the multiplier is at most~$C_{q_{\rm in}}\ell_{\rm in}^{-10^{-8}(q_{\rm in}/2-2q_*)}$. By~\eqref{e.M8.orders} these bounds absorb even the full dimension in passing from blocks to operator norm, and the factor of~\eqref{e.rank} for the Schatten norm.

\smallskip

For~$a>2q_*$ up to distance~$\ell_{\rm in}^4$ the multiplier is at most~$\ell_{\rm in}^{3a-10(a-q_*)}\le\ell_{\rm in}^{-4q_*}$. Beyond it, the input has range one and norm at most~$R$, and the imaginary part of the shift is bounded below by~$R^{-1}h^{-2}\Id$. Conjugating the inverse by the exponential of a coordinate with slope~$\pm cR^{-2}\ell_{\rm in}^{-2}$ changes its pre-inverse by at most~$\frac12 R^{-1}\ell_{\rm in}^{-2}$, by summing over neighbors. Hence
\begin{equation*}
\lVert(G_{s_0})_{xy}\rVert\le2R\ell_{\rm in}^2\exp\bigl(-c R^{-2}\ell_{\rm in}^{-2}\lvert x-y\rvert_\infty\bigr)\,.
\end{equation*}
This absorbs~$n^a\le\exp(C(\log\ell_{\rm in})^2)$ at these distances. For~\eqref{e.O11}, at orders~$0<a<q_*$ the squared multiplier inside~$\ell_{\rm in}^{1+10^{-8}}$ is at most~$\ell_{\rm in}^{-2\cdot10^{-8}a}$. The weighted sum at order zero is bounded by~$\tilde h^2\Im g_{s_0,y}$ in each orientation by~\eqref{e.wardmatrix}. Outside, the same profile estimate applies.
\end{proof}

\subsection{The inserted corrections}
\label{ss.M8.corrections}

We give the construction at one reached insertion, using only the data just before it. The length~$\tilde h$ is common to all the spectral parameters. Hence the denominators~\eqref{e.second} are common as well. Write~$G^{(k')}(z_j)$ for the displaced matrix of~\eqref{e.displaced} at this time, extending the notation to orders down to zero, and use the same normalization on other matrices. An order is retained if it is at most~$q_{\max}-3$.

\smallskip

To control a correction between two resolvents we use the positive matrix
\begin{equation}
\label{e.M8.weight}
\Psi\coloneqq\ell_{\rm in}^{12}\Id+\sum_{j,k'}h_j^{-2}\bigl(G^{(k')}(z_j)^*G^{(k')}(z_j)+G^{(k')}(z_j)G^{(k')}(z_j)^*\bigr)\,,
\end{equation}
where the sum includes all parameters in~\eqref{e.M8.parameters} and~$0\le\lvert k'\rvert\le q_{\max}$. Let~$\Psi_-$ keep the retained orders only, and~$\Psi_j$ only order zero at the parameters~$z_{j'}$ with~$j'\ge j$, both keeping~$\ell_{\rm in}^{12}\Id$. By~\eqref{e.Mthree}, summing~$O((\log\ell_{\rm in})^4)$ terms,
\begin{equation}
\label{e.M8.size}
\lVert\Psi\rVert\le\ell_{\rm in}^{13}\tilde h^2\,,\qquad \max_x\lVert\Psi_{xx}\rVert\le\ell_{\rm in}^{13}\,,\qquad \lVert\Psi_j\rVert\le\ell_{\rm in}^{13}h_j^2\,.
\end{equation}
The last estimate will be used for the square trace, where~$\tilde h$ can be much larger than~$h_j$.

\begin{lemma}
\label{l.M8.weight}
At every retained order, for~$G^{(k')}$ evaluated at~$z_j$, we have
\begin{equation}
\label{e.M8.ends}
\left\{
\begin{aligned}
&\lVert G^{(k')}\Psi_-^{-\nf12}\rVert\le h_j\,,\qquad \lVert\Psi_-^{-\nf12}G^{(k')}\rVert\le h_j\,,\\
&\lVert\Psi_-^{-\nf12}G^{(k')}\Psi_-^{-\nf12}\rVert\le\ell_{\rm in}^2\,,\\
&\lVert P_xG^{(k')}\Psi_-^{-\nf12}\rVert+\lVert\Psi_-^{-\nf12}G^{(k')}P_x\rVert\le\ell_{\rm in}^9\,.
\end{aligned}
\right.
\end{equation}
At order zero these bounds hold also with~$\Psi_j$ in place of~$\Psi_-$.
\end{lemma}
\begin{proof}
The first two inequalities follow by retaining one positive summand in~\eqref{e.M8.weight}. For the two-sided estimate we must remove the factor~$h_j$. Telescope the resolvent from~$z_j$ to~$z_{j_{\rm fin}}$. The difference at consecutive indices~$j',j'+1$ has the form
\begin{equation*}
G(z_{j'})\bigl(\ii(\eta_{j'}-\eta_{j'+1})\Id+\tau\diag\bigl(S(g(z_{j'})-g(z_{j'+1}))\bigr)\bigr)G(z_{j'+1})\,.
\end{equation*}
The middle factor has norm at most~$3R^2 h_{j'}^{-2}$ and is diagonal in the sites. Split the displacement between the outer factors by~\eqref{e.split}. All the orders are retained, so the first two bounds and~$h_{j'+1}\le h_{j'}$ give a two-sided bound~$C_{q_*}R^2$ per difference, by Lemma~\ref{l.coefficients}. At the last parameter~$h_{j_{\rm fin}}^2\le\ell_{\rm in}^{10}$, so~\eqref{e.Mthree} and~$\Psi_-\succeq\ell_{\rm in}^{12}\Id$ give~$o(1)$. The sum is at most~$\ell_{\rm in}^2$. The last line follows by~$\lVert P_x\Psi_-^{\nf12}\rVert^2\le\ell_{\rm in}^{13}$. At order zero the calculation used only terms present in~$\Psi_j$.
\end{proof}

The matrix~$\Psi$ can connect distant boxes. We first replace it by a matrix of range~$2\tilde h$ without losing control of~$\Psi_-$. Let~$\widehat\Psi$ be the average of~$\mathcal S_u^*\Psi \mathcal S_u$, where~$\mathcal S_u(x)=e^{\ii u\cdot x/\tilde h}\Id$ and the probability density of~$u\in\R^3$ is proportional to~$\prod_i(\sin u_i/u_i)^2$. The Fourier transform multiplies the~$xy$ block by~$\prod_i(1-\lvert x_i-y_i\rvert/(2\tilde h))_+$. The diagonal blocks are unchanged, the norm does not increase, and
\begin{equation}
\label{e.M8.average}
\Psi_-\preceq\ell_{\rm in}^{80}\widehat\Psi\,.
\end{equation}
Indeed, by the fundamental theorem of calculus and Cauchy--Schwarz in each coordinate, the squared norm at zero of a vector function on~$[-1,1]^3$ is bounded by a constant times the sum of the integrals of the squared norms of its derivatives of orders~$k''\in\{0,1\}^3$, including zero. The density is bounded below there. Apply this to~$\mathcal S_u^*G^{(k')}\mathcal S_u$ acting on a vector, and to its adjoint. A derivative replaces~$k'$ by~$k'+k''$ with a factor of modulus
\begin{equation*}
\frac{\gamma_{\lvert k'\rvert+\lvert k''\rvert}}{\tilde h^{\lvert k''\rvert}\gamma_{\lvert k'\rvert}}\le\ell_{\rm in}^{35}
\end{equation*}
by~\eqref{e.second}, since~$q_*$ is fixed and~$q_{\max}=O(\log\ell_{\rm in})$. This is the reason for keeping three extra orders before each insertion. Summing proves~\eqref{e.M8.average}.

\begin{lemma}[Truncation of the drift integral]
\label{l.M8.insert}
There is a choice of~$\tilde Y'$ which is a sum of Hermitian matrices supported in boxes of side lengths comparable to~$\tilde h$. For every subsum~$Y''$ and every retained order,
\begin{equation}
\label{e.M8.insert}
\lVert\Psi_-^{\nf12}(Y'')^{(k')}\Psi_-^{\nf12}\rVert\le\ell_{\rm in}^{-9800}\,,\qquad \operatorname{rank}(Y'-\tilde Y')\le\ell_{\rm in}^{20040}M\tilde h^2\lVert Y'\rVert_{\rm HS}^2\,.
\end{equation}
\end{lemma}
\begin{proof}
Partition~$\Lambda$ into boxes of side lengths comparable to~$\tilde h$. Assign each diagonal block and each unordered bond of~$Y'$ to the box of one endpoint by a fixed rule, keeping the two orientations together. Enlarge each box by one layer. Write~$Y'_Q$ for the assigned matrix on the enlarged box~$Q$ and~$\iota_Q$ for its coordinate embedding. For a corner~$x_Q$ let
\begin{equation*}
\mathcal S_{Q,k'}(x)\coloneqq\frac{(x-x_Q)^{k'}}{\gamma_{\lvert k'\rvert}}\,,\qquad \Psi_Q\coloneqq\Id+\sum_{\lvert k'\rvert\le q_{\max}}\mathcal S_{Q,k'}^*\iota_Q^*\widehat\Psi \iota_Q \mathcal S_{Q,k'}\,.
\end{equation*}
The multipliers are bounded by one for large~$\ell_{\rm in}$, so~$\lVert\Psi_Q\rVert\le\ell_{\rm in}^{14}\tilde h^2$ and~$\max_x\lVert(\Psi_Q)_{xx}\rVert\le\ell_{\rm in}^{14}$. Replace the eigenvalues of~$\Psi_Q^{\nf12}Y'_Q\Psi_Q^{\nf12}$ of modulus greater than~$\ell_{\rm in}^{-10000}$ by zero, conjugate back by~$\Psi_Q^{-\nf12}$ and sum the embedded matrices to obtain~$\tilde Y'$.

\smallskip

For the first bound of~\eqref{e.M8.insert}, first use~$\widehat\Psi$ in place of~$\Psi_-$. Expand the displacement about~$x_Q$ by~\eqref{e.split}. For every split, the two outside factors, up to adjunction, have the form~$\widehat\Psi^{\nf12} \iota_Q \mathcal S_{Q,k''}\Psi_Q^{-\nf12}$ and have norm at most one. Color the boxes with a bounded number of colors so that boxes of one color are farther than~$2\tilde h$ apart. The outside factors for these boxes have orthogonal ranges, by the range of~$\widehat\Psi$. Thus the bound per color and per split is~$\ell_{\rm in}^{-10000}$ even for a subsum. Lemma~\ref{l.coefficients} and~\eqref{e.M8.average} give the assertion.

\smallskip

The discarded rank is at most~$\ell_{\rm in}^{20000}\sum_Q\lVert\Psi_Q^{\nf12}Y'_Q\Psi_Q^{\nf12}\rVert_{\rm HS}^2$. Split~$Y'_Q$ into the seven shifts~$e\in\{0,\pm e_1,\pm e_2,\pm e_3\}$. For a single shift the trace expansion bounds the squared norm by the quadratic form on~$(\lVert(Y'_Q)_{x,x+e}\rVert_{\rm HS})_x$ with kernel
\begin{equation*}
\lVert(\Psi_Q)_{yx}\rVert\,\lVert(\Psi_Q)_{x+e,y+e}\rVert\,.
\end{equation*}
By Cauchy--Schwarz its row and column sums are bounded by~$\max_x\Tr(\Psi_Q^2)_{xx}\le M\ell_{\rm in}^{28}\tilde h^2$. Schur's test and~$\sum_Q\lVert Y'_Q\rVert_{\rm HS}^2=\lVert Y'\rVert_{\rm HS}^2$ finish the proof. Only one factor of~$M$ enters the rank estimate.
\end{proof}

The construction is measurable in the information at the correction time. By~\eqref{e.M8.energy},~\eqref{e.M8.insert} and Markov's inequality, outside~$\P'$-probability~$O(\ell_{\rm in}^{-8})$,
\begin{equation}
\label{e.M8.rank}
\sum\operatorname{rank}(Y'-\tilde Y')\le\Theta\ell_{\rm in}^{20050}\,,
\end{equation}
where we sum over the corrections made, including one which ends the comparison. The first term uses~$\tilde h^2=\ell_{\rm in}^2$.

\begin{lemma}[Change at a correction]
\label{l.M8.jump}
On the segment of inputs obtained by adding~$u\tilde Y'$ for~$0\le u\le1$, let~$\partial$ denote either the change from~$u=0$ or the derivative at~$u$ in the direction of a subsum~$Y''$. For all retained orders, at each~$z_j$,
\begin{equation}
\label{e.M8.jump}
\left\{
\begin{aligned}
&\lVert\partial G^{(k')}\rVert\le\ell_{\rm in}^{-1000}h_j^2\,,\qquad \lVert P_x\partial G^{(k')}P_y\rVert\le\ell_{\rm in}^{-1000}\,,\\
&\lVert P_x\partial G^{(k')}\rVert+\lVert\partial G^{(k')}P_x\rVert\le\ell_{\rm in}^{-1000}h_j\,,\\
&\lVert\Psi_j^{-\nf12}(\partial G)\Psi_j^{-\nf12}\rVert\le\ell_{\rm in}^{-1000}\,.
\end{aligned}
\right.
\end{equation}
\end{lemma}
\begin{proof}
All weights in the proof have their values before the correction. We first estimate the change for a prescribed change of trace and then solve for the trace. The estimate on a single block in~\eqref{e.M8.jump} must be independent of~$h_j$, which can be a large power of~$\ell_{\rm in}$.

\smallskip

\emph{Step 1.} For~$\lVert w\rVert_\infty\le\ell_{\rm in}^{-9000}$ let~$G(u,w)$ be the inverse obtained by adding~$Y(u,w)\coloneqq u\tilde Y'-\tau\diag(Sw)$ to~$G^{-1}$. By~\eqref{e.M8.size},~\eqref{e.M8.insert} and~$\tau\tilde h^2=1$,
\begin{equation*}
\lVert\Psi_-^{\nf12}Y(u,w)^{(k')}\Psi_-^{\nf12}\rVert\le\ell_{\rm in}^{-9800}+\ell_{\rm in}^{13-9000}\le2\ell_{\rm in}^{-8987}\,.
\end{equation*}
The diagonal term contributes only at order zero. Expand
\begin{equation*}
G(u,w)-G=\sum_{m\ge1}(-1)^mG\bigl(Y(u,w)G\bigr)^m\,.
\end{equation*}
After splitting the displacement the sum of the coefficients at level~$m$ is at most~$C_{q_*}^{2m}$ by repeated use of Lemma~\ref{l.coefficients}. Insert~$\Psi_-^{\pm\nf12}$ between consecutive factors. By~\eqref{e.M8.ends} an interior resolvent contributes at most~$\ell_{\rm in}^2$, an end at most~$h_j$ and an end restricted to a site at most~$\ell_{\rm in}^9$. The series is geometric and gives the first two lines of~\eqref{e.M8.jump} with exponent~$-8900$. At~$w=0$ the two restricted ends give the sharper bound~$2\ell_{\rm in}^{18-9800}$ for each diagonal block at order zero. The same argument with~$\Psi_j\preceq\Psi_-$ throughout at order zero gives the last line with exponent~$-8900$.

\smallskip

\emph{Step 2.} Write~$\langle G\rangle$ for the vector of normalized site traces. The old inverse~$\mathcal I\coloneqq(\Id-\tau X^{++}S)^{-1}$ has norm at most two and row and column sums in absolute value at most~$CR^{10}$. Indeed, the spectrum of~$S$ lies in~$[0,1]$ by~\ref{a.C3}. On the compact bulk interval~$\msc(z_j)^{-2}$ stays a positive distance from~$[0,1]$, since~$\Im\msc$ is bounded below. Thus~$\lVert K_s^{++}\rVert\le C$ and~$\lVert\tau X^{++}S\rVert\le\mu+C\tau\le\frac12$. Lemma~\ref{l.M1.inverse} bounds the row and column sums by~$CR^4\log(n+M)\le CR^{10}$.

\smallskip

Solve the trace equation by the map
\begin{equation*}
w\longmapsto w+\mathcal I\bigl(\langle G(u,w)\rangle-g-w\bigr)\,.
\end{equation*}
At zero its norm is~$o(\ell_{\rm in}^{-9000})$. Its differential is~$\mathcal I\tau(X^{++}(u,w)-X^{++})S$. By Cauchy--Schwarz in the normalized traces, the row and column sums of the difference of the two-resolvent matrices in absolute value are at most~$CR^2\ell_{\rm in}^{-8900}h_j^2$. Indeed, the Hilbert--Schmidt norm of a site row divided by~$\sqrt M$ is at most its operator norm, and Step~1 bounds the change of that row and of each column. Since~$\tau h_j^2\le1$, the map contracts the ball into itself. The imaginary part of the resulting trace is positive, so Proposition~\ref{p.stability} identifies the solution. For the directional derivative at fixed trace, insert~$Y''$ once in the series of Step~1. At order zero the two restricted ends again give a bound~$C\ell_{\rm in}^{18-9800}$ on its trace. Solving for the trace derivative multiplies this bound by at most~$2\lVert\mathcal I\rVert_{\infty\to\infty}$ by the differential estimate. The same series, with this trace derivative included, gives~\eqref{e.M8.jump}.
\end{proof}

For both two-resolvent matrices the preceding row and column calculation gives
\begin{equation}
\label{e.M8.Xjump}
\max\bigl(\lVert\partial X\rVert_{1\to1},\lVert\partial X\rVert_{\infty\to\infty},\lVert\partial X\rVert\bigr)\le\ell_{\rm in}^{-900}h_j^2\,.
\end{equation}
Each absolute jump of a normalized test in~\ref{i.P3} and each norm of a jump of a normalized block is at most~$\ell_{\rm in}^{-900}$. Indeed, by Minkowski's inequality the fourth root of the fourth-power sum changes by at most
\begin{equation*}
\bigl(\max_x\lVert(\partial G)_{xx_0}\rVert\,\lVert(\partial G)P_{x_0}\rVert\bigr)^{\nf12}\le\ell_{\rm in}^{-1000}h_j^{\nf12}\,,
\end{equation*}
against~$\mathsf w^{\nf14}=\ell_{\rm in}^{-0.02}h_j^{\nf12}$. For the square root of the column sum the change is at most~$R^{\nf12}\ell_{\rm in}^{-1000}h_j$ against~$h_j U(\psi)^{\nf12}\ge h_jR^{-\nf12}$. The change of the weighted Schatten norm is at most~$R\mathsf f^{\nf1{20}}\ell_{\rm in}^{-1000}h_j^2$ by~\eqref{e.rank}, and for the displaced block we divide the first line of~\eqref{e.M8.jump} by~$\mathsf b$. Taking the indicated powers preserves the bound with exponent~$-900$, since the initial ratios at each step are at most one. This calculation includes an exiting jump. The sum over all later corrections is~$o(1)$ as required in~\ref{i.P3}. At~$s_0+$, Lemma~\ref{l.M8.init} and the same bounds give all four tests with ratios~$o(1)$.

\subsection{The distances and the displacement errors}
\label{ss.M8.distances}

We work up to the common stopping time. All probability estimates until the end of the proof of Proposition~\ref{p.box} are under~$\P'$. For a bound at a reached time we estimate the probability of reaching that time and violating the bound there. The stochastic integrands are zero on failure of initialization and after stopping.

\begin{lemma}
\label{l.M8.distances}
Outside an event of probability~$o(1)$, at all reached times, including the corrections, every block has changed by at most~$\ell_{\rm in}^{-0.02}$, both distances are at most~$C\mu_0+O(\ell_{\rm in}^{-0.014})$, and while~$\tilde h\le2h$ the three normalized pure displacement errors are at most~$\frac12$.
\end{lemma}
\begin{proof}
After the first correction the input can have blocks far beyond nearest neighbors. We obtain the spatial approximation needed in Proposition~\ref{p.M2.localization} directly from the displaced blocks. We first give this approximation, then estimate the jumps and the continuous increments separately.

\smallskip

\emph{Step 1.} Consider an interval on which~$\tilde h$ grows from~$\tilde h_{\rm in}$ to at most~$2\tilde h_{\rm in}$, starting with~$\tilde h_{\rm in}\le2h_{\rm in}$, where~$h_{\rm in}$ is the initial value of~$h$. Then~$\tilde h\le4h$ throughout. On the continuous part and along an insertion segment at its end, the block test at order~$q_*e_i$ in the largest coordinate of~$x-y$ gives, by~\eqref{e.M8.jump},
\begin{equation}
\label{e.M8.band}
\lVert G_{xy}\rVert\le2\ell_{\rm in}^{-0.01}\Bigl(\frac{\tilde h\ell_{\rm in}^{2\cdot10^{-8}}}{\lvert x-y\rvert_\infty}\Bigr)^{q_*}\le\ell_{\rm in}^{-10^{-8}q_*}\qquad \bigl(\lvert x-y\rvert_\infty>\tilde h\ell_{\rm in}^{3\cdot10^{-8}}\bigr)\,.
\end{equation}
The same holds at the first correction. It is important here that~$q_*$ is retained.

\smallskip

We use the localization of the differentiated resolvent and of the continuation in Lemma~\ref{l.M2.locality}. We give the scales and precision explicitly. The error in absolute block row and column sums in~\eqref{e.M8.band} is at most~$n^3\ell_{\rm in}^{-10^{-8}q_*}$. The inverses of~$\Id-\tau X^{++}S$ are bounded in operator norm by the proof of Lemma~\ref{l.M8.jump}. The inverses in a continuation to~$s'$ in the interval are also bounded. Indeed,~$(s'-s)h(s)^2\le3/4$,~$\lVert X^+\rVert\le(1+\mu)h^2$, and the repeated pair has the bulk bound used in that lemma. For a matrix~$Y_0$ bounded together with its inverse, the polynomial
\begin{equation*}
c\sum_{m=0}^{m'-1}(\Id-cY_0^*Y_0)^mY_0^*
\end{equation*}
approximates the inverse with error~$Ce^{-cm'}$ for small fixed~$c>0$, by the spectral theorem. Applying it to a sufficiently close band approximation adds at most a constant times the approximation error, by the resolvent identity for the inverses. Thus~$O(\log\ell_{\rm in})$ factors suffice at every fixed polynomial precision.

\smallskip

Products add ranges, the averaging grid has diameter~$O(\ell_{\rm in})$ per cell, and a derivative inserts a direction supported at its site or bond, or a sum of insertion boxes within the specified group. The trace derivative is obtained by the same inverse of~$\Id-\tau X^{++}S$. The first and second derivatives therefore use a fixed number of products, trace operations and inverse approximations. Choose their precision so the errors per entry are below~$\ell_{\rm in}^{-10^6 C_{\rm vol}}$ outside the enlargement of the group by~$\tilde h_{\rm in}\ell_{\rm in}^{4\cdot10^{-8}}$, including after summing the directions in the group. This is possible by~\eqref{e.M8.orders} and~\eqref{e.M8.band}, since the powers lost in the products, the at most~$7n^3M^2$ directions, and the sums over entries are fixed before~$q_*$, and every fixed power of~$\log\ell_{\rm in}$ is~$o(\ell_{\rm in}^{10^{-8}})$. In particular the argument covers~$M=\ell_{\rm in}^{10^9}$. The same approximation to a coefficient of the two-resolvent matrix vanishes when its two indices are farther apart than this range, up to a fixed factor in the range.

\smallskip

\emph{Step 2.} We estimate the relative change at an insertion for~$\tilde h\le2h$. Group the insertion boxes by their corners in boxes of side lengths comparable to~$\tilde h_{\rm in}\ell_{\rm in}^{5\cdot10^{-8}}$. Their enlargements as in Step~1 have bounded overlap. By Lemma~\ref{l.M1.sums} the centered matrix~$C_\tau^\circ$ of~\eqref{e.M1.centred} for the conjugate pair has zero sums. Hence the same holds for each group derivative. By~\eqref{e.M8.jump} and~\eqref{e.M8.Xjump} each such derivative has norm at most~$\ell_{\rm in}^{-800}$, since~$\tau h^2\le1$, the coefficient of the trace in~$\T_\tau$ of~\eqref{e.M1.transform} is bounded and the distance bounds~$\lVert\T_\tau-\Id\rVert$ by~$C\mu$. Apply Corollary~\ref{c.M2.entries} with one enlargement,~$\mathscr E=\mathcal E_{\tau,\eta_j}$ and~$r=h_{\rm in}$, allowed by~\eqref{e.M1.floor}. The terms inside the enlargements contribute at most~$C\ell_{\rm in}^{10\cdot10^{-8}-800}$. By Step~1 those outside contribute at most~$\ell_{\rm in}^{-10^5C_{\rm vol}}$, even after summing over groups and multiplying by the inverse energy norm, bounded by~$1+\ell^2$. The diagonal removed in centering has relative change at most~$C\lVert\partial g\rVert_\infty$ by the second bound in~\eqref{e.M1.diagonal}. Integrate the derivative and use~\eqref{e.M8.Xjump} for the uncorrected terms. If~$\tilde h>2h$, then~$\eta_j h^2>3/4$, and the operator bound for the full derivative suffices. Thus both distances change by at most~$\ell_{\rm in}^{-700}$.

\smallskip

For the normalized pure displacement errors when~$\tilde h\le2h$, apply a smooth cutoff to the displacement at radius~$C\tilde h_{\rm in}\ell_{\rm in}^{4\cdot10^{-8}}$. The multiplier norm is bounded by the Fourier~$L^1$ norm of the cutoff times the monomial, by writing each character as conjugation by diagonal unitaries. Rescaling gives a factor at most~$C\ell_{\rm in}^{1000\cdot10^{-8}}$. On the complement, Step~1 absorbs even~$n^{200}$ and the sum over entries. By~\eqref{e.M8.Xjump} the normalized changes are at most~$\ell_{\rm in}^{-700}$.

\smallskip

\emph{Step 3.} On each continuous interval~$h_{\rm in}\le h\le2h_{\rm in}$. Use Propositions~\ref{p.increments} and~\ref{p.M2.localization}. The fourth-power parameter is~$\upsilon=\ell_{\rm in}^{-0.04}$. For the blocks take~$w=M\ell_{\rm in}^{0.001}$. The probability per block is at most~$Ce^{CM-cM\ell_{\rm in}^{0.001}}$, and the change is at most~$CR^{200}\upsilon(1+\ell_{\rm in}^{0.0005})$. Summing these changes and the jumps gives the stated block bound. For the other increments take~$w=\ell_{\rm in}^{0.001}$. At a fixed horizon the bound for each group and the whole cube is
\begin{equation}
\label{e.M8.continuous}
CR^{2000}(\sqrt{w\upsilon}+\upsilon)\le\ell_{\rm in}^{-0.018}
\end{equation}
outside probability~$Cn^3e^{-cw}$ per group. For the conjugate pair the difference of the parameters divided by~$2\ii$ is~$\eta_j$, so the factor~$h^2(\tau+\eta_j)$ is one.

\smallskip

On intervals starting with~$\tilde h_{\rm in}\le2h_{\rm in}$, group the sites and bonds as in Step~2. The tails of the integrated coefficients satisfy the estimate of that step by the scalar exponential martingale inequality applied entrywise to the stopped coefficients of Step~1. More precisely, the square root of the bracket per entry is at most~$(7n^3M^2)^{\nf12}\ell_{\rm in}^{-10^6C_{\rm vol}}$, and the drift integral is bounded by the same quantity. The factor~$C\sqrt w$ for the martingales, summation over all entries and groups and the inverse energy still leave an error at most~$\ell_{\rm in}^{-10^5C_{\rm vol}}$. Thus~\eqref{e.M2.localization} and the block bound for the diagonal give~$\ell_{\rm in}^{-0.015}$ in the distance. On the other intervals~$\eta_j h^2>3/4$ throughout. The whole-cube bound suffices there.

\smallskip

Take the next point of a deterministic polynomial mesh for the horizon of each comparison. The continuation at fixed data has derivative~$\mathcal Y S\mathcal Y$ in the horizon, where~$\mathcal Y$ denotes the continued matrix. The trace transform and its derivative have polynomial bounds since~$\eta_j^{-1}\le\ell^2$, and the inverse energy has norm at most~$1+\ell^2$. Thus a sufficiently fine polynomial mesh leaves an error below~$\ell_{\rm in}^{-100}$ in the distance, including the variation of the relative norm by spectral calculus. The bounds hold for every earlier time up to each such horizon. All unions here are polynomial in~$\ell_{\rm in}$, so their failure probability tends to zero. Continue each consecutive difference to the same final time. Proposition~\ref{p.continuation} then multiplies each error only once by its Lipschitz constant, giving~$C\mu_0+O(\ell_{\rm in}^{-0.014})$ after summing over the intervals and corrections.

\smallskip

\emph{Step 4.} We use the pure displacement estimate of Lemma~\ref{l.M3.moment}. For one normalized error with entering value~$u_0$ and supremum~$u_*$ up to the time in question, the bound at that time, with~$b=\int h^2\,ds$ from the beginning of the interval, is
\begin{equation}
\label{e.M8.damping}
e^{-101b}u_0+\frac{1-e^{-101b}}{101}(10u_*+1)+o(1)\,.
\end{equation}
Here the lower displacement terms are bounded by one in the forcing since~$C_{200}((C\mu)^{\nf1{200}}+h_{\rm in}^{-1})\le1$. The last term is bounded by~\eqref{e.M8.continuous} times the cutoff factor in Step~2 and the integrated tail error, with the same probability estimate for the damped integral. This uses the localization only while~$\tilde h\le2h$. Starting below~$\frac14+o(1)$, the supremum is less than~$\frac12$, even on an interval shortened by stopping. At the end of a full doubling of~$\tilde h$ still in this range,~$\eta_j\le3\tau$ and
\begin{equation*}
e^b=\frac{4\tau+\eta_j}{\tau+\eta_j}\ge\frac74\,.
\end{equation*}
Thus the bound is less than~$\frac14$ even after the correction. The ratio~$\tilde h/h$ increases, so the estimate is never needed again once this range ends.
\end{proof}

We will also apply~\eqref{e.M8.damping} to the deterministic continuation of data with normalized pure errors at most one. Proposition~\ref{p.continuation} keeps the normalized operator error at most~$C\mu$. There is no stochastic or other error term in~\eqref{e.M8.damping} for this continuation. It follows by iteration that the three errors remain at most one, without a restriction on~$\tilde h/h$ at the later time.

\subsection{The intermediate orders in the column estimate}
\label{ss.M8.rows}

The bound~\eqref{e.weighted} has a constant independent of the order of displacement. In~\eqref{e.O11} we need a small constant even after summing the mixed terms in the product rule. The part of a column near its initial site gains a small factor from the denominator~\eqref{e.second}. For the rest we need a bound on the mass of a positive row. Passing directly from operator norm to a row sum would introduce the square root of the volume of~$\Lambda$.

\begin{lemma}
\label{l.M8.tail}
Outside an event of~$\P'$-probability~$o(1)$, at all reached times with~$\tilde h\le h\ell_{\rm in}^{10^{-8}}$, for every~$z_j$, for~$X=X^+$ and for its transpose,
\begin{equation}
\label{e.M8.tail}
\max_y h^{-2}\sum_{\lvert x-y\rvert_\infty>\tilde h\ell_{\rm in}^{10^{-8}}}X_{yx}\le\ell_{\rm in}^{-2\cdot10^{-8}}\,.
\end{equation}
\end{lemma}
\begin{proof}
We first compare a row with one obtained by deterministic continuation over a short range of lengths. The starting time is chosen early enough for the pure displacement errors to be bounded there, but late enough that the comparison in the maximum norm loses only a small power of~$\ell_{\rm in}$. In the deterministic continuation we separate the first few terms of its positive series. The remaining terms have small Euclidean row norm at the earlier length, which compensates for summing over a shell at the later length.

\smallskip

\emph{Step 1.} Fix a deterministic time~$s'$ in the indicated range and choose~$s_1$ by
\begin{equation*}
h(s_1)=\max\bigl(h(s_0),h(s')\ell_{\rm in}^{-4\cdot10^{-8}}\bigr)\,.
\end{equation*}
If~$s_1$ is a correction time, take the value after the correction, except that for~$s_1=s'$ we use the side being tested. We have~$\tilde h(s_1)\le2h(s_1)$, since~$\eta_j h(s_1)^2\le\ell_{\rm in}^{-8\cdot10^{-8}}$ in the second alternative and~$\eta_j\le2\ell_{\rm in}^{-10}$ in the first. Also~$\tilde h(s')/\tilde h(s_1)\le\ell_{\rm in}^{5\cdot10^{-8}}$. Let~$\bar X_s$ be the deterministic continuation of~$X_{s_1}$ for~$s_1\le s\le s'$. Its entries are nonnegative and its row and column sums are bounded by~$R^4 h(s)^2$. Indeed, the Neumann series is positive since~$(1-s_1)X_{s_1}S\Im g_{s_1}\le\Im g_{s_1}$, and the two Ward identities hold with~$\Im g_{s_1}$ at the new remaining time by multiplication of the continuation formula. At~$s_1=s_0+$ this argument uses the trace just after the correction.

\smallskip

For the indicator~$f$ of the complement of a lattice ball, let
\begin{equation*}
u_s\coloneqq f+(s'-s)S\bar X_{s'}f=(\Id-(s'-s)S\bar X_s)^{-1}f\,.
\end{equation*}
This vector is known at~$s_1$, with~$\lVert u_s\rVert_\infty\le CR^4\ell_{\rm in}^{8\cdot10^{-8}}$ and~$\dot u_s=-S\bar X_s u_s$. Write the differential of~$X_s$ as~$X_sSX_s\,ds+dN_s+Y_s\,ds$, with~$N_s$ its martingale part. Along the continuous stretches,
\begin{equation}
\label{e.M8.dual}
d\bigl((X_s-\bar X_s)u_s\bigr)=X_s S(X_s-\bar X_s)u_s\,ds+(dN_s+Y_s\,ds)u_s\,.
\end{equation}
Thus only the left multiplication by~$X_sS$ remains in the first term. The row estimates~\eqref{e.M3.noiserow} and~\eqref{e.M3.residual} give, for each row, a bracket rate for~$dN_s u_s$ bounded by~$CR^{1000}\upsilon h^6\lVert u_s\rVert_\infty^2$ and~$\lVert Y_s u_s\rVert_\infty\le CR^{1000}\upsilon h^4\lVert u_s\rVert_\infty$. Use the event at~$s_1$ that the data have reached that time and satisfy the bounds there, and integrate with the predictable stopped integrands, taking left limits at the corrections. No information at~$s'$ is used to select the integrands.

\smallskip

Since~$ds=2h^{-3}\,dh$, the integrals of~$h^6$ and~$h^4$ are bounded by~$h(s')^4/2$ and~$h(s')^2$, respectively. By the scalar exponential martingale inequality with~$w=\ell_{\rm in}^{0.001}$ and a union over all rows, the supremum of the stochastic integral in maximum norm divided by~$h(s')^2$ is at most
\begin{equation*}
CR^{504}\ell_{\rm in}^{8\cdot10^{-8}}\sqrt{w\upsilon}
\end{equation*}
outside probability~$Cn^3e^{-cw}$. By~\eqref{e.M8.Xjump} the drift and the jumps in the same units add at most
\begin{equation*}
CR^{1004}\ell_{\rm in}^{8\cdot10^{-8}}\upsilon+C R^4\ell_{\rm in}^{8\cdot10^{-8}-900}\log\ell_{\rm in}\,.
\end{equation*}
The sum is below~$\ell_{\rm in}^{-0.017}$. By~\eqref{e.wardmatrix} and the block bound,~$X_sS\Im g_{s_0}\le2\tilde h^2\Im g_{s_0}$, using the initial weights before the first correction. Apply Gronwall's inequality to the integral form of~\eqref{e.M8.dual} in the maximum norm after division by~$\Im g_{s_0}$, including the jumps in the inhomogeneous term. The factor is at most~$(\tilde h(s')/\tilde h(s_1))^4$, and changing norms twice loses at most~$R^2$. At every reached~$s'$ under consideration this gives, for the fixed test,
\begin{equation}
\label{e.M8.row}
\lVert(X_{s'}-\bar X_{s'})f\rVert_\infty\le\ell_{\rm in}^{-0.015}h(s')^2\,.
\end{equation}
If~$s_1=s'$ the difference is zero. This also covers a possible exit at the first correction.

\smallskip

\emph{Step 2.} Suppose~$h(s')/h(s_1)=\ell_{\rm in}^{4\cdot10^{-8}}$. Let~$r'=\tilde h(s')\ell_{\rm in}^{10^{-8}}$,~$\mathcal P\coloneqq(s'-s_1)X_{s_1}S$ and~$m=\lceil C\log\ell_{\rm in}\rceil$, with~$C$ sufficiently large. Use the identity
\begin{equation}
\label{e.M8.series}
\bar X_{s'}=\sum_{i=0}^{m-1}\mathcal P^iX_{s_1}+\mathcal P^m\bar X_{s'}\,.
\end{equation}
Each power has row sums at most~$R^4$ by the Ward bound in Step~1. In units~$h(s')^2$, the first sum has row mass at most~$mR^8\ell_{\rm in}^{-8\cdot10^{-8}}$. For the row~$y$ of~$\mathcal P^m$, separate the sites outside the ball of radius~$r'/2$ about~$y$. A path ending there has a step longer than~$r'/(2m)$. Average the tests of order~$q_*e_i$ in the appropriate orientation over the orbital basis and use~$S\Im g_{s_0}\ge R^{-1}$ and~$s'-s_1\le h(s_1)^{-2}$. Allowing one step of~$S$, the row mass of this outside part is at most
\begin{equation*}
CmR^{10}\Bigl(\frac{Cm\tilde h(s_1)\ell_{\rm in}^{2\cdot10^{-8}}}{r'}\Bigr)^{2q_*}\le\ell_{\rm in}^{-20\cdot10^{-8}}\,.
\end{equation*}
Here~$r'/\tilde h(s_1)\ge\frac12\ell_{\rm in}^{5\cdot10^{-8}}$, and the two powers before and after the long step each contribute at most~$R^4$. On multiplying by~$\bar X_{s'}$ we lose at most a further~$R^4$ in the indicated units.

\smallskip

Let~$\xi_i$ be the row~$y$ of~$\mathcal P^i$. Split~$X_{s_1}$ into its reference and the error bounded in operator norm by~$\mu h(s_1)^2$. The walk bound and~$\lVert\xi_i\rVert_1\le R^4$ give
\begin{equation*}
\lVert\xi_{i+1}\rVert_2\le\mu\lVert\xi_i\rVert_2+CR^4h(s_1)^{-\nf32}\,,\qquad \lVert\xi_m\rVert_2\le CR^4h(s_1)^{-\nf32}\,,
\end{equation*}
where~$\mu^m\le\ell_{\rm in}^{-2C_{\rm vol}}$. The deterministic continuation from~$s_1$ satisfies~\eqref{e.hyp} by~\eqref{e.M8.damping}, since~$\tilde h(s_1)\le2h(s_1)$, and~$\lVert\bar X_{s'}\rVert\le4h(s')^2$ by Proposition~\ref{p.continuation}. Cover each dyadic shell at radius~$r''\ge r'$ by six boxes at distance at least~$r''/2$ from the inner ball. By~\eqref{e.separated} the mass sent from the inner part of~$\xi_m$ to this shell, divided by~$h(s')^2$, is bounded by
\begin{equation*}
CR^4 h(s_1)^{-\nf32}(r'')^{\nf32}\bigl(h(s')/r''\bigr)^{200}\,.
\end{equation*}
The sum is at most~$CR^4\ell_{\rm in}^{(6-198.5)\cdot10^{-8}}$. This argument uses the pure displacement errors of the deterministic continuation even when the path itself is past the range~$\tilde h\le2h$.

\smallskip

\emph{Step 3.} If the ratio is smaller,~$s_1=s_0$ and~$h(s_1)\asymp\ell_{\rm in}$. Replace the initial data in the deterministic continuation by those before the first correction. The difference of the continuations is the initial difference multiplied on the left and right by the two continuation inverses. Each has maximum row sum bounded by~$CR^4(\tilde h(s')/\tilde h(s_1))^2$, by summing the positive series with ratio~$(s'-s_1)/(1-s_1)$ in the norm weighted by~$\Im g_{s_1}$ or~$S\Im g_{s_1}$ for the right inverse. By~\eqref{e.M8.Xjump} the normalized error is at most~$C R^8\ell_{\rm in}^{20\cdot10^{-8}-900}$.

\smallskip

Apply~\eqref{e.M8.series} with~$m=1$ to the data before the correction. The profile gives a Euclidean row norm of~$X_{s_0}/h(s_0)^2$ at most~$C_{q_{\rm in}}R^2h(s_0)^{-\nf32}$ by summing its square. Its row mass outside~$r'/2$ is at most~$C_{q_{\rm in}}R^2(1+r'/\ell_{\rm in})^{2-q_{\rm in}}$ by summing the profile squared. This bounds the far part of the first term directly, and also the far part of~$\mathcal P$ after allowing one lattice step. The same shell sum as in Step~2 bounds the remaining part, since~$h(s')/h(s_0)\le\ell_{\rm in}^{4\cdot10^{-8}}$. In both cases the normalized tail of~$\bar X_{s'}$ is~$o(\ell_{\rm in}^{-3\cdot10^{-8}})$.

\smallskip

\emph{Step 4.} Use~\eqref{e.M8.row} on a deterministic mesh of spacing at most~$\ell_{\rm in}^{-10C_{\rm vol}-300}$, including both sides of each correction and the endpoints of the range~$\tilde h\le h\ell_{\rm in}^{10^{-8}}$. There are only polynomially many mesh points, centers, lattice radii, parameters and rows. Between consecutive points on a continuous stretch the row bracket bound in Step~1 and the drift bound~$CR^8h^4$ including~$XSX$ show that the stopped oscillation of every~$Xf$ is below~$\ell_{\rm in}^{-100}$ in maximum norm outside probability~$o(1)$, by the same scalar martingale inequality and~\eqref{e.M8.orders}. At a reached time the ball contains the ball at the preceding mesh point and~$h$ has increased. Positivity therefore gives~\eqref{e.M8.tail}. In the reverse orientation the leading differential is~$X^{\mathrm t}SX^{\mathrm t}\,ds$ and the transposed Ward identity supplies all the same bounds.
\end{proof}

We deduce~\eqref{e.O11} with a strict margin. For~$0<a=\lvert k'\rvert<q_*$ divide the left side by~$h^2\Im g_{s_0,y}$. Inside the ball of Lemma~\ref{l.M8.tail} the squared multiplier is at most~$\ell_{\rm in}^{-2\cdot10^{-8}a}$. The order-zero weighted sum in these units is at most~$CR^4$ by~\eqref{e.wardcolumn}. Outside, the weighted mass is at most~$2R^2\ell_{\rm in}^{-2\cdot10^{-8}}$ by~\eqref{e.M8.tail}. On each of the three sectors of a largest coordinate, interpolate as in~\eqref{e.sector} with the pure order~$q_*$, averaged over the orbital basis. At an exiting jump its bound is still~$1+o(1)$ for each orientation by Lemma~\ref{l.M8.jump}. The resulting bound is
\begin{equation*}
CR^4\ell_{\rm in}^{-2\cdot10^{-8}a}+C\bigl(R^2\ell_{\rm in}^{-2\cdot10^{-8}}\bigr)^{1-a/q_*}=o(1)\,.
\end{equation*}
Since~$q_*$ is fixed and~$h\le\tilde h$, this is strictly sufficient for the coefficient~$3^{-2q_*}/100$ in~\eqref{e.O11}. At the first correction the same conclusion follows from Lemma~\ref{l.M8.init} and~\eqref{e.M8.jump}, applied to the weighted column norms also at the lower orders.

\smallskip

On successful initialization apply Proposition~\ref{p.persist} at~$s_{\rm in}=s_0+$, with the original initial weights and the filtration of~\eqref{e.M8.law}. Condition~\ref{i.P1} concerns only the tests for the continuation. We verified~\ref{i.P2} in Section~\ref{ss.M8.law} and~\ref{i.P3} in Section~\ref{ss.M8.corrections}, also if the comparison ends before the exit of Definition~\ref{d.exit}, since all subsequent jumps are zero. The initial ratios are below~$\frac18$. The proposition gives an exception of probability at most~$e^{-\ell_{\rm in}^{0.00004}}$ for each parameter, given the information at~$s_{\rm in}$. Intersect its conclusions with those of Lemmas~\ref{l.M8.distances} and~\ref{l.M8.tail}. Up to a first exit,~\eqref{e.basic} and~\eqref{e.further} hold. Every quantity in the stopping rule stays strictly below its threshold, including that in~\eqref{e.O11}, and the orbital tests hold with factor~$\frac34$. By continuity on each open interval these improvements preclude a first crossing, and the estimates include both sides of a correction. Thus the comparison reaches~$s_{\rm fin}$ without a failure with~$\P'$-probability at least~$\frac9{10}-o(1)$.

\subsection{The square trace and the return to the original law}
\label{ss.M8.square}

Let~$f\coloneqq\one_{\Lambda_{\rm obs}}$, let~$P_f$ be multiplication by~$f$ and write~$\lVert\cdot\rVert_{p,M}=M^{-1/p}\lVert\cdot\rVert_p$ for the normalized Schatten norm. At each parameter use
\begin{equation}
\label{e.M8.boxdata}
\left\{
\begin{aligned}
&b\coloneqq f^{\mathrm t} X^+ f=\lVert P_f G P_f\rVert_{2,M}^2\,,\\
&q_1\coloneqq X^+f\,,\qquad q_2\coloneqq (X^+)^{\mathrm t}f\,,\qquad Q_f\coloneqq h^{-2}\bigl(\lVert q_1\rVert_2^2+\lVert q_2\rVert_2^2\bigr)\,.
\end{aligned}
\right.
\end{equation}
For~$h\le n_{\rm obs}$, the bound~$\lVert X^+\rVert\le4h^2$ gives~$b+Q_f\le36 n_{\rm obs}^5$. For larger~$h$ the operator bound alone loses a factor of order~$(h/n_{\rm obs})^2$. We use the damping of~$Q_f$ to bound the growth of~$b$.

\begin{lemma}
\label{l.M8.square}
Keep the quantities of~\eqref{e.M8.boxdata} constant after stopping, including the value after a correction that ends the comparison, and give them value zero on failed initialization. Then
\begin{equation*}
\sup_{j,s}\E'[b+Q_f]\le C R^8n_{\rm obs}^5\,,
\end{equation*}
where the supremum includes both sides of each correction.
\end{lemma}
\begin{proof}
\emph{Step 1.} We first bound the drift on the continuous stretches. The Ward identity~\eqref{e.wardmatrix} and~$\eta_j+\tau(S\Im g)_x\ge R^{-2}h^{-2}$ give
\begin{equation}
\label{e.M8.four}
\lVert P_f G\rVert_{4,M}^2+\lVert G P_f\rVert_{4,M}^2\le2R^2 h^2\sqrt b\,,
\end{equation}
since both compressed products are dominated by~$R^2h^2P_f\Im G P_f$. The positive quadratic variation in the drift of~$b$ is at most~$C f^{\mathrm t}X^+ S X^+ f\le Ch^2 Q_f$ by~\eqref{e.ito} and~\eqref{e.bracket} at order zero applied to~$G P_f G^*$. The other term is bounded by~$2\sqrt b\lVert P_f G\Upsilon G P_f\rVert_{2,M}$. By~\eqref{e.M8.four}, Schatten H\"older and~\eqref{e.drift}, the drift of~$b$ is therefore at most
\begin{equation}
\label{e.M8.bdrift}
Ch^2 Q_f+CR^{1000}\upsilon h^2 b\,.
\end{equation}

For~$Q_f$ we use the estimates on a box in Lemmas~\ref{l.M3.noise} and~\ref{l.M3.residual}. In the notation of~\eqref{e.M8.dual}, in either orientation, the sum of the bracket rates of the coordinates of~$N_s f$ is at most~$CR^{1000}\upsilon h^4(b+Q_f)$ and~$\lVert Y_s f\rVert_2\le CR^{1000}\upsilon h^3\sqrt{b+Q_f}$. These are the bounds for the sum over all sites and bonds, at order zero. The hypotheses at order zero follow from~\eqref{e.further}, the fourth-power test and~\eqref{e.Mthree} at~$k'=0$ with displacement factor one, by the Ward identity. This use of the coefficient estimates requires no moment at order~$200$ and includes the times~$\tilde h>2h$.

\smallskip

By the two-resolvent differential used in~\eqref{e.M8.dual}, the drift of~$\lVert q_1\rVert_2^2$ is the sum of~$2\langle q_1,X^+S q_1+Y_s f\rangle$ and the sum of the bracket rates just estimated. For~$q_2$ both matrices and the noise are transposed. The reference and the error give
\begin{equation*}
\lVert X^+ S q_1\rVert_2\le\mu h^2\lVert q_1\rVert_2+CR^4h^{5/2}n_{\rm obs}^3\,,
\end{equation*}
by the walk bound of Section~\ref{ss.M4.inputs} and~$\lVert q_1\rVert_1\le R^4h^2n_{\rm obs}^3$, and the transpose gives the same estimate for~$q_2$. Thus by Young's inequality
\begin{equation*}
\frac2{h^2}\langle q_1,X^+S q_1\rangle\le\Bigl(2\mu+\frac1{16}\Bigr)\lVert q_1\rVert_2^2+CR^8h n_{\rm obs}^6\,.
\end{equation*}
The bracket and remaining drift, after division by~$h^2$, add at most~$CR^{1000}\upsilon h^2(b+Q_f)$, since~$\lVert q_i\rVert_2\le h\sqrt{Q_f}$. Differentiating~$h^{-2}$ gives~$-1$ and hence the term~$-h^2 Q_f$. Since~$\mu\le\frac1{16}$ and~$32CR^{1000}\upsilon\le1$ for large~$\ell_{\rm in}$, the drift of~$Q_f$ is at most
\begin{equation*}
-\tfrac12 h^2 Q_f+CR^8h n_{\rm obs}^6+CR^{1100}\upsilon h^2 b\,.
\end{equation*}
With a sufficiently large fixed~$C_f$, this absorbs the first term of~\eqref{e.M8.bdrift} in the drift of~$b+C_fQ_f$.

\smallskip

\emph{Step 2.} At a correction, indicate the index~$j$ by an argument. Before the correction let
\begin{equation*}
\mathcal B\coloneqq\ell_{\rm in}^{12} n_{\rm obs}^{\nf32}+C R^2\sum_{j=0}^{j_{\rm fin}}\sqrt{b(j)}\,.
\end{equation*}
By~\eqref{e.M8.four} and the definition of~$\Psi_j$, we have~$\lVert P_f\Psi_jP_f\rVert_{2,M}\le\mathcal B$. Denoting the value after a correction minus the value before it by~$\Delta$, we have, for~$i=1,2$,
\begin{equation}
\label{e.M8.boxjump}
\bigl\lvert\Delta\sqrt{b(j)}\bigr\rvert\le\ell_{\rm in}^{-1000}\mathcal B\,,\qquad \lVert\Delta q_i(j)\rVert_2\le\ell_{\rm in}^{-900}h_j\mathcal B\,.
\end{equation}
For the first bound, factor~$P_f\Delta G P_f$ with outer factors~$P_f\Psi_j^{\nf12}$ and its adjoint. Their squared normalized fourth norms equal~$\lVert P_f\Psi_j P_f\rVert_{2,M}$, and the middle factor is bounded by~\eqref{e.M8.jump}. For the second, pair~$\Delta q_i$ with a unit site vector~$w$. The pairing for~$q_1$ is the change of~$M^{-1}\Tr(\diag(\bar w)G P_f G^*)$, and~$q_2$ interchanges~$G$ and~$G^*$. Place both resolvents between factors~$\Psi_j^{-\nf12}$, so that one factor changes by at most~$\ell_{\rm in}^{-1000}$ and the other has norm at most~$2\ell_{\rm in}^2$ by~\eqref{e.M8.ends}. Use trace Cauchy--Schwarz on the other two factors and
\begin{equation*}
\lVert\Psi_j^{\nf12}\diag(\bar w)\Psi_j^{\nf12}\rVert_{2,M}^2\le\lVert\Psi_j\rVert\max_x\lVert(\Psi_j)_{xx}\rVert\le\ell_{\rm in}^{26}h_j^2\,.
\end{equation*}
This proves~\eqref{e.M8.boxjump}. The use of~$\Psi_j$ gives exactly the~$h_j$ removed by the normalization of~$Q_f$.

\smallskip

\emph{Step 3.} Let~$b_*=\sup_{j,s}\E'[b+C_fQ_f]$, finite since every~$\eta_j$ is positive. We have~$\E'\mathcal B^2\le\ell_{\rm in}^{30}(n_{\rm obs}^5+b_*)$ by Cauchy--Schwarz over the parameters. Expanding the squares in~\eqref{e.M8.boxjump} bounds the expected absolute jump of~$b+C_f Q_f$ by~$\ell_{\rm in}^{-800}(n_{\rm obs}^5+b_*)$. Until~$h$ reaches~$n_{\rm obs}$ use the operator bound preceding the lemma, adding this jump estimate if the comparison ends at a correction. Thereafter integrate the upper drift of Step~1. The stopped stochastic integrals have zero expectation, since the finite volume and positive imaginary parts give bounded coefficients up to stopping. Using~$\int_{h\ge n_{\rm obs}}h\,ds\le2/n_{\rm obs}$ and~\ref{i.P2} yields
\begin{equation*}
b_*\le CR^8 n_{\rm obs}^5+CR^{1100}\upsilon(\log\ell_{\rm in})b_*+\ell_{\rm in}^{-700}(n_{\rm obs}^5+b_*)\,.
\end{equation*}
The coefficient of~$b_*$ on the right tends to zero.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{p.box}]
With positive~$\P'$-probability the comparison reaches~$s_{\rm fin}$ without failure,~\eqref{e.M8.rank} holds and~$b(0)\le\ell_{\rm in}^{10}n_{\rm obs}^5$ there, by Lemma~\ref{l.M8.square} and Markov's inequality. At this time let~$Y_0$ be the compression of~$\Im G_{s_{\rm fin}}(z_0)$ for the comparison to~$\Lambda_{\rm obs}$. The root mean square in Definition~\ref{d.M8.initial}, the uniform lower bound on~$\Im\msc(z_0)$ and the block changes give
\begin{equation*}
\Tr Y_0\ge c M n_{\rm obs}^3\,,\qquad \sum_x(\Tr(Y_0)_{xx})^2\le CM^2 n_{\rm obs}^3\,,\qquad \Tr Y_0^2\le M b(0)\,.
\end{equation*}
The last bound uses contraction of the Hilbert--Schmidt norm under taking the imaginary part. In the second case~$\lVert(Y_0)_{xx}\rVert\le C_{q_{\rm in}}+1$.

\smallskip

At~$z_0$ write~$G$ for this shifted resolvent, and let~$\tilde G$ be the inverse of~$H'_{s_{\rm fin}}-\sqrt{s_{\rm fin}}(E+\ii\ell^{-2})$. Since~$\tau=\eta_0=\ell^{-2}$,
\begin{equation*}
G=\bigl[\Id+G\bigl(\ii(1-\sqrt{s_{\rm fin}})\eta_0\Id+\tau\diag(Sg)\bigr)\bigr]\tilde G\,,\qquad \Im G\preceq CR^{10}\Im\tilde G\,.
\end{equation*}
Indeed, the bracket has norm at most~$3R^2$ by~$\lVert G\rVert\le\eta_0^{-1}$ and~$\lVert g\rVert_\infty\le R^2$. Use~\eqref{e.wardmatrix} with~$G^*$ on the left and~$\Im\tilde G=\sqrt{s_{\rm fin}}\eta_0\tilde G^*\tilde G$.

\smallskip

Every correction has been made, so the two inputs at~$s_{\rm fin}$ differ by the sum of the discarded parts. Replacing~$H'_{s_{\rm fin}}$ by~$H^\Lambda_{s_{\rm fin}}$ in~$\tilde G$ changes the inverse by rank at most~$\Theta\ell_{\rm in}^{20050}$ by~\eqref{e.M8.rank}. Multiplication of the resulting inverse by~$\sqrt{s_{\rm fin}}$ gives exactly~$G_1(E+\ii\ell^{-2})$ in the realization used for conditioning. Taking imaginary parts and compressing at most doubles the rank of the difference. Since~$CR^{10}/\sqrt{s_{\rm fin}}\le\ell_{\rm in}$, Lemma~\ref{l.G.clipping} gives~$Y\preceq Y_0$ with the required domination and
\begin{equation*}
\frac{\Tr(Y_0-Y)}{M n_{\rm obs}^3}\le\Bigl(\frac{2\Theta\ell_{\rm in}^{20060}}{M n_{\rm obs}}\Bigr)^{\nf12}=o(1)\,.
\end{equation*}
In the first case~$n_{\rm obs}\asymp\Theta^{1.05}$ and~$20060\cdot10^{-9}<0.001$. In the second the square of the bound is at most~$C c_{\rm box}^{-1}M^{-0.999}\log(eM)$. Thus the trace lower bound can be halved independently of~$c_{\rm box}$, and the upper bounds pass to~$Y$ by eigenvalue monotonicity. This contradicts the conditioning.
\end{proof}

\subsection{Minors and derivatives in the diagonal entries}
\label{ss.M8.minors}

Let~$\Lambda'_0$ be the corner subcube of~$\Lambda'$ with~$\lfloor\Theta^{0.90}/k\rfloor$ cells along each edge. We will first prove a count there. If that count fails, a small number of columns of~$\sqrt\eta\,G$ nearly span all its columns indexed by~$\Lambda'_0$. Subtracting the corresponding interpolation from an auxiliary row leaves a row very small on~$\Lambda'_0$ but large at many sites of~$\Lambda'$ by~\eqref{e.M8.start}. To compare the sizes on adjacent cells we differentiate this row with respect to the real diagonal entries. The Jacobian involves minors of~$G$, which we estimate first.

\smallskip

Let~$m_{\rm cells}\coloneqq\lceil\Theta^{0.80}\rceil$ and~$m_{\rm rows}\coloneqq\lceil\Theta^{0.13}\rceil$. We use up to~$m_{\rm cells}$ pairs at once and select~$m_{\rm rows}$ orbital coordinates from each cell. The determinant estimate for the entire family has a term of order~$\Theta$ in its logarithm, incurred only once. This will allow us to sum the losses over the distance to the corner.

\begin{lemma}
\label{l.M8.minors}
Except on an event of probability at most~$e^{-(D+5)\Theta}$, take any~$1\le m\le m_{\rm cells}$ good ordered pairs with sets~$\Omega^+$ at mutual distance at least two, and subsets as in~\eqref{e.M8.local}. There are coordinate sets~$\mathcal E,\mathcal E'$ with~$m_{\rm rows}$ coordinates from each of the first and second subsets, respectively, such that
\begin{equation}
\label{e.M8.minors}
\log\lvert\det G_{\mathcal E\mathcal E'}\rvert\ge-C_D(\Theta+m\Theta^{0.28})-Cm m_{\rm rows}\log\Theta\,.
\end{equation}
\end{lemma}
\begin{proof}
\emph{Step 1.} Raise the imaginary part on the union~$\Omega_0$ of the~$m$ enlarged sets~$\Omega^+$, taking
\begin{equation*}
\widehat G\coloneqq\bigl(G^{-1}-\ii(k^{-2}-\eta)P_{\Omega_0}\bigr)^{-1}\,.
\end{equation*}
For every such union and every two coordinate sets in~$\Lambda'$ of equal size at most~$m_{\rm cells}m_{\rm rows}$, we have, outside the stated exception,
\begin{equation}
\label{e.M8.shift}
\lvert\det G_{\mathcal E\mathcal E'}\rvert\ge e^{-C_D(\Theta+m\Theta^{0.28})}\lvert\det\widehat G_{\mathcal E\mathcal E'}\rvert\,.
\end{equation}
Indeed, by Jacobi's identity the numerator is, up to sign, the minor of the inverse matrix with rows~$(\mathcal E')^c$ and columns~$\mathcal E^c$. The denominator, the full determinant of the inverse matrix, can only increase in modulus after the shift, since~$\Id-\ii(k^{-2}-\eta)G_{\Omega_0\Omega_0}$ has Hermitian part at least~$\Id$.

\smallskip

Condition on all entries except the real diagonals in~$\Omega_0$. The numerator is a complex multiaffine polynomial of at most~$CmMk^{3.06}$ variables of Gaussian standard deviations at least~$cM^{-\nf12}$. If it vanishes identically so does its shift. Otherwise Proposition~\ref{p.G.shift} gives
\begin{equation*}
\E\Bigl\lvert\frac{\det\widehat G_{\mathcal E\mathcal E'}}{\det G_{\mathcal E\mathcal E'}}\Bigr\rvert^{0.99}\le \exp(Cm M^{1.495} k^{1.08})\le\exp(Cm\Theta^{0.272})\,,
\end{equation*}
where the expectation here is conditional. The logarithm of the number of supports and minors is~$O(m_{\rm cells}m_{\rm rows}\log\Theta)=o(\Theta)$. Markov's inequality and a union bound prove~\eqref{e.M8.shift}.

\smallskip

\emph{Step 2.} The Schur complement for~$\widehat G_{\Omega_0\Omega_0}$ has imaginary part at most~$-k^{-2}\Id$, so this compression has norm at most~$k^2$. In the row equation on one~$\Omega$, the difference from the isolated inverse on rows~$Q_1$ and columns in the union of the second subsets is the restriction of
\begin{equation*}
-(G_\Omega)_{Q_1,\partial\Omega}(H^\Lambda_1)_{\partial\Omega,\Omega^+\setminus\Omega}\widehat G_{\Omega^+\setminus\Omega,\Omega_0}\,.
\end{equation*}
Its norm is at most~$k^{-38}$ by~\eqref{e.M8.local}. This is why the shift included the exterior layer. The resulting matrix differs from the direct sum of the isolated blocks by at most~$m k^{-38}$ in norm.

\smallskip

Each isolated block has norm at most~$k^2$ and at most~$Mk^3$ singular values. By~\eqref{e.M8.local} those below~$\sqrt{c_{\rm loc}/2}\,k$ account for at most half the required square sum, so at least~$cMk\ge m_{\rm rows}$ singular values are at least~$ck$. To select rows, choose a minor of largest modulus of the isometry of the first~$m_{\rm rows}$ left singular vectors. Cramer's rule writes every row of the isometry in terms of the selected rows with coefficients of modulus at most one. Since the full matrix is isometric, the inverse of the selected square part has norm at most~$\sqrt{Mk^3m_{\rm rows}}$, the bound on the Hilbert--Schmidt norm of the coefficient matrix. Restriction to those rows therefore retains~$m_{\rm rows}$ singular values at least~$ck/\sqrt{Mk^3m_{\rm rows}}$. Apply the same argument to the right singular vectors of the restricted matrix to select columns. Its square submatrix has least singular value at least~$ck/(Mk^3m_{\rm rows})\ge k^{-4}$ by~\eqref{e.M8.range}. Since~$m k^{-38}=o(k^{-4})$, the assembled submatrix of~$\widehat G$ has least singular value at least~$k^{-4}/2$. Apply~\eqref{e.M8.shift} to the selected coordinates.
\end{proof}

\subsubsection{The diagonal Jacobian}

Let~$\Phi\coloneqq\sqrt\eta\,G$, so~$\Phi^*\Phi=\Im G$. For a fixed integer~$0\le p<\Theta^{0.003}$, let~$\mathcal E_0$ be a list of~$p$ distinct orbital coordinates in~$\Lambda'_0$. Call these the pivot coordinates. Multiply~$\Phi$ on the left by~$p+1$ rows independent of~$H^\Lambda_1$, writing~$\Phi'$ for the matrix of the first~$p$ resulting rows and~$w'$ for the last. On the set where~$\Phi'_{\cdot\mathcal E_0}$ is invertible let
\begin{equation}
\label{e.M8.interpolation}
w\coloneqq w'-w'_{\mathcal E_0}(\Phi'_{\cdot\mathcal E_0})^{-1}\Phi'\,,\qquad G'\coloneqq G-G_{\cdot\mathcal E_0}(\Phi'_{\cdot\mathcal E_0})^{-1}\Phi'\,.
\end{equation}
Omit the subtractions if~$p=0$. For a real diagonal entry~$u_b=(H^\Lambda_1)_{bb}$ at a single orbital coordinate~$b$, we have
\begin{equation}
\label{e.M8.derivative}
\partial_{u_b}w_i=-w_bG'_{bi}\,.
\end{equation}
Indeed, differentiating~$\Phi$ contributes~$-w_b G_{b\cdot}$ to the derivative of~$w$. The derivative of the interpolation coefficient is~$-w_bG_{b\mathcal E_0}(\Phi'_{\cdot\mathcal E_0})^{-1}$ since~$w_{\mathcal E_0}=0$ identically. Subtracting its product with~$\Phi'$ gives~\eqref{e.M8.derivative}.

\begin{lemma}
\label{l.M8.jacobian}
Let~$c_{\rm cut}\coloneqq e^{-C_{\rm cut}\Theta}$ with~$C_{\rm cut}>10+2C_\eta$. For the given rows, outside probability~$e^{-(D+5)\Theta}$, simultaneously for every list~$\mathcal E_0$ and all coordinate sets~$\mathcal E,\mathcal E'$ in~$\Lambda'$ of equal size at most~$m_{\rm cells}m_{\rm rows}$, wherever~\eqref{e.M8.interpolation} is defined and~$\max_{i\in\mathcal E'}\lvert w_i\rvert\le c_{\rm cut}^{-1}$,
\begin{equation}
\label{e.M8.jacobian}
\lvert\det G'_{\mathcal E\mathcal E'}\rvert\prod_{b\in\mathcal E}\lvert w_b\rvert\le e^{C_D\Theta}\prod_{i\in\mathcal E'}\max(c_{\rm cut},\lvert w_i\rvert)\,.
\end{equation}
\end{lemma}
\begin{proof}
Condition on the rows and all entries except~$u_b$ for~$b\in\mathcal E$, and write~$m=\lvert\mathcal E\rvert\ge1$. By~\eqref{e.M8.derivative} the left side is the absolute determinant of the array of derivatives in these real variables. By multilinearity in the outputs, one of the~$2^m$ choices of real or imaginary part for each~$w_i$ gives a real Jacobian of absolute value at least~$2^{-m}$ times this determinant.

\smallskip

We bound the multiplicity at regular points of each projected map. In these variables the entries of~$\Phi',w'$ have polynomial numerators and a common denominator of degrees at most~$m$, by the adjugate formula. Writing~$w_i$ as a Schur determinant divided by the pivot determinant shows that its numerator and denominator have degrees at most~$(p+1)m$. For a prescribed real output, multiply the equations by the squared moduli of the denominators. Their degrees are less than~$m'\coloneqq2(p+1)m+1$, and regular solutions on the domain stay regular.

\smallskip

There are at most~$(m')^m$ such solutions. Indeed, take a finite collection of distinct regular solutions and add to each equation a small nonzero multiple of~$u_b^{m'}$, using a different variable for each equation. By the inverse function theorem these solutions persist at distinct nearby points. In the complex polynomial algebra modulo the perturbed equations, every monomial divisible by~$u_b^{m'}$ reduces to terms of lower degree. Thus the quotient has dimension at most~$(m')^m$. Evaluation on the distinct points is onto by polynomial interpolation, proving the bound for every finite collection.

\smallskip

Group~$\max(c_{\rm cut},\lvert w_i\rvert)$ in dyadic intervals~$[d_i,2d_i]$. On failure of~\eqref{e.M8.jacobian} the selected projection has Jacobian larger in modulus than~$2^{-m}e^{C_D\Theta}\prod_i d_i$ and image in a box of volume at most~$4^m\prod_i d_i$. Change variables on the regular part, using the multiplicity bound and the density bound~$(C\sqrt M)^m$ from~\ref{a.H}. Equivalently, cover that part by countably many open sets of injectivity and partition into disjoint measurable pieces. The probability for one choice is at most
\begin{equation*}
(C\sqrt M\,m')^m e^{-C_D\Theta}\,.
\end{equation*}
There are~$O(1+\Theta)$ intervals per coordinate. The logarithm of the total factor from the density, multiplicity, projections, intervals, sets and lists is~$O((m_{\rm cells}m_{\rm rows}+p)\log\Theta)=o(\Theta)$. Increasing~$C_D$ proves the lemma uniformly in the rows.
\end{proof}

\subsection{The count in the corner cube}
\label{ss.M8.corner}

For a site~$x$, write~$w_x$ for the row of its~$M$ components. A pivot site is one containing a pivot coordinate. Fix
\begin{equation*}
c_{\rm many}\coloneqq\min\Bigl(\frac1{16},\frac{c_{\rm tr}^2}{32C_{\rm tr}}\Bigr)\,,\qquad 0<c_{\rm dens}<\frac18 c_{\rm many}\,.
\end{equation*}
For each cell~$Q$ let~$u(Q)$ be the~$\lceil2c_{\rm dens}k^3\rceil$-th largest value of
\begin{equation*}
u_x\coloneqq\log\max(c_{\rm cut},\lVert w_x\rVert)
\end{equation*}
over the sites in~$Q$ which are not pivot sites. There are at most~$p=o(k^3)$ excluded sites. Thus at least~$c_{\rm dens}k^3$ of the remaining sites have values at least~$u(Q)$, and at least as many have values at most~$u(Q)$.

\begin{lemma}
\label{l.M8.transport}
For the fixed auxiliary rows, outside probability~$3e^{-(D+5)\Theta}$, the following holds for all the lists in Lemma~\ref{l.M8.jacobian}. Suppose~$\lVert w_x\rVert\le c_{\rm cut}^{-1}$ throughout~$\Lambda'$ and, away from pivot sites,
\begin{equation}
\label{e.M8.balance}
\min_{1\le o\le M}\lvert w_{x,o}\rvert\ge\Theta^{-20}\lVert w_x\rVert\,.
\end{equation}
If at least~$c_{\rm many}\lvert\Lambda'\rvert$ sites away from pivot sites have~$u_x\ge-10\log\Theta$, then
\begin{equation*}
\max_{x\in\Lambda'_0}u_x\ge-10\log\Theta-C_D\Theta^{0.95}\,.
\end{equation*}
\end{lemma}
\begin{proof}
We first bound the sum of the decreases of the cell quantiles for a collection of separated good pairs. We then find many parallel sequences of such pairs ending in~$\Lambda'_0$.

\smallskip

\emph{Step 1.} For~$m_{\rm cells}$ good ordered pairs~$(Q_j,Q'_j)$ separated as in Lemma~\ref{l.M8.minors}, we show that
\begin{equation}
\label{e.M8.drop}
m_{\rm rows}\sum_j\bigl(u(Q_j)-u(Q'_j)\bigr)_+\le C_D\bigl((1+p)\Theta+m_{\rm cells}\Theta^{0.28}+m_{\rm cells}m_{\rm rows}\log\Theta\bigr)\,.
\end{equation}
Take just the~$m$ pairs with a positive difference. If~$m\ge1$, use the sites at or above the quantile of~$Q_j$ and at or below that of~$Q'_j$, excluding pivot sites. Lemma~\ref{l.M8.minors} gives a minor of order~$m m_{\rm rows}$ on these subsets. The matrix in~\eqref{e.M8.interpolation} differs from~$G$ by rank at most~$p$. Thus the~$i$-th singular value of the corresponding submatrix of~$G'$ is at least the~$(i+p)$-th of the submatrix of~$G$, by the variational principle on the kernel of the difference. Since~$\lVert G\rVert\le e^{C_\eta\Theta}$, the exterior power of order~$m m_{\rm rows}-p>0$ has norm at least
\begin{equation*}
e^{-C_\eta p\Theta}\lvert\det G_{\mathcal E\mathcal E'}\rvert\,.
\end{equation*}
One of its entries is at least this large in modulus divided by~$\binom{m m_{\rm rows}}p$. This gives a minor of~$G'$ obtained by deleting~$p$ rows and~$p$ columns, with a further logarithmic loss at most~$Cm m_{\rm rows}$.

\smallskip

For each retained departure coordinate in~$Q_j$, its log modulus is at least~$u(Q_j)-20\log\Theta$ by~\eqref{e.M8.balance}, since~$u(Q_j)>u(Q'_j)\ge\log c_{\rm cut}$. For each arrival coordinate the logarithm with the cutoff in~\eqref{e.M8.jacobian} is at most~$u(Q'_j)$. Deleting the coordinates changes the sum of the corresponding quantile differences by at most~$2C_{\rm cut}p\Theta$. Taking logarithms in~\eqref{e.M8.jacobian} for the minor just selected and using~\eqref{e.M8.minors} proves~\eqref{e.M8.drop}.

\smallskip

\emph{Step 2.} Each event~\eqref{e.M8.local} depends only on the Gaussian entries with both ends in~$\Omega^+$. For a family of disjoint enlarged sets the events are independent given~$\mathbf c$, irrespective of the auxiliary cubes used in Lemma~\ref{l.M9.cells}. There are at most~$C\Theta^{2.4}$ ordered adjacent pairs. The probability that~$\lceil\Theta\rceil$ pairs with disjoint enlarged sets all fail is therefore at most
\begin{equation*}
(C\Theta^{2.4}\Theta^{-10})^{\lceil\Theta\rceil}\le e^{-(D+5)\Theta}\,.
\end{equation*}
Off this exception a maximal disjoint family of failing pairs has fewer than~$\lceil\Theta\rceil$ members and meets every failing pair. Each enlarged set meets at most~$C(1+k^{0.02})^3\le C\Theta^{0.015}$ others. Thus there are at most~$\Theta^{1.02}$ failing pairs altogether.

\smallskip

\emph{Step 3.} By the choice of~$c_{\rm dens}$ a positive fraction of cells have~$u(Q)\ge-10\log\Theta$. Partition into subcubes of the size of~$\Lambda'_0$, discarding incomplete strips of relative volume~$O(\Theta^{-0.15})$. Some subcube contains a positive fraction of such cells. Translate it to~$\Lambda'_0$ one cell at a time, in coordinate order, using at most~$C\Theta^{0.80}$ steps. At each step the translation is injective, so by Step~2 the total number of starting cells meeting a failing pair along their path is at most~$C\Theta^{1.82}$. This is~$o(\Theta^{1.95})$, while the number of cells of the subcube is comparable to~$\Theta^{1.95}$. Among the remaining cells above the indicated threshold choose~$m_{\rm cells}$ greedily at mutual distance at least~$10\lceil k^{1.02}\rceil$ in lattice sites. Each choice excludes at most~$C\Theta^{0.015}$ cells. At every step the enlarged sets of the chosen pairs are separated by at least two.

\smallskip

Apply~\eqref{e.M8.drop} at each step. The total decrease of the mean of the chosen quantiles is at most
\begin{equation*}
C_D\Theta^{0.80}\Bigl(\frac{(1+p)\Theta}{m_{\rm cells}m_{\rm rows}}+\frac{\Theta^{0.28}}{m_{\rm rows}}+\log\Theta\Bigr)\le C_D\Theta^{0.95}\,.
\end{equation*}
One cell at the end has quantile at least the resulting mean. All choices of cells and subsets are allowed on the simultaneous events of the two preceding lemmas and Step~2.
\end{proof}

\begin{lemma}
\label{l.M8.corner}
Under the assumptions of Proposition~\ref{p.count}, for every prescribed integer~$1\le m\le\Theta^{0.003}$, outside probability~$e^{-D\Theta}$,~\eqref{e.M8.start} implies
\begin{equation}
\label{e.M8.corner}
\lambda_m\bigl([\Im G]_{\Lambda'_0\Lambda'_0}\bigr)\ge e^{-\Theta^{0.98}}\,.
\end{equation}
\end{lemma}
\begin{proof}
\emph{Step 1.} Suppose~\eqref{e.M8.start} holds and~\eqref{e.M8.corner} fails. With~$p=m-1$ choose~$\mathcal E_0$ by maximizing the modulus of a minor of order~$p$ of the isometry of the first~$p$ right singular vectors of~$\Phi_{\cdot\Lambda'_0}$. Let~$P'$ be the orthogonal projection onto the span of the corresponding columns of~$\Phi$, which are independent since~$G$ is invertible. We have
\begin{equation}
\label{e.M8.residual}
\max_{i\in\Lambda'_0}\lVert(\Id-P')\Phi_{\cdot i}\rVert\le(1+p)e^{-\Theta^{0.98}/2}\,,
\end{equation}
where the maximum is over orbital coordinates. Indeed, as in Lemma~\ref{l.M8.minors}, each row of the isometry is a linear combination of the selected rows with coefficients bounded by one in modulus. Subtracting the combination with conjugate coefficients from the corresponding coordinate vector gives a vector of norm at most~$1+p$ orthogonal to the first~$p$ right singular vectors. Its image has norm at most~$1+p$ times the~$m$-th singular value, and projection gives at most this error. For~$p=0$ take~$P'=0$.

\smallskip

Apply Lemma~\ref{l.G.clipping} to~\eqref{e.M8.start}, removing the term~$K'\Phi_{\cdot\Lambda'}^*P'\Phi_{\cdot\Lambda'}$. The loss in trace is at most~$\sqrt{p C_{\rm tr}}M\lvert\Lambda'\rvert\Theta^{-\nf14}$. The remaining matrix is bounded above both by~$Y$ and by~$K'\Phi_{\cdot\Lambda'}^*(\Id-P')\Phi_{\cdot\Lambda'}+\eta'\Id$, and has trace at least~$\frac34c_{\rm tr}M\lvert\Lambda'\rvert$. The sites where its diagonal block has trace at least~$c_{\rm tr}M/4$ carry at least~$\frac12c_{\rm tr}M\lvert\Lambda'\rvert$ of this trace. By Cauchy--Schwarz and the site bound in~\eqref{e.M8.start} there are at least~$c_{\rm tr}^2\lvert\Lambda'\rvert/(4C_{\rm tr})$ such sites. Subtracting~$\eta'M$ and excluding pivot sites gives at least~$2c_{\rm many}\lvert\Lambda'\rvert$ sites at which
\begin{equation}
\label{e.M8.density}
\lVert(\Id-P')\Phi_{\cdot x}\rVert_{\rm HS}^2\ge c_{\rm tr}M/(5K')\,.
\end{equation}

\emph{Step 2.} Fix a deterministic list~$\mathcal E_0$ and a matrix satisfying~\eqref{e.M8.start} and~\eqref{e.M8.residual} for this list. These conditions are closed in~$H^\Lambda_1$, since~$P'$ is continuous and~$K'$,~$\eta'$ and~$Y\preceq(\Theta\eta^{-1}+c_{\rm tr})\Id$ range over compact sets. Take the auxiliary rows in~\eqref{e.M8.interpolation} independent standard complex Gaussian, with variance one per coordinate. Their restrictions to an orthonormal basis of the range of~$P'$ give a standard complex Gaussian matrix~$Z_{\rm g}$ of size~$p\times p$ and an independent standard complex Gaussian row~$b$. The coordinate matrix of the pivot columns cancels, so that
\begin{equation*}
w'_{\mathcal E_0}(\Phi'_{\cdot\mathcal E_0})^{-1}=bZ_{\rm g}^{-1}\,.
\end{equation*}
Conditionally on the other rows, the distance of each row of~$Z_{\rm g}$ to their span is the modulus of a standard complex Gaussian. With probability at least~$1-p\Theta^{-4}$ all distances are at least~$\Theta^{-2}$. The norms of the columns of~$Z_{\rm g}^{-1}$ are the reciprocal distances, whence~$\lVert Z_{\rm g}^{-1}\rVert\le\sqrt p\,\Theta^2$. Since~$\E\lVert b\rVert^2=p$, the coefficient has norm at most~$\Theta^{10}$ with probability~$1-o(1)$. For~$p=0$ this coefficient is zero.

\smallskip

The linear combination of auxiliary rows defining~$w$ annihilates the range of~$P'$. Given their restrictions to this range, their orthogonal components are still independent standard complex Gaussian rows. Thus each~$w_i$ is centered complex Gaussian of variance
\begin{equation*}
(1+\lVert bZ_{\rm g}^{-1}\rVert^2)\lVert(\Id-P')\Phi_{\cdot i}\rVert^2\,.
\end{equation*}
On the coefficient bound, sum these variances over the coordinates of~$\Lambda'$ and of~$\Lambda'_0$, using, respectively,~$\lVert\Phi\rVert\le\eta^{-\nf12}$ and~\eqref{e.M8.residual}. Since~$M\lvert\Lambda'\rvert\le\Theta^{3.2}$, Markov's inequality gives, with probability~$1-o(1)$,
\begin{equation*}
\max_{x\in\Lambda'}\lVert w_x\rVert\le c_{\rm cut}^{-1}\,,\qquad \max_{x\in\Lambda'_0}\lVert w_x\rVert\le e^{-0.4\Theta^{0.98}}\,.
\end{equation*}
At each site of~\eqref{e.M8.density} some component has variance at least~$c_{\rm tr}/(5K')$. The probability that its modulus is below~$\Theta^{-10}$ is at most~$5K'\Theta^{-20}/c_{\rm tr}$. By Markov's inequality for the number of such sites, at least~$c_{\rm many}\lvert\Lambda'\rvert$ sites away from pivot sites have~$u_x\ge-10\log\Theta$ with probability~$1-o(1)$. We have used no independence between sites.

\smallskip

\emph{Step 3.} Let~$V_{\rm rot}$ act by independent Haar unitary matrices at sites without a pivot and by the identity at pivot sites. Conjugate~$H^\Lambda_1$ by~$V_{\rm rot}$ and multiply each auxiliary row on the right by~$V_{\rm rot}^*$. For our fixed list this preserves the joint law by~\ref{a.H}. Since the pivot columns are unchanged by right multiplication,~\eqref{e.M8.interpolation} gives the new row~$wV_{\rm rot}^*$. Its site norms are unchanged. At a site without a pivot and with~$w_x\ne0$, its direction is uniform on the complex unit sphere. By normalizing independent complex Gaussians, the probability that a given component of this direction has modulus below~$\Theta^{-20}$ is~$1-(1-\Theta^{-40})^{M-1}\le M\Theta^{-40}$. A union bound gives~\eqref{e.M8.balance} with probability~$1-o(1)$.

\smallskip

Consequently, for each matrix of Step~2, with probability at least~$\frac12$ in the rows and rotations the transformed sample satisfies the hypotheses on the row in Lemma~\ref{l.M8.transport}, but
\begin{equation*}
\max_{x\in\Lambda'_0}u_x\le-0.4\Theta^{0.98}<-10\log\Theta-C_D\Theta^{0.95}\,.
\end{equation*}
Integrating and using invariance, the probability of~\eqref{e.M8.start} and~\eqref{e.M8.residual} for the fixed list is at most~$6e^{-(D+5)\Theta}$. We may now sum over the at most~$(M\lvert\Lambda'_0\rvert)^p=\exp(o(\Theta))$ lists of Step~1.
\end{proof}

\subsection{The count at the prescribed sites}
\label{ss.M8.sites}

\begin{proof}[Proof of Proposition~\ref{p.count}]
Set
\begin{equation*}
m_*\coloneqq(k_*+1)M\,,\qquad m\coloneqq100(k_*+1)^4 M\,,\qquad m'\coloneqq\lfloor m/2\rfloor\,,
\end{equation*}
so that~$m\le\Theta^{0.003}$ for large~$\Theta$. Choose~$c_{\rm det}>0$ depending only on~$k_*,\nu_*$ so small that~$(10(k_*+1)+5)c_{\rm det}<\nu_*$. We first find a region on which the imaginary part of the inverse of the compressed resolvent, with sign reversed, has many large eigenvalues. The advantage of passing to this matrix is that it is fixed by the entries exterior to the region and the crossing bonds.

\smallskip

\emph{Step 1.} Apply Lemma~\ref{l.M8.corner} with~$D+1$. On~\eqref{e.M8.start}, outside the exception of this lemma, there is a set~$\mathcal E$ of~$m$ coordinates in~$\Lambda'_0$ with
\begin{equation}
\label{e.M8.large}
\det[\Im G]_{\mathcal E\mathcal E}\ge\binom{M\lvert\Lambda'_0\rvert}{m}^{-1}e^{-m\Theta^{0.98}}\,.
\end{equation}
Indeed, the sum of these principal minors is the elementary symmetric polynomial of degree~$m$ of the eigenvalues in~\eqref{e.M8.corner} and dominates the product of the first~$m$.

\smallskip

For every deterministic candidate~$\mathcal E$, join the corner to each of its sites by a lattice path changing one coordinate at a time in a fixed order. At each vertex put a cube of side length~$w_0$ with this vertex as its first corner in the inward directions, translating back just enough in each direction to keep the cube in~$\Lambda'_0$. The union~$\Omega_*$ contains the initial cube and consecutive cubes overlap on a cube of side length at least~$w_0-1$. There are at most~$\exp(Cm\log\Theta)$ candidate unions, each satisfying
\begin{equation}
\label{e.M8.volume}
m\le M\lvert\Omega_*\rvert\le C M m\Theta^{0.90}=o(M\Theta)\,.
\end{equation}

On each union use the graph of orbital coordinates, joining every two distinct coordinates at the same or at neighboring sites. All these entries are Gaussian of positive variance by~\ref{a.C3} and~\ref{a.H}. To join the~$m_*$ coordinates of~$\mathcal A$ by vertex-disjoint paths to any set of~$m'$ target coordinates, consider a deletion of fewer than~$m_*$ coordinates. At most~$k_*$ whole sites are removed. On each axis mark the coordinate values of these sites. In each cube the slices at unmarked values have surviving orbitals at every site and are connected to one another through transverse unmarked slices. Each overlap contains such slices. Thus all surviving orbitals on these slices belong to a single connected component, and at most~$k_*^3$ sites, those with all values marked, lie outside the slices.

\smallskip

Each coordinate at a prescribed site starts a chain of the same orbital along its~$k_*+1$ consecutive sites. These~$m_*$ chains are disjoint. At least one survives intact, and it meets an unmarked slice since it uses~$k_*+1$ distinct values along its axis. As~$m'>M k_*^3+m_*$, at least one target survives on the connected slices. This proves the deletion condition of Proposition~\ref{p.paths} for the whole target set, giving~$m_*$ paths to distinct targets. A common vertex may give a path of length zero.

\smallskip

\emph{Step 2.} For each candidate union let~$Y_0\coloneqq G_{\Omega_*\Omega_*}$ and~$\Gamma\coloneqq-\Im(Y_0^{-1})$. Both~$\Im Y_0$ and~$\Gamma$ are positive definite, since~$\Im G=\eta G^*G$ and~$\Im Y_0=Y_0^*\Gamma Y_0$. With~$\varsigma$ of Section~\ref{s.M5}, the Gaussian estimate in~\eqref{e.M5.moments} gives
\begin{equation*}
\E\bigl[\varsigma(Y_0)^{\nf18}+\varsigma(Y_0^{-1})^{\nf18}\bigr]\le2\exp(CM\lvert\Omega_*\rvert)\,.
\end{equation*}
Thus, for sufficiently large~$M$, outside probability~$e^{-2D\Theta}$, both products are at most~$e^{c_{\rm det}M\Theta}$ on every candidate. Indeed, the logarithm of the union bound is at most~$Cm\log\Theta+CMm\Theta^{0.90}-c_{\rm det}M\Theta/8$ by~\eqref{e.M8.volume}.

\smallskip

Proposition~\ref{p.products} applied to~$Y_0$ and~$-Y_0^{-1}$ bounds~$\varsigma(\Im Y_0)$ and~$\varsigma(\Gamma)$ by the respective products. On the union selected by~\eqref{e.M8.large}, interlacing and~\eqref{e.products} give
\begin{equation*}
\det[\Im G]_{\mathcal E\mathcal E}\le\prod_{j\le m}\lambda_j(\Im Y_0)\le\varsigma(Y_0)^2\prod_{j\le m}\lambda_j(\Gamma)\,.
\end{equation*}
If~$\lambda_{m'}(\Gamma)\le e^{-10c_{\rm det}\Theta}$, the right side is at most~$\exp(3c_{\rm det}M\Theta-10c_{\rm det}(m-m')\Theta)$, contradicting~\eqref{e.M8.large} for large~$\Theta$. Hence
\begin{equation}
\label{e.M8.gamma}
\lambda_{m'}(\Gamma)> e^{-10c_{\rm det}\Theta}\,.
\end{equation}

\emph{Step 3.} Return to a deterministic candidate union and condition only on its exterior and the crossing bonds. Apply Proposition~\ref{p.M5.prescribed} with~$\Omega=\Omega_*$,~$k=m_*$,~$q=m'$ and~$\mathcal I$ the coordinates of~$\mathcal A$. By Step~1 the paths required there exist for every set~$\mathcal J_0$ of~$m'$ coordinates. Let~$\mathcal P_{\rm det}$ be the resulting polynomial~\eqref{e.M5.complement}. With~$\varepsilon=e^{-c_{\rm det}M\Theta}$, the first estimate in~\eqref{e.M5.prescribed} gives~$\lvert\mathcal P_{\rm det}\rvert\ge e^{-c_{\rm det}M\Theta}$ for every candidate outside probability~$e^{-2D\Theta}$, by the same union bound as in Step~2. In particular we have imposed no count when applying the conditional estimate.

\smallskip

\emph{Step 4.} On the selected union the second estimate in~\eqref{e.M5.prescribed} and~\eqref{e.M8.gamma} give
\begin{equation*}
\det[\Im G]_{\mathcal A\mathcal A}\ge\lambda_{m'}(\Gamma)^{m_*}\frac{\lvert\mathcal P_{\rm det}\rvert^2}{\varsigma(Y_0^{-1})^2}\ge\exp(-10c_{\rm det}\Theta m_*-4c_{\rm det}M\Theta)\,.
\end{equation*}
If~\eqref{e.count} fails, at least~$M$ eigenvalues of the compression are below~$e^{-\nu_*\Theta}$. By interlacing the product of those above one is at most~$\varsigma(\Im Y_0)\le e^{c_{\rm det}M\Theta}$. This contradicts the preceding lower bound by the choice of~$c_{\rm det}$. The total probability of the three exceptional events is at most~$e^{-(D+1)\Theta}+2e^{-2D\Theta}\le e^{-D\Theta}$ for sufficiently large~$\Theta$.
\end{proof}
\section{The length induction}
\label{s.M9}

Fix the number~$M$ of orbitals sufficiently large. We prove Theorem~\ref{t.induction}, with the lengths~$J_j$ and times~$s_J$ of Section~\ref{ss.setting}.
The difficulty is to keep the error small through arbitrarily many changes of length while keeping~$M$ fixed. At a real energy, Proposition~\ref{p.M1.nonincrease} carries the error in a relative norm with coefficient one. We have to retain this coefficient when passing from estimates on subcubes to an estimate on the whole cube. For the symmetric part we do this by testing with functions whose slopes alternate in sign. For the antisymmetric part we use the invariance of the Gaussian law under complex conjugation.

Throughout the section we fix the conductances subject to~\ref{a.C3} in dimension three and take probabilities conditionally on them, with the law in~\ref{a.H}. A prescribed choice is deterministic given the conductances. With~$c_*$ the lower bound in~\ref{a.C3}, the constants~$C$ and~$c>0$ may change from line to line and depend on the bulk interval,~$c_*$ and the fixed parameters below, uniformly in the level, the conductances and~$M$ above the threshold. Distances between sites and radii of boxes are in the maximum norm. We intersect boxes with the cube at its faces.

\subsection{The estimates at a given length}
\label{ss.M9.estimates}

On a cube~$\Lambda$ of side~$n$ we use the shifted resolvent, the forms~\eqref{e.forms} with~$\tau=1-s$, the norms and the relative error of Section~\ref{ss.setting}. We suppress the cube, time and spectral parameters when they are fixed. At a real energy~$E$,~$\Delta$,~$v$ and~$v_*$ are~$0$,~$\Im g$ and~$v_*(E)$, respectively. On each cell the norm of the diagonal factor times~$\mathcal Q$ in~$\T$ is the root mean square of its diagonal entries. At a positive imaginary part we use~$\mathcal U$ only for the conjugate pair in comparing two cubes.

The row and column sums of~$Y$ must vanish for~$\lVert Y\rVert_\Phi$ to be finite if constants belong to the kernel of~$\Phi$. Let~$\Phi\coloneqq\mathcal E_\tau=(\Id-S)((1+\tau)\Id-S)^{-1}$, the matrix of~$\lVert\cdot\rVert_\tau$. By Lemma~\ref{l.M1.variational},~$\mathcal U$ is the minimum in~\eqref{e.M1.minimum}. For a real symmetric positive definite~$\mathcal P$ we also write~$\mathcal U$ for the minimum in~\eqref{e.M1.general.minimum} with~$\Psi=\mathcal P$. Replacing~$\T$ by~$\Id$ gives~$\Phi$. Thus the two forms differ relatively by at most~$C\lVert\T-\Id\rVert$ when this norm is small, by~\eqref{e.M1.comparable}.

All estimates are taken in a fixed larger bulk interval.
For an input~$H'$ at~$s_J$, with~$G=G_{s_J}$ formed with~$H'$, the crude bounds of~(G1), with the profile~$p_J$ of order~$q_0$ and all sites~$x,y\in\Lambda$, are
\begin{equation}
\label{e.R1bounds}
\lVert H'\rVert\le J^{\nu_0/2}\,,\qquad J^{-\nu_0/2}\Id\preceq\Im G_{xx}\preceq J^{\nu_0/2}\Id\,,\qquad \lVert G_{xy}\rVert\le J^{\nu_0/2}p_J(x,y)\,.
\end{equation}
The two absolute block sums beyond a distance are the largest row sum and the largest column sum of block norms restricted to pairs farther apart than this distance. Let~$N$ run over a fixed finite list of precisions chosen before the further orders in Proposition~\ref{p.longprofile}.

For continuation of two distinct upper parameters~$z_1,z_2$ of the list~$Z$ of a datum, including their same-sign pair, we require in addition~$\lvert(z_1-\bar z_2)/(2\ii)\rvert\le J^{0.005}\eta$.

For the spectral count, fix~$k_*\in\N$,~$k_*\ge1$, and~$\nu_*,c_{\rm rad},D_1>0$. Choose~$C_{\rm cnt}>10(1+D_1)$ and~$c_{\rm box}>0$ with~$3c_{\rm box}C_{\rm cnt}<c_{\rm rad}$. Let~$\Theta\coloneqq C_{\rm cnt}\log J$. For a prescribed cube of side in~$[J^{80},3J^{100}]$, site~$x_0$ and~$E\in I_j$, let
\begin{equation}
\label{e.M9.scalar}
z_*\coloneqq E+\ii J^{-10}+J^{-2}\msc(E+\ii J^{-10})\,,\qquad G^0\coloneqq(H^\Lambda_{s_J}-z_*)^{-1}\,.
\end{equation}
We first need the count with~$k_*=3$ to obtain bounds on the inverse at every site. Later we use it with other fixed values of~$k_*$.

\begin{proposition}[Count at every positive level]
\label{p.levelcount}
For admissible parameters and the prescribed data above, for all sufficiently large~$M$ and every~$j\ge1$, outside probability~$J^{-D_1}$ some set of at most~$N_*$ sites within distance~$\lfloor c_{\rm rad}\log J/\log(eM)\rfloor$ of~$x_0$ has at least~$k_*M$ eigenvalues of the compression of~$\Im G^0$ at least~$J^{-\nu_*}$. The integer~$N_*$ depends only on~$k_*$, the lower trace constant in~\eqref{e.box} and the diagonal bound in Proposition~\ref{p.box}. If~$M\le\Theta^{10^{-25}}$, one may prescribe the sites at inward steps~$0,\ldots,k_*$ from~$x_0$ along the second coordinate axis of the observation cube.
\end{proposition}

\begin{lemma}[End-norm bound]
\label{c.endnorm}
Let~$z$ be an upper parameter or a real energy on a cube of side~$n$ at time~$s$, with the shifted resolvent on its positive branch, and let~$v=\Im g$ and~$Y=\tau X_s^{++}(z,z)S$. If~$\lVert Y\rVert\le\nf12$, then
\begin{equation*}
\bigl\lVert(\Id-Y)^{-1}\bigr\rVert_{\infty\to\infty}\le1+\lceil3\log_2(n+1)\rceil\frac{\max v}{\min v}\,.
\end{equation*}
If~$M$ is sufficiently large and~$\mathsf{Good}_J(H';\mathfrak d;\mathsf a,\mathsf e)$ holds for a datum~$\mathfrak d=(\Lambda,E,\mathcal G,Z)$, then~$\lVert(\Id-\tau X^{++}_{s_J}S)^{-1}\rVert_{\infty\to\infty}<J^{0.001}$ at~$E$ and at every parameter of~$Z$.
\end{lemma}

\begin{proof}
The first assertion is~\eqref{e.M1.end.norms} of Lemma~\ref{l.M1.inverse}, since~$n^3+1\le(n+1)^3$. The same-sign reference is bounded in the bulk, by the spectral theorem since~$0\preceq S\preceq\Id$ by~$S_{xx}\ge1/2$ and the square of the boundary value of~$\msc$ stays away from~$[0,1]$. Hence~$\lVert Y\rVert\le1/2$ by~(G1) at~$E$ and by~(G5) at the parameters of~$Z$, and at all these parameters~$\max v/\min v\le J^{3\nu_0/2}$ by the crude bounds. The second assertion follows since~$J^{3\nu_0/2}\log(n+1)\le CB^3J^{3\nu_0/2}\log J$.
\end{proof}

\subsection{Choice of parameters}
\label{ss.M9.parameters}

Here are the admissible choices, in order. Fix the bulk intervals,~$c_*$ and a cutoff above the bulk bounds for~$v_*$ and~$1/v_*$ first. Take~$\nu_0$ small enough for Section~\ref{s.M3}. Fix~$b,b_3$ as in~\eqref{e.M9.parameters}. For the diagonal bounds use Proposition~\ref{p.short} at a separate fixed order through the three lengths~$2M^b$,~$M^{100b/\nu_0+1}$ and~$M^{bb_3+1}$, with~\eqref{e.M6.diagonal} at the prescribed starting times. Choose~$C_{\rm emp}$ above this cutoff and at least one above the resulting bounds for the diagonal blocks and the reciprocals of their least imaginary eigenvalues.
In the tests for the continuation of Definition~\ref{d.sequences}, choose~$C_{\rm w}$ sufficiently large for Definition~\ref{d.empirical}, then the base order~$q_*$ sufficiently large for Proposition~\ref{p.persist} and the orders~$m\ge q_*$ needed in Proposition~\ref{p.columns}. Take the denominator constant~$C_{\rm d}$ large after these orders and the empirical tolerance~$c_{\rm w}\le C_{\rm d}^{-4}$. For an initial estimate with error~$\mu$, apply Jensen's inequality to~$S$ on a box enlarged by one layer. The inverse moment is at most~$C(C_{\rm emp}+1)^{1000}$ by Definition~\ref{d.initial}(ii), and the root mean square excess over any larger threshold is at most~$C\mu$ by the same item. Thus we can take~$C_{\rm w}$ first and the initial error threshold sufficiently small after~$c_{\rm w}$, as in Proposition~\ref{p.propagation}. With~$q_{\rm mid}$ the profile order for removing a correction, the numerical restrictions are
\begin{equation}
\label{e.M9.parameters}
\left\{
\begin{aligned}
&0<\nu_0\le10^{-16}\,,\quad b>10^3/\nu_0\,,\quad b_3>26000\cdot10^{16}\,,\\
&q_0>10^{13}(1+\max\{q_*,m\})\,,\quad B_0=10^6(q_0+201)\,,\quad B_s=4B_0+100\,,\\
&b_0>100b\,,\quad b_4>10^7B_s\,,\quad b_5>100b_4\,,\quad b_1=b_0b_5\,,\\
&q_{\rm mid}\ge4(q_0+210)\,,\quad 0<\gamma_1<10^{-6}\nu_0\,,\quad \gamma=\gamma_1/10^5\,,\\
&B>\max\{300\cdot10^9 b_1b_3,1000b_3,1000b_5,100(B_s+100)(q_{\rm mid}+100)/\gamma\}\,,\\
&b_2=2Bb_1\,,\quad \gamma_3=\tfrac1{10}\min\{\gamma_2,1/(10B),0.1\}\,,\quad 0<\gamma_4<\min\{\gamma_3/100,10^{-6}/201\}\,.
\end{aligned}
\right.
\end{equation}
Here~$\gamma_2>0$ is the exponent of Lemmas~\ref{l.M9.energy} and~\ref{l.M9.smoothing}. The large ratio makes the size of the support of a correction at the preceding length~$J_-=J^{1/B}$ negligible even after taking the powers required by the profile of order~$q_{\rm mid}$. In particular, for all large~$M$,
\begin{equation}
\label{e.M9.separation}
(2J_-)^{100(B_s+100)(q_{\rm mid}+100)}<J^\gamma\,.
\end{equation}

For Proposition~\ref{p.box} at~$b_1,b_2$ use the tests with jumps of Definition~\ref{d.sequences} with its own exponent~$10^{-16}$ in~$R$ and~$C_{\rm w}=1$. Take the error threshold~$\mu$ for the comparison in Section~\ref{s.M8} at most~$1/16$ and small enough for its stability and absorption estimates, and then its initial tolerance~$\mu_0$ for Lemma~\ref{l.M9.start}. With~$\ell_{\rm in}$ as in~\eqref{e.M8.lengths}, take~$D_*$ so large that~$\Theta,\ell^2,\lceil\ell^{100}\rceil^3,M^2\le\ell_{\rm in}^{D_*}$ in both cases. This is possible since~$\Theta\le M^{10^{25}}$ in the second case. Choose the Schatten order~$q_{\rm pol}\ge2\cdot10^5D_*$ large enough for that sequence, then its least displacement order large enough also that its product with~$10^{-8}$ exceeds~$10^{10}D_*$. Include the corresponding initial profile order and~$30000$ in the orders to be obtained from Proposition~\ref{p.longprofile}. After fixing the powers in the conclusions and their desired confidence, fix the list and mesh sizes, the tail precisions including the extra precisions in Lemma~\ref{l.M9.locality}, and then the further orders in Proposition~\ref{p.longprofile}. For an output order~$q_1$ this uses a further family of order at least~$\max\{q_*,(q_1+2)/2\}$ with~$C_{\rm fam}$ large after its order.

The tail precision at~$J^{1+\gamma_4/4}$ is at least~$210$, so that~$n^{203-N}\le n^{-7}$ with the displacement weight and absolute sums, and at least the input precision of Lemma~\ref{l.M9.locality}(ii) at precision~$100$. The precisions at~$J^{1+\gamma_4/10}$ and~$J^{1+\gamma_4/5}$ are chosen backward from it by Lemma~\ref{l.M9.change} and Lemma~\ref{l.M2.agreement}.

Let~$c_{100}$ include the mesh losses of Lemma~\ref{l.M9.locality} at precision~$100$ in both cases, increasing the initial precision for finite sums. Choose~$D_0\ge10$ above the threshold of Theorem~\ref{t.induction}, to cover the prescribed lists and Lemma~\ref{l.M9.smoothing} with side exponent~$101$ and output exponent one, with a further unit for intersection with the conjugate event. Take~$D_{\rm raw}>D_0+115+c_{100}$ sufficiently large for Lemma~\ref{l.M9.relative} at output exponent~$D_0+5$. Next choose~$C_{\rm sel},D_1>100(1+D_{\rm raw})B^3+500$ plus the fixed list exponents, and~$C_{\rm cnt}>10(1+D_1)$. For the count in the proof of Theorem~\ref{t.induction} take~$k_*=3$,~$0<\nu_*\le\gamma/500$, then~$N_*$ as in Proposition~\ref{p.levelcount},~$c_{\rm rad}$ sufficiently small for Lemma~\ref{l.M9.directions} and~$3c_{\rm box}C_{\rm cnt}<c_{\rm rad}$. In Proposition~\ref{p.count} take the exponent in~\eqref{e.count} smaller than~$\nu_*/C_{\rm cnt}$ and the probability exponent larger than~$(D_1+1)/C_{\rm cnt}$. Finally choose~$C_{\mathsf a},C_{\mathsf e}$ and then~$M_0$. Further uses of Proposition~\ref{p.levelcount} may take their own count parameters before~$M_0$. The choice of the ratio and the powers in~\eqref{e.M9.parameters} is independent of these confidences. Increasing~$C_{\rm cnt}$ changes the constants in the powers of~$\log J$ used below, leaving their exponents unchanged.

\subsection{Estimates from the earlier levels}
\label{ss.M9.earlier}

Fix~$j\ge1$ and assume Theorem~\ref{t.induction} at every level below~$j$. In this and the next two subsections we prove Proposition~\ref{p.levelcount} under this assumption. For the scalar shift in~\eqref{e.M9.scalar}, write
\begin{equation}
\label{e.M9.normalized}
E_*+\ii\eta_*\coloneqq z_*/\sqrt{s_J}\,,\qquad \lvert E_*-E\rvert\le C_{\rm bulk}J^{-2}\,,\qquad \eta_*\asymp J^{-2}\,.
\end{equation}
We fix~$C_{\rm bulk}$ of Section~\ref{ss.setting} large enough for the bound on~$\lvert E_*-E\rvert$. Thus~$E_*\in I_i$ for every~$i<j$. Dividing~$H^\Lambda_{s_J}$ by~$\sqrt{s_J}$ gives the time-one law and~$G^0$ is~$s_J^{-1/2}$ times the corresponding inverse. We first obtain the two estimates needed at lengths which are powers of~$\Theta$.

\begin{lemma}
\label{l.M9.earlier}
Let~$i<j$,~$J_i^{90}\le n'\le J_i^{B^3}$,~$E'\in I_i$ and~$(n')^{-2}\le\eta\le J_i^{-10}$. For a prescribed~$E'+\ii\eta$ on a cube of side~$n'$, outside probability~$3(n')^{-D_0}$, from~$s_{J_i}$ to time one the conjugate and repeated distances on a fixed grid of level~$i$ and the root mean square of~$g-\msc$ on every product box of sides at least~$2J_i+2$ are~$o_M(1)$. The diagonal imaginary blocks lie between~$J_i^{-1}\Id$ and~$J_i\Id$. At~$h\ge J_i^{40}$ the displacement errors are~$o_M(1)$ and~\eqref{e.longprofile} holds with initial length~$J_i$.
\end{lemma}

\begin{proof}
Use~(G5) for the datum with this cube, the energy~$E'$, the fixed grid and~$Z=\{E'+\ii\eta\}$, and condition at~$s_{J_i}$ in Proposition~\ref{p.propagation}. The initial error tends to zero, which gives the improvement of the displacement errors. Proposition~\ref{p.longprofile} gives the profile and a change of at most~$J_i^{-1/4}$ in each block. The distance controls only the imaginary part of the trace. To estimate the complex trace, use~(G1) and~(G2) for the same datum. By Lemma~\ref{c.endnorm} we can apply Proposition~\ref{p.paramchange} at~$s_{J_i}$ from~$E'+\ii\eta$ to~$E'$. The required root mean square is therefore at most
\begin{equation*}
\mathsf a_i+J_i^{-7}+C J_i^{-10}+J_i^{-1/4}\,.
\end{equation*}
Here we used the bounded derivative of~$\msc$ in the bulk. Add the failure probability of the datum and~$\exp(-J_i^{0.00003})$. Since~$\log n'\le B^3\log J_i$, this gives the stated probability.
\end{proof}

Write~$J_-$ for the starting length in a continuation. It need not be a level. We describe its choice when testing at a length~$\ell\le\Theta$ on a side~$\ell\le n'\le\ell^{B^2/b_3}$. For~$\ell\ge J_0^{b_3}$ take the largest level~$J_-\le\ell^{1/b_3}$. Then
\begin{equation*}
\ell^{1/(b_3 B)}<J_-\le\ell^{1/b_3}\,,\qquad J_-^{90}\le n'\le J_-^{B^3}\,.
\end{equation*}
This is an earlier level since~$J^{1/B}$ exceeds every fixed power of~$\Theta$, uniformly for~$\log J\ge BM^{0.9}$. The imaginary parts up to~$2\ell^{-2}$ and lengths at least~$\ell/2$ satisfy the upper restriction on~$\eta$ and the lower restriction on~$h$ in Lemma~\ref{l.M9.earlier}. For~$\ell<J_0^{b_3}$ we have~$\log(n'+1)\le M^{0.95}$ for large~$M$. If~$\ell\ge M^{bb_3}$, apply Proposition~\ref{p.initial} at~$J_-=L_0=M^b$ on singletons and continue as in the lemma. The trace bound is then pointwise. Otherwise use Propositions~\ref{p.short} and~\ref{p.initial} directly through~$h\le M^{bb_3+1}$, with the fixed diagonal bounds at~$s_\ell$ when~$\eta\le2\ell^{-10}$.

For the direct use of Proposition~\ref{p.short}, the repeated estimate follows by summing the pointwise bound~\eqref{e.M6.additional} of Proposition~\ref{p.initial} in rows and columns.

For a required profile with scale~$b_q h$, an available order~$q_1\ge q$ with scale~$b'h$ introduces the fixed factor~$\max(1,b'/b_q)^{q/2}$ in front of~$J_-^{25}$, by comparison of the two weights. In the direct estimate this prefactor is a constant.

\begin{lemma}
\label{l.M9.start}
If~$M\le\Theta^{10^{-25}}$, the joint initial estimate of Proposition~\ref{p.box} holds at~$E_*$ for every prescribed~$\Theta^{b_1}\le\ell\le\Theta^{b_2}$ and observation cube, with probability at least~$9/10$.
\end{lemma}

\begin{proof}
Let~$L=\Theta^{10^{-9}}$. In the initial estimate of Proposition~\ref{p.box} the profile order is fixed by the tests with jumps, and the distance and trace tolerances can be any sufficiently small fixed constants. On the whole cube of side~$n'=\lceil\ell^{100}\rceil$ take the parameters
\begin{equation*}
\sqrt{1-\ell^{-2}}\,E_*+\ii\,2^k\ell^{-2}\,,\qquad 0\le k\le\min\{a\in\N:2^a\ell^{-2}\ge L^{-10}\}\,.
\end{equation*}
The real parts belong to~$I_{j-1}$ by symmetry. Use the preceding choice at length~$L$, since~$100b_2<10^{-9}B^2/b_3$. At~$s_L$ the effective lengths lie between~$L/2$ and~$L$, and all the imaginary parts lie in~$[(n')^{-2},2L^{-10}]$. One grid works for all these parameters, with sides at most~$L$. On the observation cube the full trace estimate applies since its side exceeds~$2J_-+2$ whenever the continuation is used. Both distances and this trace error are below the prescribed small constant, and the displacement errors are below~$1/4$. The profile prefactor is bounded by a constant in the direct estimate and otherwise by~$C J_-^{25}\le L^{10^{-16}/1000}$ for large~$M$ by~\eqref{e.M9.parameters}. The imaginary block bounds fit between~$L^{-10^{-16}}\Id$ and~$L^{10^{-16}}\Id$. Gaussian nets on the blocks and bounded degree bound the Hamiltonian norm by~$L^{10^{-16}}$ except with probability~$C(n')^3\exp(-cML^{2\cdot10^{-16}})$. Since~$\log n'=O(\log L)$, this and the sum of the exceptions for~$O(1+\log\ell)$ parameters tend to zero. Adjoints require no further events. This proves the joint estimate under the original Gaussian law. The probability~$9/10$ enters the hypothesis of Proposition~\ref{p.box}, so its complement is never added to the exceptional probability~$e^{-2\Theta}$ of that proposition.
\end{proof}

For the second estimate, let~$k=\lfloor\Theta^{1/4}\rfloor$. For two adjacent cells~$Q,Q'$ of side~$k$ in the observation cube of Proposition~\ref{p.count} let~$\Omega$ be their~$\lceil k^{1.02}\rceil$-neighborhood in the physical cube and~$\Omega^+$ its one-layer enlargement. Let~$\partial\Omega$ consist of sites of~$\Omega$ with a neighbor outside~$\Omega$ in that cube. Write~$G_\Omega\coloneqq((H^\Lambda_1)_{\Omega\Omega}-E_*-\ii k^{-2})^{-1}$.

\begin{lemma}
\label{l.M9.cells}
Suppose~$M\le\Theta^{0.001}$. For each prescribed ordered pair and fixed~$\rho_{\rm dens}>0$, outside probability~$\Theta^{-10}$ the following hold for all~$A'\subset Q'$,~$A''\subset Q$ of cardinalities at least~$\rho_{\rm dens}k^3$,
\begin{equation}
\label{e.M9.cells}
\lVert(G_\Omega)_{A''A'}\rVert_{\rm HS}^2\ge cMk^5\,,\qquad
\lVert(G_\Omega)_{Q\cup Q',\partial\Omega}\rVert\,\lVert (H^\Lambda_1)_{\Omega,\Omega^+\setminus\Omega}\rVert\le k^{-40}\,.
\end{equation}
The event depends only on the entries with both ends in~$\Omega^+$.
\end{lemma}

\begin{proof}
Take a cube of side~$\lceil k^{100}\rceil$ centered about the pair, shifting each interval inwards at the physical faces. Every artificial face is at distance at least a quarter of the side from~$\Omega^+$. Complete the walk diagonal there and copy the Gaussian entries in~$\Omega^+$.

Apply the preceding estimates with~$\ell=k$ at time one, since~$\lceil k^{100}\rceil\le k^{B^2/b_3}$. With~$G_{\rm aux}$,~$S_{\rm aux}$ and~$X_{\rm aux}^+$ on this cube, and~$v_*=\Im\msc(E_*+\ii k^{-2})$, for every fixed~$\varepsilon>0$ we obtain
\begin{equation*}
\bigl\lVert X_{\rm aux}^+-((\Id-S_{\rm aux})+k^{-2}v_*^{-1}\Id)^{-1}\bigr\rVert\le\varepsilon k^2\,.
\end{equation*}
Indeed~$\lvert\msc\rvert^{-2}=1+k^{-2}/v_*$. From either cell to~$\partial\Omega$ or its exterior neighbors the block norms of~$G_{\rm aux}$ are at most~$k^{-100}$ by the profile at order~$30000$, since the distance is at least~$k^{1.02}-2$. Both estimates hold outside probability~$O(k^{-100D_0})\le\Theta^{-11}$. By a Gaussian net bound on each of the at most~$6\lvert\Omega^+\rvert$ nonzero blocks of~$(H^\Lambda_1)_{\Omega,\Omega^+\setminus\Omega}$ at threshold~$k/6$, and since each block row and column contains at most six of them,~$\lVert(H^\Lambda_1)_{\Omega,\Omega^+\setminus\Omega}\rVert\le k$ outside probability~$Ck^{3.1}e^{CM-cMk^2}=o(\Theta^{-11})$. The auxiliary matrix has range one and agrees with~$H^\Lambda_1$ on the entries with both ends in~$\Omega^+$, and~$\lvert\Omega^+\rvert\le Ck^{3.06}\le k^{3.1}$. Lemma~\ref{l.G.pairs} with~$\rho=\rho_{\rm dens}$, applied on the auxiliary cube with~$\varepsilon$ equal to the constant~$c$ of that lemma, gives~\eqref{e.M9.cells} with the same~$c$ for all subsets on one event. The inequalities in~\eqref{e.M9.cells} themselves use only the indicated local entries.
\end{proof}

\subsection{A correction supported on few sites}
\label{ss.M9.correction}

An event of probability close to one at a preceding length would give too large an exceptional set after summing over the subcubes of the new length. We use only a lower bound on the probability of the event. With much greater probability the matrix can be made to satisfy the same inequalities, with slightly larger right sides, by subtracting a matrix supported on few sites.

\begin{lemma}
\label{l.M9.selection}
Let~$J_-^{90}\le n$,~$M,\log(n+M)\le J_-^{\nu_0}$ and~$1\ll u\le J_-$, with~$J_-$ sufficiently large. Take the initial estimates of Proposition~\ref{p.propagation} for finitely many prescribed parameters. At a tested real parameter we may include the box estimates of~(G2) and a bound on~$\lVert\mathcal F-\mathcal F^{\mathrm t}\rVert$ after deterministic continuation to a prescribed finite length. Suppose they hold jointly with probability greater than~$1/4$. Relax every bound by at least~$J_-^{-90}$ within the hypotheses of Proposition~\ref{p.propagation}, testing lower bounds by reciprocals. Outside probability~$e^{-4u}$ there is a range-one Hermitian~$V$, measurable in~$H^\Lambda_{s_{J_-}}$, such that~$H^\Lambda_{s_{J_-}}-V$ satisfies the relaxed bounds and, for the set~$\mathcal A$ of sites of the nonzero blocks of~$V$,
\begin{equation}
\label{e.M9.support}
V=P_{\mathcal A}VP_{\mathcal A}\,,\qquad \lvert\mathcal A\rvert\le J_-^{B_s}\,,\qquad \lVert V\rVert\le2J_-\,.
\end{equation}
\end{lemma}

\begin{proof}
Enumerate the rational Hermitian range-one matrices satisfying~\eqref{e.M9.support} and take the first that works. The positive branch is measurable by Proposition~\ref{p.stability}. Write~$H^\Lambda_{s_{J_-}}=L\xi$ with a standard Gaussian vector~$\xi$ and a linear map~$L$ into the Hermitian matrices of range one. The Gaussian directions are orthogonal with squared Hilbert--Schmidt norms at most~$C/M$, so that~$M\lVert L\zeta\rVert_{\rm HS}^2\le C\lvert\zeta\rvert^2$. The set of~$\xi$ for which~$L\xi$ passes the strict inequalities has probability greater than~$1/4$, which exceeds the standard Gaussian measure of~$(-\infty,-1]$. By the Gaussian isoperimetric inequality~\cite{Borell1975,SudakovTsirelson1974}, its neighborhood of radius~$1+\sqrt{8u}$ has probability at least~$1-e^{-4u}$. Outside probability~$e^{-4u}$ there is therefore~$\zeta$ with~$\lvert\zeta\rvert\le1+\sqrt{8u}$ such that~$H^\Lambda_{s_{J_-}}-L\zeta$ passes the strict inequalities, and~$V_0\coloneqq L\zeta$ satisfies~$M\lVert V_0\rVert_{\rm HS}^2\le Cu$. Discard the diagonal and bond blocks of~$V_0$ of norm at most~$J_-^{-B_0}/100$, in Hermitian pairs. The discarded part has norm at most~$J_-^{-B_0}/2$ by bounded degree. The retained blocks meet at most~$CJ_-^{2B_0}u/M<J_-^{B_s}$ sites and their Hilbert--Schmidt norm is at most~$C\sqrt{u/M}\le J_-$. Round them within the retained site and bond blocks, keeping Hermitian pairs, within~$J_-^{-B_0}/2$ in norm.

After subtraction we have changed the strict input by at most~$J_-^{-B_0}$. Proposition~\ref{p.inputchange} bounds the changes in the initial estimates and in the deterministic transfer matrix by~$CJ_-^{-100}$. For the additional boxes, the quantities of~(G2) are functions of the diagonal blocks. Proposition~\ref{p.inputchange} measures the change of the blocks after division by the profile, which is one on the diagonal, so each block~$G_{xx}$ changes by at most~$CJ_-^{-100}$ in norm. Hence~$g_x$ and~$\lVert G_{xx}\rVert$ change by at most~$CJ_-^{-100}$, and~$(\Im g_x)^{-1}$ by at most~$CJ_-^{2\nu_0-100}$, by the lower bounds on~$\Im g_x$ before and after the change. A root mean square on a box and an~$L^{1000}$ norm of a positive part change by at most the largest change at a site. All these changes fit in the stated margins, so the rounded matrix works.
\end{proof}

The correction depends only on the matrix at~$s_{J_-}$. We may therefore run the corrected and the original matrices with the same subsequent Gaussian increments. Only the corrected input has to satisfy the hypotheses for continuation.

\begin{lemma}
\label{l.M9.imaginary}
Let~$J_-\ge\Theta^{b_0}$,~$h_*=J_-^{b_4}$,~$h_*^{20}\le n$ and~$n^{-2}\le\eta_2\le\eta_1\le h_*^{-10}$. Suppose Lemma~\ref{l.M9.selection} applies with~$u=\Theta$ to the two single parameters~$E_*+\ii\eta_i$. For a box~$Q$ of side at most~$2\Theta^{1.05}$, outside probability~$e^{-3\Theta}$ the time-one inverses on the original cube have the following decomposition into Hermitian terms with~$\operatorname{rank}Y''\le C\lceil\Theta/\log h_*\rceil$,
\begin{equation}
\label{e.M9.rank}
\bigl[\Im G_1(E_*+\ii\eta_2)-\Im G_1(E_*+\ii\eta_1)\bigr]_{QQ}=Y'+Y''\,,\qquad \lVert Y'\rVert\le h_*^{-0.1}\,.
\end{equation}
\end{lemma}

\begin{proof}
Write~$z_i=E_*+\ii\eta_i$ and let~$\tilde G_1$ be the time-one inverse after subtracting~$V$. By Proposition~\ref{p.propagation} for each parameter separately and Corollary~\ref{c.twoheights}, every block of~$\tilde G_1(z_2)-\tilde G_1(z_1)$ has norm at most~$3h_*^{-1/4}$. Indeed~$2J_-^2\le h_*\le n$, and the two conditional exceptions are at most~$2e^{-4\Theta}$ since~$J_-^{0.00002}\gg\Theta$.

The individual blocks are bounded by~$J_-^{\nu_0}+1$ by Proposition~\ref{p.longprofile}. We need an estimate on the original inverse only on~$\mathcal A$.

\smallskip

\emph{Step 1.} Let~$a=\lceil10^5\Theta/\log h_*\rceil$ and~$b'=M\lvert\mathcal A\rvert\le J_-^{B_s+1}$. With~$s_a$ denoting the~$a$-th largest singular value, for~$a\le b'$ and each~$i$ we have
\begin{equation*}
\P\bigl[s_a((G_1(z_i))_{\mathcal A\mathcal A})>h_*^{0.01}\mid H^\Lambda_{s_{J_-}}\bigr]\le h_*^{-0.003a}\le e^{-300\Theta}\,.
\end{equation*}
Indeed in this event the norm of the exterior power of order~$a$ exceeds~$h_*^{0.01a}$, so some coordinate minor exceeds~$h_*^{0.01a}/\binom{b'}a$ in modulus. Compress to the union of its row and column coordinates, of size at most~$2a$. The minor is bounded by the product of the singular values above one of this compression. Given the earlier matrix, condition on all later increments except the real diagonal increments on these coordinates. Their standard deviations are at least~$(2M)^{-1/2}J_-^{-1}$ by~$S_{xx}\ge1/2$. The Schur determinant is multiaffine in them and never vanishes for real entries because~$\eta_i>0$. Proposition~\ref{p.G.shift} bounds the conditional half moment of the product by~$(J_-\sqrt M)^{2a}$ for large~$J_-$. Markov's inequality and the union over at most~$(b')^{2a}$ minors give the display by~$b_4>10^7B_s$. No conditioning on the two continuations was used here.

\smallskip

\emph{Step 2.} On~$\mathcal A$ let~$\Psi_i=(\Id+V(\tilde G_1(z_i))_{\mathcal A\mathcal A})^{-1}V$. The resolvent identities give
\begin{equation*}
\left\{
\begin{aligned}
&\Psi_i=V-V(G_1(z_i))_{\mathcal A\mathcal A}V\,,\qquad \Psi_1-\Psi_2=\Psi_1(\tilde G_1(z_2)-\tilde G_1(z_1))_{\mathcal A\mathcal A}\Psi_2\,,\\
&[G_1(z_i)]_{QQ}=[\tilde G_1(z_i)]_{QQ}-[\tilde G_1(z_i)]_{Q\mathcal A}\Psi_i[\tilde G_1(z_i)]_{\mathcal A Q}\,.
\end{aligned}
\right.
\end{equation*}
Each~$\Psi_i$ is the sum of a matrix of norm at most~$h_*^{0.02}$ and one of rank at most~$a$, using just the latter if~$a>b'$. Subtract the last two compression formulas, expanding the difference of the middle factors before splitting them. The terms containing a rank part have total rank~$O(a)$. Each remaining term has one difference bounded by~$3(\lvert Q\rvert+\lvert\mathcal A\rvert)h_*^{-1/4}$, at most two other corrected inverses of norm at most~$(\lvert Q\rvert+\lvert\mathcal A\rvert)(J_-^{\nu_0}+1)$ on this union, and at most two factors bounded by~$h_*^{0.02}$. Since~$\lvert Q\rvert+\lvert\mathcal A\rvert\le J_-^{B_s+2}$, the sum is bounded by~$h_*^{-0.1}$. Taking imaginary parts at most doubles the rank. The total exception is at most~$3e^{-4\Theta}+2e^{-300\Theta}$.
\end{proof}

\subsection{The count at the scalar shift}
\label{ss.M9.count}

We decrease the imaginary part from an inverse power of~$\Theta$ to~$\eta_*$. At the same time we increase the cube so that the initial estimates at the intervening lengths apply on the larger of each pair of cubes.

\begin{lemma}
\label{l.M9.transport}
With~$L=\ell_{\rm in}$ and~$n_{\rm obs}$ as in~\eqref{e.M8.lengths}, let~$Q=\Lambda_{\rm obs}$ be an inward cube of side~$n_{\rm obs}$ with corner~$x_0$. On the normalized cube of~\eqref{e.M9.normalized}, outside probability~$C(1+\log\Theta)e^{-2\Theta}$, there exists~$Y$ with
\begin{equation}
\label{e.M9.transported}
0\preceq Y\preceq L[\Im G_1(E_*+\ii\eta_*)]_{QQ}+o(1)\Id\,.
\end{equation}
It satisfies~\eqref{e.box} with half the lower trace constant and, in the second case, the same diagonal bound.
\end{lemma}

\begin{proof}
We first choose the lengths and verify the estimates on pairs of consecutive cubes. The point of the rank estimate in~\eqref{e.M9.rank} is that we can discard its range at a small loss of trace, even when its norm is large.

\smallskip

\emph{Step 1.} Start at the first level~$J_-\ge\Theta^{b_0}$ if~$\Theta^{b_0}>J_0$. Otherwise start at~$\Theta^{b_0}$, followed by~$J_0$ if strictly larger. Continue through successive levels up to~$J_{j-1}$. With each~$J_-$ associate the length~$\ell=J_-^{b_5}$, imaginary part~$\ell^{-2}$ and side~$\lceil\ell^{100}\rceil$. End with~$\eta_*$ and the prescribed side of~\eqref{e.M9.scalar}. For the first length we have
\begin{equation*}
\Theta^{b_1}\le\ell\le\Theta^{Bb_1}\le\Theta^{b_2}\,.
\end{equation*}
The first level exists below~$j$ by the logarithmic comparison in Section~\ref{ss.M9.earlier}. After at most one extra length the logarithms increase by the factor~$B$ up to~$\log J/B$. There are~$O(1+\log\Theta)$ steps.

For a step from a level~$J_-$ let~$n'$ be the next side. By~$B>1000b_5$ we have~$J_-^{90}\le n'\le J_-^{B^3}$,~$(J_-^{b_4})^{20}\le n'$ and both imaginary parts are in~$[(n')^{-2},J_-^{-10b_4}]$, also at the last step. Apply~(G5) at the level of~$J_-$ to the two data on this larger cube with the energy~$E_*$, one grid and the single parameters at the two imaginary parts.

For the strict and relaxed bounds of Lemma~\ref{l.M9.selection} take~$M^{-0.40}$ and~$2M^{-0.40}$ for the distances and empirical norms,~$J_-^{0.8\nu_0}$ and~$J_-^{\nu_0}$ for the matrix, profile and diagonal bounds including reciprocals, and~$1/5$ and~$1/4$ for the displacement errors.

If~$J_-=\Theta^{b_0}<J_0$, then~$J_-\ge M^b$ and~$\log(n'+1)=O_{b_5}(M^{0.9})\le M^{0.95}$ on the cube of side~$\lceil J_0^{100b_5}\rceil$. The same lower bounds on~$n'$ and bounds on the imaginary parts hold. Use Proposition~\ref{p.everylength} twice on this cube, taking the strict and relaxed distance and empirical thresholds~$M^{-0.46}$ and~$2M^{-0.46}$, and the block factors~$J_-^{3\nu_0/4}$ and~$J_-^{\nu_0}$. The diagonal bounds here follow from Proposition~\ref{p.short} up to~$M^{100b/\nu_0}$ and thereafter from the block changes starting at~$M^b$. Gaussian block nets give the Hamiltonian bound. In both cases~$M,\log(n'+M)\le J_-^{\nu_0}$, the joint probability exceeds~$1/4$ by addition of the two marginal exceptions, and the margins exceed~$J_-^{-90}$. This verifies Lemma~\ref{l.M9.imaginary} without continuing a pair at different imaginary parts.

\smallskip

\emph{Step 2.} Couple the cubes by using the same standardized Gaussian coordinates, with their own diagonal variances at cut faces. Take nested intervals centered at~$x_0$ and shifted inwards at physical faces, so the distance of~$Q$ to each artificial face is at least a quarter of the corresponding side. At imaginary part~$\ell^{-2}$, changing to the next cube changes the inverse on~$Q$ by at most~$\Theta^{-100}$, outside probability~$e^{-4\Theta}$. Indeed, Gaussian nets bound all blocks on the two cubes by~$C(1+\sqrt\Theta)$ with this probability of failure. Compare with the direct sum of the smaller Hamiltonian and the exterior restriction. The difference is supported on the joining bonds and the altered diagonal blocks. Exponential conjugation~$T^{-1}GT$ of the smaller inverse~$G$, with~$T=\exp(c\ell^{-2}\dist(\cdot,Q)/(1+\sqrt\Theta))$ and~$c$ small for the block bound and degree, gives an error bounded by a fixed power of~$\ell$ times~$\exp(-c\ell^{98}/(1+\sqrt\Theta))$ in the resolvent identity, using only the bound~$\ell^2$ for the larger inverse.

\smallskip

\emph{Step 3.} Start with Proposition~\ref{p.box}, using Lemma~\ref{l.M9.start} in its first case. Suppose at some step that~$Y$ is bounded by~$L$ times the current imaginary compression plus~$\delta\Id$, starting with~$\delta=0$. By Step~2 and~\eqref{e.M9.rank},
\begin{equation*}
Y\preceq \Phi-LY''\,,\qquad \Phi=L[\Im G_{\rm next}]_{QQ}+\bigl(\delta+L(\Theta^{-100}+J_-^{-0.1b_4})\bigr)\Id\,,
\end{equation*}
where~$G_{\rm next}$ is the next inverse. Lemma~\ref{l.G.clipping} with~$\Psi=Y$ and~$\Upsilon=-LY''$ replaces~$Y$ by a matrix below both~$\Phi$ and~$Y$, with decrease of rank at most~$\operatorname{rank}Y''$ and trace at most~$(\operatorname{rank}Y''\Tr Y^2)^{1/2}$. Order preserves the upper bounds in~\eqref{e.box} and the diagonal bound when available. The final scalar error is~$O(L(1+\log\Theta)(\Theta^{-100}+\Theta^{-0.1b_0b_4}))=o(1)$.

The sum of the square roots of the ranks is bounded by~$C(\sqrt{\Theta/\log\Theta}+1+\log\Theta)$ by the geometric growth of~$\log J_-$. Dividing the total trace decrease by~$Mn_{\rm obs}^3$ gives at most
\begin{equation*}
\frac{CL^{50}}{\sqrt{Mn_{\rm obs}}}\bigl(\sqrt{\Theta/\log\Theta}+1+\log\Theta\bigr)=o(1)\,.
\end{equation*}
Indeed~$L^{50}\sqrt{\Theta/(Mn_{\rm obs})}$ is at most~$C\Theta^{50\cdot10^{-9}-0.025}$ in the first case and~$C M^{50\cdot10^{-9}-1/2}\sqrt{\log(eM)}$ in the second. The exceptions are~$e^{-2\Theta}$ once and~$e^{-3\Theta}+e^{-4\Theta}$ per step. Only the probability of the new comparison is summed at each step.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{p.levelcount} assuming Theorem~\ref{t.induction} below~$j$]
First let~$M\le\Theta^{10^{-25}}$. Here~$e^{-\Theta}\le\eta_*\le\Theta^{-2}$ and~$L\le\Theta$. With~$Y$ from Lemma~\ref{l.M9.transport},
\begin{equation*}
\frac{\Tr Y^2}{(Mn_{\rm obs}^3)^2}\le\frac{L^{100}}{Mn_{\rm obs}}=o(\Theta^{-1/2})\,.
\end{equation*}
Thus~\eqref{e.M9.transported} supplies the starting estimate of Proposition~\ref{p.count} for large~$M$. Lemma~\ref{l.M9.cells} with~$\rho_{\rm dens}=c_{\rm dens}$ gives its local hypothesis for each ordered pair, with~$c_{\rm loc}$ the constant~$c$ there. Only these local events, and hence disjoint sets of Gaussian coordinates for separated pairs, are used there. The~$k_*+1$ prescribed sites lie in the corner cube of side~$w_0=100(k_*+2)^2+1$, on distinct lines parallel to the first axis with room for~$k_*+1$ inward sites on each line. By Proposition~\ref{p.count} the probability that the starting estimate holds and the count fails at threshold~$e^{-\nu\Theta}$ is at most~$e^{-D\Theta}$, where~$0<\nu<\nu_*/C_{\rm cnt}$ and~$DC_{\rm cnt}>D_1+1$. The threshold exceeds~$J^{-\nu_*}$.

Next let~$M>\Theta^{10^{-25}}$. Write~$c$ for the reduced trace constant and~$C_{\rm diag}$ for the diagonal bound of Lemma~\ref{l.M9.transport}. A fixed fraction of the sites have~$\Tr Y_{xx}\ge cM/2$, by Cauchy--Schwarz and the second estimate of~\eqref{e.box}. Draw~$N_*$ distinct sites uniformly from these sites. The expected sum of squared Hilbert--Schmidt norms of the off-diagonal blocks of the compression is bounded by
\begin{equation*}
C N_*^2 n_{\rm obs}^{-6}\Tr Y^2\le C N_*^2 L^{100}M/n_{\rm obs}=o(M)\,,
\end{equation*}
since~$n_{\rm obs}\ge M^{0.89}$ and~$L=M^{10^{-9}}$. Some compression therefore has trace at least~$cN_*M/2$ and the trace of its square is at most~$(C_{\rm diag}^2+1)N_*M$. Cauchy--Schwarz gives at least~$c^2N_*M/(16(C_{\rm diag}^2+1))$ eigenvalues above~$c/4$. Take~$N_*\ge k_*+1$ large enough that this number is at least~$k_*M$. By~\eqref{e.M9.transported} the imaginary compression has these eigenvalues above~$c/(8L)>J^{-\nu_*}$. The whole box lies within the prescribed radius by~$3c_{\rm box}C_{\rm cnt}<c_{\rm rad}$.

In both cases the factor~$s_J^{-1/2}$ only increases the eigenvalues, and the sum of the exceptions is at most~$J^{-D_1}$. At~$j=1$ the second case applies for large~$M$, since then~$\Theta=C_{\rm cnt}BM^{0.9}$.
\end{proof}

\subsection{Bounds in every orbital direction}
\label{ss.M9.directions}

We use the count at the deterministic shift~\eqref{e.M9.scalar}. It permits an exceptional subspace in each diagonal block. To obtain a lower bound in every direction we first spread the count over triples of sites and then use the independent hopping out of the site in question.

\begin{lemma}
\label{l.M9.directions}
Suppose Theorem~\ref{t.induction} holds below~$j\ge1$. On a prescribed cube of side~$\lceil J^{80}\rceil$, with the count parameters of Section~\ref{ss.M9.parameters}, the following estimates hold for every site~$x$ outside probability~$8J^{240-D_1}+72J^{480-cM}$,
\begin{equation}
\label{e.M9.directions}
\max_y\lVert G^0_{xy}\rVert\le J^\gamma\,,\qquad (\Im G^0)_{xx}\succeq J^{-\gamma}\Id\,.
\end{equation}
\end{lemma}

\begin{proof}
Write~$u=\gamma\log J/500$. We will bound the probability of failure together with the counts in one or two deterministic regions. This order of the argument allows the sites furnished by Proposition~\ref{p.levelcount} to depend on the matrix.

Let~$a\coloneqq\lfloor c_{\rm rad}\log J/\log(eM)\rfloor$. A \emph{candidate} for a site~$x$ is a nonempty set of at most~$N_*$ sites within distance~$a$ of~$x$, the form of the sets given by Proposition~\ref{p.levelcount} with~$x_0=x$. For each candidate, join~$x$ to its first site and its successive sites, in a fixed order, by fixed coordinate paths. At every path vertex take the cube of side five centered there and shifted inwards at the faces, and let~$\Omega$ be the union of these cubes. It contains the candidate and the two-step neighborhood of~$x$, and consecutive cubes share a cube of side four. Hence~$\Omega$ is a local region for~$x$ (Section~\ref{ss.M5.estimates}). For each site there are at most~$C_{N_*}(1+a)^{3N_*}$ such regions, each of at most~$C_{N_*}(1+a)$ sites.

We apply Proposition~\ref{p.M5.directions} to the Gaussian matrix~$H^\Lambda_{s_J}$ at the scalar parameter~$z_*$ of~\eqref{e.M9.scalar}, for which~$\lvert z_*\rvert\le4$. We take~$b_0=\nu_*\log J$ and~$b=u$, so that~$b\ge b_0$ by~$\nu_*\le\gamma/500$ and~$e^{500b}=J^\gamma$. For a region~$\Omega$ of a candidate for~$x$, \eqref{e.M5.site} gives
\begin{equation*}
\P\bigl[\mathcal E_\Omega(b_0)\text{ and }\bigl(\lVert G^0_{xx}\rVert>J^\gamma\text{ or }(\Im G^0)_{xx}\not\succeq J^{-\gamma}\Id\bigr)\bigr]\le\exp\bigl(CM\lvert\Omega\rvert-Mu/8\bigr)\,.
\end{equation*}
For distinct sites~$x,y$ and regions~$\Omega,\Omega'$ of candidates for~$x$ and for~$y$, \eqref{e.M5.pair} gives
\begin{equation*}
\P\bigl[\mathcal E_\Omega(b_0)\cap\mathcal E_{\Omega'}(b_0)\text{ and }\lVert G^0_{xy}\rVert>J^\gamma\bigr]\le\exp\bigl(CM(\lvert\Omega\rvert+\lvert\Omega'\rvert)-Mu/8\bigr)\,.
\end{equation*}

The constant~$C$ depends only on~$c_*$. Choosing~$c_{\rm rad}$ small after~$N_*$ and~$\gamma$ makes~$2CM$ times the largest size of a region, plus twice the logarithm of the number of regions, at most~$Mu/16$ for large~$M$, since~$\log J\ge M^{0.9}$. Summed over the regions for~$x$, the first bound is therefore at most~$e^{-Mu/16}=J^{-cM}$ with~$c=\gamma/8000$. Summed over the pairs of regions for~$x$ and~$y$, so is the second.

The sites furnished by Proposition~\ref{p.levelcount} may depend on the matrix, and the sums above cover every region they can produce. Outside probability~$J^{-D_1}$, that proposition with~$k_*=3$ and~$x_0=x$ gives a candidate for~$x$ whose compression of~$\Im G^0$ has at least~$3M$ eigenvalues at least~$J^{-\nu_*}$. Its region~$\Omega$ contains it, so~$\mathcal E_\Omega(b_0)$ holds by interlacing.

Hence, if this count holds at~$x$ and~$\lVert G^0_{xx}\rVert>J^\gamma$ or~$(\Im G^0)_{xx}\not\succeq J^{-\gamma}\Id$, the event of the first display occurs for the region of some candidate for~$x$. If the count holds at~$x$ and at~$y\ne x$ and~$\lVert G^0_{xy}\rVert>J^\gamma$, the event of the second display occurs for some pair of such regions. The cube has at most~$8J^{240}$ sites and~$64J^{480}$ ordered pairs of sites. Adding the exceptions of Proposition~\ref{p.levelcount} once per site, the estimates~\eqref{e.M9.directions} hold at every site outside probability
\begin{equation*}
8J^{240}\bigl(J^{-D_1}+J^{-cM}\bigr)+64J^{480-cM}\le8J^{240-D_1}+72J^{480-cM}\,.
\end{equation*}
\end{proof}

\subsection{Changes under independent replacement}
\label{ss.M9.replacement}

We need two consequences of independence of the Gaussian entries. At the previous length the antisymmetric part becomes small under deterministic continuation. At the new length we have to measure a small change of a matrix in a norm which gives large weight to low frequencies. In both arguments we first localize the change made by replacing a group of Gaussian variables by an independent copy.

Take~$\tau=J_-^{-2}$,~$n\ge J_-^{80}$,~$M\le J_-$ and~$\log(n+M)\le J_-^{10^{-16}}$. Use a fixed product grid of sides at most~$CJ_-$. For a real parameter require fixed polynomial bounds in~$n$ on the norms of the Hamiltonian, the shifted resolvent and the reciprocals of the imaginary traces. Require uniform operator norm bounds on
\begin{equation}
\label{e.M9.factors}
\T\,,\qquad \tau X\,,\qquad (\Id+\tau X(\Id-S))^{-1}\,,\qquad \tau X^{++}\,,\qquad(\Id-\tau X^{++}S)^{-1}\,.
\end{equation}
For two upper parameters~$z_1,z_2$ of the same height at most~$J_-^{-10}$, with real parts within~$J_-^{-10}$ of one bulk energy, impose the single-parameter bounds on both shifted resolvents and their repeated matrices and the first three bounds at the pair~$(z_1,\bar z_2)$, where~$\lvert\tau/(\Delta+\tau v_*)\rvert+\lvert\alpha_\tau\rvert\le C$. Partition the independent coordinates into at most~$n^3$ groups belonging to boxes~$\Omega$, assigning each bond to one endpoint. A superscript~$(\Omega)$ denotes independent replacement of that group.

\begin{lemma}
\label{l.M9.locality}
Suppose the bounds above and one of the following hold with probability at least~$1-n^{-D'}$ under the original Gaussian law at~$s_{J_-}$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The parameter is real,~$\lVert H^\Lambda_{s_{J_-}}\rVert\le J_-$ and~$\lVert G\rVert\le J_-^3$. Take radius~$J_-^8$.
\item The side is bounded by a fixed power of~$J_-$ and both absolute block sums beyond~$J_-^{1+\gamma_4/4}$ are at most~$n^{-N_0}$ for each shifted resolvent. Take radius~$J_-^{1+\gamma_4/2}$.
\end{enumerate}
For fixed~$N$ and sufficiently large~$N_0$ depending on~$N$, outside probability~$n^{c_N-D'}+n^{-D'}$ every replacement changes~$\T,\mathcal P,\mathcal C$ and~$\alpha_\tau\diag(\T^{\mathrm t}\one)$ only within the indicated enlargement of~$\Omega$ in both indices, up to~$n^{-N}$ in norm. The exponents~$N_0,c_N$ are independent of~$D'$.
\end{lemma}

\begin{proof}
For each group rotate its Gaussian vector~$w$ to its independent copy~$w'$ along~$w\cos u+w'\sin u$,~$0\le u\le\pi/2$. Each fixed angle has the original law. Gaussian tails bound the derivative of the Hamiltonian by~$n^{10}$ simultaneously outside probability~$n^{-D'}$ for large~$J_-$. With dots denoting angle derivatives of~$H^\Lambda_{s_{J_-}},g,G$ and~$\langle\cdot\rangle$ denoting the vector of normalized diagonal block traces, differentiation gives
\begin{equation}
\label{e.M9.derivative}
(\Id-\tau X^{++}S)\dot g=-\langle G\dot H G\rangle\,,\qquad
\dot G=-G\dot H G+\tau G\diag(S\dot g)G\,.
\end{equation}
On the bounds relaxed by a factor of two, these formulas bound the derivatives of all tested quantities by~$n^{c'+10}$ for a fixed~$c'$, using the derivative of the inverse and summing at most~$n^3M$ coordinates at a time. For a norm or tail sum use the same estimate on its increments. In case~(i) let~$N_0=0$. A mesh of~$\lceil n^{c'+N_0+12}\rceil$ equal steps suffices. If the required bounds hold at the mesh points, the change before a first failure of a relaxed bound is at most~$2n^{-N_0-2}$, smaller than the available margin. Positivity and the repeated inverse bound continue the real branch by the implicit function theorem and Proposition~\ref{p.stability}. A union bound gives the stated loss with~$c_N=c'+N_0+16$.

In case~(i), conjugation by the exponential of a distance with slope~$cJ_-^{-4}$ changes the matrix being inverted by at most~$CJ_-\cdot cJ_-^{-4}$. The bound on~$\lVert G\rVert$ thus gives an approximation of range~$J_-^5$ to every fixed inverse power of~$n$. In case~(ii) truncate at the given radius. The two-resolvent matrices inherit these ranges up to polynomial losses in accuracy. For a matrix~$Y$ with~$\lVert Y\rVert+\lVert Y^{-1}\rVert\le C$, use the series
\begin{equation*}
Y^{-1}=C^{-2}\sum_{a\ge0}(\Id-C^{-2}Y^*Y)^aY^*\,.
\end{equation*}
A polynomial of degree~$O_N(1+\log n)$ gives accuracy~$n^{-N}$, also for the band approximation after increasing the initial precision, by the inverse identity. This applies to both inverses in~\eqref{e.M9.factors}. The matrix~$\dot H$ in~\eqref{e.M9.derivative} is supported on the replaced group and one layer of neighbors. The two outside factors of~$G$ enlarge this by twice their truncation radius. The trace solve localizes~$\dot g$ there up to the ranges just obtained. Each term in~$\dot G$ then has both indices nearby. Differentiating the remaining products and inverses preserves this property, also for the two separate resolvents in the mixed comparison. The averaging cells add range~$CJ_-$. Fewer than ten successive inverse approximations enlarge the original radius by at most~$C_N(1+\log n)^{10}$, which fits within the stated radii in both cases. The undifferentiated forms also have band approximations of these ranges. Integrate along the rotation with the factor and tail bounds above. For a quantity set to zero outside an event, we require membership in the event only at the two endpoints.
\end{proof}

\subsection{The antisymmetric part of the continuation}
\label{ss.M9.smoothing}

Let~$J_+\ge J_-^{40}$ be the length at which we end the continuation,~$J_+^{80}\le n\le J_+^{b'}$ with~$b'\ge100$ fixed. In this subsection~$\mathcal F_{J_+^{-2}}$ denotes the transfer matrix of the deterministic continuation from~$s_{J_-}$ to~$s_{J_+}$. Use~$\Phi$ of Section~\ref{ss.M9.estimates} at~$\tau=J_-^{-2}$. At~$s_{J_-}$, let
\begin{equation}
\label{e.M9.smoothing}
b_+\coloneqq J_-^2/J_+^2\,,\qquad \mathcal W\coloneqq b_+\mathcal P+(1-b_+)\mathcal C\,,\qquad \Psi\coloneqq b_+\mathcal W^{-1}\,.
\end{equation}
On the real event of Lemma~\ref{l.M9.locality}(i) suppose also that the relative error plus~$\lVert\T-\Id\rVert$ is at most~$\varepsilon$ for a sufficiently small fixed~$\varepsilon$. Then~$\lVert\mathcal C-\Phi\rVert_\Phi\le C\varepsilon$ by~\eqref{e.M1.comparable}. In particular the real parts of~$\mathcal W$ and~$\mathcal W^{\mathrm t}$ as sesquilinear forms dominate~$c(b_+\Id+\Phi)$. For~$\lVert f\rVert=1$ let~$w$ solve either~$\mathcal W w=\sqrt{b_+}f$ or~$\mathcal W^{\mathrm t}w=\sqrt{b_+}f$. Let~$w'=(\Id+J_-^2(\Id-S))^{-1}w$. On a set~$Q$ of sites use the energy
\begin{equation*}
\mathcal E_w(Q)\coloneqq\lVert w-w'\rVert_Q^2+b_+\lVert w\rVert_Q^2+J_-^2\lVert\nabla w'\rVert_Q^2\,,
\end{equation*}
where the last sum uses internal unoriented bonds with unit weights. Coercivity and~\eqref{e.M1.general.minimum} with~$\Psi=\Id$ give~$\mathcal E_w(\Lambda)\le C$.

\begin{lemma}
\label{l.M9.energy}
There is~$\gamma_2>0$ depending only on the bulk and ellipticity such that, for every fixed~$c'>0$ and every center, on the indicated event for either equation,
\begin{equation}
\label{e.M9.energy}
\mathcal E_w(Q_{c'J_-^{10}})\le C_{c'}J_+^{-5\gamma_2}\,,
\end{equation}
where~$Q_r$ is the box of radius~$r$ about the center.
\end{lemma}

\begin{proof}
For~$J_-^{10}\le r\le J_+$, compare the means of~$w'$ over successive doubled boxes from~$Q_{6r}$ to the whole cube. Poincar\'e and the global gradient bound give a difference at radius~$r'$ of at most~$C/(J_-\sqrt{r'})$, since the volume is of order~$(r')^3$. Thus the first mean is bounded by~$C/(J_-\sqrt r)+Cb_+^{-1/2}n^{-3/2}$. Poincar\'e again and~$\lVert w-w'\rVert\le C$ give
\begin{equation}
\label{e.M9.localmass}
\sqrt{b_+}\bigl(\lVert w\rVert_{Q_{6r}}+\lVert w'\rVert_{Q_{6r}}\bigr)\le C\bigl(r/J_++(r/n)^{3/2}+\sqrt{b_+}\bigr)\le Cr/J_+\,.
\end{equation}
Let~$u_r$ be the mean of~$w'$ on~$\mathcal A_r=Q_{4r}\setminus Q_r$. On this annulus and on~$Q_{6r}$ the norm of~$w'-u_r$ is bounded by~$Cr$ times the gradient norm on the same set. For the annulus, cover it by the coordinate slabs. In each direction an inward slab has volume comparable to~$r^3$ and the three such slabs have pairwise intersections of comparable volume. Each additional slab intersects a perpendicular inward slab on a fixed fraction of its own volume, even if it is thin. Apply rectangular Poincar\'e on each slab and compare means on the intersections. For the whole box use~$\lvert\mathcal A_r\rvert\ge c\lvert Q_{6r}\rvert$.

Take a cutoff~$\psi$ equal to one on~$Q_{2r}$ and zero outside~$Q_{3r}$, with Lipschitz constant~$C/r$. Test by~$z=\psi(w-u_r)$ and let~$z'=\psi(w'-u_r)$. Since~$w-w'=J_-^2(\Id-S)w'$,
\begin{equation*}
z^*\Phi w=(z-z')^*(w-w')+J_-^2(z')^*(\Id-S)w'\,.
\end{equation*}
Taking real parts controls the mismatch and gradient on~$Q_r$. The cross term with the gradient of~$\psi$ is bounded by~$C\mathcal E_w(\mathcal A_r)$ by the annulus inequality. The missing mass is at most~$C(r/J_+)^2$ by~\eqref{e.M9.localmass}. The same estimate gives~$\sqrt{b_+}\lVert z\rVert\le Cr/J_+$, so the right side of the equation contributes at most~$Cr/J_+$ and the~$b_+\mathcal P$ term at most~$C(r/J_+)^2$ by the range of~$\mathcal P$.

In~$z^*(\mathcal C-\Phi)w$ subtract~$u_r$ from~$w$ by the zero sums and cut off the difference between~$Q_{4r}$ and~$Q_{5r}$. The error is at most~$n^{-20}$ by the band approximation in the proof of Lemma~\ref{l.M9.locality} and the series in~$S/(1+J_-^{-2})$ for~$\Id-\Phi$. The norms of the vectors before cutting off are bounded by a fixed power of~$n$. Using the same cutoffs on~$w'-u_r$ as trial functions in~\eqref{e.M1.general.minimum} with~$\Psi=\Id$ bounds the~$\Phi$ energies of both test vectors by~$C\mathcal E_w(Q_{6r})$. The other zero sum gives the argument for the transposed equation. Consequently
\begin{equation*}
\mathcal E_w(Q_r)\le C\mathcal E_w(\mathcal A_r)+C\varepsilon\mathcal E_w(Q_{6r})+Cr/J_++n^{-20}\,.
\end{equation*}
The annulus term is at most~$C(\mathcal E_w(Q_{6r})-\mathcal E_w(Q_r))$. Moving the last contribution to the left gives a coefficient~$\upsilon'<1$ on the larger energy for small~$\varepsilon$. Iterating at ratio six gives~$C(r/J_+)^{\gamma'}+Cn^{-20}$ for~$0<\gamma'<1$ with~$6^{\gamma'}\upsilon'<1$. Since~$J_-^{10}\le J_+^{1/4}$, we can take~$\gamma_2=\gamma'/10$.
\end{proof}

\begin{lemma}
\label{l.M9.smoothing}
Suppose the real initial estimate and the bounds of Lemma~\ref{l.M9.locality}(i) and this subsection hold on an event invariant under entrywise conjugation, of probability at least~$1-n^{-D'}$ under the original Gaussian law. For every fixed~$D_{\rm out}$, if~$D'$ is sufficiently large depending on~$D_{\rm out},b'$, outside probability~$n^{-D_{\rm out}}$,
\begin{equation}
\label{e.M9.antisymmetric}
\bigl\lVert\mathcal F_{J_+^{-2}}-\mathcal F_{J_+^{-2}}^{\mathrm t}\bigr\rVert\le J_+^{-\gamma_2}\,.
\end{equation}
\end{lemma}

\begin{proof}
The real pair is on the positive branch and~$J_+^{-2}>0$, so Lemma~\ref{l.M1.majorization} gives the continuation to~$s_{J_+}$. Substituting the continued two-resolvent matrix in~\eqref{e.forms} and using~\eqref{e.M9.smoothing} gives
\begin{equation*}
\mathcal F_{J_+^{-2}}=\mathcal F\bigl(b_+\Id+(1-b_+)\mathcal F\bigr)^{-1}
=\frac{\Id-\T\Psi\T^{\mathrm t}}{1-b_+}\,.
\end{equation*}
Let~$Y=\ii(\Psi-\Psi^{\mathrm t})$ on the event in the statement and zero elsewhere. This is a bounded Hermitian matrix by coercivity. Conjugating the Hermitian input transposes the shifted resolvent at fixed upper parameter, by uniqueness, and keeps its traces. It therefore transposes~$X$,~$\mathcal F$ and~$\mathcal C$ and preserves~$\T$. In particular~$Y$ and~$-Y$ have the same law.

Partition the coordinates into boxes~$\Omega$ of sides comparable to~$J_-^{10}$. Apply Lemma~\ref{l.M9.locality}(i) at precision~$100$, including the event of the statement at all endpoints. For unit vectors~$f,f'$ let~$w=\sqrt{b_+}\mathcal W^{-1}f$ and~$\tilde w=\sqrt{b_+}(\mathcal W^{(\Omega)})^{-\mathrm t}f'$. On the simultaneous event, for a fixed enlargement~$\widehat\Omega$ of~$\Omega$,
\begin{equation}
\label{e.M9.replacement}
\bigl\lvert (f')^*(\Psi^{(\Omega)}-\Psi)f\bigr\rvert
=\bigl\lvert\tilde w^*(\mathcal W^{(\Omega)}-\mathcal W)w\bigr\rvert
\le C\sqrt{\mathcal E_{\tilde w}(\widehat\Omega)\mathcal E_w(\widehat\Omega)}+n^{-20}\,.
\end{equation}
Indeed, use the mass terms for the change in~$b_+\mathcal P$. For the change in~$\mathcal C$, subtract the separate means of the two potentials on~$\widehat\Omega$ by the two zero sums. Localize the two differences by cutoffs with slope~$CJ_-^{-10}$ equal to one on the enlargement in Lemma~\ref{l.M9.locality}. The error is at most~$n^{-20}$ by the stated precision. Box Poincar\'e with these means and~\eqref{e.M1.general.minimum} with~$\Psi=\Id$ bound the two~$\Phi$ energies by the local energies, as in Lemma~\ref{l.M9.energy}. Both matrices have bounded~$\Phi$-relative norm.

In~\eqref{e.M9.replacement} take the supremum in~$f'$ using~\eqref{e.M9.energy} for the changed solution. The unchanged~$w$ is common to all groups. Its energies sum to at most a constant by bounded overlap. Repeating for the transposes gives
\begin{equation*}
\biggl\lVert\sum_\Omega(Y-Y^{(\Omega)})^2\biggr\rVert\le CJ_+^{-5\gamma_2}\,.
\end{equation*}
Off the simultaneous event the bound is~$Cn^3$. For an odd positive integer~$p$,~$\E Y^p=0$. Apply the variance inequality for independent replacements to the entries of~$Y^p$ to obtain
\begin{equation*}
\E\Tr Y^{2p}\le\tfrac12\sum_\Omega\E\lVert Y^p-(Y^{(\Omega)})^p\rVert_{\rm HS}^2\le Cp^2\,\E\Tr\biggl(Y^{2p-2}\sum_\Omega(Y-Y^{(\Omega)})^2\biggr)\,.
\end{equation*}
The first inequality follows by revealing the groups successively and applying Jensen's inequality to the independent copy. For the second, diagonalize the two Hermitian matrices in their respective bases and use~$\lvert u^p-v^p\rvert^2\le p^2\lvert u-v\rvert^2(\lvert u\rvert^{2p-2}+\lvert v\rvert^{2p-2})$ with the squared overlaps, then exchange the two copies. Oddness makes the variance the full second moment. For~$a_p=n^{-3}\E\Tr Y^{2p}$, H\"older's inequality gives
\begin{equation*}
a_p\le Cp^2J_+^{-5\gamma_2}a_p^{1-1/p}+C_p n^{3+c_{100}-D'}\,.
\end{equation*}
Choose~$p$ odd with~$5p\gamma_2/2>b'(D_{\rm out}+4)$, then~$D'$ large enough to give~$a_p\le C_p J_+^{-5p\gamma_2}$. Markov's inequality at~$J_+^{-5\gamma_2/4}$, the probability at most~$n^{-D'}$ of the complement of the event, where~$Y=0$, and the formula for~$\mathcal F_{J_+^{-2}}$ give~\eqref{e.M9.antisymmetric}.
\end{proof}

\subsection{A relative estimate for the change of a form}
\label{ss.M9.relative}

Keep~$\tau=J_-^{-2}$ and~$\Phi=\mathcal E_\tau$ as in Section~\ref{ss.M9.smoothing}. Lemma~\ref{l.M2.boxes} applies to~$\mathscr E=\Phi$ with~$r=J_-$.

\begin{lemma}
\label{l.M9.relative}
Let~$Y$ be a measurable function of the independent groups with both sums zero and~$\lVert Y\rVert\le\mu\le C$, set to zero outside the prescribed event. For a product partition into groups of side comparable to~$J_-^{1+\gamma_4}$ suppose all changes~$Y-Y^{(\Omega)}$ satisfy the conclusion of Lemma~\ref{l.M9.locality}(ii) at precision~$100$, up to a constant factor, outside probability~$O(n^{c_{100}-D'})$. For every fixed~$D_{\rm out}$ and sufficiently large~$D'$, outside probability~$n^{-D_{\rm out}}$,
\begin{equation}
\label{e.M9.relative}
\lVert Y-\E Y\rVert_\tau\le CJ_-^{2\gamma_4}\mu+n^{-10}\,.
\end{equation}
If~$\E Y$ is transpose-symmetric and its entries beyond~$J_-^{1+\gamma_4}$ are at most~$n^{-100}$ in modulus, then~$\lVert Y\rVert_\tau\le CJ_-^{2\gamma_4}\mu+2n^{-10}$ on the same event.
\end{lemma}

\begin{proof}
Order the boxes and let~$\mathcal G_\Omega$ be the information through the current box. The differences
\begin{equation*}
Y_\Omega=\E[Y-Y^{(\Omega)}\mid\mathcal G_\Omega]\,,\qquad Y-\E Y=\sum_\Omega Y_\Omega
\end{equation*}
have both sums zero and norm at most~$2\mu$. Indeed the conditional expectation of the replaced variable integrates out the current group as well as the unrevealed groups. By Markov's inequality applied to the conditional probabilities of the exception and a union bound, these probabilities are at most~$n^{-100}$ for every group outside probability~$n^{-D_{\rm out}}$ if~$D'>D_{\rm out}+c_{100}+104$. Thus each entry of~$Y_\Omega$ outside~$\widehat\Omega\times\widehat\Omega$ has modulus at most~$Cn^{-90}$, where~$\widehat\Omega$ is the enlargement by~$J_-^{1+\gamma_4/2}$.

Corollary~\ref{c.M2.entries}, applied to~$(Y_\Omega)$ with~$U_1=U_2=\widehat\Omega$ and~$r=J_-$, gives~\eqref{e.M9.relative}, since the enlarged boxes have sides at most~$CJ_-^{1+\gamma_4}$ and bounded overlap, and~$\beta_2\le Cn^9n^{-90}$.

For the mean remove entries outside the given range symmetrically and restore zero sums on the diagonal. The change has norm at most~$Cn^{-97}$ and relative norm at most~$Cn^{-95}$ by~\eqref{e.M1.norms}. The remaining symmetric matrix has range at most~$J_-^{1+\gamma_4}$ and norm at most~$\mu+Cn^{-97}$, and Lemma~\ref{l.M2.range} with~$r=J_-$ gives the assertion.
\end{proof}

\subsection{Combining the estimates on subcubes}
\label{ss.M9.symmetric}

A partition of unity applied directly to a slowly varying test function introduces the value of the function times the gradient of the cutoff. The energy~\eqref{e.M1.general.minimum} only controls differences of the function. We replace its slowly varying part on each box by a function of small amplitude with alternating slopes. The sign of the slope must also multiply the rapidly varying part.

In this subsection~$\tau=J^{-2}$,~$n\ge J^{10}$ and~$\mathcal U$ is the minimum in~\eqref{e.M1.general.minimum} with~$\Psi=\mathcal P$, for a real symmetric~$\mathcal P$ of range at most~$CJ$ with~$\Id/2\preceq \mathcal P\preceq2\Id$. Take an auxiliary product partition into boxes~$Q$ of sides in~$[J,2J+2]$, unrelated to the averaging grid. Write~$Q+k$ for the box at offset~$k\in\Z^3$ in the partition, using only existing boxes.

\begin{lemma}
\label{l.M9.symmetric}
Let~$Y$ be real symmetric with both sums zero and~$\lVert Y_{Q,Q+k}\rVert\le C(1+\lvert k\rvert)^{-200}$. Suppose that for every real~$f$ supported in a box of radius~$J^{1.05}$,
\begin{equation*}
\lvert f^{\mathrm t}Y f\rvert\le e f^{\mathrm t}\mathcal U f\,,\qquad 0\le e\le1\,.
\end{equation*}
Then~$\lVert Y\rVert_{\mathcal U}\le e+C(\log J)^{-0.47}$.
\end{lemma}

We first construct the tests used in the proof. For numbers~$u_Q$ let~$r_Q$ be the restriction of~$f-u_Q$ to~$Q$. Lemma~\ref{l.M2.cells} with~$Z=Y$ and~$f_0$ equal to~$u_Q$ on~$Q$ expands~$f^{\mathrm t}Yf$ in the residuals~$r_Q$ and the differences~$u_{Q'}-u_Q$.
Normalize~$f^{\mathrm t}\mathcal U f=1$. Let~$w$ be the minimizer in~\eqref{e.M1.general.minimum} and~$w'=f-w$, so~$\lVert w'\rVert+J\lVert\nabla w\rVert\le C$. With~$u_Q=(w)_Q$, Poincar\'e on one box and on adjacent pairs gives
\begin{equation}
\label{e.M9.means}
\sum_Q\lVert r_Q\rVert^2\le C\,,\qquad
\sum_Q J^3\lvert u_{Q+k}-u_Q\rvert^2\le C(1+\lvert k\rvert)^2\,.
\end{equation}
For the second inequality translate a coordinate path from~$0$ to~$k$ with each starting box and sum the adjacent differences in~$\ell^2$. Thus~\eqref{e.M1.cells} gives~$\lVert Y\rVert_{\mathcal U}\le C$ by Cauchy--Schwarz and summation over offsets, using symmetry for the bilinear bound.

Let~$q=(\log J)^{12}$. Decompose~$w=w_1+w_0+w_2$ in increasing spectral order of the unit-rate Neumann lattice Laplacian, with cuts at~$(aq)^{-2}$ and~$(q/a)^2$. Among lengths~$a\in[J^{1.02},J^{1.04}]$ at ratio~$q^3$ the middle bands are disjoint, so for one such length
\begin{equation}
\label{e.M9.band}
J^2\lVert\nabla w_0\rVert^2\le C\log q/\log J\,.
\end{equation}
It suffices to work with large~$J$, by the preceding constant bound. Let~$f'=w_1+w_2+w'$. Since~$w_0^{\mathrm t}\mathcal U w_0\le J^2w_0^{\mathrm t}(\Id-S)w_0$, the quadratic forms of~$Y$ on~$f$ and~$f'$ differ by at most~$C\sqrt{\log q/\log J}$. The spectral cuts give
\begin{equation}
\label{e.M9.cuts}
\lVert w_2\rVert+\lVert w'\rVert\le Ca/(qJ)\,,\qquad \lVert\nabla w_1\rVert+\lVert\nabla w_2\rVert\le C/J\,,\qquad \lVert\nabla^2 w_1\rVert\le C/(Jaq)\,.
\end{equation}
For the last bound reflect evenly across the faces at half-integers onto the doubled torus. The Laplacian on this subspace restricts to the Neumann Laplacian. The sum of the squared second-difference symbols is the square of its Fourier symbol, giving the bound also across the reflecting faces.

Choose real cutoffs~$\psi_i$ with~$\sum_i\psi_i^2=1$ supported in boxes of radius~$2a$, of Lipschitz constant~$C/a$ and with bounded overlap of the boxes~$Q_i'$ of radius~$5a$ with the same centers. One can normalize products of coordinate tents at spacing comparable to~$a$ by the square root of the sum of their squares. Let~$u_i$ be the mean on~$Q_i'$ of the gradient of the even extension of~$w_1$. By~\eqref{e.M9.cuts} and Poincar\'e,
\begin{equation}
\label{e.M9.slopes}
\sum_i a^3\lvert u_i\rvert^2\le C/J^2\,,\qquad \sum_i\lVert\nabla w_1-u_i\rVert_{Q_i'}^2\le C/(Jq)^2\,.
\end{equation}

Take the centered triangle wave with slopes~$\pm1$ of period~$2a/q^{1/3}$ and convolve with the rescaling to radius~$a/(10q^{2/3})$ of a fixed nonnegative smooth kernel of mass one supported in~$[-1,1]$. Denote the result by~$\varphi$. Then~$\lvert\varphi\rvert\le Ca/q^{1/3}$,~$\lvert\varphi''\rvert\le Cq^{2/3}/a$ and~$\lvert\varphi'\rvert\le1$ with equality outside a fraction~$O(q^{-1/3})$ of a period. For~$u_i\ne0$ take a phase~$\theta_i$ uniform over a period, and let
\begin{equation*}
b_i(x)=\psi_i(x)\lvert u_i\rvert\varphi(u_i\cdot x/\lvert u_i\rvert+\theta_i)\,,\qquad t_i(x)=\psi_i(x)\varphi'(u_i\cdot x/\lvert u_i\rvert+\theta_i)\,.
\end{equation*}
For~$u_i=0$ let~$b_i=0$ and~$t_i=\psi_i$. The local functions and their trial potentials are
\begin{equation}
\label{e.M9.localtests}
f_i=b_i+t_i(w_2+w')\,,\qquad \tilde w_i=b_i+t_iw_2\,,\qquad 1-Cq^{-1/3}\le\E_\theta\sum_i t_i^2\le1\,.
\end{equation}

\begin{lemma}
\label{l.M9.slopes}
Use means~$u_Q=(w_1+w_2)_Q$ and~$u_{i,Q}=(\tilde w_i)_Q$ for~$f'$ and~$f_i$, with corresponding residuals~$r_Q,r_{i,Q}$. Let~$t_{i,Q}$ be the value of~$t_i$ at a point of~$Q$ fixed before choosing the phases. Uniformly in the phases, with the multiplier at the initial point of each forward edge,
\begin{equation}
\label{e.M9.residuals}
\left\{
\begin{aligned}
&J^2\sum_i\lVert\nabla\tilde w_i-t_i\nabla(w_1+w_2)\rVert^2+\sum_{i,Q}\lVert r_{i,Q}-t_{i,Q}r_Q\rVert^2\le Cq^{-2/3}\,,\\
&\sum_{i,Q} J^3\bigl\lvert u_{i,Q+k}-u_{i,Q}-t_{i,Q}(u_{Q+k}-u_Q)\bigr\rvert^2\le C(1+\lvert k\rvert)^4q^{-2/3}\,.
\end{aligned}
\right.
\end{equation}
\end{lemma}

\begin{proof}
In~$\nabla b_i-t_i\nabla w_1$ the three errors are bounded on~$Q_i'$ by the gradient oscillation in~\eqref{e.M9.slopes}, by~$C\lvert u_i\rvert q^{2/3}/a$ from the change of slope along one edge and by~$C\lvert u_i\rvert q^{-1/3}$ from the cutoff. Their joint norm is at most~$Cq^{-1/3}/J$. The additional term in differentiating~$t_iw_2$ is bounded in joint norm by~$Cq^{2/3}\lVert w_2\rVert/a\le Cq^{-1/3}/J$. This proves the gradient bound.

On~$Q$ apply Poincar\'e to~$\tilde w_i-t_{i,Q}(w_1+w_2)$. The change from~$t_i$ to~$t_{i,Q}$ on the gradients, and on the remaining term~$t_i w'$, contributes at most~$CJq^{2/3}/a\le Cq^{-1/3}$ in the joint residual norm, by bounded overlap. The same calculation on two adjacent boxes bounds the joint norm of their mean differences multiplied by~$J^{3/2}$. Along a translated coordinate path to~$Q+k$, the vector of multipliers over~$i$ differs from its initial value by at most~$C(1+\lvert k\rvert)Jq^{2/3}/a$ in Euclidean norm. Multiply by the adjacent differences in~\eqref{e.M9.means} for~$w_1+w_2$ and sum over at most~$\lvert k\rvert_1$ steps. Squaring proves the last estimate.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{l.M9.symmetric}]
Use~$\tilde w_i$ in~\eqref{e.M1.general.minimum}. By~\eqref{e.M9.residuals},~$\sum_i t_i^2\le1$ and~\eqref{e.M9.band}, the sum of gradient energies is at most
\begin{equation*}
J^2 w^{\mathrm t}(\Id-S)w+C\bigl(q^{-1/3}+\sqrt{\log q/\log J}\bigr)\,.
\end{equation*}
The bands are orthogonal for the Neumann lattice Laplacian but not for~$\Id-S$, so this bound includes the cross term with~$w_0$. It is at most~$2(J^2w_0^{\mathrm t}(\Id-S)w_0)^{\nf12}(J^2w^{\mathrm t}(\Id-S)w)^{\nf12}\le C\sqrt{\log q/\log J}$, by Cauchy--Schwarz,~\eqref{e.M9.band} and~$J^2w^{\mathrm t}(\Id-S)w\le1$. For the other term~$f_i-\tilde w_i=t_iw'$. On each nonzero block~$\mathcal P_{QQ'}$ replace both multipliers by~$t_{i,Q}$. Since~$\mathcal P$ has range~$CJ$, the error summed over~$i$ is at most~$C(Jq^{2/3}/a)\lVert w'_Q\rVert\lVert w'_{Q'}\rVert$. There are boundedly many neighbors. The block pairings can have either sign, so we average the phases before estimating them. By~\eqref{e.M9.localtests} the coefficient~$\E_\theta\sum_i t_{i,Q}^2$ differs from one by at most~$Cq^{-1/3}$. Thus the averaged mass is~$(w')^{\mathrm t}\mathcal P w'+O(q^{-1/3})$, retaining the actual matrix~$\mathcal P$. We obtain
\begin{equation}
\label{e.M9.localenergy}
\E_\theta\sum_i f_i^{\mathrm t}\mathcal U f_i\le1+C\bigl(q^{-1/3}+\sqrt{\log q/\log J}\bigr)\,.
\end{equation}

Apply~\eqref{e.M1.cells} to~$f'$ and~$f_i$ with the means of Lemma~\ref{l.M9.slopes}. Including~$w_2$ in the means keeps~\eqref{e.M9.means} valid for~$f'$ even though~$\lVert w_2\rVert$ may be large. At offset~$k$ replace each residual and each scaled mean difference for~$f_i$ by~$t_{i,Q}$ times the corresponding one for~$f'$. At~$Q+k$ first move~$t_{i,Q+k}$ to~$t_{i,Q}$, with vector norm error at most~$C(1+\lvert k\rvert)q^{-1/3}$. By~\eqref{e.M9.residuals} and Cauchy--Schwarz the total error at this offset is at most~$C(1+\lvert k\rvert)^{4-200}q^{-1/3}$, including the products of two errors. The remaining terms of~\eqref{e.M1.cells} have coefficient~$\sum_i t_{i,Q}^2$. Averaging and summing the offsets gives
\begin{equation*}
\biggl\lvert (f')^{\mathrm t}Y f'-\E_\theta\sum_i f_i^{\mathrm t}Y f_i\biggr\rvert\le Cq^{-1/3}\,.
\end{equation*}
Every~$f_i$ is supported in radius~$2a\le J^{1.05}$. Apply the local hypothesis and~\eqref{e.M9.localenergy}, then add back the discarded band. Since~$e\le1$,
\begin{equation*}
\lvert f^{\mathrm t}Y f\rvert\le e+C\bigl(q^{-1/3}+\sqrt{\log q/\log J}\bigr)\le e+C(\log J)^{-0.47}\,.
\end{equation*}
Symmetry gives the relative norm bound on the complement of the constants.
\end{proof}

\subsection{Continuation on a subcube}
\label{ss.M9.subcube}

We return to the induction step. A change of grid is needed because the continuation keeps its initial grid, and is estimated by Lemma~\ref{l.M1.grid}.

Fix~$j\ge1$ and assume Theorem~\ref{t.induction} at every preceding level. The preceding length is~$J_-=J_{j-1}$ and~$\tau=J^{-2}$. Put~$\Theta_{\rm sel}\coloneqq C_{\rm sel}\log J$. For each site of~$\Lambda$ take a subcube of side~$\lceil J^{80}\rceil$ centered there and shifted inwards at the physical faces. Use the same Gaussian paths inside, with independent site blocks of the required variance at the artificial faces. Every site within~$10J^{60}$ of the center is at distance at least~$J^{80}/5$ from the artificial faces. Use a grid of level~$j$ on the subcube agreeing with the prescribed one away from the cuts, by joining a short end interval to its neighbor and dividing again if needed.

We use a tilde on the shifted resolvent and on every quantity formed from it when the input is changed by the correction.

\begin{lemma}
\label{l.M9.corrected}
On each prescribed subcube, outside probability~$e^{-4\Theta_{\rm sel}}+\exp(-J_-^{0.00002})$, a correction~$V$ as in~\eqref{e.M9.support} chosen at~$s_{J_-}$ gives a shifted resolvent~$\tilde G$ of~$H^\Lambda_{s_J}-V$ on that subcube at~$E$, with
\begin{equation}
\label{e.M9.corrected}
\left\{
\begin{aligned}
&\lVert\tilde{\mathcal C}-\tilde{\mathcal U}\rVert_{\tilde{\mathcal U}}\le\mathsf e_{j-1}+C(J_-^{-0.1}+J^{-0.4})\,,\\
&\lVert\tilde{\mathcal F}-\tilde{\mathcal F}^{\mathrm t}\rVert\le C(J^{-\gamma_2}+J_-^{-0.1})\,,\qquad \tau\lVert\tilde X^+-K_{s_J}^+\rVert=o_M(1)\,,\\
&\tau\lVert\tilde X^{++}-K_{s_J}^{++}\rVert\le C((J_-/J)^2+J_-^{-0.1})\,.
\end{aligned}
\right.
\end{equation}
The displacement errors are~$o_M(1)$ and~\eqref{e.longprofile} holds from~$J_-$ at all the chosen orders. The bounds in~(G2) on boxes of sides at least~$\ell_{J_-}$ are at most~$\mathsf a_{j-1}+CJ_-^{-0.1}$.
\end{lemma}

\begin{proof}
The subcube has side~$n'\ge J$ between~$J_-^{90}$ and~$J_-^{B^3}$, and~$M,\log(n'+M)\le J_-^{\nu_0}$ for large~$M$. At~$s_{J_-}$ take the event that the input satisfies~(G1)--(G3) at~$E$, for a datum at level~$j-1$ with one grid, and intersect it with its conjugate. The block bounds give~$\lVert G_{s_{J_-}}\rVert\le J_-^{2+\nu_0/2}$ by the imaginary part of its inverse. The same-sign comparison and Lemma~\ref{l.M1.recover} give~\eqref{e.M9.factors}, since the root mean square on cells controls~$\lVert\T-\Id\rVert$ and the reference inverse in~\eqref{e.forms} is bounded. Apply Lemma~\ref{l.M9.smoothing} with~$J_+=J$,~$b'=101$ and~$D_{\rm out}=1$, using the choice of~$D_0$ also for the conjugate event. The intersection with~\eqref{e.M9.antisymmetric} has probability at least~$9/10$ and depends only on the input at~$s_{J_-}$.

Since~$\Theta_{\rm sel}\le J_-$, apply Lemma~\ref{l.M9.selection} with~$u=\Theta_{\rm sel}$, relaxing the preceding bounds by~$J_-^{-90}$, including the empirical tests on all the boxes and~\eqref{e.M9.antisymmetric}. The bounds in~(G1)--(G3) are tests of that lemma and have this room within Definition~\ref{d.initial}. Conditionally on the input, use Proposition~\ref{p.propagation} for the corrected matrix on the same increments up to~$s_J$. Its comparison with the deterministic continuation gives the second line of~\eqref{e.M9.corrected} for the antisymmetric part, and the same-sign estimate gives the third line. Proposition~\ref{p.longprofile} gives the stated profiles since~$J\ge J_-^{40}$, and changes each block by at most~$J_-^{-1/4}$. In particular
\begin{equation}
\label{e.M9.diagonal}
\Im\tilde G_{xx}\succeq J_-^{-2\nu_0}\Id\,,\qquad \lVert\tilde G_{xx}\rVert\le J_-^{2\nu_0}\,.
\end{equation}
Thus even the reciprocal trace changes by at most~$CJ_-^{-1/4+4\nu_0}$, giving the empirical assertion.

On the old grid with the current trace the relative error is at most~$\mathsf e_{j-1}+J_-^{-90}+CJ_-^{-0.1}$ by Proposition~\ref{p.propagation}. This uses the exact non-increase in Proposition~\ref{p.M1.nonincrease}. The empirical estimate bounds the root mean square on both grids. Apply Lemma~\ref{l.M1.grid} with~$R=3\ell_J$ and~$h=J$, and Lemma~\ref{l.M1.recover}, to obtain the first line of~\eqref{e.M9.corrected} and the remaining opposite-sign bound.
\end{proof}

\subsection{Removing the correction}
\label{ss.M9.removal}

Work on the intersection of the events of Lemmas~\ref{l.M9.directions} and~\ref{l.M9.corrected} on a subcube. We use the first under the marginal law of the unmodified matrix. In this subsection~$\Lambda$ denotes that subcube. The norm of~$V$ can be large. We first keep the trace~$\tilde g$ in the shift and invert on the support of~$V$. We then solve for the new trace in a ball in the site~$\ell^2$ norm.

\begin{lemma}
\label{l.M9.removal}
At~$E$ the positive branch~$G$ on the original subcube exists. For~$p_J$ of order~$q_{\rm mid}$, and for either the conjugate or the repeated pair,
\begin{equation}
\label{e.M9.removal}
\left\{
\begin{aligned}
&\lVert G_{xy}\rVert\le J^{\gamma_1}p_J(x,y)\,,\qquad (\Im G)_{xx}\succeq J^{-\gamma_1}\Id\,,\\
&\bigl\lVert(\lVert G_{xx}-\tilde G_{xx}\rVert)_x\bigr\rVert_2\le J^{1/2+\gamma_1}\,,\qquad \tau\lVert X-\tilde X\rVert\le J^{-1/2+\gamma_1}\,.
\end{aligned}
\right.
\end{equation}
On the full orbital space~$\Im G\succeq J^{-6\gamma_1}\Im G^0$.
\end{lemma}

\begin{proof}
\emph{Step 1.} Let~$G'=(H^\Lambda_{s_J}-E-\tau\diag(S\tilde g))^{-1}$ and~$\Upsilon=(G^0)^{-1}-(G')^{-1}$. By~\eqref{e.M9.diagonal} we have~$\lVert\Upsilon\rVert\le C\tau J_-^{2\nu_0}$. For~$r_x=\max(\lVert P_xG'\rVert,\lVert G'P_x\rVert)$ the two Ward identities give
\begin{equation*}
r_x^2\le J^2 J_-^{2\nu_0}\lVert(\Im G')_{xx}\rVert\le J^2 J_-^{2\nu_0}\bigl(J^\gamma+C\lVert\Upsilon\rVert J^{1+\gamma/2}r_x\bigr)\,.
\end{equation*}
Indeed~$G'-G^0=G'\Upsilon G^0=G^0\Upsilon G'$ and the scalar Ward identity and~\eqref{e.M9.directions} bound the row and column norms of~$G^0$ by~$CJ^{1+\gamma/2}$. Solving the quadratic inequality using~\eqref{e.M9.separation} gives~$r_x\le J^{1+\gamma}$. The same identity on a block gives~$\lVert G'_{xy}\rVert\le J^{3\gamma}$. Conversely~$G^0=(\Id-G^0\Upsilon)G'$ and~$\lVert G^0\rVert\le CJ^2$. Comparing the two imaginary quadratic forms, with the Ward identity in the order~$\Im G^0=(\Im z_*)(G^0)^*G^0$, gives~$\Im G'\succeq J^{-\gamma}\Im G^0$, since the weight in the Ward identity for~$G'$ is at least~$\tau J_-^{-2\nu_0}$.

\smallskip

\emph{Step 2.} Restricted to~$\mathcal A$ define the matrix
\begin{equation}
\label{e.M9.supportinverse}
\Psi=(\Id+V\tilde G_{\mathcal A\mathcal A})^{-1}V=V-VG'_{\mathcal A\mathcal A}V\,,\qquad G'=\tilde G-\tilde G\Psi\tilde G\,,
\end{equation}
extending~$\Psi$ by zero in the last formula. The inverse exists since~$(G')^{-1}=\tilde G^{-1}+V$, and~$\lVert\Psi\rVert\le J^{4\gamma}$ by Step~1,~\eqref{e.M9.support} and~\eqref{e.M9.separation}. To see its decay, take~$x,y\in\mathcal A$ at distance~$a>4\lvert\mathcal A\rvert$. Join points of~$\mathcal A$ at distance at most~$a/(2\lvert\mathcal A\rvert)$ and let~$P'$ project onto the component of~$x$. It excludes~$y$ and commutes with~$V$. Thus
\begin{equation*}
[P',\Psi]=-\Psi[P',\tilde G_{\mathcal A\mathcal A}]\Psi\,.
\end{equation*}
Each nonzero block of the middle factor has norm at most~$CJ_-^{25}(2\lvert\mathcal A\rvert)^{q_{\rm mid}+2}p_J(x,y)$ by the separation of components. For shorter distances use~$\lVert\Psi\rVert$ directly. By~\eqref{e.M9.separation} and the longest of the three distances in~\eqref{e.M9.supportinverse},
\begin{equation*}
\lVert\Psi_{xy}\rVert\le J^{11\gamma}p_J(x,y)\,,\qquad \lVert G'_{xy}\rVert\le J^{16\gamma}p_J(x,y)\,.
\end{equation*}

The matrix with entries~$p_J(x,y)^2$ has row sums at most~$CJ^2$ and columns of Euclidean norm at most~$C\sqrt J$ by summing shells in dimension three. Using~$\lVert\Psi\rVert$ in~\eqref{e.M9.supportinverse}, we obtain
\begin{equation}
\label{e.M9.fixedshift}
\bigl\lVert(\lVert G'_{xx}-\tilde G_{xx}\rVert)_x\bigr\rVert_2\le J^{1/2+10\gamma}\,,\qquad \lVert X'-\tilde X\rVert\le J^{3/2+30\gamma}\,,
\end{equation}
where~$X'$ is formed with~$G'$ in either pair. Indeed each diagonal term uses~$p_J(x,u)p_J(x,u')$ with~$u,u'\in\mathcal A$, of norm at most~$C\sqrt J$ in~$x$. For a term linear in the change of inverse, the squared Hilbert--Schmidt norm on site space, apart from the prefactors, is bounded by
\begin{equation*}
\sum_{x,y}p_J(x,u)^2p_J(x,y)^2p_J(u',y)^2\le CJ^3\,.
\end{equation*}
This uses two column norms and the row-sum bound between them. The quadratic term uses two products as on the diagonal, giving~$CJ$ before squaring. The normalized orbital trace is bounded by the product of block norms. The powers of~$J_-$ and the sums over at most four support indices fit in~\eqref{e.M9.separation}.

\smallskip

\emph{Step 3.} For a trial trace~$\tilde g+w$,~$\lVert w\rVert_2\le J^{1/2+12\gamma}$, expand the inverse from~$G'$ with insertions~$\tau\diag(Sw)$. The longer of the two distances gives
\begin{equation}
\label{e.M9.profileproduct}
p_J(x,u)p_J(u,y)\le C p_J(x,y)\bigl(p_J(x,u)+p_J(u,y)\bigr)\,.
\end{equation}
Since~$\lVert p_J(x,\cdot)\rVert_2\le CJ$, the series in each block is dominated by a geometric series with ratio at most
\begin{equation*}
CJ^{16\gamma}\tau J\lVert w\rVert_2\le J^{-1/2+30\gamma}\,.
\end{equation*}
Multiplication in finite volume identifies its sum as the inverse. This argument needs no small operator norm of the first insertion.

The trial blocks differ from those of~$G'$ by at most~$J^{-1/2+50\gamma}p_J(x,y)$. Summing~$p_J^2$ in either variable bounds the change in the trace derivative~$\tau X^{++}(w)S$ from~$\tau X'^{++}S$ by~$J^{-1/2+70\gamma}$. By~\eqref{e.M9.corrected} and~\eqref{e.M9.fixedshift} the latter has norm~$o_M(1)$. The trial trace map minus~$\tilde g$ has derivative of norm below~$1/2$ and value at zero bounded by~$J^{1/2+10\gamma}$ in~$\ell^2$. Hence it contracts the ball into itself. At its fixed point the diagonal imaginary blocks are positive by Step~1 and~\eqref{e.M9.directions}. The repeated inverse exists, so Proposition~\ref{p.stability} identifies the positive branch.

Finally the single resolvent identity bounds~$\lVert G_{xx}-G'_{xx}\rVert$ by~$CJ^{34\gamma}\tau\sum_u p_J(x,u)^2\lvert(Sw)_u\rvert$. Its~$\ell^2$ norm is at most~$CJ^{34\gamma}\lVert w\rVert_2$. Together with~\eqref{e.M9.fixedshift} and the block estimate of the series this proves~\eqref{e.M9.removal}. Repeat the reverse Ward comparison of Step~1 with~$G$ in place of~$G'$ and~$J^{\pm\gamma_1}$ for the trace bounds to obtain the last assertion.
\end{proof}

\subsection{Tails and changes of spectral parameter}
\label{ss.M9.tails}

We use two elementary facts about multiplication of matrix entries by functions of a coordinate difference. If~$\psi$ is smooth and compactly supported, multiplication by~$\psi((x_i-y_i)/a)$ has operator norm on matrices at most~$C\lVert\hat\psi\rVert_1$, uniformly in~$a$. Indeed Fourier inversion expresses it as an integral of diagonal unitary conjugations. This also applies to products in the three coordinates, and to smooth functions which vanish near zero and agree with~$u^{-k}$ for~$\lvert u\rvert\ge1$,~$k\ge1$, since the function and its derivative belong to~$L^2$. For the reference matrices we use the walk estimate of Lemma~\ref{l.M1.walk}. For~$h\asymp J\le n$ it gives
\begin{equation}
\label{e.M9.walk}
\lvert K_s(z_1,z_2)_{xy}\rvert\le C(1+\lvert x-y\rvert_\infty)^{-1}\exp(-c\lvert x-y\rvert_\infty/J)\,,
\end{equation}
also for~$((1+J^{-2})\Id-S)^{-1}$ by taking the real reference at~$s=(1+J^{-2})^{-1}$ and dividing it by~$1+J^{-2}$.

\begin{lemma}
\label{l.M9.tails}
Under the hypotheses of Lemma~\ref{l.M9.removal}, both absolute block sums of~$G$ beyond~$J^{1+\gamma_4/10}$ are at most~$n^{-N}$ at every prescribed precision, where~$n\le J^{B^3}$ is the side of the full cube. The displacement errors are~$o_M(1)$, the three quantities in~(G2) are at most
\begin{equation}
\label{e.M9.empirical}
\mathsf a_{j-1}+C(J_-^{-0.1}+J^{-0.0001})\,,
\end{equation}
and on the new grid the changes from the corrected matrix satisfy
\begin{equation}
\label{e.M9.formchange}
\lVert\mathcal C-\tilde{\mathcal C}\rVert+\lVert\mathcal U-\tilde{\mathcal U}\rVert+\lVert\mathcal F-\tilde{\mathcal F}\rVert\le CJ^{-0.35}\,.
\end{equation}
\end{lemma}

\begin{proof}
The factor~$(2\lvert\mathcal A\rvert)^{q_{\rm mid}+2}$ used in Lemma~\ref{l.M9.removal} need not fit in~\eqref{e.M9.separation} at the higher orders required for the tails. Join support points at distance at most~$J^{1/2}$. The components have diameter at most~$\lvert\mathcal A\rvert J^{1/2}\le J^{0.6}$. The part~$\Upsilon'$ of~$\tilde G_{\mathcal A\mathcal A}$ between components has norm at most~$C\lvert\mathcal A\rvert J_-^{25}J^{-1/4}\le J^{-1/5}$ by the middle profile. Omitting this part in~\eqref{e.M9.supportinverse} gives a matrix~$\Psi_0$ diagonal in the components, with
\begin{equation*}
\Psi_0=(\Id-\Psi\Upsilon')^{-1}\Psi\,,\qquad \lVert\Psi_0\rVert\le2J^{4\gamma}\,,\qquad
\Psi=(\Id+\Psi_0\Upsilon')^{-1}\Psi_0\,.
\end{equation*}
Expand the last inverse with ratio at most~$J^{-0.1}$. Since~$n\le J^{B^3}$, a fixed number of terms suffices for every prescribed precision, allowing also the two outside factors in~\eqref{e.M9.supportinverse} and a factor~$n^3$ for passing from norm to absolute sums.

In the retained terms truncate the factors of~$\tilde G$ at~$J^{1+\gamma_4/100}$ using~\eqref{e.longprofile} at a sufficiently high order. The remaining products have range at most~$J^{1+\gamma_4/20}$. Thus~$G'$ has both tails to the required precision at this radius. In the trial series of Lemma~\ref{l.M9.removal} truncate the number of terms by its geometric block bound and then each factor~$G'$ by these tails. The range is at most~$J^{1+\gamma_4/10}$. In choosing the orders we first fix the number of trial terms, then the accuracy and number of support terms, and only then the further profile order. All retained products have fixed length and factors bounded by fixed powers of~$n$.

Multiply the difference of the two-resolvent matrices in~\eqref{e.M9.removal} by the pure displacement of order~$200$ with a smooth cutoff at~$2J^{1+\gamma_4/4}$. The normalized bound is~$CJ^{-1/2+\gamma_1+200\gamma_4/4}=o(1)$ by the multiplier estimate. Beyond this cutoff the two tail estimates absorb even~$n^{200}$. The corrected displacement errors tend to zero by Lemma~\ref{l.M9.corrected}.

The boxes have volume at least~$J^{1.8}$, so~\eqref{e.M9.removal} gives a root mean square change at most~$J^{-0.4+\gamma_1}$ for their diagonal blocks. Taking reciprocals of imaginary traces loses at most~$J^{4\gamma_1}$. Interpolate with the sup bound~$2J^{2\gamma_1}$ on the differences, raising the root mean square bound to the power~$2/1000$. The positive part is a contraction. This gives~\eqref{e.M9.empirical} by Lemma~\ref{l.M9.corrected}. The same root mean square bound on the new cells gives~$\lVert\T-\tilde{\T}\rVert\le CJ^{-0.4+\gamma_1}$. The inverses in~\eqref{e.forms} for~$\mathcal F$ are bounded by perturbing from the reference, by~\eqref{e.M9.corrected} and~\eqref{e.M9.removal}. Indeed, at the real reference,
\begin{equation}
\label{e.M9.referenceinverse}
(\Id+\tau K_{s_J}^+(\Id-S))^{-1}=(\Id-s_JS)((1+\tau)\Id-S)^{-1}\,,\qquad \bigl\lVert(\Id+\tau K_{s_J}^+(\Id-S))^{-1}\bigr\rVert\le1\,.
\end{equation}
For~$\mathcal U$ use
\begin{equation}
\label{e.M9.factor}
\tau(\Id-S+\tau\mathcal P)^{-1}=\bigl[\Id+\tau((1+\tau)\Id-S)^{-1}(\mathcal P-\Id)\bigr]^{-1}\tau((1+\tau)\Id-S)^{-1}\,.
\end{equation}
The inverse identity now gives~\eqref{e.M9.formchange}.
\end{proof}

We pass between cubes at the common parameter~$E+\ii J^{-10}$. This avoids having to know that the real solution already exists on the full cube. We record the estimates for the changes of parameter in both directions.

\begin{lemma}
\label{l.M9.change}
Let~$n\le J^{B^3}$ be the side of the full cube. Suppose at~$s_J$, on a cube of side at most~$n$, a single upper parameter within~$CJ^{-10}$ of~$E$, or~$E$ itself on the positive branch, satisfies the block bounds of~\eqref{e.M9.removal} up to fixed factors, both normalized two-resolvent errors in operator norm are~$o_M(1)$ and the trace error on grid cells is~$o_M(1)$ in root mean square. Assume bounded displacement errors and bounds~$n^{-N_0}$ on both absolute block sums beyond the smaller radius of one of the pairs below, with~$N_0$ sufficiently large for the desired precision~$N$. Then the positive branch exists at~$E$, and the block profile persists up to a fixed factor there, at upper parameters within~$CJ^{-10}$ of~$E$ and at their adjoints. Both sums are at most~$n^{-N}$ at the larger radius, for the pairs~$(J^{1+\gamma_4/10},J^{1+\gamma_4/5})$ and~$(J^{1+\gamma_4/5},J^{1+\gamma_4/4})$. The displacement errors change by~$o(1)$.
\end{lemma}

\begin{proof}
Lemma~\ref{c.endnorm} applies at the old parameter, since the repeated matrix has~$\lVert\tau X^{++}S\rVert\le1/2$. If the old parameter is~$E$, Proposition~\ref{p.stability} and the invertibility of the trace Jacobian identify the branch with its continuous extension from positive height. At~$E+\ii\varepsilon$ for small~$\varepsilon>0$ the bounds required by Proposition~\ref{p.paramchange} still hold, since they are strict here, and its estimates pass to the limit~$\varepsilon\downarrow0$. Apply Proposition~\ref{p.paramchange}, also with new imaginary part zero. The trace and block changes are at most~$J^{-7}$ and the unnormalized changes of~$X$ for either sign are at most~$J^{-5}$. The diagonal change~$\Upsilon$ in the matrix being inverted is of norm at most~$CJ^{-9}$. By~\eqref{e.M9.profileproduct} and the shell bound~$\sum_y p_J(x,y)\le CJ^{5/2}$ at the middle order,
\begin{equation*}
\lVert(G(\Upsilon G)^a)_{xy}\rVert\le CJ^{\gamma_1}p_J(x,y)\bigl(CJ^{\gamma_1+5/2}\lVert\Upsilon\rVert\bigr)^a\,.
\end{equation*}
The ratio is at most~$J^{-6}$ also in the absolute block-sum norms. Keep~$\lceil(N+4)B^3/6\rceil$ terms, increasing~$N$ for subsequent uses. Replacing the factors by their truncations at the old radius gives the asserted tails because this fixed multiple of the old radius fits inside the new one. The reference changes by at most~$CJ^{-6}$ by the inverse identity and the bulk derivative of~$\msc$. The smooth multiplier argument of Lemma~\ref{l.M9.tails} gives a normalized change at most~$CJ^{-7+200\gamma_4/4}$ on the cutoff, and the tails and~\eqref{e.M9.walk} control its complement. Changing the normalizing length by the factor~$1+O(J^{-8})$ is harmless for bounded displacement errors.
\end{proof}

For the comparisons below, the same argument gives changes in operator norm of at most~$CJ^{-6}$ in~$\mathcal F,\mathcal C$ and in the expression for~$\mathcal U$ in~\eqref{e.forms}, using the respective traces in the transforms. Indeed the scalar coefficient in~$\T$ changes by~$O(J^{-8})$, the trace by~$O(J^{-7})$, and~\eqref{e.M9.factor} has bounded factors.

For a nearby mixed pair the compensating diagonal has norm~$O(J^{-8})$ since~$\lvert\alpha_\tau\rvert\le CJ^{-8}$ and the cell means of~$v$ are bounded. A relative estimate requires the cancellations used below.

\subsection{Passage to the full cube}
\label{ss.M9.full}

We use Lemma~\ref{l.M2.agreement}. Both the conductance rows and the Hamiltonian rows must agree in the common interior.

\begin{lemma}
\label{l.M9.full}
For~$j\ge1$, assuming Theorem~\ref{t.induction} below~$j$, outside probability~$o(n^{-D_{\rm raw}})$ the full cube satisfies~(G1),~(G2) with the bound~\eqref{e.M9.empirical},~$\lVert\mathcal C^0-(\mathcal C^0)^{\mathrm t}\rVert\le CJ^{-4\gamma_3}$, the bounds~$n^{-N}$ on both absolute block sums of~$G_{s_J}$ beyond~$J^{1+\gamma_4/4}$ and the vanishing displacement estimates. For every real~$f$ supported in a box of radius~$J^{1.05}$,
\begin{equation}
\label{e.M9.supported}
\bigl\lvert f^{\mathrm t}(\mathcal C-\mathcal U)f\bigr\rvert\le\bigl(\mathsf e_{j-1}+C(J_-^{-0.1}+J^{-0.2})\bigr)f^{\mathrm t}\mathcal U f\,.
\end{equation}
Here~$J_-=J_{j-1}$.
\end{lemma}

\begin{proof}
\emph{Step 1.} Take the events of Lemmas~\ref{l.M9.directions} and~\ref{l.M9.corrected} for the at most~$n^3$ subcubes. Also require~$\lVert H^\Lambda_{s_J}\rVert\le J^{\nu_0/2}$ on them and on the whole cube. Gaussian nets and bounded degree give this last bound outside every fixed inverse power of~$n$. The total failure is~$o(n^{-D_{\rm raw}})$ by the choices of~$D_1,C_{\rm sel}$, since~$\log n\le B^4\log J_-$. The earlier probabilities were used only to obtain a probability greater than~$1/4$ in Lemma~\ref{l.M9.selection}. On this intersection Lemmas~\ref{l.M9.removal} and~\ref{l.M9.tails} apply on each subcube, with the precision required by both uses of Lemma~\ref{l.M9.change}.

Use Lemma~\ref{l.M9.change} on the subcubes to pass to~$E+\ii J^{-10}$. At this parameter the full solution exists without a prior estimate on its trace. Lemma~\ref{l.M2.agreement} applies with the subcube sites at distance at least two from every artificial face, since both sets of rows agree there. It transfers the diagonal, block and profile bounds and both absolute tails to the whole cube. We take the precision large enough to absorb~$n^3$ for absolute sums and the inverse of the smallest value of the fixed middle profile. Divide each product box in~(G2) exactly into products of intervals with lengths in~$[\ell_J,2\ell_J]$. Each product lies in the region of agreement of a single subcube. Adding the corresponding powers of the empirical norms with weights equal to the volume fractions keeps the coefficient of~$\mathsf a_{j-1}$ in~\eqref{e.M9.empirical} equal to one.

\smallskip

\emph{Step 2.} Tile at side comparable to~$J^8$. Neighboring tiles lie in a common subcube's region of agreement. The reference kernels agree there to every polynomial precision by their series in~$S$, since contributing walks must reach the cut for a difference to occur. For non-neighbors use the tails and~\eqref{e.M9.walk}, taking the precision large enough also for the displacement factors. The block Schur bound multiplies only vanishing errors by the fixed number of neighbors. Thus the normalized conjugate error in operator norm and the displacement errors are~$o_M(1)$, and the normalized repeated error is at most
\begin{equation*}
C\bigl((J_-/J)^2+J_-^{-0.1}+J^{-0.4}\bigr)\le M^{-0.43}\,.
\end{equation*}
The repeated inverse bound follows from the first assertion of Lemma~\ref{c.endnorm}. Lemma~\ref{l.M9.change} on the whole cube now permits a return to~$E$ and a change to the prescribed nearby parameters. This gives the real branch and the claimed block, empirical and displacement bounds with their stated margins. In particular~$CJ^{\gamma_1}p_J$ at the middle order is below~$J^{\nu_0/2}p_J$ at order~$q_0$ for large~$M$ by the fixed-order profile comparison.

\smallskip

\emph{Step 3.} At the common positive parameter truncate the shifted resolvents at~$J^{1+\gamma_4/5}$, and~$\tau((1+\tau)\Id-S)^{-1}$ at~$J^2$ by~\eqref{e.M9.walk}. For the bounded inverses in~\eqref{e.forms} and~\eqref{e.M9.factor} use the polynomials of degree~$O_N(\log n)$ in the proof of Lemma~\ref{l.M9.locality}. Each retained product has range~$O_N(J^2\log n)$ and sees the same grid, trace and inverse to the chosen precision in a box of radius~$10J^9$ about the center. The entries of~$\tau((1+\tau)\Id-S)^{-1}$ there agree up to~$e^{-cJ^{78}}$, since in its series in~$S$ a walk reaching the cut has length at least~$J^{80}/6$. Thus~$\mathcal C,\mathcal F$ and the expression for~$\mathcal U$ agree there to every prescribed polynomial precision. Returning to~$E$ on both cubes changes these restrictions by at most~$CJ^{-5}$. Tiling as in Step~2 and using~\eqref{e.M9.corrected} and~\eqref{e.M9.formchange} gives
\begin{equation}
\label{e.M9.realordinary}
\lVert\mathcal C-\mathcal C^{\mathrm t}\rVert\le C(J^{-\gamma_2}+J_-^{-0.1}+J^{-0.35})\le CJ^{-4\gamma_3}\,.
\end{equation}

For~$f$ in the statement use~\eqref{e.M2.poincare} with~$r=J$ on a fixed enlargement with a positive fraction outside the support. Since~$f$ vanishes there,~$\lVert f\rVert^2\le CJ^{0.1}f^{\mathrm t}\mathcal U f$ by~\eqref{e.M1.comparable}. Copy~$f$ to the corresponding subcube. By~\eqref{e.M9.formchange}, the comparison of restrictions and the two returns to~$E$, each change of a quadratic form, including the comparison energy itself, is at most~$CJ^{-0.35}\lVert f\rVert^2$. The first line of~\eqref{e.M9.corrected} therefore gives~\eqref{e.M9.supported}, since~$\mathsf e_{j-1}\le1$. In this step the error in the energy is additive. A comparison of the two energies just up to a fixed factor would multiply~$\mathsf e_{j-1}$ at each level.
\end{proof}

\subsection{The initial level and the event at the new length}
\label{ss.M9.endpoint}

We have so far obtained the ordinary norm estimates for~$j\ge1$ assuming Theorem~\ref{t.induction} at smaller levels. We next obtain the corresponding estimates at~$j=0$ and specify the event on which we use independent replacement. It is important that this event be defined using only the actual matrix at~$s_J$.

\begin{lemma}
\label{l.M9.base}
At~$J=J_0$, outside probability~$o(n^{-D_{\rm raw}})$, items~(G1)--(G3) hold, the displacement errors tend to zero and~\eqref{e.M9.realordinary} and the tail estimates hold with~$J_-=J_0^{1/B}$.
\end{lemma}

\begin{proof}
Here~$\log(n+1)=O_B(M^{0.9})\le M^{0.95}$. Proposition~\ref{p.everylength} at~$J_0$ gives the real estimate on the prescribed grid and the pointwise trace bound, with error~$M^{-0.47}$. To control the diagonal excesses, start at~$M^b$ by Proposition~\ref{p.initial} on the same cube, outside probability~$(n+M)^{-D_{\rm raw}-10}$ plus the conditional failure of the continuation. The block change up to~$s_{J_0}$ is at most~$(M^b)^{-1/4}$, by Propositions~\ref{p.propagation} and~\ref{p.longprofile}, so both excesses vanish by the choice of~$C_{\rm emp}$. Gaussian nets give the Hamiltonian bound. This proves~(G1)--(G3) since both error bounds start at~$2M^{-0.46}$.

Apply Proposition~\ref{p.everylength} also at~$J_-=J_0^{1/B}\ge M^b$ on this cube. The hypotheses of Lemma~\ref{l.M9.smoothing} hold as in Lemma~\ref{l.M9.corrected}, now with side exponent~$B^3$. Take~$D_{\rm out}>D_{\rm raw}+1$ and the input confidence of Proposition~\ref{p.everylength} correspondingly large. This choice is independent of the use at exponent one on subcubes. Continue from~$J_-$ to~$J_0$ on the same increments. Proposition~\ref{p.propagation} and~\eqref{e.M9.antisymmetric} give
\begin{equation*}
\lVert\mathcal F-\mathcal F^{\mathrm t}\rVert\le C(J_0^{-\gamma_2}+J_-^{-0.1})\,.
\end{equation*}
The transfer matrix does not depend on the grid, so multiplying on both sides by the bounded real transform and its transpose gives~\eqref{e.M9.realordinary}. Since~$J_0\ge J_-^{40}$ the displacement errors vanish. The profiles of Proposition~\ref{p.longprofile} at the middle and further orders give~\eqref{e.M9.removal} for the block bounds and the tails at radius~$J_0^{1+\gamma_4/10}$, using~\eqref{e.M9.separation}. All single-parameter estimates here can be taken with arbitrarily high fixed polynomial confidence. We have used no count at level zero.
\end{proof}

For the parameters of~$Z$ take the following event at~$s_J$ and intersect it with its image under conjugation. Require the conclusions of Lemma~\ref{l.M9.full} at positive levels, or of Lemma~\ref{l.M9.base} at level zero. Include the small normalized conjugate error in operator norm, the repeated inverse bound, the bounds~\eqref{e.M9.factors} and the middle profiles used in their proofs. Include also the comparisons of Proposition~\ref{p.paramchange} and Lemma~\ref{l.M9.change} for the nearby parameters, with the two tails at the initial precisions for Lemma~\ref{l.M9.locality}(ii) and the bounded factors~\eqref{e.M9.factors} for each pair.

The inverse bounds follow by perturbing~\eqref{e.M9.referenceinverse} and the repeated inverse, since~$\tau\lVert X^+-K_{s_J}^+\rVert=o_M(1)$ and the unnormalized change is at most~$J^{-5}$. Include, for each opposite pair, the ordinary estimate
\begin{equation}
\label{e.M9.mixedordinary}
\bigl\lVert\mathcal C-\alpha_\tau\diag(\T^{\mathrm t}\one)-\mathcal C^0\bigr\rVert\le CJ^{-5}\,.
\end{equation}
It follows from the estimates after Lemma~\ref{l.M9.change}. The entries of this difference beyond~$J^{1+\gamma_4}$ have modulus at most~$n^{-100}$ by the band approximation of Lemma~\ref{l.M9.locality}(ii). A fixed power of~$1+\log n$ times~$J^{1+\gamma_4/4}$ fits within this distance. These requirements involve no auxiliary cubes or choice of correction.

The preceding proofs give their joint marginal failure at most~$n^{-D_{\rm raw}}$, including the conjugate event, by increasing the initial confidences as in Section~\ref{ss.M9.parameters}.

\subsection{The relative estimates and the induction}
\label{ss.M9.closure}

By Lemma~\ref{l.M1.sums},~$\mathcal C\one=\mathcal C^{\mathrm t}\one=\alpha_\tau\T^{\mathrm t}\one$. At a real energy these sums vanish, and~$\mathcal U\one=0$ by~\eqref{e.M1.minimum} with~$f=w=\one$. This explains the diagonal in~(G6). The two zero sums are needed even for a nonreal pair, since~\eqref{e.centred} is measured in the norm at zero mass.

\begin{lemma}
\label{l.M9.realrelative}
On the event of Section~\ref{ss.M9.endpoint}, outside a further probability~$O(n^{-D_0-5})$, we have~$\lVert\mathcal C-\mathcal C^{\mathrm t}\rVert_{\mathcal U}\le CJ^{-3\gamma_3}$ at~$E$ and~\eqref{e.centred} for each opposite pair formed from~$Z$. For~$j\ge1$,
\begin{equation}
\label{e.M9.step}
\lVert\mathcal C^0-\mathcal U\rVert_{\mathcal U}
\le\mathsf e_{j-1}+C\bigl(J_-^{-0.1}+J^{-0.2}+(\log J)^{-0.47}+J^{-3\gamma_3}\bigr)\,.
\end{equation}
\end{lemma}

\begin{proof}
\emph{Step 1.} Apply Lemma~\ref{l.M9.relative} at length~$J$ to the real difference~$\mathcal C-\mathcal C^{\mathrm t}$ and to each mixed difference in~\eqref{e.M9.mixedordinary}, set to zero outside the event of Section~\ref{ss.M9.endpoint}. The sums vanish by~\eqref{e.M1.transfer.sums}. Lemma~\ref{l.M9.locality}(ii) applies to each of the factors and to the compensating diagonal. Its conclusion for the differences holds on the intersection with the events at all the replaced matrices, whose exceptions sum to at most~$n^{3-D_{\rm raw}}$. Conjugation of the Hamiltonian transposes each difference of comparison forms, even for complex spectral parameters, by cyclicity of the trace. The mean of the antisymmetric difference vanishes. The mean of the mixed difference is transpose-symmetric and inherits the entry tails in Section~\ref{ss.M9.endpoint}. Using~\eqref{e.M9.realordinary} and~\eqref{e.M9.mixedordinary}, the bounds in~$\lVert\cdot\rVert_\tau$ for the original matrices on the original event and the success events of Lemma~\ref{l.M9.relative} are respectively
\begin{equation*}
CJ^{2\gamma_4-4\gamma_3}+2n^{-10}\le CJ^{-3\gamma_3}\,,\qquad
CJ^{2\gamma_4-5}+2n^{-10}\le CJ^{-4}\,.
\end{equation*}
The first estimate passes to~$\lVert\cdot\rVert_{\mathcal U}$ by~\eqref{e.M1.comparable}. The second is~\eqref{e.centred}, before adding back the diagonal. Both apply at level zero as well.

\smallskip

\emph{Step 2.} At~$j\ge1$ take~$Y=(\mathcal C^0+(\mathcal C^0)^{\mathrm t})/2-\mathcal U$. We check the block hypothesis of Lemma~\ref{l.M9.symmetric}. Multiplication of entries by~$(x_i-y_i)/J$ is a derivation on products. Its powers through order~$200$ are bounded in operator norm on~$\tau X^+$, by the zeroth and pure top bounds and~\eqref{e.M9.walk}. Indeed, split a lower power by a smooth cutoff at unit scaled distance in that coordinate, and outside divide it by the top power, using the multipliers of Section~\ref{ss.M9.tails}. The same bounds hold for~$\T,\mathcal P,\Id-S$ by their range. The inverse rule for the derivation gives the bounds for~$(\Id+\tau X^+(\Id-S))^{-1}$ by induction. In~\eqref{e.M9.factor} the walk factor has the bounds by~\eqref{e.M9.walk} and the remaining inverse by the same rule. Thus~$Y$ has these bounds. Between separated boxes use a largest separating coordinate and divide out its power~$200$ by the exterior multiplier scaled to the separation. This gives~$C(1+\lvert k\rvert)^{-200}$ at offset~$k$, using the ordinary bound at bounded offsets.

The cell estimates imply~$\Id/2\preceq \mathcal P\preceq2\Id$. The zero sums are exact, and~\eqref{e.M9.supported} bounds the local quadratic form with a coefficient below one. Lemma~\ref{l.M9.symmetric} gives
\begin{equation*}
\lVert Y\rVert_{\mathcal U}\le\mathsf e_{j-1}+C\bigl(J_-^{-0.1}+J^{-0.2}+(\log J)^{-0.47}\bigr)\,.
\end{equation*}
Adding half the antisymmetric difference proves~\eqref{e.M9.step}.
\end{proof}

\begin{lemma}
\label{l.M9.mixed}
On the same event, if the relative error is bounded by~$\mathsf e_j$, the estimates of~(G5) hold.
\end{lemma}

\begin{proof}
For the opposite pair we have~$\lvert\Delta\rvert/\tau\le CJ^{-8}$. The matrices for the relative norm and the reference transfer are, respectively,
\begin{equation*}
\Phi_a=((1+a)\Id-S)((1+a+\tau)\Id-S)^{-1}\,,\qquad
\Phi^\Delta=((1+\Delta/v_*)\Id-S)((1+\Delta/v_*+\tau)\Id-S)^{-1}\,.
\end{equation*}
We use the first formula at~$a=0$ and~$a=\lvert\Delta\rvert$. The second formula follows by subtracting the semicircle equations. Since~$\Re v_*\ge c$ and~$\lvert\Delta\rvert\ll\tau$, the modulus of its symbol is bounded by~$C$ times the symbol of~$\Phi_{\lvert\Delta\rvert}$. Indeed the numerator is at most~$t+C\lvert\Delta\rvert$ and the denominator at least~$(t+\tau)/2$ at spectral value~$t\ge0$. At each eigenvalue~$t>0$ of~$\Id-S$, the ratio of the symbol of~$\Phi^\Delta-\alpha_\tau\Id$ to that of~$\Phi_0$ is
\begin{equation*}
\frac{\tau(t+\tau)}{(\tau+\Delta/v_*)(t+\tau+\Delta/v_*)}=1+O(\lvert\Delta\rvert/\tau)\,.
\end{equation*}
Both symbols vanish at zero. The real estimate and~\eqref{e.M1.comparable} give~$\lVert\mathcal C^0-\Phi_0\rVert_{\Phi_0}\le C(\mathsf e_j+\mathsf a_j)$. Use~\eqref{e.centred} and~$\Phi_{\lvert\Delta\rvert}\succeq\Phi_0$ to compare the centered matrices. For the diagonal use
\begin{equation*}
\T^{\mathrm t}\one-\one=\frac{\tau}{\Delta+\tau v_*}\mathcal Q(v-v_*\one)\,,\qquad
\lvert\alpha_\tau\rvert\le C\lvert\Delta\rvert/(\tau+\lvert\Delta\rvert)\,,\qquad \Phi_{\lvert\Delta\rvert}\succeq\frac{\lvert\Delta\rvert}{\tau+\lvert\Delta\rvert}\Id\,.
\end{equation*}
The first vector has sup norm at most~$C(\mathsf a_j+J^{-6})$ by~(G2) and~\eqref{e.paramchange}. The last two estimates bound the relative contribution of the diagonal by this same order. Thus
\begin{equation}
\label{e.M9.massive}
\lVert\mathcal C-\Phi^\Delta\rVert_{\Phi_{\lvert\Delta\rvert}}\le C(\mathsf e_j+\mathsf a_j+J^{-4})\,.
\end{equation}

It remains to pass from~$\mathcal C$ to the distance of Section~\ref{ss.setting}. The reference~$\Phi^\Delta$ is the matrix~$\mathcal E^\Delta_\tau$ of Lemma~\ref{l.M1.exit}, and~$\Phi_{\lvert\Delta\rvert}=\mathcal E_{\tau,\lvert\Delta\rvert}$. Since~$\lVert\T-\Id\rVert\le C(\mathsf a_j+J^{-6})$, that lemma and~\eqref{e.M9.massive} bound the distance by~$C(\mathsf e_j+\mathsf a_j+J^{-4})$.

The cell root mean square and the normalized operator norm terms have the same bound, since~$\tau+\lvert\Delta\rvert\asymp\tau$. For same signs, compare to the repeated real pair by~\eqref{e.paramchange} and the reference inverse identity. This gives~$CM^{-0.43}$.

The block bounds and vanishing displacement errors follow from Lemma~\ref{l.M9.change}. The diagonal excesses change by at most~$CJ^{-7+2\nu_0}$, using the bound on reciprocals. The single-parameter comparisons use~$\msc$ at the corresponding parameter, whose real part can differ from~$E$ by~$CJ^{-10}$. This proves all numerical initial estimates with the stated margins. The separation condition of Section~\ref{ss.M9.estimates} enters only when continuing the distinct parameters.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{t.induction} and Proposition~\ref{p.levelcount}]
At level zero use Lemma~\ref{l.M9.base}, then Lemmas~\ref{l.M9.realrelative} and~\ref{l.M9.mixed}. For~$j\ge1$ the earlier levels give Proposition~\ref{p.levelcount} by Section~\ref{ss.M9.count}. Its use in Lemma~\ref{l.M9.directions} with~$k_*=3$ gives the estimates on the actual matrix needed in Lemma~\ref{l.M9.removal}. Lemma~\ref{l.M9.full} then gives the estimates on the full cube and Lemma~\ref{l.M9.realrelative} gives~(G4),~(G6) and~\eqref{e.M9.step}. Once the latter fits in~$\mathsf e_j$, Lemma~\ref{l.M9.mixed} gives~(G5). We take~$C_{\rm G}$ larger than the constants of these two lemmas. This is possible because the constants in their conclusions do not depend on~$C_{\rm G}$, on~$D_0$ and the confidence exponents chosen after it, or on the parameters of the count. Only the constant in the failure probability of Lemma~\ref{l.M9.realrelative} and the threshold for~$M$ depend on these. At either step the failure is at most~$n^{-D_{\rm raw}}+O(n^{-D_0-5})\le n^{-D_0}$ for the prescribed choice.

By~\eqref{e.M9.empirical} and~\eqref{e.M9.step} the two previous errors enter with coefficient one, and~$J_-^{-0.1}=J^{-1/(10B)}\le J^{-\gamma_3}$. The constants in the added terms use only the upper bounds~$M^{-0.45}$ and~$M^{-0.41}$ on the earlier errors. We may therefore take~$C_{\mathsf a},C_{\mathsf e}$ in~\eqref{e.errorbounds} larger than these constants independently of the level. For every fixed~$c>0$ we have, uniformly in the last level,
\begin{equation*}
\sum_{i\ge0}J_i^{-c}\le 2\exp(-cM^{0.9})\,,\qquad
\sum_{i\ge1}(\log J_i)^{-0.47}=\frac{M^{-0.423}}{B^{0.47}-1}\,.
\end{equation*}
Thus~$\mathsf a_j\le M^{-0.45}$ and~$\mathsf e_j\le M^{-0.41}$ for all sufficiently large~$M$, since~$0.46>0.45$ and~$0.423>0.41$. All length comparisons used above hold from the first level to which they apply, after one increase of~$M_0$. This closes the strong induction.
\end{proof}

\subsection{The grid of the datum and the uses of the induction}
\label{ss.M9.uses}

The grid of the datum has cells of sides at most~$3\ell_J\le CJ$, as Definition~\ref{d.initial} requires. By~(G5) the initial distance on it is at most~$CM^{-0.41}\le M^{-0.40}$ and the displacement errors are at most~$1/5<1/4$. For two parameters we also use the separation condition of Section~\ref{ss.M9.estimates}. With the prescribed grid fixed, Proposition~\ref{p.propagation} gives distance error at most~$M^{-0.38}$ for the admissible pairs, and Proposition~\ref{p.columns} gives~\eqref{e.columns} in both orientations for~$J^2\le h\le n$.

We use one run of Theorem~\ref{t.induction}, with the parameters of this section. Sections~\ref{s.M13}--\ref{s.M16} take its events at the lengths~$J_j$ and, at the lag of Section~\ref{s.M13}, at the shorter length~$J_{j-j_0}$. For a fixed application we first fix the bulk interval, the required confidences and list degrees, the preparation radius when present, the lag~$j_0$ of Section~\ref{s.M13} and the tail weight~$k$ of Section~\ref{s.M15}, then one confidence exponent~$D_0>2k+4$ satisfying all their bounds, and then~$M_0$. The spatial tails of Section~\ref{s.M15} add to this run one further family of Proposition~\ref{p.longprofile}, of order~$q_1$ and with~$q\geq\max(q_*,q_1/2+1)$, fixed in Section~\ref{s.M15}; it changes neither~$B$ nor the other orders.
\section{Infinite-volume spectrum}
\label{s.M10}

We study the limit of the blocks of the resolvent~$G^\infty(E+\ii\eta)$, written~$G$ in Part~\ref{part.I}, as~$\eta$ tends to zero. For fixed~$\eta>0$, we can approximate a column of this resolvent by cutting out a sufficiently large cube about its source. To pass to the boundary we must control the change of each block as~$\eta$ decreases from~$J^{-12}$ to~$J^{-12B}$, where~$J=J_j$ is a length of the induction. The bound given by the resolvent identity alone is~$J^{12B}-J^{12}$. We obtain a bound of order~$J^{-1/4}$ by comparing the resolvents on the cube at both imaginary parts with the same shifted resolvent~$G_{s_J}(E)$ of~\eqref{e.shifted}. These errors are summable over the levels, even with~$M$ fixed.

\smallskip

Throughout the section, the field~$\mathbf c$ is deterministic and satisfies~\ref{a.C3}. Probabilities and expectations are conditional on this field, with the law of~$H$ given by~\ref{a.H}. We use the maximum distance~$\lvert x-y\rvert_\infty$ for the boxes and the separation of sites. The constants~$C$ and~$c$ may change from line to line. They are absolute in Proposition~\ref{p.cut} and otherwise may depend on~$c_*$, the bulk intervals and the fixed parameters of the length induction. They are uniform in the field, the sites, the level and~$M$. We indicate additional dependences by subscripts or in the argument of the constant.

\smallskip

We realize~$H$ at time one by taking independent standard real Brownian motions for the independent real coordinates in~\ref{a.H}, multiplied by the corresponding standard deviations. On every cube~$\Lambda$ we use these same paths for~$H_s^\Lambda$. We retain the internal bonds and multiply the site path at~$x\in\Lambda$ by
\begin{equation*}
\sqrt{1+\frac{1}{S_{xx}}\sum_{y\notin\Lambda}S_{xy}}\le\sqrt{2}\,,
\end{equation*}
where~$S$ in this formula is the walk on~$\Z^3$. This gives the variance of the cube in Section~\ref{s.principal} and changes the matrix inside~$\Lambda$ only at the sites with a neighbor outside. Let~$\partial\Lambda$ be the set of these sites and~$P_{\partial\Lambda}$ the projection onto their orbitals.

\begin{proposition}[Self-adjointness and cutting a cube]
\label{p.cut}
Assume~\ref{a.C3} for a deterministic~$\mathbf c$ and~\ref{a.H}. For every block and~$u\ge C$,
\begin{equation*}
\P\bigl(\lVert H_{xy}\rVert>u\bigr)\le C\exp(-cMu^2)\,.
\end{equation*}
Almost surely,~$H$ is essentially self-adjoint on finitely supported vectors and, for some~$C_H<\infty$, every block meeting the box of radius~$R\ge1$ about~$0$ has norm at most~$C_H\sqrt{\log(2+R)}$. For a cube~$\Lambda$ of side length~$n$ and~$D>0$, with probability at least~$1-n^{-D}$ all blocks of~$H$ and~$H^\Lambda_1$ meeting~$\Lambda$ have norm at most~$b_n\coloneqq C_D(1+\sqrt{(\log n)/M})$. On this event, for~$E\in\R$,~$0<\eta\le1$ and~$\psi$ supported in~$\Lambda$ at distance at least~$R$ from its complement,
\begin{equation}
\label{e.cut}
\lVert G^\infty(E+\ii\eta)\psi-G_1(E+\ii\eta)\psi\rVert\le Cn^4b_n\eta^{-2}\exp(-cR\eta/b_n)\lVert\psi\rVert\,,
\end{equation}
extending the cube output by zero. The same estimate holds for the two adjoints.
\end{proposition}

Let~$I'$ be a bulk interval containing~$I$ in its interior. In Theorem~\ref{t.induction} we take the symmetric bulk interval large enough that~$I'$ is in the interior of every~$I_j$, with a fixed margin. We use admissible parameters of Section~\ref{s.M9}, in particular~$B>100$ and~$0<\nu_0\le10^{-16}$. We include a fixed order~$q_1\ge1$ in Proposition~\ref{p.longprofile}, with the further family specified there. For each confidence exponent~$D>0$ we choose the marginal confidences for the lists below, and take~$M\ge M_0(D)$, as in Section~\ref{s.principal}.

\smallskip

The next estimate holds for a prescribed source, with one exceptional event for all receiving sites. The existence of the limit at~$\eta=0$ is part of the assertion.

\begin{proposition}[Boundary values]
\label{p.boundary}
Assume~\ref{a.C3} for a deterministic~$\mathbf c$,~\ref{a.H}, and a bulk interval~$I'$ containing~$I$ in its interior. Fix the structural parameters. For each~$D>0$, complete the admissible choices with the confidences required for~$D$. For~$M\ge M_0(D)$, each source~$x$ and level~$J=J_j$, outside an event of conditional probability at most~$C_DJ^{-D}$,
\begin{equation}
\label{e.boundary}
\sup_{E\in I',\,y\in\Z^3,\,0\le\eta\le J^{-12}}\bigl\lVert G^\infty_{yx}(E+\ii\eta)-G^\infty_{yx}(E+\ii J^{-12})\bigr\rVert\le CJ^{-1/4}\,,
\end{equation}
also for the row. Include in this event the estimate of Proposition~\ref{p.cut} on the cube of side~$\lceil J^{40}\rceil$ about~$x$, enlarging~$C_D$ if necessary. Then for every~$E\in I$ we have
\begin{equation}
\label{e.M10.far}
\bigl\lVert[\Im G^\infty]_{xy}(E+\ii0)\bigr\rVert\le CJ^{-1/4}\,,\qquad \frac14J^{-\nu_0}\Id\preceq[\Im G^\infty]_{xx}(E+\ii0)\preceq3J^{\nu_0}\Id\,,
\end{equation}
where the first bound holds for~$\lvert x-y\rvert_\infty\ge J^{50}$.
\end{proposition}

To prove assertion~(iii) of Proposition~\ref{p.boundaryvalues} we will use the positivity of the boundary form on families of widely separated sites.

\begin{proposition}[Positivity and moments]
\label{p.positivity}
In the setting of Proposition~\ref{p.boundary}, almost surely every site~$x$ satisfies~$[\Im G^\infty]_{xx}(E+\ii0)\succ0$ for all~$E\in I$. Almost surely, for all sufficiently large~$j$ and all~$E\in I$, the kernel~$\Im G^\infty(E+\ii0)$ is positive definite on every family of~$\lfloor J_j^{10}\rfloor$ sites in the box of radius~$J_j^{120}$ about~$0$ with mutual distances at least~$J_j^{100}$. For~$m\ge1$, with the confidence and threshold chosen for~$m$, both bounds of~\eqref{e.moments} hold conditionally on~$\mathbf c$, with constants uniform over the fields satisfying~\ref{a.C3}.
\end{proposition}

\subsection{Cutting a cube}

\begin{proof}[Proof of Proposition~\ref{p.cut}]
\emph{Step 1.} We first estimate the blocks. For unit vectors~$u_1,u_2\in\C^M$, the real and imaginary parts of~$\langle u_1,H_{xy}u_2\rangle$ are centered Gaussians of variance at most~$C/M$ by~\eqref{e.variance-c}. This also holds for~$x=y$, since grouping the two entries of each conjugate pair increases the sum of squares of the coefficients by at most a factor of two. Taking a~$\frac14$-net of the unit sphere with at most~$9^{2M}$ points for each vector, we bound the norm by twice the maximum of the absolute values on the two nets. The Gaussian tail bound gives
\begin{equation*}
\P\bigl(\lVert H_{xy}\rVert>u\bigr)\le 4\cdot9^{4M}\exp(-cMu^2)\,.
\end{equation*}
For~$u$ sufficiently large this gives the assertion. There are at most~$CR^3$ nonzero blocks meeting the box of radius~$R$. For~$u=C\sqrt{\log(2+R)}$ with~$C$ large, the probabilities that their maximum exceeds~$u$ are summable over dyadic~$R$. The bound with~$C_H$ follows by Borel--Cantelli. The same union bound over the blocks meeting~$\Lambda$, with the factor~$\sqrt2$ for the site blocks, gives the assertion about~$b_n$ since~$Mb_n^2\ge C_D^2(M+\log n)$.

\smallskip

\emph{Step 2.} We show that both deficiency spaces vanish. Let~$u_0\in\Hil$ satisfy~$H^*u_0=\pm\ii u_0$ for the operator on finitely supported vectors. Testing against the site orbitals gives the equation at each site. Let~$\Phi_R$ denote multiplication by~$\min\{1,(2-\lvert x\rvert_\infty/R)_+\}$. Then
\begin{equation*}
H\Phi_Ru_0=\pm\ii\Phi_Ru_0+[H,\Phi_R]u_0\,,\qquad \lVert[H,\Phi_R]\rVert\le CC_H R^{-1}\sqrt{\log(2+R)}\,.
\end{equation*}
Indeed, on each bond the multiplier changes by at most~$R^{-1}$ and at most six bonds meet a site. Taking the imaginary part of the inner product with~$\Phi_Ru_0$ gives~$\lVert\Phi_Ru_0\rVert\le\lVert[H,\Phi_R]\rVert\lVert u_0\rVert$. Letting~$R\to\infty$ gives~$u_0=0$. By the deficiency criterion~\cite[corollary to Theorem~VIII.3]{ReedSimon1980}, the closure is self-adjoint. We denote it by~$H$.

\smallskip

\emph{Step 3.} Let~$\iota$ be extension by zero from~$\Lambda$ and let~$z=E+\ii\eta$. Applying~$H-z$ to the finitely supported output of~$\iota G_1(z)$ gives
\begin{equation}
\label{e.M10.cut.identity}
G^\infty(z)\iota-\iota G_1(z)=-G^\infty(z)(H\iota-\iota H^\Lambda_1)G_1(z)\,.
\end{equation}
The middle factor on the right vanishes on inputs supported off~$\partial\Lambda$. Its output is supported on~$\partial\Lambda$ and its exterior neighbors, and its norm is at most~$Cb_n$ by bounded degree on the event of Step~1. We need decay only for the finite resolvent.

\smallskip

Since~$H^\Lambda_1$ has range one, and~$\eta\le1\le b_n$ for~$C_D\ge1$,~\eqref{e.M2.exponential} with~$b_1=b_n$ and~$b_2=\eta^{-1}$ gives~$\lVert G_1(z)_{xy}\rVert\le2\eta^{-1}\exp(-c\eta\lvert x-y\rvert_\infty/b_n)$. If~$y$ belongs to the support of~$\psi$ and~$x\in\partial\Lambda$, then~$\lvert x-y\rvert_\infty\ge R-1$. Thus, by the Schur test over at most~$n^3$ sites,
\begin{equation*}
\lVert P_{\partial\Lambda}G_1(z)\psi\rVert\le Cn^3\eta^{-1}\exp(-cR\eta/b_n)\lVert\psi\rVert\,.
\end{equation*}
Inserting this into~\eqref{e.M10.cut.identity} and using~$\lVert G^\infty(z)\rVert\le\eta^{-1}$ gives~\eqref{e.cut}. The argument at~$\bar z$ gives the assertion for the adjoints.
\end{proof}

\subsection{Comparison on one interval of imaginary parts}

At a real energy~$E$, the imaginary part of the shift in~\eqref{e.shifted} is positive on the upper branch at time~$s_J$ and vanishes at time one. We therefore change the spectral parameter at~$s_J$ and use the continuation estimate with a positive imaginary part. This also allows the real part to change slightly.

\begin{lemma}[Comparison with the real energy]
\label{l.M10.finite}
Let~$J=J_j$, let~$J^{90}\le n\le J^{B^3}$ and fix a cube of side length~$n$. For a prescribed list of at most~$n^k$ choices of~$E,E'\in I'$ and~$z=E'+\ii\eta$ with
\begin{equation*}
\lvert E'-E\rvert\le J^{-10}\,,\qquad n^{-2}\le\eta\le J^{-10}\,,
\end{equation*}
outside an event of probability at most~$n^{-D}$, the real solution satisfies~\eqref{e.R1bounds} at~$E$ and, for all choices on the list,
\begin{equation}
\label{e.M10.finite}
\max_{x,y\in\Lambda}\sup_{s_J\le s\le1}\bigl\lVert\bigl(G_s(z)-G_{s_J}(E)\bigr)_{xy}\bigr\rVert\le J^{-7}+J^{-1/4}\,.
\end{equation}
The list degree~$k$ is fixed, and the threshold on~$M$ may depend on it.
\end{lemma}

\begin{proof}
Prescribe a grid~$\mathcal G$ of level~$j$. By Theorem~\ref{t.induction}, we may use~(G1) and~(G5) for the datum~$(\Lambda,E,\mathcal G,\{E'+\ii\eta\})$. We take~$D_0>D+k+2$ for the union. At~$E$, the block bounds in~\eqref{e.R1bounds} and the inverse bound in the second assertion of Lemma~\ref{c.endnorm} give the hypotheses of Proposition~\ref{p.paramchange} with~$h_*=J$, since~$\nu_0/2<0.001$. By~\eqref{e.paramchange},
\begin{equation*}
\max_{x,y\in\Lambda}\bigl\lVert\bigl(G_{s_J}(z)-G_{s_J}(E)\bigr)_{xy}\bigr\rVert\le J^{-7}\,.
\end{equation*}
The upper solution is the one in~(G5) by uniqueness in Proposition~\ref{p.stability}. This comparison at~$s_J$ holds also for a change from~$E$ to a real~$E'$ in the same range, on the positive branch.

\smallskip

For the continuation of~$z$, we need only its repetition and its conjugate. For the conjugate pair~$\Delta=\eta$, and~(G5) gives the initial estimate of Definition~\ref{d.initial} with error below~$\mu_0$ for large~$M$. Indeed,~$M,\log(n+M)\le J^{\nu_0}$ uniformly for~$J\ge J_0$, and the length at time one is~$\eta^{-1/2}\le n$. Conditional on the path through~$s_J$, the later increments are independent Gaussian increments. Proposition~\ref{p.propagation} therefore applies on the initial event, with additional failure probability at most~$\exp(-J^{0.00002})$ for the list. This is smaller than~$\frac12n^{-D}$ since~$\log n\le B^3\log J$. Proposition~\ref{p.longprofile} bounds the change of each block from~$s_J$ to every later time by~$J^{-1/4}$, which gives~\eqref{e.M10.finite}.
\end{proof}

For the passage to the boundary, let
\begin{equation*}
\eta_J\coloneqq J^{-12}\,,\qquad \A_J(x)\coloneqq\{x'\in\Z^3\,:\,\lvert x'-x\rvert_\infty\le J^{120}\}\,.
\end{equation*}
We will use two different estimates for distant sites. To obtain a limit for the column through~$x$, we only need the sum of the changes of its blocks over the intervals~$[\eta_{J^B},\eta_J]$. To prove infinite multiplicity we need a much smaller bound for the blocks between many sites. We obtain this bound at the lower endpoint of the interval, where the length of the continuation is large.

\begin{lemma}[One interval]
\label{l.M10.strip}
For every~$J=J_j$ and~$x\in\Z^3$, outside an event of probability at most~$J^{-D}$, the following estimates hold for~$E\in I'$,~$\eta_{J^B}\le\eta\le\eta_J$,~$x'\in\A_J(x)$ and~$y\in\Z^3$,
\begin{equation}
\label{e.M10.strip}
\bigl\lVert G^\infty_{yx'}(E+\ii\eta)-G^\infty_{yx'}(E+\ii\eta_J)\bigr\rVert\le CJ^{-1/4}\,,
\end{equation}
\begin{equation}
\label{e.M10.bounds}
\bigl\lVert G^\infty_{yx'}(E+\ii\eta)\bigr\rVert\le2J^{\nu_0}\,,\qquad [\Im G^\infty]_{x'x'}(E+\ii\eta)\succeq\frac12J^{-\nu_0}\Id\,.
\end{equation}
For~$\lvert y-x'\rvert_\infty\ge J^{100}$,
\begin{equation}
\label{e.M10.separated}
\bigl\lVert G^\infty_{yx'}(E+\ii\eta_{J^B})\bigr\rVert\le2J^{-25}\,.
\end{equation}
The estimates hold also with the indices reversed. At~$J=J_0$ the two bounds in~\eqref{e.M10.bounds} can be replaced by fixed positive constants, and
\begin{equation}
\label{e.M10.base}
\bigl\lvert M^{-1}\Tr G^\infty_{x'x'}(E+\ii\eta)-\msc(E+\ii0)\bigr\rvert\le CM^{-0.46}\,.
\end{equation}
\end{lemma}

\begin{proof}
The cube must be large enough for~\eqref{e.cut} to control the whole interval down to~$\eta_{J^B}$. We first compare the finite resolvents on a mesh and then use~\eqref{e.cut} on the columns through the sites of~$\A_J(x)$.

\smallskip

\emph{Step 1.} We center the cube within one site of~$x$ and take its side length to be
\begin{equation*}
n=\lceil J^{100B}\rceil\,,\qquad J^{90}\le n\le J^{B^3}\,,\qquad n^{-2}\le J^{-12B}=\eta_{J^B}\,.
\end{equation*}
On~$I'\times[\eta_{J^B},\eta_J]$ we take a product mesh with both endpoints in each variable and spacing at most~$J^{-40B}$, with at most~$CJ^{80B}$ points. At each mesh energy~$E$ we use Lemma~\ref{l.M10.finite} with~$E'=E$ for all mesh values of~$\eta$. On the common event of~(G1) and the continuations in that proof, for every~$y,x'\in\Lambda$,
\begin{equation*}
\bigl\lVert\bigl(G_1(E+\ii\eta)-G_1(E+\ii\eta_J)\bigr)_{yx'}\bigr\rVert\le 2J^{-7}+2J^{-1/4}\,.
\end{equation*}
Both spectral parameters have been compared with~$G_{s_J}(E)$ on the same path. In particular, we have used no continuation estimate for a pair with different imaginary parts. By~\eqref{e.R1bounds}, the upper bound for the blocks and the lower bound for the imaginary diagonal blocks at the mesh points are respectively~$J^{\nu_0/2}+2J^{-1/4}$ and~$J^{-\nu_0/2}-2J^{-1/4}$.

\smallskip

At~$\eta_{J^B}$ the length at time one is~$J^{6B}\ge J^{40}$. Thus~\eqref{e.longprofile} on the same continuation event gives, for~$\lvert y-x'\rvert_\infty\ge J^{100}$,
\begin{equation*}
\bigl\lVert G_1(E+\ii\eta_{J^B})_{yx'}\bigr\rVert\le J^{25}(1+\lvert y-x'\rvert_\infty)^{-1/2}\le J^{-25}\,.
\end{equation*}

\emph{Step 2.} The resolvent identity bounds the Lipschitz constant of~$G_1$ on this rectangle by~$J^{24B}$. Approximating~$(E,\eta)$ by its nearest mesh point thus changes each block by at most~$CJ^{-16B}$. The comparison with~$\eta_J$ uses the same nearest mesh energy at both imaginary parts.

\smallskip

Every~$x'\in\A_J(x)$ is at distance at least~$n/3$ from the exterior of~$\Lambda$. Since~$n\eta\ge J^{88B}$, the bound in~\eqref{e.cut} gives, for every fixed~$N$,
\begin{equation*}
\bigl\lVert\bigl(G^\infty(E+\ii\eta)-G_1(E+\ii\eta)\bigr)P_{x'}\bigr\rVert\le Cn^4b_nJ^{24B}\exp(-J^{87B})\le C_N J^{-N}\,,
\end{equation*}
where we extend the finite output by zero. This bounds every receiving block, including those outside~$\Lambda$, with no further union of events. Applying~\eqref{e.cut} to the adjoints gives the same conclusion for the row. This proves~\eqref{e.M10.strip}--\eqref{e.M10.separated}, since~$J^{-1/4}=o(J^{-\nu_0})$. The two exceptional probabilities are at most~$n^{-D-1}$ each if we use~$D+1$ in Lemma~\ref{l.M10.finite} and Proposition~\ref{p.cut}.

\smallskip

\emph{Step 3.} At~$J=J_0$ we need fixed bounds, since even the power~$J_0^{\nu_0/2}$ grows with~$M$. Let~$b>10^3/\nu_0$ and~$L_0=M^b$. On the same cube,
\begin{equation*}
L_0^{90}\le J_0^{90}\le n\,,\qquad \log(n+1)\le C(B)M^{0.9}\le M^{0.95}\,,\qquad M,\log(n+M)\le L_0^{\nu_0}\,.
\end{equation*}
For each real mesh energy we use Proposition~\ref{p.initial} at~$L_0$ on the singleton grid, with profile order at least~$\max(4,q_0)$ and the fixed bounds from Proposition~\ref{p.short}. We continue this real solution by Proposition~\ref{p.propagation} as far as~$s_{J_0}$, where the length is~$J_0<n$. Proposition~\ref{p.longprofile} bounds the change of every block by~$L_0^{-1/4}$. The upper bound and the positive lower bound at~$L_0$ therefore persist with fixed constants. By Proposition~\ref{p.stability}, this is the same positive branch at~$s_{J_0}$ as in Step~1.

\smallskip

For the trace we use Proposition~\ref{p.everylength} at~$J_0$ itself, on the grid of Step~1. It gives
\begin{equation*}
\max_{x'\in\Lambda}\bigl\lvert M^{-1}\Tr G_{s_{J_0}}(E)_{x'x'}-\msc(E+\ii0)\bigr\rvert\le M^{-0.47}\,.
\end{equation*}
A normalized trace changes by at most the norm of the block difference. Steps~1 and~2 and the bounded derivative of~$\msc(E+\ii0)$ on~$I'$ give~\eqref{e.M10.base} and the fixed bounds in~\eqref{e.M10.bounds}. The two initial estimates have failure at most~$(n+M)^{-D-3}$ per energy upon increasing their confidences. The continuation from~$L_0$ fails on the list with probability at most~$\exp(-L_0^{0.00002})$, which is smaller than every fixed power of~$J_0^{-1}$ since~$0.00002b>0.9$. With the preceding exceptions this gives at most~$J^{-D}$ in total.
\end{proof}

\subsection{Boundary values and spectral measures}

The lower endpoint~$\eta_{J^B}$ of one interval is the upper endpoint of the next. The cubes used on the two intervals are different. After~\eqref{e.cut}, the two estimates at this endpoint concern exactly the same infinite-volume resolvent.

\begin{proof}[Proof of Proposition~\ref{p.boundary}]
Let~$\Omega_j(x)$ be the event that the bounds of Lemma~\ref{l.M10.strip} hold at~$J_j$ about~$x$, including the improved bounds when~$j=0$. These events are measurable with respect to~$H$. Indeed, along cubes centered at~$x$ with dyadically increasing side lengths, the exceptional probabilities in Proposition~\ref{p.cut} are summable. By~\eqref{e.cut}, each block at positive imaginary part is almost surely a limit of finite-cube blocks determined by~$H$. By continuity it suffices to test the bounds on a countable dense subset of the rectangle, including a dense set on its lower edge. We used the common Brownian paths only to estimate the probabilities. No independence between the cubes is needed. By the union bound,
\begin{equation*}
\P\biggl(\bigcup_{k\ge j}\Omega_k(x)^c\biggr)\le\sum_{k\ge j}J_k^{-D}\le C_DJ_j^{-D}\,.
\end{equation*}
On~$\bigcap_{k\ge j}\Omega_k(x)$ the boxes~$\A_{J_k}(x)$ all contain~$\A_J(x)$. For~$0<\eta\le\eta_J$, we insert the successive endpoints between~$\eta_J$ and~$\eta$ and use~\eqref{e.M10.strip} on each interval. This gives
\begin{equation}
\label{e.M10.sum}
\sup_{E\in I',\,x'\in\A_J(x),\,y\in\Z^3}\bigl\lVert G^\infty_{yx'}(E+\ii\eta)-G^\infty_{yx'}(E+\ii\eta_J)\bigr\rVert\le C\sum_{k\ge j}J_k^{-1/4}\le CJ^{-1/4}\,.
\end{equation}
The same holds for the rows. Applying this bound starting at every later level gives the uniform Cauchy criterion as~$\eta\downarrow0$. Thus~\eqref{e.M10.sum} holds also at zero, and each limiting block is continuous in~$E$. By Borel--Cantelli, almost surely for each~$x$ the events~$\Omega_j(x)$ hold for all sufficiently large~$j$. We intersect over the countably many~$x$. The first such level may depend on~$x$.

\smallskip

The diagonal bound follows from~\eqref{e.M10.bounds} at~$\eta_J$ and~\eqref{e.M10.sum}, since~$CJ^{-1/4}\le\frac14J^{-\nu_0}$ for large~$M$. To estimate the distant blocks we cut out a smaller cube about~$x$ of side length~$\lceil J^{40}\rceil$. At~$\eta_J$ the exponent~$cR\eta_J/b_n$ in~\eqref{e.cut} is at least~$J^{27}$ for the column through~$x$. Its finite approximation vanishes when~$\lvert x-y\rvert_\infty\ge J^{50}$. Proposition~\ref{p.cut} and the same argument for the adjoint therefore give
\begin{equation*}
\bigl\lVert G^\infty_{yx}(E+\ii\eta_J)\bigr\rVert+\bigl\lVert G^\infty_{xy}(E+\ii\eta_J)\bigr\rVert\le C_N J^{-N}
\end{equation*}
for every fixed~$N$, outside an additional event of probability at most~$J^{-D}$. Only Proposition~\ref{p.cut} is used on this cube, which is too small for Theorem~\ref{t.induction}. Taking the difference of the block and the adjoint of the reversed block and using~\eqref{e.M10.sum} proves~\eqref{e.M10.far}.
\end{proof}

The probability bounds are uniform over prescribed centers, since all the estimates apply to every translate of~$\mathbf c$. For a list of at most~$J^k$ centers, taking the exponent in Proposition~\ref{p.boundary} larger than~$D+k$ gives failure at most~$C_DJ^{-D}$ for the list. The centers may depend on~$\mathbf c$.

\begin{lemma}[Spectral measures in the bulk]
\label{l.M10.density}
Almost surely, every finitely supported~$\psi$ satisfies~$\mu_\psi(dE)=\pi^{-1}\langle\psi,\Im G^\infty(E+\ii0)\psi\rangle\,dE$ on~$I$, with continuous density. For every bounded Borel function~$F$ supported in~$I$ and all sites~$x,y$,
\begin{equation}
\label{e.M10.calculus}
P_xF(H)P_y=\frac1\pi\int_I F(E)[\Im G^\infty]_{xy}(E+\ii0)\,dE\,.
\end{equation}
For each~$E\in I$ the form~$\Im G^\infty(E+\ii0)$ is positive semidefinite on finitely supported vectors.
\end{lemma}

\begin{proof}
Work on the event on which all blocks converge uniformly on~$I'$. For every finitely supported~$\psi$, the spectral theorem gives
\begin{equation*}
\frac1\pi\bigl\langle\psi,\Im G^\infty(E+\ii\eta)\psi\bigr\rangle=\int_{\R}\frac{\eta}{\pi((E-\lambda)^2+\eta^2)}\,\mu_\psi(d\lambda)\,.
\end{equation*}
Against a continuous test function compactly supported in the interior of~$I'$, the left side converges by uniform convergence and the right side by the approximate identity property of the Poisson kernel. This identifies the measure on the interior of~$I'$, hence on~$I$ including both endpoints. Polarization gives~\eqref{e.M10.calculus}. In particular the spectral projection of every Lebesgue null subset of~$I$ annihilates each site orbital and therefore vanishes on~$\Hil$.

\smallskip

Positivity passes to every finite compression. All the limits here hold on the same event, even when the energy and the vector are chosen after sampling.
\end{proof}

By Cauchy--Schwarz in this positive form, for all~$x,y$ and~$E\in I$,
\begin{equation*}
\bigl\lVert[\Im G^\infty]_{xy}(E+\ii0)\bigr\rVert^2\le\bigl\lVert[\Im G^\infty]_{xx}(E+\ii0)\bigr\rVert\bigl\lVert[\Im G^\infty]_{yy}(E+\ii0)\bigr\rVert\,.
\end{equation*}

\subsection{Multiplicity and moments}

The estimate for distant sites in~\eqref{e.M10.far} would not suffice to prove positivity on a family of~$\lfloor J^{10}\rfloor$ sites. The error in the row sum could be much larger than the diagonal. We use~\eqref{e.M10.separated} instead and pass to the boundary starting at the next level.

\begin{proof}[Proof of Proposition~\ref{p.positivity}]
\emph{Step 1.} We prove the positivity assertions. On the probability-one event in the proof of Proposition~\ref{p.boundary}, each site satisfies the diagonal bound in~\eqref{e.M10.far} from some level onwards by~\eqref{e.M10.bounds} and~\eqref{e.M10.sum}. By Lemma~\ref{l.M10.density}, the density of every unit vector at that site is thus bounded below throughout~$I$ by a positive constant depending on the sample and the site.

\smallskip

With~$\Omega_k(0)$ as in the proof of Proposition~\ref{p.boundary}, take~$j$ so large that~$\Omega_k(0)$ holds for every~$k\ge j$. Let~$J=J_j$ and take~$x,y\in\A_J(0)$ with~$\lvert x-y\rvert_\infty\ge J^{100}$. By~\eqref{e.M10.separated} at~$J$ and~\eqref{e.M10.sum} at~$J^B$, in both orientations,
\begin{equation*}
\bigl\lVert[\Im G^\infty]_{xy}(E+\ii0)\bigr\rVert\le2J^{-25}+CJ^{-B/4}\le3J^{-25}\,.
\end{equation*}
Here we used~$B>100$. On every family as in the statement, the Schur test bounds the norm of the off-diagonal part by~$3J^{-15}$. By~\eqref{e.M10.bounds} and~\eqref{e.M10.sum} at~$J$, the compression is bounded below by
\begin{equation*}
\bigl(\tfrac14J^{-\nu_0}-3J^{-15}\bigr)\Id\succ0\,.
\end{equation*}

\emph{Step 2.} We prove the moment bound uniformly in~$M$ and the site~$x$. Let~$D>30B\max\{m,2\}+100$ in Lemma~\ref{l.M10.strip}. If all the events~$\Omega_j(x)$ hold, the fixed bounds of that lemma at~$J_0$ and~\eqref{e.M10.sum} give a constant upper bound on the supremum in the first line of~\eqref{e.moments}.

\smallskip

Otherwise, almost surely there is a last~$j$ for which~$\Omega_j(x)$ fails. For~$0\le\eta\le\eta_{J_{j+1}}$, the estimates~\eqref{e.M10.bounds} and~\eqref{e.M10.sum} starting at~$J_{j+1}$ bound both the norm and the reciprocal of the least eigenvalue by~$CJ_{j+1}^{\nu_0}$. For~$\eta_{J_{j+1}}\le\eta\le\eta_{J_0}$, the norm is at most~$\eta^{-1}\le J_{j+1}^{12}$. To control the reciprocal, let~$\psi$ be a unit vector at~$x$ and let~$z=E+\ii\eta$. The Ward identity and Cauchy--Schwarz give
\begin{equation*}
\langle\psi,\Im G^\infty(z)\psi\rangle=\eta\lVert G^\infty(z)\psi\rVert^2\ge\frac{\eta}{\lVert(H-\bar z)\psi\rVert^2}\ge\frac{c\eta}{1+\sum_{\lvert y-x\rvert_1\le1}\lVert H_{yx}\rVert^2}\,,
\end{equation*}
since~$\langle(H-\bar z)\psi,G^\infty(z)\psi\rangle=1$. The denominator has bounded moments of every fixed order by Proposition~\ref{p.cut}. Thus, by Cauchy--Schwarz, the contribution of the events of a last failure to the first expectation in~\eqref{e.moments} is at most
\begin{equation*}
C_m\sum_{j\ge0}J_{j+1}^{12m}\sqrt{\P\bigl(\Omega_j(x)^c\bigr)}\le C_m\sum_{j\ge0}J_j^{12Bm-D/2}\le C_m\,.
\end{equation*}
The same calculation bounds the moments of the supremum of~$\lVert G^\infty_{yx}\rVert$ on this range, since the upper bounds in~\eqref{e.M10.bounds} and~\eqref{e.M10.sum} hold for every~$y$.

\smallskip

\emph{Step 3.} For the second estimate of~\eqref{e.moments} we make the choices of Step~2 for order two alone. On~$\bigcap_{j\ge0}\Omega_j(x)$ the supremum of the trace error is at most~$CM^{-0.46}+CJ_0^{-1/4}$ by~\eqref{e.M10.base} and~\eqref{e.M10.sum}. On its complement, Cauchy--Schwarz and Step~2 bound the contribution to the expectation by~$CJ_0^{-D/2}$. Taking the larger of the two thresholds on~$M$ leaves the constant in this trace estimate independent of~$m$.
\end{proof}

\begin{proof}[Proof of Propositions~\ref{p.boundaryvalues} and~\ref{p.moments}]
Assertion~(i) is in Proposition~\ref{p.cut}, and~(ii) holds on the probability-one event in the proof of Proposition~\ref{p.boundary}, with Lemma~\ref{l.M10.density}. For each level take~$\lfloor J^{10}\rfloor$ sites on a grid of spacing~$\lceil J^{100}\rceil$ in~$\A_J(0)$, which has room for this many even on a coordinate axis. By Proposition~\ref{p.positivity}, for all large~$j$ the matrix of the blocks~$[\Im G^\infty]_{xy}(E+\ii0)$ between any~$k\le\lfloor J^{10}\rfloor$ of them is positive definite for every~$E\in I$, and for~$k=1$ this holds at every site. This proves~(iii). The probability-one assertions use one fixed summable choice of the failure probabilities. Choosing~$I'$ and the structural parameters in terms of~$c_*$ and~$I$ gives the threshold of Proposition~\ref{p.boundaryvalues}. Integrating the conditional statements over the law of~$\mathbf c$ gives the joint conclusions of Proposition~\ref{p.moments}.
\end{proof}
\section{Homogenization of the response}
\label{s.M11}

For a real energy~$E\in I$, let~$\T$ and~$\mathcal F$ be the transform and the transfer matrix of~\eqref{e.M1.transform} and~\eqref{e.M1.transfer}, with the sliding averages specified below. We homogenize the symmetric part of the comparison matrix,
\begin{equation*}
\mathcal C_{\rm s}\coloneqq\frac12(\mathcal C+\mathcal C^{\mathrm t})\,,\qquad \mathcal C\coloneqq\T^{\mathrm t}\mathcal F\T\,.
\end{equation*}
The entries of this matrix can have either sign. Its quadratic form, however, is close to a minimum of the energy of the walk plus the square of a scalar field. We keep the scalar field in the minimization. This allows us to construct a uniformly elliptic operator on edges and sites, and to estimate its correctors in Section~\ref{ss.M11.correctors} using the range of dependence of the inputs.

\smallskip

Assume~\ref{a.C1}--\ref{a.C3} and~\ref{a.H}. Fix the structural parameters of Theorem~\ref{t.induction}, a bulk energy~$E\in I$ and a length~$J=J_j$. We make the definitions of~$a_J$ and~$\rho_J$ on the whole of~$I_{\rm sym}$ from Section~\ref{ss.setting}. We suppress the dependence on~$E$ and evaluate~\eqref{e.shifted} at time~$s_J$, so that~$\tau=J^{-2}$. The constants~$C,c>0$ may change from line to line and depend only on~$I$,~$c_*$ and the structural parameters, unless other dependence is indicated. We allow the threshold on~$M$ to depend also on~$\Rdep$.

\subsection{The coefficients and the two equations}

On a cube~$\Lambda$, let~$\mathcal Q$ average at~$x$ over the sites~$y\in\Lambda$ with~$\lvert y-x\rvert_\infty\le\ell_J=\lceil J^{0.6}\rceil$, dividing by their number. We use these sliding averages so that the rule in the interior commutes with translations. At~$z=E+\ii0$, when the positive branch exists, let
\begin{equation}
\label{e.M11.transform}
\upsilon\coloneqq\frac{\Im g}{v_*}\,,\qquad \T\coloneqq\Id+\diag(\upsilon-\one)\mathcal Q\,,\qquad \varpi\coloneqq\T^{\mathrm t}\one\,,
\end{equation}
where~$v_*=v_*(E)$. For the pair~$(z,\bar z)$ the transfer matrix is
\begin{equation}
\label{e.M11.transfer}
\mathcal F\coloneqq\Id-\bigl(\Id+\tau X^+_{s_J}(\Id-S)\bigr)^{-1}\tau X^+_{s_J}
\end{equation}
whenever the inverse exists. For local computations we use~\eqref{e.M11.transform} and~\eqref{e.M11.transfer} also at~$z=E+\ii J^{-10}$, changing~$g$ and~$X^+_{s_J}$ and keeping~$v_*(E)$ and~$\tau$.

\smallskip

For every~$x\in\Z^3$, compute~$\varpi_x$ at this latter parameter on the cube of side length~$\lceil J^{100}\rceil$ centered at~$x$, rounding the lower corner down in each coordinate. Every averaging box contributing at the center has its full size, so this transpose sum is the average of~$\upsilon$ on the sliding box about~$x$. Let~$\varpi_J(x)$ be the result clipped to the interval
\begin{equation*}
\bigl[1-M^{-0.40}\log(eM),1+M^{-0.40}\log(eM)\bigr]\,.
\end{equation*}
The cubes use the same conductances and driving Brownian motions. These are our inputs. A site carries only its Brownian motions. The variance factor involving~$S_{xx}$ is determined by the conductances on the incident bonds. A stationary field evaluated at~$x$ is a function of the inputs translated by~$x$. We write~$\langle\cdot,\cdot\rangle_{\rm st}$ and~$\lVert\cdot\rVert_{\rm st}$ for the inner product and norm in~$L^2$ of the joint law at the origin, summing over components.

\smallskip

Orient each bond from~$x$ to~$x+e_i$, for~$1\le i\le3$. Let~$\partial_i v(x)\coloneqq v(x+e_i)-v(x)$ and let~$\partial$ be the vector of these differences, taken only on internal bonds in a cube. We use real stationary fields with three edge components and a site component. On the edge components let~$\mathscr P$ be the orthogonal projection onto the closure of gradients of square integrable stationary site functions. On the site component it acts as the identity. The operator~$B_J$ constructed in Section~\ref{ss.M11.fields} by localizing the form of~$\mathcal C_{\rm s}$ acts on these fields. For~$\xi\in\R^3$, the coefficients are given by
\begin{equation}
\label{e.M11.minimum}
\xi^{\mathrm t}a_J\xi\coloneqq\min_{p\in(\xi,0)+\ran\mathscr P}\langle p,B_Jp\rangle_{\rm st}\,,\qquad \rho_J\coloneqq\E\varpi_J(0)\,.
\end{equation}

\begin{proposition}[Homogenized coefficients at length~$J$]
\label{p.homog}
For admissible parameters, all sufficiently large~$M$, every~$E$ in the enlarged bulk interval~$I_{\rm sym}$ of Section~\ref{ss.setting} and every~$J=J_j$, the coefficients in~\eqref{e.M11.minimum} are deterministic, with~$a_J$ symmetric positive definite and~$\rho_J>0$. With~$\ahom$ as in~\eqref{e.ahom}, we have
\begin{equation}
\label{e.homog}
\lVert a_J-\ahom\rVert+\lvert\rho_J-1\rvert\le CM^{-0.38}\,,\qquad c_*\Id_3\preceq\ahom\preceq\frac14\Id_3\,,
\end{equation}
with~$C$ independent of~$M$ and~$j$.
\end{proposition}

For~$J^{200}\le r\le J^{200B}$, let~$\Lambda$ be the cube of side length~$n=\lceil r^4\rceil$ centered within one site of the origin. For a function~$f$ on~$\R^3$ let~$f_r(x)\coloneqq f(x/r)$. On lattice fields we use the inner product~$\langle\cdot,\cdot\rangle_{(r)}\coloneqq r^{-3}\langle\cdot,\cdot\rangle_{\ell^2}$, conjugate linear in the first entry, with norm~$\lVert\cdot\rVert_{(r)}=r^{-\nf32}\lVert\cdot\rVert_{\ell^2}$. For~$f\in C^\infty_c(\R^3)$ and~$\zeta\in\C$ with~$\Re\zeta>0$, denote by~$\bar{u}$ the decaying solution on~$\R^3$ and by~$u$ the solution on~$\Lambda$, when defined, of the respective equations
\begin{equation}
\label{e.homresp}
\bigl(-\div a_J\nabla+\zeta\rho_J\bigr)\bar{u}=\rho_Jf\,,\qquad \bigl(r^2\tau\mathcal C_{\rm s}+\zeta\diag(\varpi)\bigr)u=\T^{\mathrm t}f_r\,.
\end{equation}
We will use the dependence of the continuum solution on the parameters to compare responses at nearby spectral parameters.

\begin{proposition}[Decay of the continuum response]
\label{p.decay}
For every constant symmetric~$a_J\succ0$ and~$\rho_J>0$, the solution~$\bar{u}$ of~\eqref{e.homresp} is holomorphic in~$\zeta$ on~$\Re\zeta>0$. For every integer~$k\ge0$, the function~$\partial_\zeta^k\bar{u}$, its first derivative in~$a_J$ and their spatial derivatives through order four are bounded by~$P_k(1+\lvert x\rvert)^{-10}$. Here~$P_k$ is a polynomial depending only on~$k$ in the support radius of~$f$ about~$0$, its~$C^{12}$ norm,~$1+\lvert\zeta\rvert+(\Re\zeta)^{-1}$,~$\rho_J+\rho_J^{-1}$ and~$\lVert a_J\rVert+\lVert a_J^{-1}\rVert$.
\end{proposition}

\begin{proposition}[Homogenized response]
\label{p.homresp}
Fix~$c_0>0$. There exist~$\nu_{\rm h},c>0$ such that for every fixed~$E\in I$, every~$D>0$,~$M\ge M_0(D)$ and~$r$ in the window, outside an event of probability at most~$C_Dr^{-D}$, the real branch exists and the following holds simultaneously for~$\lvert\zeta\rvert\le J^{\nu_{\rm h}}$,~$\Re\zeta\ge c_0J^{-\nu_{\rm h}}$ and smooth tests~$f,f_2$ with support radii and~$C^{12}$ norms at most~$J^{\nu_{\rm h}}$. The cube equation has a unique solution and
\begin{equation}
\label{e.homresp2}
\lVert u-\bar{u}_r\rVert_{(r)}+\lVert\T u-\upsilon\bar{u}_r\rVert_{(r)}\le CJ^{-c}\,,\qquad \Bigl\lvert r^{-3}\sum_{x\in\Lambda}\varpi_x(f_2\bar{u})_r(x)-\rho_J\int_{\R^3}f_2\bar{u}\Bigr\rvert\le CJ^{-c}\,.
\end{equation}
The second estimate holds also with~$\upsilon$ in place of~$\varpi$.
\end{proposition}

The constants in Proposition~\ref{p.homresp} may depend on~$c_0$. The exponents are uniform in the level, the fixed energy and the law with the given~$c_*$ and~$\Rdep$.

\subsection{The inputs and the form on the cube}

Index the real Gaussian coordinates at sites and on bonds by~$\iota$. Let~$W_\iota$ be independent standard real Brownian motions, independent also of~$\mathbf c$. Orient the bonds as above and use the adjoint block in the reverse direction. At each time multiply the diagonal coordinates by the square root of the variance in~\eqref{e.variance-c}, and the two coordinates of each complex entry by the square root of half this variance. On cut faces use the variance of the cube with the same motions. In particular, at time~$s_J$ the Gaussian inputs can be taken to be~$W_\iota(s_J)/\sqrt{s_J}$ with the corresponding variance factors at~$s_J$.

\begin{lemma}[Stationarity and independence]
\label{l.M11.inputs}
The law at time one is that of~\ref{a.H} given~$\mathbf c$. The joint law of the inputs is translation invariant. Restrictions to finitely many sets of sites and bonds are mutually independent if their vertex sets, consisting of the sites and both endpoints of the bonds, have pairwise distances greater than~$\Rdep$.
\end{lemma}

\begin{proof}
The variance factors give the conditional law, and translation invariance follows from~\ref{a.C1} and the independence of the driving motions from~$\mathbf c$. By~\ref{a.C2} the conductances in the first set are independent of those in the union of the others. Induction gives mutual independence. For events in each set specifying the conductances and the motions separately, the joint probability therefore factors, since the families of motions are disjoint. The~$\pi$--$\lambda$ theorem extends the factorization to the generated~$\sigma$-fields.
\end{proof}

For each~$R_{\rm in}>0$ we say that a field has input radius~$R_{\rm in}$ if its value at~$x$ uses only sites within distance~$R_{\rm in}$ of~$x$ and bonds with at least one endpoint there. Two such fields evaluated at sites at distance greater than~$2R_{\rm in}+2+\Rdep$ are independent.

\smallskip

At the real spectral parameter let~$\mathscr R\coloneqq\mathcal C_{\rm s}-\mathcal E_\tau$, with the energy~$\mathcal E_\tau$ and the relative norm~$\lVert\cdot\rVert_\tau$ of~\eqref{e.M1.energy}. We need the following bounds also for the comparison with the response at time one.

\begin{lemma}[The sliding averages]
\label{l.M11.form}
Fix a field as in~\ref{a.C3}. On the event~$\mathsf{Good}_J(H^\Lambda_{s_J};\mathfrak d;\mathsf a_j,\mathsf e_j)$ of Definition~\ref{d.good} for a datum~$\mathfrak d=(\Lambda,E,\mathcal G,\emptyset)$, at every level including~$j=0$, the real form satisfies
\begin{equation}
\label{e.M11.form}
\mathcal C\one=\mathcal C^{\mathrm t}\one=0\,,\qquad \lVert\T-\Id\rVert+\lVert\varpi-\one\rVert_\infty+\lVert\mathscr R\rVert_\tau\le CM^{-0.40}\,,\qquad \lVert\mathcal C-\mathcal C^{\mathrm t}\rVert_\tau\le CJ^{-3\gamma_3}\,.
\end{equation}
For every product partition into boxes of side lengths in~$[J,3J+3]$, write~$Q+k$ for the box displaced from~$Q$ by~$k\in\Z^3$ intervals. Whenever both boxes occur,
\begin{equation}
\label{e.M11.blocks}
\lVert\mathscr R_{Q,Q+k}\rVert\le C\min\bigl\{M^{-0.40},(1+\lvert k\rvert)^{-200}\bigr\}\,.
\end{equation}
\end{lemma}

\begin{proof}
The relative estimates of the induction are for averages on a partition. We first change the averages in the energy seminorm and then use the displacement estimates to obtain the decay in~\eqref{e.M11.blocks}.

\smallskip

\emph{Step 1.} Let~$\T_{\rm g}$ be the transform on the prescribed grid, defined as in~\eqref{e.M11.transform} with the average over the cell containing~$x$. By~(G2) and~\eqref{e.errorbounds},
\begin{equation}
\label{e.M11.average}
\sup_{x\in\Lambda}\sum_{y\in\Lambda}\mathcal Q_{yx}\lvert\upsilon_y-1\rvert^2+\lVert\T_{\rm g}-\Id\rVert^2\le CM^{-0.90}\,.
\end{equation}
Indeed, the centers~$y$ in the sum form a clipped box of side lengths at least~$\ell_J$ and each weight is at most~$C\ell_J^{-3}$. On the grid, the squared norm is the largest cell average of~$\lvert\upsilon-1\rvert^2$. Jensen's inequality in each row of~$\mathcal Q$, followed by summation, gives~$\lVert\T-\Id\rVert\le CM^{-0.45}$. Cauchy--Schwarz in each column gives the same bound on~$\lVert\varpi-\one\rVert_\infty$.

\smallskip

For site fields~$v,w$ we use the split~$u=v+Jw$. By~\eqref{e.M1.general.minimum} with~$\Psi=\Id$,
\begin{equation}
\label{e.M11.split}
\tau\langle u,\mathcal E_\tau u\rangle=\min_{u=v+Jw}\bigl\{\langle v,(\Id-S)v\rangle+\lVert w\rVert^2\bigr\}\,.
\end{equation}

\smallskip

\emph{Step 2.} Both sums of~$\mathcal C$ vanish by~\eqref{e.M1.transfer.sums} at~$\Delta=0$, whose derivation uses only~$\mathcal Q\one=\one$. Write~$\mathcal C_{\rm g}\coloneqq\T_{\rm g}^{\mathrm t}\mathcal F\T_{\rm g}$. By~(G3),~\eqref{e.M11.average} and Lemma~\ref{l.M1.recover} on the prescribed grid,~$\lVert\mathcal C_{\rm g}-\mathcal E_\tau\rVert_\tau\le C(\mathsf e_j+M^{-0.45})$ and
\begin{equation}
\label{e.M11.inverse}
\tau\lVert X^+_{s_J}-K^+_{s_J}\rVert\le CM^{-0.40}\,,\qquad \bigl\lVert\bigl(\Id+\tau X^+_{s_J}(\Id-S)\bigr)^{-1}\bigr\rVert\le2\,.
\end{equation}

\smallskip

\emph{Step 3.} Apply Lemma~\ref{l.M1.average} to~$\mathcal C_{\rm g}$ and to~$\mathcal C_{\rm g}-\mathcal C_{\rm g}^{\mathrm t}$, with~$\mathscr E=\mathcal E_\tau$,~$r=J$ and averages of range at most~$3\ell_J$. By~\eqref{e.M11.average},~$\theta\le CM^{-0.45}$. This gives~$\lVert\mathcal C-\mathcal E_\tau\rVert_\tau\le C(\mathsf e_j+M^{-0.45})$. Taking the symmetric part gives the bound on~$\mathscr R$. The relative estimate on~$\mathcal C_{\rm g}-\mathcal C_{\rm g}^{\mathrm t}$ in~(G4) and~\eqref{e.M1.comparable} give the last bound of~\eqref{e.M11.form}.

\smallskip

\emph{Step 4.} Commuting a site matrix with multiplication by~$x_i/J$ multiplies its entries by~$(x_i-y_i)/J$. For each coordinate the iterated commutators of~$\tau X^+_{s_J}$ through order~$200$ are bounded in operator norm. At order~$200$ this follows from the displacement errors of~(G1) and the walk estimate for~$K^+_{s_J}=(\Id-s_JS)^{-1}$,
\begin{equation*}
\sup_{x\in\Lambda}\sum_{y\in\Lambda}\tau K^+_{s_J}(x,y)\bigl(1+\lvert x-y\rvert/J\bigr)^{200}\le C\,.
\end{equation*}
This follows by summing~$K^+_{s_J}(x,y)\le C(1+\lvert x-y\rvert)^{-1}\exp(-c\lvert x-y\rvert/J)$ over shells, since~$J\le n$. See~\eqref{e.M1.kernel}. Symmetry gives the column bound, so the Schur test applies. The same walk estimate gives the bounds for~$\mathcal E_\tau$, since~$\Id-\mathcal E_\tau=\tau(1+\tau)^{-1}(\Id-(1+\tau)^{-1}S)^{-1}$ and~$(1+\tau)^{-1}$ corresponds to length~$\sqrt{1+\tau}\,J$.

\smallskip

For the intermediate orders use~\eqref{e.M11.inverse} and interpolation of displacements. We recall the argument for the operator norm. A multiplier in~$(x_i-y_i)/J$ with integrable Fourier transform has norm at most a constant times the integral of the absolute transform, by Fourier inversion and diagonal unitary conjugations. Split the power of order~$k$, for~$0<k<200$, by a smooth cutoff equal to one on~$[-1,1]$ and zero outside~$[-2,2]$. On the cutoff use the original matrix, and on its complement use the matrix with displacement of order~$200$ and the remaining power of order~$k-200$. Both multipliers belong to~$H^1(\R)$ and thus have integrable transforms.

\smallskip

The commutators of~$\T$ are bounded by its range and~\eqref{e.M11.average}, using Jensen's inequality with the bounded powers of the displacement on the averaging boxes. Those of~$S$ are bounded by its range and its row and column sums. Commuting through an inverse inserts the negative commutator of the original matrix between two copies of its inverse. The product rule and~\eqref{e.M11.inverse} therefore give the bounds through order~$200$ for~$\mathscr R$. For~$\lvert k\rvert_\infty\ge2$ the two boxes are separated in one coordinate by at least~$(\lvert k\rvert_\infty-1)J$. On this block recover the original entries from the displacement of order~$200$ by the inverse power, cut off smoothly below half the separation. Rescaling the multiplier to unit separation gives the factor~$C(\lvert k\rvert_\infty-1)^{-200}$. Both estimates follow from Lemma~\ref{l.M2.interp}. Combining this with~$\lVert\mathscr R\rVert\le CM^{-0.40}$ proves~\eqref{e.M11.blocks}.
\end{proof}

\subsection{An operator on edge and scalar fields}
\label{ss.M11.fields}

With the split~\eqref{e.M11.split} for~$\mathcal E_\tau$, the quadratic form on real vectors becomes
\begin{equation}
\label{e.M11.energy}
\tau\langle u,\mathcal C_{\rm s}u\rangle=\min_{u=v+Jw}\Bigl\{\sum_{x,i}c_{x,x+e_i}\lvert\partial_i v(x)\rvert^2+\lVert w\rVert^2+J^{-2}\langle u,\mathscr Ru\rangle\Bigr\}\,,
\end{equation}
where the sum counts each internal bond once. The last term depends only on~$(\partial v,w)$, since~$\mathscr R\one=0$. We extend it to all edge and scalar fields. An extension obtained by first projecting onto gradients on the whole cube would depend on values arbitrarily far away. Instead we recover~$v$ up to a constant on each of the boxes in~\eqref{e.M11.blocks}, and compare the constants on neighboring boxes.

\smallskip

Use the translates of the partition of~$\Z^3$ into cubes of side length~$\lceil J\rceil$ by integer vectors modulo~$\lceil J\rceil$. On~$\Lambda$ intersect the coordinate intervals with the cube and merge each nonempty short end interval with its neighbor. For a fixed partition, let~$v_Q$ be the mean of~$v$ on~$Q$,~$u_Q^\circ$ the restriction of~$u-v_Q$ to~$Q$ and~$b_{QQ'}\coloneqq v_{Q'}-v_Q$. The cancellation used in~\eqref{e.M11.energy} gives
\begin{equation}
\label{e.M11.means}
\langle u,\mathscr Ru\rangle=\sum_{Q,Q'}\Bigl(\langle u_Q^\circ,\mathscr R_{QQ'}u_{Q'}^\circ\rangle+2b_{QQ'}\langle u_Q^\circ,\mathscr R_{QQ'}\one_{Q'}\rangle-\frac12 b_{QQ'}^2\langle\one_Q,\mathscr R_{QQ'}\one_{Q'}\rangle\Bigr)\,.
\end{equation}
Here~$\one_Q$ is one on~$Q$, and the sum is over ordered pairs. Indeed, expand~$u$ as the fluctuation and the constant on each cell. Symmetry gives twice the mixed term, in which the row sum permits subtracting~$v_Q$ from~$v_{Q'}$. The two zero sums cancel the squares of the individual means in the last term.

\smallskip

For a field~$p$ with edge part~$p_{\rm e}$ and scalar part~$w$, project~$p_{\rm e}$ on the internal bonds of~$Q$ orthogonally onto gradients. Define~$u_Q^\circ$ to be the mean-zero potential of the projection plus~$Jw$ on~$Q$. For two adjacent boxes, project on their union, including the bonds joining them, and let~$b_{QQ'}$ be the difference of the means of this potential, in the order above. For distinct boxes in lexicographic order, join them by changing the three cell indices in order and sum the adjacent differences. Reverse the path for the reverse pair and take~$b_{QQ}=0$. Both constructions agree with the preceding ones when~$p_{\rm e}=\partial v$.

\begin{lemma}
\label{l.M11.reconstruction}
For each offset~$k$, the terms on the right of~\eqref{e.M11.means} with~$Q'=Q+k$, multiplied by~$J^{-2}$, define by polarization a form on all fields of norm at most
\begin{equation}
\label{e.M11.offset}
C(1+\lvert k\rvert)^2\sup_Q\lVert\mathscr R_{Q,Q+k}\rVert\,.
\end{equation}
This holds also on the infinite partition with arbitrary blocks in place of~$\mathscr R_{Q,Q+k}$.
\end{lemma}

\begin{proof}
By the Poincar\'e inequality and the contraction of the orthogonal projections,
\begin{equation*}
\sum_Q\lVert u_Q^\circ\rVert^2\le CJ^2\lVert p\rVert^2\,,\qquad \sum_QJ^3\lvert b_{Q,Q+k}\rvert^2\le CJ^2(1+\lvert k\rvert)^2\lVert p\rVert^2\,.
\end{equation*}
Indeed, on an adjacent pair the difference of means is bounded by~$CJ^{-\nf12}$ times the edge norm on the union, by dividing the Poincar\'e bound by the square root of the cell volume. At each step of the path the unions have bounded overlap as~$Q$ varies. The triangle inequality in the square sum gives the factor~$1+\lvert k\rvert$ before squaring. Since~$\lVert\one_Q\rVert\le CJ^{\nf32}$, Cauchy--Schwarz in each of the three sums proves~\eqref{e.M11.offset}.
\end{proof}

Let~$\diag(\mathbf c,1)$ multiply the edge components by the conductances and leave the scalar unchanged. To this operator add the polarization of~$J^{-2}$ times the right side of~\eqref{e.M11.means}, averaged uniformly over the~$\lceil J\rceil^3$ translates, to define~$B^\Lambda$ on the cube. We use its sesquilinear extension on complex fields. By~\eqref{e.M11.blocks} and Lemma~\ref{l.M11.reconstruction},
\begin{equation}
\label{e.M11.sum}
\lVert B^\Lambda-\diag(\mathbf c,1)\rVert\le C\sum_{k\in\Z^3}(1+\lvert k\rvert)^2\min\bigl\{M^{-0.40},(1+\lvert k\rvert)^{-200}\bigr\}\le CM^{-0.39}\,.
\end{equation}
Indeed, splitting at~$\lvert k\rvert=M^{0.40/200}$ gives the exponent~$0.40(1-5/200)$. The estimate is on all fields, including those whose edge components are not gradients.

\smallskip

For~$u=v+Jw$ and tests~$u'=v'+Jw'$, the weak equation we use is
\begin{equation}
\label{e.M11.weak}
r^2\langle(\partial v',w'),B^\Lambda(\partial v,w)\rangle_{(r)}+\zeta\langle u',\varpi u\rangle_{(r)}=\langle u',\T^{\mathrm t}f_r\rangle_{(r)}\,.
\end{equation}
Testing with~$u'=0$ gives precisely the minimizing split of~\eqref{e.M11.energy}, since the last term there is constant at fixed~$u$. The split is unique and linear in~$u$. Testing with the minimizing split of each~$u'$ and polarizing~\eqref{e.M11.energy} gives the second equation of~\eqref{e.homresp}. Conversely, these two classes of tests span all pairs, so a solution of that equation with its minimizing split solves~\eqref{e.M11.weak}.

\paragraph{The stationary operator.} On each translated partition of~$\Z^3$, keep the pairs~$Q,Q+k$ with~$\lvert k\rvert_\infty\le J^{0.1}$. For each unordered pair use one cube of side length~$\lceil J^{100}\rceil$ centered at the midpoint of the two box centers, with the same rounding rule as for~$\varpi_J$. Compute~$\mathscr R$ there at~$E+\ii J^{-10}$ by~\eqref{e.M11.transform} and~\eqref{e.M11.transfer}, using the walk on this cube. Take the symmetric part of the comparison matrix before extracting the block. If the inverse in~\eqref{e.M11.transfer} fails, take the zero block. Otherwise clip the extracted block radially in operator norm at
\begin{equation}
\label{e.M11.clip}
\log(eM)\min\bigl\{M^{-0.40},(1+\lvert k\rvert)^{-200}\bigr\}\,.
\end{equation}
This multiplies a block exceeding the indicated bound by the ratio of the bound to its norm. Use its transpose for the reverse pair and zero for omitted pairs. The positive branch used to compute~$\varpi_J$ always exists by Proposition~\ref{p.stability} and does not require the inverse in~\eqref{e.M11.transfer}.

\smallskip

Define~$B_J$ by the construction of~$B^\Lambda$ on the infinite partitions using these blocks on the right side of~\eqref{e.M11.means}. We use the expression on the right as a quadratic form in the reconstructed data. No cancellation of sums of the clipped blocks is needed. By Lemma~\ref{l.M11.reconstruction} and the sum in~\eqref{e.M11.sum}, this gives a bounded self-adjoint operator, first on finitely supported fields and then on~$\ell^2$, with
\begin{equation}
\label{e.M11.elliptic}
\lVert B_J-\diag(\mathbf c,1)\rVert\le CM^{-0.39}\log(eM)\le CM^{-0.389}\,,\qquad \frac{c_*}2\Id\preceq B_J\preceq2\Id\,.
\end{equation}
The last bounds hold for large~$M$ by~\ref{a.C3}, on every sample, and hold also for~$B^\Lambda$ on the event of Lemma~\ref{l.M11.form}. A path used in the reconstruction lies within distance~$CJ^{1.1}$ of both its end boxes. Thus a row at~$x$ has range and input radius at most~$J^{101}$, including all bonds incident to the auxiliary cubes. The same input radius suffices for~$\varpi_J(x)$. Translation permutes the partitions and commutes with the orientation, rounding and clipping rules, so it translates the operator and mass.

\subsection{Comparison in the interior}

Only the field on one side of the form will be supported away from the boundary. We identify the location of an edge with its initial vertex and extend cube fields by zero when pairing them with fields on~$\Z^3$.

\begin{lemma}
\label{l.M11.interior}
For every~$D>0$ and~$M\ge M_0(D)$, given the conductances satisfying~\ref{a.C3}, outside conditional probability~$C_Dr^{-D}$ the real branch exists, Lemma~\ref{l.M11.form} applies and
\begin{equation}
\label{e.M11.interior}
\lvert\langle p',(B^\Lambda-B_J)p\rangle\rvert\le CJ^{-3}\lVert p'\rVert\lVert p\rVert\,,\qquad \lvert\varpi_x-\varpi_J(x)\rvert\le CJ^{-3}
\end{equation}
for every~$p'$ on the cube and all~$p,x$ with~$\supp p$ and~$x$ at distance at least~$J^{102}$ from the faces.
\end{lemma}

\begin{proof}
The auxiliary cubes agree with the large cube in their interiors before taking the shifted resolvent. To recover this agreement for the comparison matrices we work at the common spectral parameter~$E+\ii J^{-10}$, where the diagonal trace equations contract locally.

\smallskip

\emph{Step 1.} Take the full cube and all the auxiliary cubes used for the masses in~\eqref{e.M11.interior} and for the retained paths meeting the indicated interior, including their boxes. These auxiliary cubes are contained in~$\Lambda$, since~$CJ^{1.1}+C J^{100}<J^{102}$. Their number is bounded by a fixed power of~$J$, counting all shifts, cells and offsets. All side lengths lie in~$[J^{90},J^{B^3}]$, since~$n\le J^{800B+1}$ and~$800B+1<B^3$.

\smallskip

Use Theorem~\ref{t.induction} at~$E\in I_j$ with one prescribed grid per cube and~$Z=\{E+\ii J^{-10}\}$. For a list of at most~$J^k$ cubes choose the marginal confidence~$D_0$ with~$90D_0>k+200BD+1$, completing the admissible choices before choosing~$M_0$. The sum of the failure probabilities is at most~$Cr^{-D}$. The input matrices have norm at most~$J$ by~\eqref{e.R1bounds}. This bound also follows from the block tail in Proposition~\ref{p.cut} by scaling to time~$s_J$ and requiring every block to have norm at most~$J/7$.

\smallskip

We check the hypotheses of Proposition~\ref{p.paramchange} at~$h_*=J$, with the old parameter~$E+\ii J^{-10}$ and the new parameter~$E$. The block bounds follow from~(G5). By Lemma~\ref{c.endnorm} the inverse is at most~$J^{0.001}$ on~$\ell^\infty$.

\smallskip

We may therefore apply~\eqref{e.paramchange} on each cube to obtain
\begin{equation}
\label{e.M11.change}
\lVert g(E+\ii J^{-10})-g(E)\rVert_\infty\le J^{-7}\,,\qquad \lVert X^+_{s_J}(E+\ii J^{-10})-X^+_{s_J}(E)\rVert\le J^{-5}\,.
\end{equation}
Here the argument of~$X^+_{s_J}$ specifies the upper member of the conjugate pair. The matrices inverted in~\eqref{e.M11.transfer} and their inverses have bounded norms at both parameters by~\eqref{e.M11.inverse} and perturbation. Since the row and column sums of~$\mathcal Q$ are bounded, the change in~$\mathscr R$ in operator norm and in~$\varpi$ in supremum norm is at most~$CJ^{-5}$.

\smallskip

\emph{Step 2.} Compare one auxiliary cube with~$\Lambda$ at the nonreal parameter. At sites at least two steps from its faces, the rows of the two walks and of the two input matrices agree, by the common driving motions and the use of the same conductances. Each point within~$2J^{60}$ of its center is at distance greater than~$2J^{52}$ from the complement of this common region. At each such site the traces and the full block rows and columns of the shifted resolvents agree to within~$C_Nn^{-N}$ for every fixed~$N$, in operator norm for the rows and columns after extension by zero. See Lemma~\ref{l.M2.agreement}.

\smallskip

\emph{Step 3.} The entries of~$X^+_{s_J}$ are the squared Hilbert--Schmidt norms of the resolvent blocks divided by~$M$. Thus the preceding agreement holds for these matrices in the interior, and by~\eqref{e.M2.exponential} discarding entries beyond distance~$J^{13}$ changes both absolute row and column sums by at most~$C_Nn^{-N}$. Write~$\mathscr W$ for the matrix in the inverse in~\eqref{e.M11.transfer} formed with the truncated two-resolvent matrix. Both~$\mathscr W$ and~$\mathscr W^{-1}$ are bounded by Step~1. With the same sufficiently small~$c_{\rm inv}>0$ in both cubes, we have
\begin{equation*}
\Bigl\lVert \mathscr W^{-1}-c_{\rm inv}\sum_{i'=0}^{k-1}(\Id-c_{\rm inv}\mathscr W^*\mathscr W)^{i'}\mathscr W^*\Bigr\rVert\le Ce^{-ck}
\end{equation*}
by the geometric series. Take~$k=\lceil C_N\log n\rceil$ with~$C_N$ sufficiently large. These products have range~$O(J^{13}\log n)$, and for~$\mathcal E_\tau$ the geometric series in~$S/(1+\tau)$ needs only~$O_N(J^2\log n)$ terms. The boxes, the products and the sliding averages thus lie within the region of agreement when evaluating the desired blocks. Telescoping the products gives agreement there in operator norm to every fixed polynomial precision. The mass comparison at the center uses just the traces in the sliding boxes.

\smallskip

\emph{Step 4.} Returning to the real spectral parameter on~$\Lambda$ by~\eqref{e.M11.change} leaves a discrepancy at most~$CJ^{-5}$ in each retained block and each mass. By~\eqref{e.M11.form} and~\eqref{e.M11.blocks}, for large~$M$ the real mass lies in its clipping interval and the norms of the real blocks are bounded by~\eqref{e.M11.clip}. The excess of the auxiliary norm over its bound is at most the discrepancy, so clipping at most doubles the error.

\smallskip

For a retained pair contributing to the pairing with~$p$, both boxes and the entire path lie in the interior where the two partitions and reconstructions coincide. For larger offsets the estimate~\eqref{e.M11.offset} applies to the whole finite partition, including the end boxes. The two contributions, divided by~$\lVert p'\rVert\lVert p\rVert$ for nonzero fields, are bounded by
\begin{equation*}
CJ^{-4}\sum_{\lvert k\rvert_\infty\le J^{0.1}}(1+\lvert k\rvert)^2+C\sum_{\lvert k\rvert_\infty>J^{0.1}}(1+\lvert k\rvert)^{-198}\le C(J^{-3.5}+J^{-19.5})\,.
\end{equation*}
Here we used the weaker bound~$CJ^{-4}$ for a retained block. This proves~\eqref{e.M11.interior}.
\end{proof}

\subsection{The stationary minimum}

\begin{proof}[Proof of Proposition~\ref{p.homog}]
The bounds~\eqref{e.M11.elliptic} pass to the stationary space. Indeed, restrict a stationary input to a cube enlarged by the range, apply the spatial norm bound on the cube, take expectation and divide by its volume. The ratio of volumes tends to one as the side length tends to infinity at fixed~$J$. For the form bounds, restrict both fields to the cube. The contribution from the boundary strip of width~$J^{101}$ divided by the volume tends to zero by Cauchy--Schwarz and the norm bound. The same argument with two fields gives self-adjointness.

\smallskip

One may use only the conductances and the standardized Brownian values at~$s_J$ in~\eqref{e.M11.minimum}. Conditional expectation given these inputs commutes with shifts, hence preserves the closure of gradients. It also commutes with~$B_J$, by the finite row formula. Thus the energy splits as the energy of the conditional expectation plus the nonnegative energy of the remainder.

\smallskip

Let~$\mathcal K\coloneqq\Id-4B_J/(4+c_*)$. By~\eqref{e.M11.elliptic}, its norm on both spaces is at most~$q\coloneqq(4-c_*)/(4+c_*)<1$. For each~$1\le i\le3$, let
\begin{equation}
\label{e.M11.series}
p^{(i)}\coloneqq\sum_{k=0}^\infty(\mathscr P\mathcal K)^k(e_i,0)\,.
\end{equation}
A stationary gradient has expectation zero by Lemma~\ref{l.M11.inputs}. Thus~$\mathscr P(e_i,0)=0$ and the identity~$p^{(i)}-(e_i,0)=\mathscr P\mathcal Kp^{(i)}$ gives
\begin{equation}
\label{e.M11.flux}
\mathscr P B_Jp^{(i)}=0\,,\qquad a_Je_i=\E(B_Jp^{(i)})_{\rm e}(0)\,.
\end{equation}
Indeed, the first equality is the vanishing of the first variation in~\eqref{e.M11.minimum}. By coercivity the unique minimizer is~$\sum_i\xi_i p^{(i)}$. Pairing the minimizer for~$e_i$ with the one for~$e_{i'}$ gives the second equality and symmetry. In particular the scalar flux vanishes, and the edge flux is orthogonal to gradients. The norm of the minimizer is at most~$C\lvert\xi\rvert$ by comparison with~$(\xi,0)$, and its mean edge component is~$\xi$. This gives positive definiteness by Jensen's inequality.

\smallskip

For~$\diag(\mathbf c,1)$ the minimizing scalar is zero. Conditioning the edge field on~$\mathbf c$ preserves the closure of gradients, since conditional expectation commutes with shifts and is a contraction. By Jensen's inequality this conditioning cannot increase the energy. Bounded potentials suffice by truncation, since differences are bounded on~$L^2$. The resulting minimum is therefore exactly~$\xi^{\mathrm t}\ahom\xi$ by~\eqref{e.ahom}. The lower bound in~\eqref{e.homog} follows from the mean and~\ref{a.C3}. For the upper bound, stationarity gives
\begin{equation*}
2\sum_{i=1}^3\E c_{0,e_i}=\E\sum_{y\sim0}c_{0y}\le\frac12\,,
\end{equation*}
so the constant trial field has energy at most~$\frac14\lvert\xi\rvert^2$. Evaluating each minimum on the minimizer of the other gives~$\lVert a_J-\ahom\rVert\le CM^{-0.389}$ by~\eqref{e.M11.elliptic}. The clipping interval gives~$\lvert\rho_J-1\rvert\le M^{-0.40}\log(eM)$, proving~\eqref{e.homog}.
\end{proof}

\subsection{Correctors depending on finitely many inputs}
\label{ss.M11.correctors}

By the geometric convergence of~\eqref{e.M11.series}, a multiple of~$\log J$ terms suffices for an error bounded by a negative power of~$J$. Even the first nonconstant term, however, involves the projection onto gradients, which has infinite range. We approximate this projection by a polynomial in differences. The estimate we need is on fields determined by nearby inputs, since the error of the approximation in operator norm need not tend to zero.

\smallskip

Let~$\partial^*$ be the adjoint of the gradient, with~$\partial_i^*v(x)=v(x-e_i)-v(x)$ on the lattice and the corresponding reverse shift on stationary fields. On~$\ell^2$ use~$\mathscr P$ also for the analogous projection onto the closure of gradients and all scalars. The operator~$\mathscr L\coloneqq\partial^*\partial$ has spectrum in~$[0,12]$ on both spaces. For integers~$R\ge2$ and~$0\le\lambda\le12$ let
\begin{equation}
\label{e.M11.polynomials}
\Phi_R(\lambda)\coloneqq\Bigl(\frac{\sin(R\arcsin\sqrt{\lambda/12})}{R\sqrt{\lambda/12}}\Bigr)^4\,,\qquad \Upsilon_R(\lambda)\coloneqq\frac{1-\Phi_R(\lambda)}{\lambda}\,,
\end{equation}
with the values at zero given by continuity. By the sine addition formula the quotient before taking the fourth power is a polynomial of degree~$R-1$ and definite parity in~$\sqrt{1-\lambda/12}$. Its fourth power is a polynomial of degree at most~$2R$ in~$\lambda$, with value one at zero. Thus both functions in~\eqref{e.M11.polynomials} are polynomials. The quotient has modulus at most one by the same addition formula. Using also Taylor's formula when~$R\sqrt\lambda\le1$, we obtain
\begin{equation*}
0\le\Phi_R(\lambda)\le\min\{1,CR^{-4}\lambda^{-2}\}\,,\qquad 0\le1-\Phi_R(\lambda)\le C\min\{1,R^2\lambda\}\,.
\end{equation*}
Let~$\mathscr P_R$ act by~$\partial\Upsilon_R(\mathscr L)\partial^*$ on edges and by the identity on the scalar. It has range at most~$CR$ and norm at most one. Indeed, on edges it equals~$(\Id-\Phi_R(\mathscr L))\mathscr P$, as is seen on gradients and their orthogonal complement by commuting the shifts. Here functions of~$\mathscr L$ act componentwise. On either space the bound on~$\sqrt\lambda\,\Upsilon_R(\lambda)$ gives
\begin{equation}
\label{e.M11.potential}
\lVert\partial\Upsilon_R(\mathscr L)\rVert+\lVert\Upsilon_R(\mathscr L)\partial^*\rVert\le CR\,.
\end{equation}

\begin{lemma}
\label{l.M11.projection}
For every stationary field~$Y$ of input radius~$R_{\rm in}\ge J^{101}$ and every integer~$R\ge2$,
\begin{equation}
\label{e.M11.projection}
\lVert\Phi_R(\mathscr L)(Y-\E Y)\rVert_{\rm st}+\lVert(\mathscr P-\mathscr P_R)Y\rVert_{\rm st}\le C\min\bigl\{1,(R_{\rm in}/R)^{\nf32}\bigr\}\lVert Y\rVert_{\rm st}\,.
\end{equation}
The first estimate also holds for scalar fields.
\end{lemma}

\begin{proof}
For large~$M$ we have~$J_0^{101}\ge\max\{\Rdep,2\}$. By Lemma~\ref{l.M11.inputs} the covariance of a component at~$0$ and~$x$ vanishes for~$\lvert x\rvert>2R_{\rm in}+2+\Rdep$, and~$2R_{\rm in}+2+\Rdep\le4R_{\rm in}$. Its Fourier series is bounded by~$CR_{\rm in}^3\lVert Y\rVert_{\rm st}^2$ by Cauchy--Schwarz. Expanding the finite convolution, the mean square of the corresponding centered component after applying~$\Phi_R(\mathscr L)$ equals the integral of the squared symbol against this series with normalized Fourier measure. Since~$2\sum_i(1-\cos\xi_i)$ is comparable to~$\lvert\xi\rvert^2$ on~$[-\pi,\pi]^3$,
\begin{equation*}
\int_{[-\pi,\pi]^3}\Bigl\lvert\Phi_R\Bigl(2\sum_i(1-\cos\xi_i)\Bigr)\Bigr\rvert^2\frac{d\xi}{(2\pi)^3}\le C\int_{\R^3}\min\bigl\{1,(R\lvert\xi\rvert)^{-8}\bigr\}\,d\xi\le CR^{-3}\,.
\end{equation*}
Taking the square root gives the power~$\nf32$. Use also the contraction bound. The projection difference vanishes on scalars and on constant edges, and on edges it is~$\mathscr P\Phi_R(\mathscr L)$. This proves~\eqref{e.M11.projection}.
\end{proof}

From here on take~$R=\lceil J^{120}\rceil$ for the correctors. For a tensor field~$\Sigma$ we write~$(\partial^*\cdot\Sigma)_{i'}=\sum_i\partial_i^*\Sigma_{ii'}$, contracting the first index. For a vector this is the scalar adjoint difference.

\begin{lemma}[Approximate correctors and fluxes]
\label{l.M11.correctors}
There exist~$c_{\rm st}>0$ and stationary fields~$\tilde p^{(i)}=(e_i+\partial v^{(i)},w^{(i)})$, antisymmetric tensors~$\Sigma_i$, an edge field~$\Sigma_0$ and residuals~$Y_0,\ldots,Y_3$, all of input radius at most~$J^{123}$, including the potentials, such that for~$1\le i\le3$,
\begin{equation}
\label{e.M11.residuals}
B_J\tilde p^{(i)}=(a_Je_i+\partial^*\cdot\Sigma_i,0)+Y_i\,,\qquad \varpi_J-\rho_J=\partial^*\cdot\Sigma_0+Y_0\,,
\end{equation}
and
\begin{equation}
\label{e.M11.stationary}
\lVert\tilde p^{(i)}-p^{(i)}\rVert_{\rm st}+\sum_{i'=0}^3\lVert Y_{i'}\rVert_{\rm st}\le CJ^{-c_{\rm st}}\,.
\end{equation}
\end{lemma}

\begin{proof}
After one projection the field need no longer have finite input radius. We keep a decomposition into local fields so we can apply~\eqref{e.M11.projection} at each step of the series.

\smallskip

\emph{Step 1.} Let~$R_{\rm min}=\lceil J^{102}\rceil$. For a decomposition~$Y=\sum_{k\ge0}Y^{(k)}$ into fields of input radii at most~$2^k R_{\rm min}$, consider the sum
\begin{equation}
\label{e.M11.weight}
\sum_{k\ge0}2^k\lVert Y^{(k)}\rVert_{\rm st}\,.
\end{equation}
If this is finite,~$B_JY$ and~$\mathcal K Y$ admit decompositions with sums at most a constant times~\eqref{e.M11.weight}. Indeed, by the range and input radius of~$B_J$ we can increase the index of each term by one and apply~\eqref{e.M11.elliptic}.

\smallskip

For~$\mathscr P Y^{(k)}$ start with~$\mathscr P_{2^kR_{\rm min}}Y^{(k)}$ and add the differences
\begin{equation*}
\bigl(\mathscr P_{2^{k+m+1}R_{\rm min}}-\mathscr P_{2^{k+m}R_{\rm min}}\bigr)Y^{(k)}\,,\qquad m\ge0\,.
\end{equation*}
By~\eqref{e.M11.projection} the expansion converges and the difference has norm at most~$C2^{-\nf32 m}\lVert Y^{(k)}\rVert_{\rm st}$. Its input radius is at most~$C2^{k+m}R_{\rm min}$, so its contribution to~\eqref{e.M11.weight} is at most~$C2^k2^{-\nf12 m}\lVert Y^{(k)}\rVert_{\rm st}$. This is where we need the power in~\eqref{e.M11.projection} to exceed one. The resulting absolutely convergent sum can be grouped by input radius. Consequently, for a fixed~$C_{\rm prj}>1$, each partial sum of~\eqref{e.M11.series} through degree~$k$, also after one further action of~$B_J$ or~$\mathcal K$, admits a decomposition with~\eqref{e.M11.weight} at most~$C_{\rm prj}^{k+2}$. Applying~\eqref{e.M11.projection} term by term and using~$\min\{1,(R_{\rm in}/R)^{\nf32}\}\le R_{\rm in}/R$ bounds either error there by~$CR_{\rm min} C_{\rm prj}^{k+2}/R$.

\smallskip

\emph{Step 2.} Choose~$c_{\rm prj}>0$ sufficiently small and let
\begin{equation*}
k_{\rm prj}\coloneqq\lfloor c_{\rm prj}\log J\rfloor\,,\qquad C_{\rm prj}^{k_{\rm prj}+2}\le J^5\,.
\end{equation*}
For a fixed direction~$i$ start with~$p_0=\tilde p_0=(e_i,0)$ and iterate
\begin{equation*}
p_{k+1}=(e_i,0)+\mathscr P\mathcal K p_k\,,\qquad \tilde p_{k+1}=(e_i,0)+\mathscr P_R\mathcal K\tilde p_k\,.
\end{equation*}
Let~$\tilde p^{(i)}=\tilde p_{k_{\rm prj}}$. Its potential~$v^{(i)}$ is~$\Upsilon_R(\mathscr L)\partial^*$ applied to the edge part of~$\mathcal K\tilde p_{k_{\rm prj}-1}$, and~$w^{(i)}$ is the scalar part of the latter field. Subtracting the iterations, for~$k<k_{\rm prj}$ we get
\begin{equation*}
\lVert\tilde p_{k+1}-p_{k+1}\rVert_{\rm st}\le q\lVert\tilde p_k-p_k\rVert_{\rm st}+CR_{\rm min}J^5/R\,.
\end{equation*}
The new error is estimated on the exact iterate~$\mathcal K p_k$ by Step~1. Summing and adding the tail of~\eqref{e.M11.series} gives~$C(J^{-13}+q^{k_{\rm prj}})\le CJ^{-c_{\rm st}}$ for some fixed~$0<c_{\rm st}<1$.

\smallskip

\emph{Step 3.} Let~$y^{(i)}\coloneqq(B_J\tilde p^{(i)})_{\rm e}-a_Je_i$. For coordinates~$i',i''$ define
\begin{equation*}
(\Sigma_i)_{i'i''}\coloneqq\Upsilon_R(\mathscr L)\bigl(\partial_{i'}y^{(i)}_{i''}-\partial_{i''}y^{(i)}_{i'}\bigr)\,,\qquad \Sigma_0\coloneqq\partial\Upsilon_R(\mathscr L)(\varpi_J-\rho_J)\,.
\end{equation*}
As in~\cite[Chapter~6]{ArmstrongKuusiMourrat2019},~$\Sigma_i$ is an approximate flux corrector. Commuting the differences gives
\begin{equation}
\label{e.M11.divergence}
\partial^*\cdot\Sigma_i=(\Id-\Phi_R(\mathscr L))y^{(i)}-\mathscr P_R y^{(i)}\,.
\end{equation}
Thus the edge component of~$Y_i$ in~\eqref{e.M11.residuals} is~$\Phi_R(\mathscr L)y^{(i)}+\mathscr P_R y^{(i)}$. For the exact flux difference~$(B_Jp^{(i)})_{\rm e}-a_Je_i$, the mean and the projection both vanish by~\eqref{e.M11.flux}. Its image under~$\mathscr P_R$ therefore vanishes as well. Its image under~$\Phi_R(\mathscr L)$ has norm at most~$C(J^{-13}+q^{k_{\rm prj}})$ by Step~1 applied to the centered partial sum after multiplication by~$B_J$, followed by the tail estimate. Replacing the exact field by~$\tilde p^{(i)}$ introduces an error bounded by Step~2. The exact scalar flux vanishes, so Step~2 controls the entire scalar component of~$Y_i$. For the mass use~$\partial^*\cdot\Sigma_0=(\Id-\Phi_R(\mathscr L))(\varpi_J-\rho_J)$ to obtain~$Y_0=\Phi_R(\mathscr L)(\varpi_J-\rho_J)$. Apply Lemma~\ref{l.M11.projection} with~$R_{\rm in}=J^{101}$. This proves~\eqref{e.M11.stationary}. The input radii of all the constructed fields are at most~$C(k_{\rm prj}+1)(R+J^{101})\le J^{123}$.
\end{proof}

\subsection{Spatial averages of the correctors}

For a lattice box~$Q$ let~$\lVert Y\rVert_{2,Q}\coloneqq\bigl(\lvert Q\rvert^{-1}\sum_{x\in Q}\lvert Y(x)\rvert^2\bigr)^{\nf12}$, with all forward components counted at their initial vertex. We use a fixed product partition of~$\Lambda$ into cells of side lengths between~$J^{150}$ and~$3J^{150}$.

\begin{lemma}
\label{l.M11.averages}
On every sample, for every box~$Q$ of side lengths at least~$J^{125}$, the fields of Lemma~\ref{l.M11.correctors} satisfy
\begin{equation}
\label{e.M11.averages}
\sum_{i=1}^3\bigl(\lVert\tilde p^{(i)}\rVert_{2,Q}+R^{-1}\lVert v^{(i)}\rVert_{2,Q}\bigr)+\sum_{i=0}^3\bigl(\lVert Y_i\rVert_{2,Q}+R^{-1}\lVert\Sigma_i\rVert_{2,Q}\bigr)\le C\,.
\end{equation}
Fix~$0<c_{\rm av}<c_{\rm st}$. For every~$D>0$, outside an event of joint probability at most~$C_Dr^{-D}$, on every cell~$Q$ of the fixed partition we have
\begin{equation}
\label{e.M11.small}
\sum_{i=0}^3\lVert Y_i\rVert_{2,Q}\le CJ^{-c_{\rm av}}\,.
\end{equation}
\end{lemma}

\begin{proof}
For~\eqref{e.M11.averages}, restrict the constant field in the approximate iteration to the enlargement of~$Q$ by~$J^{123}$. The construction within~$Q$ is unchanged, and the volume increases by at most a fixed factor. In~$\ell^2$ each term of order~$k$ in the iteration has norm bounded by~$Cq^k\lvert Q\rvert^{\nf12}$, since~$\mathscr P_R$ is a contraction and~$\lVert\mathcal K\rVert\le q$. Use the same restriction for the constant flux and the bounded mass. Estimate the potentials by~\eqref{e.M11.potential} and the tensor divergence by~\eqref{e.M11.divergence}, which involves only bounded operators. This yields~\eqref{e.M11.averages} without a factor~$R$ on the residuals.

\smallskip

Divide a partition cell into subboxes~$Q'$ of side lengths between~$J^{125}$ and~$3J^{125}$. For fixed~$i$, the variables~$\lVert Y_i\rVert_{2,Q'}^2$ are bounded by~\eqref{e.M11.averages} and have means~$\lVert Y_i\rVert_{\rm st}^2\le CJ^{-2c_{\rm st}}$ by stationarity and~\eqref{e.M11.stationary}. Group the subboxes according to the parities of their three indices. In each of the eight classes, distinct subboxes are separated in one coordinate by a full subbox. The distance between the vertex sets of their inputs is at least
\begin{equation*}
J^{125}-2J^{123}-2>\Rdep\,.
\end{equation*}
Lemma~\ref{l.M11.inputs} therefore gives mutual independence within the class. The weights~$\lvert Q'\rvert/\lvert Q\rvert$ in a class have maximum and sum of squares at most~$CJ^{-75}$. The exponential bound for independent bounded variables at deviation~$J^{-2c_{\rm av}}$ gives a failure probability at most
\begin{equation*}
C\exp\bigl(-cJ^{75-4c_{\rm av}}\bigr)\,.
\end{equation*}
Indeed, for each centered summand before weighting the exponential moment at argument~$\lambda$ is at most~$\exp(C\lambda^2)$ for~$\lvert\lambda\rvert\le1$ by Taylor's formula. Multiply these bounds with arguments~$cJ^{75-2c_{\rm av}}\lvert Q'\rvert/\lvert Q\rvert$ for small~$c>0$. Summing over the classes, the four fields and the cells proves~\eqref{e.M11.small}, since~$r\le J^{200B}$ and~$c_{\rm av}<1$.
\end{proof}

We will also commute~$B_J$ with multiplication by a scalar function~$Y$, acting on the four components at each site. For the output on a partition cell~$Q$, let~$Q^+$ be its enlargement in~$\Z^3$ by~$10\lceil J^{101}\rceil$. Then
\begin{equation}
\label{e.M11.commutator}
\lVert[B_J,Y]p\rVert_{2,Q}\le CJ^{101}\operatorname{Lip}_{Q^+}(Y)\lVert p\rVert_{2,Q^+}\,.
\end{equation}
Indeed, partition the lattice into cubes of side length~$\lceil J^{101}\rceil$. Only neighboring cubes interact. On each interacting pair subtract a common value of~$Y$ and use~\eqref{e.M11.elliptic}. Summing the squares gives~\eqref{e.M11.commutator} by bounded overlap, since~$\lvert Q^+\rvert\le C\lvert Q\rvert$.

\subsection{The continuum resolvent}

\begin{proof}[Proof of Proposition~\ref{p.decay}]
With the Fourier convention~$\hat f(\xi)=\int_{\R^3}e^{-\ii\xi\cdot x}f(x)\,dx$, the equation and its successive derivatives give
\begin{equation}
\label{e.M11.multiplier}
\widehat{\partial_\zeta^k\bar{u}}(\xi)=\frac{(-1)^k k!\rho_J^{k+1}\hat f(\xi)}{(\xi^{\mathrm t}a_J\xi+\zeta\rho_J)^{k+1}}\,.
\end{equation}
The modulus of the expression in parentheses is bounded below by~$\lVert a_J^{-1}\rVert^{-1}\lvert\xi\rvert^2+\rho_J\Re\zeta$. Thus the multiplier for~$k=0$ determines a unique tempered solution. A derivative in a symmetric matrix direction of norm one introduces a quadratic numerator bounded by~$(k+1)\lvert\xi\rvert^2$ and one additional denominator. Differentiation in~$\rho_J$ multiplies the right side of~\eqref{e.M11.multiplier} by~$(k+1)\xi^{\mathrm t}a_J\xi/(\rho_J(\xi^{\mathrm t}a_J\xi+\zeta\rho_J))$, giving the same type of bound.

\smallskip

For~$\lvert k'\rvert\le10$, the derivative~$\partial_\xi^{k'}\hat f$ is the transform of~$(-\ii x)^{k'}f$. Integrating by parts twelve times bounds it by~$(1+\lvert\xi\rvert)^{-12}$ times a polynomial in the support radius and the~$C^{12}$ norm of~$f$. All derivatives through order ten of the rational multipliers, including the matrix and mass derivatives, are bounded by a polynomial in the parameters of the proposition. Indeed, each differentiation of a denominator adds at most one power of~$\lvert\xi\rvert$ in the numerator and one more quadratic denominator. Thus even after multiplication by a spatial derivative symbol of order four, the integrands and their first ten frequency derivatives are bounded by~$P_k(1+\lvert\xi\rvert)^{-8}$. This integrable bound is locally uniform in~$\zeta$, which justifies holomorphic differentiation in~\eqref{e.M11.multiplier}. Inversion and integration by parts ten times in a largest coordinate of~$x$ give the claimed decay.
\end{proof}

For spectral parameters~$z_1,z_2$ in opposite half-planes, with the upper parameter first, take~$\Delta=(z_1-z_2)/(2\ii)$ and~$\zeta=r^2\Delta/v_*$. With~$\DMJ\coloneqq2v_*a_J/\rho_J$ the normalized solution has transform
\begin{equation*}
\widehat{\bar{u}/v_*}(\xi)=\frac{\hat f(\xi)}{r^2\Delta+\frac12\xi^{\mathrm t}\DMJ\xi}\,.
\end{equation*}
Fix~$C_{\rm der}\ge6$ and~$\nu_1>0$. If~$\Re(r^2\Delta)\ge J^{-\nu_1}$ and the support radius and~$C^{12}$ norm of~$f$ are at most~$J^{\nu_1}$, then
\begin{equation}
\label{e.M11.derivatives}
\sup_{x\in\R^3}\Bigl(r^{-2}\lvert\partial_\Delta(\bar{u}/v_*)(x)\rvert+\lVert\nabla_{\DMJ}(\bar{u}/v_*)(x)\rVert\Bigr)\le CJ^{C_{\rm der}\nu_1}\,.
\end{equation}
Indeed, the two differentiated multipliers are bounded by~$CJ^{2\nu_1}(1+\lvert\xi\rvert^2)$ after the indicated normalization. The integral of~$(1+\lvert\xi\rvert^2)\lvert\hat f(\xi)\rvert$ is at most~$CJ^{4\nu_1}$ by the same integration by parts. The estimate~\eqref{e.M11.derivatives} holds with~$\DMJ$ anywhere on a segment joining two such diffusion matrices, since~\eqref{e.homog} gives the same positive lower bound throughout the segment.

\subsection{The two-scale expansion}

\begin{proof}[Proof of Proposition~\ref{p.homresp}]
Work on the intersection of the events of Lemma~\ref{l.M11.interior} and Lemma~\ref{l.M11.averages}. Integrating the conditional failure bound of the first lemma gives a total exceptional probability at most~$C_Dr^{-D}$. Neither event depends on~$\zeta,f,f_2$. We first estimate the flux of a corrected pair in~\eqref{e.M11.weak}. The scalar component of the test pair must be separated from its potential when we replace the mass by its expectation.

\smallskip

\emph{Step 1.} We use a polynomial bound~$P$ in the two support radii, the two~$C^{12}$ norms and~$1+\lvert\zeta\rvert+(\Re\zeta)^{-1}$. It may increase a fixed number of times, independently of the choice of~$0<\nu_{\rm h}\le1$. By Proposition~\ref{p.decay} and~\eqref{e.homog}, the solution~$\bar{u}$ and its first four derivatives are bounded by~$P(1+\lvert x\rvert)^{-10}$. The same bound holds for the tests by increasing~$P$.

\smallskip

Let~$\tilde\Psi$ be~$\bar{u}$ multiplied by a smooth cutoff equal to one on the ball of radius~$r^{\nf14}$ about zero and vanishing outside twice that ball, obtained by rescaling a fixed cutoff. Since~$J^{\nu_{\rm h}}\le r^{\nf1{200}}$, both tests are supported where the cutoff is one. We have
\begin{equation}
\label{e.M11.cutoff}
\lVert\tilde\Psi_r-\bar{u}_r\rVert_{(r)}+\bigl\lVert\bigl((-\div a_J\nabla+\zeta\rho_J)\tilde\Psi-\rho_J f\bigr)_r\bigr\rVert_{(r)}\le P/r\,.
\end{equation}
Indeed, the normalized square sum of~$(1+\lvert x\rvert/r)^{-10}$ outside radius~$r^{5/4}$ is bounded by~$Cr^{-17/4}$. The derivatives of the cutoff are bounded, so the same tail estimate applies to the terms where a derivative falls on the cutoff. The sampled support, including its nearest neighbors, lies at distance greater than~$J^{102}$ from the faces.

\smallskip

For a field~$Y$ on the partition cells we will repeatedly use
\begin{equation}
\label{e.M11.weighted}
r^{-3}\sum_{x\in\Lambda}(1+\lvert x\rvert/r)^{-10}\lvert Y(x)\rvert^2\le C\sup_Q\lVert Y\rVert_{2,Q}^2\,.
\end{equation}
The supremum of the weight on a cell is at most a constant times its infimum, since~$J^{150}\le r$. Sum the cell volumes times these suprema and use integrability in~$\R^3$. By Cauchy--Schwarz, replacing~$\lvert Y(x)\rvert^2$ by~$\lvert Y(x)\rvert$ on the left gives the bound~$C\sup_Q\lVert Y\rVert_{2,Q}$. For the deterministic bounds~\eqref{e.M11.averages} we can use the enlarged cells in~\eqref{e.M11.commutator}, or cells translated by one site. For~$\upsilon-\one$,~(G2) gives the bound on the original cells, including those meeting a face.

\smallskip

\emph{Step 2.} For~$1\le i\le3$ let~$\tilde\Psi_{r,i}\coloneqq(\nabla_i\tilde\Psi)_r$ be the sampled continuum derivative. Using the potentials and scalars of Lemma~\ref{l.M11.correctors}, take
\begin{equation}
\label{e.M11.trial}
v^{\rm a}\coloneqq\tilde\Psi_r+r^{-1}\sum_i v^{(i)}\tilde\Psi_{r,i}\,,\qquad w^{\rm a}\coloneqq r^{-1}\sum_i w^{(i)}\tilde\Psi_{r,i}\,,\qquad u^{\rm a}\coloneqq v^{\rm a}+Jw^{\rm a}\,.
\end{equation}
All direction sums run from~$1$ to~$3$. The estimates~\eqref{e.M11.averages} and~\eqref{e.M11.weighted} give
\begin{equation}
\label{e.M11.gradient}
\lVert u^{\rm a}-\tilde\Psi_r\rVert_{(r)}+\Bigl\lVert r(\partial v^{\rm a},w^{\rm a})-\sum_i \tilde\Psi_{r,i}\tilde p^{(i)}\Bigr\rVert_{(r)}\le PR/r\,.
\end{equation}
Indeed, the first term is at most~$P(R+J)/r$. In the second term Taylor's formula replaces~$r\partial\tilde\Psi_r$ by the sampled gradient with error at most~$P/r$ in normalized norm. The difference of~$v^{(i)}\tilde\Psi_{r,i}$ in direction~$i'$ leaves, besides~$\tilde\Psi_{r,i}\partial_{i'}v^{(i)}$, the product of~$v^{(i)}(x+e_{i'})$ and~$\partial_{i'}\tilde\Psi_{r,i}(x)$. The latter factor is bounded by~$(P/r)(1+\lvert x\rvert/r)^{-10}$.

\smallskip

We obtain the flux estimate
\begin{equation}
\label{e.M11.trialflux}
\Bigl\lVert rB^\Lambda(\partial v^{\rm a},w^{\rm a})-\sum_i \tilde\Psi_{r,i}(a_Je_i+\partial^*\cdot\Sigma_i,0)\Bigr\rVert_{(r)}\le P\bigl(J^{-3}+R/r+J^{-c_{\rm av}}\bigr)\,.
\end{equation}
To see this, first apply~$B^\Lambda$ in~\eqref{e.M11.gradient}. The fields~$\tilde\Psi_{r,i}\tilde p^{(i)}$ have norms at most~$P$ and are supported in the interior, so~\eqref{e.M11.interior} allows us to replace~$B^\Lambda$ by~$B_J$ with error~$PJ^{-3}$. Commuting~$\tilde\Psi_{r,i}$ past~$B_J$ introduces at most~$PJ^{101}/r$ by~\eqref{e.M11.commutator}, since the local Lipschitz bound has the same decay as the differences of~$\tilde\Psi_{r,i}$. Apply~\eqref{e.M11.residuals} and use~\eqref{e.M11.small} and~\eqref{e.M11.weighted} on~$\tilde\Psi_{r,i}Y_i$.

\smallskip

\emph{Step 3.} Test~\eqref{e.M11.weak} with pairs normalized by
\begin{equation*}
\lVert u'\rVert_{(r)}+r\lVert(\partial v',w')\rVert_{(r)}\le1\,,\qquad u'=v'+Jw'\,.
\end{equation*}
Thus~$\lVert u'-v'\rVert_{(r)}\le J/r$ and~$\lVert v'\rVert_{(r)}\le2$. Pair~\eqref{e.M11.trialflux} with~$r(\partial v',w')$. Moving~$\tilde\Psi_{r,i}$ inside the divergence of~$\Sigma_i$ introduces a difference of~$\tilde\Psi_{r,i}$ times a translate of~$\Sigma_i$, of norm at most~$PR/r$ by~\eqref{e.M11.averages} and~\eqref{e.M11.weighted}. The resulting pairing vanishes exactly,
\begin{equation*}
\langle\partial v',\partial^*\cdot(\tilde\Psi_{r,i}\Sigma_i)\rangle_{(r)}=\sum_{i',i''}\langle\partial_{i'}\partial_{i''}v',\tilde\Psi_{r,i}(\Sigma_i)_{i'i''}\rangle_{(r)}=0\,.
\end{equation*}
There is no boundary term because the support of~$\tilde\Psi_{r,i}$ is separated from the faces. The differences commute and~$\Sigma_i$ is antisymmetric.

\smallskip

For the constant fluxes, summing by parts gives
\begin{equation*}
r\sum_i\langle\partial v',\tilde\Psi_{r,i} a_Je_i\rangle_{(r)}=\langle u',(-\div a_J\nabla\tilde\Psi)_r\rangle_{(r)}+O(PJ/r)\,.
\end{equation*}
Indeed, Taylor's formula for the backward differences of the~$\tilde\Psi_{r,i}$ gives an error bounded by~$P/r$ against~$v'$, and replacing~$v'$ by~$u'$ gives the remaining error.

\smallskip

\emph{Step 4.} For the source, we have
\begin{equation*}
(\T^{\mathrm t}f_r)_x-\varpi_x f_r(x)=\sum_{y\in\Lambda}\mathcal Q_{yx}(\upsilon_y-1)\bigl(f_r(y)-f_r(x)\bigr)\,.
\end{equation*}
The right side has normalized norm at most~$PJ/r$ by~\eqref{e.M11.average} and the bound~$(PJ/r)(1+\lvert x\rvert/r)^{-10}$ on the differences in the sum. In the mass term replace~$u^{\rm a}$ by~$\tilde\Psi_r$ using~\eqref{e.M11.gradient} and the boundedness of~$\varpi$. Thus, up to~$O(PR/r)$, the mass minus the source tested against~$u'$ is the pairing with~$\varpi(\zeta\tilde\Psi_r-f_r)$. Both smooth factors are supported in the interior and~\eqref{e.M11.interior} replaces~$\varpi$ by~$\varpi_J$ with error at most~$PJ^{-3}$.

\smallskip

We next show
\begin{equation*}
\bigl\lvert\langle u',(\varpi_J-\rho_J)(\zeta\tilde\Psi_r-f_r)\rangle_{(r)}\bigr\rvert\le P\bigl(R/r+J^{-c_{\rm av}}\bigr)\,.
\end{equation*}
The part tested against~$Jw'$ is at most~$PJ/r$ by boundedness of~$\varpi_J$. Against~$v'$ use the second equation of~\eqref{e.M11.residuals}. The residual~$Y_0$ contributes at most~$PJ^{-c_{\rm av}}$ by~\eqref{e.M11.small}. Sum the divergence by parts. A difference on~$v'$ has norm at most~$1/r$ and is paired with~$\Sigma_0$ times the smooth factor. A difference on the smooth factor is bounded by~$(P/r)(1+\lvert x\rvert/r)^{-10}$ and leaves a translate of~$v'$. Each term is at most~$PR/r$ by~\eqref{e.M11.averages} and~\eqref{e.M11.weighted}. The cutoff again removes boundary terms.

\smallskip

\emph{Step 5.} Combining Steps~3 and~4 leaves the pairing of~$u'$ with the sampled continuum residual of~\eqref{e.M11.cutoff}. The difference of the two sides of~\eqref{e.M11.weak} at the trial pair~\eqref{e.M11.trial} is therefore bounded, uniformly over the normalized tests, by
\begin{equation}
\label{e.M11.weakerror}
P\bigl(J^{-3}+R/r+J^{-c_{\rm av}}\bigr)\,.
\end{equation}
On the other hand, by~\eqref{e.M11.form} and the coercivity of~$B^\Lambda$, the real part of the left side of~\eqref{e.M11.weak} tested on the pair itself is at least
\begin{equation*}
c\min\{1,\Re\zeta\}\bigl(\lVert u\rVert_{(r)}+r\lVert(\partial v,w)\rVert_{(r)}\bigr)^2\,.
\end{equation*}
This gives existence and uniqueness in finite dimension, hence also for the cube equation. Testing with the error pair divided by its norm, and including the factor~$C\max\{1,(\Re\zeta)^{-1}\}$ in~$P$, bounds~$\lVert u-u^{\rm a}\rVert_{(r)}$ by~\eqref{e.M11.weakerror}. The bounds~\eqref{e.M11.gradient} and~\eqref{e.M11.cutoff} give the same estimate for~$\lVert u-\bar{u}_r\rVert_{(r)}$. For the transformed solution, use~$\lVert\T\rVert\le2$ and
\begin{equation*}
\T\bar{u}_r-\upsilon\bar{u}_r=(\upsilon-\one)(\mathcal Q\bar{u}_r-\bar{u}_r)\,.
\end{equation*}
The right side has normalized norm at most~$PJ/r$ by the smooth difference bound and~\eqref{e.M11.weighted} applied to~$\upsilon-\one$.

\smallskip

\emph{Step 6.} For the last estimate of~\eqref{e.homresp2}, the product~$(f_2\bar{u})_r$ is supported within radius~$rJ^{\nu_{\rm h}}$ of zero. We may thus replace~$\varpi$ by~$\varpi_J$ by~\eqref{e.M11.interior}. Using~\eqref{e.M11.residuals} gives
\begin{equation*}
r^{-3}\sum_{x\in\Lambda}(\varpi_J(x)-\rho_J)(f_2\bar{u})_r(x)=r^{-3}\sum_{x\in\Z^3}\bigl(\Sigma_0(x)\cdot\partial(f_2\bar{u})_r(x)+Y_0(x)(f_2\bar{u})_r(x)\bigr)\,.
\end{equation*}
The right side is bounded by~$P(R/r+J^{-c_{\rm av}})$ using the weighted~$\ell^1$ estimate following~\eqref{e.M11.weighted}. Integrating the first derivative bound over mesh cubes of side length~$1/r$ gives a Riemann sum error at most~$P/r$. For the other mass, sum~$\T(f_2\bar{u})_r$ over the cube. This gives the sum against~$\varpi$, and the difference from the sum against~$\upsilon$, divided by~$r^3$, is at most~$PJ/r$ by the weighted~$\ell^1$ estimate applied to~$(\upsilon-\one)(\mathcal Q-\Id)(f_2\bar{u})_r$ as in Step~5.

\smallskip

Choose the polynomial~$P$ to dominate all the preceding bounds on the data, including the coercivity factor. For a fixed~$C'$ depending on its degree we have~$P\le CJ^{C'\nu_{\rm h}}$. Take
\begin{equation*}
0<\nu_{\rm h}\le\min\bigl\{1,c_{\rm av}/(2C')\bigr\}\,,\qquad c=\frac12 c_{\rm av}\,.
\end{equation*}
Since~$R/r\le2J^{-80}$, the estimates above imply~\eqref{e.homresp2}. These choices precede~$D$ and the marginal confidences in Lemma~\ref{l.M11.interior}, and the same~$c$ works upon decreasing~$\nu_{\rm h}$.
\end{proof}
\section{The diffusion matrix}
\label{s.M12}

From the coefficients of Proposition~\ref{p.homog} we define the diffusion matrix at length~$J$ by
\begin{equation}
\DMJ(E)\coloneqq\frac{2v_*(E)}{\rho_J(E)}a_J(E)\,.
\label{e.M12.matrix}
\end{equation}
The estimate~\eqref{e.homog} locates this matrix to within~$CM^{-0.38}$ of~$2v_*(E)\ahom$. At fixed~$M$ this error does not tend to zero as~$J$ increases. The observation scales of two consecutive lengths have a common endpoint. There we can estimate the same two-resolvent matrix~$X_1$ at time one starting from either length. We show that seven pairs of tests of~$X_1$ determine all six entries of the symmetric matrix~$a_J$ and the mass~$\rho_J$, up to an error which tends to zero as a power of~$J$.

We work under~\ref{a.C1}--\ref{a.C3} and~\ref{a.H}, with the parameters of Theorem~\ref{t.induction}. Fix~$E\in I$, write~$v_*=v_*(E)$ and suppress~$E$ in the coefficients when it is fixed. Let~$J=J_j$,~$j\ge0$, let~$J^{200}\le r\le J^{200B}$ and take the cube~$\Lambda$ of side~$n=\lceil r^4\rceil$ of Section~\ref{s.principal}. We use~$\tau=1-s_J=J^{-2}$. Constants denoted by~$C$ and~$c$ may change from line to line and depend only on the law of~$\mathbf c$, the bulk interval and the fixed structural parameters, uniformly in~$M$,~$j$,~$r$ and~$E$. The constants~$C_D$ and thresholds~$M_0(D)$ may also depend on the confidence and on the polynomial bounding a prescribed list.

For~$0<\nu<10^{-3}$ sufficiently small with~$2\nu\le\nu_{\rm h}$, consider the pairs
\begin{equation}
z_1=E_1+\ii\eta\,,\qquad z_2=E_2-\ii\eta\,,\qquad \lvert E_1-E\rvert+\lvert E_2-E\rvert\le J^\nu r^{-2}\,,\qquad J^{-\nu}\le r^2\eta\le J^\nu\,.
\label{e.M12.pairs}
\end{equation}
In either order we compute~$\Delta$ with the upper parameter first, so that~$\Delta=\eta-\ii(E_1-E_2)/2$. For the test~$f_1$, let~$\bar{u}$ be the decaying solution in~\eqref{e.homresp} at~$\zeta=r^2\Delta/v_*$. By~\eqref{e.M12.matrix},
\begin{equation*}
\bigl(r^2\Delta-\tfrac12\div\DMJ\nabla\bigr)(\bar{u}/v_*)=f_1\qquad\text{in }\R^3\,.
\end{equation*}
The factor~$\frac12$ here is the same as the one multiplying the energy difference in~$\Delta$. Indeed, multiplying the equation by two gives the resolvent of~$\div\DMJ\nabla$ at~$2r^2\eta-\ii r^2(E_1-E_2)$, with right side~$2f_1$. Its heat kernel at time~$t>0$ has covariance~$2t\DMJ$.

Let~$\upsilon=\Im g_{s_J}(E)/v_*$ as in Section~\ref{s.M11}, and let~$\mathcal Y$ be the continuation from~$s_J$ to time one of the two-resolvent matrix of~\eqref{e.shifted},
\begin{equation}
\mathcal Y\coloneqq\bigl(\Id-\tau X_{s_J}(z_1,z_2)S\bigr)^{-1}X_{s_J}(z_1,z_2)\,.
\label{e.M12.continuation}
\end{equation}
We use the same formula when the two parameters are on the same side of the real axis. In both cases the tests~$f_1,f_2$ are smooth, supported in the ball of radius~$J^\nu$ about~$0$ and have~$C^{12}$ norms at most~$J^\nu$. Let~$f_{i,r}(x)=f_i(x/r)$ as in~\eqref{e.homresp}. The pairing is bilinear, with transpose denoted by~$\mathrm t$.

\begin{proposition}[Resolvent averages at time one]
\label{p.response}
There exists~$c>0$, unchanged by decreasing~$\nu$, such that for every~$D$,~$M\ge M_0(D)$ and fixed~$E\in I$, outside an event of probability at most~$C_Dr^{-D}$, simultaneously for all pairs in~\eqref{e.M12.pairs} in either order and all such tests,
\begin{equation}
\left\{
\begin{aligned}
&r^{-5}\sum_{x,y\in\Lambda}f_2(x/r)X_1(z_1,z_2)_{xy}f_1(y/r)=\rho_J\int_{\R^3}f_2\bar{u}+O(J^{-c})\,,\\
&\lVert r^{-2}X_1f_{1,r}-\upsilon\bar{u}_r\rVert_{(r)}+\lVert r^{-2}X_1^{\mathrm t}f_{1,r}-\upsilon\bar{u}_r\rVert_{(r)}\le CJ^{-c}\,.
\end{aligned}
\right.
\label{e.response}
\end{equation}
For equal signs in the same ranges with common~$\lvert\Im z\rvert$, take~$\bar{u}=0$. Given one prescribed list of pairs of either sign type of polynomial size in~$r$, the event can be chosen to give~\eqref{e.response} also for~$\mathcal Y$ on that list.
\end{proposition}

\begin{proof}[Proof of Proposition~\ref{p.onelength}]
With~$D=1$, the first line of~\eqref{e.response} and~\eqref{e.homog} give the assertion, with~$\min\{c,\nu/2\}$ as its power: fixed tests are admissible for large~$J$, and for the other~$J$ a large~$C'$ makes the probability bound vacuous.
\end{proof}

At~$r=J^{200B}$ both~$J$ and~$J^B$ give an estimate of the first line of~\eqref{e.response} on the same cube. The deterministic pair~$(\rho_J,a_J)$ of Proposition~\ref{p.homog} is independent of~$r$ throughout the window of length~$J$.

\begin{proposition}[The limit matrix]
\label{p.limit}
There exist~$C,c>0$ independent of~$M$ such that, for every~$M\ge M_0$,~$E\in I$ and~$J=J_j$,
\begin{equation}
\lVert a_J-a_{J^B}\rVert+\lvert\rho_J-\rho_{J^B}\rvert\le CJ^{-c}\,.
\label{e.M12.consecutive}
\end{equation}
The pairs~$(a_J,\rho_J)$ converge to a deterministic pair~$(a_M,\rho_M)$. With~$\DM\coloneqq2v_*a_M/\rho_M$, we have
\begin{equation}
\left\{
\begin{aligned}
&\lVert\DMJ-\DM\rVert+\lVert a_J-a_M\rVert+\lvert\rho_J-\rho_M\rvert\le CJ^{-c}\,,\\
&\rho_M(E)=\frac{\E\Tr[\Im G^\infty]_{00}(E+\ii0)}{Mv_*(E)}\,,\qquad \lvert\rho_J-\rho_M\rvert\le CJ^{-1/4}\,.
\end{aligned}
\right.
\label{e.limit}
\end{equation}
For every~$E,E'\in I$ and every~$J=J_j$,
\begin{equation}
\lVert a_M(E)-a_M(E')\rVert+\lvert\rho_M(E)-\rho_M(E')\rvert\le C\bigl(J^{-c}+J^{800}\lvert E-E'\rvert\bigr)\,.
\label{e.M12.energy}
\end{equation}
In particular,~$a_M$ and~$\rho_M$ are H\"older continuous on~$I$ with an exponent independent of~$M$. Two choices of the parameters and auxiliary constructions for which Propositions~\ref{p.homog}--\ref{p.response} hold at the same~$M$ for the same law of~$H$ give the same limit on their common bulk interval.
\end{proposition}

This uniqueness concerns only the limits. In particular, we will see that every signed permutation~$Q$ preserving the law of~$\mathbf c$ satisfies~$Q a_M Q^{\mathrm t}=a_M$ even if it does not preserve the grids used to construct~$a_J$. The estimates at time one used for the mass of a filtered state and for its moments require no separate construction of coefficients.

\subsection{The equation for the continuation}
\label{ss.M12.equation}

We first compare the forms at~$s_J$. There are two differences between the form in~(G6) of Definition~\ref{d.good} and the one we need. The averages there are over a partition, whereas the correctors in Section~\ref{s.M11} use sliding averages. Moreover, in the mixed transform of~\eqref{e.M1.transform} the reference value of the trace difference is complex. Keeping~$v_*$ real makes the mass in the equation for the continuation close to that of~\eqref{e.homresp}. We must change both the averages and the reference value without losing the cancellation on constants.

Let~$X_{s_J}$ have the parameters of~\eqref{e.M12.pairs}, upper first. For the trace difference and its reference value let
\begin{equation*}
v\coloneqq\frac{g_{s_J}(z_1)-g_{s_J}(z_2)}{2\ii}\,,\qquad v_{\rm sc}\coloneqq\frac{\msc(z_1)-\msc(z_2)}{2\ii}\,.
\end{equation*}
Use the sliding average~$\mathcal Q$ of Section~\ref{s.M11}, on the intersection with~$\Lambda$ of the box of radius~$\ell_J$ in the maximum norm about each site. For the mixed pair let
\begin{equation*}
\left\{
\begin{aligned}
&\T'\coloneqq\Id+\frac{\tau\diag(v-v_*\one)}{\Delta+\tau v_*}\mathcal Q\,,\qquad \varpi'\coloneqq(\T')^{\mathrm t}\one\,,\qquad \alpha'_\tau\coloneqq\frac{\Delta}{\Delta+\tau v_*}\,,\\
&\mathcal F'\coloneqq\Id-\bigl(\Id+\tau X_{s_J}(\Id-S)\bigr)^{-1}\tau X_{s_J}\,,\qquad \mathcal C'\coloneqq(\T')^{\mathrm t}\mathcal F'\T'\,.
\end{aligned}
\right.
\end{equation*}
Taking~$z_1=E+\ii0$ and~$z_2=E-\ii0$ in these formulas gives the real matrices~$\T,\mathcal F,\mathcal C$ and~$\varpi=\T^{\mathrm t}\one$ of Section~\ref{s.M11}. We write~$\mathcal W\coloneqq\mathcal E_\tau$ and~$\lvert u\rvert_\tau\coloneqq\lVert\mathcal W^{1/2}u\rVert_2$, so that the norm~$\lVert\cdot\rVert_\tau$ of~(G6) is the one of~\eqref{e.M1.energy}.

\begin{lemma}[Change of averages]
\label{l.M12.averages}
On the event~$\mathsf{Good}_J$ for the datum~$(\Lambda,E,\mathcal G,\{z_1,\overline{z_2}\})$, we have
\begin{equation}
\lVert\T'-\T\rVert+\lVert\varpi'-\varpi\rVert_\infty\le CJ^{-5}\,,\qquad \lVert\mathcal C'-\alpha'_\tau\diag(\varpi')-\mathcal C\rVert_\tau\le CJ^{-3}\,.
\label{e.M12.change}
\end{equation}
\end{lemma}

\begin{proof}
The seminorm~$\lvert\cdot\rvert_\tau$ is small on vectors which vary slowly on scale~$J$. An operator norm estimate for the change in~$\mathcal F$ therefore gives too little information. We transfer the estimate of~(G6) by a change of variables, keeping track of the diagonal that has been subtracted.

\smallskip

\emph{Step 1.} We compare the transforms. Both upper parameters~$z_1,\overline{z_2}$ are within~$2J^{\nu-400}\le J^{-10}$ of~$E$. At~$E$ the bounds~\eqref{e.R1bounds} on the blocks and the inverses of their diagonal imaginary parts are less than~$J^{0.001}$. By~(G1), the first assertion of Lemma~\ref{c.endnorm} bounds the inverse in Proposition~\ref{p.paramchange} by~$CB^3J^{3\nu_0/2}\log J<J^{0.001}$. Applying~\eqref{e.paramchange} on the same input to the two upper parameters gives
\begin{equation*}
\lVert v-\Im g_{s_J}(E)\rVert_\infty\le 2J^{-7}\,,\qquad \lVert X_{s_J}-X^+_{s_J}(E)\rVert\le J^{-5}\,.
\end{equation*}
On the product grid of the datum let~$\mathcal Q_{\rm p}$ be the cell average. Let~$\T_0$ denote the real transform with this average and let~$\widehat{\T}$ be the mixed transform of~\eqref{e.forms}, so that
\begin{equation*}
\T_0=\Id+\diag(\upsilon-\one)\mathcal Q_{\rm p}\,,\qquad \widehat{\T}=\Id+\frac{\diag(v-v_{\rm sc}\one)}{v_{\rm sc}+\Delta/\tau}\mathcal Q_{\rm p}\,.
\end{equation*}
By~(G2) and Jensen's inequality,~$\lVert\T_0-\Id\rVert+\lVert\T-\Id\rVert\le C\mathsf a_j$. Indeed,~$\lVert\T-\Id\rVert^2$ is bounded by the maximum over~$y$ of~$\sum_{x\in\Lambda}\mathcal Q_{xy}\lvert\upsilon_x-1\rvert^2$. The sum runs over a box of sides at least~$\ell_J$ and each weight is at most~$\ell_J^{-3}$. Cauchy--Schwarz with the same weights gives~$\lVert\varpi-\one\rVert_\infty\le C\mathsf a_j$. The corresponding argument for~$\T_0$ uses just the cell containing~$y$.

The two branches of~$\msc$ have bounded derivatives up to the bulk interval. Thus~$\lvert v_{\rm sc}-v_*\rvert\le CJ^\nu/r^2$ and~$\lvert\Delta\rvert/\tau\le CJ^{-398+\nu}$. Subtracting the transforms gives
\begin{equation*}
\widehat{\T}-\T_0=\Bigl(\frac{v_*}{v_{\rm sc}+\Delta/\tau}-1\Bigr)(\T_0-\Id)+\frac{\diag\bigl(v-\Im g_{s_J}(E)-(v_{\rm sc}-v_*)\one\bigr)}{v_{\rm sc}+\Delta/\tau}\mathcal Q_{\rm p}\,.
\end{equation*}
Thus~$\lVert\widehat{\T}-\T_0\rVert\le CJ^{-6}$. The entries of~$\widehat\varpi\coloneqq\widehat{\T}^{\mathrm t}\one$ are one plus the cell means of~$(v-v_{\rm sc}\one)/(v_{\rm sc}+\Delta/\tau)$. By~(G2) and the trace comparison,~$\lVert\widehat\varpi\rVert_\infty\le C$. Replacing~$v_{\rm sc}$ by~$v_*$ and the product average by the sliding average gives the first estimate in~\eqref{e.M12.change}, since the column sums of~$\mathcal Q$ are bounded. All four transforms are within~$\frac12$ of the identity for large~$M$.

\smallskip

\emph{Step 2.} The real transfer matrix~$\mathcal F$ is defined on the event of~(G3). Let~$\mathcal C_0\coloneqq\T_0^{\mathrm t}\mathcal F\T_0$, and let~$\mathcal U$ be the reference matrix in~(G3), which is comparable to~$\mathcal W$ by~\eqref{e.M1.comparable}. By~(G3), Step~1 and Lemma~\ref{l.M1.recover},
\begin{equation}
\lVert\mathcal C_0-\mathcal W\rVert_\tau\le C(\mathsf a_j+\mathsf e_j)\,,
\label{e.M12.realgrid}
\end{equation}
and the inverse in the definition of~$\mathcal F$ has norm at most two. By Step~1 and perturbation the inverse defining~$\mathcal F'$ is uniformly bounded. By Lemma~\ref{l.M1.sums}, applied with~$v_*$ in the normalization,
\begin{equation*}
\T'\one=\frac{v+(\Delta/\tau)\one}{v_*+\Delta/\tau}\,,\qquad \mathcal C'\one=(\mathcal C')^{\mathrm t}\one=\alpha'_\tau\varpi'\,,\qquad \mathcal C\one=\mathcal C^{\mathrm t}\one=0\,.
\end{equation*}
In particular both sums of the difference in~\eqref{e.M12.change} vanish exactly.

\smallskip

\emph{Step 3.} Let~$\widehat\alpha_\tau\coloneqq\Delta/(\Delta+\tau v_{\rm sc})$. Clause~(G6) gives, including at~$j=0$,
\begin{equation}
\bigl\lVert\widehat{\T}^{\mathrm t}\mathcal F'\widehat{\T}-\widehat\alpha_\tau\diag(\widehat\varpi)-\mathcal C_0\bigr\rVert_\tau\le CJ^{-4}\,.
\label{e.M12.grid}
\end{equation}
In~\eqref{e.M12.grid} the subtraction precedes the estimate in~$\lVert\cdot\rVert_\tau$. The distance in~(G5) alone would control a form relative to a matrix which is strictly positive even on constants.

Let
\begin{equation*}
\Upsilon\coloneqq\widehat{\T}^{-1}\T'\,,\qquad \Upsilon_0\coloneqq\T_0^{-1}\T\,,\qquad \iota\coloneqq\frac{\Delta+\tau v_{\rm sc}}{\Delta+\tau v_*}\,.
\end{equation*}
Applying the transforms to~$\one$ as in Step~2 gives
\begin{equation*}
\Upsilon\one=\iota\one\,,\qquad \Upsilon_0\one=\one\,,\qquad \alpha'_\tau=\iota\widehat\alpha_\tau\,,\qquad \varpi'=\Upsilon^{\mathrm t}\widehat\varpi\,.
\end{equation*}
The inverses on the product grid act separately in each cell. Thus~$\Upsilon$ and~$\Upsilon_0$ have range at most~$4\ell_J$ in the maximum norm, and Step~1 gives~$\lVert\Upsilon\rVert+\lVert\Upsilon_0\rVert\le C$ and~$\lVert\Upsilon-\Upsilon_0\rVert+\lvert\iota-1\rvert\le CJ^{-5}$.

The matrices~$\Upsilon-\iota\Id$,~$\Upsilon_0-\Id$ and~$\Upsilon-\Upsilon_0-(\iota-1)\Id$ annihilate constants, and the last has norm at most~$CJ^{-5}$. Lemma~\ref{l.M2.range} for the transposes, with~$\mathscr E=\mathcal W$ and~$r=n'=J$, and~$\mathcal W\preceq\Id$, give
\begin{equation}
\lvert\Upsilon u\rvert_\tau+\lvert\Upsilon_0u\rvert_\tau\le C\lvert u\rvert_\tau\,,\qquad \lvert(\Upsilon-\Upsilon_0)u\rvert_\tau\le CJ^{-5}\lvert u\rvert_\tau\,.
\label{e.M12.transport}
\end{equation}
\emph{Step 4.} The diagonal subtraction changes under this transformation. Let
\begin{equation*}
\mathcal S_\tau\coloneqq\Upsilon^{\mathrm t}\diag(\widehat\varpi)\Upsilon-\iota\diag(\varpi')\,.
\end{equation*}
Expanding the two forms gives
\begin{align}
\mathcal C'-\alpha'_\tau\diag(\varpi')-\mathcal C & = \Upsilon^{\mathrm t}\bigl(\widehat{\T}^{\mathrm t}\mathcal F'\widehat{\T}-\widehat\alpha_\tau\diag(\widehat\varpi)-\mathcal C_0\bigr)\Upsilon
\notag \\ & \qquad
+(\Upsilon-\Upsilon_0)^{\mathrm t}\mathcal C_0\Upsilon+\Upsilon_0^{\mathrm t}\mathcal C_0(\Upsilon-\Upsilon_0)+\widehat\alpha_\tau\mathcal S_\tau\,.
\label{e.M12.expansion}
\end{align}
By~\eqref{e.M12.realgrid},~\eqref{e.M12.grid} and~\eqref{e.M12.transport}, the first three terms on the right side of~\eqref{e.M12.expansion} are bounded in~$\lVert\cdot\rVert_\tau$ by~$C(J^{-4}+J^{-5})$. The last matrix~$\mathcal S_\tau$ is symmetric under transpose, has norm at most~$C$ and range at most~$8\ell_J\le J$, and satisfies~$\mathcal S_\tau\one=\iota(\Upsilon^{\mathrm t}\widehat\varpi-\varpi')=0$. By~\eqref{e.M2.range} with~$r=n'=J$,~$\lVert\mathcal S_\tau\rVert_\tau\le C$. Since~$\lvert\widehat\alpha_\tau\rvert\le C\lvert\Delta\rvert/\tau$, the last term of~\eqref{e.M12.expansion} is bounded by~$CJ^{-398+\nu}$ in this norm. This proves~\eqref{e.M12.change}.
\end{proof}

\subsection{The resolvent averages at time one}
\label{ss.M12.response}

Let~$v_0\coloneqq\min_{E\in I}v_*(E)>0$. For every sufficiently large~$M$, the pair~$(\rho_J,a_J)$ belongs to the compact convex set of pairs~$(\rho,a)$ with
\begin{equation}
\frac12\le\rho\le2\,,\qquad a=a^{\mathrm t}\in\R^{3\times3}\,,\qquad \frac{c_*}{4}\Id_3\preceq a\preceq\frac12\Id_3\,.
\label{e.M12.range}
\end{equation}
Taking~$CM^{-0.38}\le c_*/2$ in~\eqref{e.homog} gives~$\lvert\rho_J-1\rvert\le c_*/2$ and~$\frac12c_*\Id_3\preceq a_J\preceq(\frac14+\frac12c_*)\Id_3\preceq\frac12\Id_3$, since~$6c_*\le\frac12$.

\begin{proof}[Proof of Proposition~\ref{p.response}]
We solve for~$\mathcal Y$ by comparing its equation with the symmetric equation in~\eqref{e.homresp}. To compare with~$X_1$ we must start from the actual data at~$s_J$, since the bound in~(G5) on the distance to the walk is of order~$M^{-0.41}$ at fixed~$M$.

\smallskip

\emph{Step 1.} We specify the event. In addition to the prescribed list, take a net of mesh~$r^{-10}$ in the three real variables~$(E_1,E_2,\eta)$ of~\eqref{e.M12.pairs}, with one point of the range in each occupied mesh cube. There are at most~$Cr^{30}$ additional points. For each triple include both upper parameters~$E_i+\ii\eta$, their repetitions, their adjoints and all their pairs. The bounds needed in Definition~\ref{d.initial} follow from
\begin{equation*}
J^{800}\le n\le J^{800B}+1\le J^{B^3}\,,\qquad n^{-2}\le\eta\le J^{-10}\,,\qquad \lvert\Delta\rvert\le\tfrac32 J^{2\nu}\eta\le J^{0.005}\eta\,.
\end{equation*}
Indeed, the last condition is the separation test of Section~\ref{ss.M9.estimates} for both sign choices, and~$M,\log(n+M)\le J^{\nu_0}$ for large~$M$ since~$\log J\ge M^{0.9}$. The length~$h$ stays at most~$\eta^{-1/2}\le n$ through time one. Both~$E_i$ lie in~$I_j$ by the bulk margin and are within~$J^{-10}$ of~$E$.

Fix one admissible product grid~$\mathcal G$. Apply Theorem~\ref{t.induction} at~$E$ and use~(G5) and~(G6) for the datum~$(\Lambda,E,\mathcal G,\{E_1+\ii\eta,E_2+\ii\eta\})$. If the enlarged list has size~$O(r^k)$, we fix~$D$ and~$k$, then take~$4D_0\ge D+k+8$ and the bound on~$D_0$ in the proof of Proposition~\ref{p.homresp} at this~$D$, and choose~$M_0$ last. Conditionally on~$\mathbf c$, the sum of the failure probabilities is at most~$Cr^kn^{-D_0}$. Given the input at~$s_J$, the later increments are fresh, and on the initial event Proposition~\ref{p.propagation} applies to this list with conditional failure at most~$\exp(-J^{0.00002})$. We intersect also with the event of Proposition~\ref{p.homresp} under the joint law, taking~$c_0=1$, since~$\Re\zeta\ge J^{-\nu}$ and~$\lvert\zeta\rvert\le CJ^\nu\le J^{\nu_{\rm h}}$. The total failure probability is at most~$C_Dr^{-D}$.

\smallskip

\emph{Step 2.} At opposite signs, the equation for the continuation~\eqref{e.M12.continuation} is
\begin{equation}
r^{-2}\mathcal Y f_{1,r}=\T'u'-(r^2\tau)^{-1}f_{1,r}\,,\qquad r^2\tau\mathcal C'u'=(\T')^{\mathrm t}f_{1,r}\,.
\label{e.M12.solve}
\end{equation}
Indeed, the inverse in~\eqref{e.M12.continuation} exists by Proposition~\ref{p.continuation}, since the initial distance is small by~(G5) and~$\eta>0$. At the real conjugate pair this inverse would be singular by~\eqref{e.ward}. Factoring
\begin{equation*}
\Id-\tau X_{s_J}S=\bigl(\Id+\tau X_{s_J}(\Id-S)\bigr)\mathcal F'
\end{equation*}
gives~$(\mathcal F')^{-1}=\Id+\tau\mathcal Y$. Since~$\T'$ is invertible by Step~1 of the proof of Lemma~\ref{l.M12.averages}, this proves~\eqref{e.M12.solve}.

Let~$\mathcal L\coloneqq r^2\tau\mathcal C_{\rm s}+\zeta\diag(\varpi)$ be the matrix of the second equation in~\eqref{e.homresp}. We compare the equations in the norm given by~$\lvert u\rvert_*^2\coloneqq\lVert u\rVert_2^2+r^2\tau\lvert u\rvert_\tau^2$, writing~$\lVert\cdot\rVert_*$ for the corresponding two-sided form norm. We use the following estimates for the sliding averages of Lemma~\ref{l.M11.form},
\begin{equation}
\mathcal C_{\rm s}\succeq\tfrac12\mathcal W\,,\qquad \varpi\ge\tfrac12\one\,,\qquad \lVert\mathcal C-\mathcal C^{\mathrm t}\rVert_\tau\le CJ^{-3\gamma_3}\,.
\label{e.M12.real}
\end{equation}
In the notation of the proof of Lemma~\ref{l.M12.averages}, Step~1 gives~$\lVert\Upsilon_0-\Id\rVert\le C\mathsf a_j$. Thus Lemma~\ref{l.M2.range} for the transpose, with~$\mathscr E=\mathcal W$ and~$r=n'=J$, gives~$\lvert(\Upsilon_0-\Id)u\rvert_\tau\le C\mathsf a_j\lvert u\rvert_\tau$. Apply~\eqref{e.M12.realgrid} to~$\mathcal C=\Upsilon_0^{\mathrm t}\mathcal C_0\Upsilon_0$ for the lower bound. The estimate for~$\varpi$ was proved in the same step, and~(G4) gives the last bound after the same change of variables, since~$\mathcal U$ and~$\mathcal W$ are comparable.

It follows that~$\Re\langle u,\mathcal Lu\rangle\ge\frac12 J^{-\nu}\lvert u\rvert_*^2$. The difference of the matrices is
\begin{align}
r^2\tau\mathcal C'-\mathcal L & = r^2\tau\bigl(\mathcal C'-\alpha'_\tau\diag(\varpi')-\mathcal C\bigr)+\tfrac12 r^2\tau(\mathcal C-\mathcal C^{\mathrm t})
\notag \\ & \qquad
+(r^2\tau\alpha'_\tau-\zeta)\diag(\varpi')+\zeta\diag(\varpi'-\varpi)\,.
\label{e.M12.difference}
\end{align}
By~\eqref{e.M12.change} and~\eqref{e.M12.real} the first two terms on the right side of~\eqref{e.M12.difference} are small in the form norm. For the last two we use~$r^2\tau\alpha'_\tau=\zeta/(1+\Delta/(\tau v_*))$ and the first estimate in~\eqref{e.M12.change}. Thus
\begin{equation}
\lVert r^2\tau\mathcal C'-\mathcal L\rVert_*\le C\bigl(J^{-3}+J^{-3\gamma_3}+J^{2+2\nu}r^{-2}+J^{-5+\nu}\bigr)\le\tfrac14J^{-\nu}\,,
\label{e.M12.perturbation}
\end{equation}
for~$\nu$ small after~$\gamma_3$. Thus~$\Re\langle u,r^2\tau\mathcal C'u\rangle\ge\frac14J^{-\nu}\lvert u\rvert_*^2$. The same lower bound holds for the transpose since~$\mathcal L$ is symmetric and the norm in~\eqref{e.M12.perturbation} is unchanged by transposition.

\smallskip

\emph{Step 3.} Let~$u$ solve~$\mathcal Lu=\T^{\mathrm t}f_{1,r}$. Subtracting this equation from~\eqref{e.M12.solve} gives
\begin{equation*}
r^2\tau\mathcal C'(u'-u)=(\T'-\T)^{\mathrm t}f_{1,r}-(r^2\tau\mathcal C'-\mathcal L)u\,.
\end{equation*}
Testing first with~$u$ in its own equation and then with~$u'-u$ here gives, by the two coercivity bounds,
\begin{equation*}
\lvert u\rvert_*\le CJ^\nu\lVert f_{1,r}\rVert_2\,,\qquad \lvert u'-u\rvert_*\le CJ^\nu\bigl(J^{-5}\lVert f_{1,r}\rVert_2+\lVert r^2\tau\mathcal C'-\mathcal L\rVert_*\lvert u\rvert_*\bigr)\,.
\end{equation*}
For both tests,~$\lVert f_{i,r}\rVert_{(r)}\le CJ^{5\nu/2}$ by the support and supremum bounds. Let~$c_{\rm h}$ be the power in~\eqref{e.homresp2}. Substituting in~\eqref{e.M12.solve} and using~\eqref{e.M12.perturbation} and the estimate on~$\T u-\upsilon\bar{u}_r$ in~\eqref{e.homresp2}, we get
\begin{equation*}
\lVert r^{-2}\mathcal Y f_{1,r}-\upsilon\bar{u}_r\rVert_{(r)}\le C\bigl(J^{-3\gamma_3+C\nu}+J^{-c_{\rm h}}+J^{-398+C\nu}\bigr)\,.
\end{equation*}
Here~$(r^2\tau)^{-1}\le J^{-398}$. Replacing~$\mathcal C'$ by its transpose in~\eqref{e.M12.solve} gives the same estimate for~$\mathcal Y^{\mathrm t}$, since~$\mathcal L$ is symmetric. Pair with~$f_{2,r}$ in the normalized sum~$r^{-3}\sum_{x\in\Lambda}$ and apply the second estimate of~\eqref{e.homresp2} with weight~$\upsilon$. This gives the first line of~\eqref{e.response} for~$\mathcal Y$ with at most a further factor~$CJ^{5\nu/2}$ in the error.

For equal signs,~$\lVert\mathcal Y\rVert\le CJ^2$. Indeed, for two upper parameters the product of the semicircle transforms is within~$CJ^{\nu-400}$ of~$\msc(E+\ii0)^2$, which stays a positive distance from~$[0,1]$ in the bulk. Thus~$\lVert K_{s_J}\rVert\le C$ by the spectral theorem. By~(G5),~$\tau\lVert X_{s_J}-K_{s_J}\rVert\le CM^{-0.43}$, so~$\tau\lVert X_{s_J}\rVert\le\frac12$ for large~$M$. This gives the bound by~\eqref{e.M12.continuation}, also for two lower parameters by adjunction. After division by~$r^2$ both estimates therefore have zero leading term.

\smallskip

\emph{Step 4.} From~$s_J$ the length at the start is~$(J^{-2}+\eta)^{-1/2}\ge J/2$. In the distance of~\eqref{e.M1.distance} the multiplier of the operator norm at time one is~$\lvert\Delta\rvert\ge\eta$ for opposite signs and~$\eta$ for equal signs. The estimate from this starting time in Proposition~\ref{p.propagation} gives
\begin{equation*}
\lVert X_1-\mathcal Y\rVert\le CJ^{-0.1}/\eta\,.
\end{equation*}
After normalization the two test estimates change by at most~$CJ^{-0.1+6\nu}$, since~$r^2\eta\ge J^{-\nu}$. Reversing the parameters transposes~$X_s$ by cyclicity of the trace, and transposes~$\mathcal Y$ by~\eqref{e.M12.continuation}. We take
\begin{equation*}
c\coloneqq\tfrac12\min\{c_{\rm h},3\gamma_3,0.1\}
\end{equation*}
and choose~$\nu$ sufficiently small that all these powers of decay exceed~$c$. These estimates are simultaneous in the tests. Decreasing~$\nu$ preserves the power, and the strict inequalities allow us to absorb fixed factors depending on the list and confidence by increasing~$M_0(D)$.

\smallskip

\emph{Step 5.} To pass from the net to all triples we differentiate at time one. Since~$\partial_zG_1=G_1^2$, Cauchy--Schwarz in the orbital traces and the site index gives
\begin{equation*}
\sum_{y\in\Lambda}\lvert(\partial_{z_1}X_1)_{xy}\rvert\le M^{-1}\lVert P_xG_1(z_1)^2\rVert_{\rm HS}\lVert G_1(z_2)P_x\rVert_{\rm HS}\le\eta^{-3}\,.
\end{equation*}
Each Hilbert--Schmidt norm here is at most~$\sqrt M$ times the operator norm of the corresponding power of the resolvent. The same calculation for columns and for the second parameter gives, by Schur's test,
\begin{equation}
\max_{i=1,2}\lVert\partial_{z_i}X_1\rVert\le\eta^{-3}\le J^{3\nu}r^6\,.
\label{e.M12.derivative}
\end{equation}
Consequently the normalized vector and scalar involving~$X_1$ have derivatives bounded by~$CJ^{C\nu}r^4$ in their respective norms.

On the continuum side the only parameter changing is~$\zeta$, whose derivatives in the three variables have modulus at most~$Cr^2$. The Fourier multiplier of~$\partial_\zeta\bar{u}$ acting on~$f_1$ is~$-\rho_J^2/(\xi^{\mathrm t}a_J\xi+\zeta\rho_J)^2$. By Proposition~\ref{p.decay} at orders zero and one and~\eqref{e.M12.range},
\begin{equation*}
\lvert\bar{u}(x)\rvert+\lvert\partial_\zeta\bar{u}(x)\rvert\le CJ^{C\nu}(1+\lvert x\rvert)^{-10}\,.
\end{equation*}
Since~$r^{-3}\sum_{x\in\Lambda}(1+\lvert x/r\rvert)^{-20}\le C$, the sampled functions have~$\lVert\cdot\rVert_{(r)}$ norms at most~$CJ^{C\nu}$. Also~$\upsilon$ is fixed on each segment and~$\lVert\upsilon\rVert_\infty\le CJ^{\nu_0/2}$ by~(G1). Thus the changes of the two continuum expressions over a mesh cube are at most~$CJ^{C\nu+\nu_0/2}r^{-8}$, and those of the time-one expressions at most~$CJ^{C\nu}r^{-6}$. The segments stay in the range by convexity, and~$r\ge J^{200}$ absorbs both errors. This proves~\eqref{e.response} on the entire range without interpolating the data at~$s_J$.
\end{proof}

\subsection{Recovery from seven wave packets}
\label{ss.M12.packets}

We take~$E_1=E_2=E$ and~$\eta=r^{-2}$, so that~$\zeta=1/v_*$. The scalar resolvent average in~\eqref{e.response} contains two factors of~$\rho_J$, one from the right side of the equation and the other from averaging~$\upsilon$. For~$(\rho,a)$ satisfying~\eqref{e.M12.range} and~$v_*\in[v_0,1]$ let
\begin{equation}
\Phi_{v_*}(\rho,a;\xi)\coloneqq\frac{\rho^2}{\xi^{\mathrm t}a\xi+\rho/v_*}\,.
\label{e.M12.symbol}
\end{equation}
Then Fourier inversion, with~$\hat f(\xi)=\int_{\R^3}e^{-\ii x\cdot\xi}f(x)\,dx$, gives
\begin{equation*}
\rho_J\int_{\R^3}f_2\bar{u}=(2\pi)^{-3}\int_{\R^3}\Phi_{v_*}(\rho_J,a_J;\xi)\hat f_1(\xi)\hat f_2(-\xi)\,d\xi\,.
\end{equation*}
The reciprocal of~\eqref{e.M12.symbol} is a quadratic polynomial in~$\xi$. Its constant term and its quadratic part are determined by its values on
\begin{equation*}
\mathcal K\coloneqq\{0,e_1,e_2,e_3,e_1+e_2,e_1+e_3,e_2+e_3\}\,.
\end{equation*}
To use compactly supported tests we replace these values by averages near the seven frequencies. The accuracy required of this replacement is relative to the difference between two pairs of coefficients, which may be arbitrarily small.

Fix a real smooth function~$f_0$ supported in the unit ball with~$\lVert f_0\rVert_{L^2(\R^3)}=1$. For~$\xi\in\mathcal K$ and~$R\ge1$ let
\begin{equation*}
f_{\xi,R}(x)\coloneqq R^{-3/2}f_0(x/R)e^{\ii\xi\cdot x}\,.
\end{equation*}
For each~$(\rho,a)$ in~\eqref{e.M12.range}, define the seven averages
\begin{equation}
\Phi_{R,v_*}(\rho,a)_\xi\coloneqq(2\pi)^{-3}\int_{\R^3}\Phi_{v_*}(\rho,a;\xi+\xi'/R)\lvert\hat f_0(\xi')\rvert^2\,d\xi'\,.
\label{e.M12.packets}
\end{equation}
Since~$\hat f_{\xi,R}(\xi')=R^{3/2}\hat f_0(R(\xi'-\xi))$, the choice~$f_1=f_{\xi,R}$,~$f_2=\overline{f_{\xi,R}}$ gives~$\rho_J\int_{\R^3}f_2\bar{u}=\Phi_{R,v_*}(\rho_J,a_J)_\xi$. Bilinearity reduces this pairing to tests with the real and imaginary parts of the wave packet.

\begin{lemma}
\label{l.M12.recovery}
There exist~$R\ge1$ and~$C<\infty$ depending only on~$c_*$,~$I$ and~$f_0$ such that, for every~$v_*\in[v_0,1]$ and both pairs satisfying~\eqref{e.M12.range},
\begin{equation}
\lvert\rho-\rho'\rvert+\lVert a-a'\rVert\le C\lVert\Phi_{R,v_*}(\rho,a)-\Phi_{R,v_*}(\rho',a')\rVert_\infty\,.
\label{e.M12.inverse}
\end{equation}
\end{lemma}

\begin{proof}
For the point values~$w_\xi\coloneqq\Phi_{v_*}(\rho,a;\xi)$, the inverse is explicit. For~$1\le i<i'\le3$ we have, with the diagonal formula valid for all three coordinates,
\begin{equation*}
\left\{
\begin{aligned}
&\rho=w_0/v_*\,,\qquad a_{ii}=\rho^2\bigl(w_{e_i}^{-1}-w_0^{-1}\bigr)\,,\\
&2a_{ii'}=\rho^2\bigl(w_{e_i+e_{i'}}^{-1}-w_{e_i}^{-1}-w_{e_{i'}}^{-1}+w_0^{-1}\bigr)\,.
\end{aligned}
\right.
\end{equation*}
For~$\xi\in\mathcal K$,~$\lvert\xi\rvert^2\le2$, so~$\frac12\le\xi^{\mathrm t}a\xi+\rho/v_*\le1+2/v_0$. Thus the vector of point values belongs to~$[1/(4(1+2/v_0)),8]^7$. On this entire box the derivatives of the inverse formulas are bounded uniformly in~$v_*\in[v_0,1]$. Integrating along the segment joining the two vectors gives, for some~$c>0$,
\begin{equation}
\max_{\xi\in\mathcal K}\lvert\Phi_{v_*}(\rho,a;\xi)-\Phi_{v_*}(\rho',a';\xi)\rvert\ge 2c\bigl(\lvert\rho-\rho'\rvert+\lVert a-a'\rVert\bigr)\,.
\label{e.M12.points}
\end{equation}
By Plancherel, the weight~$(2\pi)^{-3}\lvert\hat f_0(\xi')\rvert^2$ in~\eqref{e.M12.packets} has integral one. Its first absolute moment is finite. Differentiating~\eqref{e.M12.symbol} and using~$\xi^{\mathrm t}a\xi+\rho/v_*\ge\frac14 c_*\lvert\xi\rvert^2+\frac12$ gives a uniform bound on~$\nabla_\xi\nabla_{(\rho,a)}\Phi_{v_*}$ on~$\R^3$. Hence
\begin{equation*}
\max_{\xi\in\mathcal K}\bigl\lVert\nabla_{(\rho,a)}\bigl(\Phi_{R,v_*}(\rho,a)_\xi-\Phi_{v_*}(\rho,a;\xi)\bigr)\bigr\rVert\le\frac{C}{R}\int_{\R^3}\lvert\xi'\rvert\lvert\hat f_0(\xi')\rvert^2\,d\xi'\,.
\end{equation*}
Fix~$R$ so large that the right side is at most~$c$. The segment between the parameter pairs stays in~\eqref{e.M12.range}. Integrating this derivative along it and subtracting the resulting bound from~\eqref{e.M12.points} proves~\eqref{e.M12.inverse}.
\end{proof}

\subsection{The limit and the dependence on energy}
\label{ss.M12.limit}

We first identify the mass. Its definition in Proposition~\ref{p.homog} uses a shifted resolvent on an auxiliary cube, at a positive imaginary part. The comparison with a boundary value in Proposition~\ref{p.boundary} starts at a smaller imaginary part. We compare the two parameters at time~$s_J$ before continuing to time one.

\begin{lemma}
\label{l.M12.mass}
For every~$M\ge M_0$,~$E\in I$ and~$J=J_j$,
\begin{equation}
\biggl\lvert\rho_J(E)-\frac{\E\Tr[\Im G^\infty]_{00}(E+\ii0)}{Mv_*(E)}\biggr\rvert\le CJ^{-1/4}\,.
\label{e.M12.mass}
\end{equation}
\end{lemma}

\begin{proof}
In this proof take~$\Lambda$ to be the auxiliary cube of side~$n=\lceil J^{100}\rceil$ centered at the origin. In the definition of~$\rho_J$ in~\eqref{e.M11.minimum}, with the clipping specified after~\eqref{e.M11.transform}, the random variable whose expectation is taken is
\begin{equation}
\frac{1}{(2\ell_J+1)^3}\sum_{\lvert x\rvert_\infty\le\ell_J}\frac{\Im g_{s_J}(E+\ii J^{-10})_x}{v_*}
\label{e.M12.average}
\end{equation}
clipped to the interval of radius~$M^{-0.40}\log(eM)$ about one. Indeed, all sliding boxes which contain~$0$ lie in the interior, have the same size, and give total weight one to~$0$ in the column of~$\mathcal Q$. We couple the Gaussian input in this definition to~$H^\Lambda_{s_J}$ by taking the driving Brownian motions at time~$s_J$ divided by~$\sqrt{s_J}$ as its standard Gaussian coordinates.

Here~$J^{90}\le n\le J^{B^3}$ and~$n^{-2}\le J^{-12}\le J^{-10}$. By Theorem~\ref{t.induction}, we may use~$\mathsf{Good}_J$ for a datum~$(\Lambda,E,\mathcal G,\{E+\ii J^{-12}\})$ on this cube. As in the proof of Lemma~\ref{l.M12.averages}, Lemma~\ref{c.endnorm} and~\eqref{e.R1bounds} allow us to apply Proposition~\ref{p.paramchange} from~$E$ separately to~$E+\ii J^{-10}$ and~$E+\ii J^{-12}$, on the same input. By~(G2) the distance of~\eqref{e.M12.average} from one is at most~$v_0^{-1}(\mathsf a_j+J^{-7})$, so the clipping is inactive. Replacing~$J^{-10}$ by~$J^{-12}$ in the trace changes each summand before division by~$v_*$ by at most~$2J^{-7}$.

Use~(G5) at~$E+\ii J^{-12}$ for the initial estimate of Definition~\ref{d.initial}. With fresh increments on the auxiliary cube, Propositions~\ref{p.propagation} and~\ref{p.longprofile} bound the change of each diagonal block from~$s_J$ to time one by~$J^{-1/4}$. The length at time one is~$J^6\le n$. Every site of the sum is at distance at least~$J^{100}/4$ from the complement of the cube. Thus the error in replacing the block at time one by the block of~$G^\infty(E+\ii J^{-12})$ is at most
\begin{equation*}
Cn^4b_n J^{24}\exp\bigl(-cJ^{88}/b_n\bigr)
\end{equation*}
by~\eqref{e.cut}, which is smaller than every fixed inverse power of~$J$. By~\eqref{e.boundary}, passage to~$E+\ii0$ changes the diagonal block by at most~$CJ^{-1/4}$.

Choose the confidences so that the exceptional probability after summing over the~$O(J^{1.8})$ sites is at most~$J^{-1}$. On this exception the clipped variable is bounded by two, and the average of the normalized boundary traces has bounded second moment by Proposition~\ref{p.positivity} and~\eqref{e.moments} with~$m=2$. Cauchy--Schwarz therefore bounds the exceptional contribution to the difference of the expectations by~$CJ^{-1/2}$. By~\ref{a.C1} and the conditional law~\ref{a.H}, the expectation of the boundary trace is the same at every site. This gives~\eqref{e.M12.mass}.
\end{proof}

\begin{proof}[Proof of Propositions~\ref{p.limit} and~\ref{p.coefficients}]
We compare deterministic predictions of the same seven observations. Only two events at a time need to intersect, even when comparing two constructions or two energies.

\smallskip

\emph{Step 1.} Choose the power and then~$\nu$ in Proposition~\ref{p.response}. Fix~$f_0$ and the radius~$R$ of Lemma~\ref{l.M12.recovery} before choosing~$M_0$. Use confidence~$D=1$ for the resolvent averages and take the confidences needed in Lemma~\ref{l.M12.mass}. Increasing~$M_0$ ensures that~\eqref{e.M12.range} holds and that the real and imaginary parts of the seven tests meet both size restrictions of Proposition~\ref{p.response} already for~$J_0$.

At~$r=J^{200B}=(J^B)^{200}$ take~$z_1=E+\ii r^{-2}$ and~$z_2=E-\ii r^{-2}$. The two initial times differ, but both lengths use the same cube and the same~$H^\Lambda_1$. With probability at least~$1-2C_1r^{-1}>0$, the first line of~\eqref{e.response} holds at both lengths. For each~$\xi\in\mathcal K$ the number
\begin{equation}
r^{-5}\sum_{x,y\in\Lambda}\overline{f_{\xi,R}(x/r)}\,X_1(E+\ii r^{-2},E-\ii r^{-2})_{xy}\,f_{\xi,R}(y/r)
\label{e.M12.observation}
\end{equation}
then differs from the corresponding component in~\eqref{e.M12.packets} by at most~$CJ^{-c}$ at length~$J$ and~$CJ^{-Bc}$ at length~$J^B$. Both predictions are deterministic, so
\begin{equation*}
\lVert\Phi_{R,v_*}(\rho_J,a_J)-\Phi_{R,v_*}(\rho_{J^B},a_{J^B})\rVert_\infty\le CJ^{-c}\,.
\end{equation*}
This proves~\eqref{e.M12.consecutive} by~\eqref{e.M12.inverse}. The choice of~$R$ before~$M_0$ makes the constant uniform from~$j=0$ onwards.

For large~$M_0$ every ratio~$J_{j+1}^{-c}/J_j^{-c}$ is at most~$J_0^{-c(B-1)}\le\frac12$. Summing~\eqref{e.M12.consecutive} from~$j$ to infinity gives the limit and the error~$CJ_j^{-c}$ for the pair. The map~$(\rho,a)\mapsto2v_*a/\rho$ is uniformly Lipschitz on~\eqref{e.M12.range}, giving the first line of~\eqref{e.limit}. Lemma~\ref{l.M12.mass} gives the second line by passage to the limit. In particular, by Lemma~\ref{l.M10.density} and Tonelli's theorem,~$v_*\rho_M/\pi$ is the density on~$I$ of the expected spectral measure averaged over the orbitals at the origin. The continuity in Lemma~\ref{l.M10.density} and the second moment in~\eqref{e.moments} give its continuity by dominated convergence.

Passing to the limit also in~\eqref{e.homog} gives
\begin{equation*}
\lVert a_M-\ahom\rVert+\lvert\rho_M-1\rvert+\lVert\DM-2v_*\ahom\rVert\le CM^{-0.38}\,.
\end{equation*}
In particular,~$c\Id_3\preceq\DM\preceq C\Id_3$ by~\eqref{e.M12.range} and~$v_*\ge v_0$.

\smallskip

\emph{Step 2.} To compare different constructions we can take the observation~\eqref{e.M12.observation} on the whole lattice. Indeed, for large~$r$ all sites in the supports of the two tests are at distance at least~$n/3$ from the complement of the cube. Apply~\eqref{e.cut} at~$\eta=r^{-2}$ to each resolvent on a vector at one of these sites. Bounding the other factor by~$r^2$ and using~$M^{-1}\lvert\Tr Y\rvert\le\lVert Y\rVert$ on a site block, the change in~\eqref{e.M12.observation} is at most
\begin{equation*}
Cr^C\exp\bigl(-cr^2/\sqrt{\log r}\bigr)\,.
\end{equation*}
Here~$b_n\le C\sqrt{\log r}$ by Proposition~\ref{p.cut}, and there are~$O(r^3)$ sites in each support. This estimate allows different choices of the center within one site of the origin.

Fix~$M$ and an energy in the common bulk interval. Use the smaller of the two ellipticity constants in~\eqref{e.M12.range} and choose the wave packets for this common set. Let~$r\to\infty$ and in each construction take a length whose window contains~$r$. Both lengths tend to infinity, so the fixed tests are eventually admissible in both estimates. Each of the two deterministic vectors in~\eqref{e.M12.packets} is within an error tending to zero of the vector of infinite-volume observations, with probability tending to one under the same law of~$H$. The two events therefore intersect for large~$r$. Taking the limit and using~\eqref{e.M12.inverse} proves uniqueness, with no restriction relating the two rates.

If~$Q$ is a signed permutation preserving the law of~$\mathbf c$, the Hamiltonian with blocks~$H_{Q^{\mathrm t}x,Q^{\mathrm t}y}$ has the law of~$H$ by~\ref{a.H}. Indeed, the permutation preserves the conditional variances after permuting the field, and a reversal of a pair of indices conjugates a circular complex Gaussian. With both tests replaced by their compositions with~$Q^{\mathrm t}$, the infinite-volume observation on this transformed sample is exactly the original one. Changing variables in~\eqref{e.homresp} gives the prediction with~$(\rho_J,Q^{\mathrm t}a_JQ)$ for the original tests. Comparing the two predictions on the same sample as above and using~\eqref{e.M12.inverse} gives~$Q^{\mathrm t}a_MQ=a_M$. The mass is unchanged, so~$Q\DM Q^{\mathrm t}=\DM$. A reflection in the~$i$th coordinate reverses the sign of the entries~$(i,i')$ for~$i'\ne i$, and a permutation exchanges the corresponding diagonal entries. This gives the symmetry in Section~\ref{s.deduction}.

\smallskip

\emph{Step 3.} Compare two prescribed energies~$E,E'\in I$ at~$r=J^{200}$. The two events of Proposition~\ref{p.response} again intersect. By~\eqref{e.M12.derivative}, varying both real parts together changes~$X_1$ by at most~$2r^6\lvert E-E'\rvert$ in operator norm. The sampled wave packets have~$\ell^2$ norms at most~$Cr^{3/2}$, so the change in~\eqref{e.M12.observation} is bounded by~$Cr^4\lvert E-E'\rvert=CJ^{800}\lvert E-E'\rvert$. The change due to~$v_*$ alone in~\eqref{e.M12.packets} is bounded by~$C\lvert E-E'\rvert$, since~$v_*$ is Lipschitz on~$I$ and
\begin{equation*}
0\le\partial_{v_*}\Phi_{v_*}(\rho,a;\xi)=\frac{\rho^3}{v_*^2(\xi^{\mathrm t}a\xi+\rho/v_*)^2}\le\rho\,.
\end{equation*}
Thus we can apply~\eqref{e.M12.inverse} at the single value~$v_*(E)$ to get
\begin{equation*}
\lVert a_J(E)-a_J(E')\rVert+\lvert\rho_J(E)-\rho_J(E')\rvert\le C\bigl(J^{-c}+J^{800}\lvert E-E'\rvert\bigr)\,.
\end{equation*}
The first line of~\eqref{e.limit} gives~\eqref{e.M12.energy}. For~$0<\lvert E-E'\rvert\le J_0^{-801}$ choose the greatest~$J_j\le\lvert E-E'\rvert^{-1/801}$. Then~$J_j>\lvert E-E'\rvert^{-1/(801B)}$, so both terms are bounded by~$\lvert E-E'\rvert^{\min\{c/(801B),1/801\}}$. By Lipschitz dependence on~$(\rho,a,v_*)$ in~\eqref{e.M12.range}, the same H\"older bound holds for~$\DM$ and for~$v_*\rho_M/\pi$ with a constant independent of~$M$ at these distances. At larger distances boundedness gives the result with a constant depending on~$M$. This proves the H\"older continuity and the first assertion of Proposition~\ref{p.coefficients}.

For the second assertion fix~$f_1,f_2\in C^\infty_c(\R^3)$, let~$r\to\infty$ and take a length~$J$ whose window contains~$r$. Take~$z_1=E+\ii r^{-2}$ and~$z_2=E-\ii r^{-2}$ in~\eqref{e.response}. For large~$r$ the tests are admissible, and replacing both resolvents in the first line of~\eqref{e.response} by the infinite-volume ones gives an error tending to zero in probability, as in Step~2. By~\eqref{e.limit} the multipliers~$\Phi_{v_*}(\rho_J,a_J;\xi)$ of Section~\ref{ss.M12.packets} converge to~$\Phi_{v_*}(\rho_M,a_M;\xi)$, and they are uniformly bounded. By dominated convergence and~\eqref{e.response}, the infinite-volume pairing converges in probability to~$(2\pi)^{-3}\int_{\R^3}\Phi_{v_*}(\rho_M,a_M;\xi)\hat f_1(\xi)\hat f_2(-\xi)\,d\xi=\rho_M\int_{\R^3}f_2\bar u$, with~$\bar u$ as in Proposition~\ref{p.coefficients}.
\end{proof}
\section{Rows for a vector}
\label{s.M13}

Proposition~\ref{p.response} describes a product of two resolvents averaged over the orbitals at the initial site. To treat vectors chosen after observing the sample, we need the product before taking this average, uniformly in the two vectors. Its evolution involves the same two-resolvent matrix, in a particular order, and this will allow us to use Proposition~\ref{p.response} on a short interval ending at time one. We estimate the column of a vector at one site in terms of its imaginary form, with a small regularization.

\begin{definition}[The level of a scale]
\label{d.level}
For a real~$r\geq J_0^{200}$ let~$J=J_j$ be the length of Theorem~\ref{t.induction} with~$J^{200}\leq r<J^{200B}$. An assertion about~$H$ and an integer~$r$ holds \emph{with high probability} if there is~$M_0$, and for every~$M\geq M_0$ there is~$C$, such that for every integer~$r\geq C$ the assertion holds outside an event of probability at most~$Cr^{-3}$. Here~$M_0$ depends only on the law of~$\mathbf c$ and the fixed data of the assertion, and~$C$ also on~$M$. The event may depend on~$r$, but not on the parameters for which the assertion is stated simultaneously.
\end{definition}

Throughout Sections~\ref{s.M13}--\ref{s.M16} we assume~\ref{a.C1}--\ref{a.C3} and~\ref{a.H}, except in Propositions~\ref{p.shells} and~\ref{p.freeze}, which are deterministic, and in Proposition~\ref{p.shellbounds}, which assumes~\ref{a.C3} for a deterministic field and~\ref{a.H}. The bulk intervals of a statement, and the larger ones used in its proof, lie in a compact interval~$I_0\subset(-2,2)$ fixed first. The structural parameters and the lengths~$J_j$ are those of Theorem~\ref{t.induction} on~$I_0$.

Fix~$\Csupp>0$ and bulk intervals~$I\subset\operatorname{int} I'$. We use the coupled cube~$\Lambda$ of Section~\ref{s.principal}, of side~$n=\lceil r^4\rceil$, and a length~$J=J_j$,~$j\geq0$, with~$J^{200}\leq r<J^{200B}$. Fix the orders of the spatial moments. We take the base order~$q_*$ of Definition~\ref{d.sequences} sufficiently large, in particular at least four and at least four times the largest row order. Let~$0<c_{\mathcal D}\leq1$ be a common lower bound for the powers in Propositions~\ref{p.response} and~\ref{p.limit}, and~$\nu$ the exponent of the spectral range in Proposition~\ref{p.response}. Choose
\begin{equation*}
0<\nu_2<\min\bigl(\tfrac1{10}c_{\mathcal D},0.001\bigr)\,,\qquad 0<\nu_1\,,\qquad 2\nu_1\leq\nu\,,\qquad 2\nu_1<0.005\,,\qquad 20\nu_1<\tfrac1{10}\nu_2\,.
\end{equation*}
For~$E\in I$ consider both orders and all sign choices of the pairs~$z_1=E_1\pm\ii\eta$,~$z_2=E_2\pm\ii\eta$ with
\begin{equation}
\label{e.rows.range}
r^2\bigl(\lvert E_1-E\rvert+\lvert E_2-E\rvert\bigr)\leq J^{\nu_1}\,,\qquad J^{-\nu_1}\leq r^2\eta\leq J^{\nu_1}\,.
\end{equation}
For opposite signs write~$z_+$ for the upper parameter,~$z_-$ for the lower one and~$\Delta\coloneqq(z_+-z_-)/(2\ii)$ in either order. For a smooth test~$f$ let~$f_r(x)\coloneqq f(x/r)$, also acting by multiplication at the sites. Define~$\Psi_f$ for opposite signs and the form~$U$ for all signs by
\begin{equation}
\label{e.rowsetup}
\Psi_f\coloneqq\bigl(r^2\Delta-\tfrac12\nabla\cdot\DMJ(E)\nabla\bigr)^{-1}f\,,\qquad U(\psi)\coloneqq\bigl\langle\psi,\Im G_{s_J}(E)\psi\bigr\rangle+J^{-10^{-10}}\lVert\psi\rVert^2\,.
\end{equation}
For equal signs let~$\Psi_f=0$. The form in~\eqref{e.rowsetup} is evaluated on the cube, also in the lattice estimate below. The one-site tests of~\eqref{e.tests} continue to use their own, unregularized form of~\eqref{e.displaced} at the corresponding upper parameter.

Constants in conditional estimates are uniform over fields satisfying~\ref{a.C3} with the same~$c_*$. Under the joint law they may depend on the law of~$\mathbf c$. The constants~$C,c$ may change from line to line and depend on the bulk intervals and the fixed structural choices. They are uniform in the level~$j$.

For two initial sites at arbitrary distance the solution can be evaluated at the site of the vector on the left. We use the block of the imaginary part, so the adjoint in this block is that of the reversed block.

\begin{proposition}[Rows for two sites]
\label{p.rowslattice}
Fix~$k\geq1$ and, at each scale~$r$, a deterministic list of at most~$r^k$ real smooth tests supported in the ball of radius~$J^{\nu_1}$ about the origin with~$C^{12}$ norms at most~$J^{\nu_1}$. With high probability, simultaneously for~$E\in I$, the pairs in~\eqref{e.rows.range}, the listed tests,~$\lvert x\rvert,\lvert y\rvert\leq\Csupp r$ and all vectors~$\psi_2$ at~$x$,~$\psi_1$ at~$y$,
\begin{equation*}
\Bigl\lvert r^{-2}\langle\psi_2,G^\infty(z_2)f_rG^\infty(z_1)\psi_1\rangle-\bigl\langle\psi_2,[\Im G^\infty]_{xy}(E+\ii0)\psi_1\bigr\rangle\Psi_f(x/r)\Bigr\rvert\leq J^{-\nu_2/10}\lVert\psi_1\rVert\lVert\psi_2\rVert\,.
\end{equation*}
\end{proposition}

\subsection{Comparison with the initial imaginary form}

We first work conditionally on a field~$\mathbf c$ satisfying~\ref{a.C3}. Write~$R=J^{\nu_0}$, with~$0<\nu_0\leq10^{-16}$. We use prescribed lists of spectral parameters of polynomial size in~$r$. Each list contains the real reference~$E$, upper parameters~$z$ with~$\lvert\Re z-E\rvert\leq J^{-10}$ and their conjugates. We require~$\Im z=0$ or~$n^{-2}\leq\Im z\leq J^{-10}$. At a positive imaginary part we allow prescribed pairs of~\eqref{e.rows.range} even with twice the bound on the real parts. We also include the parameters~$E+\ii r^{-2}$.

We explain the probability convention for these lists. We have~$J^{90}\leq n\leq J^{B^3}$ and~$M,\log(n+M)\leq R$ for large~$M$, since~$J\geq\exp(M^{0.9})$. Use Theorem~\ref{t.induction} on~$I_0$ with a prescribed grid of level~$j$. Take~(G1)--(G3) for the datum with empty list at each real reference and~(G5) for the datum~$(\Lambda,E',\mathcal G,\{E'+\ii\eta\})$ for each upper parameter~$E'+\ii\eta$ of positive imaginary part, including its repetition and its conjugate pair. For a pair of distinct upper representatives we use~(G5) for the datum~$(\Lambda,E,\mathcal G,\{E_1+\ii\eta,E_2+\ii\eta\})$ for the mixed pairs in both orders. Indeed, the imaginary parts and shifts are in the indicated ranges and
\begin{equation*}
\bigl(\eta^2+\tfrac14(E_1-E_2)^2\bigr)^{\nf12}\leq(1+J^{2\nu_1})\eta\leq J^{0.005}\eta\,.
\end{equation*}
The initial estimates of Definition~\ref{d.initial} therefore hold with errors tending to zero as~$M$ increases. We increase~$D_0$ in Theorem~\ref{t.induction} for the sizes of the lists and the desired confidence. Given the information at~$s_J$ on this initial event, the increments are independent Gaussian increments. Proposition~\ref{p.propagation} applies through~$h\leq n$, in particular through time one at positive imaginary part. Its conditional failure probability for the lists, including prescribed deterministic times from which to compare continuations, is at most~$\exp(-J^{0.00002})$. We use Proposition~\ref{p.columns} at order~$q_*$ in both orientations at every site, increasing the joint failure by at most a polynomial times~$\exp(-J^{0.00003})$. For every~$D$, these probabilities and the initial exceptions sum to at most~$C_Dr^{-D}$, if we take~$D_0$ and then~$M$ sufficiently large depending on~$D$. In estimates for a stopped stochastic integral we impose the bounds only up to the time reached, and intersect with the event for the whole evolution afterwards.

\begin{lemma}[Comparison of blocks]
\label{l.rows.initial}
On this event, for each listed upper parameter~$z$, at all times reached from~$s_J$,
\begin{equation}
\label{e.rows.initial}
\max_{x,y}\bigl\lVert(G_s(z)-G_{s_J}(E))_{xy}\bigr\rVert\leq CJ^{-\nf14}\,.
\end{equation}
At~$s=s_J$ the bound is~$J^{-7}$. At this time the positive branch exists and the same bound holds for every real parameter within~$J^{-10}$ of~$E$.
\end{lemma}

\begin{proof}
We check the inverse bound in Proposition~\ref{p.paramchange} at~$s_J$ and~$E$. By Lemma~\ref{c.endnorm} the inverse is less than~$J^{0.001}$ on~$\ell^\infty$ at~$E$. The block and inverse bounds required there follow from~\eqref{e.R1bounds}. Proposition~\ref{p.paramchange} gives the assertion at~$s_J$, and Proposition~\ref{p.longprofile} bounds the change of each block at fixed~$z$ by~$J^{-\nf14}$.
\end{proof}

For a listed upper parameter~$z$ write~$G$ for~$G_s(z)$ or~$G_s(z)^*$ and take~$g$ from the upper parameter in both cases. In the second case we transpose~$X_s^+$ in all calculations with squared block norms and take the adjoints of~$V_\iota^\prime$,~$\Upsilon$ and~$\mathcal W$ in~\eqref{e.ito}. For each upper parameter, including~$z=E$, we use the weights
\begin{equation*}
w^z\coloneqq S\Im g_{s_J}(z)\,,\qquad u^z_x\coloneqq1+\lVert\Im(G_{s_J}(z))_{xx}\rVert\,,\qquad w\coloneqq\one+w^E+u^E+Su^E\,.
\end{equation*}
By Lemma~\ref{l.rows.initial} at~$s_J$,~$\lvert w^z_x-w^E_x\rvert+\lvert u^z_x-u^E_x\rvert\leq2J^{-7}$. Since~$w^z_x\geq R^{-1}$ and~$u^z_x\geq1$, the weight~$w$ is comparable with~$\one+w^z+u^z+Su^z$ of~\eqref{e.columns} for every~$z$. For a vector at one site the unregularized initial form in~\eqref{e.columns} is bounded by~$2U(\psi)$.

For~$h\leq n$ and all sign choices at a common absolute imaginary part,~\eqref{e.M1.kernel} gives
\begin{equation}
\label{e.rows.walk}
\lvert K_s(z_2,z_1)_{xy}\rvert\leq C(1+\lvert x-y\rvert_\infty)^{-1}\exp\bigl(-c\lvert x-y\rvert_\infty/h\bigr)\,.
\end{equation}
The tests give~\eqref{e.Mthree} by Proposition~\ref{p.orbitalbounds}, hence the hypotheses of~\eqref{e.drift}, since~$M\leq R$ and the coefficients of~\eqref{e.split} sum to at most~$3^{q_*}$. We also have~$\lVert G\rVert\leq R^2h^2$ since~\eqref{e.basic} gives~$\eta\one+\tau S\Im g\geq (2R)^{-1}h^{-2}\one$. For a column~$u$ write~$\lVert u\rVert_\infty=\max_x\lVert P_xu\rVert$. For two columns~$u,u'$ the rank-one estimate~\eqref{e.bracket} at displacement zero, with Cauchy--Schwarz and~$\lVert S\rVert\leq1$, gives
\begin{equation}
\label{e.rows.rank}
\sum_\iota\bigl\lvert\langle u',V'_\iota u\rangle\bigr\rvert^2\leq\frac CM\Bigl(\sum_x\lVert P_xu\rVert^4\Bigr)^{\nf12}\lVert u'\rVert_\infty\lVert u'\rVert\,.
\end{equation}
We can exchange~$u,u'$ on the right, and the same bounds hold for the adjoint family.

\subsection{The equation for a row}

We treat the following inputs on the cube:~$\psi_2$ is at~$x_0$ and~$\psi_1$ is at another site~$y$, possibly equal to~$x_0$, with~$\lvert x_0\rvert,\lvert y\rvert\leq\Csupp r$. We use only the single-site bounds of Proposition~\ref{p.columns} and the comparison of the initial weights. The constants in this argument are then independent of the distance between the sites.

For a prescribed pair in~\eqref{e.rows.range}, still allowing twice the range of the real parts, the row~$Y_s$ and the order of the matrices acting on its right are
\begin{equation}
\label{e.rows.row}
Y_s(x)\coloneqq\langle\psi_2,G_s(z_2)P_xG_s(z_1)\psi_1\rangle\,,\qquad X_s=X_s(z_2,z_1)\,,\qquad K_s=K_s(z_2,z_1)\,.
\end{equation}
All sums of the row against tests are without conjugation. We first estimate it for inputs normalized by~$U(\psi_1)=U(\psi_2)=1$.

\begin{lemma}[Moments of the row]
\label{l.rows.row}
Assume the block comparison~\eqref{e.rows.initial} and the column bounds of Proposition~\ref{p.columns}. For~$J^2\leq h\leq n$ and~$0\leq2q\leq q_*$,
\begin{equation}
\label{e.rows.rowbounds}
\left\{
\begin{aligned}
&\lVert Y_s\rVert_2\leq C\sqrt h\,,\qquad\sum_xw_x(1+\lvert x-x_0\rvert_\infty/h)^q\lvert Y_s(x)\rvert\leq Ch^2\,,\\
&\sum_x(1+\lvert x-x_0\rvert_\infty/h)^q\bigl[\lvert Y_s\rvert S(\lvert X_s\rvert+\lvert K_s\rvert)\bigr]_x\leq Ch^4\,.
\end{aligned}
\right.
\end{equation}
Here the absolute values inside the matrix product are entrywise.
\end{lemma}

\begin{proof}
Let~$p_{1,x}\coloneqq\lVert P_xG_s(z_1)\psi_1\rVert^2$ and~$p_{2,x}\coloneqq\lVert P_xG_s(z_2)^*\psi_2\rVert^2$. Since~$\lvert Y_s(x)\rvert\leq\sqrt{p_{1,x}p_{2,x}}$, Cauchy--Schwarz gives
\begin{equation*}
\lVert Y_s\rVert_2^2\leq\sum_xp_{1,x}p_{2,x}\leq\lVert p_1\rVert_2\lVert p_2\rVert_2\leq Ch\,.
\end{equation*}
To estimate the sum with displacement we keep the whole power on the column from~$x_0$. Indeed,
\begin{equation*}
\sum_xw_x(1+\lvert x-x_0\rvert_\infty/h)^q\lvert Y_s(x)\rvert\leq\Bigl(\sum_xw_x(1+\lvert x-x_0\rvert_\infty/h)^{2q}p_{2,x}\Bigr)^{\nf12}\Bigl(\sum_xw_xp_{1,x}\Bigr)^{\nf12}\,.
\end{equation*}
Both sums on the right are bounded by~$Ch^2$. In particular we use no displacement from~$x_0$ for the column starting at~$y$.

For a row of~$X_s$ at~$y'$ apply Cauchy--Schwarz to the trace in~\eqref{e.shifted} and sum by~\eqref{e.columns} for~$G_s(z_2)^*$ and~$G_s(z_1)$ through an orthonormal basis at~$y'$. The average of the initial forms for an upper representative~$z$ is~$\Im g_{s_J,y'}(z)\leq u^z_{y'}\leq Cu^E_{y'}$. We obtain
\begin{equation*}
\sum_x(1+\lvert x-y'\rvert_\infty/h)^q\lvert(X_s)_{y'x}\rvert\leq Ch^2u^E_{y'}\,.
\end{equation*}
For~$K_s$ the corresponding bound is~$Ch^2$. Indeed, at distance~$b$ there are at most~$C(1+b)^2$ sites, so by~\eqref{e.rows.walk} it suffices to sum~$C(1+b)(1+b/h)^q\exp(-cb/h)$ over~$b\geq0$. For~$S_{x'y'}\ne0$ we have
\begin{equation*}
1+\lvert x-x_0\rvert_\infty/h\leq(1+1/h)(1+\lvert x-y'\rvert_\infty/h)(1+\lvert x'-x_0\rvert_\infty/h)\,.
\end{equation*}
Summing first over~$x$, then over~$y'$, leaves the weight~$\one+Su^E\leq w$ on~$\lvert Y_s\rvert$. The first line of~\eqref{e.rows.rowbounds} gives the second.
\end{proof}

The stochastic equation for~$Y_s$ contains a drift of leading order from the product of the two increments of~$H^\Lambda_s$. For the other terms we give bounds in Euclidean units, so that the dependence on the normalization of the two inputs is explicit.

\begin{lemma}[Evolution of the row]
\label{l.rows.evolution}
For inputs fixed at~$s_J$, let~$Y^{\rm m}_{s,\iota}$ be the sum of the two rows obtained by inserting the noise coefficient of~\eqref{e.ito} into one of the two factors. With~$Y^{\rm d}_s$ the drift remaining after subtracting~$Y_sSX_s$, the equation for the row is
\begin{equation}
\label{e.rows.evolution}
dY_s=\sum_\iota Y^{\rm m}_{s,\iota}\,dW_\iota+\bigl(Y_sSX_s+Y^{\rm d}_s\bigr)\,ds\,.
\end{equation}
For Euclidean unit inputs, up to the exit time and for~$J^2\leq h\leq n$,
\begin{equation}
\label{e.rows.coefficients}
\lVert Y^{\rm d}_s\rVert_1\leq Ch^{3.7}\,,\qquad \sup_{\lVert u\rVert_2=1}\sum_\iota\lvert Y^{\rm m}_{s,\iota}u\rvert^2\leq Ch^{2.8}\,.
\end{equation}
\end{lemma}

\begin{proof}
We compute the drift by separating the increments of the shift in~\eqref{e.shifted} from those of the matrix. For the martingale we need a bound after summation against a test, and we use fourth powers at the two initial sites and at an arbitrary receiving site.

\smallskip

\emph{Step 1.} In the notation of~\eqref{e.ito}, denote by~$\xi_\iota$ the coefficient of~$dW_\iota$ in the trace field of one parameter. Differentiating the inverse in~\eqref{e.shifted} in the noise direction gives
\begin{equation*}
V'_\iota=V_\iota-\tau\diag(S\xi_\iota)\,,\qquad \xi_\iota(x)=-M^{-1}\Tr(P_xGV'_\iota GP_x)\,.
\end{equation*}
The lower parameter uses adjoints throughout. By the covariance in~\ref{a.H}, for every matrix~$Z$,
\begin{equation}
\label{e.rows.covariance}
\sum_\iota V_\iota ZV_\iota=\diag(S\langle Z\rangle)\,,\qquad \langle Z\rangle_x=M^{-1}\Tr(P_xZP_x)\,.
\end{equation}
Indeed, two entries in this product have nonzero covariance only for reversed orbital indices, when it is~$S_{xy}/M$ for the corresponding sites~$x,y$. Applying~\eqref{e.rows.covariance} to~$G_s(z_2)P_xG_s(z_1)$ gives
\begin{equation*}
\sum_\iota\langle\psi_2,G_s(z_2)V_\iota G_s(z_2)P_xG_s(z_1)V_\iota G_s(z_1)\psi_1\rangle=(Y_sSX_s)_x\,.
\end{equation*}
This proves the order in~\eqref{e.rows.row}. The drift~$Y^{\rm d}_s$ consists of the two insertions of~$\mathcal W$, the two products with the shift in just one factor and the product with the shift in both factors.

\smallskip

\emph{Step 2.} In the range of lengths considered,~$\upsilon$ of Definition~\ref{d.thresholds} is~$R^2C_{\rm d}^{\nf12}h^{-\nf12}$ by~\eqref{e.hd}. For either column with a Euclidean unit input we have~$\lVert G\psi\rVert\leq CR^2h$ by summing the single-site bounds of~\eqref{e.Mthree} over the support. Thus each insertion of~$\mathcal W=G\Upsilon G$ contributes at most~$CR^{156}\upsilon h^4$ to the sum of absolute values, by Cauchy--Schwarz over the output sites,~$\lVert G\rVert\leq R^2h^2$ and~\eqref{e.drift}.

We estimate the two parts of the noise separately. By~\eqref{e.rows.covariance} applied to~$G^*G$ and~$\langle G^*G\rangle_x\leq CR^4h^2$,
\begin{equation*}
\sum_\iota\lVert GV_\iota G\psi\rVert^2\leq CR^8h^4\,.
\end{equation*}
For the shift, average the expression for~$\xi_\iota(x)$ in Step~1 over an orthonormal basis at~$x$. For each basis vector~$e$ the two vectors in the rank-one estimate~\eqref{e.bracket} are~$G^*e$ and~$Ge$. The squared site norms of both have Euclidean norm at most~$\upsilon h$ by~\eqref{e.Mthree}. By Jensen's inequality for the average, Cauchy--Schwarz against~$S$ and then Jensen's inequality for~$S$,
\begin{equation*}
\sup_x\sum_\iota\lvert(S\xi_\iota)_x\rvert^2\leq\sup_x\sum_\iota\lvert\xi_\iota(x)\rvert^2\leq CM^{-1}\upsilon^2h^2\,.
\end{equation*}
Consequently, using~$\tau h^2\leq1$,
\begin{equation*}
\sum_\iota\lVert G\tau\diag(S\xi_\iota)G\psi\rVert^2\leq C\tau^2\lVert G\rVert^2 M^{-1}\upsilon^2h^2\lVert G\psi\rVert^2\leq CR^8\upsilon^2h^4\,.
\end{equation*}
Cauchy--Schwarz over the Brownian directions and sites bounds each of the three remaining products by~$CR^8\upsilon h^4$, since at least one of the two factors contains the shift. We obtain~$\lVert Y_s^{\rm d}\rVert_1\leq CR^{158}h^{\nf72}\leq Ch^{3.7}$.

\smallskip

\emph{Step 3.} Let~$\lVert u\rVert_2=1$ on~$\Lambda$. For the insertion in the left resolvent let
\begin{equation*}
u_3\coloneqq G_s(z_2)\diag(u)G_s(z_1)\psi_1\,.
\end{equation*}
The noise coefficient is~$-\langle G_s(z_2)^*\psi_2,V'_\iota u_3\rangle$ with~$V'_\iota$ for~$z_2$. With~$p_1,p_2$ defined as in the proof of Lemma~\ref{l.rows.row}, we have~$\lVert p_1\rVert_2+\lVert p_2\rVert_2\leq CR\sqrt h$ by the fourth-power tests~\eqref{e.tests} at the two sites. The sum of squares for this insertion is bounded by~$CM^{-1}\lVert p_2\rVert_2\lVert u_3\rVert_\infty\lVert u_3\rVert$ by~\eqref{e.rows.rank}. For a unit vector~$e$ at an arbitrary site, Cauchy--Schwarz in~$u$ and the fourth-power test at the site of~$e$ give
\begin{equation*}
\lvert\langle e,u_3\rangle\rvert^2\leq\sum_xp_{1,x}\lVert P_xG_s(z_2)^*e\rVert^2\leq CR^2h\,.
\end{equation*}
For the Euclidean norm use the operator bound only on the part with~$p_{1,x}\leq h^{-\nf12}$. On the other part sum the bounds on~$G_s(z_2)P_x$ against~$\lvert u_x\rvert\sqrt{p_{1,x}}$. This yields
\begin{equation*}
\lVert u_3\rVert\leq R^2h^2h^{-\nf14}+5R^2h\Bigl(\sum_{p_{1,x}>h^{-\nf12}}p_{1,x}\Bigr)^{\nf12}\leq CR^3h^{\nf74}\,,
\end{equation*}
since the sum is at most~$\sqrt h\,\lVert p_1\rVert_2^2$. The sum of squares is therefore at most~$CM^{-1}R^5h^{\nf{11}4}\leq Ch^{2.8}$. Taking adjoints, interchanging the two inputs and conjugating~$u$ gives the same estimate for the other insertion. The calculation did not require opposite signs.
\end{proof}

\subsection{The last interval}

At a length a little smaller than~$r$, the row still sees only a small variation of a smooth test on scale~$r$. Starting there we can replace the matrix in its drift by the deterministic continuation of the matrix at that time. More precisely, for each prescribed pair let
\begin{equation*}
h_b\coloneqq rJ^{-\nu_2}\,,\qquad \tau_b\coloneqq h_b^{-2}-\eta\,,\qquad s_b\coloneqq1-\tau_b\,.
\end{equation*}
Since~$r^2\eta\leq J^{\nu_1}<J^{2\nu_2}$ and~$h_b>J^2$, we have~$s_J<s_b<1$. Write~$\bar X_s$ for the continuation of~$X_{s_b}$ to~$s$ in the sense of~\eqref{e.M1.continue}, with the order of~\eqref{e.rows.row}. On the event of Proposition~\ref{p.propagation},
\begin{equation}
\label{e.rows.restart}
\lVert X_s-\bar X_s\rVert\leq Ch_b^{-0.1}h^2\,,\qquad s_b\leq s\leq1\,.
\end{equation}
Indeed, the factor multiplying this norm in the distance is~$\tau+\lvert\Delta\rvert\geq h^{-2}$ for opposite signs and~$\tau+\eta=h^{-2}$ for equal signs. This uses the comparison from a deterministic time on the original evolution started at~$s_J$.

\begin{lemma}[Testing the row]
\label{l.rows.test}
For every~$D$ and all~$M$ sufficiently large depending on~$D$, outside an event of conditional probability at most~$C_Dr^{-D}$ given~$\mathbf c$, simultaneously on the prescribed lists and for all sites and inputs as in~\eqref{e.rows.row} with~$U(\psi_1)=U(\psi_2)=1$,
\begin{equation}
\label{e.rows.test}
r^{-2}Y_1f_r=r^{-2}Y_{s_b}f_r+\tau_bY_{s_b}S(r^{-2}\bar X_1f_r)+O(J^{-0.1})\,.
\end{equation}
\end{lemma}

\begin{proof}
We solve the equation adjoint to the leading drift with~$\bar X_s$ in place of~$X_s$. The resulting test is known at~$s_b$, so the bounds of Lemma~\ref{l.rows.evolution} apply to the stochastic integral.

\smallskip

\emph{Step 1.} The continuation formula gives~$\bar X_s(\Id+\tau S\bar X_1)=\bar X_1$. Define the test by
\begin{equation}
\label{e.rows.adapted}
\tilde f_s\coloneqq f_r+\tau S\bar X_1f_r\,.
\end{equation}
By the preceding identity it satisfies~$\partial_s\tilde f_s=-S\bar X_s\tilde f_s$ and~$\tilde f_1=f_r$. We show that
\begin{equation}
\label{e.rows.testnorm}
\lVert\tilde f_s\rVert_2\leq Cr^{\nf32}J^{2\nu_2+4\nu_1}\,,\qquad\lVert\tilde f_s\rVert_\infty\leq CR^2J^{2\nu_2+2\nu_1}\,.
\end{equation}
By Proposition~\ref{p.continuation} the continuation stays close to the reference in the normalized distance. Since the continuation of~$K_{s_b}$ is~$K_s$ and~$\lVert K_1\rVert\leq\eta^{-1}$, we have~$\lVert\bar X_1\rVert\leq C/\eta$. Here we used~$\lvert\msc(z_1)\msc(z_2)\rvert^{-1}\geq1+\eta$ from the semicircle equation.

To obtain the absolute row sums, apply Lemma~\ref{l.M1.majorization} from~$s_b$ to time one. By Cauchy--Schwarz in~\eqref{e.M1.majorization} each absolute row sum of~$\bar X_1$ is at most the geometric mean of the corresponding sums for the two conjugate pairs, which are~$\eta^{-1}$ times imaginary traces at~$s_b$. This holds for the given pair, including equal signs. Thus~$\lVert\bar X_1\rVert_{\infty\to\infty}\leq CR^2/\eta$. We have~$\lVert f_r\rVert_2\leq Cr^{\nf32}J^{\frac52\nu_1}$ by the support and supremum bounds, and~$\tau_b/\eta\leq J^{2\nu_2+\nu_1}$, which gives~\eqref{e.rows.testnorm}.

\smallskip

\emph{Step 2.} Since~$\tilde f_s$ has finite variation,~\eqref{e.rows.evolution} gives the cancellation
\begin{equation}
\label{e.rows.cancel}
d(Y_s\tilde f_s)=\sum_\iota Y^{\rm m}_{s,\iota}\tilde f_s\,dW_\iota+\bigl(Y_sS(X_s-\bar X_s)\tilde f_s+Y^{\rm d}_s\tilde f_s\bigr)\,ds\,.
\end{equation}
For~$U(\psi_i)=1$ we have~$\lVert\psi_1\rVert\lVert\psi_2\rVert\leq J^{10^{-10}}$. Thus in~\eqref{e.rows.coefficients} we multiply the drift bound by at most~$J^{10^{-10}}$ and the variance bound by at most~$J^{2\cdot10^{-10}}$. We use~$h\leq rJ^{\frac12\nu_1}$ and~$\tau_b\leq r^{-2}J^{2\nu_2}$. By~\eqref{e.rows.rowbounds},~\eqref{e.rows.restart} and~\eqref{e.rows.testnorm}, the first drift in~\eqref{e.rows.cancel} satisfies
\begin{equation*}
r^{-2}\int_{s_b}^1\lvert Y_sS(X_s-\bar X_s)\tilde f_s\rvert\,ds\leq Cr^{-2}\tau_b h_b^{-0.1}(rJ^{\frac12\nu_1})^{\nf52}r^{\nf32}J^{2\nu_2+4\nu_1}\leq Cr^{-0.1}J^{4.1\nu_2+6\nu_1}\,.
\end{equation*}
For the second drift we use the supremum norm in~\eqref{e.rows.testnorm}, and for the quadratic variation we use the square of the Euclidean norm. We get
\begin{equation*}
\left\{
\begin{aligned}
&r^{-2}\int_{s_b}^1\lvert Y^{\rm d}_s\tilde f_s\rvert\,ds\leq Cr^{-0.3}J^{4\nu_2+4\nu_1+2\nu_0+10^{-10}}\,,\\
&r^{-4}\int_{s_b}^1\sum_\iota\lvert Y^{\rm m}_{s,\iota}\tilde f_s\rvert^2\,ds\leq Cr^{-0.2}J^{6\nu_2+10\nu_1+2\cdot10^{-10}}\,.
\end{aligned}
\right.
\end{equation*}
Since~$r\geq J^{200}$, the two drift bounds are at most~$J^{-19}$ and the last bound is at most~$J^{-39}$ for large~$J$.

\smallskip

\emph{Step 3.} We use these estimates for stopped integrals. At~$s_b$ require the bounds up to that time and the existence of the continuation with~\eqref{e.rows.testnorm} at both endpoints. These conditions are known at~$s_b$, and the two endpoint bounds suffice by~\eqref{e.rows.adapted}. If the conditions fail at~$s_b$, use the zero integrand. Otherwise stop at the first subsequent failure of the tests,~\eqref{e.rows.rowbounds},~\eqref{e.rows.coefficients} or~\eqref{e.rows.restart}. On the full event of the preceding estimates we recover~\eqref{e.rows.cancel} through time one.

For each input use a net of resolution~$1/16$ in its~$U^{\nf12}$ unit sphere, chosen at~$s_J$. The exponential martingale inequality for the real and imaginary parts, at threshold~$J^{-0.1}$ after division by~$r^2$, gives failure at most~$4\exp(-cJ^{38})$ per pair of directions and test. This sums over~$\exp(CM)$ directions and polynomially many sites, pairs of parameters and tests, and the sum is at most~$r^{-D}$ for large~$M$, since~$r\leq J^{200B}$ and~$J\geq\exp(M^{0.9})$. Integrating~\eqref{e.rows.cancel} gives~\eqref{e.rows.test} on the nets. The difference between the two sides without the error is sesquilinear. Approximating one input at a time bounds its supremum on the two spheres by the net maximum plus~$1/8$ of that supremum. This proves~\eqref{e.rows.test} for all inputs, including those chosen after observing the path.
\end{proof}

\subsection{Identification of the leading term}

From here on we use the joint law. By~\eqref{e.ahom} and stationarity,~$c_*\Id\preceq\ahom\preceq\frac14\Id$. Indeed, the increments of a stationary potential have mean zero, giving the lower bound by Jensen's inequality, and the zero potential gives the upper bound since~$2\sum_i\E c_{0,e_i}\leq1/2$ by~\ref{a.C1} and~\ref{a.C3}. By Proposition~\ref{p.homog},~$\DMJ(E)=2v_*(E)a_J(E)/\rho_J(E)$ is uniformly elliptic and bounded on~$I'$, as is every matrix on the segment between two such matrices.

For opposite signs, multiply the first equation of~\eqref{e.homresp} at~$\zeta=r^2\Delta/v_*(E)$ by~$v_*(E)/\rho_J(E)$. This gives~$\bar{u}=v_*(E)\Psi_f$. We record the dependence of~$\Psi_f$ on the parameters for the interpolations below. By Proposition~\ref{p.decay}, or directly from its Fourier multiplier, for~$\DMJ$ on the indicated segments,
\begin{equation}
\label{e.rows.derivative}
\lVert\Psi_f\rVert_\infty+\lVert\nabla\Psi_f\rVert_\infty+r^{-2}\lVert\partial_\Delta\Psi_f\rVert_\infty+\lVert\partial_{\DMJ}\Psi_f\rVert_\infty\leq CJ^{6\nu_1}\,.
\end{equation}
Indeed, the denominator~$r^2\Delta+\frac12\xi\cdot\DMJ\xi$ has real part at least~$J^{-\nu_1}+c\lvert\xi\rvert^2$. A derivative in~$r^2\Delta$ or in the matrix gives a squared denominator with numerator bounded by~$C(1+\lvert\xi\rvert^2)$. The support and derivative bounds on~$f$ give~$\int_{\R^3}(1+\lvert\xi\rvert^2)\lvert\hat f(\xi)\rvert\,d\xi\leq CJ^{4\nu_1}$ by integration by parts. For equal signs the solution is identically zero.

\begin{lemma}[The coefficient at the start of the last interval]
\label{l.rows.leading}
For the inputs of~\eqref{e.rows.row} with~$U(\psi_i)=1$, on the event of Lemma~\ref{l.rows.test} including the preceding estimates, intersected with that of Proposition~\ref{p.response}, for opposite signs,
\begin{equation}
\label{e.rows.leading}
r^{-2}Y_1f_r=\Bigl\langle\psi_2,\frac{G_{s_b}(z_+)-G_{s_b}(z_-)}{2\ii}\psi_1\Bigr\rangle\Psi_f(x_0/r)+O(J^{-\frac15\nu_2})\,.
\end{equation}
For equal signs,~$\lvert r^{-2}Y_1f_r\rvert\leq CJ^{-\frac15\nu_2}$.
\end{lemma}

\begin{proof}
We first replace the continuation in~\eqref{e.rows.test} by the continuum solution. To evaluate the solution at~$x_0/r$ without losing a power of~$R$, we keep the weight in~\eqref{e.rows.rowbounds}. A resolvent identity then gives the coefficient.

The first term on the right of~\eqref{e.rows.test} is bounded by~$CJ^{\nu_1-2\nu_2}$ by~\eqref{e.rows.rowbounds}. In the second term we first replace~$\bar X_1$ by the actual two-resolvent matrix at time one. By~\eqref{e.rows.restart},
\begin{equation*}
\bigl\lVert r^{-2}(\bar X_1-X_1)f_r\bigr\rVert_{(r)}\leq Ch_b^{-0.1}J^{4\nu_1}\leq CJ^{-c_{\mathcal D}}\,.
\end{equation*}
The second estimate of~\eqref{e.response} applies in the order~\eqref{e.rows.row}, since~$2J^{\nu_1}\leq J^\nu$ for large~$J$. Using~$\bar{u}=v_*\Psi_f$ for opposite signs and the zero comparison for equal signs gives in both cases
\begin{equation}
\label{e.rows.response}
\bigl\lVert r^{-2}\bar X_1f_r-(\Im g_{s_J}(E))(\Psi_f)_r\bigr\rVert_{(r)}\leq CJ^{-c_{\mathcal D}}\,.
\end{equation}
Multiplication by~$\tau_bY_{s_b}S$ gives an error of at most~$Ch_b^{-2}\sqrt{h_b}\,r^{\nf32}J^{-c_{\mathcal D}}=CJ^{\frac32\nu_2-c_{\mathcal D}}$. This proves the assertion for equal signs.

For opposite signs replace~$\Psi_f(x/r)$ in~\eqref{e.rows.response} by~$\Psi_f(x_0/r)$ after pairing. Since~$\Im g_{s_J,x}(E)\leq u^E_x$ and~$S$ has range one, the error is bounded by
\begin{equation*}
C\frac{\tau_b}{r}\lVert\nabla\Psi_f\rVert_\infty\sum_x\lvert Y_{s_b}(x)\rvert(1+\lvert x-x_0\rvert_\infty)(Su^E)_x\leq CJ^{6\nu_1-\nu_2}\,,
\end{equation*}
by~\eqref{e.rows.rowbounds} at order one, since~$Su^E\leq w$.

It remains to identify~$\tau_bY_{s_b}S\Im g_{s_J}(E)$. Let
\begin{equation*}
v_b\coloneqq\frac{g_{s_b}(z_+)-g_{s_b}(z_-)}{2\ii}\,.
\end{equation*}
By~\eqref{e.rows.initial},~$\lVert v_b-\Im g_{s_J}(E)\rVert_\infty\leq CJ^{-\nf14}$. Since~$\tau_b\lVert Y_{s_b}\rVert_1\leq C$, this replacement after multiplication by the solution contributes at most~$CJ^{-\nf14+6\nu_1}$. Subtracting the inverses in~\eqref{e.shifted} and using the resolvent identity in either order gives
\begin{equation*}
\frac{G_{s_b}(z_+)-G_{s_b}(z_-)}{2\ii}=G_{s_b}(z_2)\diag(\Delta\one+\tau_bSv_b)G_{s_b}(z_1)\,.
\end{equation*}
Pairing with the two inputs gives
\begin{equation*}
\tau_bY_{s_b}Sv_b=\Bigl\langle\psi_2,\frac{G_{s_b}(z_+)-G_{s_b}(z_-)}{2\ii}\psi_1\Bigr\rangle-\Delta Y_{s_b}\one\,.
\end{equation*}
Since~$\lvert\Delta\rvert\leq2J^{\nu_1}r^{-2}$, the last term times the solution is bounded by~$CJ^{7\nu_1-2\nu_2}$. All errors are at most~$CJ^{-\frac15\nu_2}$ by the choices of~$\nu_1,\nu_2$.
\end{proof}

\subsection{Two sites on the lattice}

The exponents of Sections~\ref{s.M13}--\ref{s.M16} are fixed once. Fix~$\sigma>0$ such that Proposition~\ref{p.limit} holds with power~$201\sigma$ and
\begin{equation}
\label{e.M17.powers}
12\sigma<\nu_1\,,\qquad 2000\sigma<\tfrac14\,,\qquad \min\Bigl\{\frac{\nu_1}4-\frac\sigma2\,,\,\frac{\nu_2}{10}-\sigma\Bigr\}\geq201\sigma\,,
\end{equation}
and then~$\beta$ with~$0<\beta<\nf1{10}$ and~$8000B\beta\leq\sigma$. In particular~$r^{2\beta}\leq J^{\sigma/20}$.

Fix~$l\in\N_0$ and let~$j_0$ be the least integer~$j_0\geq1$ with~$B^{-j_0}(1+3(l+2)^3)<\beta/10^5$. For~$r\geq C$ the level~$j$ of~$r$ in Definition~\ref{d.level} satisfies~$j>j_0$, since~$J_j\geq r^{1/(200B)}$. Let~$L\coloneqq J_{j-j_0}=J^{B^{-j_0}}$. Then~$r<J^{200B}=L^{200B^{j_0+1}}$, and since~$\nu_0<1$,~$\beta<\sigma$ and~$\sigma<\nu_2/2000$,
\begin{equation}
\label{e.lag.powers}
L^{\nu_0}\leq J^{\sigma/10^5}\,,\qquad L^{\nu_0}\leq J^{\nu_2/20}\,,\qquad K\coloneqq L^{\nf1{50}}\ \text{ satisfies }\ K^{3(l+2)^3}\leq J^{\beta/(5\cdot10^6)}\leq r^{\beta/10^9}\,.
\end{equation}
We use Proposition~\ref{p.boundary} at the length~$L$ with~$D=D_1\coloneqq1200B^{j_0+1}$, fixed with~$j_0$ before~$D_0$, for the at most~$Cr^3$ sources~$\lvert x\rvert\leq(\Csupp+1)r$. It fails with probability at most~$Cr^3L^{-D_1}\leq Cr^{-3}$. On its event, for~$E\in I$ and these~$x,y$,
\begin{equation}
\label{e.lag}
\tfrac14L^{-\nu_0}\Id\preceq[\Im G^\infty]_{xx}(E+\ii0)\preceq3L^{\nu_0}\Id\,,\qquad\bigl\lVert[\Im G^\infty]_{xy}(E+\ii0)\bigr\rVert\leq3L^{\nu_0}\,.
\end{equation}
The first estimate is~\eqref{e.M10.far} at the length~$L$. The second follows by positivity on the two sites.

\begin{proof}[Proof of Proposition~\ref{p.rowslattice}]
We apply Lemma~\ref{l.rows.leading} at the sites~$x_0=x$ and~$y$. We first transfer the observation and the coefficient to the lattice at fixed reference energies. In extending to all energies we must control the coefficient in the two initial norms, since the error in the diffusion matrix may decay more slowly than the regularization in~\eqref{e.rowsetup}.

\smallskip

\emph{Step 1.} Take a mesh of~$I$ of spacing at most~$r^{-10}$ with~$O(r^{10})$ points. At each mesh energy take meshes of spacing at most~$r^{-20}$ in~$E_1,E_2,\eta$ for the pairs with twice the real-part range of~\eqref{e.rows.range}, using points in the indicated sets, of polynomial cardinality in~$r$. Take all the events above on these lists, including those of Lemma~\ref{l.rows.test} and Proposition~\ref{p.response}, with confidence increased for the energy mesh. We also take the event of Proposition~\ref{p.cut} and the event of Proposition~\ref{p.boundary} with starting length~$J$ for each of the~$O(r^3)$ sources. In the latter proposition choose the exponent~$1200B$, since~$r\leq J^{200B}$. The boundary estimate is on the infinite sample and holds in the common coupling. The total failure is at most~$Cr^{-3}$ by the choices of confidence before~$M_0$.

Each of the two sites has distance at least~$n/3$ from the complement of the cube. Applying~\eqref{e.cut} to the full column at~$y$ and the full adjoint column at~$x$, extended by zero, changes the product tested against~$f_r$ by less than every fixed inverse power of~$r$ on the two unit spheres for large~$r$. Indeed,~$n\eta\geq r^2J^{-\nu_1}$,~$b_n\leq C_D(1+\sqrt{\log n})$ in that estimate, and the norm of the other resolvent is at most~$\eta^{-1}$. This proves the required transfer also for equal signs.

\smallskip

\emph{Step 2.} For opposite signs, to move the coefficient in~\eqref{e.rows.leading} we keep the spectral parameters fixed up to time one. The changes allowed by Proposition~\ref{p.paramchange} at~$s_b$ are of order~$\tau_b^5$, much smaller than~$\eta$. By Proposition~\ref{p.longprofile}, the change of each block from~$s_b$ to time one is at most~$J^{-\nf14}$. Transfer the resulting blocks by~\eqref{e.cut}, using the adjoint of the reversed block for the lower parameter. Since~$\eta\leq J^{-12}$,~\eqref{e.boundary} compares each upper resolvent on the lattice with that at imaginary part~$J^{-12}$, with block error at most~$CJ^{-\nf14}$. At this imaginary part the change of the real part to the mesh energy~$E$ is bounded by~$2J^{24+\nu_1}r^{-2}$ in operator norm. A second use of~\eqref{e.boundary} gives
\begin{equation*}
\Bigl\lVert\Bigl[\frac{G_{s_b}(z_+)-G_{s_b}(z_-)}{2\ii}\Bigr]_{xy}-[\Im G^\infty]_{xy}(E+\ii0)\Bigr\rVert\leq CJ^{-\nf14}\,.
\end{equation*}
After pairing and multiplication by~$\Psi_f(x/r)$ the error is at most~$CJ^{-\nf14+10^{-10}+6\nu_1}$ on the unit spheres.

At a mesh energy we also have
\begin{equation}
\label{e.rows.offdiagonal}
\bigl\lvert\langle\psi_2,[\Im G^\infty]_{xy}(E+\ii0)\psi_1\rangle\bigr\rvert\leq C\sqrt{U(\psi_1)U(\psi_2)}\,.
\end{equation}
Indeed, for each diagonal block compare~$G_{s_J}(E)$ to~$G_1(E+\ii r^{-2})$ by~\eqref{e.rows.initial}, then use~\eqref{e.cut} and~\eqref{e.boundary}. The block error~$CJ^{-\nf14}$ is absorbed by the second term of~$U$. The compression of~$\Im G^\infty(E+\ii0)$ to the two sites is nonnegative, by passage to the limit from positive imaginary parts. Cauchy--Schwarz for this form proves~\eqref{e.rows.offdiagonal}. At each mesh energy we can therefore interpolate in the absolute spectral parameters. The bounds~$r^3$ for the resolvent and~$r^6$ for its first derivatives hold when~$\lvert\Im z\rvert=\eta\geq r^{-3}$. By~\eqref{e.rows.derivative},~\eqref{e.rows.offdiagonal}, the product rule and~$\lVert\psi_1\rVert\lVert\psi_2\rVert\leq J^{10^{-10}}$ on the two unit spheres, both terms in the estimate of Proposition~\ref{p.rowslattice} have Lipschitz constants at most~$Cr^{10}$ there. The mesh of Step~1 thus suffices, and the form~$U$ is independent of these variables.

\smallskip

\emph{Step 3.} Let~$E\in I$ and take a mesh energy~$E'$ at distance at most~$r^{-10}$. Keep~$z_1,z_2$ fixed. The pair belongs to the enlarged range at~$E'$ and the observed product does not change. By Lemma~\ref{l.rows.initial} at~$s_J$ the positive branch exists at~$E$, and the one-site forms in~\eqref{e.rowsetup} at~$E$ and~$E'$ differ by a relative error at most~$J^{-7+10^{-10}}$. The boundary blocks differ in norm by at most~$CJ^{-\nf14}+J^{24}r^{-10}$ by~\eqref{e.boundary} and the resolvent identity at imaginary part~$J^{-12}$. Proposition~\ref{p.limit} at the two energies and the increment bound there give
\begin{equation*}
\lVert\DMJ(E)-\DMJ(E')\rVert\leq C(J^{-c_{\mathcal D}}+J^{800}r^{-10})\leq CJ^{-c_{\mathcal D}}\,.
\end{equation*}
Use the block at~$E'$ for the change in solution and the solution at~$E$ for the change in block. By~\eqref{e.rows.offdiagonal} and~\eqref{e.rows.derivative} along the matrix segment, the two errors divided by~$\sqrt{U(\psi_1)U(\psi_2)}$ are bounded, respectively, by
\begin{equation*}
CJ^{-c_{\mathcal D}+6\nu_1}\,,\qquad CJ^{10^{-10}+6\nu_1}(J^{-\nf14}+J^{24}r^{-10})\,.
\end{equation*}
Both bounds are at most~$CJ^{-\frac15\nu_2}$. This proves the estimate of Proposition~\ref{p.rowslattice} with the right side~$CJ^{-\frac15\nu_2}\sqrt{U(\psi_1)U(\psi_2)}$, the same power as on the cube.

Let~$j_0$ be the lag for~$l=0$ and add the event of~\eqref{e.lag}. For a vector~$\psi$ at a site~$x$ with~$\lvert x\rvert\leq\Csupp r$, the comparison of the diagonal block in the proof of~\eqref{e.rows.offdiagonal} and~\eqref{e.lag} give~$U(\psi)\leq CL^{\nu_0}\lVert\psi\rVert^2$ at the mesh energies, and by Step~3 at every~$E\in I$. By~\eqref{e.lag.powers} the right side is therefore at most~$CJ^{-\nu_2/5}L^{\nu_0}\lVert\psi_1\rVert\lVert\psi_2\rVert\leq J^{-\nu_2/10}\lVert\psi_1\rVert\lVert\psi_2\rVert$ for~$r\geq C$. The total failure probability is at most~$Cr^{-3}$.
\end{proof}

For the solution evaluated at~$y/r$ in Proposition~\ref{p.rowslattice}, include the conjugate tests in the prescribed list, take adjoints and use the reversed conjugate pair~$(\bar z_2,\bar z_1)$. For opposite signs this conjugates~$\Delta$, and the diffusion matrix is real.
\section{Shells and retained mass}
\label{s.M14}

For a local preparation~$\psi$ of radius~$l$ about~$x_0$, we estimate the mass retained by the filter of~\eqref{e.filtered},
\begin{equation*}
Z_H=\int_\R\chi^2\Bigl(\frac{\lambda-E}{\delta}\Bigr)\,\mu_\psi(d\lambda)\,.
\end{equation*}
The density of~$\mu_\psi$ can vanish at~$E$ even when the density at each site is strictly positive. For example, applying~$(H-E)^l$ to a nonzero vector at~$x_0$ gives a vector supported in the ball of radius~$l$ and multiplies its spectral measure by~$(\lambda-E)^{2l}$. For sufficiently large~$M$, almost surely the retained mass of the normalized vector is of order~$\delta^{2l+1}$ as~$\delta$ tends to zero, by~Lemma~\ref{l.M10.density} and Proposition~\ref{p.positivity} on a bulk interval containing~$E$ in its interior. We will obtain a lower bound with this power of~$\delta$ for all the preparations at once. The difficulty is to find directions on which we can bound the spectral density from below. We obtain these directions by solving an equation on the ball and retaining the values on its outer shell.

\smallskip

Fix a bulk interval~$I$, a nonzero real~$\chi\in C^\infty_c((-1,1))$,~$l\in\N_0$ and~$\Csupp>0$. We work conditionally on a field~$\mathbf c$ satisfying~\ref{a.C3}, with the Gaussian law of~\ref{a.H}. All probability estimates are uniform in this field and hence hold under~\ref{a.C1}--\ref{a.C3} and~\ref{a.H}. The constants~$c,C$ may change from line to line and may depend on~$c_*$, the fixed bulk intervals and the fixed data above. In the mass estimates~$c_\chi,C_\chi$ depend only on~$\chi,l$, and~$C_l$ in exponents depends only on~$l$.

\subsection{The shell identity}
\begin{definition}[Shells about a center]
\label{d.shells}
Let~$H$ be a self-adjoint operator on~$\Hil$, essentially self-adjoint on the finitely supported vectors, with~$H_{xy}=0$ for~$\lvert x-y\rvert_1>1$. Let~$x_0\in\Z^3$ and~$l\in\N_0$. Let~$\mathcal S_k\coloneqq\{x:\lvert x-x_0\rvert_1=k\}$, let~$\ball\coloneqq\mathcal S_0\cup\cdots\cup\mathcal S_l$,~$\partial\ball\coloneqq\mathcal S_l$,~$\partial^+\ball\coloneqq\mathcal S_{l+1}$ and~$\ball^+\coloneqq\ball\cup\partial^+\ball$. For~$\lambda\in\R$ and~$u$ on~$\partial\ball$ let
\begin{equation*}
A(\lambda)\coloneqq H_{\ball\ball}-\lambda-\ii P_{\partial\ball}\,,\qquad \mathcal Ru\coloneqq\bigl(\ii u,H_{\partial^+\ball\,\partial\ball}u\bigr)\,,
\end{equation*}
the two components of~$\mathcal Ru$ being on~$\partial\ball$ and~$\partial^+\ball$. For~$E\in\R$ with~$A(E)$ invertible,~$\delta>0$ and~$\psi$ on~$\ball$, the \emph{shell coefficients} and the \emph{shell polynomial} are
\begin{equation*}
w_k\coloneqq-\delta^k\mathcal RP_{\partial\ball}A(E)^{-(k+1)}\psi\quad(0\leq k\leq l)\,,\qquad w_{l+1}\coloneqq\delta^{l+1}A(E)^{-(l+1)}\psi\,,\qquad p(\theta)\coloneqq\sum_{k=0}^{l+1}\theta^kw_k\,.
\end{equation*}
\end{definition}

For a set of sites the corresponding block includes all its orbitals. We extend vectors by zero. We use~$P_{\partial\ball}$ as an orthogonal projection in~$A(\lambda)$ and as a restriction when followed by~$\mathcal R$. For every vector~$v$ on~$\ball$, the range of the hopping gives
\begin{equation}
\label{e.M14.split}
(H-\lambda)v=A(\lambda)v+\mathcal RP_{\partial\ball}v\,.
\end{equation}
The imaginary term in~$A(\lambda)$ will allow us to estimate its inverse without separating~$\lambda$ from the spectrum of~$H_{\ball\ball}$.

\begin{definition}[Shell bounds]
\label{d.shellbounds}
In the setting of Definition~\ref{d.shells} let~$K\geq1$ and let~$\mathcal J\subset\R$ be a closed interval. The operator~$H$ satisfies the \emph{shell bounds with constant~$K$ on~$\mathcal J$} if:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.5em]
\item $\lVert H_{\ball^+\ball^+}\rVert\leq K$; $\lVert H_{\mathcal S_{k+1}\mathcal S_k}u\rVert\geq K^{-1}\lVert u\rVert$ for~$u$ on~$\mathcal S_k$ and~$0\leq k<l$; and~$\lVert A(\lambda)^{-1}\rVert\leq K$ for~$\lambda\in\mathcal J$;

\item there is a measurable map~$Y$ from~$\mathcal J$ to the positive semidefinite operators on~$\ell^2(\ball^+;\C^M)$, with~$\lVert Y(\lambda)\rVert\leq K$, such that for all~$v,v'$ on~$\ball^+$ the restriction to~$\mathcal J$ of the measure~$\langle v,\one_{(\cdot)}(H)v'\rangle$ is~$\pi^{-1}\langle v,Y(\lambda)v'\rangle\,d\lambda$;
\item $\mathcal R^*Y(\lambda)\mathcal R\succeq K^{-1}\Id$ on~$\ell^2(\partial\ball;\C^M)$ for~$\lambda\in\mathcal J$.
\end{enumerate}
\end{definition}
In integrals we extend~$Y$ by zero outside~$\mathcal J$.

\begin{proposition}[Shell identity and retained mass]
\label{p.shells}
In the setting of Definition~\ref{d.shells} let~$E\in\R$,~$0<\delta\leq1$ and~$K\geq1$, and assume that~$H$ satisfies the shell bounds with constant~$K$ on a closed interval~$\mathcal J\subset[-3,3]$ containing~$[E-\delta,E+\delta]$. Let~$\psi$ be a unit vector on~$\ball$, with shell coefficients~$w_k$ and shell polynomial~$p$ at~$E,\delta$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.5em]
\item $\psi=\sum_{k=0}^{l+1}((H-E)/\delta)^kw_k$. For bounded Borel functions~$f,g$ on~$\R$ with~$E+\delta\supp f\subset\mathcal J$,
\begin{equation*}
\Bigl\langle f\Bigl(\frac{H-E}\delta\Bigr)\psi,g(H)f\Bigl(\frac{H-E}\delta\Bigr)\psi\Bigr\rangle=\frac\delta\pi\int_\R\lvert f(\theta)\rvert^2g(E+\delta\theta)\bigl\langle p(\theta),Y(E+\delta\theta)p(\theta)\bigr\rangle\,d\theta\,.
\end{equation*}
\item For every real~$\chi\in C_c((-1,1))$, not identically zero, the mass~$Z_H\coloneqq\lVert\chi((H-E)/\delta)\psi\rVert^2$ satisfies
\begin{equation*}
Z_H\geq cK^{-3(l+2)^3}\max\Bigl\{\delta^{2l+1},\,\delta\sum_{k=0}^{l+1}\lVert w_k\rVert^2\Bigr\}\,,
\end{equation*}
where~$c>0$ depends only on~$\chi$ and~$l$.
\end{enumerate}
\end{proposition}
\begin{proof}
Write~$A=A(E)$,~$P\coloneqq P_{\partial\ball}$ and~$u_k\coloneqq\delta^kPA^{-(k+1)}\psi$ for~$0\leq k\leq l$, so that~$w_k=-\mathcal Ru_k$.

\smallskip

\emph{Step 1.} Apply~\eqref{e.M14.split} at~$\lambda=E$ to the successive inverse powers of~$A$ acting on~$\psi$. Multiplying by the powers of~$\lambda-E$ and summing gives, for every~$\lambda\in\R$,
\begin{equation*}
(H-\lambda)\sum_{k=0}^l(\lambda-E)^kA^{-(k+1)}\psi=\psi-p\Bigl(\frac{\lambda-E}{\delta}\Bigr)\,.
\end{equation*}
Apply each power of~$H-E$ to the corresponding coefficient in this polynomial identity in~$\lambda-E$. The left side vanishes. All the coefficients have finite support and belong to the domain of every power of~$H$, by the range of the hopping. This gives the identity in~(a).

Let~$f,g$ be bounded Borel functions with~$E+\delta\supp f\subset\mathcal J$, and let~$f_k(\theta)\coloneqq\theta^kf(\theta)$, bounded since~$\mathcal J$ is bounded. Then~$f((H-E)/\delta)\psi=\sum_kf_k((H-E)/\delta)w_k$, and~$\langle f_k(H_\delta)w_k,g(H)f_{k'}(H_\delta)w_{k'}\rangle$, with~$H_\delta\coloneqq(H-E)/\delta$, is the integral of~$\overline{f_k}f_{k'}((\lambda-E)/\delta)g(\lambda)$ against~$\langle w_k,\one_{d\lambda}(H)w_{k'}\rangle$. The integrand vanishes off~$\mathcal J$, the vectors~$w_k$ lie on~$\ball^+$, and the shell bounds~(ii) give the density~$\pi^{-1}\langle w_k,Y(\lambda)w_{k'}\rangle$. Summing over~$k,k'$ and substituting~$\lambda=E+\delta\theta$ gives~(a), since~$\theta$ is real.

\smallskip

\emph{Step 2.} Let~$v=A^{-(l+1)}\psi$ and let~$v_i$ be its restriction to~$\mathcal S_i$. The restriction of~$A^kv$ to~$\partial\ball$ receives no contribution from shells of radius less than~$l-k$. The contribution from~$\mathcal S_{l-k}$ is exactly
\begin{equation*}
H_{\mathcal S_l\mathcal S_{l-1}}\cdots H_{\mathcal S_{l-k+1}\mathcal S_{l-k}}v_{l-k}\,,
\end{equation*}
with the empty product for~$k=0$. Indeed, to arrive at the outer shell in~$k$ steps, every step must be outward. By~(i) each factor has least singular value at least~$K^{-1}$, and~$\lVert A\rVert\le K+4\le5K$ since~$\lvert E\rvert\le3$. Bounding the other contributions by~$\lVert A\rVert^k$ times the sum of the norms already estimated gives, for~$0\le k\le l$,
\begin{equation*}
\lVert v_{l-k}\rVert\le K^k\lVert PA^kv\rVert+5^kK^{2k}\sum_{i=0}^{k-1}\lVert v_{l-i}\rVert\,.
\end{equation*}
Induction bounds the left side by~$C_lK^{k(k+1)}\max_{0\le i\le l}\lVert PA^iv\rVert$. Since~$1=\lVert A^{l+1}v\rVert\le(5K)^{l+1}\lVert v\rVert$, we obtain
\begin{equation*}
\max_{0\le k\le l}\lVert PA^{-(k+1)}\psi\rVert\ge c_lK^{-(l+1)^2}\,.
\end{equation*}
Hence~$\sum_{k=0}^l\lVert u_k\rVert^2\geq c_l^2\delta^{2l}K^{-2(l+1)^2}$, since~$\delta\leq1$. Also~$\lVert u_k\rVert\leq\delta^kK^{k+1}$,~$\lVert\mathcal R\rVert\leq1+K$ and~$\lVert w_{l+1}\rVert\leq\delta^{l+1}K^{l+1}$.

\smallskip

\emph{Step 3.} Let~$g_\chi>0$ be the least eigenvalue of the Gram matrix~$(\int\theta^{i+j}\chi(\theta)^2\,d\theta)_{0\leq i,j\leq l}$, positive definite since~$\chi$ is continuous and not identically zero. Write~$p=q+\theta^{l+1}w_{l+1}$ with~$q(\theta)\coloneqq-\mathcal R\sum_{k\leq l}\theta^ku_k$. By~(a) with~$f=\chi$,~$g\equiv1$, and the triangle inequality in~$L^2(\chi^2d\theta)$ for~$Y^{1/2}p$,
\begin{multline*}
\sqrt{\pi Z_H/\delta}\geq\Bigl(\int\chi^2\langle q,Yq\rangle\,d\theta\Bigr)^{1/2}-\Bigl(\int\chi^2\theta^{2l+2}\langle w_{l+1},Yw_{l+1}\rangle\,d\theta\Bigr)^{1/2}\\
\geq\Bigl(\frac{g_\chi}K\sum_{k\leq l}\lVert u_k\rVert^2\Bigr)^{1/2}-\sqrt K\lVert\chi\rVert_2\lVert w_{l+1}\rVert\,,
\end{multline*}
where~$Y=Y(E+\delta\theta)$, and we used~(iii) pointwise in~$\theta$,~$\lvert\theta\rvert<1$ on~$\supp\chi$ and~$\lVert Y\rVert\leq K$. By Step~2 the ratio of the subtracted term to the first is at most~$C_\chi\delta K^{l+2+(l+1)^2}$ with~$C_\chi\coloneqq\lVert\chi\rVert_2g_\chi^{-1/2}c_l^{-1}$. Let~$\delta_1(\chi)\coloneqq(2C_\chi+2c_l^{-1})^{-1}K^{-(l+2+(l+1)^2)}$. For~$\delta\leq\delta_1(\chi)$ the ratio is at most~$\frac12$, and~$\lVert w_{l+1}\rVert^2\leq\sum_{k\leq l}\lVert u_k\rVert^2$. Since~$\sum_{k\leq l+1}\lVert w_k\rVert^2\leq((1+K)^2+1)\sum_{k\leq l}\lVert u_k\rVert^2\leq5K^2\sum_{k\leq l}\lVert u_k\rVert^2$,
\begin{equation*}
Z_H\geq\frac{g_\chi\delta}{4\pi K}\sum_{k\leq l}\lVert u_k\rVert^2\geq\frac{g_\chi}{20\pi K^3}\,\delta\sum_{k=0}^{l+1}\lVert w_k\rVert^2\,,\qquad Z_H\geq\frac{g_\chi c_l^2}{4\pi}K^{-1-2(l+1)^2}\delta^{2l+1}\,.
\end{equation*}

\smallskip

\emph{Step 4.} Let~$\delta_1(\chi)<\delta\leq1$. Choose~$\theta_0\in(-1,1)$ and~$0<c'<1$, depending only on~$\chi$, with~$\lvert\chi\rvert\geq c'$ on~$[\theta_0-c',\theta_0+c']\subset(-1,1)$, and fix~$g_0\in C_c((-1,1))$ with~$0\leq g_0\leq1$, not identically zero. Let~$E'\coloneqq E+\delta\theta_0$ and~$\delta''\coloneqq c'\min\{\delta_1(\chi),\delta_1(g_0)\}$. Then~$\delta''<c'\delta$, so~$E'+\delta''[-1,1]\subset(E-\delta,E+\delta)\subset\mathcal J$ and
\begin{equation*}
g_0\Bigl(\frac{\lambda-E'}{\delta''}\Bigr)^2\leq\one_{\{\lvert\lambda-E'\rvert\leq c'\delta\}}\leq(c')^{-2}\chi\Bigl(\frac{\lambda-E}\delta\Bigr)^2\,,\qquad Z_H\geq(c')^2\Bigl\lVert g_0\Bigl(\frac{H-E'}{\delta''}\Bigr)\psi\Bigr\rVert^2\,.
\end{equation*}
The hypotheses of the proposition hold at~$(E',\delta'')$ with the same~$\mathcal J$ and~$K$, since~$E'\in\mathcal J$ and~$[E'-\delta'',E'+\delta'']\subset\mathcal J$. Step~3 at~$(E',\delta'',g_0)$ gives~$Z_H\geq cK^{-1-2(l+1)^2}(\delta'')^{2l+1}\geq cK^{-C_l'}$ with~$C_l'\coloneqq1+2(l+1)^2+(2l+1)(l+2+(l+1)^2)$. By Step~2,~$\sum_{k\leq l+1}\lVert w_k\rVert^2\leq4(l+2)K^{2l+4}$, and~$\delta\leq1$. This gives both lower bounds in~(b) with the power~$C_l'+2l+4=2l^3+9l^2+15l+10\leq3(l+2)^3$, which also dominates the powers~$3$ and~$1+2(l+1)^2$ of Step~3.
\end{proof}

We work at one length~$J=J_j$ with~$j\geq1$ and one center~$x_0\in\Z^3$. Let~$\Lambda$ be the coupled cube of side~$n\coloneqq\lceil J^{800}\rceil$ centered within one site of~$x_0$, so that~$J^{90}\leq n\leq J^{B^3}$. Fix~$\nu_4\coloneqq1/100$ and then~$\nu_5>0$ with~$C^{\rm el}_l\nu_5+3\nu_0<\nu_4$, where~$C^{\rm el}_l$ is the constant of Lemma~\ref{l.M14.elimination}. The auxiliary exponents in the exterior and hopping estimates below are fixed after~$\nu_5$ and before the confidence exponent. Fix bulk intervals~$I'\subset\operatorname{int}I''$ and a deterministic energy mesh~$\mathcal E$ of~$I'$ of spacing at most~$J^{-2000}$ and size~$O(J^{2000})$. We use the induction on~$I''$. All meshes and lists are prescribed before sampling.

\begin{proposition}[Shell bounds at one length]
\label{p.shellbounds}
Assume~\ref{a.C3} for a deterministic field and~\ref{a.H}. Fix~$l\in\N_0$ and bulk intervals~$I'\subset\operatorname{int}I''$. For every~$D>0$ there is~$M_0$ such that for every~$M\geq M_0$, every length~$L=J_i$ with~$i\geq1$ and every~$x_0\in\Z^3$, outside an event of probability at most~$CL^{-D}$, the operator~$H$ satisfies the shell bounds of radius~$l$ about~$x_0$ with constant~$K=L^{1/50}$ on~$I'$, with~$Y(\lambda)=[\Im G]_{\ball^+\ball^+}(\lambda+\ii0)$. Here~$M_0$ and~$C$ depend only on~$D$,~$l$,~$I'$,~$I''$ and~$c_*$.
\end{proposition}

\begin{corollary}[Retained mass at all widths]
\label{c.mass}
Fix a bulk interval~$I$, a real~$\chi\in C_c((-1,1))$ not identically zero,~$l\in\N_0$,~$\Csupp>0$ and~$0<\delta_{\max}\leq1$ with~$I+[-\delta_{\max},\delta_{\max}]\subset(-2,2)$. With high probability, simultaneously for~$\lvert x_0\rvert\leq\Csupp r$, the operator~$H$ satisfies the shell bounds of radius~$l$ about~$x_0$ on~$I+[-\delta_{\max},\delta_{\max}]$, with~$Y(\lambda)=[\Im G]_{\ball^+\ball^+}(\lambda+\ii0)$ and a constant~$K$ with~$K^{3(l+2)^3}\leq r^{\beta/10^7}$. In particular, for~$E\in I$,~$0<\delta\leq\delta_{\max}$ and unit vectors~$\psi$ on the ball of radius~$l$ about~$x_0$,
\begin{equation*}
r^{\beta/10^6}\,\Bigl\lVert\chi\Bigl(\frac{H-E}\delta\Bigr)\psi\Bigr\rVert^2\geq\max\Bigl\{\delta^{2l+1},\,\delta\sum_{k=0}^{l+1}\lVert w_k\rVert^2\Bigr\}\,.
\end{equation*}
\end{corollary}

\subsection{The resolvent outside the ball}
The lower bound on the shell coefficients requires a lower bound on the imaginary part of a resolvent after deleting~$\ball$. We first obtain many directions with a lower bound on each subset of~$\partial^+\ball$. We can afford to lose a fraction of the~$M$ directions at one site, since every nonempty subset of~$\partial\ball$ has strictly more neighbors on~$\partial^+\ball$ than it has sites.

\smallskip

For each~$x_0$ let~$\Lambda'$ be the coupled subcube of side~$\lceil J^{80}\rceil$ centered within one site of~$x_0$. With the scalar shift of Proposition~\ref{p.levelcount}, let
\begin{equation*}
z_*\coloneqq E+\ii J^{-10}+J^{-2}\msc(E+\ii J^{-10})\,,\qquad G^0\coloneqq(H^{\Lambda'}_{s_J}-z_*)^{-1}\,.
\end{equation*}
Let~$G^{\rm e}$ be the inverse obtained by deleting the rows and columns of~$\ball$ before inversion, keeping the remaining diagonal blocks. Write~$G^{\rm e}_{\partial^+\ball\,\partial^+\ball}$ for its compression to the next shell. In particular~$G^{\rm e}$ is independent of the hopping from~$\partial\ball$ to~$\partial^+\ball$, conditionally on~$\mathbf c$.

\smallskip

For a fixed set~$\Omega$ of remaining sites let~$q=M\lvert\Omega\rvert$,~$Y=G^{\rm e}_{\Omega\Omega}$ and~$\mathcal K=Y^{-1}$. The Schur complement expresses~$\mathcal K$ as~$(H^{\Lambda'}_{s_J})_{\Omega\Omega}$ plus a matrix determined by the exterior of~$\Omega$ and the bonds crossing its boundary. We call these latter data the exterior data of~$\Omega$. An entry is allowed if its row and column belong to the same site or to neighboring sites. Section~\ref{s.M5} works on any graph of bounded degree, so~\eqref{e.M5.moments} and Lemma~\ref{l.M5.polynomial} apply to~$H^{\Lambda'}_{s_J}$ with~$\ball$ deleted and~$z=z_*$, with~$k_\Omega=q$ and~$\mathscr F_\Omega$ generated by the exterior data.

We use the following probability convention for the rest of the argument. For every~$D'>0$ and every fixed~$M\geq M_0(D')$, each estimate fails with probability at most~$CJ^{-D'}$ for each prescribed energy of~$\mathcal E$ and each test of a prescribed list of size polynomial in~$J$, with~$C$ depending on~$D'$ and the degree. The bounds are uniform in~$j$.

\begin{lemma}[Exterior count]
\label{l.M14.exterior}
For every sufficiently small~$\nu_{\rm e}>0$, with the probability just specified, for every nonempty~$\mathcal A\subset\partial^+\ball$,
\begin{equation}
\label{e.M14.exterior}
\#\bigl\{i:\lambda_i((\Im G^{\rm e})_{\mathcal A\mathcal A})\ge J^{-\nu_{\rm e}}\bigr\}\ge\bigl(\lvert\mathcal A\rvert-\tfrac18\bigr)M\,,\qquad \bigl\lVert G^{\rm e}_{\partial^+\ball\,\partial^+\ball}\bigr\rVert\le J^{3\nu_{\rm e}}\,.
\end{equation}
\end{lemma}
\begin{proof}
Proposition~\ref{p.levelcount} gives a count on a set whose position may depend on the matrix. We use minors to pass to each prescribed~$\mathcal A$ and finally estimate the norm by removing one or two directions.

\smallskip

\emph{Step 1.} Choose an integer~$k_{\rm out}$ and the parameters~$k_*,\nu_*$ of Proposition~\ref{p.levelcount} with
\begin{equation*}
k_{\rm out}>(\lvert\ball\rvert+\lvert\partial^+\ball\rvert)^3+2\lvert\partial^+\ball\rvert+10\,,\qquad k_*=k_{\rm out}+2\lvert\ball\rvert+3\,,\qquad (3\lvert\partial^+\ball\rvert+5)\nu_*<\nu_{\rm e}/8\,.
\end{equation*}
For~$j\ge1$ this proposition gives at least~$k_*M$ eigenvalues of the compression of~$\Im G^0$ above or equal to~$J^{-\nu_*}$ on at most~$N_*$ sites within maximum distance~$\lfloor c_{\rm rad}\log J/\log(eM)\rfloor$ of~$x_0$. We use the proposition with its own~$D'$ as above,~$C_{\rm cnt}>10(1+D')$ and~$3c_{\rm box}C_{\rm cnt}<c_{\rm rad}$. The bound on~$N_*$ there is independent of~$c_{\rm rad}$. This choice of~$k_*$ leaves Theorem~\ref{t.induction} unchanged.

\smallskip

\emph{Step 2.} Join the sites of Step~1 to a fixed central cube about~$x_0$ by coordinate paths, following the axes in a fixed order. Thicken each path by taking a cube of fixed side at each vertex. Take all cubes large enough that each overlap of consecutive cubes contains a cube of side greater than~$2(\lvert\ball\rvert+\lvert\partial^+\ball\rvert+l+2)$. Enlarge the central cube to contain the shell~$\partial^+\ball$ and at least~$k_{\rm out}$ sites outside~$\ball$. Delete~$\ball$ from the union and call the remaining set~$\Omega$. There are at most polynomially many possible sets in~$1+\log J$, since the number of sites in Step~1 is bounded. For each of them
\begin{equation*}
q=M\lvert\Omega\rvert\le C(l,N_*)M\bigl(1+c_{\rm rad}\log J/\log(eM)\bigr)\,.
\end{equation*}
In particular we can make~$Cq$ in~\eqref{e.M5.polynomial} and~\eqref{e.M5.moments} smaller than~$\nu_*M\log J/32$ for~$M$ large, since~$\log J\ge M^{0.9}$. By~\eqref{e.M5.moments} and Markov's inequality, except on a set of probability at most~$\exp(-c\nu_*M\log J)$, the products of singular values above one for~$Y$ and~$\mathcal K$ are at most~$J^{\nu_*M}$ on every candidate set.

\smallskip

Let~$P_{\ball}$ project onto the ball. On the subspace giving the count, impose~$P_{\ball}v=P_{\ball}G^0v=0$. This loses at most~$2M\lvert\ball\rvert$ dimensions. The output then solves the equation on the remaining graph, so~$\Im Y$ for the resulting~$\Omega$ has at least~$(k_{\rm out}+3)M$ eigenvalues at least~$J^{-\nu_*}$. Intersect this subspace with the right singular subspace of~$Y$ for singular values at most~$J^{\nu_*}$. At most~$M$ dimensions are lost by the product bound. Let~$\Phi\coloneqq-\Im\mathcal K$. Since~$\Im Y=Y^*\Phi Y$, on the image of the intersection by~$Y$ we have
\begin{equation*}
\langle Yv,\Phi Yv\rangle\ge J^{-\nu_*}\lVert v\rVert^2\ge J^{-3\nu_*}\lVert Yv\rVert^2\,.
\end{equation*}
Thus at least~$k_{\rm out}M$ eigenvalues of~$\Phi$ are at least~$J^{-3\nu_*}$. This count is determined by the exterior data of~$\Omega$. We may impose it when integrating over the internal Gaussian entries. Conditioning on the choice of the sites in Step~1 would change their law.

\smallskip

\emph{Step 3.} Fix a candidate~$\Omega$ and condition on its exterior data. Let~$\Psi$ have as columns~$k_{\rm out}M$ leading orthonormal eigenvectors of~$\Phi$. By Cauchy--Binet there is a set of~$k_{\rm out}M$ rows on which the determinant has modulus at least~$\binom q{k_{\rm out}M}^{-1/2}$. We join the~$k=M\lvert\mathcal A\rvert$ orbitals of~$\mathcal A$ to distinct rows of this set by vertex-disjoint paths in the graph of allowed entries.

\smallskip

Indeed, starting at each orbital, follow the first coordinate away from~$x_0$ to the edge of the central cube, retaining the orbital index and choosing the positive direction at equality. These rays miss~$\ball$ and are disjoint, since at fixed second and third coordinates the two possible distinct first coordinates on a shell are on opposite sides of the center. Deleting fewer than~$k$ orbitals leaves one ray intact and deletes at most~$\lvert\partial^+\ball\rvert$ whole sites. On each axis mark the coordinate values of these sites and of~$\ball$. Within each cube, the planes at unmarked values form a connected set, since perpendicular planes intersect. The overlaps contain such planes in every direction and the intact ray meets one of them. All but at most~$(\lvert\ball\rvert+\lvert\partial^+\ball\rvert)^3$ sites belong to their union. Every site there has a surviving orbital, and all orbitals at the same or at neighboring sites are joined. By the choice of~$k_{\rm out}$, a selected row survives on the union. Proposition~\ref{p.paths} gives the paths, including paths of length zero.

\smallskip

Let~$\mathcal I$ consist of their endpoints. Laplace expansion on these rows selects~$k$ columns~$\Psi'$ of~$\Psi$. Write~$\Psi'_{\mathcal I,\cdot}$ for their restriction to these rows. Then
\begin{equation*}
\bigl\lvert\det\Psi'_{\mathcal I,\cdot}\bigr\rvert\ge\binom q{k_{\rm out}M}^{-1/2}\binom{k_{\rm out}M}k^{-1}\ge e^{-2q}\,,
\end{equation*}
since the complementary minors have modulus at most one. All choices use only the exterior data, resolving ties by fixed rules. With~$P_{\mathcal A}^*$ the embedding from~$\mathcal A$, consider
\begin{equation*}
p=\det\mathcal K\,\det\bigl((\Psi')^*YP_{\mathcal A}^*\bigr)\,.
\end{equation*}
By Cauchy--Binet and Jacobi's complementary minor identity, the minor of~$\mathcal K$ omitting the rows of~$\mathcal A$ and the columns of~$\mathcal I$ occurs with coefficient~$\pm\overline{\det\Psi'_{\mathcal I,\cdot}}$. Each step of a path uses the column at departure and the row at arrival. Match vertices on no path to themselves. This gives an allowed permutation of precisely that minor.

\smallskip

Apply Lemma~\ref{l.M5.polynomial} and Markov's inequality to the whole polynomial, integrate and sum over all candidate sets and all~$\mathcal A$ before choosing the set from Step~1. Except with probability~$\exp(-c\nu_*M\log J)$ we have~$\lvert p\rvert\ge J^{-\nu_*M}$. On the set given by Step~2, retaining the columns of~$\Psi'$ in~$Y^*\Phi Y$ gives
\begin{equation*}
\det\bigl((\Im Y)_{\mathcal A\mathcal A}\bigr)\ge J^{-3\nu_*k}\frac{\lvert p\rvert^2}{\lvert\det\mathcal K\rvert^2}\ge J^{-(3\lvert\mathcal A\rvert+4)\nu_*M}\,.
\end{equation*}
By interlacing and Proposition~\ref{p.products}, the eigenvalues above one in this compression have product at most~$J^{\nu_*M}$. Hence fewer than~$M/8$ eigenvalues are below~$J^{-\nu_{\rm e}}$, by Step~1.

\smallskip

\emph{Step 4.} For the norm estimate it suffices to test the diagonal blocks on one direction and the other blocks on pairs of directions, one at each site. Indeed, the norm of a square matrix is at most twice its numerical radius, and fixed~$1/10$-nets of the unit spheres suffice in both tests. There are at most~$C_l\cdot21^{4M}$ tests. If the norm in~\eqref{e.M14.exterior} exceeds~$J^{3\nu_{\rm e}}$, the compression to the span of some tested directions has norm greater than~$c_lJ^{3\nu_{\rm e}}$.

\smallskip

Rotate each tested direction to a coordinate and delete the one or two coordinates. Let~$G'$ be the inverse on this minor and~$W'$ the coupling from the deleted coordinates to it. On each tested site, the count of Step~3 with~$\mathcal A$ a singleton passes to the remaining coordinates with a loss of at most four dimensions, by imposing zero input and output on the deleted coordinates as in Step~2. We condition on the minor and use only this necessary count on the minor. By unitary invariance within each site the columns of~$W'$ are independent circular Gaussian vectors under this conditioning.

\smallskip

The negative imaginary part of the inverse of the tested compression is
\begin{equation*}
(\Im z_*)\Id+(W')^*(\Im G')W'\,.
\end{equation*}
If the compression has the indicated large norm, its inverse maps some unit vector to a vector of norm at most~$C_lJ^{-3\nu_{\rm e}}$. Taking the imaginary part of the quadratic form, we find that one column of~$(\Im G')^{1/2}W'$ has squared distance at most~$C_lJ^{-3\nu_{\rm e}}$ from the span of the other, or from zero for a single column. Indeed, at least one coefficient of the unit vector has modulus at least~$1/\sqrt2$.

\smallskip

Condition on the other column and project orthogonally to its span. Before projection the covariance dominates~$c/M$ times~$(\Im G')^{1/2}P(\Im G')^{1/2}$, where~$P$ projects onto the remaining orbitals of the source site, since~$S_{xx}\ge1/2$. The positive eigenvalues of this last matrix are those of the corresponding compression of~$\Im G'$. Projection loses at most one more direction, so at least~$M/2$ covariance eigenvalues exceed~$cJ^{-\nu_{\rm e}}/M$ for large~$M$. For a circular Gaussian vector with~$k$ covariance eigenvalues at least~$v>0$, the probability of a ball of radius~$u$ is at most
\begin{equation}
\label{e.M14.ball}
(\pi v)^{-k}\frac{\pi^ku^{2k}}{k!}\le\Bigl(\frac{eu^2}{kv}\Bigr)^k\,,
\end{equation}
by projection onto those directions and the density bound. Here this gives at most~$(C_lJ^{-2\nu_{\rm e}})^{M/2}$ for each choice of column. Summing over the nets and the polynomial lists proves the norm bound.
\end{proof}

\subsection{Hopping between successive shells}
For~$0\le k\le l$ and~$s\in\{s_J,1\}$ let
\begin{equation*}
\mathcal W_k(s)\coloneqq (H^\Lambda_s)_{\mathcal S_{k+1}\mathcal S_k}\,.
\end{equation*}
The two cubes agree on these blocks. For a rectangular matrix let~$s_{\min}$ denote its least singular value, the infimum of the output norm over unit inputs.

\begin{lemma}[Outward hopping]
\label{l.M14.hopping}
For~$\nu_5>0$ and~$\nu_{\rm e}$ sufficiently small depending on~$l,\nu_5$, with the probability of Lemma~\ref{l.M14.exterior},
\begin{equation}
\label{e.M14.hopping}
\min_{0\le k\le l}s_{\min}(\mathcal W_k(s_J))\ge J^{-\nu_5}\,,\qquad \mathcal W_l(s_J)^*(\Im G^{\rm e})_{\partial^+\ball\,\partial^+\ball}\mathcal W_l(s_J)\succeq J^{-2\nu_5}\Id\,.
\end{equation}
The norms of~$(H^\Lambda_{s_J})_{\ball\ball}$ and of all the~$\mathcal W_k(s_J)$ are at most~$J^{\nu_{\rm e}}$.
\end{lemma}
\begin{proof}
For a nonempty~$\mathcal A\subset\mathcal S_k$ let~$\mathcal A^+$ be the sites on~$\mathcal S_{k+1}$ adjacent to~$\mathcal A$. Then
\begin{equation*}
\lvert\mathcal A^+\rvert\ge\lvert\mathcal A\rvert+1\,.
\end{equation*}
Indeed, the first step of each of the rays in the proof of Lemma~\ref{l.M14.exterior} gives an injection. At a site of~$\mathcal A$ with maximal absolute second coordinate relative to~$x_0$, take a step increasing that absolute value. Its endpoint lies outside the image. We need the extra site even for small subsets, since a unit vector on a shell may be concentrated on such a subset.

\smallskip

Let~$\Upsilon=\Id$ or, for~$k=l$, let~$\Upsilon$ be the positive square root of~$(\Im G^{\rm e})_{\partial^+\ball\,\partial^+\ball}$. In the latter case condition on the exterior of~$\ball$ satisfying~\eqref{e.M14.exterior}. The hopping is independent of these data. For a fixed unit vector~$u$ supported on~$\mathcal A$, with~$\lVert P_xu\rVert\ge J^{-\nu'}/2$ for every~$x\in\mathcal A$, the covariance of~$\mathcal W_k(s_J)u$ dominates~$cJ^{-2\nu'}P_{\mathcal A^+}/M$ by~\ref{a.C3} and~\ref{a.H}. The nonzero eigenvalues of~$\Upsilon P_{\mathcal A^+}\Upsilon^*$ are those of the compression of~$\Upsilon^*\Upsilon$ to~$\mathcal A^+$. By~\eqref{e.M14.exterior}, the covariance after multiplication by~$\Upsilon$ therefore has at least~$(\lvert\mathcal A\rvert+3/4)M$ eigenvalues at least~$cJ^{-2\nu'-\nu_{\rm e}}/M$. By~\eqref{e.M14.ball}, for~$\nu''>\nu'$ with the base on the right less than one,
\begin{equation}
\label{e.M14.fixed}
\P\bigl[\lVert\Upsilon\mathcal W_k(s_J)u\rVert\le C_lJ^{-\nu''+3\nu_{\rm e}}\mid\Upsilon\bigr]\le\bigl(C_l'J^{-2\nu''+2\nu'+7\nu_{\rm e}}\bigr)^{(\lvert\mathcal A\rvert+3/4)M}\,.
\end{equation}

Let~$k_{\max}=\max_{0\le k\le l}\lvert\mathcal S_k\rvert$. Choose positive exponents~$\nu_{\rm h}(i)$ for~$0\le i\le k_{\max}+1$ with
\begin{equation*}
\nu_{\rm h}(i+1)=100(k_{\max}+1)\nu_{\rm h}(i)\,,\qquad \nu_{\rm h}(k_{\max}+1)<\nu_5/2\,,\qquad \nu_{\rm e}<\nu_{\rm h}(0)/100\,.
\end{equation*}
For each unit input, some interval~$[J^{-\nu_{\rm h}(i+1)},J^{-\nu_{\rm h}(i)})$ contains no site norm. Take~$\nu'=\nu_{\rm h}(i)$,~$\nu''=\nu_{\rm h}(i+1)$ and keep the sites of norm at least~$J^{-\nu'}$. They form a nonempty set~$\mathcal A$ for large~$J$. Discard the other components, normalize, and approximate by a point of a fixed~$J^{-\nu''}$-net of the unit sphere on~$\mathcal A$. The error in the input is at most~$C_lJ^{-\nu''}$, and the net point satisfies the lower bounds used in~\eqref{e.M14.fixed}.

\smallskip

The Gaussian block bound of Proposition~\ref{p.cut}, scaled by~$\sqrt{s_J}$, gives the asserted norm bounds outside the required exception. Intersect with these bounds after estimating the probabilities in~\eqref{e.M14.fixed}. Since~$\lVert\Upsilon\rVert\le J^{3\nu_{\rm e}/2}$, a unit input with output norm below~$J^{-\nu_5}$ gives a net point with output norm at most~$C_lJ^{-\nu''+3\nu_{\rm e}}$. The net has at most~$(3J^{\nu''})^{2\lvert\mathcal A\rvert M}$ points, and
\begin{equation*}
(2\nu''-2\nu'-7\nu_{\rm e})(\lvert\mathcal A\rvert+3/4)-2\nu''\lvert\mathcal A\rvert>\nu''\,.
\end{equation*}
Thus the failure probability is at most~$\exp(-cM\log J)$ after summing over the nets, the subsets and the finitely many exponents and shells, with~$c>0$ depending on~$l,\nu_5$. This proves~\eqref{e.M14.hopping}.
\end{proof}

\subsection{The imaginary part on the image of the shell}
For the comparison on the energy mesh we first work at time~$s_J$. Let~$A_{s_J}(z)$ be the matrix~$A$ with~$H$ replaced by~$H^\Lambda_{s_J}$ and~$E$ by~$z$, and let~$\mathcal R_{s_J}$ be the corresponding map with hopping~$\mathcal W_l(s_J)$.

\begin{lemma}
\label{l.M14.elimination}
On the event of Lemmas~\ref{l.M14.exterior} and~\ref{l.M14.hopping}, for~$z=E,z_*$ we have
\begin{equation}
\label{e.M14.elimination}
\lVert A_{s_J}(z)^{-1}\rVert\le J^{C^{\rm el}_l\nu_5}\,,\qquad \mathcal R_{s_J}^*(\Im G^0)\mathcal R_{s_J}\succeq J^{-C^{\rm el}_l\nu_5}\Id\,.
\end{equation}
\end{lemma}
\begin{proof}
Let~$u$ be a unit vector on~$\ball$ and let~$v=\lVert A_{s_J}(z)u\rVert\le1$. The imaginary part of the quadratic form gives~$\lVert u_l\rVert\le\sqrt v$, where~$u_k$ denotes the restriction to~$\mathcal S_k$. Since each bond changes the~$\ell^1$-distance by one, the equation on~$\mathcal S_k$ and~\eqref{e.M14.hopping} give, starting with~$u_{l+1}=0$ and descending from~$k=l$ to~$1$,
\begin{equation}
\label{e.M14.descent}
\lVert u_{k-1}\rVert\le J^{\nu_5}\bigl(v+C_lJ^{\nu_{\rm e}}(\lVert u_k\rVert+\lVert u_{k+1}\rVert)\bigr)\,.
\end{equation}
Thus~$1\le J^{C_l\nu_5}\sqrt v$, also for~$l=0$. Increasing~$C_l$ gives the inverse bound in~\eqref{e.M14.elimination}.

\smallskip

For~$w$ on~$\partial\ball$ let~$u=G^0\mathcal R_{s_J}w$. Write~$u_{\ball}$ and~$u_{\Lambda'\setminus\ball}$ for its two restrictions. In the exterior equation the source and the hopping from the ball occur with opposite signs. With~$\Sigma\coloneqq\mathcal W_l(s_J)^*G^{\rm e}\mathcal W_l(s_J)$, solving that equation and substituting in the ball gives
\begin{equation*}
u_{\Lambda'\setminus\ball}=G^{\rm e}\mathcal W_l(s_J)(w-u_l)\,,\qquad A_{s_J}(z_*)u_{\ball}=P_{\partial\ball}^*(\ii\Id-\Sigma)(w-u_l)\,.
\end{equation*}
Here~$P_{\partial\ball}^*$ embeds into the ball and~$\Sigma$ acts on~$\partial\ball$. Since~$\lVert\Sigma\rVert\le J^{5\nu_{\rm e}}$ by~\eqref{e.M14.exterior} and Lemma~\ref{l.M14.hopping}, the inverse bound gives~$\lVert w\rVert\le J^{C_l\nu_5}\lVert w-u_l\rVert$. Applying the Ward identity first on~$\Lambda'$ and then on its exterior part gives
\begin{equation*}
\bigl\langle\mathcal R_{s_J}w,\Im G^0\mathcal R_{s_J}w\bigr\rangle=(\Im z_*)\lVert u\rVert^2\ge\bigl\langle\mathcal W_l(s_J)(w-u_l),\Im G^{\rm e}\mathcal W_l(s_J)(w-u_l)\bigr\rangle\,.
\end{equation*}
By~\eqref{e.M14.hopping}, the last expression is at least~$J^{-2\nu_5}\lVert w-u_l\rVert^2$.
\end{proof}

We pass from the scalar inverse on~$\Lambda'$ to the shifted resolvent on~$\Lambda$ at the real energy~$E$. The latter measures the initial vector in~\eqref{e.rowsetup}. We compare it on the same sample with the resolvents at time one, including the block at~$x_0$ when we use just one site. Let~$\mathcal S\coloneqq\ball\cup\partial^+\ball$.

\begin{lemma}[Comparison on a fixed support]
\label{l.M14.transfer}
With the probability of Lemma~\ref{l.M14.exterior}, on any prescribed energy mesh of polynomial size in~$I'$,
\begin{equation}
\label{e.M14.transfer}
\left\{
\begin{aligned}
&\lVert A\rVert+\lVert A^{-1}\rVert+\lVert\mathcal R\rVert+\lVert[\Im G_{s_J}(E)]_{\mathcal S\mathcal S}\rVert\le J^{\nu_4}\,,\\
&\mathcal R^*\Im G_{s_J}(E)\mathcal R\succeq J^{-\nu_4}\Id\,,\qquad \min_{0\le k\le l}s_{\min}(\mathcal W_k(1))\ge\tfrac12J^{-\nu_5}\,.
\end{aligned}
\right.
\end{equation}
On the same event, for a prescribed polynomial list of~$E'+\ii\eta$ with~$n^{-2}\le\eta$ and~$\lvert E'-E\rvert+\eta\le J^{-10}$,
\begin{equation}
\label{e.M14.compare}
\bigl\lVert[\Im G_1(E'+\ii\eta)-\Im G_{s_J}(E)]_{\mathcal S\mathcal S}\bigr\rVert\le C_lJ^{-1/4}\,.
\end{equation}
The bounds of~\eqref{e.R1bounds} hold on the energy mesh.
\end{lemma}
\begin{proof}
We first transfer the lower bound as an inequality of quadratic forms. An additive estimate at this step would have to be smaller than the least value of the form on the shell.

\smallskip

\emph{Step 1.} Let~$G^{\rm sc}=(H^\Lambda_{s_J}-z_*)^{-1}$. On~$\mathcal S$ the compressions of~$G^{\rm sc}$ and~$G^0$ differ by less than every fixed inverse power of~$J$. Indeed, by the Gaussian bound of Proposition~\ref{p.cut} we may take all blocks meeting the subcube in both matrices at time~$s_J$ to have norm at most~$J^{\nu_{\rm e}}$. Conjugate~$H^{\Lambda'}_{s_J}-z_*$ by the diagonal weight~$\exp(cJ^{-2-\nu_{\rm e}}\dist_1(x,\mathcal S))$, where~$\dist_1$ is the~$\ell^1$-distance. The change has norm at most~$CcJ^{-2}$ by the row and column sums of block norms. Since~$\Im z_*\asymp J^{-2}$, for small~$c$ the conjugated inverse has norm at most~$CJ^2$. A column through~$\mathcal S$ is therefore exponentially small at the faces, at distance at least~$cJ^{80}$. Apply~$H^\Lambda_{s_J}-z_*$ to the column extended by zero. The error is confined to the faces and their neighbors, and multiplication by~$G^{\rm sc}$ increases its norm by at most~$CJ^2$.

\smallskip

\emph{Step 2.} Theorem~\ref{t.induction} applies on~$\Lambda$ since~$J^{90}\le n\le J^{B^3}$, with a prescribed grid~$\mathcal G$ of level~$j$. By~\textup{(G1)} and~\eqref{e.shifted}, the difference of the inverses of~$G_{s_J}(E)$ and~$G^{\rm sc}$ has norm at most~$CJ^{-2+\nu_0}$, and the imaginary weight~$J^{-2}S\Im g_{s_J}(E)$ is at least~$J^{-2-\nu_0}$ at each site. Thus for every~$v$,
\begin{equation*}
\lVert G^{\rm sc}v\rVert=\bigl\lVert\bigl[\Id+G^{\rm sc}\bigl(G_{s_J}(E)^{-1}-(G^{\rm sc})^{-1}\bigr)\bigr]G_{s_J}(E)v\bigr\rVert\le CJ^{\nu_0}\lVert G_{s_J}(E)v\rVert\,.
\end{equation*}
By the two Ward identities,
\begin{equation*}
\Im G_{s_J}(E)\succeq cJ^{-3\nu_0}\Im G^{\rm sc}\,.
\end{equation*}
Together with Step~1 and Lemma~\ref{l.M14.elimination} this gives the lower bound with exponent~$C^{\rm el}_l\nu_5+3\nu_0$ on the image of~$\mathcal R_{s_J}$.

\smallskip

The block increments between~$s_J$ and time one have the law of~$J^{-1}$ times the corresponding Gaussian blocks at time one. By Proposition~\ref{p.cut}, the interior and hopping matrices on the fixed sets change by at most~$C_lJ^{-1+\nu_{\rm e}}$ simultaneously at all the centers. Hence the least singular values in~\eqref{e.M14.hopping} retain at least half their lower bound, and~\eqref{e.M14.descent} at time one, with a factor two, bounds~$\lVert A^{-1}\rVert$ by~$J^{C^{\rm el}_l\nu_5}$. By~\eqref{e.R1bounds}, replacing~$\mathcal R_{s_J}$ by~$\mathcal R$ in the form changes it in norm by at most~$C_lJ^{-1+2\nu_{\rm e}+\nu_0}$. Since~$C^{\rm el}_l\nu_5+3\nu_0<\nu_4$, this proves~\eqref{e.M14.transfer}.

\smallskip

\emph{Step 3.} Include the real parts~$E'$ as well as~$E$ in the prescribed energies. At~$s_J$,~\textup{(G1)} for the datum of Step~2 and Lemma~\ref{c.endnorm} give the block and inverse bounds of Proposition~\ref{p.paramchange}. By~\eqref{e.paramchange}, moving from~$E$ to~$E'+\ii\eta$ changes each block by at most~$J^{-7}$. Proposition~\ref{p.stability} identifies this solution with the one in~\textup{(G5)} for the datum~$(\Lambda,E',\mathcal G,\{E'+\ii\eta\})$. Continue it from its own initial estimate by Proposition~\ref{p.propagation}. The length at time one is~$\eta^{-1/2}\le n$, and Proposition~\ref{p.longprofile} gives a further change of at most~$J^{-1/4}$ per block. Summing on the fixed support proves~\eqref{e.M14.compare}.
\end{proof}

\subsection{The mass at all widths}
We need an estimate uniform in the spectral variable, since we will integrate over intervals of arbitrarily small length.

\begin{proof}[Proof of Proposition~\ref{p.shellbounds}]
Fix~$L=J_i$ with~$i\geq1$ and~$x_0$, and take~$J\coloneqq L$ above: the cube~$\Lambda$ of side~$n_L\coloneqq\lceil L^{800}\rceil$ and its subcube~$\Lambda'$ of side~$\lceil L^{80}\rceil$, both centered within one site of~$x_0$, the mesh~$\mathcal E$ of spacing~$L^{-2000}$ in~$I'$, and Lemmas~\ref{l.M14.exterior},~\ref{l.M14.hopping},~\ref{l.M14.elimination} and~\ref{l.M14.transfer}, with the parameters~$E'+\ii L^{-400}$,~$E'\in\mathcal E$, in~\eqref{e.M14.compare}. Their proofs use only~$L^{90}\leq n_L\leq L^{B^3}$, the event of Theorem~\ref{t.induction} on~$\Lambda$ and Gaussian estimates on the fixed sets.

With at most~$CL^{2000}$ prescribed energies we take~$D'=D+2001$ in the convention above. We add the event of Proposition~\ref{p.cut} on~$\Lambda$ and, for each~$x\in\ball^+$, the event of Proposition~\ref{p.boundary} at the length~$L$ for the intervals~$I'\subset\operatorname{int}I''$, each with confidence~$D+1$. By Proposition~\ref{p.cut},~$H$ is almost surely in the setting of Definition~\ref{d.shells}.

\smallskip

For~(i), at~$E'\in\mathcal E$,~\eqref{e.M14.transfer} gives~$\lVert A(E')^{-1}\rVert\leq L^{1/100}$. For~$\lambda\in I'$ take~$E'\in\mathcal E$ with~$\lvert\lambda-E'\rvert\leq L^{-2000}$. Then~$\lvert\lambda-E'\rvert\lVert A(E')^{-1}\rVert\leq\frac12$, and the Neumann series gives~$\lVert A(\lambda)^{-1}\rVert\leq2L^{1/100}$. The hopping matrices do not depend on the energy, and~\eqref{e.M14.transfer} gives~$\lVert H_{\mathcal S_{k+1}\mathcal S_k}u\rVert\geq\frac12L^{-\nu_5}\lVert u\rVert$. On the event of Proposition~\ref{p.cut},~$\lVert H_{\ball^+\ball^+}\rVert\leq C_l(1+\sqrt{\log n_L})$.

\smallskip

For~(ii), on the event of Proposition~\ref{p.boundary} every block~$G_{yx}(\lambda+\ii\eta)$,~$x,y\in\ball^+$, converges uniformly in~$\lambda\in I'$ as~$\eta\downarrow0$, and~\eqref{e.M10.far} holds on~$I'$. Stieltjes inversion, as in the proof of Lemma~\ref{l.M10.density}, and polarization show that for~$v,v'$ on~$\ball^+$ the restriction to~$I'$ of~$\langle v,\one_{(\cdot)}(H)v'\rangle$ is~$\pi^{-1}\langle v,Y(\lambda)v'\rangle\,d\lambda$ with~$Y(\lambda)=[\Im G]_{\ball^+\ball^+}(\lambda+\ii0)$. As a limit of positive matrices,~$Y(\lambda)\succeq0$ and~$\lVert Y(\lambda)\rVert\leq\sum_{x\in\ball^+}\lVert Y(\lambda)_{xx}\rVert\leq3\lvert\ball^+\rvert L^{\nu_0}$ by~\eqref{e.M10.far}.

\smallskip

For~(iii), let~$\lambda\in I'$,~$E'$ as above and~$\eta\coloneqq L^{-400}$. On~$\mathcal S=\ball^+$ we compare in four steps: \eqref{e.boundary} at~$\lambda$, through the imaginary part~$L^{-12}$, gives~$\lVert[\Im G(\lambda+\ii0)-\Im G(\lambda+\ii\eta)]_{xy}\rVert\leq CL^{-1/4}$; the resolvent identity gives~$\lVert G(\lambda+\ii\eta)-G(E'+\ii\eta)\rVert\leq\eta^{-2}L^{-2000}=L^{-1200}$; \eqref{e.cut}, with the sites at distance at least~$n_L/3$ from the complement of~$\Lambda$ and~$n_L\eta\geq L^{400}$, replaces~$G$ by the cube resolvent at time one with error below~$L^{-1200}$; and~\eqref{e.M14.compare} replaces the latter by~$G_{s_L}(E')$ with error~$C_lL^{-1/4}$ per block. Summing over the blocks,
\begin{equation*}
\bigl\lVert[\Im G(\lambda+\ii0)-\Im G_{s_L}(E')]_{\mathcal S\mathcal S}\bigr\rVert\leq C_l\bigl(L^{-1/4}+L^{-1200}\bigr)\,.
\end{equation*}
With~$\lVert\mathcal R\rVert\leq L^{1/100}$ and~$\mathcal R^*\Im G_{s_L}(E')\mathcal R\succeq L^{-1/100}$ from~\eqref{e.M14.transfer}, for~$u$ on~$\partial\ball$,
\begin{equation*}
\langle\mathcal Ru,Y(\lambda)\mathcal Ru\rangle\geq\bigl(L^{-1/100}-C_lL^{1/50}(L^{-1/4}+L^{-1200})\bigr)\lVert u\rVert^2\geq\tfrac12L^{-1/100}\lVert u\rVert^2\,.
\end{equation*}
For~$L\geq C$ the constants~$2L^{1/100}$,~$2L^{\nu_5}$,~$3\lvert\ball^+\rvert L^{\nu_0}$,~$C_l(1+\sqrt{\log n_L})$ and~$2L^{1/100}$ are at most~$K=L^{1/50}$, since~$\nu_5,\nu_0<1/100$. The finitely many lengths below this threshold are excluded by taking~$M_0$ large, since~$L\geq J_1\geq\exp(M^{0.9})$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{c.mass}]
Let~$I'\coloneqq I+[-\delta_{\max},\delta_{\max}]$, a bulk interval, and fix a bulk interval~$I''$ with~$I'\subset\operatorname{int}I''$ by a rule depending only on~$I'$. With~$j_0$ and~$D_1$ as in Section~\ref{s.M13} for~$l$, apply Proposition~\ref{p.shellbounds} at~$L=J_{j-j_0}$ with confidence~$D_1$ to each center~$\lvert x_0\rvert\leq\Csupp r$. The union fails with probability at most~$Cr^3L^{-D_1}\leq Cr^{-3}$. On its complement the shell bounds hold with~$K=L^{1/50}$ on~$I'$, and~$K^{3(l+2)^3}\leq r^{\beta/10^9}$ by~\eqref{e.lag.powers}. For~$E\in I$ and~$0<\delta\leq\delta_{\max}$ the interval~$\mathcal J=I'$ lies in~$[-3,3]$ and contains~$[E-\delta,E+\delta]$. Proposition~\ref{p.shells}(b) gives the last assertion for~$r\geq C(\chi,l,\beta)$, since~$cr^{-\beta/10^9}\geq r^{-\beta/10^6}$.
\end{proof}
\section{Increments and tails}
\label{s.M15}

In Section~\ref{s.M17} we compare a wide energy filter with a family of narrower ones. Integrating over the centers of the narrow windows gives, by Plancherel's identity, a time average of the characteristic function of the position. To recover its value at a prescribed time, we estimate its increments. For two smooth profiles~$\chi_1,\chi_2$ of bounded support, a center~$E\in\R$ and a width~$\delta>0$, let~$F_j(\lambda)\coloneqq\chi_j((\lambda-E)/\delta)$ for~$j=1,2$. At scale~$r>0$ we consider the operator
\begin{equation}
\label{e.Upsilon}
\Upsilon_q(t)\coloneqq\delta^{-1}F_1(H)^*e^{\ii r^2tH}e^{\ii q\cdot x/r}e^{-\ii r^2tH}F_2(H)\,,
\end{equation}
where the middle factor acts by multiplication and~$q\in\R^3$. For~$\chi_1=\chi_2=\chi$ and a preparation~$\psi$ as in~\eqref{e.filtered} with~$Z_H>0$, the characteristic function of~$\pi_t$ in~\eqref{e.position} at~$q$ is~$\delta\langle\psi,\Upsilon_q(t)\psi\rangle/Z_H$.

Fix~$0\le T,C_0<\infty$, a positive margin and a finite list of smooth profiles supported in a fixed bounded interval. A center~$E\in\R$ and a width~$\delta$ are admissible for a profile~$\chi$ if~$E+\delta\,\supp\chi$, enlarged by the margin on both sides, lies in~$(-2,2)$. For a pair we impose this condition on both profiles. We use the Hilbert--Schmidt norm~$\lVert\cdot\rVert_{\rm HS}$ without dividing by the number of orbitals.

\begin{proposition}[Time increments and spatial tails]
\label{p.tails}
Assume~\ref{a.C1}--\ref{a.C3} and~\ref{a.H}. Fix~$0<\nu_{\rm t}<1$,~$\varepsilon>0$,~$m\ge0$,~$N<\infty$ and~$D>0$. There is~$M_0$ such that for every fixed~$M\ge M_0$ and each sufficiently large real~$r$, outside an event of probability at most~$C(D,M)r^{-D}$, the following estimates hold simultaneously for all pairs in the list, admissible~$E,\delta$ with~$r^{-2}\le\delta\le1$, sites~$\lvert x_0\rvert,\lvert y_0\rvert\le C_0r$, times~$\lvert t\rvert,\lvert t'\rvert\le T$ with~$\lvert t-t'\rvert\le r^{-\nu_{\rm t}}$, and~$\lvert q\rvert\le r^{\nu_{\rm t}/20}$. We have
\begin{equation*}
\bigl\lVert\bigl(\Upsilon_q(t')-\Upsilon_q(t)\bigr)_{x_0y_0}\bigr\rVert\le r^{-\nu_{\rm t}/3}\,,
\end{equation*}
and, for each~$F\in\{F_1,F_2\}$,
\begin{equation}
\label{e.tails}
\sum_{\lvert x-x_0\rvert>r^{1+\varepsilon}}\bigl(1+\lvert x-x_0\rvert/r\bigr)^m\bigl\lVert\bigl(e^{-\ii r^2tH}F(H)\bigr)_{xx_0}\bigr\rVert_{\rm HS}^2\le\delta r^{-N}\,.
\end{equation}
\end{proposition}

In Proposition~\ref{p.tails} we use stationarity only to pass from the time average of a spatial moment to a bound at a prescribed time, by~\eqref{e.increments.product} below, and to estimate a commutator by the same inequality. We do not use~\ref{a.C2} in this section.

The narrower windows also allow us to replace~$F(H)$ on the two sides of the pairing by the value of~$F$ at the center of the window. We estimate the error before normalizing, since the mass retained by~$F$ may be much smaller than~$\delta$.

\begin{proposition}[Two profile factors before normalization]
\label{p.freeze}
Let~$\psi\in\Hil$,~$E\in\R$ and~$0<\delta'\le\delta$. For real profiles~$\chi\in C^\infty_c(\R)$ and~$f\in C^\infty_c((-1,1))$ with~$\int_\R f^2>0$, let~$F(\lambda)\coloneqq\chi((\lambda-E)/\delta)$. For~$t\in\R$ and~$r>0$, consider the two vectors in~$L^2(\R,d\lambda/(\delta'\int_\R f^2);\Hil)$ given by
\begin{equation*}
U_\lambda\coloneqq e^{-\ii r^2tH}f\bigl((H-\lambda)/\delta'\bigr)F(H)\psi\,,\qquad W_\lambda\coloneqq F(\lambda)e^{-\ii r^2tH}f\bigl((H-\lambda)/\delta'\bigr)\psi\,.
\end{equation*}
Then~$\lVert U\rVert^2=Z_H=\lVert F(H)\psi\rVert^2$ and
\begin{equation}
\label{e.freeze}
\lVert U-W\rVert^2\le\lVert\chi'\rVert_\infty^2(\delta'/\delta)^2\mu_\psi(E+\delta\supp\chi+[-\delta',\delta'])\,.
\end{equation}
If~$U^1,W^1$ and~$U^2,W^2$ are formed in this way from~$\psi_1,\chi_1$ and~$\psi_2,\chi_2$, then, with~$\Upsilon_q$ as in~\eqref{e.Upsilon},~$q\in\R^3$ and~$\hat f(\omega)\coloneqq\int_\R e^{-\ii\omega\theta}f(\theta)\,d\theta$,
\begin{equation*}
\bigl\langle U^1,e^{\ii q\cdot x/r}U^2\bigr\rangle=\frac{\delta}{2\pi\int_\R f^2}\int_\R\lvert\hat f(\omega)\rvert^2\Bigl\langle\psi_1,\Upsilon_q\Bigl(t-\frac{\omega}{r^2\delta'}\Bigr)\psi_2\Bigr\rangle\,d\omega\,.
\end{equation*}
\end{proposition}

\begin{proof}
By unitarity and the spectral theorem,
\begin{equation*}
\lVert U_\lambda-W_\lambda\rVert^2=\int_\R f\bigl((u-\lambda)/\delta'\bigr)^2\lvert F(u)-F(\lambda)\rvert^2\,\mu_\psi(du)\,.
\end{equation*}
Where the integrand is nonzero, we have~$\lvert u-\lambda\rvert\le\delta'$ and at least one of~$u,\lambda$ belongs to~$\supp F$. Thus~$u\in E+\delta\supp\chi+[-\delta',\delta']$ and~$\lvert F(u)-F(\lambda)\rvert\le\lVert\chi'\rVert_\infty\delta'/\delta$. The squared window integrates to one in~$\lambda$ against the indicated measure. This proves~\eqref{e.freeze} and, with~$\lvert F(u)\rvert^2$ in place of the squared difference, the identity for~$\lVert U\rVert^2$. For the last identity, integration of~$U^j_\lambda$ against~$e^{\ii\omega\lambda/\delta'}$ gives~$\delta'\hat f(\omega)e^{-\ii r^2(t-\omega/(r^2\delta'))H}F_j(H)\psi_j$. Both inputs are therefore evaluated at the same time, and vector-valued Plancherel in~$\lambda$ and~\eqref{e.Upsilon} give the identity.
\end{proof}

\subsection{Spatial moments of the filtered evolution}

We first work conditionally on a field~$\mathbf c$ satisfying~\ref{a.C3}, with~$H$ as in~\ref{a.H}, and write~$\E_H$ for this expectation. Using the fixed margin, choose a bulk interval~$I$ containing the admissible spectral supports and a fixed neighborhood of each. In the estimates below~$F(\lambda)=\chi((\lambda-E)/\delta)$ with~$0<\delta\le1$ and~$\chi$ smooth of bounded support. Constants~$C,c$ may change from line to line. They may depend on~$c_*$, the bulk interval, the fixed margins and profile bounds, the indicated orders and~$M$, and in Proposition~\ref{p.tails} also on its fixed data. At fixed~$c_*$ the conditional bounds are uniform in the field, the site and the level of the induction.

\begin{lemma}[Spatial moments of columns]
\label{l.increments.columns}
Fix a field satisfying~\ref{a.C3} and take~$H$ as in~\ref{a.H}. For every integer~$k\ge0$ and all sufficiently large~$M$, at every site~$x_0$ and for~$0<\eta\le1$ we have
\begin{equation}
\label{e.increments.resolvent}
\sup_{E\in I}\E_H\frac1M\sum_{x\in\Z^3}(1+\lvert x-x_0\rvert)^{2k}\bigl\lVert G^\infty_{xx_0}(E+\ii\eta)\bigr\rVert_{\rm HS}^2\le\begin{cases}C\eta^{-1}\,,&k=0\,,\\C\eta^{-k-\nf32}\,,&k\ge1\,.\end{cases}
\end{equation}
The same bound holds for the adjoint. For~$\supp F\subset I$ we have
\begin{equation}
\label{e.increments.multiplier}
\E_H\frac1M\sum_{x\in\Z^3}(1+\lvert x-x_0\rvert)^{2k}\bigl\lVert F(H)_{xx_0}\bigr\rVert_{\rm HS}^2\le\begin{cases}C\lVert\chi\rVert_{C^4}^2\delta\,,&k=0\,,\\C\lVert\chi\rVert_{C^{k+4}}^2\delta^{\nf12-k}\,,&k\ge1\,,\end{cases}
\end{equation}
with~$C$ uniform for~$\chi$ supported in a fixed bounded interval.
\end{lemma}

\begin{proof}
\emph{Step 1.} We prove~\eqref{e.increments.resolvent}. For~$k=0$ the Ward identity gives
\begin{equation*}
\frac1M\sum_{x\in\Z^3}\bigl\lVert G^\infty_{xx_0}(E+\ii\eta)\bigr\rVert_{\rm HS}^2=\eta^{-1}\frac1M\Tr[\Im G^\infty]_{x_0x_0}(E+\ii\eta)\,.
\end{equation*}
The trace has bounded expectation by Proposition~\ref{p.positivity} and~\eqref{e.moments} for~$\eta\le J_0^{-100}$, and it is at most~$\eta^{-1}\le J_0^{100}$ otherwise. Let~$k\ge1$. We use the length induction of Theorem~\ref{t.induction} on~$I_0$ and include in its run a further family of Proposition~\ref{p.longprofile} with~$q_1\ge2k+4$. Take a confidence exponent~$D_0>2k+4$ for the cube estimates, increasing it as needed for Proposition~\ref{p.positivity}. At time one the length in~\eqref{e.shifted} is~$h=\eta^{-1/2}$. If~$h\ge J_0^{50}$, take the largest length~$J\le h^{1/50}$ of this sequence and a cube~$\Lambda$ of side length~$n=\lceil h^6\rceil$ centered within one site of~$x_0$. Then
\begin{equation*}
J^{50}\le h<J^{50B}\,,\qquad J^{300}\le n\le2J^{300B}\le J^{B^3}\,,\qquad n^{-2}\le\eta\le J^{-100}\,.
\end{equation*}
Since~$J\ge\exp(M^{0.9})$ and~$B$ is fixed, both~$M$ and~$\log(n+M)$ are at most~$J^{\nu_0}$ for large~$M$.

For each prescribed~$z=E+\ii\eta$ we use item~\textup{(G5)} of Definition~\ref{d.good} for the datum~$(\Lambda,E,\mathcal G,\{z\})$ with a prescribed grid~$\mathcal G$. We condition on the path through the initial time~$s_J=1-J^{-2}$. When the initial estimate holds, the independent Brownian increments give the conclusions of Propositions~\ref{p.propagation} and~\ref{p.longprofile} through time one, since~$J^{40}\le h\le n$. Their exponential failure probabilities are smaller than~$n^{-D_0}$ for large~$M$. By~\eqref{e.longprofile},~$\lVert(G_1(z))_{xx_0}\rVert\le J^{25}p_h(x,x_0)$, and there are at most~$C(1+b)^2$ sites with~$\lvert x-x_0\rvert_\infty=b$. Since~$\lVert\cdot\rVert_{\rm HS}^2\le M\lVert\cdot\rVert^2$ and~$J^{50}\le h$, splitting the sum at~$b=h$ and using~$q_1\ge2k+4$ beyond gives
\begin{equation*}
\frac1M\sum_{x\in\Lambda}(1+\lvert x-x_0\rvert)^{2k}\lVert(G_1(z))_{xx_0}\rVert_{\rm HS}^2\le CJ^{50}\sum_{b\ge0}(1+b)^{2k+1}\Bigl(1+\frac b{C_{\rm pr}q_1h}\Bigr)^{-q_1}\le Ch^{2k+3}=C\eta^{-k-\nf32}\,.
\end{equation*}
We add the event of Proposition~\ref{p.cut} on~$\Lambda$ with confidence~$D_0$, on which the error in~\eqref{e.cut} with distance~$n/4$ is smaller than every fixed inverse power of~$n$, since~$n\eta\ge h^4$. Thus we may replace the column by the infinite column inside the cube, even with the weight bounded by~$Cn^{2k}$. On the combined exceptional event the resolvent norm is at most~$\eta^{-1}$, so its contribution to the expectation on the cube is at most~$Cn^{2k-D_0}\eta^{-2}$.

For~$R=2^j n/4$,~$j\ge0$, take a cube of side length comparable to~$R$ about~$x_0$, contained in~$\{\lvert x-x_0\rvert<R\}$. Its column extended by zero vanishes on the annulus~$R\le\lvert x-x_0\rvert<2R$. With~$b_R$ as in Proposition~\ref{p.cut} at side length~$\lceil R\rceil$, the contribution of the annulus to~\eqref{e.increments.resolvent} is bounded by
\begin{equation*}
CR^{2k}\bigl(R^8b_R^2\eta^{-4}\exp(-cR\eta/b_R)+R^{-D_0}\eta^{-2}\bigr)\,.
\end{equation*}
These bounds are summable uniformly in~$h$, since~$\eta^{-1}\le(4R)^{1/3}$. For~$1\le h<J_0^{50}$ use the norm bound inside distance~$J_0^{300}$ and the same annular estimate beyond this distance, with~$\eta\ge J_0^{-100}$. Both~\eqref{e.longprofile} and~\eqref{e.cut} apply to the adjoint as well.

\smallskip

\emph{Step 2.} To obtain~\eqref{e.increments.multiplier}, take a smooth cutoff~$\zeta$ supported in~$(-1,1)$ and equal to one near zero. For~$\theta,b\in\R$ and~$z=\theta+\ii b$ let
\begin{equation*}
\tilde\chi(z)\coloneqq\zeta(b)\sum_{j=0}^{k+3}\frac{(\ii b)^j}{j!}\chi^{(j)}(\theta)\,,\qquad \bigl\lvert\partial_{\bar z}\tilde\chi(z)\bigr\rvert\le C\lVert\chi\rVert_{C^{k+4}}\lvert b\rvert^{k+3}\,.
\end{equation*}
Indeed, near~$b=0$ the two derivatives in~$\partial_{\bar z}=\frac12(\partial_\theta+\ii\partial_b)$ cancel through order~$k+2$. On the support of~$\tilde\chi$ we have~$E+\delta\theta\in I$ and~$\lvert b\rvert\le1$. The Cauchy--Green formula at~$(\lambda-E)/\delta$ and the spectral theorem give
\begin{equation*}
F(H)=\frac{\delta}{\pi}\int_{\R^2}\partial_{\bar z}\tilde\chi(\theta+\ii b)\,G^\infty\bigl(E+\delta(\theta+\ii b)\bigr)\,d\theta\,db\,,
\end{equation*}
where the lower half-plane resolvent is the adjoint at the conjugate parameter. Apply Minkowski's inequality in the weighted column~$L^2$ norm, first summing over finitely many sites. By~\eqref{e.increments.resolvent} at imaginary part~$\delta\lvert b\rvert$, the integrand, including the prefactor, has norm bounded by
\begin{equation*}
C\lVert\chi\rVert_{C^{k+4}}\delta\lvert b\rvert^{k+3}(\delta\lvert b\rvert)^{-\nf{(2k+3)}4}=C\lVert\chi\rVert_{C^{k+4}}\delta^{\nf{(1-2k)}4}\lvert b\rvert^{\nf{(2k+9)}4}\quad(k\ge1)\,,\qquad C\lVert\chi\rVert_{C^4}\delta^{\nf12}\lvert b\rvert^{\nf52}\quad(k=0)\,.
\end{equation*}
The integral in~$\theta,b$ is finite. Squaring the resulting estimate and using monotone convergence gives~\eqref{e.increments.multiplier}.
\end{proof}

We next pass from a spectral window of width~$\delta$ to a physical time interval of length at least~$\delta^{-1}$. Plancherel's identity and Lemma~\ref{l.increments.columns} give an average over the interval. To estimate the column at a prescribed time~$u$, we split the evolution at a variable intermediate time and average the two factors separately.

\begin{lemma}[Spatial tails at a prescribed time]
\label{l.increments.time}
Assume~\ref{a.C1}--\ref{a.C3} and~\ref{a.H}. Let~$F$ have the fixed bulk margin,~$u\in\R$ and~$T_u\coloneqq\max(\lvert u\rvert,\delta^{-1})$. For every integer~$k\ge0$, all sufficiently large~$M$, every site~$x_0$ and~$R\ge1$,
\begin{equation}
\label{e.increments.tail}
\E\frac1M\sum_{\lvert x-x_0\rvert>4R}\bigl\lVert(e^{-\ii uH}F(H))_{xx_0}\bigr\rVert_{\rm HS}^2\le C\delta\min\bigl\{1,\sqrt{T_u}(\sqrt{T_u}/R)^{2k}\bigr\}\,.
\end{equation}
For~$\lvert u\rvert\le\delta^{-1}$, the operator~$(e^{-\ii uH}-e^{-\ii uE}\Id)F(H)$ has norm at most~$C\lvert u\rvert\delta$ and satisfies~\eqref{e.increments.tail} with the additional factor~$(u\delta)^2$.
\end{lemma}

\begin{proof}
\emph{Step 1.} We first show that for every~$T'\ge\delta^{-1}$ and every fixed conductance field satisfying~\ref{a.C3},
\begin{equation}
\label{e.increments.average}
\frac1{T'}\int_{-T'}^{T'}\E_H\frac1M\sum_{x\in\Z^3}(1+\lvert x-x_0\rvert)^{2k}\bigl\lVert(e^{-\ii vH}F(H))_{xx_0}\bigr\rVert_{\rm HS}^2\,dv\le C\delta (T')^{k+\nf12}\,.
\end{equation}
Take a nonnegative smooth function~$f$ of integral one supported sufficiently close to zero that~$\lvert\hat f\rvert\ge\frac12$ on~$[-1,1]$, where for~$\omega\in\R$ we write~$\hat f(\omega)=\int_\R e^{-\ii\omega\theta}f(\theta)\,d\theta$. The Fourier transform in~$\lambda$ of~$f(T'(H-\lambda))F(H)$ at~$v$ is~$(T')^{-1}\hat f(-v/T')e^{-\ii vH}F(H)$. By Plancherel, the left side of~\eqref{e.increments.average} is at most
\begin{equation*}
CT'\int_\R\E_H\frac1M\sum_{x\in\Z^3}(1+\lvert x-x_0\rvert)^{2k}\bigl\lVert(f(T'(H-\lambda))F(H))_{xx_0}\bigr\rVert_{\rm HS}^2\,d\lambda\,.
\end{equation*}
In units of~$(T')^{-1}$ about~$\lambda$ the profile is~$f(\theta)\chi((\lambda-E)/\delta+\theta/(T'\delta))$. Its derivatives are bounded uniformly since~$T'\delta\ge1$, and the product vanishes outside~$\supp F$ in the spectral variable. By~\eqref{e.increments.multiplier} the integrand is bounded by~$C(T')^{k-1/2}$ for~$k\ge1$ and by~$C(T')^{-1}$ for~$k=0$. The centers contributing to the integral lie in an interval of length at most~$C(\delta+(T')^{-1})$, which proves~\eqref{e.increments.average}.

\smallskip

\emph{Step 2.} We use stationarity to estimate products. The law of~$(\mathbf c,H)$ is invariant under translations by~\ref{a.C1}, since translating the conditional Gaussian law in~\ref{a.H} translates its variance profile. For a bounded random operator~$\Phi$ on~$\Hil$ let
\begin{equation*}
\lVert\Phi\rVert_{\rm av}^2\coloneqq\E\frac1M\sum_{x\in\Z^3}\lVert\Phi_{x0}\rVert_{\rm HS}^2\,.
\end{equation*}
We consider operators for which translating the sample and both site indices by the same vector multiplies the blocks by a deterministic character of that vector. Products and adjoints have this property. Since the character has modulus one, the starting site in this norm can be chosen arbitrarily and
\begin{equation*}
\lVert\Phi^*\rVert_{\rm av}^2=\frac1M\sum_{x\in\Z^3}\E\lVert\Phi_{0x}\rVert_{\rm HS}^2=\frac1M\sum_{x\in\Z^3}\E\lVert\Phi_{-x,0}\rVert_{\rm HS}^2=\lVert\Phi\rVert_{\rm av}^2\,.
\end{equation*}
In the second equality we translated by~$-x$ in each summand. Consequently, for three such operators with~$\lVert\Phi_j\rVert\le b_j$ almost surely for deterministic~$b_j$,~$j=1,2$,
\begin{equation}
\label{e.increments.product}
\lVert\Phi_1\Phi\Phi_2\rVert_{\rm av}\le b_1b_2\lVert\Phi\rVert_{\rm av}\,.
\end{equation}
Indeed, the bound for multiplication on the left holds column by column, and the bound on the right follows by taking adjoints. This argument allows the factors to depend on the same sample.

\smallskip

\emph{Step 3.} Let~$\zeta$ be a smooth function on~$\R^3$, equal to one on the unit ball and zero outside the ball of radius two, with~$0\le\zeta\le1$. For an operator~$\Phi$ let
\begin{equation*}
(\Phi_{\le R})_{xy}\coloneqq\zeta((x-y)/R)\Phi_{xy}\,.
\end{equation*}
Then~$\lVert\Phi_{\le R}\rVert\le(2\pi)^{-3}\lVert\hat\zeta\rVert_{L^1}\lVert\Phi\rVert$. Indeed, Fourier inversion expresses the cutoff as an integral of unitary conjugations by the characters~$x\mapsto e^{\ii\xi\cdot x/R}$,~$\xi\in\R^3$, against~$(2\pi)^{-3}\hat\zeta(\xi)\,d\xi$.

Suppose~$\lvert u\rvert\ge\delta^{-1}$. Choose a smooth real profile equal to one on~$\supp\chi$ and supported in a fixed small neighborhood of it, so that the corresponding filter~$F_0$ at the same center and width still has a positive bulk margin. For~$v$ between~$0$ and~$u$, let
\begin{equation*}
\Phi_1\coloneqq e^{-\ii(u-v)H}F_0(H)\,,\qquad \Phi_2\coloneqq e^{-\ii vH}F(H)\,,\qquad e^{-\ii uH}F(H)=\Phi_1\Phi_2\,.
\end{equation*}
The product~$(\Phi_1)_{\le R}(\Phi_2)_{\le R}$ vanishes at distances greater than~$4R$. Replacing first the left factor and then the right, we obtain from~\eqref{e.increments.product} and the uniform operator bound for the cutoff
\begin{equation*}
\bigl\lVert\Phi_1\Phi_2-(\Phi_1)_{\le R}(\Phi_2)_{\le R}\bigr\rVert_{\rm av}\le C\bigl(\lVert\Phi_1-(\Phi_1)_{\le R}\rVert_{\rm av}+\lVert\Phi_2-(\Phi_2)_{\le R}\rVert_{\rm av}\bigr)\,.
\end{equation*}
For every~$v$, the square of the norm on the left dominates the tail in~\eqref{e.increments.tail}. Each difference on the right is supported at distances greater than~$R$. Squaring and averaging in~$v$, we obtain from~\eqref{e.increments.average} with~$T'=\lvert u\rvert$ a bound of~$C\delta\lvert u\rvert^{k+1/2}R^{-2k}$, for either sign of~$u$. Unitarity and~\eqref{e.increments.multiplier} at order zero give the bound~$C\delta$ for the whole column.

For~$\lvert u\rvert\le\delta^{-1}$ we apply~\eqref{e.increments.multiplier} directly to the profiles~$e^{-\ii u\delta\theta}\chi(\theta)$ and~$(e^{-\ii u\delta\theta}-1)\chi(\theta)$ after removing the common phase~$e^{-\ii uE}$. Their~$C^{k+4}$ norms are bounded by~$C$ and~$C\lvert u\rvert\delta$, respectively. This gives both estimates, using also order zero for the whole column and the supremum norm for the operator bound.
\end{proof}

Taking~\eqref{e.increments.tail} at order~$k+1$ and summing over dyadic annuli beyond~$4\sqrt{T_u}$, we obtain
\begin{equation*}
\E\frac1M\sum_{x\in\Z^3}(1+\lvert x-x_0\rvert)^{2k}\bigl\lVert(e^{-\ii uH}F(H))_{xx_0}\bigr\rVert_{\rm HS}^2\le C\delta T_u^{k+\nf12}\,.
\end{equation*}
Indeed, the ball contributes at most~$C\delta T_u^k$ by unitarity, and the annulus with inner radius~$2^{j+2}\sqrt{T_u}$ contributes at most~$C\delta T_u^{k+1/2}2^{-2j}$.

\subsection{Increments of the position character}

Let~$\Psi_q$ denote multiplication by~$e^{\ii q\cdot x/r}$ in~\eqref{e.Upsilon}. The variation of this function over a distance~$R$ is at most~$\lvert q\rvert R/r$. We use this bound twice on each annulus, in operator norm and in the mean square of a column. The latter estimate also gives decay for large~$R$. Taking the higher moments before summing the annuli gives the power of the time increment needed for uniformity in~\eqref{e.Upsilon}.

\begin{lemma}
\label{l.increments.character}
Under~\ref{a.C1}--\ref{a.C3} and~\ref{a.H}, take two admissible filters as in~\eqref{e.Upsilon} with~$0<\delta\le1$. Let~$\psi_1,\psi_2$ be fixed unit vectors supported at~$x_0,y_0$, respectively, and~$\Omega$ an event on which~$\lVert F_j(H)\psi_j\rVert^2\le \mathcal K\delta$ for~$j=1,2$, with~$\mathcal K\ge1$. For every integer~$m_2\ge1$, all sufficiently large~$M$,~$r\ge2$,~$q\in\R^3$ and~$t,t'\in\R$,
\begin{equation}
\label{e.increments.character}
\E\one_\Omega\bigl\lvert\langle\psi_1,(\Upsilon_q(t')-\Upsilon_q(t))\psi_2\rangle\bigr\rvert^{2m_2}\le C \mathcal K^{2m_2}\lvert q\rvert^{2m_2}\lvert t'-t\rvert^{m_2}\sqrt{T_u}\,,\qquad u=r^2(t'-t)\,.
\end{equation}
\end{lemma}

\begin{proof}
\emph{Step 1.} We write the difference as a commutator. Let~$u=r^2(t'-t)$ and
\begin{equation*}
w_1\coloneqq e^{-\ii r^2t'H}F_1(H)\psi_1\,,\qquad w_2\coloneqq e^{-\ii r^2tH}F_2(H)\psi_2\,.
\end{equation*}
Since~$e^{-\ii uH}$ carries the evolution at~$t$ to that at~$t'$, we have
\begin{equation*}
\langle\psi_1,(\Upsilon_q(t')-\Upsilon_q(t))\psi_2\rangle=\delta^{-1}\bigl\langle w_1,[\Psi_q,e^{-\ii uH}]w_2\bigr\rangle\,.
\end{equation*}
Choose a real smooth cutoff equal to one on~$\supp\chi_1\cup\supp\chi_2$ and supported in a neighborhood smaller than the bulk margin. Let~$F_0$ be the filter given by this cutoff at~$E,\delta$. We may replace~$e^{-\ii uH}$ in the commutator by
\begin{equation*}
\Phi\coloneqq\bigl(e^{-\ii uH}-\one_{\{\lvert u\rvert\delta\le1\}}e^{-\ii uE}\Id\bigr)F_0(H)\,.
\end{equation*}
Indeed, in the first term~$F_0(H)$ acts on~$w_2$, and in the second it commutes with the evolution and acts on~$w_1$ by adjunction. Both vectors are unchanged, so the scalar terms cancel. Let~$\iota_u\coloneqq\min(1,\lvert u\rvert\delta)$. By Lemma~\ref{l.increments.time},~$\lVert\Phi\rVert\le C\iota_u$ and~\eqref{e.increments.tail} holds for~$\Phi$ with the factor~$\iota_u^2$. For the whole column the corresponding bound is~$C\delta \iota_u^2$, by~\eqref{e.increments.multiplier} at order zero for the short-time difference and by unitarity at longer times.

\smallskip

\emph{Step 2.} For dyadic~$R=2^j$,~$j\ge0$, let~$\Phi_R\coloneqq\Phi_{\le R}-\Phi_{\le R/2}$ with the distance cutoff in the proof of Lemma~\ref{l.increments.time}, omitting the second term for~$R=1$. The sum of the~$\Phi_R$ converges strongly to~$\Phi$, since the partial sums are uniformly bounded and converge on finitely supported vectors by dominated convergence on each column. For every such~$R$ we have
\begin{equation}
\label{e.increments.operator}
\bigl\lVert[\Psi_q,\Phi_R]\bigr\rVert\le C \iota_u\frac{\lvert q\rvert R}{r}\,,
\end{equation}
and, for every fixed integer~$k\ge1$ with~$M$ sufficiently large,
\begin{equation}
\label{e.increments.square}
\bigl\lVert[\Psi_q,\Phi_R]\bigr\rVert_{\rm av}^2\le C\delta \iota_u^2\Bigl(\frac{\lvert q\rvert R}{r}\Bigr)^2\min\bigl\{1,\sqrt{T_u}(\sqrt{T_u}/R)^{2k}\bigr\}\,.
\end{equation}
To see~\eqref{e.increments.operator}, multiply the commutator on the right by~$\Psi_q^*$. Its blocks are those of~$\Phi$ multiplied, at~$\xi=(x-y)/R$, by~$(e^{\ii Rq\cdot\xi/r}-1)(\zeta(\xi)-\zeta(2\xi))$, omitting~$\zeta(2\xi)$ for~$R=1$. The Fourier transform of this multiplier is a difference of translates. Its~$L^1$ norm is bounded by~$\lvert q\rvert R/r$ times the~$L^1$ norm of the gradient of the Fourier transform of the cutoff. The conjugation formula used for~$\Phi_{\le R}$ proves the operator bound. For~\eqref{e.increments.square} we use the pointwise difference bound~$2\lvert q\rvert R/r$ on the support of the multiplier and the column estimate beyond distance~$R/2$, using the whole column when~$R<8$.

\smallskip

\emph{Step 3.} Let~$Y_R\coloneqq\delta^{-1}\langle w_1,[\Psi_q,\Phi_R]w_2\rangle$. On~$\Omega$ we have~$\lvert Y_R\rvert\le \mathcal K\lVert[\Psi_q,\Phi_R]\rVert$. For the second moment we use only the bound on~$\lVert w_1\rVert$ and then drop the indicator. We get
\begin{equation*}
\E\one_\Omega\lvert Y_R\rvert^2\le\frac{\mathcal K}{\delta}\E\bigl\lVert[\Psi_q,\Phi_R]e^{-\ii r^2tH}F_2(H)\psi_2\bigr\rVert^2\le\frac{C\mathcal K M}{\delta}\bigl\lVert[\Psi_q,\Phi_R]\bigr\rVert_{\rm av}^2\,.
\end{equation*}
For the last inequality we bounded the square on~$\psi_2$ by the sum over the orbital basis at~$y_0$ and used~\eqref{e.increments.product} on the right. The commutator transforms by the character of~$\Psi_q$, while~$e^{-\ii r^2tH}F_2(H)$ is translation covariant. No invariance of~$\Omega$ is required.

Using~\eqref{e.increments.operator} for the other~$2m_2-2$ factors and~\eqref{e.increments.square} for the second moment yields
\begin{equation*}
\bigl\lVert\one_\Omega Y_R\bigr\rVert_{L^{2m_2}}\le C\mathcal K \iota_u\frac{\lvert q\rvert R}{r}\min\bigl\{1,T_u^{1/(4m_2)}(\sqrt{T_u}/R)^{k/m_2}\bigr\}\,.
\end{equation*}
Choose~$k>m_2$. The sum over dyadic~$R\le\sqrt{T_u}$ is bounded by~$C\mathcal K\iota_u\lvert q\rvert\sqrt{T_u}/r$. The sum over larger radii has this bound times~$T_u^{1/(4m_2)}$, since the ratio of successive upper bounds is~$2^{1-k/m_2}<1$. Since~$\iota_u\sqrt{T_u}\le\sqrt{\lvert u\rvert}$ also when~$\lvert u\rvert\delta\le1$, and~$T_u\ge1$, the triangle inequality gives~\eqref{e.increments.character}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{p.tails}]
It suffices to take~$N\ge0$. We first prove the estimates at integer~$r$, allowing~$\lvert q\rvert\le2r^{\nu_{\rm t}/20}$ and starting the tail at~$\frac12r^{1+\varepsilon}$ with right side~$2^{-m}\delta r^{-N}$. The mesh for the tail will depend on the distance to the initial site. The resulting bound with weight of order two will allow us to interpolate in~$q$ on the whole lattice.

\smallskip

\emph{Step 1.} We estimate the tail for one profile, uniformly in~$E,\delta,t$ and~$x_0$. We may discard the identically zero profile for this estimate, so the admissible centers lie in a bounded interval. On each annulus~$R<\lvert x-x_0\rvert\le2R$, with~$R=2^j r^{1+\varepsilon}/2$,~$j\ge0$, we require
\begin{equation}
\label{e.increments.shell}
\sum_{R<\lvert x-x_0\rvert\le2R}\bigl\lVert(e^{-\ii r^2tH}F(H))_{xx_0}\bigr\rVert_{\rm HS}^2\le c_m\delta r^{-N}(r/R)^{m+1}\,.
\end{equation}
Multiplying by~$(1+2R/r)^m$ and summing gives the desired bound for small enough~$c_m$. Since~$T_{r^2t}\le (1+T)r^2$, estimate~\eqref{e.increments.tail} at radius~$R/4$ and Markov's inequality bound the failure probability at a single point, even with~$c_m$ divided by four, by
\begin{equation*}
Cr^{N+1}(r/R)^{2k-m-1}\,.
\end{equation*}
The factor~$\delta$ has canceled. By the spectral theorem the column restricted to the annulus is Lipschitz in~$(E,\delta,t)$ in Hilbert--Schmidt norm, with constant~$Cr^2$ independent of~$R$. Indeed, a derivative of the filter in~$E$ or~$\delta$ gives at most~$C/\delta$, and the time derivative on its spectral support gives at most~$Cr^2$. The support remains bounded even along segments between admissible parameters.

Take a mesh of spacing~$(rR)^{-b}$ in the admissible set, choosing one point in each occupied mesh cube, where~$b>10(1+m+N)$. The interpolation error~$Cr^2(rR)^{-b}$ is smaller than one quarter of the square root of the right side of~\eqref{e.increments.shell} for large~$r$, uniformly in~$R$, since~$\delta\ge r^{-2}$. The relative change of~$\delta$ on a mesh cube tends to zero as well. There are at most~$C(rR)^{3b}$ points and~$Cr^3$ initial sites. Thus the failure probability for the annulus is at most
\begin{equation*}
Cr^{N+4+6b}(r/R)^{2k-m-1-3b}\,.
\end{equation*}
For~$\varepsilon(2k-m-1-3b)>D+N+4+6b$ the sum over~$j$ is at most~$Cr^{-D}$. We include this estimate also for~$(\varepsilon,m,N)=(1,2,10)$, with its own mesh, for every profile in the list.

\smallskip

\emph{Step 2.} We next control the size of the two filtered inputs. Let~$\Omega$ be the event that
\begin{equation*}
\max_{\lvert x_0\rvert\le C_0r}\sup_{\lambda\in I}\bigl\lVert[\Im G^\infty]_{x_0x_0}(\lambda+\ii0)\bigr\rVert\le r^{\nu_{\rm t}/100}\,.
\end{equation*}
For every fixed integer~$m_1\ge1$, the first bound of~\eqref{e.moments} in Proposition~\ref{p.positivity} and Markov's inequality at the~$O(r^3)$ sites give~$\P(\Omega^c)\le Cr^{3-m_1\nu_{\rm t}/100}$ for large enough~$M$. By the density formula in Lemma~\ref{l.M10.density}, on~$\Omega$ every unit vector~$\psi$ at one of these sites satisfies
\begin{equation*}
\lVert F(H)\psi\rVert^2\le\frac{r^{\nu_{\rm t}/100}}{\pi}\int_\R\lvert F(\lambda)\rvert^2\,d\lambda\le C\delta r^{\nu_{\rm t}/100}\,.
\end{equation*}
This is the event required in Lemma~\ref{l.increments.character} with~$\mathcal K=Cr^{\nu_{\rm t}/100}$.

\smallskip

\emph{Step 3.} We interpolate the increment. For~$E,\delta,t,t'$ the spectral theorem gives a Lipschitz constant~$Cr^4$ in operator norm, including the derivative of~$\delta^{-1}$. For~$q$ we estimate the variation on a filtered column. On~$\lvert x-x_0\rvert\le r^2$ the factor~$\lvert x\rvert/r$ is at most~$C r$. Beyond this distance its square is bounded by~$C(1+\lvert x-x_0\rvert/r)^2$, so Step~1 with~$(1,2,10)$ gives
\begin{equation*}
\sum_{x\in\Z^3}\frac{\lvert x\rvert^2}{r^2}\bigl\lVert(e^{-\ii r^2tH}F(H))_{xx_0}\bigr\rVert_{\rm HS}^2\le C(r^2+\delta r^{-10})\,.
\end{equation*}
By Cauchy--Schwarz the Lipschitz constant of each block in~$q$ is at most~$Cr/\delta\le Cr^3$.

Use a mesh of spacing~$r^{-8}$ in the admissible set of~$(E,\delta,t,t',q)$, taking a point of the set in each occupied cube. We may omit pairs containing a zero profile. There are at most~$Cr^{57}$ points since~$q$ has three coordinates. For each of the~$O(r^6)$ site pairs test the~$M^2$ pairs of orbital basis vectors. At each point and for each test, Lemma~\ref{l.increments.character} with~$T_u\le r^2$ and Markov's inequality bound the probability that~$\Omega$ holds and the absolute increment exceeds~$r^{-\nu_{\rm t}/3}/(2M)$ by
\begin{equation*}
C r^{1-2m_2\nu_{\rm t}(1/2-1/20-1/100-1/3)}\le C r^{1-m_2\nu_{\rm t}/5}\,.
\end{equation*}
The operator norm of a block is at most~$M$ times its largest absolute entry, and the interpolation error is at most~$Cr^{-4}$.

The choices for the two meshes can thus be made in the following order. After fixing their spacings, take integers~$m_1,m_2$ and then~$k$ satisfying, for both tail estimates,
\begin{equation*}
\min(m_1/100,m_2/5)\nu_{\rm t}>D+64\,,\qquad k>m_2\,,\qquad \varepsilon(2k-m-1-3b)>D+N+4+6b\,.
\end{equation*}
The union of the exceptional events over the finite list and the meshes has probability at most~$C(D,M)r^{-D}$. These orders are independent of the ratio of the lengths in Theorem~\ref{t.induction}. We include in its run the further family of Proposition~\ref{p.longprofile} with~$q_1=2k+6$ and order~$q\ge\max(q_*,k+4)$ to include the full spatial moment, then fix the confidences for~\eqref{e.increments.resolvent} and~\eqref{e.moments}, and finally~$M_0$. Thus the orders chosen for~$D$ do not enter the exponents of the comparison of the filtered laws.

\smallskip

\emph{Step 4.} For real~$r$ let~$r'=\lceil r\rceil$. Use the estimates at~$r'$ with the same~$E,\delta$ and with
\begin{equation*}
(t,t',q)\longmapsto\bigl((r/r')^2t,(r/r')^2t',(r'/r)q\bigr)\,.
\end{equation*}
This leaves both physical times and the character unchanged. We have~$\delta\ge(r')^{-2}$ and~$(r/r')^2r^{-\nu_{\rm t}}\le(r')^{-\nu_{\rm t}}$, and the new frequency has norm at most~$2(r')^{\nu_{\rm t}/20}$. For large~$r$ we have~$r^{1+\varepsilon}\ge\frac12(r')^{1+\varepsilon}$ and the weight increases by a factor at most~$2^m$ on returning to~$r$. The two estimates at~$r'$ therefore give the increment bound and~\eqref{e.tails} at~$r$.
\end{proof}
\section{Filters at two sites}
\label{s.M17}

We consider the position observable between two sites~$x$ and~$y$ which may be a distance of order~$r$ apart. For a bounded real filter~$F$ and a bounded test~$f$ on~$\R^3$, its block is
\begin{equation*}
(F_t^*f_rF_t)_{xy}\,,\qquad F_t\coloneqq e^{-\ii r^2tH}F(H)\,,\qquad f_r(x)\coloneqq f(x/r)\,.
\end{equation*}
We compare narrow filters with the heat flow through the rows of Section~\ref{s.M13}, and obtain wider filters by averaging narrow ones over their center.

\smallskip

Throughout this section we assume~\ref{a.C1}--\ref{a.C3} and~\ref{a.H}. As in Section~\ref{s.M13}, the bulk intervals of a statement and of its proof lie in~$I_0$, and the structural parameters and the exponents~$\nu_1,\nu_2,\sigma,\beta$ are those fixed there. Constants~$C$ and~$c$ may change from line to line and depend on the law of~$\mathbf c$, the bulk intervals and the fixed data of the statement. In a high-probability assertion the constant~$C$ of Definition~\ref{d.level} may also depend on~$M$. All estimates in a window~$J^{200}\leq r\leq J^{200B}$ are uniform in the level~$j$ with~$J=J_j$.

\subsection{Wide filters}

We first state the estimate for wide filters, used for Proposition~\ref{p.evolution}. For the character~$f(u)=e^{\ii q\cdot u}$,~$q\in\R^3$, we have~$F_{1,t}^*f_rF_{2,t}=\delta\Upsilon_q(t)$ in the notation of~\eqref{e.Upsilon}, where~$F_{i,t}\coloneqq e^{-\ii r^2tH}F_i(H)$.

\begin{proposition}[Wide filters at two sites]
\label{p.blocks}
Fix~$T,\Csupp>0$, a compact interval~$I^0\subset(-2,2)$ and a finite list of real functions in~$C^\infty_c(\R)$. A center and a width~$(E,\delta)$ are admissible for a pair from the list if~$r^{-2+\beta}\leq\delta\leq1$ and~$E+\delta(\supp\chi_1\cup\supp\chi_2)\subset I^0$. With high probability, simultaneously for ordered pairs from the list, admissible~$(E,\delta)$,~$\lvert t\rvert\leq T$,~$\lvert q\rvert\leq r^{\beta/80}$ and~$\lvert x\rvert,\lvert y\rvert\leq\Csupp r$,
\begin{equation}
\label{e.blocks}
\Bigl\lVert\delta\,\Upsilon_q(t)_{xy}-\frac{e^{\ii q\cdot x/r}}\pi\int_\R F_1(\lambda)F_2(\lambda)e^{-\lvert t\rvert q\cdot\DM(\lambda)q}\,[\Im G^\infty]_{xy}(\lambda+\ii0)\,d\lambda\Bigr\rVert\leq\delta r^{-\beta/16}\,.
\end{equation}
\end{proposition}

The integral in~\eqref{e.blocks} is over~$\supp F_1\cap\supp F_2$. At~$q=0$ the two terms agree by Lemma~\ref{l.M10.density} and polarization. The estimate for~$q\ne0$ will follow by averaging a comparison at a smaller width.

\subsection{From the resolvent to the heat flow}
\label{ss.M16.inversion}
\smallskip

Let~$\eta>0$. For a smooth compactly supported test~$f$ on~$\R^3$, let~$\Psi_f^\pm(\theta,\theta')$ denote the value of the resolvent average~\eqref{e.rowsetup} at a point~$u\in\R^3$ for
\begin{equation*}
r^2\Delta=r^2\eta\mp\frac{\ii r^2\delta}2(\theta-\theta')\,.
\end{equation*}
In the first case the upper spectral parameter is~$E+\delta\theta+\ii\eta$ and the lower one is~$E+\delta\theta'-\ii\eta$. In the second the real parts are interchanged. For~$t'\ge0$, let
\begin{equation*}
h_f(t')\coloneqq\bigl(\Nlaw(0,2t'\DMJ(E))*f\bigr)(u)\,.
\end{equation*}

\begin{lemma}[Time inversion]
\label{l.M16.inversion}
Let~$w_1,w_2$ be smooth compactly supported vector functions of~$\theta$ with transforms~$\hat w_k(\omega)=\int e^{-\ii\omega\theta}w_k(\theta)\,d\theta$. For every matrix~$T$ pairing their values,~$\delta>0$ and~$t\in\R$,
\begin{multline}
\label{e.M16.inversion}
\frac{\delta^2r^2}{4\pi^2}\iint e^{\ii r^2\delta t(\theta'-\theta)}\langle w_2(\theta'),Tw_1(\theta)\rangle\bigl(\Psi_f^++\Psi_f^-\bigr)(\theta,\theta')\,d\theta\,d\theta'
\\
=\frac{\delta}{2\pi^2}\int e^{-2r^2\eta\lvert t-\omega/(r^2\delta)\rvert}h_f(\lvert t-\omega/(r^2\delta)\rvert)\langle\hat w_2(\omega),T\hat w_1(\omega)\rangle\,d\omega\,.
\end{multline}
\end{lemma}

\begin{proof}
The Laplace transform of the heat flow gives
\begin{equation*}
\Psi_f^\pm(\theta,\theta')=2\int_0^\infty e^{-2r^2\eta t'\,\pm\,\ii r^2\delta(\theta-\theta')t'}h_f(t')\,dt'\,.
\end{equation*}
Indeed, the Fourier multiplier of the right side at~$\xi\in\R^3$ is~$(r^2\Delta+\frac12\xi^{\mathrm t}\DMJ(E)\xi)^{-1}$. The two factors of~$\frac12$, in the spatial operator and in the imaginary part of~$r^2\Delta$, give the covariance~$2t'\DMJ(E)$ at precisely the time~$t'$ in the phase.

\smallskip

The integrals are absolutely convergent since~$\eta>0$. For~$\Psi_f^+$ the product of the phases is~$e^{-\ii r^2\delta(t-t')\theta}e^{\ii r^2\delta(t-t')\theta'}$. Integration in~$\theta,\theta'$ gives the pairing of the transforms at~$\omega=r^2\delta(t-t')$, which covers~$\omega<r^2\delta t$. For~$\Psi_f^-$ the frequency is~$\omega=r^2\delta(t+t')$, which covers~$\omega>r^2\delta t$. In both cases~$t'=\lvert t-\omega/(r^2\delta)\rvert$, and the change of variables gives~$\delta^2r^2\cdot2/(4\pi^2r^2\delta)=\delta/(2\pi^2)$.
\end{proof}

The replacement of~$\DMJ(E)$ by~$\DM(E)$ must be uniform even as the time in the heat flow tends to zero. At a common time the dilation of the two Gaussians is the same.

\begin{lemma}[Comparison of Gaussian laws]
\label{l.M16.gaussian}
Let~$\Sigma,\Sigma'$ be symmetric matrices with eigenvalues in a fixed compact subinterval of~$(0,\infty)$. For every~$u\ge0$ and every Borel function~$f$ with~$\lVert f\rVert_\infty\le1$,
\begin{equation}
\label{e.M16.gaussian}
\Bigl\lvert\int f\,d\bigl(\Nlaw(0,2u\Sigma)-\Nlaw(0,2u\Sigma')\bigr)\Bigr\rvert\le C\lVert\Sigma-\Sigma'\rVert\,.
\end{equation}
The two laws can be coupled with root mean square distance at most~$C\sqrt u\lVert\Sigma-\Sigma'\rVert$.
\end{lemma}

\begin{proof}
For~$u>0$ dilate by~$u^{-\nf12}$ and differentiate the Gaussian density along the segment from~$\Sigma$ to~$\Sigma'$. At each point of the segment, the absolute value of the derivative is bounded by the density there times~$C(1+\lvert x\rvert^2)\lVert\Sigma-\Sigma'\rVert$. Integration gives~\eqref{e.M16.gaussian}. At~$u=0$ both laws are~$\delta_0$. For the coupling, multiply the same standard Gaussian vector by the two positive square roots of the covariances. The square root is Lipschitz on the given set of matrices, since
\begin{equation*}
\sqrt\Sigma-\sqrt{\Sigma'}=\int_0^\infty e^{-u\sqrt\Sigma}(\Sigma-\Sigma')e^{-u\sqrt{\Sigma'}}\,du\,,
\end{equation*}
as one sees by differentiating~$e^{-u\sqrt\Sigma}(\sqrt\Sigma-\sqrt{\Sigma'})e^{-u\sqrt{\Sigma'}}$.
\end{proof}

\subsection{Two sites at a narrow width}
\label{ss.M17.narrow}

We derive the block estimate before normalizing the filtered states. Polarizing a comparison for local preparations of fixed radius would only give blocks between sites in a common ball of that radius. Proposition~\ref{p.rowslattice} allows arbitrary separation of the two sites in the input ball. For both orders of the spectral parameters, it evaluates the solution~$\Psi_f$ of~\eqref{e.rowsetup} at the left site~$x$. This gives the same spatial convolution in the two integrals which make up the time spread. We write~$\hat\chi(\omega)\coloneqq\int_\R e^{-\ii\omega\theta}\chi(\theta)\,d\theta$.

\begin{proposition}[Narrow filters at two sites]
\label{p.narrow}
Fix a bulk interval~$I$,~$\Csupp>0$,~$k\geq1$, a finite list of real functions in~$C^\infty_c((-1,1))$, and at each scale~$r$ a deterministic list of at most~$r^k$ real smooth functions~$f$ on~$\R^3$ with~$\lVert f\rVert_\infty\leq1$,~$\supp f\subset\{\lvert u\rvert\leq3J^\sigma\}$ and~$\lVert f\rVert_{C^{12}}\leq J^{12\sigma}$; add~$f\equiv1$. With high probability, simultaneously for~$E\in I$,~$J^{-\sigma}\leq r^2\delta\leq J^\sigma$,~$\lvert t\rvert\leq J^\sigma$, ordered pairs~$(\chi_1,\chi_2)$ from the list, the listed~$f$ and~$\lvert x\rvert,\lvert y\rvert\leq\Csupp r$,
\begin{equation*}
\Bigl\lVert\bigl(F_1(H)e^{\ii r^2tH}f_re^{-\ii r^2tH}F_2(H)\bigr)_{xy}-\frac\delta{2\pi^2}\int_\R\overline{\hat\chi_1(\omega)}\hat\chi_2(\omega)\,u_f(\omega)\,d\omega\,[\Im G^\infty]_{xy}(E+\ii0)\Bigr\rVert\leq\delta J^{-150\sigma}\,,
\end{equation*}
where~$u_f(\omega)\coloneqq\bigl(\Nlaw(0,2\lvert t-\omega/(r^2\delta)\rvert\DM(E))*f\bigr)(x/r)$.
\end{proposition}

\begin{proof}
Let~$I'$ be a bulk interval containing~$I$ in its interior. We work on the events of Proposition~\ref{p.rowslattice}, of Proposition~\ref{p.boundary} at~$J$ on~$I'$ with confidence~$1200B$ for each source~$\lvert x\rvert\leq\Csupp r$, of~\eqref{e.lag} with~$l=0$, and of Lemma~\ref{l.M10.density} on~$I'$. Since~$r<J^{200B}$, they fail with probability at most~$Cr^{-3}$.

\smallskip

\emph{Step 1.} Let~$\eta\coloneqq r^{-2}J^{-\nf{\nu_1}{2}}$. For a unit vector~$\psi_1$ at~$y$, the Poisson approximation gives
\begin{equation}
\label{e.M17.poisson}
\Bigl\lVert e^{\ii r^2tE}F_{2,t}\psi_1-\frac\delta\pi\int_\R e^{-\ii r^2\delta t\theta}\chi_2(\theta)\Im G^\infty(E+\delta\theta+\ii\eta)\psi_1\,d\theta\Bigr\rVert\leq C(\delta L^{\nu_0})^{\nf{1}{2}}J^{-\nf{\nu_1}{4}+\nf{\sigma}{2}}\,.
\end{equation}
Indeed, the integral is the convolution of~$\chi_2(\theta)e^{-\ii r^2\delta t\theta}$ with the Poisson kernel of width~$\nf\eta\delta$, evaluated at~$(H-E)/\delta$. At~$\theta'$ the pointwise error is at most
\begin{equation*}
\frac{C}{1+\lvert\theta'\rvert}\bigl(J^{-\nf{\nu_1}{2}}((r^2\delta)^{-1}+\lvert t\rvert)\bigr)^{\nf{1}{2}}\,.
\end{equation*}
For~$\lvert\theta'\rvert\leq2$ this follows by integrating the bound~$C(1+r^2\delta\lvert t\rvert)^{\nf{1}{2}}\lvert\theta-\theta'\rvert^{\nf{1}{2}}$ on the difference. Outside this interval the convolution is at most~$C(\eta/\delta)\lvert\theta'\rvert^{-2}$ by the support of~$\chi_2$. To pass to the vector norm, we use
\begin{equation*}
\int_\R\frac{\mu_{\psi_1}(d\lambda)}{1+((\lambda-E)/\delta)^2}=\delta\bigl\langle\psi_1,\Im G^\infty(E+\ii\delta)\psi_1\bigr\rangle\leq C\delta L^{\nu_0}\,,
\end{equation*}
by~\eqref{e.boundary} and~\eqref{e.lag}, since~$\delta\leq J^{\sigma-400}$. This proves~\eqref{e.M17.poisson} and bounds both vector norms there by~$C(\delta L^{\nu_0})^{\nf{1}{2}}$. The scalar phase cancels from the pairing with the analogous vector for~$\chi_1$ and a unit vector~$\psi_2$ at~$x$.

\smallskip

\emph{Step 2.} For a listed test other than~$1$, expand both imaginary parts as differences of resolvents divided by~$2\ii$. In the pairing the two parameters have the form
\begin{equation*}
z_1=E+\delta\theta\pm\ii\eta\,,\qquad z_2=E+\delta\theta'\pm\ii\eta\,,\qquad \lvert\theta\rvert,\lvert\theta'\rvert\leq1\,.
\end{equation*}
Each pair of opposite signs has coefficient~$\frac14$ and each pair of equal signs has coefficient~$-\frac14$. The sum of the two real offsets in absolute value is at most~$2\delta\leq J^{\nu_1}r^{-2}$ and~$r^2\eta=J^{-\nf{\nu_1}{2}}$. Since~$12\sigma<\nu_1$, the support radii and~$C^{12}$ norms of the tests are at most~$J^{\nu_1}$. Thus Proposition~\ref{p.rowslattice} holds throughout both integrals. The equal signs give zero main term. The integrated error for all four pairs is at most
\begin{equation*}
C\delta^2r^2J^{-\nf{\nu_2}{10}}\leq C\delta J^{\sigma-\nf{\nu_2}{10}}\,.
\end{equation*}
By Lemma~\ref{l.M16.inversion} at~$u=x/r$, with~$w_2=\chi_1\psi_2$ and~$w_1=\chi_2\psi_1$, the two main terms sum to the block~$[\Im G^\infty]_{xy}(E+\ii0)$, paired with~$\psi_2,\psi_1$, multiplied by
\begin{equation*}
\frac{\delta}{2\pi^2}\int_\R\overline{\hat\chi_1(\omega)}\hat\chi_2(\omega)e^{-2r^2\eta\lvert t-\omega/(r^2\delta)\rvert}\bigl(\Nlaw(0,2\lvert t-\omega/(r^2\delta)\rvert\DMJ(E))*f\bigr)(x/r)\,d\omega\,.
\end{equation*}
Dropping the exponential uses the first absolute moment of~$\hat\chi_1\hat\chi_2$. Replacing~$\DMJ(E)$ by~$\DM(E)$ uses~\eqref{e.limit} and Lemma~\ref{l.M16.gaussian}, with the ellipticity from~\eqref{e.homog} and~\eqref{e.limit}. Together with the errors of Steps~1 and~2, the error in the proposition is bounded by
\begin{equation*}
C\delta L^{\nu_0}\bigl(J^{-\nf{\nu_1}{4}+\nf{\sigma}{2}}+J^{\sigma-\nf{\nu_2}{10}}+J^{-\nf{\nu_1}{2}+\sigma}+J^{-201\sigma}\bigr)\leq C\delta J^{-200\sigma}\leq\delta J^{-150\sigma}\,,
\end{equation*}
by the choice of~$\sigma$. We used~$L^{\nu_0}\leq J^{\nf{\sigma}{10^5}}$ from~\eqref{e.lag.powers}.

\smallskip

\emph{Step 3.} For the constant test, the spectral theorem and Lemma~\ref{l.M10.density} on~$I'$ give directly
\begin{equation*}
(F_{1,t}^*F_{2,t})_{xy}=\frac{\delta}{\pi}\int_{-1}^1\chi_1(\theta)\chi_2(\theta)[\Im G^\infty]_{xy}(E+\delta\theta+\ii0)\,d\theta\,.
\end{equation*}
In the integrand we can replace the block by its value at~$E$ with error at most~$C(J^{-\nf{1}{4}}+J^{24}\delta)$. Indeed, apply~\eqref{e.boundary} at~$J$ to both energies and use the resolvent identity at imaginary part~$J^{-12}$. This proves the estimate for~$1$, since~$u_1\equiv1$,~$\int\chi_1\chi_2=(2\pi)^{-1}\int\overline{\hat\chi_1}\hat\chi_2$ and~$150\sigma<\nf14$.
\end{proof}

\subsection{Blocks of wide filters}
\label{ss.M17.wide}

\begin{proof}[Proof of Proposition~\ref{p.blocks}]
We average the two-site estimate of Proposition~\ref{p.narrow} over the center of an auxiliary filter. The width of this filter must be small compared with~$\delta$ and large compared with~$r^{-2}$. The first inequality lets us replace~$F_1,F_2$ by their values at the center, and the second makes the displacement in time in the averaging formula small.

\smallskip

Let~$f$ be a nonzero real auxiliary window in~$C^\infty_c((-1,1))$, as in Proposition~\ref{p.freeze}. Choose a bulk interval~$I_F$ containing~$I^0$ in its interior. Use a larger bulk interval containing~$I_F$ in its interior for the estimates on~$I_F$. We take
\begin{equation*}
a=\beta/80\,,\qquad \delta'\coloneqq r^{-2+\nf{\beta}{2}}\,.
\end{equation*}
We have~$r^{2\beta}\leq J^{\nf{\sigma}{20}}$ and~$\nf{\delta'}{\delta}\leq r^{-\nf{\beta}{2}}$.

\smallskip

\emph{Step 1.} For all the input blocks we have
\begin{equation}
\label{e.M17.wide.sites}
\sup_{\lambda\in I_F,\,\lvert x\rvert,\lvert y\rvert\leq\Csupp r}\bigl\lVert[\Im G^\infty]_{xy}(\lambda+\ii0)\bigr\rVert\leq r^{\nf{\beta}{400}}\,.
\end{equation}
For the diagonal blocks apply Markov's inequality and Proposition~\ref{p.positivity} in~\eqref{e.moments} at an order larger than~$2400/\beta$. Sum over the input sites and use positivity to get~\eqref{e.M17.wide.sites} outside an event of probability at most~$Cr^{-3}$. Use also Proposition~\ref{p.tails} with~$D=3$ for the listed profiles and~$f$, with~$C_0=\Csupp$, margin~$\operatorname{dist}(I_F,\{\pm2\})/2$, time bound~$T+2$,~$\nu_{\rm t}=\nf\beta4$,~$\varepsilon=\beta$,~$m=0$ and~$N=10$. The support margins are positive by the choice of~$I_F$ and its enlargement. We take the threshold on~$M$ large enough for these moment estimates as well as the estimates on~$I_F$.

\smallskip

\emph{Step 2.} For~$\lambda\in\R$ let~$f_\lambda\coloneqq f((H-\lambda)/\delta')$. For~$\lambda\in I_F$,~$\lvert t\rvert\leq T$ and~$\lvert q\rvert\leq r^a$, we obtain, in block norm,
\begin{equation}
\label{e.M17.character}
\bigl(f_\lambda e^{\ii r^2tH}e^{\ii q\cdot x/r}e^{-\ii r^2tH}f_\lambda\bigr)_{xy}=\frac{\delta'\lVert f\rVert_2^2}{\pi}e^{\ii q\cdot x/r-\lvert t\rvert q\cdot\DM(\lambda)q}[\Im G^\infty]_{xy}(\lambda+\ii0)+O(\delta'r^{-\nf{\beta}{8}})\,.
\end{equation}
Indeed,~$1\leq r^2\delta'\leq J^\sigma$. Multiply the character by a smooth cutoff between zero and one, equal to one on the ball of radius~$J^\sigma/2$ and supported in the ball of radius~$J^\sigma$. The real and imaginary parts are tests of Proposition~\ref{p.narrow}, since their~$C^{12}$ norms are at most~$C(1+\lvert q\rvert)^{12}\leq J^{12\sigma}$. Use Proposition~\ref{p.narrow} on~$I_F$ with profile~$f$ at the points of a frequency mesh of spacing~$r^{-10}$. The mesh has at most~$Cr^{31}$ points, so~$k=32$ suffices, and~$T\leq J^\sigma$ for large~$r$. The variation of the test within a cell is at most~$CJ^\sigma r^{-10}$ in supremum norm. The corresponding variations on the two sides are at most this bound times~$C(1+\delta'r^{\nf{\beta}{400}})$, by the operator norm bound on~$f_\lambda$ and~\eqref{e.M17.wide.sites}.

\smallskip

The ball where the cutoff is one contains the scaled~$r^{1+\beta}$-neighborhood of each input site since~$\Csupp+r^\beta<J^\sigma/2$. By~\eqref{e.tails} at the two sites and Cauchy--Schwarz, removing the cutoff changes the block on the left by at most~$\delta'r^{-10}$. The comparison law has bounded moments of every fixed order since~$r^2\delta'\geq1$ and~$\lvert t\rvert\leq T$. Thus the error from the cutoff on the right is bounded by~$C_p\delta'r^{\nf{\beta}{400}}J^{-p\sigma}$ for each fixed~$p$. We couple the two Gaussian laws through one standard Gaussian vector. Since~$\bigl\lvert\sqrt{\lvert t-\omega/(r^2\delta')\rvert}-\sqrt{\lvert t\rvert}\bigr\rvert\leq\sqrt{\lvert\omega\rvert/(r^2\delta')}$, replacing the time spread by~$\lvert t\rvert$ changes the characteristic function by at most~$C\lvert q\rvert(\lvert\omega\rvert/(r^2\delta'))^{\nf{1}{2}}$. Integration against~$\lvert\hat f\rvert^2$ and multiplication by the block in~\eqref{e.M17.wide.sites} give an error bounded by~$C\delta'r^{\nf{\beta}{400}+a-\nf{\beta}{4}}\leq C\delta'r^{-\nf{\beta}{5}}$. These bounds and~$J^{-150\sigma}\leq r^{-300\beta}$ imply~\eqref{e.M17.character}.

\smallskip

\emph{Step 3.} Let~$\psi_1,\psi_2$ be unit vectors at~$x,y$, respectively. Proposition~\ref{p.freeze} gives for its vectors~$U^i_\lambda,W^i_\lambda$
\begin{equation}
\label{e.M17.plancherel}
\int_\R\bigl\langle U^1_\lambda,e^{\ii q\cdot x/r}U^2_\lambda\bigr\rangle\,\frac{d\lambda}{\delta'\lVert f\rVert_2^2}=\delta\int_\R\bigl\langle\psi_1,\Upsilon_q(t-\omega/(r^2\delta'))\psi_2\bigr\rangle\,\frac{\lvert\hat f(\omega)\rvert^2\,d\omega}{2\pi\lVert f\rVert_2^2}\,.
\end{equation}
For~$\lvert\omega\rvert\leq r^{\nf{\beta}{4}}$ the time shift is at most~$r^{-\nf{\beta}{4}}$. Proposition~\ref{p.tails} applies since~$a=\nf{\nu_{\rm t}}{20}$, and replacing the time by~$t$ contributes at most~$\delta r^{-\nf{\beta}{12}}$. At all times, by Lemma~\ref{l.M10.density} and~\eqref{e.M17.wide.sites},
\begin{equation*}
\lVert F_i(H)\psi_i\rVert^2\leq C r^{\nf{\beta}{400}}\int_\R F_i(\lambda)^2\,d\lambda\leq C\delta r^{\nf{\beta}{400}}\,.
\end{equation*}
Thus the contribution of the remaining frequencies is smaller than~$\delta r^{-10}$ by the rapid decay of~$\hat f$.

\smallskip

\emph{Step 4.} On the left of~\eqref{e.M17.plancherel} we replace each~$U^i_\lambda$ by~$W^i_\lambda$. Use~\eqref{e.freeze} and bound the spectral mass of~$E+\delta\supp\chi_i+[-\delta',\delta']\subset I_F$ by Lemma~\ref{l.M10.density} and~\eqref{e.M17.wide.sites}. We obtain
\begin{equation*}
\int_\R\bigl\lVert U^i_\lambda-W^i_\lambda\bigr\rVert^2\,\frac{d\lambda}{\delta'\lVert f\rVert_2^2}\leq C(\delta'/\delta)^2\mu_{\psi_i}\bigl(E+\delta\supp\chi_i+[-\delta',\delta']\bigr)\leq C(\delta'/\delta)^2\delta r^{\nf{\beta}{400}}\,.
\end{equation*}
The integrated squared norms of the original vectors equal~$\lVert F_i(H)\psi_i\rVert^2$. By Step~3 and the triangle inequality the squared norms after replacement are also bounded by~$C\delta r^{\nf{\beta}{400}}$. Cauchy--Schwarz at each end bounds the change in the pairing by~$C\delta r^{\nf{\beta}{400}-\nf{\beta}{2}}$.

\smallskip

The new integrand contains the factor~$F_1(\lambda)F_2(\lambda)$, so only~$\lambda\in I_F$ contribute. Inserting~\eqref{e.M17.character} and using~$\int\lvert F_1F_2\rvert\leq C\delta$ gives the integral in~\eqref{e.blocks} up to an error~$C\delta r^{-\nf{\beta}{8}}$. Taking the supremum over the two unit vectors and combining the errors proves~\eqref{e.blocks}, since they are at most~$C\delta r^{-\nf\beta{12}}\leq\delta r^{-\nf\beta{16}}$ for large~$r$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{p.evolution}]
Let~$I^0\subset(-2,2)$ be a compact interval containing~$\supp F$. Use Proposition~\ref{p.blocks} with~$\delta=1$,~$T=\Csupp=1$,~$I^0$ and the list~$\{F\}$, at the admissible center~$E=0$. Then~$\delta\Upsilon_q(t)_{xy}=P_xF(H)e^{\ii r^2tH}\mathsf m_qe^{-\ii r^2tH}F(H)P_y$, and~\eqref{e.blocks} is the assertion with~$b=\nf\beta{80}$ and~$c=\nf\beta{16}$. The exponents and the threshold on~$M$ depend only on~$F$ and the law of~$\mathbf c$.
\end{proof}
\section{Filtered local preparations}
\label{s.M16}

We study the position law~\eqref{e.position} of the particle prepared as in~\eqref{e.filtered}, under~\ref{a.C1}--\ref{a.C3} and~\ref{a.H}. A frequency~$\omega$ in the Fourier representation of the filter shifts the macroscopic time by~$\omega/(r^2\delta)$. Indeed, at energy~$\lambda$ we have
\begin{equation*}
e^{-\ii r^2t\lambda}e^{\ii\omega(\lambda-E)/\delta}=e^{-\ii\omega E/\delta}e^{-\ii r^2(t-\omega/(r^2\delta))\lambda}\,.
\end{equation*}
When~$r^2\delta$ is of order one, even the position at time zero is affected by this spread in time. To compute its law, we have to account for the interference of the amplitudes from the different sites of the preparation. The same interference can make~$Z_H$ much smaller than~$\delta$. For instance, by the spectral theorem the spectral measure of~$(H-E)e_{x_0,o}$ is~$(\lambda-E)^2\mu_{e_{x_0,o}}(d\lambda)$. We use the polynomial of Section~\ref{s.M14} to measure both the spread in time and the mass retained by the filter.

\smallskip

Let~$I$ be a bulk interval,~$\chi\in C^\infty_c((-1,1))$ real and nonzero,~$l\in\N_0$ and~$\Csupp>0$. Throughout this section the local preparations are the unit vectors supported in the lattice ball~$\ball$ of radius~$l$ about~$x_0$ in the~$\ell^1$ distance. Constants denoted by~$C$ and~$c$ may change from line to line and depend on the law of~$\mathbf c$ and the fixed data of the result, including the filter profile. In a high-probability assertion the constant~$C$ of Definition~\ref{d.level} may also depend on~$M$. We use the exponents~$\sigma$ and~$\beta$ fixed with~\eqref{e.M17.powers}. All estimates are uniform in the level~$j$. The comparison laws are those of the following definition.

\begin{definition}[Time spread of a filtered preparation]
\label{d.spread}
Let~$\chi\in C^\infty_c((-1,1))$ be real and nonzero,~$l\in\N_0$,~$x_0\in\Z^3$,~$E\in(-2,2)$,~$\delta>0$ and~$\psi$ a local preparation of radius~$l$ about~$x_0$. Assume that the limit~$Y_0\coloneqq[\Im G]_{\ball^+\ball^+}(E+\ii0)$ exists and that~$\DM$ is defined on~$E+\delta[-1,1]$. For~$l\geq1$ with~$A(E)$ invertible let~$w_0,\ldots,w_{l+1}$ be the shell coefficients of~$\psi$ at~$E,\delta$; for~$l=0$ let~$w_0\coloneqq\psi$ and~$w_1\coloneqq0$. Let~$p(\theta)\coloneqq\sum_k\theta^kw_k$,~$(\chi p)^\wedge(\omega)\coloneqq\sum_k\widehat{\theta^k\chi}(\omega)w_k$ and
\begin{equation*}
\mathcal Z\coloneqq\frac\delta\pi\int_\R\chi(\theta)^2\bigl\langle p(\theta),Y_0p(\theta)\bigr\rangle\,d\theta\,.
\end{equation*}
For~$r>0$ and~$t\in\R$, if~$\mathcal Z>0$, let
\begin{equation*}
\Gamma(d\omega)\coloneqq\frac{\delta}{2\pi^2\mathcal Z}\bigl\langle(\chi p)^\wedge(\omega),Y_0(\chi p)^\wedge(\omega)\bigr\rangle\,d\omega\,,\qquad\rho_t\coloneqq\int_\R\Nlaw\Bigl(\frac{x_0}r,2\Bigl\lvert t-\frac\omega{r^2\delta}\Bigr\rvert\DM(E)\Bigr)\Gamma(d\omega)\,,
\end{equation*}
and if~$Z_H>0$, with~$Z_H$ as in~\eqref{e.filtered}, let
\begin{equation*}
\Pi_t\coloneqq\frac1{Z_H}\int_{E+\delta[-1,1]}\Nlaw\Bigl(\frac{x_0}r,2\lvert t\rvert\DM(\lambda)\Bigr)\chi\Bigl(\frac{\lambda-E}\delta\Bigr)^2\mu_\psi(d\lambda)\,.
\end{equation*}
\end{definition}

\begin{proposition}[Critical widths]
\label{p.critical}
Fix a bulk interval~$I$, a real nonzero~$\chi\in C^\infty_c((-1,1))$,~$l\in\N_0$,~$\Csupp>0$ and~$T\geq0$. There is~$c>0$ such that, with high probability, simultaneously for~$E\in I$,~$\lvert x_0\rvert\leq\Csupp r$, local preparations~$\psi$ of radius~$l$ about~$x_0$,~$r^{-2}\leq\delta\leq r^{-2+\beta}$ and~$\lvert t\rvert\leq T$, we have~$Z_H\geq r^{-1}\delta^{2l+1}$ and~$\mathcal Z>0$, the measure~$\Gamma$ is a probability measure with~$\int\lvert\omega\rvert^p\,d\Gamma\leq C(\chi,l,p)$ for every~$p\geq0$, and
\begin{equation*}
\lvert Z_H/\mathcal Z-1\rvert+\dBL(\pi_t,\rho_t)+\Bigl\lvert\int\lvert x\rvert^4\,d(\pi_t-\rho_t)(x)\Bigr\rvert\leq r^{-c}\,.
\end{equation*}
\end{proposition}

\begin{proposition}[Wide widths]
\label{p.wide}
Fix~$I,\chi,l,\Csupp,T$ as in Proposition~\ref{p.critical} and~$0<\delta_{\max}\leq1$ with~$I+[-\delta_{\max},\delta_{\max}]\subset(-2,2)$. There is~$c>0$ such that, with high probability, simultaneously for~$E\in I$,~$\lvert x_0\rvert\leq\Csupp r$, local preparations~$\psi$ of radius~$l$ about~$x_0$,~$r^{-2+\beta}\leq\delta\leq\delta_{\max}$ and~$\lvert t\rvert\leq T$, we have~$Z_H\geq r^{-1}\delta^{2l+1}$ and
\begin{equation*}
\dBL(\pi_t,\Pi_t)+\Bigl\lvert\int\lvert x\rvert^4\,d(\pi_t-\Pi_t)(x)\Bigr\rvert\leq r^{-c}\,.
\end{equation*}
\end{proposition}

\begin{lemma}[The time spread]
\label{l.M16.spread}
Let the data of Definition~\ref{d.spread} satisfy~$\mathcal Z>0$. Then~$\Gamma$ is a probability measure and~$\int\lvert\omega\rvert^p\,d\Gamma\leq C(\chi,l,p)$ for every~$p\geq0$. For~$p>0$ the measure~$\rho_t$ has moment of order~$p$ at most
\begin{equation}
\label{e.M16.moment}
C(\chi,l,p)\bigl(\lvert x_0/r\rvert^p+\lvert t\rvert^{\nf p2}+(r^2\delta)^{-\nf p2}\bigr)\,.
\end{equation}
There is a coupling of~$\rho_t$ with~$\delta_{x_0/r}*\Nlaw(0,2\lvert t\rvert\DM(E))$ for which the~$p$th moment of the distance is at most~$C(\chi,l,p)(r^2\delta)^{-\nf p2}$. The constants do not depend on~$M$, the preparation,~$E$ or~$Y_0$.
\end{lemma}

\begin{proof}
The Gram matrix of~$1,\theta,\ldots,\theta^{l+1}$ for the weight~$\chi^2$ is positive definite, since~$\chi$ is nonzero on an interval. With the coefficients~$w_k$ of Definition~\ref{d.spread}, this gives
\begin{equation}
\label{e.M16.gram}
\int\chi(\theta)^2\lVert Y_0^{\nf12}p(\theta)\rVert^2\,d\theta\ge c(\chi,l)\sum_{k=0}^{l+1}\lVert Y_0^{\nf12}w_k\rVert^2\,.
\end{equation}
Parseval applied to~$Y_0^{\nf12}\chi p$ gives mass one with the factor~$\delta/(2\pi^2\mathcal Z)$ of Definition~\ref{d.spread}. For~$l=0$ the scalar~$\langle\psi,Y_0\psi\rangle$ cancels and the density is~$\lvert\hat\chi\rvert^2/(2\pi\lVert\chi\rVert_2^2)$. The transforms of~$\theta^k\chi$ decrease faster than every power. Expanding~$(\chi p)^\wedge$ and using~\eqref{e.M16.gram} therefore bounds every absolute moment of~$\Gamma$ independently of the vectors and of~$Y_0$.

\smallskip

Take~$\omega$ with law~$\Gamma$ and an independent standard Gaussian vector~$Y$ in~$\R^3$. Add to~$x_0/r$ the vector~$\sqrt{2\DM(E)}Y$ multiplied by~$\sqrt{\lvert t-\omega/(r^2\delta)\rvert}$ or by~$\sqrt{\lvert t\rvert}$. The difference of the two factors is at most~$\sqrt{\lvert\omega\rvert/(r^2\delta)}$ in absolute value. The upper bound on~$\DM(E)$ from~\eqref{e.homog} and Proposition~\ref{p.limit} gives both estimates.
\end{proof}

\subsection{The mass and the position law at the critical width}
\label{ss.M16.critical}

We pass from the smooth tests in the row estimate to all bounded Lipschitz tests by means of one finite family. We will use the same family at a different scale for the wider filters.

\begin{lemma}[Approximation by a partition]
\label{l.M16.partition}
For~$R\ge2$ there is a family of at most~$CR^6$ nonnegative functions~$\zeta_Q^2\le1$, translates of one smooth function dilated to scale~$R^{-1}$ and supported in the ball of radius~$3R$ about the origin, such that for probability measures~$\mu,\mu'$ on~$\R^3$,
\begin{equation}
\label{e.M16.partition}
\dBL(\mu,\mu')\le CR^{-1}+2\mu'(\{\lvert x\rvert>2R\})+CR^6\max_Q\Bigl\lvert\int\zeta_Q^2\,d(\mu-\mu')\Bigr\rvert\,.
\end{equation}
\end{lemma}

\begin{proof}
Take cubes~$Q$ of side~$R^{-1}$ with centers~$u_Q\in R^{-1}\Z^3$. Translate a nonnegative smooth function supported in the ball of radius one and positive on~$[-\frac12,\frac12]^3$ by all integer vectors, divide by the square root of the sum of the squares and rescale to obtain~$\sum_Q\zeta_Q^2=1$. Retain the functions whose supports meet the ball of radius~$2R$. There are at most~$CR^2$ choices per coordinate of~$u_Q$, hence at most~$CR^6$ functions. On each support a test with Lipschitz constant at most one differs from its value at~$u_Q$ by at most~$R^{-1}$. The integral of~$1-\sum_Q\zeta_Q^2$ for the retained family against~$\mu'$ is at most the tail in~\eqref{e.M16.partition}. Its integral against~$\mu$ is bounded by the same tail plus the sum of the individual errors, since the total masses agree. This gives~\eqref{e.M16.partition}.
\end{proof}

\subsection{Tails and moments}
\label{ss.M16.moments}

The loss in passing from the column estimate~\eqref{e.tails} to a probability law depends on the radius of the preparation. We give the estimate for all widths down to~$r^{-2}$.

\begin{lemma}[Tails of the position law]
\label{l.M16.tails}
Fix the data of Proposition~\ref{p.critical} or~\ref{p.wide},~$\varepsilon>0$,~$N>0$ and~$m\geq0$. With high probability, simultaneously for the centers, preparations, energies, widths and times of the proposition, we have~$Z_H\geq r^{-\beta/10^5}\delta^{2l+1}$ and
\begin{equation}
\label{e.M16.tails}
\int_{\lvert x\rvert>2r^\varepsilon}(1+\lvert x\rvert)^m\,\pi_t(dx)\le r^{-N}\,.
\end{equation}
\end{lemma}

\begin{proof}
We use~\eqref{e.tails} of Proposition~\ref{p.tails} for the list~$\{\chi\}$ with~$C_0=\Csupp+1$,~$D=3$, the time bound~$T$,~$\nu_{\rm t}=1/2$, the weight~$m$, the given~$\varepsilon$ and~$N_0\coloneqq N+4l+2$ in place of~$N$. The margin is~$\nf12\operatorname{dist}(I+[-\delta_{\max},\delta_{\max}],\{\pm2\})$, where~$\delta_{\max}\coloneqq\min\{1,\nf12\operatorname{dist}(I,\{\pm2\})\}$ for Proposition~\ref{p.critical}. For~$y\in\ball$ we have~$\lvert y\rvert\le(\Csupp+1)r$ for large~$r$. Thus~$\lvert x\rvert>2r^{1+\varepsilon}$ implies~$\lvert x-y\rvert>r^{1+\varepsilon}$ and~$1+\lvert x\rvert/r\le(\Csupp+2)(1+\lvert x-y\rvert/r)$. By Cauchy--Schwarz and~$\lVert\psi\rVert=1$,
\begin{equation*}
\lVert P_x\varphi_t\rVert^2\le\sum_{y\in\ball}\bigl\lVert(e^{-\ii r^2tH}\chi((H-E)/\delta))_{xy}\bigr\rVert_{\rm HS}^2\,.
\end{equation*}
Summing~\eqref{e.tails} over these source sites gives
\begin{equation*}
Z_H\int_{\lvert x\rvert>2r^\varepsilon}(1+\lvert x\rvert)^m\,\pi_t(dx)\le(\Csupp+2)^m\lvert\ball\rvert\delta r^{-N_0}\,.
\end{equation*}
We add the event of Corollary~\ref{c.mass} for~$I,\chi,l,\Csupp,\delta_{\max}$, which gives~$Z_H\geq r^{-\beta/10^6}\delta^{2l+1}$. Hence~$Z_H\geq r^{-\beta/10^5}\delta^{2l+1}$ for large~$r$, and~$\delta/Z_H\leq r^{\beta/10^5}\delta^{-2l}\leq r^{4l+1}$, since~$\delta\geq r^{-2}$. This proves~\eqref{e.M16.tails} on the intersection of these events with the event of Proposition~\ref{p.tails}.
\end{proof}

\begin{proof}[Proof of Propositions~\ref{p.critical} and~\ref{p.wide}]
For Proposition~\ref{p.critical} let~$\delta_{\max}\coloneqq\min\{1,\nf12\operatorname{dist}(I,\{\pm2\})\}$. Let~$I'\coloneqq I+[-\delta_{\max},\delta_{\max}]$, let~$j_0$ be the lag of Section~\ref{s.M13} for~$l$,~$L=J_{j-j_0}$ and~$K=L^{\nf1{50}}$. Let~$\chi_k(\theta)\coloneqq\theta^k\chi(\theta)$ and~$F_k(\lambda)\coloneqq\chi_k((\lambda-E)/\delta)$ for~$0\leq k\leq l+1$. Let
\begin{equation*}
\begin{gathered}
c_1\coloneqq\sigma/(4000B)\ \text{ in Proposition~\ref{p.critical}}\,,\qquad c_1\coloneqq\beta/400\ \text{ in Proposition~\ref{p.wide}}\,,\\
c\coloneqq c_1/2\,,\qquad\varepsilon\coloneqq c_1/5\,.
\end{gathered}
\end{equation*}

\smallskip

\emph{Step 1.} We take the intersection of: the event of Corollary~\ref{c.mass} for~$I,\chi,l,\Csupp,\delta_{\max}$; the event of Lemma~\ref{l.M16.tails} with~$N=1$,~$m=4$ and this~$\varepsilon$; the event of the lag with~$\Csupp+1$ on a bulk interval containing~$I'$ in its interior; for Proposition~\ref{p.critical}, the event of Proposition~\ref{p.narrow} on~$I$ with~$\Csupp+1$, the profiles~$\chi_0,\ldots,\chi_{l+1}$ and the functions~$\zeta_Q^2$ of Lemma~\ref{l.M16.partition} at~$R\coloneqq J^{\sigma/10}$, which have supremum at most one, supports in the ball of radius~$3R\leq3J^\sigma$ and~$C^{12}$ norms at most~$CR^{12}\leq J^{12\sigma}$; for Proposition~\ref{p.wide}, the event of Proposition~\ref{p.blocks} with~$\Csupp+1$, the time bound~$T+1$,~$I^0\coloneqq I'$ and the same profiles; and the density formula of Lemma~\ref{l.M10.density} on~$I'$. The probability of the complement is at most~$Cr^{-3}$. All that follows is deterministic on this event, hence simultaneous in~$E,x_0,\psi,\delta,t$.

\smallskip

\emph{Step 2.} Let~$E\in I$,~$\lvert x_0\rvert\leq\Csupp r$,~$\psi$ a local preparation of radius~$l$ about~$x_0$ and~$0<\delta\leq\delta_{\max}$. The shell bounds of Corollary~\ref{c.mass} hold on~$I'$, so~$A(E)$ is invertible if~$l\geq1$; the limit~$Y_0$ exists on the event of the lag; and~$E+\delta[-1,1]\subset I'$. Thus Definition~\ref{d.spread} applies; let~$w_k$ be as there. They lie on~$\ball^+$, whose sites satisfy~$\lvert x\rvert\leq(\Csupp+1)r$. By Proposition~\ref{p.shells}(a) for~$l\geq1$, and trivially for~$l=0$,~$\varphi_t=\sum_ke^{-\ii r^2tH}F_k(H)w_k$. By Corollary~\ref{c.mass}, and for~$l=0$ because~$\sum_k\lVert w_k\rVert^2=1$,
\begin{equation*}
Z_H\geq r^{-\beta/10^6}\delta^{2l+1}\geq r^{-1}\delta^{2l+1}\,,\qquad\delta\sum_{k=0}^{l+1}\lVert w_k\rVert^2\leq r^{\beta/10^6}Z_H\,.\tag{$\ast$}
\end{equation*}
By~\eqref{e.lag},~$\lVert[\Im G]_{xy}(\lambda+\ii0)\rVert\leq3L^{\nu_0}\leq K$ for~$\lambda\in I'$ and~$x,y\in\ball^+$.

\smallskip

\emph{Step 3.} Let~$r^{-2}\leq\delta\leq r^{-2+\beta}$ and~$\lvert t\rvert\leq T$. For large~$r$ then~$\delta\leq\delta_{\max}$,~$1\leq r^2\delta\leq r^\beta\leq J^{\sigma/20}$ and~$\lvert t\rvert\leq J^\sigma$. For a listed test~$f$ or~$f\equiv1$,
\begin{equation*}
\langle\varphi_t,f_r\varphi_t\rangle=\sum_{k,k'=0}^{l+1}\sum_{x,y\in\ball^+}\bigl\langle P_xw_k,\bigl(F_k(H)e^{\ii r^2tH}f_re^{-\ii r^2tH}F_{k'}(H)\bigr)_{xy}P_yw_{k'}\bigr\rangle\,.
\end{equation*}
We apply Proposition~\ref{p.narrow} to each block. By~$(\ast)$ the errors sum to at most~$\delta J^{-150\sigma}(\sum_k\sum_x\lVert P_xw_k\rVert)^2\leq C\delta J^{-150\sigma}\sum_k\lVert w_k\rVert^2\leq J^{-149\sigma}Z_H$, since~$r^{\beta/10^6}\leq J^{\sigma/10^6}$. Replacing~$x/r$ by~$x_0/r$ in~$u_f$ changes it by at most~$\lVert\nabla f\rVert_\infty(l+1)/r\leq CR/r$, and the blocks~$[\Im G]_{xy}(E+\ii0)$ have norm at most~$K$, so this changes the sum by at most~$CR\,r^{-1}K\delta\sum_k\lVert w_k\rVert^2\leq r^{-\nf12}Z_H$. With~$u_f(\omega)=(\Nlaw(0,2\lvert t-\omega/(r^2\delta)\rvert\DM(E))*f)(x_0/r)$ and~$(\chi p)^\wedge=\sum_k\hat\chi_kw_k$, the leading terms sum to
\begin{equation*}
\frac\delta{2\pi^2}\int_\R u_f(\omega)\bigl\langle(\chi p)^\wedge(\omega),Y_0(\chi p)^\wedge(\omega)\bigr\rangle\,d\omega\,.
\end{equation*}
For~$f\equiv1$ the left side is~$Z_H$, and Plancherel identifies the last integral with~$\mathcal Z$. Hence~$\lvert Z_H-\mathcal Z\rvert\leq\epsilon_rZ_H$ with~$\epsilon_r\coloneqq J^{-149\sigma}+r^{-\nf12}$, so~$\mathcal Z>0$ and~$\lvert Z_H/\mathcal Z-1\rvert\leq2\epsilon_r$. By Lemma~\ref{l.M16.spread},~$\Gamma$ is a probability measure with~$\int\lvert\omega\rvert^p\,d\Gamma\leq C(\chi,l,p)$. For a listed test the integral is~$\mathcal Z\int u_f\,d\Gamma=\mathcal Z\int f\,d\rho_t$, and dividing by~$Z_H$ gives~$\lvert\int f\,d\pi_t-\int f\,d\rho_t\rvert\leq3\epsilon_r$. By~\eqref{e.M16.moment} with~$p=2$, the second moment of~$\rho_t$ is at most~$C(\Csupp^2+T+1)$, so~$\rho_t(\{\lvert x\rvert>2R\})\leq CJ^{-\sigma/5}$. Lemma~\ref{l.M16.partition} gives
\begin{equation*}
\dBL(\pi_t,\rho_t)\leq CR^{-1}+CJ^{-\sigma/5}+CR^6\epsilon_r\leq CJ^{-\sigma/10}\leq Cr^{-2c_1}\,,
\end{equation*}
since~$J\geq r^{1/(200B)}$.

\smallskip

\emph{Step 4.} Let~$r^{-2+\beta}\leq\delta\leq\delta_{\max}$,~$\lvert t\rvert\leq T$ and~$\lvert q\rvert\leq r^{\beta/80}$. The characteristic function of~$\pi_t$ at~$q$ is
\begin{equation*}
\int e^{\ii q\cdot u}\,\pi_t(du)=\frac1{Z_H}\langle\varphi_t,\mathsf m_q\varphi_t\rangle=\frac1{Z_H}\sum_{k,k'}\sum_{x,y\in\ball^+}\bigl\langle P_xw_k,\delta\Upsilon^{kk'}_q(t)_{xy}P_yw_{k'}\bigr\rangle\,,
\end{equation*}
where~$\Upsilon^{kk'}_q$ is formed with the pair~$(F_k,F_{k'})$, admissible in Proposition~\ref{p.blocks} since~$E+\delta[-1,1]\subset I'$. By~$(\ast)$ the errors of Proposition~\ref{p.blocks} contribute at most~$C\delta r^{-\beta/16}\sum_k\lVert w_k\rVert^2/Z_H\leq Cr^{-\beta/16+\beta/10^6}$. Replacing~$e^{\ii q\cdot x/r}$ by~$e^{\ii q\cdot x_0/r}$ changes the sum by at most~$C\lvert q\rvert r^{-1}K\delta\sum_k\lVert w_k\rVert^2/Z_H\leq r^{-\nf12}$. The remaining term is~$e^{\ii q\cdot x_0/r}Z_H^{-1}\pi^{-1}\sum_{k,k'}\int F_kF_{k'}(\lambda)g(\lambda)\langle w_k,Y(\lambda)w_{k'}\rangle\,d\lambda$ with~$g(\lambda)=e^{-\lvert t\rvert q\cdot\DM(\lambda)q}$ on~$I'$ and~$g=1$ elsewhere. By Proposition~\ref{p.shells}(a) with~$f=\chi$, or by the density formula for~$l=0$, it equals
\begin{equation*}
\frac{e^{\ii q\cdot x_0/r}}{Z_H}\int_{E+\delta[-1,1]}e^{-\lvert t\rvert q\cdot\DM(\lambda)q}\chi\Bigl(\frac{\lambda-E}\delta\Bigr)^2\mu_\psi(d\lambda)=\int e^{\ii q\cdot u}\,\Pi_t(du)\,.
\end{equation*}
Thus the two characteristic functions differ by at most~$Cr^{-\beta/20}$ for~$\lvert q\rvert\leq r^{\beta/80}$.

\smallskip

\emph{Step 5.} Let~$b\coloneqq\beta/200=2c_1$. We use the family of Lemma~\ref{l.M16.partition} at~$R\coloneqq r^b$. Each~$\zeta_Q^2$ is a translate of a fixed smooth function of compact support dilated by~$R^{-1}$. Its Fourier transform has~$L^1$ norm independent of~$R$ and~$Q$, and its~$L^1$ norm on~$\{\lvert q\rvert>r^{\beta/80}\}$ is at most~$C_Nr^{-N}$ for every~$N$, since~$b<\beta/80$. Fourier inversion and Step~4 give~$\lvert\int\zeta_Q^2\,d(\pi_t-\Pi_t)\rvert\leq Cr^{-\beta/20}$. Since~$\DM\preceq C\Id_3$ on~$I'$, the law~$\Pi_t$ has moment of order~$p$ at most~$C_p(\lvert x_0/r\rvert^p+\lvert t\rvert^{p/2})$ for every~$p>0$, and Lemma~\ref{l.M16.partition} gives
\begin{equation*}
\dBL(\pi_t,\Pi_t)\leq C\bigl(r^{-b}+r^{-2b}+r^{6b-\beta/20}\bigr)\leq Cr^{-2c_1}\,.
\end{equation*}

\smallskip

\emph{Step 6.} Let~$\mu$ be~$\rho_t$ in Proposition~\ref{p.critical} and~$\Pi_t$ otherwise; then~$\dBL(\pi_t,\mu)\leq Cr^{-2c_1}$ and, by~\eqref{e.M16.moment} or Step~5,~$\mu$ has moments of every order~$p$ at most~$C_p$. Lemma~\ref{l.M16.tails} and the moments of order~$p>4+2/\varepsilon$ of~$\mu$ give
\begin{equation*}
\int_{\lvert x\rvert>2r^\varepsilon}(1+\lvert x\rvert)^4\,d(\pi_t+\mu)(x)\leq Cr^{-1}\,.
\end{equation*}
We multiply~$\lvert x\rvert^4$ by a smooth cutoff equal to one up to radius~$2r^\varepsilon$, vanishing beyond~$4r^\varepsilon$, with gradient at most~$Cr^{-\varepsilon}$. The product has supremum and Lipschitz constant at most~$Cr^{5\varepsilon}=Cr^{c_1}$, so its integrals against~$\pi_t$ and~$\mu$ differ by at most~$Cr^{-c_1}$. Hence~$\lvert\int\lvert x\rvert^4\,d(\pi_t-\mu)\rvert\leq C(r^{-c_1}+r^{-1})$. With Steps~3 and~5 this proves the two propositions for large~$r$, since~$Cr^{-c_1}+Cr^{-2c_1}+2\epsilon_r\leq r^{-c}$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{p.preparations}]
We apply Proposition~\ref{p.critical}, and Proposition~\ref{p.wide} with~$\delta_{\max}=\delta_0$, both with~$\Csupp=T=1$, and let~$c$ be the smaller of their rates. We write~$\nu\coloneqq\delta_{x_0/r}*\Nlaw(0,2\lvert t\rvert\DM(E))$ and~$\Pi_t$ for the law in the statement; it is the law~$\Pi_t$ of Definition~\ref{d.spread}. If~$r^{-2+\beta}\leq\delta\leq\delta_0$, Proposition~\ref{p.wide} gives~$Z_H>0$,~$\dBL(\pi_t,\Pi_t)\leq r^{-c}$ and~$\int\lvert x\rvert^4\,d\pi_t\leq\int\lvert x\rvert^4\,d\Pi_t+1\leq C$. If~$r^{-2}\leq\delta<r^{-2+\beta}$, Proposition~\ref{p.critical} gives~$Z_H>0$,~$\dBL(\pi_t,\rho_t)\leq r^{-c}$ and~$\int\lvert x\rvert^4\,d\pi_t\leq\int\lvert x\rvert^4\,d\rho_t+1\leq C$ by~\eqref{e.M16.moment}. Lemma~\ref{l.M16.spread} couples~$\rho_t$ with~$\nu$ at mean distance at most~$C(r^2\delta)^{-\nf12}$, with~$C$ depending only on~$\chi$ and~$l$, so~$\dBL(\rho_t,\nu)\leq C(r^2\delta)^{-\nf12}$. Finally~$\Pi_t$ is a mixture over~$\lambda\in E+\delta[-1,1]$ of~$\delta_{x_0/r}*\Nlaw(0,2\lvert t\rvert\DM(\lambda))$, and we compare each with~$\nu$ through one standard Gaussian vector.

\smallskip

\emph{H\"older continuity of~$\DM$.} Let~$I_1\coloneqq I+[-\delta_0,\delta_0]$. By Proposition~\ref{p.limit} on~$I_1$,~$a_M$ and~$\rho_M$ are H\"older continuous there with an exponent~$\vartheta>0$ independent of~$M$. By~\eqref{e.homog} and~\eqref{e.limit},~$c\Id_3\preceq a_M\preceq C\Id_3$ and~$c\leq\rho_M\leq C$ on~$I_1$, with~$c,C$ independent of~$M$, and~$v_*$ is smooth and positive on~$I_1$. Hence~$\DM=2v_*a_M/\rho_M$ satisfies~$c\Id_3\preceq\DM\preceq C\Id_3$ and~$\lVert\DM(E)-\DM(E')\rVert\leq C_M\lvert E-E'\rvert^\vartheta$ on~$I_1$. The coupling of Lemma~\ref{l.M16.gaussian} gives~$\dBL(\nu,\Pi_t)\leq C_M\sqrt T\delta^\vartheta\leq C_Mr^{-(2-\beta)\vartheta}$ for~$\delta<r^{-2+\beta}$. The three bounds give the assertion with~$c$ replaced by~$\min\{c,(2-\beta)\vartheta\}$.
\end{proof}

\end{document}